\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,longtable,graphicx}
\usepackage[a4paper,hcentering,textwidth=174mm,textheight=262mm,headsep=12pt,footskip=14pt]{geometry}
\usepackage{xcolor}
\definecolor{LinkBlue}{RGB}{0,0,255}
\definecolor{CiteRed}{RGB}{255,0,0}
\usepackage{etoolbox}
\PassOptionsToPackage{hyphens}{url}
\usepackage{indentfirst}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=LinkBlue,citecolor=CiteRed,
  urlcolor=CiteRed,linktoc=all]{hyperref}
\hypersetup{pdftitle={Fibonacci numbers expressible as the sum or difference of two powers of the same base},pdfauthor={Zerui Lu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\usepackage{needspace}
\allowdisplaybreaks[2]

\makeatletter
\pretocmd{\@setauthors}{\color{black}}{}{\PackageError{ams-layout}{Author color patch failed}{}}
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip32\p@}{}{\PackageError{ams-layout}{Top spacing patch failed}{}}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep24\p@}{}{\PackageError{ams-layout}{Author spacing patch failed}{}}
\patchcmd{\@setabstracta}{\skip@20\p@}{\skip@17\p@}{}{\PackageError{ams-layout}{Abstract spacing patch failed}{}}

\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@15\p@}{}{\PackageError{ams-layout}{Title spacing patch failed}{}}
\patchcmd{\@starttoc}{\addvspace{32\p@\@plus14\p@}}{\addvspace{8\p@\@plus4\p@}}{}{\PackageError{ams-layout}{Contents spacing patch failed}{}}
\def\l@section{\@tocline{1}{0pt}{1pc}{1.7em}{\fontsize{9}{10}\selectfont\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2pc}{2.5em}{\fontsize{8.5}{9.15}\selectfont}}
\patchcmd{\@tocline}{\hfil\hbox to\@pnumwidth}
  {\ifnum#1=2\relax
    \begingroup\color{black}\setbox\z@=\hbox to 0.75em{\hss\normalfont.\hss}\leaders\copy\z@\hskip 0pt plus 1fill\relax\endgroup
  \else\hfil\fi\hbox to\@pnumwidth}
  {}{\PackageError{ams-layout}{Contents leaders patch failed}{}}
\patchcmd{\subsection}{\z@}{\parindent}
  {}{\PackageError{ams-layout}{Subsection indentation patch failed}{}}
\def\@setaddresses{\par
  \nobreak \begingroup
\footnotesize
  \def\author##1{\nobreak\addvspace\bigskipamount}%
  \def\\{\unskip, \ignorespaces}%
  \interlinepenalty\@M
  \def\address##1##2{\begingroup
    \par\addvspace\bigskipamount\indent
    \@ifnotempty{##1}{(\ignorespaces##1\unskip) }%
    {\scshape\ignorespaces##2}\par\endgroup}%
  \def\curraddr##1##2{\begingroup
    \@ifnotempty{##2}{\nobreak\indent\curraddrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      ##2\par}\endgroup}%
  \def\email##1##2{\begingroup
    \@ifnotempty{##2}{\nobreak\indent\emailaddrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      \ttfamily\href{mailto:##2}{\textcolor{LinkBlue}{##2}}\par}\endgroup}%
  \def\urladdr##1##2{\begingroup
    \def~{\char`\~}%
    \@ifnotempty{##2}{\nobreak\indent\urladdrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      \ttfamily##2\par}\endgroup}%
  \addresses
  \endgroup
}
\apptocmd{\@adjustvertspacing}{%
  \abovedisplayskip=.85\abovedisplayskip
  \belowdisplayskip=.85\belowdisplayskip
  \abovedisplayshortskip=.85\abovedisplayshortskip
  \belowdisplayshortskip=.85\belowdisplayshortskip
}{}{\PackageError{ams-layout}{Display spacing patch failed}{}}
\AtBeginDocument{\normalsize}
\makeatother

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\disc}{disc}

\let\cal\mathcal
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\real}[1]{#1}

\title[Fibonacci numbers as sums or differences of two powers]{Fibonacci Numbers Expressible as the Sum or Difference of Two Powers of the Same Base}
\author{Zerui Lu}
\address{Dalian University of Technology, Dalian 116024, Liaoning, China}
\email{2479225756@qq.com}
\date{January 2, 2027}
\begin{document}

\begin{abstract}
We study the representations $F_n=x^a\pm x^b$ with $n\ge3$, $x\ge2$ and $a>b\ge1$. We reduce the classification over arbitrary integer bases to a comparison between upper bounds for the index and lower bounds obtained from its residue classes. The comparison is made separately for each coprime exponent pair, allowing perfect powers as bases.
\end{abstract}
\maketitle
\tableofcontents
\hypersetup{linkcolor=CiteRed,citecolor=CiteRed,urlcolor=CiteRed}
\section{Introduction and main theorem}\label{sec:1}\label{introduction-and-main-theorem}

Let \(F_0=0\), \(F_1=1\) and \(F_{j+2}=F_{j+1}+F_j\) for \(j\ge0\). We study
\[
 F_n=x^a+s x^b,\qquad n\ge3,\quad x\ge2,\quad a>b\ge1,\quad s\in\{-1,1\},
\]
in integers. The base-\(x\) expansion of the sum has two digits 1, at positions \(a\) and \(b\) counted from position zero. The difference has \(a-b\) consecutive digits \(x-1\) followed by \(b\) zeros, since
\[
 x^a-x^b=(x-1)\sum_{i=b}^{a-1}x^i.
\]
The base is not fixed. In particular, neither the number nor the multiplicities of its prime divisors are bounded beforehand.

\begin{theorem}\label{thm:four}
For $n\ge3$, $x\ge2$ and $a>b\ge1$ the integer solutions of $F_n=x^a+s x^b$ are
\[
\begin{array}{c|rr}
s &(n,x,a,b)&(n,x,a,b)\\ \hline
-1 &(3,2,2,1)&(6,2,4,3)\\
+1 &(9,2,5,1)&(12,2,7,4).
\end{array}
\]
\end{theorem}

\subsection*{The restriction on the base}

Luca and St\u{a}nic\u{a} studied the equation for prime bases in a manuscript dated 19 April 2004, published in the 2009 conference proceedings \cite{luca-stanica}. Theorem 1 of their manuscript gives finiteness for prime \(p\) and positive \(n,a,b\) with \(\max(a,b)\ge2\). Their argument relates the high multiplicity of \(p\) in \(F_n\) to its rank of apparition, the first positive index \(j\) for which \(p\mid F_j\). They compare cyclotomic factors with the remaining part of \(F_n\) to restrict the exponents. For \(x=p^d\), multiplication of both exponents by \(d\) reduces the equation to the prime case. Each resulting exponent pair has only finitely many common divisors \(d\).

At the end of their paper they ask whether primality can be dropped. We address the case of distinct positive exponents. The equality $a=b$ is outside this statement: for instance, $F_6=2^2+2^2$ is another representation with equal exponents.

A second part of their argument concerns a different order of quantification. Once \(a>b\) are fixed, the Fibonacci--Lucas identity gives the curves
\[
 Y^2=5(X^a+sX^b)^2+4\tau,\qquad \tau\in\{-1,1\}.
\]
Here \(X\) may have any number of prime divisors and \(\tau\) records the parity of \(n\). In the discussion of (13) they study the roots of the polynomial on the right and apply Siegel's theorem for each fixed pair. Uniformity in the two exponents requires a separate argument. In their concluding comments they ask about removing the prime condition and mention a possible conditional approach using the \(abc\) conjecture.

For a single power the corresponding classification of Fibonacci and Lucas numbers was obtained by Bugeaud, Mignotte and Siksek \cite{bms}. For base two, Theorem 2.2 of Bugeaud, Cipu and Mignotte \cite{bcm} lists the Fibonacci and Lucas numbers with at most four nonzero binary digits. Its two-digit case includes \(34=2^5+2\) and \(144=2^7+2^4\). For \(2\le x\le9\), Ad\'edji, Filipin, Rihane and Togb\'e \cite{adjedji} classified Fibonacci and Lucas numbers whose digits consist of two successive constant blocks with distinct digits. Theorem 2 of their paper includes the values \(2\) and \(8\). Here \(2=2^2-2=(10)_2\) and \(8=2^4-2^3=(1000)_2\). The four values in our classification thus occur in earlier lists. We must determine every representation in the stated range, including those in larger bases.

Changing the constant term changes the divisibility condition at the base. In the next two comparisons take $n\ge3$, $a,b$ positive and $\max(a,b)\ge2$. Luca and Szalay \cite{luca-szalay} proved finiteness for the prime-base equation \(F_n=p^a\pm p^b+1\). For \(F_n=x^a\pm x^b\pm1\) with exactly two distinct primes dividing \(x\), Laishram and Luca \cite[Theorem 1.1]{laishram-luca} obtained \(\max(a,b)<4\cdot10^{14}\) and \(x<\exp^{\circ4}(5\cdot10^{45})\), where the superscript denotes four iterations. For a prime \(p\), \(v_p(y)\) denotes the exponent of \(p\) in \(y\ne0\), extended to quotients by subtraction. We set \(v_p(0)=+\infty\). In the unshifted equation, each prime \(p\mid x\) satisfies \(v_p(F_n)=b\,v_p(x)\), since \(x^{a-b}+s\equiv s\pmod p\). We use this divisibility together with the spectral inequality of Section~\ref{sec:3}, the external input to the first reduction, to bound the exponents. We first obtain a height bound uniform in the base and classify the range $b\le6$. The difficulty left by this step is not the number of exponent pairs. Even for one such pair the bound on the index can be too large for a search over individual integers.

The proof uses two different ways to restrict the same index. A determinant either excludes a pair or restricts the size of the base. For pairs of opposite parity we also use the arithmetic filtrations of Alp\"oge, Anonymous and Claude \cite{aac}, with the specializations given below. In the other direction the possible indices are constrained by their Fibonacci residues. After handling the exceptional slots we keep all three residue classes until a common multiple for the relevant pair is large enough to contradict the upper bound. We use neither a uniform bound on the number of prime divisors of the base nor a numerical constant deduced from the $abc$ conjecture.

\subsection{Statement and elementary reductions}\label{statement-and-elementary-reductions}\label{sub:1.1}

Put \(q=\gcd(a,b)\), \(A=a/q\), \(B=b/q\), \(w=x^q\) and \(g=a-b\). Let \(H=2^{210100012}\), and write \(\log\) for the natural logarithm and \(\lg\) for the logarithm to base two. For \(m\ge1\) put \(\operatorname{rad}(m)=\prod_{p\mid m}p\), with the product over primes. Write \([P]=1\) when \(P\) holds and \([P]=0\) otherwise.

\Needspace{12\baselineskip}
\begin{proposition}\label{main-theorem}
The solutions with $b\le6$ are precisely the four tuples $(n,x,a,b,s)$
$$ (3,2,2,1,-1),\quad (6,2,4,3,-1),\quad (9,2,5,1,1),\quad (12,2,7,4,1).$$
Every solution other than these four satisfies
$$2^{555}<n<3H,\qquad a\log x=A\log w<H,\qquad x<2^H,$$
$$39\le A\le2480,\qquad 7\le B\le1753,\qquad15\le A-B\le734,$$
$$ a\le2520,\qquad b\le1782,\qquad15\le g\le738,\qquad q\le48,$$
and
$$\frac{222}{157}\le\frac{a}{b}\le\frac{652}{45}.$$
The exponents belong to the explicitly constructed residual table, comprising 347,515 coprime pairs and 549,961 original exponent pairs. The counts refer to candidate exponent pairs satisfying necessary conditions.
\end{proposition}

The substitution above gives \(F_n=w^A+s w^B\). Conversely, write \(w=\prod_{p\mid w}p^{e_p}\). All representations in the original variables arise exactly from positive divisors \(q\mid\gcd(e_p:p\mid w)\) by taking \(x=\prod_{p\mid w}p^{e_p/q}\), \(a=qA\), and \(b=qB\). An exclusion for \((A,B)\) thus removes all its lifts. The recurrence gives
\[
 (F_3,F_6,F_9,F_{12})=(2,8,34,144)=(4-2,16-8,32+2,128+16).
\]
The four exponent pairs have gcd 1. Conversely \(w=2=2^1\) permits only \(q=1\).

Let \(U=\begin{pmatrix}0&1\\1&1\end{pmatrix}\). Direct induction gives \(U^d=F_dU+F_{d-1}I\) for \(d\ge1\), in particular \((U^d)_{12}=F_d\). The Fibonacci recurrence modulo 2 returns to \((0,1)\) every three steps. The right-hand side is even, so \(3\mid n\). Modulo 4 the recurrence returns after six steps; thus if \(n\) is odd and \(3\mid n\), then \(v_2(F_n)=1\). Write \(\phi=(1+\sqrt5)/2\), and let \((L_n)\) be the Lucas sequence with \(L_0=2\), \(L_1=1\) and the same recurrence. Checking the initial values and characteristic equation gives \[\sqrt5 F_n=\phi^n-(-1)^n\phi^{-n},\qquad L_n=\phi^n+(-1)^n\phi^{-n},\] whence \(L_n^2-5F_n^2=4(-1)^n\). Induction gives \(\phi^{n-2}\le F_n\le\phi^{n-1}\), while the defining equation yields \(w^A/2\le F_n\le3w^A/2\). If an odd prime \(p\) divides \(F_n\) and \(n\) is odd, then \((L_n/2)^2\equiv-1\pmod p\). The class of \(L_n/2\) has order 4; partitioning the nonzero residue classes into cosets gives \(4\mid p-1\). Assume henceforth in this paragraph that \(n\) is odd and \(s=-1\). If \(w\) is odd, every prime divisor of \(w\) is congruent to 1 modulo 4, since \(w\mid F_n\). Hence \(w\equiv1\pmod4\), and \(4\mid w^A-w^B\), a contradiction. If \(w\) is even, the identity \(v_2(F_n)=Bv_2(w)=1\) gives \(B=1\) and \(w\equiv2\pmod4\). For \(A\ge3\), the positive odd divisor \(w^{A-1}-1\) is congruent to 3 modulo 4. It has at least one prime divisor congruent to 3 modulo 4, again a contradiction. The case \(A=2\) is handled by the seed certificate. Thus the negative-sign equation for odd indices need not be considered outside the seed cases.

For a direct computation at small indices, \(A\le\log_2(2F_n)\) follows from \(w^A/2\le F_n\); the same bound holds for the original exponent \(a\). For \(x\ge2\), \[(x+1)^a-x^a\ge ax^{a-1}>x^b,\qquad x^a-(x-1)^a>x^{a-1}\ge x^b,\] where \(a\ge2\) and the strict second inequality follows from \((1-1/x)^a<1-1/x\). For the plus and minus signs the sole possible bases are, respectively, \(x=\lfloor F_n^{1/a}\rfloor\) and \(x=\lfloor F_n^{1/a}\rfloor+1\). Integer bisection computes the integral root; the corresponding difference is then tested for being an integral power of \(x\) with \(1\le b<a\). Exact powers are included, and the boundary \(x=1\) is excluded by the stated range. The exhaustive computation in \path{checks/small.py} for \(3\le n<5000\) returns exactly the four solutions listed above. In the remainder suppose \(n\ge5000\) and that the solution is not one of these four.

\section{Organisation of the proof}\label{sec:2}\label{organisation-of-the-proof}

The following sequence proves Proposition~\ref{main-theorem}. In particular, each index bound is used only after it has been established.

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  The spectral inequality \(G\) and its specialisations in Section~\ref{sec:3} give \[R_j=\bigl(1.8[(3/4)^{1/8}+(1/12)^{1/8}]\sqrt{1-j^{-2}}-2\bigr)/2.24\quad(j\ge1),\] \[\log\operatorname{rad}F_n\ge .2928\log F_n-9,\] \[(R_b b/a-1/3)a\log x<5\quad(b\ge4),\] \[(R_a/2-1/6-b/a)a\log x<50\quad(a/b>14).\] At this stage, the sole index bound is \(n\ge5000\). These estimates, with the sharper constant \(3.98\) in place of \(5\) for \(4\le b\le20,\ a/b\le7/5\) in Subsection~\ref{sub:3.3}, give \(a/b<31\) and leave only \(4:3\) and \(7:5\) when \(a/b\le7/5\), together with their original representations. These two pairs and the pairs \(2:1\) and \(3:1\) are addressed in (ii).
\item
  Sections 6--7 and the first case of Section 10 establish a fixed-exponent height bound, for coprime \(A<31B\) with \(A\le1659\) in opposite parity or \(A\le2771\) when both exponents are odd. Using the independent seed projection with \(M_0=30240\) (common period \(60480\)) and four long certificates, we classify all four seed pairs. Therefore every remaining solution has \(7/5<a/b<31\).
\item
  The integral nonzero determinant with variable dimension \(D\) in Section~\ref{sec:5}, together with the Gram bound of Section~\ref{sec:4}, gives \(a<8192\). The prime argument first gives \(\log x>14\), after which (P1) gives \(g>.2928a-2\). The finite check of the first valuations of all 295,946 odd primes and the constants is performed at this stage, without assuming \(n>2^{60}\) or \(a\le2772\).
\item
  With \(a<8192\) and \(7/5<A/B<31\), the first index projection in Section~\ref{sec:11} uses \(7/5<A/B\le31\), including the two signs at the extra endpoint \((31,1)\), for a total of 27,823,346 signed records. Its final modulus is \(459492105307435200>2^{60}/3\); truncating the surviving classes at the actual \(m=n/3\) gives \(n>2^{60}\). Applying (i) again now yields \(a/b\le29/2\). At equality the three possible original pairs reduce to \((29,2)\), which is retained until the relevant certificate is applied. The second projection uses the domain \(A\le16383\), \(7/5<A/B\le15\), containing 105,680,004 signed records. After the sign tests of Subsection~\ref{sub:13.1}, the four resulting classes include every remaining solution.
\item
  Section~\ref{sec:12} establishes the second determinant bound. Its inputs are \(n>2^{60}\), \(A\le a\le8191\), and \(7/5<a/b\le15\). For every \(a\ge580\), (P2) for \(b\ge400\) and the direct comparison for \(b<400\) give \(g>.2928a\). The determinant requires \(g\ge580\), in which case Section~\ref{sec:12} obtains the large base and the admissible prime using the valuation estimates of Subsection~\ref{sub:5.1}. The table includes the smaller gaps. The integral-valued basis, real change of basis, divided differences, integrals and estimates yield \(a\le2772\) and the accompanying wide and narrow tail ranges. The strict elimination for \(2773\le a\le8191\) uses the recomputation with the finite-place gain set to zero. This step precedes (vi) and (vii).
\item
  Among coprime pairs in \(7/5<A/B\le29/2\), the union given by \(A<20\), or \(B<4\), or \(A\le43\) with both exponents odd, or \((A,B)=(24,17)\) has exactly 195 pairs. Each has an exclusion certificate. For two odd exponents these certificates include both signs at \(h=0\), as well as \(h=3\) and, for \((5,1)\), \(h=9\). In particular, \((29,2)\), \((24,17)\), and \((41,29)\) are among these pairs. This refines the ratio bounds and excludes original \(b\le3\). For the remaining odd-odd pairs with \(A\le2771\), \(B\ge3\), the positive sign in class I is excluded by a chain of 161 odd primes, using only the linear height bound in (ii). The subsequent use of two slots is thereby justified.
\item
  The wider of the two tables in Subsection~\ref{sub:12.12} contains the narrower one, including all multipliers. Its 361,083 keys lie in the domain of Subsection~\ref{sub:11.4} since \(20\le A\le2652\), \(B\ge4\), \(A-B\le779\), and \(7/5<A/B\le29/2\). For them, the three-slot reconstruction, masks, justified two-slot selections and common divisibility sieve through 397 are established in Section 11. Set \[D_0=2M\prod_{p\le397}p,\qquad M=1053360.\] For the surviving classes \(h=0,3\), we get \(D_0\mid N-h\) for the specified signed index \(N\). Neither zero lift gives a solution, hence \(n\ge D_0-3>2^{555}\).
\item
  Enumerate the original pairs satisfying the narrow table of (v), the numerical ranges of (i), and the entrance exclusions of (vi), testing all intermediate divisors. The subsequent 413 coprime exclusions comprise 100 mixed-parity pairs, 233 odd-odd pairs, and two further groups of 33 and 47 pairs. The final candidate counts are 347,515 coprime pairs and 549,961 original pairs. The earlier 195 and later 413 sets are disjoint. There are 611 distinct certificate keys: these two sets, the extra two seed pairs \(4:3\) and \(7:5\), and the redundant pair \(15:1\). The keys \(7:5\) and \(41:29\) each have two physical certificates, making 613 in total. At the endpoint \(7:5\) we use the seed certificate. Its second table gives only a supplementary test of the indicated slots, since the global projection assumes \(7B<5A\). Each remaining pair has \(B\ge7\) and hence \(b=qB\ge7\). This count does not require the stronger index bound of (vii), which is retained for the theorem.
\item
  The uniform height bound is now applied only to the domain from (v) and (viii). For mixed parity with \(A\le1659\), and for all remaining odd-odd pairs, use the fixed-exponent estimates of (ii); for the middle and high mixed-parity cases use the root-pair and local-cost estimates and the variable-multiplicity propagation in Sections 9--10. The last eight rows include the antisymmetric and symmetric 5-adic pivots. The directed-rounding computation of all branches gives \(k_0=210100000\). If \(k=\lceil\lg\lg(5w)\rceil<k_0\), then \(\lg(5w)\le2^{k_0-1}\), where \(\lg\) denotes \(\log_2\). Since \(A<2^{12}\), \[ a\log x=A\log w<2^{k_0+11}<H,\] \[n\le 2+(A\log w+\log(3/2))/\log\phi<3H,\] using \(\phi^3>4\). Also \(\log_2 x\le\log_2 w<H\), as required.
\end{enumerate}

For the passage from Proposition~\ref{main-theorem} to Theorem~\ref{thm:four}, write $G=A-B$. We apply the determinant of Section~\ref{sec:P} and then the slope and determinant tests of Sections~\ref{sec:Q1}--\ref{sec:Q3}. For even $G$ both exponents are odd, and we use the two estimates in Section~\ref{sec:O}. For odd $G$ the height argument of Sections~\ref{sec:H1}--\ref{sec:H5b} works with a single choice of the parameters for each pair. Section~\ref{sec:F} compares the resulting bounds with local restrictions. In particular, no congruence found by the last calculation is used to justify a height estimate.

The second external source, denoted by \texttt{AAC11}, is project 11 of \cite{aac}. Names of declarations there refer to the tree rooted at \path{src/P/} in the indicated version. The statements used concern particular constructions and inequalities. The application to the coordinates of a putative solution, the choices of scales, and the final comparison are part of the argument here.

\section{The spectral input and its elementary specializations}\label{sec:3}\label{the-spectral-input-and-its-elementary-specializations}

The external input used in the initial reduction is the following Lean proof term in OpenAI/math at the fixed public commit \texttt{d8a83e95f2784780115951f4e26343f0de305676}.

\begin{verbatim}
OAI.NumberTheory.Beal.Cyclic.global_of_spectral
  @OAI.NumberTheory.Beal.Spectral.inequality
  OAI.NumberTheory.Beal.Cyclic.localBridge
\end{verbatim}

Its type is \texttt{OAI.NumberTheory.Beal.Cyclic.Global\ OAI.NumberTheory.Beal.Cyclic.Shape.Local}. The specialization to \texttt{.hex} is stated below and includes both the active and light witnesses of \texttt{R2Check.Required}. The environment is Lean 4.34.1 with Mathlib revision \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}. The accompanying file \path{anc/R2Spectral.lean} specifies the interface and the local witnesses. In the namespace \texttt{R2Check}, \texttt{verified} instantiates \texttt{Required} with the given proof term. Its final commands print the declarations and the axioms used. This is a check of the spectral interface, not a formalization of the argument that follows. The check of this specialization alone is not a check of the square shape or the full inactive bound in Section~\ref{sec:Q1}; there we use the full displayed global term. The three axioms reported for the proof term are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection{Spectral inequality}\label{spectral-inequality}\label{sub:3.1}

Let \(K=\overline{\mathbb Q}\) be an algebraic closure of \(\mathbb Q\), and fix \(\omega\in K\) with \(\omega^2+\omega+1=0\). Let \(I\) be a nonempty finite index set and \(\mathcal R\subset K\setminus\{0,1,-1\}\) be finite such that every self-embedding \(\tau:K\to K\) satisfies \(\tau z,(\tau z)^{-1}\in\mathcal R\) for every \(z\in\mathcal R\). Let \(u_i,v_i\in K\) be algebraic units with \(u_i/v_i\in\mathcal R\). Suppose that \(Q>1\), \(\mathcal A\ge9\), and \(f\) is a finitely supported real-valued function on the primes. Suppose that for every \(i\) and every complex embedding, \[\log(|u_i|^{2/3}+|v_i|^{2/3})\le\mathcal A.\] For each prime \(p\) and each embedding \(K\to\overline{\mathbb Q_p}\), use the normalized valuation on the completion \(\mathbb C_p\) of \(\overline{\mathbb Q_p}\), so \(v(p)=1\), \(v(0)=+\infty\) and \(|z|_p=p^{-v(z)}\) for \(z\ne0\). We use the same letters for algebraic numbers and their images. An algebraic unit and its inverse both satisfy monic integral polynomials. Each has nonnegative valuation, since at a negative valuation the leading term would be the unique term of least valuation. Thus both valuations are zero. A jet is any map \(D:\overline{\mathbb Q_p}\to\mathbb C_p\) satisfying \[v(D(y+z)-Dy-Dz)\ge\min(v(y),v(z)),\qquad v(D(yz)-yDz-zDy)\ge v(y)+v(z).\] Put \(h_p=[p=3]\), \(B_p=h_p/2\), \(f_+=B_p,f_-=0\), \(\kappa_+=(3/4)^{1/8}\) and \(\kappa_-=12^{-1/8}\). For the quotient \(z=u_i/v_i\), the following witnesses permit the indicated value \(d_i\).
\begin{itemize}
\item If \(E\ge0\) and \(v(Dz)\ge-E\) for every jet, one may take \(d_i=-B_p-E\).
\item Suppose \(m>3h_p/2\), \(v(z-\epsilon)\ge m\), and \(v(D(z-\epsilon))\ge m-1\) for every jet, where \(\epsilon\in\{1,-1\}\). Write \(l=m-B_p-2f_\epsilon\). For any \(0\le d\le c\le l\) with \(d\le l-1\), one may take \[d_i=2f_\epsilon+\frac{2(\kappa_\epsilon\sqrt Q\sqrt{d(2c-d)}-c)}{Q-1}.\]
\item Under the same contact conditions on \(m,\epsilon\), one may also take \(d_i=2f_\epsilon+\min(0,l-1)\).
\end{itemize}
If, for every fixed prime and embedding, witnesses for all \(i\) can be chosen simultaneously so that \(\sum_i d_i\ge |I|f(p)\), then \[\sum_p f(p)\log p\le\mathcal A+\frac12\log3+\max\{0,\log(3|\mathcal R|/2)+2\log Q+2(Q\log Q/(Q-1)-\log(Q-1))-4.83\}.\tag{G}\] This is the specialization to unit coordinates and \texttt{cap=0}: for the hexagonal shape \(n=3,e=1\), the common valuation \((2/3)\min(v(u_i),v(v_i))\) is zero, and \(\mathrm{depth}=m-h_p+B_p-2f_\epsilon=l\). In the inactive case \(m=0\). The two values of \texttt{weightLog}, namely \(\log(4/3)/4\) and \(\log12/4\), yield \(\kappa_+\) and \(\kappa_-\) respectively. The original stability condition requires the conjugate or its inverse according as \(\tau\omega=\omega\) or not; the stronger stability condition above implies it. The quantifiers over all embeddings occur in \texttt{Cyclic.Global} itself.

\subsection{Jet estimates and constants}\label{jet-estimates-and-constants}\label{sub:3.2}

For \(z\ne0\), write \(L(z)\) for the least \(L\ge0\) satisfying \(v(Dz)\ge v(z)-L\) for every jet, with value \(+\infty\) if no finite bound exists. The least finite bound exists whenever the admissible bounds form a nonempty set, since each inequality is closed in \(L\). Applying the product inequality to \(0\cdot0\) and \(1\cdot1\) gives \(D0=0,v(D1)\ge0\). The additive inequality and \(1+(-1)=0\) show by induction that the derivative of every integer has nonnegative valuation. Induction in the product inequality yields \[v(D(z^j)-jz^{j-1}Dz)\ge jv(z)\quad (j\ge1).\] The initial case is immediate. For the inductive step, \(D(z^{j+1})\) differs from \(zD(z^j)+z^jDz\) by an error of valuation at least \((j+1)v(z)\). For a nonzero integer \(M=p^k M_0\) with \(p\nmid M_0\), the power estimate and \(v(Dp),v(DM_0)\ge0\) give \(v(DM)\ge\max(0,k-1)\). For a product the maximum of the two losses is a valid loss bound; the same holds for a quotient by applying the product inequality to the quotient times its denominator. If \(w^2=z\), the square estimate gives \(L(w)\le L(z)+[p=2]\). Multiplication by \(-1\) does not increase the loss. For a sum or difference in which cancellation may occur, we use only the estimate before cancellation, \[v(D(y\pm z))\ge\min(v(Dy),v(Dz),v(y),v(z)).\]

Fix \(Q=81/25\) and put \[T=\frac{(\kappa_++\kappa_-)\sqrt Q}{Q-1},\quad R_*=T-\frac2{Q-1},\quad R_j=T\sqrt{1-j^{-2}}-\frac2{Q-1}\ (j\ge1).\] Here \(j\) is real. The function \(R_j\) is increasing, and \(jR_j=jR_*-T(j-\sqrt{j^2-1})\), where the term in parentheses is \(1/(j+\sqrt{j^2-1})\) and decreases with \(j\). Exact arithmetic gives \(0.47134668<R_*<0.47135,T<1.365\), \(R_*+.268T<1\), \(.268T<R_*\), and \(1-1/(3R_*)>.2928\). With \(s_\pm=(\kappa_\pm\sqrt Q-1)/(Q-1)\), one also has \(1.5s_++0.5s_-+.268T<1\). The additional term on the right of (G) is less than 1.651 and 3 when \(|\mathcal R|\le4\) and \(|\mathcal R|\le8\), respectively. The programs \path{checks/spectral_checks.py} and \path{checks/spectral_recheck.py} verify the constants with rational enclosures. In the latter program eighth roots are enclosed by bisection on a grid of denominator \(10^{16}\), square roots by integer square roots, and logarithms for \(1\le t\le30\) by the lower bound \(2\sum_{j=0}^{159}z^{2j+1}/(2j+1)\), where \(z=(t-1)/(t+1)\) and the remainder is at most \(2z^{321}/(321(1-z^2))\). The logarithm bound follows by integrating \(2/(1-t^2)\) from \(0\) to \(z\), summing the first 160 geometric terms and bounding the remaining denominator below by \(1-z^2\). The two programs also check the finite exponent comparisons below.

\subsection{The Fibonacci radical and the lower ratio bound}\label{the-fibonacci-radical-and-the-lower-ratio-bound}\label{sub:3.3}

Put \(e=(-1)^n\), \(F=F_n\), \(H_F=\log F\), and choose \(\eta=1\) if \(e=1\), and \(\eta^2=-1\) otherwise. Set \(r=\eta\phi^n\). Thus \[r-r^{-1}=\eta\sqrt5F,\qquad (r-1)(r+1)=r\eta\sqrt5F.\tag{1}\] Choose \(\zeta^2=\phi\) and apply (G) to the two pairs \((\pm\eta\zeta^n,\zeta^{-n})\). Their coordinates are algebraic units: the minimal polynomial of \(\phi\) has unit leading and constant coefficients, and if \(u^m\) is a unit for \(m\ge1\), substituting \(T^m\) in monic integral polynomials for \(u^m,u^{-m}\) gives such polynomials for \(u,u^{-1}\). The set of quotients and their inverses, \(\{\pm r,\pm r^{-1}\}\), is stable under self-embeddings and inversion, since \(\phi\) is mapped to \(\phi\) or \(-\phi^{-1}\) and \(\eta\) to one of its two signs; (1) excludes the values \(\pm1\). The two pairs have the same Archimedean value under every complex embedding: \[\mathcal A=\log(\phi^{n/3}+\phi^{-n/3}).\] If \(H_F\ge29\), then \(F\le\phi^n\le\sqrt5 F+1\) gives \[9<\mathcal A\le H_F/3+\log5/6+.001;\] the error is at most \(1/(3F)+F^{-2/3}<.001\).

At any finite embedding, the jet error for \(\phi^2=\phi+1\) gives \(v((2\phi-1)D\phi)\ge0\). Since \(2\phi-1=\sqrt5\), this gives \(L(\phi)\le[p=5]/2\). Also \(L(\eta)\le[p=2]\), and it is zero for even \(n\). Direct application to \(\sqrt5=2\phi-1\) gives \(v(D\sqrt5)\ge-[p=5]/2\), so \(L(\sqrt5)\le1\). Thus \(L(r)\le E_p=[p=2]+[p=5]/2\), and the right-hand product in (1) has loss at most 1. Set \(k=v(F)\).

If \(k\le1\), the inactive witness permits \(-B_p-E_p\). Suppose that \(k\ge2\) and \(p\) is odd. The two factors \(r\pm1\) differ by 2. The factor of higher valuation has valuation \(k+[p=5]/2\), and the other has valuation zero and loss at most \([p=5]/2\). The quotient estimate therefore bounds the loss of the former by 1. Multiplication by \(-1\) preserves the loss, so the two opposite quotients admit opposite contact signs. If \(p\ne3\), put \(m=c=k,d=k-1\); the mean gain is \(kR_k\ge(k-1)R_*\), since \(k-\sqrt{k^2-1}\le2-\sqrt3<.268\). It is also at least \(kR_b\) when \(k\ge b\ge4\). If \(p=3\), take \(m=k\). The positive and negative depths are \(k-1.5\) and \(k-.5\), respectively. For \(k=2,3\) the third witness gives average gains \(1/4,1/2\), both greater than \((k-1)R_*-.5\). For \(k\ge4\), taking \(c=l,d=l-1\) for each gives an average of at least \(kR_*+.5-1.5s_+-.5s_--.268T>kR_*-.5\). Both required mean lower bounds follow.

If \(p=2\) and \(k\ge2\), the Fibonacci sequence modulo 4, \(0,1,1,2,3,1\), returns to its initial pair, so \(n\) is even, \(\eta=1\), and \(v(Dr)\ge0\). For \(k=2\) the inactive gain 0 suffices. For \(k\ge3\), the two factors differ by 2 and their valuations sum to \(k\), so their valuations are 1 and \(k-1\). The former has loss at most 1, since its derivative has nonnegative valuation. The quotient estimate then gives loss at most 1 for the latter. Use the opposite signs for the two quotients and put \(m=c=k-1,d=k-2\). Their average is at least \((k-1)R_*-.268T>kR_*-1\). In particular, the mean exceeds \(kR_b-1\) when \(k\ge b\ge4\).

Consequently the finitely supported function \(R_*\max(k-1,0)-B_p-E_p\) is admissible. If \(F_n=x^a+s x^b\), where \(s=\pm1\), \(x\ge2\) and \(a>b\ge1\) are integers, then \(v_p(F)=b v_p(x)\) for \(p\mid x\), since the other factor is congruent to \(s\bmod p\). When \(b\ge4\), one may instead take \(f(p)=R_b b v_p(x)-B_p-E_p\). Since \(\sum_p\max(v_p(F)-1,0)\log p=\log F-\log\operatorname{rad}(F)\), the first choice gives \(R_*(\log F-\log\operatorname{rad}(F))\le H_F/3+3.97\). We have \(3.97/R_*<9\). Applying (G) separately to these two functions, with net constant at most \((\log5)/6+.001+1.651+\log2+(\log3+\log5)/2<3.97\), yields \[\log\operatorname{rad}(F_n)\ge .2928\log F_n-9,\tag{P1}\] \[R_b b\log x\le \log F_n/3+3.97\quad (b\ge4,H_F\ge29).\tag{P2}\] If \(H_F<29\) then the right-hand side of (P1) is negative, so (P1) holds whenever \(F>0\). Since \(F\le1.5x^a\), (P2) gives \((R_bb/a-1/3)h<4.11\), where \(h=a\log x\). If \(n\ge5000\), then \(h\ge (n-2)\log\phi-\log(3/2)>2400\). Indeed, \(\phi>1.618\) and \(z=309/1309\) give \(\log\phi>\log(1.618)=\int_0^z2\,dt/(1-t^2)>2(z+z^3/3+z^5/5)>.481\), and \(\log(3/2)<1/2\). If \(a/b\le7/5,b\ge21\), this contradicts \((5R_{21}/7-1/3)2400>4.11\). If \(a/b\le7/5\) and \(4\le b\le20\), then \(a\le28\), so \(x>1000\) and \(\log F-h\le1/x<.001\); the net bound may thus be reduced to 3.98. Enumerating the candidates with \(b\le20\) and \(a>b,a/b\le7/5\), directly for \(b\le3\) and otherwise using \((R_bb/a-1/3)2400\le3.98\), the strict rational comparisons leave only \((4,3),(7,5),(14,10),(21,15)\). In particular \(3.98<2400(8R_8/11-1/3)<4.11\), so the sharper estimate eliminates \((11,8)\).

If it has been established independently that \(n>2^{60}\), then \(h>2^{58}\). Inequality (P2) and \(157R_{274}/222-1/3>5/2^{58}\) exclude \(b\ge274\) with \(a/b\le222/157\). Enumerating \(1\le b\le273\) with \(7/5<a/b<222/157\), checking \(b<4\) directly and requiring \(2^{58}(R_b b/a-1/3)<5\) for \(b\ge4\), leaves only \((24,17),(41,29),(82,58),(123,87)\). These exceptions require the fixed-exponent certificates below. Furthermore, for \(b\ge400\), the inequality \(.7072R_{400}-1/3>2.9\cdot10^{-8}\) and (P2) give \(b<.7072a\). The same conclusion holds for \(b<400,a\ge580\) because \(399/580<.7072\). These refinements are used only after the independent lower bound for \(n\) has been obtained.

\subsection{Four quotients and the upper ratio bound}\label{four-quotients-and-the-upper-ratio-bound}\label{sub:3.4}

Let \(\nu=a/b>14\), \(X=x^a,Y=x^b,h=\log X,y=\log Y\), and suppose \(h\ge2400\). The integral inequalities \(a\ge15,a-b\ge14\) imply \(X\ge2^{14}Y\). Retaining \(r,\eta,e\), set \(D_{\eta}=\eta\sqrt5,\Theta=5Y^2+4e>0\), and \[ z_\sigma=s\eta(\sqrt5Y+\sigma\sqrt\Theta)/2,\quad W_\sigma=r-z_\sigma,\qquad \sigma=\pm1.\] Initially take the positive real square roots. Each \(z_\sigma\) satisfies \(z^2-sD_{\eta}Yz-1=0\), and therefore \((z^2-1)^2=5eY^2z^2\). The resulting integral quartic is monic with constant term 1, so \(z_\sigma\) is an algebraic unit. Expanding with (1) gives \[W_+W_-=D_{\eta}rX\ne0,\quad z_+-z_-=s\eta\sqrt\Theta.\tag{2}\] Choose \(\gamma_\sigma^4=r/z_\sigma\). In (G) use the four pairs \((\epsilon\beta_\sigma\gamma_\sigma,\beta_\sigma/\gamma_\sigma)\), \(\epsilon=\pm1\), where the units \(\beta_\sigma\) are chosen below. The quotients are \(\epsilon\gamma_\sigma^2\) and, together with their inverses, form a set of at most eight elements. A quotient equal to \(\pm1\) would imply \(r=z_\sigma\) on squaring, contrary to (2). A self-embedding sends \(r\) to \(\xi r\) or \(\xi/r\), where \(\xi=\pm1\). The identity \(r-r^{-1}=D_{\eta}F\) then sends \(D_{\eta}\) to \(\xi D_{\eta}\) or \(-\xi D_{\eta}\), respectively. The root set is transformed into \(\{\xi z_+,\xi z_-\}\) or \(\{\xi/z_+,\xi/z_-\}\), respectively. Taking square roots, the four quotients and their inverses remain stable.

Put \(U_{\infty}=n\log\phi,V=\log((\sqrt5Y+\sqrt\Theta)/2)\). From \(\sqrt5(X-Y)-1\le\phi^n\le\sqrt5(X+Y)+1\), \(Y\ge2\) and \(X\ge2^{14}Y\), we have \(X\le\phi^n\le4X\) and \(1<\exp(V)\le3Y\), so \(U_{\infty}>V\). A complex embedding multiplies \(\sqrt5\) and \(\sqrt\Theta\) by signs \(\chi,\rho\in\{\pm1\}\), respectively. The identity \((\sqrt5Y+\sqrt\Theta)(\sqrt5Y-\sqrt\Theta)/4=-e\) gives \[\log|r|=\chi U_{\infty},\quad \log|z_\sigma|=\chi\sigma\rho V,\quad |\log|\gamma_\sigma||=(U_{\infty}-\sigma\rho V)/4.\] The two signs need not vary independently. If \(\Theta\) is not a square, an integral Pell unit \(\lambda>1\) can be constructed as follows. Place the fractional parts of \(0,\sqrt\Theta,\dots,N\sqrt\Theta\) in \(N\) equal half-open intervals to obtain \(1\le d\le N\), \(m\in\mathbb Z\) with \(|m-d\sqrt\Theta|<1/N\). There are infinitely many distinct approximating pairs, since a finite set of pairs has a positive minimum error. We may take \(m>0\), hence obtain infinitely many distinct positive numbers \(m+d\sqrt\Theta\). Their nonzero integral norms have absolute value less than \(2\sqrt\Theta+1\). Choose two pairs with the same norm \(t\) and respective coordinates congruent modulo \(|t|\). Divide the larger positive number by the smaller. Multiplying the numerator by the conjugate of the denominator and dividing by \(t\), the two coefficients before division are congruent to \(t,0\) modulo \(|t|\). Thus the quotient is integral, of norm one and greater than 1. Denote it by \(\lambda\). Choose a rational \(c\) with \(|4c\log\lambda-V|<1\), and set \(\beta_\sigma=\lambda^{\sigma c}\), taking the initial positive value. It is a unit, and under the complex embeddings \(\log|\beta_\sigma|=\sigma\rho c\log\lambda\). Hence the Archimedean term is bounded by \[\log(|\beta\gamma|^{2/3}+|\beta/\gamma|^{2/3})\le\log2+[U_{\infty}+\sigma\rho(4c\log\lambda-V)]/6\le h/6+2.\] If \(\Theta\) is a square, take \(\beta=1\) instead, obtaining the bound \((h+y)/6+2\). Both upper bounds are at least 9.

Fix any prime and embedding, and set \(k=v(X),\delta=v(\Theta)/2\). Let \(E=\delta\) in the nonsquare case and \(E=0\) in the square case; \(\delta\) always denotes the actual valuation. Since \(Y\) is integral, the derivative bounds already established for \(\eta,\sqrt5\) give \(v(D(D_{\eta}Y))\ge-[p=2]-[p=5]/2\). Applying the two jet error inequalities to the quadratic equation for \(z\), with integral inputs, yields \(v((2z_\sigma-sD_{\eta}Y)Dz_\sigma)\ge-[p=2]-[p=5]/2\). The parenthesized factor has square \(e\Theta\), so \(v(Dz_\sigma),v(DW_\sigma)\ge-\delta-[p=2]-[p=5]/2\). If \(\Theta\) is a square and \(p\) is odd, the integral square root in the formula for \(z_\sigma\) gives the stronger lower bound \(-[p=5]/2\). When \(k=0\) and \(p=2\), \(Y\) is odd and \(\delta=0\). For \(k=0\), it follows from \(u_\sigma^2=r/z_\sigma\), where \(u_\sigma=\gamma_\sigma^2\), that the losses of the four quotients are at most \(E+2[p=2]+[p=5]/2\), so inactive witnesses are admissible.

Suppose now \(k>0\), so \(k\ge a\ge15\). For odd primes, \(\delta=0\). At 2, if \(4\mid Y\) then \(v_2(\Theta)=2\), so \(\delta=1\); if \(v_2(Y)=1\) then \(v_2(F)=1\), the period modulo 4 gives odd \(n\), and \(5(Y/2)^2-1\equiv4\pmod8\), so \(\delta=2\). For this embedding relabel the triples \((W_\sigma,z_\sigma,\gamma_\sigma)\) as \((W_i,z_i,\gamma_i)\), \(i=1,2\), in order of decreasing \(v(W_i)\). By (2), their valuations sum to \(k+[p=5]/2>2\delta\) and their difference has valuation \(\delta\), so \(v(W_2)=\delta\). Writing \(u=\gamma_1^2\), we have \[ (u-1)(u+1)=W_1/z_1.\tag{3}\]
\begin{itemize}
\item For odd \(p\), \(W_2\) is a unit of loss at most \([p=5]/2\). By (2), \(W_1\) has loss at most 1. The square-root estimate gives \(L(u)\le[p=5]/2\), so the factor of lower valuation in (3) has valuation zero and loss at most \([p=5]/2\). The higher factor has valuation \(k+[p=5]/2\) and, by the quotient estimate, loss at most 1. Choose opposite signs for \(u,-u\) and set \(m=k,c=C=k-1.5[p=3],d=C-1\). For the other root use two inactive witnesses, each losing at most \([p=3]/2+[p=5]/2\).
\item For \(p=2\), \(L(W_2)\le2\delta+1\le5\), and by (2) the same bound holds for \(W_1\). Also \(L(u)\le\delta+2\le4\). The two factors in (3) have valuations summing to \(k-\delta>2\) and differ by 2. The lower one has valuation 1 and, by the derivative bound before cancellation, loss at most 5. The higher one has valuation \(k-\delta-1\), loss at most 5, and derivative valuation at least \(k-8\). Choose \(\epsilon\) so that \(u-\epsilon\) is the higher factor. The respective contact signs \(\epsilon,-\epsilon\) for \(u,-u\) admit \(m=c=C=k-7,d=C-1\). The two inactive quotients of the other root give at least \(-4\) each.
\end{itemize}

The average of the two active terms, disregarding the nonnegative addition at \(p=3\), is at least \(CR_C\). If \(C=k\) this is at least \(kR_a\). If \(C<k\), then \(C\ge8\) and \(C-\sqrt{C^2-1}<.063\), giving \(CR_C\ge kR_a-(k-C)R_*-.063T\). Incorporating the two inactive terms, the deductions from \(kR_a/2\) in the four-quotient mean are at most \((7R_*+.063T+4)/2<4\), \((1.5R_*+.063T+.5)/2<1\) and \(1/4\) at 2, 3 and 5, respectively. There is no deduction elsewhere. Thus for all primes and embeddings the finitely supported function \[f(p)=kR_a/2-E-10([p=2]+[p=3]+[p=5])\] is admissible. In the nonsquare case \(\sum E\log p=\log\Theta/2\le y+\log6/2<y+1\); in the square case this sum is zero, while the Archimedean term is larger by \(y/6\). Hence (G) yields \[ (R_a/2-1/6-1/\nu)h<6+10\log30<50.\tag{H}\]

\subsection{Ratio endpoints and the order of the reductions}\label{ratio-endpoints-and-the-order-of-the-reductions}\label{sub:3.5}

Inequality (H) holds for all \(\nu>14,h\ge2400\) without a lower bound for \(b\), additional congruences on \(n\), a prime sieve, or conditions on the factors of \(x\). If \(\nu\ge31\), then \(a\ge31\) and the coefficient is at least \(R_{31}/2-1/6-1/31>.03639\). Thus the left-hand side exceeds 87.3, a contradiction. Every solution with \(n\ge5000\) must therefore satisfy \(a/b<31\). This bound precedes the large-exponent vanishing determinants in the argument.

If \(n>2^{18}\) and \(\nu\ge15\), then \(a\ge15\) and the coefficient is at least \(R_{15}/2-1/6-1/15>1/2000\), giving \(h\le100000\). This contradicts \(h>100000\), which follows from \(n>2^{18}\). Once \(n>2^{60}\) has been established independently, so that \(h>2^{58}\), a stronger restriction follows. If \(\nu\ge29/2,b\ge8\), take \(a\ge116\) and use \((R_{116}/2-1/6-2/29)>10^{-5}\) to obtain a contradiction. If \(1\le b\le7\) and \(\nu>29/2\) strictly, set \(a_0=\lfloor29b/2\rfloor+1\). By monotonicity and direct verification of the seven possible values of \(b\), \(R_{a_0}/2-1/6-b/a_0>10^{-5}\), again a contradiction. Equality requires integral \(a=29b/2\), so only \(b=2,4,6\) remain, giving \((29,2),(58,4),(87,6)\). All three reduce to \((29,2)\) and are covered by the fixed-exponent certificate for that reduced pair, which is verified separately. The preliminary exponent bound, initial sieve and fixed-exponent certificates are therefore applied successively; the stronger sieved lower bound for \(n\) is used only in the later ratio refinements.

\section{A basic Gram determinant bound}\label{sec:4}\label{a-basic-gram-determinant-bound}

For strictly increasing real sequences \(x_1<\cdots <x_m\) and \(t_1<\cdots <t_m\), let \(\Delta(x)=\prod_{i<j}(x_j-x_i)\) and similarly for \(t\). The determinant \(\det(x_i^{j-1})_{1\le i,j\le m}\) equals \(\Delta(x)\), since it vanishes whenever two variables coincide, has the same degree, and the coefficient of \(\prod_i x_i^{i-1}\) is 1 in each. We claim that \[\left|\det(e^{x_i t_j})\right|\le \frac{\Delta(x)\Delta(t)}{\prod_{k=0}^{m-1}k!}\,e^{\sum_i x_i t_i}.\] For \(m=1\) there is equality. Factor \(e^{x_it_m}\) from row \(i\), so that the last column consists of ones. Subtract consecutive rows simultaneously (equivalently, work in descending order to avoid reusing a modified row), and expand along the last column. The rows of the resulting \((m-1)\times(m-1)\) determinant consist of the differences of \(e^{u(t_j-t_m)}\) at \(u=x_i\) and \(u=x_{i+1}\). Integrating these differences and using multilinearity gives the upper bound \[e^{t_m\sum_i x_i}\prod_{j<m}(t_m-t_j)\int_{x_1}^{x_2}\cdots\int_{x_{m-1}}^{x_m} \left|\det(e^{u_i(t_j-t_m)})\right|\,d\mathbf u.\] Apply induction to the inner determinant. As \(t_j-t_m<0\) and \(u_i\ge x_i\), its exponential factor is at most \(e^{\sum_{i<m}x_i(t_i-t_m)}\). For the remaining factor, \[\int_{x_1}^{x_2}\cdots\int_{x_{m-1}}^{x_m}\Delta(u)\,d\mathbf u=\frac{\Delta(x)}{(m-1)!}.\] Indeed, express the Vandermonde as the monomial determinant with leading coefficients 1 and integrate row by row. Index the monomial columns by \(j=0,\ldots,m-2\). The integrals have entries \((x_{i+1}^{j+1}-x_i^{j+1})/(j+1)\). Subtract adjacent rows in the \(m\)-dimensional Vandermonde determinant and expand its constant column; these differences reproduce the numerator, and the product of column denominators is \((m-1)!\). This proves the claimed bound by induction; coincidences follow by continuity.

Taking \(x=y\) and \(t=\xi y\) with \(\xi>0\) gives \[0\le \det(e^{\xi y_i y_j})\le\Delta(y)^2\prod_{k=0}^{m-1}\frac{\xi^k}{k!}\,e^{\xi\sum_i y_i^2},\] by expanding the exponential into the scalar products of the vectors \(((\sqrt{\xi} y_i)^k/\sqrt{k!})_{k\ge0}\). For \(d,J>0\), first truncate the vectors \[p_d(y)=\big((dJ)^{k/2}y^k/\sqrt{k!}\big)_{k\ge0}\] to a common finite dimension and form the corresponding vectors for the principal row integrals. Multilinear expansion of the determinant eliminates repeated coordinates, pairing each row minor with the column minor indexed by the same coordinate set. Applying the same expansion to a matrix and its conjugate transpose gives the sum of the squared absolute values of its minors as its Gram determinant. For the two lists of minors \(a_I,b_I\), expansion of \(\sum_{I<J}|a_I\overline{b_J}-a_J\overline{b_I}|^2\ge0\) yields \(|\sum_I a_I b_I|^2\le\sum_I|a_I|^2\sum_I|b_I|^2\). Successive orthogonal elimination on the row side bounds its Gram volume by the product of row norms. The exponential series converge uniformly on the fixed integration circles, so the bound persists on passing to the limit. This is the basic Gram estimate used for the variable-\(D\) argument of Section~\ref{sec:5}; the stronger Gram estimates and the rotation integral for the second determinant are developed in Section 12.

\section{Preliminary bound on the original exponents}\label{sec:5}\label{preliminary-bound-on-the-original-exponents}

\subsection{Prime entry point}\label{prime-entry-point}\label{sub:5.1}

Suppose a solution with \(n\ge5000\) has \(a\ge8192\). Write \(\ell=\log x,u_x=\log_2 x,\alpha=\log\phi,\kappa=\log\sqrt5,g=a-b\). From \(x^a/2\le F_n\le3x^a/2\), \(\phi^{n-2}\le F_n\le\phi^{n-1}\) and \(\phi^3>4\), we obtain \(n\le5a u_x\). The ratio bound in Section~\ref{sec:3} gives \(b>a/31\). Here \(\log\) denotes the natural logarithm.

Consecutive Fibonacci numbers are coprime since subtracting the smaller reduces the pair to the preceding one and \(F_1=1\). Suppose \(p\) is odd and \(p\mid F_d\). Expanding \(U^{dm}\) using \(U^d=F_dU+F_{d-1}I\), the first off-diagonal term is \(mF_dF_{d-1}^{m-1}\), of valuation \(v_p(F_d)+v_p(m)\). Each remaining term of index \(i\ge2\) has valuation at least \(iv_p(F_d)+v_p(m)-v_p(i)\), by \(i\binom mi=m\binom{m-1}{i-1}\). This exceeds the first valuation since \(v_p(i)\le\log_3 i<i-1\) for \(i\ge2\). Thus \(v_p(F_{dm})=v_p(F_d)+v_p(m)\). The same proof applies for \(p=2\) when \(v_2(F_d)\ge2\); the period 6 modulo 4 and \(F_6=8\) give \(v_2(F_n)=1\) for odd \(n\) with \(3\mid n\), and \(v_2(F_n)=2+v_2(n)\) for even \(n\) with \(6\mid n\). The same matrix expansion gives \(F_n\mid F_{nm}\) independently of \(p\).

For an odd prime \(p\ne5\), in \(\mathbf F_p[z]/(z^2-5)\) the element \(z\) is invertible and \(z^p=\pm z\) (since \(z^{p-1}=5^{(p-1)/2}\) has square 1 by multiplying the permutation \(z_0\mapsto5z_0\) of the nonzero residues). The \(p\)th powers of the two roots \((1\pm z)/2\) either fix both roots or interchange them. Their product is \(-1\), so taking \(d=p-1\) or \(p+1\) gives equal \(d\)th powers. Their difference \(z\) is invertible; the recurrence or characteristic equation gives \(p\mid F_d\). For \(p=5\) take \(d=5\). For all 295946 odd primes \(p<2^{22}\), \path{checks/entrance.py} computes \(\phi^p\) using multiplication \((r,s)(v,w)=(rv+sw,rw+sv+sw)\) in \(\mathbb Z[\phi]/p^2\). Among indices \(p-1,p,p+1\), the \(F_d\) chosen by the preceding rule is divisible by precisely one power of \(p\). The coordinates of \(\phi^p\) are \((F_{p-1},F_p)\), by \(\phi^2=1+\phi\). We test these coordinates and their sum modulo \(p^2\). Exactly \(147880,1,148065\) primes give divisibility at \(p-1,p,p+1\), respectively. The sieve of Eratosthenes removes only multiples of each prime starting at its square, so it is exhaustive. For any odd prime, regardless of size, let \(r\) be the least positive index with \(p\mid F_r\). The condition \(p\mid F_j\) is equivalent to \(U^j\) being scalar modulo \(p\). Since these scalar powers form a subgroup of the integer powers of the invertible matrix \(U\), division by \(r\) with remainder gives \(p\mid F_j\) exactly when \(r\mid j\). In particular \(r\mid d\) and \(F_r\mid F_d\), so for \(p\mid F_n\) we have \[v_p(F_n)=v_p(F_r)+v_p(n/r)\le v_p(F_d)+v_p(n).\] For odd \(p<2^{22}\) the computation gives \(v_p(F_d)=v_p(F_r)=1\). At \(p=2\) the bound is \(2+v_2(n)\). If \(x\) has only prime factors \(\le2^{22}\), then \(bv_p(x)-1\le v_p(n)+\mathbf{1}_{p=2}\) for each \(p\mid x\), so \(x^b/\operatorname{rad}(x)\mid 2n\). Hence \(x^{b-1}\le x^b/\operatorname{rad}(x)\le2n\le10au_x\), whereas \(2^{(a/31-1)u_x}>10au_x\). The latter inequality holds at \(a=8192,u_x=1\), and the difference after taking logarithms increases in both variables, a contradiction. Thus \(x\) has a prime factor \(p>2^{22}\) and \(\ell>14\).

By P1 and \(\operatorname{rad}F_n\le\operatorname{rad}(x)|x^g+s|\le1.5x^{g+1}\), we have \[
g\ge .2928a-1-(9+\log(3/2)+.2928\log2)/\ell>.2928a-2.
\] If every prime factor of \(x\) divides \(5a\), then \(a>2^{22}\). For each odd prime above, \(F_d<2^{p+1}\). Using lifting and the formula at 2, taking binary logarithms and summing yields \[
au_x/31<bu_x\le\sum_{p\mid5a}(p+1)+\log_2n\le2(a+5)+\log_2(5au_x).
\] The sum of \(p+1\) is bounded by \(2(a+5)\): the sum of distinct primes is at most their product, the sum over \(p\mid a\) is at most \(a\), the extra prime 5 contributes at most 5, and the number of terms does not exceed the same sum. The inequality \(\log_2(5au_x)<au_x/1000\) for \(a\ge2^{22},u_x\ge1\) follows by checking the lower corner and derivatives. Hence \(u_x<66\) and \(n<330a\). The aforementioned \(p>2^{22}\) divides \(a\). Since \(\phi<1.62\) and \(\phi^{10}=55\phi+34<128\), we have \(F_d\le\phi^p<2^{.7p}\), giving \[
b\le .7p/\log_2p+\log_2n<.7a/22+\log_2(330a)<a/31.
\] After division by \(a\), the second term of the last expression decreases and the final inequality already holds at \(a=2^{22}\), a contradiction. Therefore there exists a prime \(p\mid x\) with \(p\nmid5a\). This condition is used only for nonvanishing below.

\subsection{Nonzero algebraic-integer determinant}\label{nonzero-algebraic-integer-determinant}\label{sub:5.2}

Write \(\operatorname{nint}(t)\) for a nearest integer to \(t\) (either in case of a tie), and \(\lg=\log_2\). Let \(D\) be the least odd integer not smaller than \(3\log a-4\), let \(m_0=(D-1)/2\), \(\mu=3/2\), \(c=.042,S=.98\), \(L=\lceil\mu D\ell\rceil\), \(J=DL\), \(N=DL(L+1)/2\), and \(h=cJ\). We have \(D\ge25\), \(L\ge21D\ge525\), and \(D<3\log a-2\); for \(a\ge8192\), we have \(4D^2<a\) and \(g\ell>2.54J\). The latter two inequalities follow by checking \(a=8192\), dividing by \(a\), and using the decrease of \((3\log a-2)^j/a\) on this range (\(j=1,2\)). Binet's formula gives \(\Theta=n\alpha-\kappa-a\ell\) with \(|\Theta|\le4e^{-g\ell}\), since \(e^\Theta-1=sx^{-g}+(-1)^n\phi^{-n}/(\sqrt5 x^a)\) has absolute value at most \(2e^{-g\ell}<1/2\), and \(|\log(1+z)|\le2|z|\) for real \(|z|\le1/2\) by integration.

Index columns by \(0\le j<D,0\le r<L,0\le i<L-r\). Set \[
\tilde j=j-m_0,\quad d=(-1)^{r+1}\lceil r/2\rceil,\quad w=i-\lfloor(L-r)/2\rfloor,\quad w_c=i-(L-r-1)/2,
\] \[
K_j=\operatorname{nint}(-\tilde j\ell/(2\kappa)),\quad \tau_j=\operatorname{nint}((j\ell+\kappa K_j)/\alpha),
\] \[
m=-3d-2w-\tau_j,\quad k=2d+w+K_j,\quad \beta=\phi^m(\sqrt5)^kx^j,\quad U_1=am+nj,V_1=ak-j.
\] Index rows by \(-m_0\le l\le m_0\), \(u,v\ge0\), \(u+v<L\), and take the original row weights \[
\mathcal D=\det[\binom{m+nk}u\binom{V_1}v\beta^l].
\] Generalized binomial coefficients with integer arguments remain integers; the negative case follows from \(\binom{-m}{j}=(-1)^j\binom{m+j-1}j\).

Fix \(p\mid x\) with \(p\nmid5a\). Write \(\mathbb Z_{(p)}\) for the rational numbers with denominator prime to \(p\) in lowest terms. In \(\mathbb Z_{(p)}[\phi]\) the elements \(\phi,\sqrt5\) have inverses \(\phi-1,\sqrt5/5\). Replace only \(x^{jl}\) in \(\beta^l\) by a formal variable power, obtaining a finite Laurent polynomial. A minimum-degree permutation must pair every \(l\)-block with the \(j=m_0-l\) block; if two pairs were simultaneously strictly increasing, swapping them would strictly decrease the degree. Factor \(\phi^{ml}(\sqrt5)^{kl}\) from the columns of each block, leaving a bivariate binomial evaluation matrix of degree \(<L\). The affine map from \((d,w)\) to \((m+nk,V_1)\) has linear part \(\bigl(\begin{smallmatrix}-3+2n&-2+n\\2a&a\end{smallmatrix}\bigr)\), of determinant \(a\). The determinant induced by a linear substitution on monomials of exact degree \(s\) is the original two-dimensional determinant to the power \(s(s+1)/2\): for a diagonal matrix this follows by summing the monomial exponents, for a shear by unit triangularity, and for a swap by the sign of reversal. Every invertible two-dimensional matrix decomposes into these operations by elimination; lower-degree terms do not change the block-triangular determinant. The leading factorials of the two binomial bases cancel. Write \(d_t=(-1)^{t+1}\lceil t/2\rceil\). In the original \((d,w)\) evaluation matrix, replace \(\binom dr\) by \(\prod_{0\le t<r}(d-d_t)/r!\); the unchanged leading coefficients give a unit triangular change. Every prefix of \(d_t\) is a reordering of consecutive integers and each new point is an endpoint; hence this factor equals \(\pm1\) at \(d_r\) and 0 at all earlier \(d_t\). Partitioning by \(r\), the remaining diagonal block is the binomial basis evaluated at \(L-r\) consecutive integers \(w\), with determinant 1 (adjacent differences lower degree by one, giving induction). Thus the lowest Laurent coefficient is a unit times \(\pm a^{D\sum_{s=0}^{L-1}s(s+1)/2}\), a unit in \(\mathbb Z_{(p)}[\phi]\) because \(p\nmid5a\). All other coefficients also lie in this ring. Factoring out the least power and substituting \(x\), all other powers vanish in the quotient ring modulo \(p\), whereas the leading coefficient remains a unit. Therefore \(\mathcal D\ne0\). The quotient ring modulo \(p\) need not be a field: a unit is sufficient.

Let \(K_*,J_*\) be the maxima of \(-\sum kl,-\sum jl\) over all permutations, respectively, both nonnegative (their averages are zero). Then \(Y=(\sqrt5)^{K_*}x^{J_*}\mathcal D\) is a nonzero algebraic integer: each term has cleared denominators and \(\phi^{\pm1}\) is integral. Write a star for quadratic conjugation. Writing \(Y=r+s_0\phi\) with \(r,s_0\in\mathbb Z\), its nonzero norm \(r^2+rs_0-s_0^2\) has absolute value at least one. This gives \[
0\le\log|\mathcal D|+\log|\mathcal D^*|+2\kappa K_*+2\ell J_* .\tag{D1}
\]

\subsection{Row weights at both real places and denominator costs}\label{row-weights-at-both-real-places-and-denominator-costs}\label{sub:5.3}

Put \(z_l=2l/D,\omega=\log\beta,\omega'=(\alpha U_1+\kappa V_1)/a=\omega+j\Theta/a,\lambda=\omega/(2cL),y=\omega'/(2cL),\sigma=(V_1/a-3\omega')/(SL)\). Let \(e_j=j\ell+\kappa K_j-\alpha\tau_j\), so \(|e_j|\le\alpha/2\). Write \(a_1=2\kappa-3\alpha\in(0,.166)\), \(b_1=2\alpha-\kappa\in(0,.158)\). Then \(\omega=a_1d-b_1w+e_j\), and rounding directly gives \(|d|+|w|\le(L+1)/2\) and \(|w-w_c|\le1/2\). Hence \(|\omega|,|\omega'|\le.166(L+1)/2+.242<2cL\). Also \[
V_1/a-3\omega'=(2-3a_1)d+(1+3b_1)w+K_j-j/a-3e_j-3j\Theta/a,
\] whose absolute value is less than \(1.503(L+1)/2+L/(6\kappa)+1.3<SL\). Indeed \(|K_j|\le D\ell/(4\kappa)+.5\le L/(6\kappa)+.5\); from \(g\ell>2.54J\ge2.54\cdot25\cdot525>33337\) we have \(|\Theta|\le4e^{-g\ell}<.01\); also \(j/a<D/a<1/100\), so \(|j\Theta/a|<.0001\). Thus \(|e_j|+|j\Theta/a|\le\alpha/2+.0001<.242\), while \(|w-w_c|\le1/2\) gives \(b_1/2+\alpha/2+.0001<.321\). The residual nonlinear allowance is \(.5+1/100+3\alpha/2+3\cdot.0001<1.3\). Here \(.4812<\alpha<.48122\) and \(.80471<\kappa<.80473\), as verified by the logarithm bounds in \path{checks/takeover_entry_constants.py}. All three real coordinates therefore lie in \([-1,1]\). Also \(h|\lambda-y|\le2D^2e^{-g\ell}/a<e^{-g\ell}/2\).

The Chebyshev polynomials \(T_0=1,T_1=X,T_{r+1}=2XT_r-T_{r-1}\) satisfy \(|T_r|\le1\) on \([-1,1]\) by cosine addition, and have leading coefficient at least \(2^{r-1}\). At the principal and conjugate places respectively replace the old row weights by \(y^uT_v(\sigma)\) and \(T_u(y)T_v(\sigma)\). These are separate real changes of basis, without asserting that the new matrices are conjugate. Since \(m+nk=(U_1+nV_1)/a\), the Jacobian from \((U_1,V_1)\) to the old two coordinates is \(1/a\), and to \((y,\sigma)\) it is \(\alpha/(2cSa^2L^2)\). Applying the homogeneous-block formula from the preceding section to the two changes of basis, the total restoration cost is at most \[
\prod_{l,u,v}(2cSaL^2/\alpha)^{u+v}2^{3-u-2v}/(u!v!)^2.\tag{D2}
\] The new conjugate weights have absolute value at most 1. Their exponential factor is \(\log|\beta^*|=2\kappa k+2j\ell-\omega\), so the conjugate expansion has at most \(N!\) permutation terms and this additional cost.

Average uniformly over all columns, and set \(T=(L+1)(L+2)/(24L^2)\). Since \(j\) is independent and \(w_c\) has mean zero for fixed \(r\), the pairwise covariances among \(d,w_c,\tilde j\) vanish. The weight of \(r\) is \(2(L-r)/(L(L+1))\); the sums of squares and cubes (or termwise telescoping) give \(E d^2\le E(r+1)^2/4=TL^2\) and \(E w_c^2=(L-1)(L+2)/24\le TL^2\). Hence \(\sqrt{E(a_1d-b_1w_c)^2}<.047L\) and \(E y^2\le((.047L+.321)/(.084L))^2<1/3\). Put \(\delta=w-w_c\) and \(\rho=K_j+\tilde j\ell/(2\kappa)\), so \(|\delta|,|\rho|\le1/2\). The main terms of \(2\kappa k\) and \(\log|\beta^*|-2m_0\ell\) are, respectively, \[
4\kappa d+2\kappa w_c-\tilde j\ell,\quad (2\kappa+3\alpha)d+(\kappa+2\alpha)w_c+\tilde j\ell.
\] The respective remainders are \(2\kappa(\delta+\rho)\) and \((\kappa+2\alpha)\delta+2\kappa\rho-e_j\). Only the constant \(2m_0\ell\) drops out because \(\sum l=0\). The two uniform bounds for the absolute remainders sum to
\[
 2\kappa+\tfrac12(\kappa+2\alpha)+\kappa+\tfrac12\alpha
 =3\kappa+(\kappa+3\alpha)/2<3.55.
\]
We apply Cauchy's inequality separately to each permutation. Since \(E l^2=E\tilde j^2=(D^2-1)/12\), the total of the first two costs, divided by \(NJ\), is less than \[
\sqrt{20\kappa^2T/12+1/324}+\sqrt{((2\kappa+3\alpha)^2+(\kappa+2\alpha)^2)T/12+1/324}+3.55/(\sqrt{12}L)<.438.
\] The same inequality applied to \(2\ell J_*\) gives at most \(1/(6\mu)=1/9\), so the total denominator and conjugate exponential contribution is at most \(.438+1/9\).

\subsection{Confluent divided differences with variable D, and large and small circles}\label{confluent-divided-differences-with-variable-d-and-large-and-small-circles}\label{sub:5.4}

Group the principal matrix by \(v\), with \(n_v=(L-v)D\) rows in each group. For each column allocation factor out \(T_v(\sigma)\), whose absolute value is at most 1. Write the principal exponential as \(e^{hz_ly}(1+\epsilon_l)\) with \(\epsilon_l=e^{hz_l(\lambda-y)}-1\), so \(|\epsilon_l|\le2e^{-g\ell}\). Split each column into a principal column and an error column. Let \(P(\zeta)=\prod_l(\zeta-z_l)\) and \(F(\zeta)=e^{hy\zeta}\). Each row is \(h^{-u}F^{(u)}(z_l)\) times a node constant. For the new row \((l,u)\), divide the local function at each node (\(F\) or \(\epsilon_lF\)) by \((\zeta-z_l)P(\zeta)^u\) and take the sum of the coefficients of degree \(-1\) in the Laurent expansions. In the new row \((l,u)\), the only old row of order \(u\) is the one at node \(l\), normalized by \(h^{-u}\). Its coefficient is \(h^u/(u!P'(z_l)^u)\). All remaining terms use lower derivatives. It is thus triangular, with restoration cost \(\prod_{l,u,v}|u!h^{-u}P'(z_l)^u|\). For each transformed row evaluate its principal-column entries by integration on one large circle and its error-column entries by summing over the small circles of radius \(1/D\), with the factor \(\epsilon_j\) on the circle about \(z_j\). All circles are oriented counterclockwise and the measure is \(d\zeta/(2\pi\mathrm i)\). These formulas follow from partial fractions of polynomials and the extraction of the degree-\(-1\) coefficient by circle integrals. The exponential series and any fixed derivative converge uniformly on the circles, justifying passage to limits without invoking stronger complex analysis.

The discrete nodes are spaced by \(2/D\). The small circles are tangent but contain no nodes on their boundaries. Along each circle, the functions \(|\zeta-z_j|^2\) are nonnegative affine functions of the cosine of the angle; the sum of their logarithms is concave (constant factors do not matter), so the product modulus reaches its minimum at a real endpoint. Each endpoint \(s=z_q\pm1/D\) is an endpoint of the uniform mesh; concavity of the logarithm on each cell makes its midpoint value at least its cell average, including endpoint logarithmic singularities by truncating the integral and taking limits. Consequently \[
D^{-1}\log|P(s)|\ge\tfrac12\int_{-1}^{1}\log|s-z|dz\ge-1,
\] where the latter integral bound follows directly from \((1+s)\log(1+s)+(1-s)\log(1-s)\ge0\) (minimum at zero). Also \(|\zeta|\le1\), \(|\zeta-z_l|\ge1/D\), so the absolute value of an error row is at most \(2D\exp(J(c-2.54+u/L))\).

For the large circle take \(|\zeta|=\sqrt{v_*}\) with \(1.45\le v_*\le25\). Nodes occur in opposite pairs about zero, so \(|P(\zeta)|^2\ge Q(v_*)=\prod_l(v_*-z_l^2)\), by \(|\zeta^2-z_l^2|\ge v_*-z_l^2\). Concavity and midpoint summation give \[
D^{-1}\log Q(v_*)\ge\int_0^1\log(v_*-z^2)dz\ge\mathcal L(v_*),
\] \[
\mathcal L(v)=\log v-\frac1{3v}-\frac1{10v^2}-\frac1{21v^3}-\frac1{36v^4(1-1/v)}.
\] Expand \(\log(1-z^2/v)\): integrate the first three terms exactly, and bound later coefficients by \(1/(k(2k+1))\le1/36\), then use the geometric series for the lower bound. Define \(R(t)=\min_{1.45\le v\le25}(cv/2-t\mathcal L(v)/2)\). As \(\mathcal L(1.45)>0\), and \(\mathcal L\) increases and is less than \(\log25\), \(R\) is nonincreasing with Lipschitz constant less than 1.61. Take the exponential vector \(p_c(\zeta)=((cJ)^{j/2}\zeta^j/\sqrt{j!})\), of Euclidean norm \(e^{cJ|\zeta|^2/2}\). Since \(\sqrt v/(\sqrt v-1)<10\), the principal row-vector norm is at most \(10\exp(JR(u/L))\). Principal columns are \(p_c(y)\). By finite-truncation Cauchy at common nodes and the elementary Gram lemma, the additional cost of a minor with \(m\) principal columns is \[
\log|\Delta(y)|+\frac12\sum_{k<m}\log((cJ)^k/k!)+\frac{cJ}2\sum_{i=1}^m y_i^2.
\] Coincident \(y_i\) make the minor zero, and it can be omitted. Replace Vandermonde row bases by Chebyshev polynomials, using their leading coefficients and \(|T_j|\le1\). Permutation expansion gives \(|\Delta(y)|\le m!2^m2^{-m(m-1)/2}\). Since \(\log(k!)\ge k\log k-k\), after accounting separately for \(m!\) and the power-of-two overhead, the first two terms are at most \(J\sum C(k/J)\), with \(C(t)=t(1+\log(c/(4t)))/2\), \(C(0)=0\). Extending the last nonnegative term to all columns and dividing by \(NJ\) gives at most \(c/6=.007\).

For a fixed \(m\) in each group, principal row costs \(R\) decrease and error row costs increase. Exchanging two rows shows that the largest upper bound is obtained by taking the first \(m\) rows as principal. Then take maxima termwise (dropping the consistency constraint on \(m\) only increases the bound). Order rows by nondecreasing \(u\), with \(D\) rows per level, and put \(F(t)=\max(R(t)+C(t),c-2.54+t)\). The difference between the original \(u/L\) and the row coordinate \(k/J\) is \((k\bmod D)/J\) in absolute value, so the principal row may require an additional \(1.61(k\bmod D)/J\), averaging at most \(.81/L\). Increasing the error-row bound is directly valid. The total normalized cost can therefore be bounded by the discrete triangular-weight sum of \(F\).

\subsection{Exact cost accounting and rigorous numerical enclosures}\label{exact-cost-accounting-and-rigorous-numerical-enclosures}\label{sub:5.5}

The range width of \(F\) is less than 4 and its total variation less than 5. Indeed, \(R\) is nonincreasing in \([-1.61,.04]\); \(C\) has derivative \(\tfrac12\log(c/(4t))\) for \(t>0\), reaches its maximum \(c/8\) at \(t=c/4\), and then decreases to \(C(1)>-1.8\); the linear error branch has total variation 1. The total variation of a maximum is bounded by the sum of variations of the two functions. The mass difference between the discrete level-\(u\) weight in \(k/J\) and continuous weight \(2(1-t)dt\) on \([u/L,(u+1)/L]\) is \((2u-L+1)/(L^2(L+1))\), with total positive difference at most \(1/(4L)\). Thus the first correction is at most \(1/L\). Replacing the triangular weight on each interval by constant density \(2(1-(u+.5)/L)\) has positive mass difference at most \(1/(4L^2)\) on each interval; the sum of interval variations gives at most \(5/(4L^2)\). Taking left values on the \(1/J\) mesh within each interval produces an additional variation error at most \(10/J\). Together with the preceding section, the discrete-to-integral cost is at most \(1.81/L+10/J+5/(4L^2)\).

The integral \(I=2\int_0^1(1-t)F(t)dt\) is bounded using \(M=2400\) intervals. For left endpoint \(t=i/M\) and right endpoint \(y=(i+1)/M\), choose \(v=\max(1.45,.36+t/c)\le25\), take \(d=\log(c/(4y))/2\), and use the tangent \(y/2+\tau d\) for \(C\) at \(y\). The upper bound on each interval is \[
\max\{cv/2-t\mathcal L(v)/2+y/2+\max(td,yd),\ c-2.54+y\},
\] multiplied by its weight \((2-t-y)/M\). For the logarithms in \path{checks/takeover_entry_constants.py}, reduce each positive rational argument to \(2^j u\), \(1\le u\le2\). Put \(z=(u-1)/(u+1)\le1/3\). The first 64 terms of the odd series in Subsection~\ref{sub:3.2} leave a tail at most \(2z^{129}/(129(1-z^2))<10^{-50}\). Round every positive product and quotient down and up on the \(10^{-50}\) grid and add one grid step to the upper sum. For \(j<0\) interchange the endpoints when multiplying the enclosure for \(\log2\) by \(j\). Using the lower endpoint for \(\log v\) and the upper one in \(d\) gives \(I\le-.6313186507\).

All row coordinates \(u,v\) have the same distribution, of mean \((L-1)/3=\bar u\), and tail probability \(\Pr(u\ge j)=(1-j/L)^2+(j/L)(1-j/L)/(L+1)\). Expand \(\log u!=\sum_{j=1}^u\log j\) and extract \(\bar u\log L\). The first right sum is bounded below by \(L\int_0^1(1-t)^2\log t\,dt=-11L/18\), since the integrand increases. The second term has lower bound \(-1\) by \(t\log t\ge-1/e\). Thus \(\operatorname{avg}\log u!\ge\bar u\log L-11L/18-1\).

Let \(\theta=D^{-1}\sum_l\log|P'(z_l)|\). The nodes are equally spaced, so \(\theta=(D-1)\log2+2\sum_{j=1}^{D-1}(1-j/D)\log(j/D)\). Since \(f(t)=(1-t)\log t\) is concave on \((0,1]\), the trapezoidal sum on \([1/D,1]\) is at most its integral. Direct antidifferentiation gives \[
\theta\le(\log2-3/2)D+\log D+2-\log2.
\] Combining (D2) with the divided-difference diagonal entries gives logarithmic average \(2\bar u\log(2cSaL^2/\alpha)+(3-3\bar u)\log2-3\operatorname{avg}\log u!+\bar u(\theta-\log h)\). Substitute the factorial lower bound and divide by \(J\); the \(\log L\) terms cancel, yielding \[
\frac{11}{6D}+\frac{L-1}{3DL}(2\log(2cSa/\alpha)-3\log2+\theta-\log(cD))+\frac{3+3\log2}{DL}.
\] Replace \(\theta\) by its upper bound. The resulting bracket has a lower estimate \(>-.81D\); this estimate concerns the expression after substitution of the upper bound, not the original \(\theta\). Using \(\log a\le(D+4)/3\) and \(\alpha>.4812\) then gives \(B_D+5.1/J+.27/L\), where \[
 B_D=\frac{11/6+(2\log(2cS/.4812)-4\log2+2-\log c+8/3)/3}{D}+(\log2-3/2)/3+2/9.
\] Its numerator is positive, so the maximum for \(D\ge25\) occurs at \(D=25\), and is at most \(.0470422934\).

Finally, the conjugate expansion costs at most \(N!\); allocation of columns to the principal-matrix groups costs \(N!/\prod n_v!\). For a fixed group of \(m\) principal columns and \(n_v-m\) error columns, the product of the principal-column \(m!\) and the error permutation factor \((n_v-m)!\) is at most \(n_v!\). Column splitting, selection of principal rows, and the Chebyshev leading-term overhead each cost \(2^N\); the integral constant per row is at most \(2D\) (since \(D\ge25\), this also covers 10). Therefore all these costs divided by \(NJ\) are bounded by \((6\log L+\log(16D))/J\), using \(N\le L^3\) (\(L\ge D\)). By (D1), \[
0\le I+.438+1/9+.007+B_D+\frac{5.1+10+6\log L+\log(16D)}J+\frac{2.08}L+\frac5{4L^2}.
\] The additional terms attain their maximum over \(D\ge25,L\ge525\) at the lower endpoints; the terms containing \(\log D\) and \(\log L\) decrease after division by their respective variables. Rigorous rational recomputation bounds the right-hand side by \(-.0197\), a contradiction. Thus \(a<8192\).

\section{Relative and absolute covolumes and local units}\label{sec:6}\label{relative-and-absolute-covolumes-and-local-units}

Throughout this section the number fields used for logarithmic volumes have a real embedding. Write \(O_F\) for the ring of algebraic integers of a number field \(F\), \(d=[F:\mathbb Q]\), and \(N I=[O_F:I]\) for the norm of a nonzero integral ideal. A fractional ideal is a nonzero \(O_F\)-submodule of \(F\) which becomes an integral ideal on multiplication by some nonzero integer. We extend the norm multiplicatively to fractional ideals after proving unique factorization. Two fractional ideals represent the same ideal class if their quotient is principal. Write \(\mathrm{Cl}(F)\) for the ideal classes under multiplication and \(h_F\) for their number. For \(\mathfrak p\mid p\), let \(e_{\mathfrak p}\) be the exponent of \(\mathfrak p\) in \(pO_F\) and \(f_{\mathfrak p}\) the degree of the residue field over \(\mathbb F_p\). We use \(v_{\mathfrak p}\) for the integral ideal valuation and \(v_p=v_{\mathfrak p}/e_{\mathfrak p}\) for the valuation normalized by \(v_p(p)=1\), at the indicated place.

\subsection{Preliminaries}\label{preliminaries}\label{sub:6.1}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  When adjoining successive roots, use power bases and extend each previous embedding by the roots of the minimal polynomial, which are distinct by coprimality of the derivative and the irreducible polynomial. The modulus of a nonconstant complex polynomial attains a minimum; if nonzero there, normalize it to \(1+cz^j+O(z^{j+1})\) and decrease the modulus along a direction in which \(cz^j\) is negative real, a contradiction. The embedding matrix in successive power bases is invertible: holding an embedding of the previous field fixed, a polynomial of degree smaller than the number of new roots vanishing at all of them has zero coefficients, and induction applies. Multiplication is diagonalized by this matrix, so trace and norm are respectively the sum and product of embedding values. Grouping the extensions of each base embedding gives transitivity of the trace and norm. For a splitting field of a rational polynomial, every embedding permutes the roots and hence is an automorphism. The successive extension argument shows that each embedding of a subfield extends to such an automorphism.
\item
  An integral element satisfies a monic polynomial over the integers. The ring generated by finitely many integral elements and roots of monic polynomials over these elements is additively generated by finitely many products of powers. Conversely, a multiplier preserving a nonzero finitely generated additive group satisfies the monic characteristic polynomial of its integer matrix, by the adjugate identity. Thus integrality is transitive and closed under addition, subtraction, and multiplication. Rational integral elements are integers; hence traces and norms of integral elements are integers.
\item
  Put \(O=O_F\). For each member of a rational basis, let \(m\) clear all denominators in its monic equation over \(\mathbb Q\). The equation for its product with \(m\) has integer coefficients, since the coefficient of degree \(n-i\) in an equation of degree \(n\) acquires the factor \(m^i\). The resulting basis spans an integral lattice \(M\), with \(M\subseteq O\subseteq M^\#=\{y:\operatorname{Tr}(yM)\subseteq\mathbb Z\}\). The trace matrix is the transpose of the embedding matrix times the embedding matrix itself, so is invertible and yields a dual basis. Hence \(O\) is a full-rank lattice. In coordinates of a basis of \(M^\#\), the least positive first coordinate of an element of \(O\) exists because it is an integer. Eliminating this coordinate and proceeding by induction gives a lattice basis. A full-rank index equals the absolute change-of-basis determinant, by taking coordinate remainders after triangular elimination. Define \(\Delta_F=|\det(\operatorname{Tr}(b_i b_j))|\) using an integral basis. The group \(O^\#/O\) has order \(\Delta_F\), and \(\Delta_F O^\#\subseteq O\). Taking the real embeddings and, at complex places, real and imaginary coordinates multiplied by \(\sqrt2\) leaves the determinant modulus unchanged; the ring of integers has covolume \(\sqrt{\Delta_F}\).
\item
  A nonzero ideal contains a nonzero principal ideal, of finite index by the multiplication matrix. The ring \(O\) is not a field, since \(1/2\notin O\). Thus a maximal ideal is nonzero and its residue field is finite. For a maximal ideal \(\mathfrak p\) let \(p\) be its residue characteristic. A proper nonmaximal ideal containing \(pO\) has finite quotient which is not a field, so there are two nonzero zero divisors with product zero. Adjoining their representatives separately gives two larger proper ideals whose product is contained in the original ideal. Induction on the index gives a product of maximal ideals contained in \(pO\). Choose such a product with the fewest factors; it must have a factor \(\mathfrak p\), since otherwise choosing an element outside that maximal ideal in each factor would give a product nonzero modulo the residue field. On removing this factor the remaining product contains \(t\notin pO\), so \(t/p\) is not integral and belongs to \(\mathfrak p^{-1}=\{x:x\mathfrak p\subset O\}\). If \(\mathfrak p^{-1}\mathfrak p=\mathfrak p\), a nonintegral element preserves a nonzero lattice, a contradiction. Thus the product is the whole ring. For \(0\ne I\subseteq\mathfrak p\), similarly \(\mathfrak p^{-1}I\) is strictly larger; induction on the index gives factorization, and primality and invertibility of maximal ideals give uniqueness. Clearing denominators yields the same for fractional ideals. Containment of fractional ideals reverses the inequalities on their exponents, by multiplying by the inverse of the larger ideal. For \(x\ne0\), write \(v_{\mathfrak p}(x)\) for the exponent in \((x)\) and put \(v_{\mathfrak p}(0)=+\infty\). The sum \((x)+(y)\) has exponents equal to the coordinatewise minima. Since it contains \(x+y\), the valuation of a sum is at least the minimum. Equality holds for unequal valuations by applying this inequality to \((x+y)-y\) or \((x+y)-x\). Choose \(x\in I,y\in I^{-1},xy\equiv1\bmod\mathfrak p\) by taking a nonzero summand in the identity \(II^{-1}=O\) modulo the prime and multiplying by an invertible residue. Then \(I/\mathfrak p I\to O/\mathfrak p,\ z\mapsto yz\) is an isomorphism, with kernel verified using \(z=(1-xy)z+x(yz)\). Thus \([I:\mathfrak p I]=|O/\mathfrak p|\). Multiplying the indices along a chain of prime factors proves multiplicativity of norms. Since \([O:pO]=p^{[F:\mathbb Q]}\), comparison with the factorization of \(pO\) gives \(\sum_{\mathfrak p\mid p} e_{\mathfrak p} f_{\mathfrak p}=[F:\mathbb Q]\). For coprime ideals, Chinese remainder coefficients are obtained by multiplying elements congruent to 1 at the designated position and 0 at another; the same argument applies to ideal modules. For the finite fields below, multiplication by a nonzero element permutes all nonzero elements, so multiplying these identities gives \(x^q=x\) in a field of size \(q\). The derivative of \(T^q-T\) is \(-1\). Thus all its roots are simple, the field is exactly its root set in any larger field, and irreducible polynomials defining its elements over the prime field are separable. A splitting field for finitely many polynomials is obtained by adjoining roots of successive irreducible factors. The embedding and power-basis argument of item~1 therefore works for these fields too. Over a field of size \(q\) the roots of \(T^{q^2}-T\) form a field of size \(q^2\), by the power identities for sums and products in prime characteristic.
\item
  For a principal ideal \((x)\) the index of the multiplication matrix gives \(N((x))=|N_{F/\mathbb Q}x|\), first for integral \(x\ne0\) and then by clearing denominators. The fractional ideal \(A\) has covolume \(c_A=\sqrt{\Delta_F}NA\). Its trace dual is \(A^\#=O^\# A^{-1}\), since \(yA\subseteq O^\#\) is equivalent to \(\operatorname{Tr}(yA)\subseteq\mathbb Z\). Conjugating one side at each complex place gives the Euclidean dual, hence \(c_{A^\#}=1/c_A\). A cube of side \(2c_A^{1/d},d=[F:\mathbb Q]\) has two points coinciding modulo the lattice upon translation into a fundamental domain; their difference \(0\ne x\in A\) satisfies \(|N_Fx|\le 2^dc_A\). Thus each inverse class contains an integral ideal \((x)A^{-1}\) of bounded norm. A lattice of given index contains that index times the full lattice, so there are finitely many possibilities and \(h_F<\infty\).
\item
  Let \(r_F,v_F\) denote the numbers of real embeddings and complex places, respectively, with \(s_F=r_F+v_F\) and weights \(n_i=1,2\). The unit logarithms \(\ell_i=n_i\log|\sigma_i\epsilon|\) sum to zero; the kernel is exactly \(\pm1\) because the fields here have a real embedding. Bounded coordinates allow only finitely many integral elements, so the image is discrete. Given \(u_i\) with sum zero, use a box with side length \(C e^{u_i/n_i}\) in each real coordinate, where \(C\) satisfies \(C^d>\sqrt{\Delta_F}\). Overlap after translation yields nonzero \(x\in O\) satisfying \(\ell_i(x)-u_i\le n_i\log C\), and nonnegativity of the sum gives a uniform lower bound on each coordinate. Principal ideal norms are at most \(C^d\); there are finitely many such ideals and we fix one generator of each. Thus translates of finitely many bounded sets by the unit lattice cover the hyperplane, proving full real span. A bounded fundamental domain for a full-rank sublattice contains only finitely many image points, so the sublattice has finite index; clearing denominators by that index and integer basis elimination gives a lattice. Denote the natural logarithmic covolume with one coordinate omitted by \(R_F\); changing the omitted coordinate has determinant modulus 1.
\end{enumerate}

\subsection{Two Gaussian identities}\label{two-gaussian-identities}\label{sub:6.2}

The Fourier transform of the one-dimensional function \(e^{-\pi h x^2}\) with kernel \(e^{-2\pi ixy}\) is \(h^{-1/2}e^{-\pi y^2/h}\), where \(\Re h>0\) and the square root has positive real part. For real \(h>0\) the transform \(I(y)\) satisfies \(I(0)^2=2\pi\int_0^\infty r e^{-\pi h r^2}dr=1/h\) by polar coordinates. Differentiation under the integral and integration by parts give \(I'(y)=-(2\pi y/h)I(y)\), since the Gaussian vanishes at both ends and the differentiated integrand is absolutely bounded by \(2\pi|x|e^{-\pi h x^2}\). For complex \(h\), termwise expansion on small discs with uniform Gaussian decay gives analytic continuation. In several dimensions orthogonal substitution permits multiplication of the one-dimensional identities. To diagonalize a real symmetric matrix orthogonally, maximize its quadratic form on the unit sphere and differentiate tangentially to find an eigenvector, then recurse on its perpendicular space. Write \(c_L\) for the volume of a fundamental parallelepiped and \(L^*=\{y:\langle y,L\rangle\subseteq\mathbb Z\}\) for the dual lattice. For the Gaussian \(f\) and a Euclidean lattice \(L\) we have \[
 \sum_{x\in L}f(x+b)=c_L^{-1}\sum_{y\in L^*}e^{2\pi i\langle b,y\rangle}\widehat f(y).
\] Taking Fourier coefficients on a fundamental domain on the left and assembling the integrals over all space gives the corresponding coefficients on the right. Both sides converge absolutely and locally uniformly, since the number of lattice points in a ball of radius \(T\) is at most \(O((1+T)^d)\) by placing disjoint small balls at those points. A continuous periodic function is determined by its coefficients: use lattice coordinates on the unit cube and convolve coordinatewise with \(m^{-1}|\sum_{j=0}^{m-1}e^{2\pi ijt}|^2\). The kernel is nonnegative, has integral 1, and is \(O(1/m)\) away from neighborhoods of integers by the geometric sum identity. Uniform continuity therefore gives uniform convergence to the function, while zero coefficients imply zero convolutions.

For an invertible symmetric integral matrix of order \(l\), denoted \(B\), with even diagonal, put \(\operatorname{sig}(B)=n_+-n_-\), where \(n_+,n_-\) count its positive and negative eigenvalues with multiplicity. Then \[
 \sum_{x\in B^{-1}\mathbb Z^l/\mathbb Z^l}e^{\pi i x^t Bx}
 =|\det B|^{1/2}e^{\pi i\operatorname{sig}(B)/4}.
\] The phase is independent of representatives. Take the lattice \(B^{-1}\mathbb Z^l\), smooth the sum over the full lattice by \(e^{-\pi\delta|x|^2}\), multiply by \(\delta^{l/2}\), and group into cosets modulo the integer lattice. Letting \(\delta\downarrow0\) gives the left side above, since every translated Riemann sum tends to 1. On the other side the dual lattice \(B\mathbb Z^l\) gives the prefactor \(|\det B|\prod_\lambda(\delta-i\lambda)^{-1/2}\). The remaining Gaussian sum has matrix \(B(\delta I-iB)^{-1}B\), with eigenvalues \(\lambda^2/(\delta-i\lambda)=i\lambda+\delta+O(\delta^2)\). Writing the dual vector as \(By\), \(y\in\mathbb Z^l\), the phase from \(iB\) is exactly 1 because \(y^tBy\) is even, and the real part is at least \(\delta/2\). Rescaling coordinates to \(\sqrt\delta\,y\) gives uniform convergence to the real Gaussian on bounded balls; outside those balls the terms are dominated by \(e^{-\pi|x|^2/2}\). Counting scaled small cubes in unit spherical shells gives a polynomial bound in the radius, so the tail tends uniformly to zero. Thus the remaining scaled sum tends to 1, and the prefactor tends to the claimed value.

\subsection{Triviality of the quadratic residue character on principal congruence classes}\label{triviality-of-the-quadratic-residue-character-on-principal-congruence-classes}\label{sub:6.3}

For a prime ideal \(\mathfrak p\), write \(O_{K,\mathfrak p}\) for the ring of fractions with denominator outside \(\mathfrak p\). An element belongs to this ring precisely when its \(\mathfrak p\)-valuation is nonnegative. Indeed, the product of prime powers clearing all negative valuations then contains an element outside \(\mathfrak p\). Congruence of a fraction to 1 modulo an ideal means that at every prime power \(\mathfrak p^j\) exactly dividing that ideal its difference from 1 has valuation at least \(j\). For the unit ideal this condition is empty.

Take a genuine quadratic extension \(E=K(\sqrt{\beta})\), with \(\beta\in O_K\) totally positive, \(O=O_K,\ \Delta=\Delta_K\), and \(\mathfrak m=(4\beta\Delta^2)\). For \(\mathfrak p\nmid\mathfrak m\) define \(\chi(\mathfrak p)\) as the quadratic character of \(\beta\) in the residue field, extending multiplicatively to fractional ideals coprime to the modulus. Take \(0\ne a\in O,\ a\equiv1\bmod\mathfrak m\). In an integral basis apply the preceding identity for \(b=1,\beta\) to \(\operatorname{Tr}(2abxy)\). Write \(\operatorname{sig}(2ab)\) for the signature difference of its matrix. The form is nondegenerate with even diagonal. Its real signatures are determined by \(a\); each complex place contributes one positive and one negative sign because the two-dimensional matrix given by the real part of the product with a nonzero complex coefficient has negative determinant. The dual quotient decomposes orthogonally as \[
 (2ab)^{-1}O^\#/O=(a^{-1}O/O)\oplus((2b)^{-1}O^\#/O).
\] The orders agree by determinants and the intersection vanishes since the annihilating ideals \((a)\) and \((2b\Delta)\) of the two groups on the right are coprime. Cross terms have integral traces. On the second group \(\operatorname{Tr}((a-1)b y^2)\) is integral, since \(2b\Delta y\) is integral and \(4b\Delta^2\mid a-1\), so its phase equals that for \(a=1\). Dividing out the nonzero sum of the second group yields \[
 |N_Ka|^{-1/2}\sum_{x\in O/aO}
 e^{2\pi i\operatorname{Tr}(b x^2/a)}
 =e^{\pi i(\operatorname{sig}(2ab)-\operatorname{sig}(2b))/4}.
\] The right side is the same for both choices of \(b\).

Split the left side by the Chinese remainder theorem. The radical of the additive pairing \((x,y)\mapsto\psi(xy)\) associated to \(\psi(x)=e^{2\pi i\operatorname{Tr}(x/a)}\) is \((aO^\#\cap O)/aO=0\), because \((a,\Delta)=1\). Thus the character is nontrivial on each local last layer \(\mathfrak p^{j-1}/\mathfrak p^j\); otherwise that whole layer, multiplied by any element, lies in the character kernel. For \(j\ge2\) average \(\psi(bx^2)\) over translations by the last layer. For a unit \(x\) multiplication by \(2bx\) permutes the last layer, whose square is zero, so the average vanishes. The sum of a nontrivial character is zero by translation by an element of character value different from 1. Write the remaining terms as \(x=\pi_\mathfrak p y\) using \(\pi_\mathfrak p\in\mathfrak p\setminus\mathfrak p^2\). Multiplication by \(\pi_{\mathfrak p}\) identifies residues of \(y\) at level \(j-1\) with these nonunits, by comparison of valuations. The phase depends only on \(y\) modulo \(\mathfrak p^{j-2}\), and each such residue has \(N\mathfrak p\) lifts. This reduces the sum to \(N\mathfrak p\) times the sum at level \(j-2\). For \(j>2\) the character obtained by precomposing with multiplication by \(\pi_\mathfrak p^2\) remains primitive on the last layer because this maps onto the original last layer. The level-zero sum is 1. At level one, the squaring map on nonzero elements has kernel of size 2, so the number of roots of \(x^2=t\) is \(1+\chi_\mathfrak p(t)\), with character zero at zero. The constant term sums to zero; substitution shows that the ratio of the two sums is \(\chi_\mathfrak p(\beta)\). Each local sum is nonzero since the total sum is nonzero. Multiplying across levels gives the ratio \(\chi((a))=1\). For \(a\in K^\times\) congruent to 1 modulo \(\mathfrak m\), its denominator ideal \(\prod_{v_{\mathfrak p}(a)<0}\mathfrak p^{-v_{\mathfrak p}(a)}\) is coprime to \(\mathfrak m\). The Chinese remainder theorem gives a denominator-clearing element also congruent to 1, and applying the identity to that element and its product with the fraction proves the conclusion. No sign condition at real places is imposed on \(a\).

\subsection{Gaussian integration and absolute covolume}\label{gaussian-integration-and-absolute-covolume}\label{sub:6.4}

Let \(F=K,E\). Define \[
 G_F(s)=\big(\pi^{-s/2}\Gamma(s/2)\big)^{r_F}
       \big((2\pi)^{-s}\Gamma(s)\big)^{v_F},\quad
 Z_F(s)=\sum_{0\ne I\subseteq O_F}(NI)^{-s},\qquad D_F(s)=\Delta_F^{s/2}G_F(s)Z_F(s).
\] The integral \(\Gamma(u)=\int_0^\infty e^{-x}x^{u-1}dx\) is used for \(\Re u>0\). The series \(Z_F\) converges absolutely in \(\Re s>1\) by ideal factorization and prime-by-prime comparison with \((\sum_{m\ge1}m^{-\Re s})^d\), since at most \(d\) prime ideals lie over each rational prime and each of their norms is at least that prime.

Fix a modulus \(\mathfrak n\) and classify coprime fractional ideals by requiring their quotient to be principal with generator congruent to 1 modulo \(\mathfrak n\), including the full exponent of each prime power. In the kernel of the map to ordinary ideal classes choose generators of principal ideals. A generator is a local unit at each prime of the modulus. Its residue can be computed by clearing denominators as in Subsection~\ref{sub:6.3}. Two such generators of equal residue have quotient congruent to 1, so the kernel has order at most \(|(O_F/\mathfrak n)^\times|\) for a proper modulus. Together with finiteness of the ordinary class group this gives only finitely many classes. Each class has an integral representative coprime to the modulus by the Chinese remainder theorem, using an element congruent to 1 to eliminate negative exponents. For the designated class \(C\) choose an inverse-class representative \(A\), allowing a fractional representative when the modulus is the unit ideal. Integral ideals in the class correspond exactly to \(I=(x)A^{-1}\) for \(0\ne x\in A\) satisfying \(x\equiv1\bmod\mathfrak n\), modulo orbits of congruence units \(U_{\mathfrak n}\). For nontrivial modulus \(A+\mathfrak n=O_F\), so the condition defines the coset \(b+\mathfrak n A\); for the ordinary classes \(b=0\). The congruence unit group has finite index in the full unit group; denote the size of the kernel of its logarithm map and the covolume of its image in natural logarithms with last coordinate omitted by \(w_{\mathfrak n},R_{\mathfrak n}\).

Define \(Z_C(s)=\sum_{0\ne I\subseteq O_F,\,[I]=C}(NI)^{-s}\), restricting to integral ideals coprime to the modulus when it is nontrivial. The integral below is over a fundamental domain for translations by the logarithms of \(U_{\mathfrak n}\), with \(dq=\prod_i dq_i\). Put \(y_i>0,\ q_i=n_i\log y_i,\ T=\log c_A+\sum q_i,\ \delta=[\mathfrak n=O_F]\). At each \(T\) translate a bounded fundamental domain of the unit logarithmic lattice in the sum-zero hyperplane by \((T-\log c_A)n_i/d\). The \(y_i\) are then of comparable size. The volume element is \(dT\) times the volume with the last coordinate omitted, since the coordinate replacement has Jacobian modulus 1. Define \[
 \Theta(y)=\sum_{x\in b+\mathfrak n A}e^{-\pi\sum n_i y_i^2|\sigma_i x|^2}.
\] For \(\Re s>1\), \[
 \int(\Theta-\delta)e^{sT}dq
 =w_{\mathfrak n}2^{-r_F}\Delta_F^{s/2}G_F(s)Z_C(s).
\] Unfold the fundamental domain according to each \(x\) orbit, with multiplicity exactly \(w_{\mathfrak n}\). Under the one-axis substitution \(v=\pi n_i y_i^2|\sigma_i x|^2\), the integral gives the factor \((n_i/2)(\pi n_i)^{-n_i s/2}\Gamma(n_i s/2)|\sigma_i x|^{-n_i s}\). Multiplying all these factors and then \(c_A^s\) proves the formula. For the interchange, first restrict to \(|T|\le R\). The \(y_i\) are then bounded away from zero, so the lattice point estimate of Subsection~\ref{sub:6.2} gives uniform absolute convergence and allows termwise integration. For real \(s>1\) the integral is the supremum of the truncated integrals over both \(R\) and finite sets of indices \(x\ne0\). Taking the suprema in the opposite order gives the sum of the individual integrals. For each orbit the translates of the truncated fundamental domain by the logarithms of \(U_{\mathfrak n}\) tile the slab \(|T|\le R\) up to boundaries. Every bounded subset of the slab meets only finitely many tiles. Exhaustion by finite unions therefore gives the unfolded integral, with multiplicity \(w_{\mathfrak n}\) from the kernel of the logarithm map. The convergence of \(Z_F(s)\) shows that the resulting sum is finite. For complex \(s\) with \(\Re s>1\), each integrated remainder is bounded in modulus by the corresponding tail at \(\Re s\).

The positive half-axis integral \(H_{A,\mathfrak n}(s)\) is entire and bounded on finite-width vertical strips: \(y_i\gg e^{T/d}\) gives doubly exponential decay of the lattice sum after omitting zero, and termwise integration of the power series is dominated on bounded discs by adding \(e^{C|T|}\). Indeed, if all nonzero vectors in the coset have norm at least \(\rho>0\), split the estimate \(e^{-c e^{2T/d}|x|^2}\) into two equal factors. The first is at most \(e^{-c e^{2T/d}\rho^2/2}\), and the sum of the second factors is bounded uniformly for \(T\ge0\) by the lattice point estimate of Subsection~\ref{sub:6.2}. On the negative half-axis use the identity of Subsection 6.2. The zero frequency is \(e^{-T}/N\mathfrak n\); nonzero frequencies are a Gaussian sum on the dual lattice with \(y_i^{-1}\) and phases of modulus one. The constant terms and the subtraction \(-\delta\) give the explicit principal part \[
 R_{\mathfrak n}\left(\frac{1}{N\mathfrak n(s-1)}-\frac{\delta}{s}\right).
\] The remainder is again entire and bounded on finite-width vertical strips. When \(\mathfrak n=O_F\), the dual tail is exactly \(H_{A^\#,O_F}(1-s)\), since \(c_{A^\#}=1/c_A\) and the substitution \(y_i\mapsto1/y_i\) sends \(T\mapsto-T\), allowing a fundamental domain on the negative half-axis. This tail depends only on the ideal class: under \(A\mapsto A'=\gamma A\) take \(y_i'=y_i/|\sigma_i\gamma|\). Both the theta values and \(c_A\prod_i y_i^{n_i}=c_{A'}\prod_i(y_i')^{n_i}\) are unchanged, so \(T\) is preserved. Duality permutes ideal classes. Sum over all ordinary ideal classes, using \(w_{O_F}=2\), and write \(H_F(s)\) for the sum of positive-axis tails. Then \[
 2^{1-r_F}D_F(s)
 = H_F(s)+H_F(1-s)+\frac{h_F R_F}{s(s-1)}. \tag{A}
\] This gives reflection symmetry, the only two possible poles, and a nonzero residue \(\operatorname{Res}_{s=1}D_F(s)=2^{r_F-1}h_FR_F\).

\textbf{Absolute covolume bound.} For real \(1<u\le2\), both tails in (A) are nonnegative real because ordinary ideal classes have no translation phases. Using \(h_F\ge1\), the base-two logarithmic covolume with the last coordinate omitted satisfies \[
 R_{F,2}\le
 2^{1-r_F} u(u-1)(\log2)^{-(s_F-1)}
 \Delta_F^{u/2}G_F(u)Z_F(u). \tag{B}
\] The density \(e^{-\pi x^2}\) on \(\mathbb R\) has integral one and, by integration by parts, second moment \(1/(2\pi)\). We have \(\pi^{-u/2}\Gamma(u/2)=\int_{\mathbb R}|x|^{u-1}e^{-\pi x^2}\,dx\). Since the tangent to \(t^{(u-1)/2}\) lies above its graph, this integral satisfies \(\le(2\pi)^{-(u-1)/2}\le2^{-(u-1)}\). The same argument for the density \(e^{-x}\) with first moment 1 gives \(\Gamma(u)\le1\). Therefore \[
 R_{F,2}\le
 2u(u-1)\,2^{-u d}(2/\pi)^{u v_F}(\log2)^{-(s_F-1)}
 \Delta_F^{u/2}Z_F(u).
\] Here \(d=r_F+2v_F\).

\subsection{The relative completed function}\label{the-relative-completed-function}\label{sub:6.5}

Write \(r=r_K,v=v_K,p=r+v\). The extension \(E/K\) is quadratic and all real places split. The two extensions of a complex place cannot be conjugate, as their restrictions to \(K\) agree and are nonreal. Hence \(r_E=2r,v_E=2v,\ G_E=G_K^2\). Localize at any nonzero prime ideal of the base field. By unique factorization of ideals, \(\pi\in\mathfrak p\setminus\mathfrak p^2\) generates the local maximal ideal and every localized fractional ideal is an integral power of \(\pi\). Put \(R=O_{K,\mathfrak p}\) and \(S=O_E R\). The latter ring is a finite \(R\)-module generated by an integral basis of \(O_E\). In the coordinates \(1,\sqrt\beta\), projection of \(S\) onto the second coordinate gives a fractional ideal of \(R\), generated by the nonzero projected coefficient of least valuation. Lift its generator, and since the kernel is the base local ring, obtain a local basis \(1,\eta\). The kernel is \(S\cap K=R\) because \(S\) is obtained by clearing denominators in \(O_K\setminus\mathfrak p\) and \(O_E\cap K=O_K\). In detail, contraction of an upper prime gives a base-field maximal ideal, as it contains a nonzero rational prime. Extending the principal fractional ideal of any base element and comparing its unique prime-ideal factorization gives \(v_{\mathfrak P}(x)=e(\mathfrak P/\mathfrak p)v_{\mathfrak p}(x)\) with \(e>0\). Indeed \(\mathfrak p O_E=O_E\) would give \(\mathfrak p^{-1}O_E=O_E\), contradicting \(\mathfrak p^{-1}\not\subseteq O_E\cap K=O_K\). Therefore some upper prime lies above \(\mathfrak p\). Conversely, to write an element integral at every such upper prime as an element of \(S\), clear its finitely many negative exponents using sufficiently high powers of the distinct contracted primes other than \(\mathfrak p\), choosing the multiplier congruent to 1 modulo \(\mathfrak p\). Localizing preserves \(O_E/\mathfrak p O_E\), since each allowed denominator is already invertible in it. The basis \(1,\eta\) makes this a two-dimensional residue algebra. In its filtration by prime-ideal powers, each \(\mathfrak P\) above \(\mathfrak p\) contributes \(e(\mathfrak P/\mathfrak p)\) copies of its residue field of relative degree \(f(\mathfrak P/\mathfrak p)\). Thus \(\sum_{\mathfrak P\mid\mathfrak p}ef=2\). Two primes with \(e=f=1\), one with \(e=1,f=2\), and one with \(e=2,f=1\) give the split, inert and ramified cases respectively. Define \(\chi_0=1,-1,0\) in these three cases, in order. Outside the modulus \(\mathfrak m\), \(\chi_0=\chi\), since for the integral element \(x=a+b\sqrt\beta\) its relative trace and that of \(x\sqrt\beta\) show that \(2a,2\beta b\) are integral. Thus the local ring is obtained by adjoining \(\sqrt\beta\) and one may directly factor \(X^2-\bar\beta\) modulo the prime.

Put \(X=(N\mathfrak p)^{-s}\). The three upper Euler factors above \(\mathfrak p\) are \((1-X)^{-2},(1-X^2)^{-1},(1-X)^{-1}\), respectively. Dividing by \((1-X)^{-1}\) gives \(Z_E=Z_K\prod_{\mathfrak p}(1-\chi_0(\mathfrak p)N\mathfrak p^{-s})^{-1}\), where \(N\mathfrak p^{-s}\) denotes \((N\mathfrak p)^{-s}\). For \(\Re s>1\), expanding the product away from \(\mathfrak m\) gives
\[
\prod_{\mathfrak p\nmid\mathfrak m}
 (1-\chi(\mathfrak p)(N\mathfrak p)^{-s})^{-1}
 =\sum_{(I,\mathfrak m)=1}\chi(I)(NI)^{-s}
 =\sum_{C\bmod\mathfrak m}\chi(C)Z_C(s).
\]
Here \(I\) ranges over nonzero integral ideals. The first equality follows by unique factorization and absolute convergence, and the second by constancy on classes. For \(\Re s>0\), construct using Subsections~\ref{sub:6.3} and~\ref{sub:6.4} \[
 H(s)=\left(\frac{\Delta_E}{\Delta_K}\right)^{s/2}
 \prod_{\mathfrak p\mid\mathfrak m}(1-\chi_0(\mathfrak p)(N\mathfrak p)^{-s})^{-1}
 \sum_{C\bmod\mathfrak m}\chi(C)G_K(s)Z_C(s).
\] The finite product is bounded on \(\Re s\ge\epsilon>0\), and the other term extends by Subsection~\ref{sub:6.4}, with 1 the sole possible pole in the right half-plane. The identity \(D_E=D_KH\) holds first on \(\Re s>1\) and extends to the right half-plane by the identity theorem for analytic functions. That theorem follows from isolation of zeros near the first nonzero power-series coefficient and continuation along overlapping discs. The nonzero simple residues in (A) make 1 removable, with \[
 H(1)=2^r h_E R_E/(h_K R_K).
\] Applying (A) twice gives \(H(s)=H(1-s)\) on \(0<\Re s<1\), first away from zeros of \(D_K\) and then by analyticity at the zeros. Reflection therefore gives an entire function. Gaussian tails and the finitely many bad Euler factors bound it on every finite-width vertical strip in \(\Re s\ge1/2\), hence on all finite-width vertical strips by reflection. On \(\Re s=u>1\), the absolute values in the Euler product and the Gamma integral give \[
 |H(s)|\le(\Delta_E/\Delta_K)^{u/2}G_K(u)Z_K(u)=M(u).
\] Reflection gives the same bound on \(\Re s=1-u\). Multiply \(H(s)\) by \(e^{\epsilon(s-1)^2}\). On horizontal edges of the rectangle this tends uniformly to zero as the height increases, while on vertical edges the modulus is at most \(e^{\epsilon u^2}M(u)\). At an interior maximum, if the function is nonconstant, choose a ray along which the earliest nonzero higher-order term has the direction of the constant term, increasing the modulus, a contradiction. Let the height tend to infinity and then \(\epsilon\downarrow0\) to obtain \(H(1)\le M(u)\).

\subsection{Unit quotients, the capitulation kernel, and the conditions above 2}\label{unit-quotients-the-capitulation-kernel-and-the-conditions-above-2}\label{sub:6.6}

Let \(\iota\) denote the quadratic involution and put \(B=\{\epsilon/\iota\epsilon:\epsilon\in O_E^\times\}\). Let \(\mathcal V_0\) consist of norm-one units expressible as \(x/\iota x\) with \(x\in E^\times\) having valuation zero at every place above 2. The numerator need not be a unit elsewhere; clearly \(B\subseteq\mathcal V_0\). Choose one coordinate from each pair of infinite places exchanged by the involution; denote the projection by \(\pi_0\). Write \(\ell_{\rm proj}=\pi_0\ell\), using the weighted unit logarithm of Subsection~\ref{sub:6.1}. For a lattice, \(\det\) denotes its positive covolume in its span.

First use natural logarithms. The full unit lattice in the sum-zero hyperplane has volume \(\sqrt{2p}R_E\) because the Gram matrix of the columns obtained by restoring the last coordinate is \(I+\mathbf1\mathbf1^t\), of determinant \(2p\). The kernel of \(\pi_0(1-\iota)\) arises from units for which \(\epsilon/\iota\epsilon\) belongs to \(\{\pm1\}\), since all absolute logarithms vanish and there is a real embedding. Let \(c=|B\cap\{\pm1\}|\). The multiplicative map \(\epsilon\mapsto\epsilon/\iota\epsilon\) has kernel \(O_K^\times\), and the logarithmic kernel \(\{\pm1\}\) is already among the base-field units. Thus the kernel lattice contains the doubled-coordinate base-field lattice with index \(c\), and its volume is \(2^{(p-1)/2}\sqrt p\,R_K/c\). Its orthogonal complement consists of all \((x,-x)\), and taking coordinate differences stretches each direction by \(\sqrt2\). The image is discrete because extending an anti-invariant vector by its negative gives an upper-field logarithmic lattice point. Lifting an image basis and adjoining a kernel basis gives a full lattice basis. Orthogonal block decomposition gives \[
 \det\ell_{\rm proj}(B)=
 \frac{\sqrt{2p}R_E(\sqrt2)^p}{(\sqrt2)^{p-1}\sqrt p R_K/c}
 =2c R_E/R_K .
\] The dimension of the sum-zero hyperplane is \(2p-1\) and the kernel has dimension \(p-1\), giving image rank \(p\), with zero-dimensional kernel volume 1 when \(p=1\).

Put \(\kappa=[\mathcal V_0:B]\), which is finite. Indeed \(\ell_{\rm proj}(\mathcal V_0)\) is discrete, since the omitted coordinates are negatives of the retained ones. Only finitely many representatives lie in a bounded fundamental domain of \(\ell_{\rm proj}(B)\), and the logarithmic kernel has at most two elements. Every class in the kernel of extension of base ideal classes to \(E\) has an integral representative \(A\) coprime to 2. Starting with an arbitrary integral representative \(A'\), choose in \(A'^{-1}\) an element \(t\) avoiding \(\mathfrak p A'^{-1}\) simultaneously for all \(\mathfrak p\mid2\), using the ideal-module Chinese remainder theorem from Subsection~\ref{sub:6.1} and the nonzero quotients. Then \(A=tA'\) is as required. Write \(AO_E=(x)\), so \(x\) is a unit at every place above 2. This ideal is invariant under the involution, hence \(x/\iota x\in\mathcal V_0\). Replacing \(x\) by \(\epsilon x\) multiplies the quotient by \(\epsilon/\iota\epsilon\in B\). Replacing \(A\) by \(bA\) with \(b\in K^\times\) allows the generator \(bx\) and leaves the quotient unchanged. The map to \(\mathcal V_0/B\) is thus well-defined and multiplicative. If the image is trivial, \(x=\epsilon b,\ \epsilon\in O_E^\times,b\in K^\times\), and injectivity of ideal extension on prime-ideal exponents implies \(A=(b)\). Therefore \[
 h_K/h_E\le |\ker(\mathrm{Cl}(K)\to\mathrm{Cl}(E))|\le\kappa.
\] Let \(t=|\mathcal V_0\cap\{\pm1\}|\). The surjection \(\mathcal V_0/B\to\ell_{\rm proj}(\mathcal V_0)/\ell_{\rm proj}(B)\) has kernel of order \(t/c\), since a class in its kernel has a representative with all logarithms zero. Thus the index is \(\kappa c/t\) and the projected covolume of \(\mathcal V_0\) equals \(2tR_E/(\kappa R_K)\). In particular \(\det\ell_{\rm proj}(\mathcal V_0)\le4R_E/(\kappa R_K)\). By the value of \(H(1)\) in Subsection~\ref{sub:6.5}, \(R_E/(\kappa R_K)=2^{-r} H(1) h_K/(\kappa h_E)\le2^{-r} M(u)\). For a finite-index subgroup \(U\subseteq\mathcal V_0\) put \(\Lambda=(\log2)^{-1}\ell_{\rm proj}(U)\). Scaling all \(p\) coordinates gives \[
 \det\Lambda\le[{\cal V}_0:U]\,4\,2^{-r}(\log2)^{-p}
 \left(\frac{\Delta_E}{\Delta_K}\right)^{u/2}G_K(u)Z_K(u). \tag{C}
\] The projected lattice index for \(U\) is at most the group index because of possible finite kernel. After selecting a lattice vector, the representative can be multiplied by -1 to make its specified real value positive; the changed representative need not lie in the original subgroup. The sign change preserves the unit property, the relative norm and all logarithmic coordinates.

\subsection{Relative discriminants}\label{bounds-for-the-local-application}\label{sub:6.7}

Put \(z=\sqrt\beta\), and write \(J\supseteq O_K\) for the fractional ideal obtained by projecting \(O_E\) onto the coefficient of \(z\) in the \(K\)-basis \(1,z\). For \(\mathfrak p\) fixed, take the basis \(1,\eta\) of \(S=O_E O_{K,\mathfrak p}\) constructed in Subsection~\ref{sub:6.5}. Write \(\eta=u+vz\), so \(v\) generates the localization of \(J\). The determinant of the relative trace pairing on \(1,\eta\) is
\[
 2\big(\eta^2+(\iota\eta)^2\big)-(\eta+\iota\eta)^2
  =(\eta-\iota\eta)^2=4v^2z^2.
\]
Its exponent \(\delta_{\mathfrak p}=v_{\mathfrak p}(4z^2)+2v_{\mathfrak p}(J)\) is nonnegative since the trace entries are integral locally. On \(O_K+O_Kz\) the two blocks of the absolute trace pairing are orthogonal. Relative to the trace pairing on \(O_K\), the multipliers are \(2\) and \(2z^2\), so the absolute determinant is \(\Delta_K^2|N_{K/\mathbb Q}(4z^2)|\). Projection identifies \(O_E/(O_K+O_Kz)\) with \(J/O_K\), of size \((NJ)^{-1}\). Dividing the determinant by the square of this index gives
\[
 \Delta_E/\Delta_K^2
 =|N_{K/\mathbb Q}(4z^2)|(NJ)^2
 =\prod_{\mathfrak p}(N\mathfrak p)^{\delta_{\mathfrak p}}.
\]

\subsection{Congruences above 2}\label{further-local-and-ray-class-details}\label{sub:6.8}

Fix \(\mathfrak p\mid 2\), write \(q=N\mathfrak p=2^f\), \(e=v_{\mathfrak p}(2)\), \(\delta=\delta_{\mathfrak p}\), and normalize every upper valuation \(v_2\) by \(v_2(2)=1\). For \(\epsilon=x/\iota x\in\mathcal V_0\), \(x=a+b\eta\) is a unit of \(S\), with \(a,b\in R=O_{K,\mathfrak p}\). At each place over \(\mathfrak p\),
\[
 \epsilon-1= b(\eta-\iota\eta)/\iota x,
 \qquad v_2(\epsilon-1)=v_{\mathfrak p}(b)/e+\delta/(2e).
\]
Thus \(v_2(\epsilon-1)\ge1/2\) holds automatically for \(\delta\ge e\). For \(\delta<e\) set \(\ell=\lceil(e-\delta)/2\rceil\). Reduction of \(x\) gives a homomorphism
\[
 \mathcal V_0\longrightarrow
 (S/\mathfrak p^\ell S)^\times/(R/\mathfrak p^\ell R)^\times .
\]
Indeed two choices of numerator differ by a factor in \(K^\times\) which is a local unit. The base residue ring embeds by the basis \(1,\eta\). The kernel condition is \(b\in\mathfrak p^\ell R\), equivalent to the required valuation bound. In this case the residue of \(a\) is a unit because that of \(x\) is.

The lower residue ring has \(q^\ell(1-1/q)\) units. The upper ring has size \(q^{2\ell}\). By the Chinese remainder decomposition, a residue is a unit exactly when its reduction at each upper prime is nonzero. The fractions of units in the split, inert and ramified cases are \((1-1/q)^2,1-1/q^2,1-1/q\), respectively. Hence the quotient orders are
\[
 q^\ell(1-1/q),\qquad q^\ell(1+1/q),\qquad q^\ell.
\]
For any set of selected primes the global subgroup index is at most the product of these orders, by the homomorphism into the product.

When \(\delta<e\), an initial discriminant exponent \(2e+v_{\mathfrak p}(z^2)\) can be reduced by at least \(2e-\delta\). If an improved upper bound already accounts for a square factor, and is known to be at least \(e\), we use the smaller reduction \(e-\delta\) instead. Each reduction contributes its value times \(fu/2\) to the saving in the base-two logarithm of the right side of (C). The unit index is charged separately in Subsections~\ref{sub:7.4.2} and~\ref{sub:9.5}.

\section{Fixed-exponent root pairs and heights in the low range}\label{sec:7}\label{fixed-exponent-root-pairs-and-heights-in-the-low-range}

\subsection{Hypotheses and numerical bounds}\label{hypotheses-and-numerical-bounds}\label{sub:7.1}

In this section \(a,b\) denote the reduced exponents \(A,B\), and \(g=a-b\). Assume \(a>b\ge1\), \((a,b)=1\), \(a<31b\), \(w\ge2\), \(F_n=P(w)=w^a+s w^b\), and \(\tau=(-1)^n\). The first estimate below applies to every opposite-parity pair in the stated ratio range with numerator at most 1659, every odd-odd pair with numerator at most 2771, and the first 566 long certificate tables. For odd-odd pairs, the proof itself does not require \(a<31b\). The second estimate is used for the 47 specified opposite-parity pairs indexed by fifth in the tables. Both estimates apply to all choices of signs \(\tau,s\). The hypotheses are independent of the exclusion of any exponent pair or of an upper bound for the index.

Put \(L=\lg(5w),\ k=\lceil\lg L\rceil\). We construct a multiple of 4, \(D\ge16\), and a positive integer \(F\). It suffices to select an integer \(k_0\ge400,\ k_0>8D\), such that \[
 k_0>2(F+\lceil .350D\rceil+13)+8+17\lg k_0+
 \tfrac D2\lg(3.48 k_0/D). \tag{1}
\] for then \(k<k_0\). Hence, for \(u=k_0+\lceil\lg a\rceil\), \[
 a\log w<2^{u-1},\qquad
 n\le 2+(a\lg w+\lg(3/2))/\lg\phi <2^u .
\] Here \(\phi=(1+\sqrt5)/2\); the last step follows from \(\phi^3>4\) and \(u\ge401\). The definition \(k=\lceil\lg L\rceil\) gives \(L\le2^{k_0-1}\), so the endpoints are included correctly. The coarser version of the argument for two odd exponents permits \(k_0=33(2a+10)\); (1) has been verified for every odd \(a\) in the indicated range. Once \(k_0\) is fixed, the ratio of the right-hand side of (1) to its variable decreases for \(k\ge k_0\), as follows from \(\ln k>1,\ \ln(3.48 k/D)>1\).

\subsection{Root pairs and discriminants}\label{root-pairs-and-discriminants}\label{sub:7.2}

Under the contrary assumption \(k\ge k_0\), we have \(L>2^{k-1}\), so in particular \(w>20\). The recurrence gives \[
 y=L_n=\phi^n+(-\phi^{-1})^n\in\mathbb Z,\quad
 y^2=5P(w)^2+4\tau,\quad \phi^n=(y+\sqrt5P(w))/2.
\] Let \(t^2=-5\tau,\ C=2t/5\). After reversing its coefficients, the polynomial \(5P^2+4\tau\) has leading coefficient nonzero modulo 5, all other coefficients divisible by 5, and constant coefficient divisible by 5 only once; hence it is irreducible. When denominators and contents are removed, the product of primitive integer polynomials remains primitive, as is immediate from the nonzero reductions modulo each prime. If there were a factorization, the reductions of both factors modulo 5 would be monomials of positive degree, forcing both constants to be divisible by 5. Indeed, the leading coefficient of each integral factor is nonzero modulo 5 since the product has that property, so reduction preserves its positive degree. Thus the two sets \(P=\pm C\) comprise \(2a\) distinct roots. Choose two distinct real roots or a pair of nonreal conjugate roots \(X,Y\). Put \[
\begin{gathered}K=\mathbb Q(X+Y,XY),\quad z=5\sqrt{(w-X)(w-Y)}>0,\quad E=K(z),\\d_0=[K:\mathbb Q],\ r=\#\{\text{real embeddings of }K\},\ d=[E:\mathbb Q].\end{gathered}
\] Every root has modulus less than 2, for if \(|X|\ge2\), then \(|P(X)|\ge |X|^{a-1}(|X|-1)>1\). Every real embedding yields either two real roots or a conjugate pair, so \(z^2\) is totally positive. Put \(p_0=(d_0+r)/2\); when \(E=K\) let \(p=p_0-1\), and in the quadratic case let \(p=p_0\).

\textbf{Opposite parity.} Suppose that \(g=a-b\) is odd. The modulus of a nonzero critical value is \((1-x)x^{x/(1-x)}\), with \(x=b/a\). Its logarithmic derivative is \(\log x/(1-x)^2<0\). By \(5^{30}30^{60}<4^{30}31^{62}\), the critical modulus is less than \(2/\sqrt5\) when \(x\ge1/31\). If \(\tau=1\), choose a nonreal conjugate pair from opposite groups. If \(\tau=-1\), the two levels are real horizontal lines. When \(a\) is even choose the two real roots on the positive level; when it is odd choose a nonreal conjugate pair from the same level. The endpoints of all bounded monotonic intervals of the real axis lie between the two horizontal levels, and each unbounded interval has exactly one intersection with the levels. Thus in even degree there are two real roots, both on the positive level, while in odd degree each level has one real root and there are nonreal roots when \(a\ge3\). Every embedding gives a distinct unordered pair, since its sum and product determine its action on \(K\). For \(\tau=1\) each real embedding gives one of the \(a\) conjugate pairs. For \(\tau=-1\) there are \(a-1\) nonreal conjugate pairs and at most one pair of distinct real roots on the same level. In total there are at most \(a^2\) cross-group pairs and \(2\binom a2=a(a-1)\) within-group pairs of distinct roots. Take \[
 D=2a(a+1)+4,\qquad j=a^2,\qquad r_*=a.
\] Then \(d_0\le j,\ r\le r_*,\ d<D,\ p+1\le D/4\).

\textbf{Both exponents odd.} Suppose \(a,b\) are odd and put \(l=(a-b)/2\). The odd-degree polynomial \(H(T)=T^b(T^l+s)^2+4\tau/5\) has a real root \(T\ne0\); take \(X=-Y=\sqrt T\). Then \(K=\mathbb Q(T)\), and \(z^2=25(w^2-T)\). Reversing \(5H\) gives irreducibility by the same argument at 5. Every real root has sign \(-\tau\), and on that half-axis \(H'=T^{b-1}(T^l+s)(aT^l+sb)\) has at most two distinct zeros, so \(r\le3\). Take \[
 D=2a+10,\qquad j=a,\qquad r_*=3 .
\] All four dimensional inequalities above continue to hold.

\textbf{Integral lattice of root pairs.} In the opposite-parity case, consider the set of all unordered cross-group pairs or the set of all unordered within-group pairs, respectively; for within-group pairs include the diagonal at this step. For each orbit of the splitting-field automorphisms choose a representative \(\{X_i,Y_i\}\) and set \(K_i=\mathbb Q(X_i+Y_i,X_iY_i)\). Its embeddings correspond bijectively to the pairs in that orbit by Subsection~\ref{sub:6.1}. The columns defined below are elements of \(\prod_i O_{K_i}\), with one entry per representative. Evaluate at all embeddings to give one row per pair. If their span over \(\mathbb Z\) has finite index \(h\) in this product, the absolute value of the squared determinant of the column matrix is \(h^2\prod_i\Delta_{K_i}\), so a base-2 logarithmic upper bound \(V\) implies \(\lg(\Delta_K h^2)\le V\). For an individual root, put \(\xi=5^{1/(2a)}\). Then \(\xi X\) satisfies \((T^a+s\xi^{a-b}T^b)^2+4\tau=0\) and is therefore integral. This applies to both parity cases. Thus \(5X=\xi^{2a-1}(\xi X)\) and \(5Y\) are integral, \(z^2=(5w-5X)(5w-5Y)\) belongs to \(O_K\), and \(z\) is integral. The square of \(t/\xi^a\) is \(-\tau\), so this element is integral as well. For \(0\le i\le j'<a\), put \(S_{ij'}=X^iY^{j'}+X^{j'}Y^i\), taking only one term when the indices are equal, and \(A_{ij'}=X^iY^{j'}-X^{j'}Y^i\). The first group of columns consists of \(5S\). For cross-group pairs, take the second group to consist of \(tA\) for \(i<j'\); for within-group pairs take all the columns \(tS\). In the second group alone multiply by another 5 if \(i+j'>a\). Indeed \(5=\xi^{2a}\) clears all first-group denominators, and \(t/\xi^a\) is integral, so \(t\) alone suffices through total degree \(a\) in the second group. Here \(t=5P(X)/2\) takes its sign from the level containing \(X\), and can be written as \(5(P(X)\mp P(Y))/4\) according to the two levels. Thus all columns are symmetric rational expressions and, at every odd prime, are polynomials with denominators that are powers of 2. To express a symmetric polynomial using the sum and product, group the monomials into diagonal terms and multiples of \((XY)^i(X^k+Y^k)\). The power sums satisfy the recurrence with initial values \(2,X+Y\) and coefficients \(X+Y,-XY\). Integrality follows from the scaling by \(\xi\). Let \(D_\pm\) be the discriminants of the monic polynomials defining the two levels. In the derivative product, exchanging the order of the differences between the roots of \(aX^g+sb\) and the roots on the two levels yields \[
 |D_\pm|=a^a |C|^{b-1}\prod_{T^g=-sb/a}|P(T)\mp C|\le2a^a.
\] Since \(P(T)=s(g/a)T^b\) and \((g,b)=1\), the product is the difference of two numbers of modulus at most 1. For roots \(x_1,\ldots,x_a\), the determinant with rows \((1,x_i,\ldots,x_i^{a-1})\) equals \(\prod_{i<j}(x_j-x_i)\), by factoring the differences and comparing the coefficient of \(\prod_j x_j^{j-1}\). Its square is the discriminant, also the product of derivatives at the roots up to sign. Before combining the cross-group columns, evaluate first in one variable and then in the other. Each evaluation uses \(a\) copies of a level matrix, so the absolute value of the squared determinant is \(|D_+D_-|^a\). For each off-diagonal pair, before scaling by powers of 5 the change to sum and \(t\) times difference has determinant \(-2t\), giving a factor \(4|t|^2\) in the squared modulus. For the within-group construction, the matrix on each level is the symmetric square, with determinant exponent \(a+1\). For a triangular change of basis with diagonal \(d_i\), the diagonal on symmetric tensors consists of \(d_i d_j\) for \(i\le j\), whose product is \((\prod_i d_i)^{a+1}\). This proves the formula for an invertible matrix by elimination, since a row exchange \((u,v)\mapsto(v,u)\) is obtained by replacing \(u\) by \(u+v\), then \(v\) by \(u-v\), then \(u\) by \(u-v\), each time using the current entries. Combining the two levels contributes \(4|t|^2\) for each index pair. The number of high-degree pairs \(i+j'>a\) is at most \(\lfloor(a-1)^2/4\rfloor\), obtained by reversing the indices and counting sums at most \(a-3\). For either construction the first group contributes at most \(a(a+1)\lg5\). Combining columns contributes at most \(a(a+1)(2+\lg5)/2\), and the extra factors of 5 contribute at most \((a-1)^2\lg5/2\). Thus it suffices in both cases to take \[
 V=(a+1)(2+2a\lg a)+a(a+1)(1+2\lg5).
\] When both exponents are odd, use the integral lattice spanned by \(1,5T,\dots,5T^{a-1}\); integrality follows from that of \(\xi^2T\). The squared determinant is \(5^{2a-2}|\prod H'(T_i)|\). The three derivative factors have products of moduli \((4/5)^{b-1},(4/5)^l,\ a^a|\prod_{t^l=-sb/a}H(t)|\), respectively. The final quantity is again less than \(2a^a\) by \((l,b)=1\) and the same equidistribution around a root circle. Thus we take \[
 V=2(a-1)\lg5+1+a\lg a .
\]

\textbf{Collisions at odd primes.} If \(E/K\) is quadratic, write \((z^2)=I^2J\), with \(J\) squarefree. Here \(J\) is the squarefree part, independent of the projection ideal in Subsection~\ref{sub:6.7}. For \(x\in I^{-1}\) we have \(x^2z^2\in J\), so \(xz\) is integral. The squared determinant of the integral lattice \(O_K+zI^{-1}\) is \(4^{d_0}\Delta_K^2NJ\): the trace pairings on the two blocks \(1,z\) are orthogonal, and the determinant on the second block acquires the factor \(N_K(z^2)/(NI)^2\). For a place above a rational prime \(p'\), write \(v\) for the valuation normalized by \(v(p')=1\), so the integral valuation on its base field is \(ev\). At every place above 5, \(v_5(X)=-1/(2a)\), since otherwise there is a unique term of minimal valuation. Thus \(v_5(XY)=-1/a\), which forces \(a\mid e\). The exponents of 5 and 2 in \(NJ\) are at most the respective sums of residue degrees, bounded by \(d_0/a\) and \(d_0\) since \(\sum ef=d_0\). Fix a prime \(p'\ne2,5\) and a place of the splitting field above it. For each orbit field \(K_i\), the embeddings followed by reduction at this fixed place give maps on \(O_{K_i}\). For every prime above \(p'\) of residue degree \(f\) and ramification index \(e\), there are \(f\) distinct maps with that kernel, each repeated \(e\) times. To see this, introduce independent indeterminates \(x_i\) for an integral basis \(b_i\), diagonalize the characteristic polynomial of multiplication by \(\sum_i x_i b_i\) via the embeddings and reduce modulo \(p'\), then compute using the filtration by prime ideal powers. Each filtration quotient \(I/\mathfrak p I\) is isomorphic to the residue field, which is separable, so each of the corresponding \(f\) embeddings occurs once. Formal linear expressions distinguish the maps, yielding the stated multiplicities. Group the distinct reduction maps by \((\bar X+\bar Y,\bar X\bar Y)\) or \(\bar T\). Denote this partition of all distinct reduction maps by \(\mathcal G_{p'}\). A group of size \(b'\) produces a rank deficiency of at least \(b'-1\) in the column matrix modulo \(p'\), because all the columns agree within the group; the distinct embeddings of the direct product of residue fields are linearly independent by the invertibility of the embedding matrix. In an integral basis of the product ring the column matrix has integer entries and determinant of modulus \(h\). Its rank modulo the rational prime is unchanged on extending the residue field, by the minor criterion. If the deficiency is \(m\), perform row reduction over the prime field, lifting each operation to an integer matrix of determinant prime to \(p'\). The resulting \(m\) rows divisible by \(p'\) give \(m\le v_{p'}(h)\). On either level a root has \(X(X^g+s)\ne0\), and a multiple root must satisfy \(aX^g+sb=0\). This is impossible if \(p'\mid a\) or \(p'\mid b\) by coprimality, and if \(p'\mid g\) it would give \(X^g+s=0\). Otherwise the derivative of \(aX^g+sb\) is nonzero there, so the multiplicity is at most two. For the odd-odd polynomial \(H\) the same proof uses \(l\) in place of \(g\), since \(T(T^l+s)\ne0\) at each root and \(a-b=2l\). Suppose a factor of \(J\) belongs to a group containing a single reduction map. In the opposite-parity case, at least one root reduces to \(\bar w\). If all roots reducing to this value are in the chosen pair, then \(v(z^2)=v(5P(w)^2+4\tau)=2v_{p'}(y)\), so the ideal multiplicity cannot be odd. Otherwise two roots reduce to \(\bar w\), one outside the pair, while the other member of the pair reduces to a different value. Lifts of the same residue root lie on the same level, so either of the two roots reducing to \(\bar w\) can be paired with the other member. There are two or four lifts in total, so the ramification index \(e\) of the single map is even. The grouping here runs through all orbits in the product ring. A single map is supported on just one factor, since the coordinate idempotents take the values 0 and 1. Replacing the first root by the other lift while holding the second root fixed therefore preserves the orbit, the prime ideal and the valuation of the image of \(z^2\). Cancelling the common factor in \(25(w-X)(w-Y)\) proves equality of the two valuations of the first factor. Their sum is \(2v_{p'}(y)\) by the original equation, so each equals \(v_{p'}(y)\). Multiplying by \(e\) again gives an even value. The orbit of the chosen pair contains only pairs of distinct roots. If both members reduce to \(\bar w\), they are necessarily distinct lifts and are covered by the first case. When both exponents are odd, the grouping instead uses \(T\), and the derivative formula similarly bounds the multiplicity by two. For a unique lift, \(v(w^2-T)=2v_{p'}(y)\); for two lifts with a single reduction map, \(e=2\), and each valuation equals \(v_{p'}(y)\). Both contradict the assumed odd multiplicity. Consequently, every map belonging to this prime in \(J\) lies in a group of size at least two, and
\[
 v_{p'}(NJ)\le\sum_{\substack{U\in\mathcal G_{p'}\\ |U|\ge2}}|U|
 \le2\sum_{U\in\mathcal G_{p'}}(|U|-1)\le 2v_{p'}(h).
\]
Thus \(NJ\le 5^{d_0/a}2^{d_0}h^2\). Since the integral lattice above lies in \(O_E\), its squared determinant bounds \(\Delta_E\) from above. Combining the bounds gives \[
 \lg(\Delta_E/\Delta_K)\le H_1=V+3j+(j/a)\lg5.
\]

\subsection{A uniform formula for the first estimate}\label{a-uniform-formula-for-the-first-estimate}\label{sub:7.3}

Substitute \(V,H_1,D,j,r_*\) from Subsection~\ref{sub:7.2} into \[
 F=3+\left\lceil\frac{17}{32}H_1+6.09j+.529\frac{j+r_*}{2}
       +\lg((j+r_*+1)512aj)\right\rceil .\tag{2}
\] Use the rational upper endpoints of Subsection~\ref{sub:7.6} when evaluating the ceiling. When \(E=K\), take the subgroup of units congruent to 1 modulo 2. In the quadratic case \(E/K\), impose the same restriction on the group \(\mathcal V_0\) from the relative covolume argument. Denote its projected weighted base-2 logarithm lattice by \(\Lambda\), omitting the last place in the absolute case and retaining one place from each pair in the quadratic case. The index is at most \(2^d\le2^{2j}\), since the number of invertible residues modulo 2 does not exceed the total number of residues. Take \(\alpha=17/16\). For the base field use \(Z_K(\alpha)\le(1+\int_1^\infty t^{-\alpha}dt)^{d_0}\le17^j<2^{4.09j}\). In both Gaussian covolume estimates, \(\lg G_K(\alpha)\le0,\ -\lg\log2<.529\), and \(p\le p_0\le(j+r_*)/2\). The constant factors are at most 4. Hence \[
 \lg\{\det\Lambda\,(2p+1)256ad\}<F.
\] If a nonzero lattice vector is represented by \(\eta\), then \(\eta^2-1\ne0\) and belongs to \(4O_E\). As \(\eta\) is a unit, \(\eta-\eta^{-1}\in4O_E\). At each embedding \(\sigma\), put \(x_\sigma=|\lg|\sigma\eta||\). Then \(|\sigma(\eta-\eta^{-1})|\le 2^{x_\sigma}+2^{-x_\sigma}\le 2^{1+x_\sigma}\), with strict first inequality at a real place. Hence \(2^{2d}\le |N_{E/\mathbb Q}(\eta-\eta^{-1})|<2^{d+\sum_\sigma x_\sigma}\), giving \(d<\sum_\sigma x_\sigma\). Suppose the projected vector has supremum norm at most \(1/2\). In the absolute case, restoring the omitted coordinate using the zero sum of the weighted logarithms would make the right-hand side at most \(p\le d-1\). In the quadratic case, paired opposite coordinates make the right-hand side at most \(p<d\). Both are contradictions.

\subsection{The uniform formula for the additional 47 long tables}\label{the-uniform-formula-for-the-additional-47-long-tables}\label{sub:7.4}

In this subsection take the 47 pairs marked \texttt{fifth}. They satisfy \(36\le a\le85,\ b\ge5\) and \(g\) odd. Let \(c=[\tau=-1]\), and put \[
 R=4^{b-1}\frac{4^g a^{2a}+5^g(b^b g^g)^2}{5^{a-1}}.
\] This bounds \(|D_+D_-|\). Combining the products for the two levels in Subsection~\ref{sub:7.2} gives \(\prod_{T^g=-sb/a}(P(T)^2-C^2)\). As \(g\) is odd, the squared values remain equidistributed, and the triangle inequality gives \(R\). The same positive sign is used for both values of \(\tau\). At a place above 2 every root is integral by its monic level equation. Its reduction satisfies \(X^b(X^g+1)=0\), so each level has \(b\) roots of positive valuation and one lift of each of the \(g\) distinct nonzero residue roots. For a root of positive valuation, \(X^g+s\) is a unit and \(b v_2(X)=v_2(C)=1\). Replace the powers in the root-pair columns by \(R_i(X)=X^i\) if \(i<g\), and otherwise by \(X^{i-g}(X^g+s)\). This is a monic triangular change of basis in one variable and also on the symmetric and antisymmetric products; the reduction in degree does not affect integrality at 5. We have \(v_2(R_i(X))\ge(i-g)_+/b\), since the valuation of a root is either \(0\) or \(1/b\), using \(v_2(X^g+s)=1\) in the first case. Replace the constant column of the first group by 1. Wherever a second-group column exists, subtract its matching first-group column before dividing either column by a power of 2. In particular the constant column subtracted in the same-group case is 1. The valuations of \(t+1,t-1\) have sum \(1+c\). If unequal, the lesser one equals \(v_2(2)=1\), which would give a sum greater than 2. Thus \(v_2(t\pm1)=(1+c)/2\). The same lower bound holds upon subtracting 1 or 5 from \(\pm t,\pm5t\); hence the second group has an additional guaranteed valuation of \((1+c)/2\), including the special case \(i=j'=0\). Put \(y_{ij'}=(i-g)_++(j'-g)_+\). Each monomial product \(R_i(X)R_{j'}(Y)\) and its transpose has valuation at least \(y_{ij'}/b\). In the difference of the columns each coefficient has the additional valuation just proved. Divide the first column of this index pair by \(2^{\lfloor y_{ij'}/b\rfloor}\), and the second, if present, by \(2^{\lfloor y_{ij'}/b+(1+c)/2\rfloor}\). All resulting columns are integral. Away from 2 and 5 these operations preserve the column span over the local ring. The triangular substitutions have determinant one before the scalar factors are applied. Replacing the constant 5 by 1 removes \(2\lg5\) from the logarithm of the squared determinant. Summing over \(0\le i\le j'<a\), put \[
\begin{aligned} W_\tau&=(a+c)\lg R+\sum_{i,j'}\big(2[i+j'>0]\lg5-2\lfloor y_{ij'}/b\rfloor\big)\\ &+\sum_{i,j':\,c=1\ \mathrm{or}\ i<j'} \left(2+(1+2[i+j'>a])\lg5
 -2\lfloor y_{ij'}/b+(1+c)/2\rfloor\right).\end{aligned}
\] Take \(W=\max_\tau W_\tau\), so that \(\lg(\Delta_Kh^2)\le W\). Away from 2, continue to use the estimates of Subsection 7.2.

\subsubsection{Euler factors}\label{euler-factors}\label{sub:7.4.1}

Put \(\alpha=17/16,\ c_K=\prod_{\mathfrak p\mid2}(1-2^{-f_\mathfrak p})\). We prove that \[
 Z_0=\lg(Z_K(\alpha)c_K)\le .53d_0+1.6a+10.\tag{3}
\] Define \(\chi\) to vanish on multiples of 2 or 5; otherwise it equals 1 for residues \(1,4\) modulo 5 and \(-1\) for residues \(2,3\), with an additional factor \((-1)^{(m-1)/2}\) when \(\tau=1\). This is a completely multiplicative periodic function of period 20, with zero sum over a period. At an odd prime \(l\ne5\), \(C\) lies in the prime field if and only if \(\chi(l)=1\). Choose a primitive fifth root of unity \(\zeta\); then \(\zeta+\zeta^{-1}\) satisfies \(T^2+T-1=0\), whose discriminant is 5. It is fixed by the \(l\)-th power map exactly when \(\zeta^l=\zeta^{\pm1}\), that is, \(l\equiv\pm1\bmod5\). Fourth roots of unity determine the quadratic character of \(-1\) in the same manner, and the characters multiply because the nonzero squares form a subgroup of index two. Finite field extensions can be obtained by adjoining roots of irreducible factors.

Put \(\zeta_*=\sum_{(m,10)=1}m^{-\alpha}\), \(L_\chi=\sum_{m\ge1}\chi(m)m^{-\alpha}\), \(g_l=\tfrac12\lg[(1+l^{-\alpha})/(1-l^{-\alpha})]\), and \(\mathcal P=\{l\le2048\text{ prime},\,\chi(l)=1\}\). Absolute convergence gives Euler products. Bound the contribution per embedding for \(f\ge2\) by the degree-two contribution \(-\tfrac12\lg(1-l^{-2\alpha})\), since \(-\lg(1-l^{-f\alpha})/f\) decreases with \(f\). The degree-one contribution exceeds the degree-two contribution by \(g_l\). Therefore \[
 B=\tfrac12\lg(\zeta_*L_\chi)-\sum_{\mathcal P}g_l
\] is the total coefficient obtained by charging the degree-two cost for \(\chi=-1\) and primes in \(\mathcal P\), and the degree-one cost for all remaining odd primes \(l\ne5\). Also \(C_*=\tfrac12\lg(\zeta_*/L_\chi)=\sum_{\chi(l)=-1} g_l\).

The sum and product of the two reduction roots of a degree-one map lie in the prime field. If one root is not in the prime field, the two are interchanged by the \(l\)-th power map. Both roots are then simple. Otherwise \(X^g=-sb/a\) and \(X^{2b}=C^2/(X^g+s)^2\) would both be nonzero elements of the prime field, and \((g,2b)=1\) would force \(X\) to belong to the prime field. The absence of multiple roots when \(l\mid abg\) was already proved. Thus at each \(l\) there are at most \(a\) interchanged pairs. When \(\chi=-1\), such pairs must be cross-group, and when \(\chi=1\) they must be within-group. Their total contribution is at most \(aC_*\) for cross-group pairs or \(a\sum_{\mathcal P}g_l\) for within-group pairs. If both reduction roots lie in the prime field, then \(\chi=1\). At each prime in \(\mathcal P\), count the roots on the two levels, with multiplicity, as \(r_1,r_2\). A root at which the derivative vanishes is counted with one additional occurrence only. The cross-group contribution is \(r_1r_2g_l\), while the within-group contribution is \((\binom{r_1}2+\binom{r_2}2)g_l\), counting only distinct original roots. For \(s=-1\), the identity \(P_{-}(X)=(-1)^a P_+(-X)\) follows because \(g\) is odd, so the two levels may be interchanged but the multiplicities are unchanged. Each embedding of \(K\) determines a unique original pair in its orbit, and the sum and product recover that pair. Counting the entire set of admissible pairs therefore gives an upper bound for the number of reduction maps by Subsection~\ref{sub:7.2}. For each of the 47 pairs and each choice of \(\tau\), root enumeration in \path{local/cost.py} bounds the rational-root contribution by 10. The largest computed upper endpoint, rounded up to three decimal places, is 1.237 at \((67,6)\). It gives \(B\le .53\) for each sign, \(C_*\le1.2\) for \(\tau=1\), and \(\sum_{\mathcal P}g_l\le1.2\) for \(\tau=-1\). To check these inequalities, put \(T=2^{48}\) and \(x_m=\lfloor Tm^{-17/16}\rfloor\). Four successive integer square roots of \(\lfloor T^{16}/m\rfloor\), followed by integer division by \(m\), give \(x_m\). Sum through \(N=10^4\) using endpoints \(x_m/T,(x_m+1)/T\), reversing them for a negative summand. Use \(16N(x_N+1)/T\) for the zeta tail and \(20/N\) for the absolute value of the signed character tail by summation by parts over periods of length 20. Remove the factors at 2 and 5 from the zeta bound. Use lower endpoints for the subtracted \(g_l\) in \(B\) and upper endpoints for positive contributions. Subsection~\ref{sub:8.6} gives the logarithm procedure, here with 108 fractional bits and 48 squarings. At 5 the sum of residue degrees is \(\le d_0/a\le a\), so the contribution is at most \(.4a\). At 2, multiplication by \(c_K\) makes the factor at most 1. This proves (3).

\subsubsection{Joint treatment of the relative discriminant and unit index at 2}\label{joint-treatment-of-the-relative-discriminant-and-unit-index-at-2}\label{sub:7.4.2}

In the quadratic case take all units in \(\mathcal V_0\) satisfying \(v_2(\eta-1)\ge1/2\), and denote the index by \(I_U\). Define \[
 H_2=W+2d_0+4a+(d_0/a)\lg5 .
\] For the local lattice with basis \(1,z\), at \(\mathfrak p\mid2\) charge the integer exponent \(2e+v_\mathfrak p(z^2)\), without first removing squares. Here \(v_\mathfrak p\) is the integral valuation of the base field and \(v_2=v_\mathfrak p/e\). The total contribution at 2 is at most \(2d_0+4a\). Indeed, if \(w\) is even, there are \(b\) small roots on each level, each satisfying \(v_2(w-X)=1/b\). If \(w\) is odd, at most one lift of the residue root 1 on each level contributes, since \(g\) is odd. On either level \(v_2(P(w)\mp C)\le2\). Otherwise \(v_2(P(w)\mp C)>2\) gives \(v_2(5P(w)/2\mp t)>1\), so \(5P(w)/2\) is an odd integer because \(t^2=\pm5\) is a unit. The difference between this integer and \(\pm t\) has valuation exceeding 1, while the other difference has valuation at least 1, giving a difference of squares of valuation greater than 2, contrary to \(t^2=\pm5\) and the congruence of odd squares modulo 8. Each root occurs in at most \(a\) distinct pairs. To pass to the discriminant cost, choose a place above 2 in the splitting field. Each \(\mathfrak p\mid2\) gives \(ef\) embeddings with valuation \(v_2(\sigma z^2)=v_{\mathfrak p}(z^2)/e\) by the reduction-map argument of Subsection~\ref{sub:7.2}, valid also at 2. Summing over embeddings gives \(\sum f v_{\mathfrak p}(z^2)\), at most \(a\) times the sum of \(v_2(w-X)\) over the two levels, hence at most \(4a\). Using the preceding bounds away from 2 yields \(\lg(\Delta_E/\Delta_K)\le H_2\).

By Subsections~\ref{sub:6.7} and~\ref{sub:6.8}, the actual discriminant contribution at \(\mathfrak p\mid2\) is \(f\delta_{\mathfrak p}\), where \(q=2^f=N\mathfrak p\) and \(e=v_{\mathfrak p}(2)\). Write \(\delta=\delta_{\mathfrak p}\). If \(\delta\ge e\), the congruence is automatic. Otherwise put \(l=\lceil(e-\delta)/2\rceil\). The local index is at most \(q^l(1+1/q)\) and the initial discriminant exponent is reduced by at least \(2e-\delta\).

Offset \(\lg I_U-\lg c_K\) against the reduction in the relative discriminant bound. The remaining cost at each place is at most \(A_f=\lg((q+1)/(q-1))\), since for \(\delta<e\), \[
 l-\frac{17}{32}(2e-\delta)
 \le\frac{e-\delta+1}{2}-\frac{17}{32}(2e-\delta)
 \le\frac{1-e}{2}\le0.
\] If one or both roots have positive valuation, then \(v_2(XY)\) is \(1/b\) or \(2/b\). As \(XY\in K\), this gives \(b\mid2e\) and \(e\ge b/2\ge5/2\), hence \(e\ge3\). In this case the difference above is at most \(-1\), and \(A_f<1.6\). If \(\delta\ge e\), the contribution \(-\lg(1-1/q)\le1\) suffices. Consequently, in both cases with a small root the cost at each place is at most \(f\). These primes have at most \(2ab\) embeddings in total, by counting \(2b\) small roots with at most \(a\) partners each. Thus \(\sum f\le(2/b)\sum ef\le 4a\) over these primes.

When both roots are units and \(f\ge5\), use \(A_f\le.02f\), since \((33/31)^{10}<2\). For the remaining \(f\le4\), count the unordered root pairs from the embeddings. If both reduction roots belong to the field of \(q\) elements, each nonzero residue on either level has at most one lift, giving at most \(\binom{2(q-1)}2\) original root pairs. If they are interchanged by the \(q\)-th power map, the residues lie in the field of size \(q^2\) and form \((q^2-q)/2\) possible unordered pairs outside the field of size \(q\). Each residue has at most two lifts, so there are at most \(2(q^2-q)\) original pairs. Each prime ideal supplies at least \(f\) embeddings, so the total contribution is at most \[
 \sum_{f=1}^4 \frac{\binom{2(q-1)}2+2(q^2-q)}{f}A_f<90
\] The function \texttt{basics} in \path{local/cost.py} verifies this inequality using integers. Combining the bounds yields \[
 \lg I_U-\lg c_K+\tfrac{17}{32}\lg(\Delta_E/\Delta_K)
 \le \tfrac{17}{32}H_2+.02d_0+4a+90. \tag{4}
\]

\subsubsection{Combined costs and a uniform value of F}\label{combined-costs-and-a-uniform-value-of-f}\label{sub:7.4.3}

In the quadratic case put \(v=(d_0-r)/2,\ p_0=(d_0+r)/2\). Using (3), (4) and the relative covolume estimate, an upper bound for \(\lg((2p+1)256ad\det\Lambda)\) is \[
 2-r+\frac{17H_2}{32}+.02d_0+4a+90+.53d_0+1.6a+10+
 .529p_0-2.651(17/16)v+\lg((2p_0+1)512ad_0).
\] The coefficient of \(d_0\) is \(17/16+.53+.02+.529/2-2.651\cdot17/32=.46865625<.47\). Taking \(r\le a,\ d_0/a\le a\), the remaining coefficient of \(a\) is at most \(4+1.6+17/8+17\cdot2.322/32-1+.529/2+2.651\cdot17/32<10\). The constants and the final term together are less than \(102+42<160\), using \(a\le85\). In the absolute case, impose the congruence modulo 2; the index is at most \(2^{d_0}c_K\). From the absolute Gaussian covolume estimate, using \(\lg G_K\le-(\alpha-1)r-2.651\alpha v\) and \(2\alpha(\alpha-1)<1\), the same quantity is bounded above by \[
 \tfrac{17W}{32}+.53d_0+1.6a+10-\tfrac1{16}d_0+
 .529p_0-.651(17/16)v+\lg((2p_0-1)256ad_0).
\] The coefficient of \(d_0\) is less than .39 and that of \(r\) is less than 1, both within the preceding bounds. Thus for either case it suffices to take \[
 F=161+10a+\left\lceil\tfrac{17}{32}W+.47a^2\right\rceil .\tag{5}
\] In either case \(\|v\|_\infty>1/2\) for every nonzero \(v\in\Lambda\). In the absolute case the preceding argument applies. In the quadratic case let \(\eta\) represent \(v\). At each place above 2, put \(\delta_u=v_2(u-1)\) for \(u=\eta,\eta^2\). Since \(u+1=(u-1)+2\), we have \(v_2(u^2-1)\ge\delta_u+\min(\delta_u,1)\). Thus \(v_2(\eta-1)\ge1/2\) gives \(v_2(\eta^2-1)\ge1\) and \(v_2(\eta^4-1)\ge2\). If \(\|v\|_\infty\le1/2\), then \(|\eta^2-\eta^{-2}|\le2-1/2\) at the real embeddings and at most \(2+1/2\) at the complex embeddings. This is a nonzero algebraic integer which, when multiplied by a unit, equals \(\eta^4-1\); its norm has absolute value at least \(4^d\), a contradiction.

\subsection{From the covolume bound to the height, including D=16}\label{from-the-covolume-bound-to-the-height-including-d16}\label{sub:7.5}

We apply the first row of the interpolation theorem proved in Section~\ref{sec:10}. The proof there uses only the root pair, the recurrence, and the lattice hypotheses stated in Subsection~\ref{sub:10.1}. In particular it applies when \(D=16\). Both choices of \(D\) in Subsection~\ref{sub:7.2} are multiples of four and satisfy \(2a\le D\), \(d<D\), and \(p+1\le D/4\). At every real embedding of \(K\) the two roots are real or conjugate and have modulus less than two, so \(z^2>0\) for \(w>20\). The extension by \(\sqrt5\) has degree at most two over \(E\). Subsections~\ref{sub:6.1} and~\ref{sub:6.6} give full rank in the absolute and quadratic cases respectively. The congruence subgroups have finite index by the local counts above. In either case Subsections~\ref{sub:7.3} and~\ref{sub:7.4} give the required bounds
\[
 (2p+1)256ad\det\Lambda<2^F,\qquad
 \|v\|_\infty>1/2\quad(0\ne v\in\Lambda).
\]
With \(C=8\), \(h=.350\), and \(J_0=3.48\), inequality~(1) of this section is exactly \(k_0>2B(k_0)+\lg k_0+8\) of Subsection~\ref{sub:10.1}. Its conclusion and Subsection~\ref{sub:10.8} give the asserted bounds on \(k,n\), and \(a\log w\).

For instance, \((a,b)=(2,1),(3,1)\) both give \(D=16\), with \((F,k_0)=(81,408),(52,400)\), respectively. At this dimension (1) is equivalent to the integer comparison
\[
 2^{k_0-2F-46}400^8>87^8 k_0^{25}.
\]
The exponents on 2 are 200 and 250. In each case the inequality holds even with the right side multiplied by \(17/10\). Thus the respective values of \(u\) are 409 and 402.

\subsection{Reproducible numerical evaluations}\label{reproducible-numerical-evaluations}\label{sub:7.6}

In a fresh copy of the extracted archive run \texttt{python3 -B unpack.py} followed by \texttt{python3 -B prepare.py}. The script \path{run.sh} already includes both steps. For each row of \path{local/keys.tsv}, \path{local/cost.py} uses the group and the reduced exponents to compute \(D,F,k_0,u\). The fourth column records the comparison exponent \(u_{\rm old}\). It is used only after \(u\) has been computed. The output \path{local/new.tsv} includes both integers and their difference. The group label distinguishes the two copies of a repeated key.

The fixed-point denominator is \(M=2^{48}\). The function down normalizes \(X=x/y\) to \([1,2)\), truncates downward at 108 bits, and successively squares and renormalizes according to whether the result reaches 2. At each step the exponent is doubled and the corresponding indicator is added, while the mantissa is rounded downward. Inductively \(2^e h/2^{108}\le X^{2^i}\), and at the end \(h\ge2^{108}\), so down is a lower bound for \(M\lg X\). Taking the reciprocal and then negating gives an upper bound. For \(n^{-17/16}\), divide \(M^{16}/n\) using integers, take four successive integer square roots, then divide by \(n\); this gives precisely \(\lfloor M n^{-17/16}\rfloor\). The character series and ordinary series are truncated at 10000. For the former, each period sums to zero, so partial sums in the tail have absolute value at most 20 and summation by parts bounds the tail by \(20/10000\). For the latter, use the integral tail \(16N N^{-17/16}\). All errors are bounded term by term. A lower bound for \(\lg\pi\) follows from the alternating series for \(4(\arctan(1/2)+\arctan(1/3))\), and \(\log2\) is bounded using \(2\operatorname{artanh}(1/3)\). The program need only select \(k_0\) satisfying (1), irrespective of whether it is minimal.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Range of calculation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Opposite parity, \(2\le a\le1659\) & 1658 numerators; maximum \(k_0=144665049\), attained at 1659 \\
Both odd, \(3\le a\le2771\) & 1385 numerators; maximum \(k_0=112747\), attained at 2771 \\
\((2,1)\) & \(D=16,F=81,k_0=408,u=409\) \\
\((3,1)\) & \(D=16,F=52,k_0=400,u=402\) \\
Final 47 pairs & Improvement of at least 95 over the respective comparison heights, with the smallest improvement at \((85,6)\) \\
All long tables & 613 tables, 611 distinct keys; the minimum difference from the comparison bound is 0, at \((3,1)\) \\
\end{longtable}

The uniform proof uses the relative covolume estimate whenever \([E:K]=2\). In the comparison data for the final 47 pairs, 15 rows carry the label \texttt{relative}, four carry \texttt{relative5}, and 16 carry \texttt{relative6}. The same proof covers all 35 of these rows.

For each physical table, \path{supplement/join.py} multiplies the initial modulus, the prime factors of the prefix and the successive primes of the long table to obtain \(D_{\rm div}\). The minimum of \(\lfloor\lg(D_{\rm div}-13)\rfloor-u\) over the first 533 tables is 500 at \((15,1)\). Over the next 33 it is 8951 at \((33,16)\), and over the last 47 it is 232 at \((85,6)\). For this last pair the comparison and the divisibility estimates give, respectively,
\[
 u_{\rm old}-u=198479-198384=95,\qquad
 \lfloor\lg(D_{\rm div}-13)\rfloor-u=198616-198384=232.
\]
The earlier exponents are tabulated or recalculated in \path{supplement/first566.py} and \path{supplement/prior.py}. The divisibility argument uses only the new values.

\section{Euler-factor sums of the base field and the Archimedean contribution}\label{sec:8}\label{euler-factor-sums-of-the-base-field-and-the-archimedean-contribution}

\subsection{Statement of the estimates}\label{statement-of-the-estimates}\label{sub:8.1}

Assume that \(1660\le A\le2480\), \(B\ge926\), \(1\le G=A-B\le734\), \(G\) is odd, and \((A,B)=1\). Write \[P(T)=T^A+sT^B,\quad C^2=-4\tau/5,\quad s,\tau\in\{-1,1\},\qquad K=\mathbb Q(X+Y,XY),\] where \(X\ne Y\) are roots of \(P=\pm C\). A same-side pair has both roots on one side, and a cross-side pair has one root on each side. Write \(d_0=[K:\mathbb Q]\), \(\lg=\log_2\), and \(u=33/32\).

We prove \[\lg Z_K(u)<.406d_0+184000,\qquad Z_K(u)=\sum_{0\ne I\subseteq O_K}(NI)^{-u},\] where the sum is over nonzero integral ideals. The computation below treats the primes \(p\le97\) separately, thereby avoiding cumulative deductions at multiple residue-degree levels and the corresponding truncations. The Euler-factor certificate \path{high/euler.py} establishes the desired numerical bounds without using precomputed tables or logs. The following comparison also gives the values obtained by an alternative layered estimate, verified in Section 8.8. The last two columns give integral upper bounds for the constant term.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(\tau\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Slope bound (layered)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Slope bound (separate small primes)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Constant (layered)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Constant (separate small primes)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-1\) & .404497190 & .404547257 & 183707 & 175129 \\
\(+1\) & .404412785 & .404427295 & 183685 & 175098 \\
\end{longtable}

\subsection{Contribution of a residue-field embedding}\label{contribution-of-a-residue-field-embedding}\label{sub:8.2}

We use the unique factorization of integral ideals into prime ideals, the identity \(\sum_{\mathfrak p\mid p}e_{\mathfrak p}f_{\mathfrak p}=d_0\), and reduction of embeddings, as established for the number-field lattices above. Here \(e\) and \(f\) denote the ramification index and residue degree. Set \[b_{p,j}=-\frac1j\lg(1-p^{-ju}).\] The contribution at \(p\) is \(\sum_{\mathfrak p\mid p}fb_{p,f}\). Since \(b_{p,j}\) is decreasing in \(j\), the series is bounded by \(d_0\lg\zeta(u)\), where \(\zeta(u)=\sum_{n\ge1}n^{-u}\). Equivalently, for each \(\mathfrak p\) we allocate \(b_{p,f}\) to each of its \(f\) distinct residue-field embeddings. Using \(-\log(1-z)=\int_0^z(1-t)^{-1}dt\le z/(1-z)\) and \(\log2>2/3\), we obtain \[b_{p,j}<\frac3{2j(p^j-1)}.\tag{1}\]

Fix a place above \(p\) in the splitting field. Take an integral basis \(a_i\) of \(K\) and independent indeterminates \(u_i\). Reduce modulo \(p\) the characteristic polynomial of multiplication by \(\sum u_i a_i\). In characteristic zero its roots are the images under the \(d_0\) embeddings. Alternatively, after reduction, filter by the powers of each \(\mathfrak p\). Each successive quotient is a one-dimensional space over the residue field, so the \(f\) distinct residue-field embeddings occur in each layer, over \(e\) layers. The indeterminates distinguish the images of different maps. Comparing the two factorizations shows that each residue-field embedding comes from a characteristic-zero embedding. Extend the latter to the splitting field. The sum and product of two roots uniquely determine their unordered pair, and each pair in that orbit determines the corresponding embedding of \(K\). The same-side or cross-side condition is preserved, and the original pair consists of distinct roots. Thus each residue-field embedding can be assigned a distinct unordered pair of characteristic-zero roots. Only embeddings of \(K\) are counted here, without the additional choice of the square root \(z\).

\subsection{Odd primes}\label{odd-primes}\label{sub:8.3}

First let \(p\ne2,5\) and \(q=p^j\). The two sides have \(2A\) distinct characteristic-zero roots: a nonzero critical point satisfies \(T^G=-sB/A\), and its critical value has modulus at most \(G/A<1/2<|C|\). All roots at the chosen place are units, since either positive or negative valuation would contradict \(v(C)=0\). After reduction the two sides have no common root, and each side has at most one double root and no root of higher multiplicity. At any reduced root both \(T\) and \(P(T)\) are nonzero. If \(p\mid AB\), one of the derivative terms is nonzero; if \(p\mid G\), then \(TP'=AP\ne0\). Otherwise the nonzero derivative roots satisfy \(AT^G+sB=0\) and are simple. On a fixed side, \(P(T)=s(G/A)T^B\) determines \(T^B\); since \((B,G)=1\), the root in question is unique.

For a residue-field embedding of degree \(j\), the sum and product of the reduced roots lie in \(\mathbb F_q\), since for \(p\ne5\) one may clear powers of 5 in the denominators before reduction. Every element of a finite field with \(q\) elements is a root of \(T^q-T\), whose derivative is \(-1\); the Frobenius map is injective and therefore bijective. Hence the \(q\)-power Frobenius fixes the unordered reduced pair. There are two cases.

\begin{itemize}
\tightlist
\item
  If both residue roots are fixed individually, then \(C\in\mathbb F_q\). Let \(R_\pm\) denote the numbers of distinct residue roots on the two sides in this field. For an ordered pair of different roots on the same side, write the roots as \(X_0,\lambda X_0\). Then \[U+V=1,\qquad \lambda^A U+\lambda^B V=1,\qquad U=X_0^A/(\pm C),\quad V=sX_0^B/(\pm C).\] If the coefficient matrix were singular, we would have \(\lambda^A=\lambda^B=1\), hence \(\lambda=1\), a contradiction. The choice of \(\lambda\) and of the side determines \(X_0\). If the two sides yielded the same \(\lambda\), the ratio \(y\) of their first roots would satisfy \(y^A=y^B=-1\) and \(y^G=1\). This would give \(-1=(-1)^G=(y^G)^A=1\), impossible for odd \(p\). Consequently \[R_+(R_+-1)+R_-(R_--1)\le q-2.\] Each \(R_\pm\le1+\sqrt q\). Counting multiplicities gives \(T_\pm\le R_\pm+1\), whence \[T_+^2+T_-^2\le q+3(R_++R_-)\le q+6\sqrt q+6\le q+8\sqrt q+16.\] Both the cross-side count \(T_+T_-\) and the same-side count \(\binom{T_+}2+\binom{T_-}2\) are at most half of the last upper bound.
\item
  If the two residue roots are interchanged, they form an orbit of length two. Since \(P(T)^2+4\tau/5\) is defined over the prime field, the two roots have the same multiplicity, say \(h=1,2\). The orbit contains \(2h\) characteristic-zero roots and gives at most \(h^2\) pairs. Only when \(h=2\) does this exceed the count of one pair per two roots, and then the excess is 2. There can be at most one such orbit. The total is therefore at most \(A+2\le2482\). In particular, even when \(C\) is not in the prime field, one must retain the degree-one embeddings arising from this interchange.
\end{itemize}

Put \(L_p=p+8\lfloor\sqrt p\rfloor+24\). The number of degree-one embeddings is at most \(2500+\mathbf1_{C\in\mathbb F_p}L_p/2\). For arbitrary \(j\) the number is at most \(q+2500\), since \(8\sqrt q\le q+16\) implies \((q+8\sqrt q+16)/2\le q+16\).

For \(p=5\), normalize \(v(5)=1\). Since \(v(C)=-1/2\), both roots have valuation \(-1/(2A)\). As \(XY\in K\), it follows that \(A\mid e\). By (1), the contribution per unit of \(ef\) is at most \(3/(8A)<.001\).

\subsection{The prime 2}\label{the-prime-2}\label{sub:8.4}

Normalize \(v(2)=1\). We have \(v(C)=1\), so each root has valuation 0 or \(1/B\). If the chosen pair contains a root of positive valuation, then \(v(XY)\) is \(1/B\) or \(2/B\), which implies \(e\ge B/2\). By (1), the contribution per unit of \(ef\) in this case is less than \(3/B\le3/926<.004\). If \(f\ge6\), then \(b_{2,f}\le b_{2,6}<3/(12\cdot63)<.004\).

It remains to consider pairs of two unit roots with \(j=f\le5\). Each side reduces to \(T^B(T^G+1)\), and since \(G\) is odd, every nonzero residue root on each side is simple. Thus each nonzero residue value has at most two characteristic-zero lifts. Put \(q=2^j\). Roots individually fixed by the \(q\)-power Frobenius give at most \(\binom{2q}2\) pairs. Interchanged roots lie in \(\mathbb F_{q^2}\); there are at most \(q^2/2\) orbits of length two, each giving at most four pairs. The total is at most \(4q^2\); this contribution is bounded separately using (1).

\subsection{Summation after removing the small primes}\label{summation-after-removing-the-small-primes}\label{sub:8.5}

Define \[\chi_\tau(n)=\begin{cases}0,&(n,10)>1,\\\epsilon_5(n)\,(-1)^{[\tau=1](n-1)/2},&(n,10)=1,\end{cases}\] where \(\epsilon_5(n)=1\) if \(n\equiv\pm1\pmod5\), and \(-1\) otherwise. The set \(\{\pm1\}\) of nonzero classes modulo 5 and the set \(\{1\}\) of odd classes modulo 4 are subgroups of index two; thus \(\chi_\tau\) is completely multiplicative. It has period 20; multiplication by 17 permutes the residue classes and reverses the sign, so its sum over a period is zero. For odd primes \(p\ne5\), the condition \(C\in\mathbb F_p\) holds exactly when \(\chi_\tau(p)=1\). To see this, take a primitive fifth root of unity \(\xi\) and put \(h=\xi+\xi^{-1}\). Then \(h^2+h-1=0\) and \((2h+1)^2=5\). The element \(h\) is fixed by the \(p\)-power Frobenius exactly when \(\xi^p=\xi^{\pm1}\), because the two roots of \(T^2-hT+1\) are \(\xi,\xi^{-1}\). A primitive fourth root of unity similarly gives the criterion \(p\equiv1\bmod4\) for \(-1\) to be a square. Every nonzero square has exactly two square roots, so the nonzero squares form a subgroup of index two. Multiplying the square characters proves the assertion.

Let \(Z,W_\tau\) denote the positive numbers obtained from the Euler products of \(\zeta(u)\) and \(\sum_{n\ge1}\chi_\tau(n)n^{-u}\) by retaining only \(p>97\). Absolute convergence justifies multiplication over primes. In \(\tfrac12\lg(ZW_\tau)\) the contribution at a split prime (\(\chi_\tau(p)=1\)) is \(b_{p,1}\), and at any other prime is \(b_{p,2}\). At each \(p>97\), start with \(d_0b_{p,2}\) and then add the increment \[D_p=b_{p,1}-b_{p,2}=\tfrac12\lg\!\left(\frac{1+p^{-u}}{1-p^{-u}}\right)\ge\frac{p^{-u}}{\log2}\] for each degree-one embedding. Here \(\log((1+x)/(1-x))=2\int_0^x(1-y^2)^{-1}dy\). Put \(T=2^{44}\), \(x_p=\lfloor Tp^{-u}\rfloor\) and \(k=1.4426\), so that \(k\log2<1\). The increments for interchanged roots at all \(p>97\) are bounded by \(2500\lg Z\), since \(D_p\le b_{p,1}\). If the prime is split and \(p\le M=11000000\), one can deduct \((d_0-L_p/2)_+D_p\) from \(d_0b_{p,1}\). This deduction is bounded below by \((d_0-L_p/2)kx_p/T\), which is allowed to be negative. For the remaining split primes use \(d_0b_{p,1}\) directly. In fact \(d_0b_{p,2}+\min(d_0,L_p/2)D_p=d_0b_{p,1}-(d_0-L_p/2)_+D_p\). This accounts for all individually fixed roots, with the interchange increments already charged separately.

Let \(\mathcal P=\{p:3\le p\le97,\ p\ne5\text{ prime}\}\), and \(\mathcal S_\tau=\{p:97<p\le M,\ p\text{ prime},\ \chi_\tau(p)=1\}\). Accounting for (1) and the contribution at small primes with \(f\ge6\), set \[C_0=.005+\sum_{p\in\mathcal P}\frac{1}{4(p^6-1)},\qquad C_1=\sum_{j=1}^5\frac3{2j}\left(\frac{4\cdot4^j}{2^j-1}+\sum_{p\in\mathcal P}\frac{p^j+2500}{p^j-1}\right).\] We obtain the upper bound \[\left(C_0+\tfrac12\lg(ZW_\tau)-\frac{k}{T}\sum_{p\in\mathcal S_\tau}x_p\right)d_0+C_1+2500\lg Z+\frac{k}{2T}\sum_{p\in\mathcal S_\tau}x_p L_p. \tag{2}\]

\subsection{Rigorous numerical enclosures}\label{rigorous-numerical-enclosures}\label{sub:8.6}

The program takes five successive integer square roots of \(\lfloor T^{32}/n^{33}\rfloor\), each rounded down. For every nonnegative integer \(m\), the inequalities \(m^2\le\lfloor y\rfloor\) and \(m^2\le y\) are equivalent; thus the result is exactly \(x_n=\lfloor Tn^{-u}\rfloor\). Up to \(N=10^5\), the terms of the zeta sum are bounded above by \((x_n+1)/T\). Its tail is at most \[\int_N^\infty y^{-u}dy=32N\cdot N^{-u}\le32N(x_N+1)/T.\] Each term of the initial part of the character sum is bounded above by \((\chi_\tau(n)x_n+[\chi_\tau(n)>0])/T\). The partial sums starting at \(N+1\) have absolute value at most 20; expressing each coefficient as the difference of successive partial sums, the tail has absolute value at most \(20(N+1)^{-u}<20/N\). Removing the factors for all \(p\le97\) multiplies the two upper bounds by \[1-x_p/T,\qquad 1+(-\chi_\tau(p)x_p+[\chi_\tau(p)<0])/T,\] respectively. Both multipliers are positive upper bounds for the corresponding exact factors. In the sieve, each prime \(p\) marks \(p^2,p^2+p,\ldots\le M\). Since every composite has a least prime divisor at most its square root, it has already been marked when its turn is reached. This gives \(726517\) primes, including 2 and 5.

For a lower bound on the binary logarithm of a positive rational \(y\), choose \(e\) from the bit lengths of its numerator and denominator and adjust it until \(1\le y/2^e<2\). Initialize \(v=\lfloor 2^{64}y/2^e\rfloor\). At each step double \(e\), replace \(v\) by \(\lfloor v^2/2^{64}\rfloor\), and, if the latter is at least \(2^{65}\), halve \(v\) with downward rounding and increase \(e\) by one. After \(j\) steps one always has \[1\le v/2^{64}<2,\qquad 2^e v/2^{64}\le y^{2^j}.\] Consequently \(e/2^j\le\lg y\); the upper bound is obtained by negating the lower bound for the reciprocal. Take \(j=30\). In (2) only logarithms with positive coefficients need upper bounds; the other terms are computed as exact fractions. Finally, and only then, round the slope upwards after multiplying by \(10^9\), and round the constant term upwards to an integer.

\subsection{Archimedean factors and their application}\label{archimedean-factors-and-their-application}\label{sub:8.7}

Take \(u=33/32\), with \(r\le A\) real places, \(v=(d_0-r)/2\) complex places, and at most \(p_0\le(d_0+r)/2\) unit coordinates. Write \[G_K(u)=\left(\pi^{-u/2}\Gamma(u/2)\right)^r\left((2\pi)^{-u}\Gamma(u)\right)^v,\qquad \Gamma(y)=\int_0^\infty t^{y-1}e^{-t}dt.\] The real factor is \(\int_{\mathbb R}|x|^{u-1}e^{-\pi x^2}dx\). Squaring the unweighted integral and passing to polar coordinates gives \(2\pi\int_0^\infty x e^{-\pi x^2}dx=1\); integration by parts gives the second moment \(1/(2\pi)\). Apply \(z^{1/64}\le1+(z-1)/64\) to \(z=x^2\) to obtain the upper bound 1 for the real factor.

For the complex factor, use the alternating Taylor expansion of \(e^{-t}\) through degree 12 as an upper bound on \([0,1]\), and bound \(t^{1/32}\) by \(1+(t-1)/32\) on \([1,\infty)\). Consequently \[\Gamma(u)\le\sum_{j=0}^{12}\frac{32(-1)^j}{(32j+33)j!}+\frac{33}{32\exp(1)}.\] Bound \(\exp(1)\) below by \(\sum_{j=0}^{11}1/j!\). The identity \(\pi/4=\arctan(1/2)+\arctan(1/3)\) follows from the tangent addition formula, since both angles lie in \((0,\pi/4)\) and the tangent of their sum equals 1. Integrating the ten-term geometric expansion of \(1/(1+t^2)\), whose remainder is nonnegative, gives lower bounds for the two terms. Also \[l=2\!\sum_{j=1,3,\ldots,13}\!\frac{1}{j3^j}<\log2\le l+\frac9{4\cdot15\cdot3^{15}},\] by the seven-term expansion of \(2\int_0^{1/3}(1-t^2)^{-1}dt\) and its remainder. The numerical certificate verifies \(k\log2<1\) as well as \[\lg(2\pi)\ge\frac{2847022253}{1073741824}>2.65149,\quad -\lg\log2\le\frac{567758593}{1073741824}<.52878,\quad \lg\Gamma(u)\le-\frac{2446493}{134217728}<-.018.\] With \(c=2.65149u+.018\), \(h=.52878\), we have \[-r-p_0\lg\log2+\lg G_K(u)\le-\frac{c-h}{2}d_0+\left(\frac{c+h}{2}-1\right)r\le-1.110d_0+A.\] Combining this with (2) gives \(-.704d_0+184000+A\). In the absolute case \(d=d_0\), adding \(d/4\) leaves a linear term \(-.454d\le-.445d\). In the quadratic case \(d=2d_0\), the linear term is \(-.352d\). These are the required contributions in the height estimate of the succeeding section. The lower bound \(B\ge926\) suffices in both ranges.

\subsection{Alternative layered summation}\label{alternative-layered-summation}\label{sub:8.8}

For completeness, an independent layered estimate gives the other bounds in the table. Let \(\mathcal N_j=\sum_{\mathfrak p\mid p,\ f\le j}f\) be the cumulative number of residue-field embeddings, and put \(g_j=b_{p,j}-b_{p,j+1}\). At every odd prime \(p\ne5\), telescoping gives \[\sum_{\mathfrak p\mid p}fb_{p,f}=\sum_{j\ge1}\mathcal N_jg_j.\] The deductions at different levels can therefore be made simultaneously. At a nonsplit prime, the contribution of level one is bounded by \(2654g_1\), and the remaining levels have baseline \(d_0b_{p,2}\). At a split prime \(p\le M\), the first-level contribution is at most \(\min(d_0,L_p/2)g_1+2654g_1\), so one may deduct \((d_0-L_p/2)t_1\) from the split-prime baseline after charging the interchange term, with \(0\le t_1\le g_1\). The total of the \(2654g_1\) terms is at most \(2654\lg\zeta(u)\). For levels 2 through 5 use \[2\mathcal N_j\le C_j=\sum_{i=1}^j(p^i+8\lfloor\sqrt{p^i}\rfloor+24+5308)\] and deduct only when \(p\le97,C_j\le10^6\). Given a lower bound \(0\le t_j\le g_j\), one may deduct \((d_0-C_j/2)t_j\), even when this number is negative. At the first level take \(T=2^{45}\), \(x_p=\lfloor Tp^{-u}\rfloor\) and round each retained term down to a multiple of \(1/T\). Retain powers \(1,3,5,7,9\) for \(p<2000\), and only power 1 for \(p\ge2000\); the terms \(k(x_p/T)^j/j\) are termwise lower bounds in the series for \(\operatorname{arctanh}(p^{-u})/\log 2\). For the other levels, use lower endpoints and logarithm lower bounds for \(b_{p,j}\), and upper endpoints and logarithm upper bounds for \(b_{p,j+1}\). In the alternative logarithm calculation, transform \(1\le y\le2\) by \((y-1)/(y+1)\le1/3\), and round each of 25 terms down. The tail is bounded by \(2(9/8)/(51\cdot3^{51})<10^{-22}\), so adding 26 units at scale \(10^{22}\) suffices. The baseline per degree at odd primes other than 5 is \(\tfrac12\lg(\zeta(u)(1-2^{-u})(1-5^{-u})\sum_{n\ge1}\chi_\tau(n)n^{-u})\). Use the same series and tail bounds as in Subsection~\ref{sub:8.6}. At 2 and 5 the linear allowance is \(.005d_0\) by (1). At 2 the exceptional unit-root pairs with \(f\le5\) cost at most \(4\sum_{j=1}^54^j=5456<5500\), since \(b_{2,1}<1\).

Once \path{run.sh} in Appendix~\ref{sec:14} has generated \path{rebuilt/second.tsv}, the command \texttt{bash supplement/euler.sh} runs both layered computations and the separate small-prime calculation. The verifier \path{high/legacy/legacy_check.py} uses direct integer thirty-third powers, residue class enumeration and 70 rounds of downward-rounded squaring to bound the logarithms. Its upper bounds agree with those in the table. The separate small-prime computation is in \path{high/euler.py}.

\section{Root pairs, integral columns, and local height costs in the middle and upper ranges}\label{sec:9}\label{root-pairs-integral-columns-and-local-height-costs-in-the-middle-and-upper-ranges}

\subsection{Selection of roots and the original lattice}\label{selection-of-roots-and-the-original-lattice}\label{sub:9.1}

We retain the hypotheses of Section~\ref{sec:8}, in particular \(1660\le A\le2480\), \(1\le G=A-B\le734\), \(G\) odd and \((A,B)=1\). We call \(1660\le A\le2223\) the middle range and \(2224\le A\le2480\) the upper range. In the upper range we restrict to the opposite-parity pairs in the 347562-row table remaining after the first two batches of exclusions in Subsection~\ref{sub:13.2}. The inequality \(G/A\le734/1660<1/2\) will be used below. Put \(\tau=(-1)^n,\ t^2=-5\tau,\ P(T)=T^A+sT^B,\ C=2t/5\). The original equation and the Lucas identity give \[
 L_n^2=5P(w)^2+4\tau.
\] Take \(w>20\), as is the case under the contrary height assumption. Every root of \(P=\pm C\) has modulus less than 2, because at modulus at least 2 we have \(|P|\ge2^B\). The derivative vanishes at zero or at \(T^G=-sB/A\); the corresponding critical values have modulus at most \((G/A)(B/A)^{B/G}<1/2<|C|\). Thus all roots are simple. If \(\tau=1\), choose a root from each side, \(X,Y=\overline X\), and call this the cross-group case, setting \(c=0\). If \(\tau=-1\), take \(C=2/\sqrt5\), call \(P=C\) the positive side, and put \(c=1\) for the same-group case. For even \(A\) take two real roots on the positive side; for odd \(A\) take two conjugate nonreal roots on the same side. The real root counts follow from the limits at either end and the fact that all critical values are between the two levels. In even degree there are exactly two real roots on the positive side and none on the negative side, and in odd degree there is one on each side. Put \[
 K=\mathbb Q(X+Y,XY),\qquad z^2=25(w-X)(w-Y),\qquad E=K(z).
\] We have \(d_0=[K:\mathbb Q]\le A^2,\ m=[E:K]\in\{1,2\},\ d=md_0,\ Q=2A^2,\ D=2A(A+1)+64\). The sum and product determine an unordered root pair; every embedding extends to the splitting field, and the orbit of the chosen pair consists exactly of the embeddings of \(K\). In the same-group case the chosen roots are distinct, so the orbit contains at most \(A(A-1)\) pairs. Real embeddings correspond to two real roots or conjugate nonreal roots; the preceding counts bound their total by \(r\le A\), and \(z^2\) is positive under every real embedding. For the same-group case \(P(X)+P(Y)=\pm4/\sqrt5\), so \(\sqrt5\in K\).

In the cross-group case use all \(A^2\) pairs, with \(P(X)=C\) and \(P(Y)=-C\) for fixed \(t\). In the same-group case use all unordered pairs on each side, \textbf{including the diagonal}, for a total of \(A(A+1)\). In the column formulas \(t=5P(X)/2\) is evaluated separately in each row, so its sign changes between the two sides in the same-group case. Define \[
 S_{ij}=X^iY^j+X^jY^i,\qquad D_{ij}=X^iY^j-X^jY^i,
\] For \(S_{ii}\) count only one term. Let \(\mathcal O\) be the product of rings of integers of representative root-pair fields, one per orbit. Generate the lattice \(\mathcal B\) by the following columns.

\begin{itemize}
\tightlist
\item
  The first group is \(5S_{ij}\) for \(0\le i\le j<A\), with the constant replaced by 1.
\item
  The second group is \(u_{ij}t D_{ij},\ i<j\) in the cross-group case and \(u_{ij}t S_{ij},\ i\le j\) in the same-group case, where \(u_{ij}=5^{[i+j>A]}\).
\end{itemize}

In the cross-group and same-group constructions \(t\) can respectively be replaced by \(5(P(X)-P(Y))/4\) and \(5(P(X)+P(Y))/4\), so every column is a symmetric rational polynomial. Normalize each local valuation \(v\) by \(v(p)=1\). Away from 5 we have \(v(X),v(Y)\ge0\); above 5 the leading term dominates and gives \(v(X)=v(Y)=-1/(2A),\ v(t)=1/2\). Integrality follows column by column. Also \(z^2\) is integral.

Let \(\mathcal R\) be the absolute value of the product of the discriminants of the two monic polynomials. Multiply derivative values over the roots on both sides. The zero at 0 contributes \((4/5)^{B-1}\). From the remainder extract \(A^{2A}\) and interchange the products of root differences to obtain \[
 \mathcal R=(4/5)^{B-1}A^{2A}
 \left|\prod_{T^G=-sB/A}\left((sG/A)^2T^{2B}+4\tau/5\right)\right|.
\] Since \((G,2B)=1\), the values \(T^{2B}\) run through all roots of \(U^G=(-sB/A)^{2B}\). As \(G\) is odd, the product of the brackets is \((4\tau/5)^G+(G/A)^{2G}(B/A)^{2B}\). Taking the absolute value and using the critical-value bound gives \[
 \mathcal R=\frac{4^{B-1}}{5^{A-1}}
 \left(4^G A^{2A}+\tau5^G(B^B G^G)^2\right),\qquad
 \lg\mathcal R < L=(A-1)(2-\lg5)+2A\lg A+1 .
\] Here and below \(\lg=\log_2\), and brackets denote indicator functions. This calculation covers both \(s=\pm1\).

Write \(T(q,h)=\#\{0\le i<j<q:i+j\ge h\}\). Then \[
 \begin{split}
 I_c&=T(A,A+1)+c\lfloor(A-1)/2\rfloor,\\
 W_c&=(A+c)L+(A(A+1)-2)\lg5+
 \tfrac12 A(A-1+2c)(2+\lg5)+2 I_c\lg5.
 \end{split} \tag{1}
\] The base-two logarithm of the squared determinant modulus of the original column matrix is exactly \(W_c\) with \(L\) replaced by \(\lg\mathcal R\). The original cross-group monomial matrix is the tensor product of two Vandermonde matrices, of squared determinant modulus \(\mathcal R^A\), and addition and subtraction of each pair of off-diagonal columns contributes squared modulus 4. In the same-group case the determinant of the symmetric tensor of either side is the \(A+1\)-th power of the original Vandermonde determinant: for a triangular matrix take pairwise diagonal products, where each diagonal entry occurs \(A+1\) times. A general invertible matrix decomposes into triangular factors, since elimination with swaps can also be effected through addition, subtraction, and sign changes. Each two-by-two block combining columns of the two sides contributes \(|2t|^2=20\). Count the remaining powers of 5 columnwise, noting that the constant is not multiplied by 5 and \(i+j=A\) requires no additional multiplier. Full rank follows.

\subsection{Integral lattice enlargement at 2 and 5}\label{integral-lattice-enlargement-at-2-and-5}\label{sub:9.2}

In the middle range use \(V=W_1\) uniformly, which also covers cross-group pairs by (1). The following enlargements are used only in the upper range. The upper-range table gives \(2G<B<4G\), as checked in Subsection 9.7. Put \(c_i=\max(0,i-G)\). The reduction on either side above 2 is \(T^B(T^G+1)\), each of the \(G\) nonzero residue roots having a unique lift. The \(B\) lifts of zero are called small roots, each having valuation \(1/B\); other roots are called non-small roots and have valuation zero. Put \[
 R_i(X)=X^i\ (i<G),\qquad R_i(X)=X^{i-G}(X^G+s)\ (i\ge G).
\] The new column for each pair is obtained by replacing each ordinary monomial by the product of the corresponding \(R_i\)'s, with the same leading coefficient. Grouping terms with like unordered indices gives integral combinations of the old columns. This includes the coefficients 2 that may arise on a diagonal. In order of total degree the change is unitriangular. In the expansion into the original columns, decreasing total degree can only decrease the required powers of 5, and the exceptional constant in the first group does not affect integrality. Count each diagonal symmetric term only once. We have \(v(R_i(X))\ge c_i/B\); when \(i\ge G\) and \(X\) is non-small, the valuation is 1.

In this subsection \(U_{ij}\) denotes the first-group columns after the basis change, and \(V_{ij}\) the second-group off-diagonal columns minus their corresponding \(U_{ij}\). Both coefficients of \(V_{ij}\) have the form \(\pm u_{ij}t-5\). Since \(v(t^2-1)=1+c\) and the two factors \(t\pm1\) differ by 2, their valuations equal \(1/2\) in the cross-group case and are at least 1 in the same-group case. Hence both coefficients just described have valuations at least \(1/2,1\), respectively. For \(i<j\) only put \(r_{ij}=c_i+c_j\); the two columns can be divided by powers of 2 with exponents \[
 \left\lfloor r_{ij}/B\right\rfloor,\qquad
 \left\lfloor r_{ij}/B+(1+c)/2\right\rfloor
\] The diagonal columns are left undivided. The sum of the two exponents for each off-diagonal pair in the cross-group case is \(\lfloor2r_{ij}/B\rfloor\) and in the same-group case \(1+2\lfloor r_{ij}/B\rfloor\). Separating the terms with \(i<G\), and subtracting \(G\) from both indices in \(G\le i<j\), yields total exponents \[
 n_0=G\lfloor B/2\rfloor+\sum_{\ell=1}^3 T(B,\lceil\ell B/2\rceil),\qquad
 n_1=\binom A2+2T(B,B). \tag{2}
\]

\textbf{A single shift suffices.} Use this only in the cross-group case with even \(B\). Put \(h=B/2,\ l=\lceil(B-G)/2\rceil\). Before dividing by 2, for every \(i<j,\ l\le r_{ij}<h\) replace \(U_{i,j+h}\) by \(U_{i,j+h}-V_{ij}\). Here \(G\le j<G+h\); thus \(j+h<A\), the target columns are distinct, and source columns belong to the other group. If the shifted root is small, denote it by \(X\), take \(t\) to be \(5P(X)/2\), and set \(\rho=t-s\). We have \[
 \rho^2=-4-2st,\quad
 (\rho-X^h)^2=-sX^A-4-8st/5-2\rho X^h .
\] In the latter identity, the leading term has valuation \(1+G/B<2\) and the others at least 2, so \(v(\rho-X^h)=(1+G/B)/2\). Since \(v(\pm u_{ij}t-5-5\rho)\ge1\), either possible coefficient in the difference column gives a corresponding term of valuation at least \(r_{ij}/B+(1+G/B)/2\ge1\). Here we use \(R_{j+h}(X)=X^hR_j(X)\). If the shifted root is a unit, \(R_j,R_{j+h}\) both have valuation 1. Hence the difference column admits an additional division by 2, since originally \(\lfloor(r_{ij}+h)/B\rfloor=0\). The extra exponent is \[
 N=G(h-l)+\sum_{r=l}^{h-1}\lfloor(r+1)/2\rfloor. \tag{3}
\] The first term counts \(i<G\), and the sum counts \(0\le i-G<j-G\) with sum \(r\). In other cases \(N=0\). This additional exponent is used only in the cross-group quadratic branch. For the comparison using two shifts retain the single shift for \(i<G\) and make the following changes for \(i\ge G\). First replace \(V_{i+h,j+h}\) by \(V_{i+h,j+h}-2U_{i,j+h}\). Next subtract \(V_{ij}\) from each of \(U_{i,j+h}\) and \(U_{j,i+h}\). These target families are disjoint because the difference of the two indices lies above \(h\) for the first and below \(h\) for the second. The source and target pairs within each family are distinct. The second single shift is covered by the same valuation calculation. In the first replacement, each summand has the factor
\[
 (\pm u_{i+h,j+h}t-5)X^h-10
\]
times \(R_i(X)R_{j+h}(Y)\), interchanging the roots and sign if necessary. For small \(X\) this factor has valuation at least \(1+G/(2B)\), since \(v(\rho^2-2)\ge3/2\), \(v(\rho-X^h)=(1+G/B)/2\) and \(v(\pm u_{i+h,j+h}t-5-5\rho)\ge1\). The product then has valuation at least \(1+G/(2B)+(r_{ij}+h)/B\ge2\). For unit \(X\) the factor has valuation at least \(1/2\) and \(v(R_i(X))=1, v(R_{j+h}(Y))\ge1/2\), again giving 2. This improves the original division exponent 1 by one. The total additional exponent in this comparison is therefore \(N_{\rm double}=N+2\sum_{r=l}^{h-1}\lfloor(r+1)/2\rfloor\). Set \(N_{\rm double}=0\) outside the cross-group case with even \(B\).

\textbf{Two classes of 5-adic pivots.} These apply only to the cross-group case with \(A\ge2470\); the eight relevant pairs in the table all have \(A=5M\). Return now to the original lattice prior to changing to \(R_i\). The element \(Z=(X/Y)^M\) is a unit above 5, and addition of the two root equations gives \(v(Z^5+1)\ge G/(2A)\). All coefficients of \((Z+1)^5-(Z^5+1)\) are divisible by 5. Thus \(v(X^M+Y^M)\ge-M/(2A)+G/(10A)\).

\begin{itemize}
\tightlist
\item
  For \(i<j<A,\ d_*=i+j>A,\ e_*=\lceil5(d_*-A)/G\rceil,\ j-i>e_*M\), adjoin \[
   t(X^M+Y^M)^{e_*}D_{i,j-e_*M}.
  \] Its valuation above 5 is at least \(1/2-d_* /(2A)+e_*G/(10A)\ge0\). Expand as \(t\sum_{k=0}^{e_*}\binom{e_*}kD_{i+kM,j-kM}\); all indices are in range, total degree is unchanged, and for \(k>0\) the absolute difference of the indices strictly decreases. Thus multiplying the new columns by 5 gives a unitriangular pivot block in the high-degree antisymmetric coordinates of the original lattice, ordered by absolute difference. Denote the count by \(H_5\).
\item
  For \(0\le i\le j<M,\ 1\le d_*=i+j\le4G/5,\ e_*=\lceil5d_*/G\rceil\), adjoin \[
   c_{ij}S_{ij}+t\sum_{k=1}^{e_*}\binom{e_*}kD_{i+kM,j+(5-k)M},
   \qquad c_{ij}=2+2[i=j].
  \] Compare \(t(X^M+Y^M)^{e_*}D_{i,j+(5-e_*)M}\), with valuation at least \(-d_*/(2A)+e_*G/(10A)\ge0\) above 5. Its first expansion term \(tD_{i,j+A}\) reduces, by \(tY^A=2-stY^B,\ tX^A=-2-stX^B\), to \(c_{ij}S_{ij}-stD_{i,j+B}\), whose last term has valuation at least \((G-d_*)/(2A)>0\). For \(1\le k\le e_*\le4\), the indices \(i+kM,j+(5-k)M\) belong to \([0,A-1]\). Equality would imply \(j-i=(2k-5)M\), impossible since \(0\le j-i<M\) and \(2k-5\) is odd. Every such term has total degree \(A+d_*>A\). The adjoined columns are therefore integral, and multiplication by 5 returns them to the original lattice. Denote the count by \(J_5\).
\end{itemize}

Both classes are integral at other primes and remain symmetric rational expressions. Consider \((\mathcal B/5)/\mathcal B\), where \(\mathcal B/5\) denotes the lattice obtained by dividing all elements by 5. The low-degree symmetric pivots occupy distinct coordinates, with coefficients 2 or 4 nonzero in \(\mathbb F_5\). Together with the unitriangular pivot block from the first class, this proves independence of their classes in \((\mathcal B/5)/\mathcal B\) over \(\mathbb F_5\) and gives the exact index \(5^{H_5+J_5}\). The 2-adic and 5-adic enlargements both contain \(\mathcal B\); their orders in the quotient are coprime, so taking their sum multiplies the indices. For other exponent pairs set \(H_5=J_5=0\).

In the upper range write uniformly \[
 V_+=W_0-2n_0-2(H_5+J_5)\lg5,\qquad V_-=W_1-2n_1 .
 \tag{4}
\] Neither expression includes the saving \(2N\). For the absolute branch take the larger numerical upper bound; the calculations below give the cross-group bound as larger in every case. In the middle range \(V_+=V_-=W_1\).

\subsection{Orbit discriminants and collisions at odd primes}\label{orbit-discriminants-and-collisions-at-odd-primes}\label{sub:9.3}

Let \(h_0\) be the index in \(\mathcal O\) of the integral column lattice used in the branch under consideration, including the single shift only when taking the additional saving \(2N\). The product of all orbit discriminants times \(h_0^2\) equals the squared determinant modulus of the columns under all embeddings, because the basis change relative to the integral bases is integral. For every orbit field \(K_i\), at 5 we have \(v(XY)=-1/A\), so all ramification indices are divisible by \(A\). The trace pairing modulo 5 is degenerate on every nilpotent, since multiplication of a nilpotent by any element remains nilpotent, and its multiplication matrix has zero trace. The kernel of reduction of the integer ring modulo 5 to the product of the residue fields consists of nilpotents, so the trace matrix modulo 5 has rank at most \(\sum f\le [K_i:\mathbb Q]/A\). Elimination modulo 5, lifted to integer row operations of determinant prime to 5, yields \[
 \lg\Delta_{K_i}\ge(1-1/A)[K_i:\mathbb Q]\lg5>2[K_i:\mathbb Q]
\] (Indeed \(A\ge8\) suffices.) Thus using the corresponding \(V_\pm\) from (4) we have \[
 \lg(\Delta_K h_0^2)\le V_\pm-2(A^2-d_0).
 \tag{5}
\] When using the single shift in the cross-group quadratic branch, subtract a further \(2N\) from the right side. This avoids needing a separate geometric discriminant bound for unselected orbits.

Now put \(m=2\). For a prime ideal \(\mathfrak p\) of \(K\) write its ideal valuation as \(v_{\mathfrak p}\) and its absolute ramification index and residue degree as \(e,f\). Use the local integral basis \(1,\beta\), obtained by locally principalizing the fractional ideal arising from projection of the ring of integers of \(E\) onto the \(z\) coefficient and lifting a generator to \(\beta\); the kernel is precisely the base local ring. Write \(\iota\) for the nontrivial involution and set \(\delta_{\mathfrak p}=v_{\mathfrak p}((\beta-\iota\beta)^2)\). Passing from the lattice \(1,z\), of relative trace determinant \(4z^2\), to the integer ring divides by the square of each local index, giving \[
 \lg(\Delta_E/\Delta_K)=\lg\Delta_K+
 \sum_p\sum_{\mathfrak p\mid p} f\delta_{\mathfrak p}\lg p ,
 \tag{6}
\] The sum ranges over all rational primes and the places above them. Specifically, the basis vectors \(b_i,b_i z\) give absolute discriminant \(\Delta_K^2|N_K(4z^2)|\). If \(z=a_{\mathfrak p}+b_{\mathfrak p}\beta\), then \(v_{\mathfrak p}(4z^2)=2v_{\mathfrak p}(b_{\mathfrak p})+\delta_{\mathfrak p}\), with local index \(p^{f v_{\mathfrak p}(b_{\mathfrak p})}\). This proves (6). For a uniformizer \(\pi\) at \(\mathfrak p\), using the integral lattice \(1,z/\pi^{\lfloor v_{\mathfrak p}(z^2)/2\rfloor}\) gives \[
\delta_{\mathfrak p}\le 2v_{\mathfrak p}(2)+[v_{\mathfrak p}(z^2)\ \text{odd}]. \tag{7}
\] The total cost above 5 is at most \((d_0/A)\lg5\le A\lg5\).

For \(p\ne2,5\) fix a place in the splitting field with sufficiently large finite residue field \(k\). Upon reducing the embeddings of an orbit's ring of integers, there are \(f\) distinct maps above \(\mathfrak p\), each of multiplicity \(e\). To prove this, take the multiplication characteristic polynomial of the formal element \(\sum u_i b_i\) in an integral basis \(b_i\). Diagonalizing first, then reducing, gives the reduced embedding values. Reducing first, the integer ring modulo \(p\) is filtered by prime-ideal powers, with \(e\) layers isomorphic to their respective residue fields. Finite fields are separable, so each layer gives \(f\) maps; formal variables distinguish different maps on the integral basis. Comparing roots and their multiplicities proves the assertion. Distinct maps are independent as linear forms over \(k\), by surjectivity onto the product of residue fields and invertibility of each residue field's embedding matrix.

Group the different maps according to the reduced sums and products of their root pairs. All original column values agree within a group because the symmetric rational expressions have denominators involving only 2 and 5. Let \(\mathcal G_p\) denote this partition of the residue maps of all orbit fields. A group of size \(j\) causes rank deficiency at least \(j-1\) modulo \(p\), and these deficiencies add. Enlargement at 2 and 5 does not affect the index at \(p\), hence \(v_p(h_0)\ge\sum(j-1)\).

If \(v_{\mathfrak p}(z^2)\) is odd, each map belongs to a group with \(j\ge2\). Indeed, suppose a map at such a place forms a singleton. Then all original lifts with the specified reduced sum and product number exactly \(e\) and arise from the same place. Each residue root of \(5P^2+4\tau\) has multiplicity at most two. Indeed the residue root and the \(P\) value are nonzero; if \(p\mid AB\), consider the surviving derivative term; if \(p\mid G\), \(TP'=AP\) is nonzero; otherwise every nonzero root of \(AT^G+sB\) is simple. If all lifts of the residue value of \(w\) were in the chosen pair, then \(v(z^2)=v(5P(w)^2+4\tau)=2v_p(L_n)\), a contradiction. Therefore exactly two lifts \(X,X'\) occur, the chosen pair containing only one, and the other root \(Y\) having a different residue value. The two residue levels differ, so \(X,X'\) are on the same side and the one or two lifts of \(Y\) remain on the original side. Thus the chosen full pair set contains exactly two or four pairs of the specified reduced sum and product, and \(e\) is even. Both choices induce the same map on the product ring, hence the same prime ideal in the same orbit field. Cancelling \(v(w-Y)\) from the two valuations of \(25(w-X)(w-Y)\) gives \(v(w-X)=v(w-X')=v_p(L_n)\), and multiplying by the even \(e\) contradicts odd multiplicity. Hence \[
\sum_{\mathfrak p\mid p} f[v_{\mathfrak p}(z^2)\ \text{odd}]
 \le \sum_{\substack{U\in\mathcal G_p\\|U|\ge2}}|U|\le 2\sum_{U\in\mathcal G_p}(|U|-1)\le 2v_p(h_0).
\] This expends the factor \(h_0^2\) of (5) precisely once.

\subsection{The discriminant above 2 in the cross-group quadratic branch}\label{the-discriminant-above-2-in-the-cross-group-quadratic-branch}\label{sub:9.4}

In the middle range use only (7). In the upper-range same-group case, when \(w\) is even, positivity of the valuation requires at least one small root. Places with small roots are detected by \(v(XY)=1/B\) or \(2/B\); then \(e\ge B/2\), hence \(\sum f\le2d_0/B\le Q/B<8400\). If \(w\) is odd, on each side only the unique lift of residue 1 contributes, and the number of distinct pairs in the chosen orbit involving these roots is at most \(2A<8400\). Thus in the upper-range same-group case the cost at 2 in (7) is at most \(2d_0+8400\).

Restrict henceforth to upper-range cross-group pairs, with \(\mu=G/B\in(1/4,1/2)\). Construct for \(X\) a single rational expression \(L_0(X)\) integral at every place above 2 and satisfying \(v(L_0(X)^2-X)\ge1\), except when \(B\) is even and \(X\) small, when we allow \(1-\mu/2\). Continue to use \(t=5P(X)/2,\ \rho=t-s\).

\begin{itemize}
\tightlist
\item
  For odd \(B\) and small \(X\) take \(Y_0=\rho X^{-(B-1)/2}\). Then \(Y_0^2/X=(-10/t-5s)(X^G+s)\equiv1+X^G\bmod2\), where congruence modulo 2 means the difference has valuation at least 1. Iterate \(Y_{i+1}=Y_0(1+Y_i^G+Y_i^{2G}+Y_i^{3G})\). Put \(e_i=v(Y_i^2/X-1)>0\); then \(v(Y_i)=1/(2B)\) and \(v(Y_i^{8G})=4\mu>1\). Thus the squared bracket is congruent modulo 2 to \((1+Y_i^{2G})^{-1}\), while \(v(Y_i^{2G}-X^G)\ge\mu+e_i\) follows by factoring a difference of integral powers. Hence \(e_{i+1}\ge\min(1,\mu+e_i)\) and we take \(Y_*=Y_3\).
\item
  For even \(B\) and small \(X\) take \(Y_*=(\rho-X^{B/2})X^{-(A-1)/2}\). The expansion preceding (3) and \(v(1+\rho^2/2)=v(1+st)=1/2\) give \[
   v(1+\rho X^{B/2}/2)\ge\min(1/2,1/2+(1+\mu)/2-1)=\mu/2 .
  \] Hence in that expansion the sum \(-4-2\rho X^{B/2}\) has valuation at least \(2+\mu/2\), and the remaining term \(-8st/5\) has valuation 3. Divide by \(X^A\) and use \(-s\equiv1\bmod2\) to obtain \(v(Y_*^2/X-1)\ge1-\mu/2\).
\end{itemize}

Both expressions remain integral at non-small roots. Take uniformly \[
 L_0(X)=(1-X^{4G})Y_*+X^{4G}X^{(G+1)/2}.
\] For small roots \(v(X^{4G})>1\), and for non-small roots \(X^G\equiv-s\bmod2\). Thus the desired precision holds. Put \(\theta=5(w-L_0(X))(w-L_0(Y))\in K\), where \(L_0(Y)\) must use \(t=5P(Y)/2\). This expression is symmetric. The identity
\[
 (w-L_0(X))^2-(w-X)=(w^2-w)-2wL_0(X)+(L_0(X)^2-X)+2X
\]
has all terms on the right of valuation at least \(\lambda\) with \(\lambda\) as specified below. The same estimate holds for \(Y\). Consequently \(v(z^2-\theta^2)\ge\lambda\), with \(\lambda=1-G/(2B)\) when a small root occurs and \(B\) is even, and 1 otherwise. If \(v(z-\theta)<\lambda/2\), then \(v(z+\theta)=v(z-\theta)\) because \(v(2\theta)\ge1\), contradicting the lower bound on the product. With \(\pi\) a uniformizer, using the local integral lattice \(1,(z-\theta)/\pi^{\lfloor\lambda e/2\rfloor}\) gives \[
 \delta_{\mathfrak p}\le 2e+v_{\mathfrak p}(z^2)-2\lfloor\lambda e/2\rfloor .\tag{8}
\]

When both roots are non-small and their residues differ, \(t(X-Y)-(X+Y)=(t-1)(X-Y)-2Y\) is an element of \(K\) with valuation \(1/2\), hence \(e\) is even. There are at most \(G\) pairs of non-small roots with equal residues, while \(\sum f<8400\) for pairs containing small roots. Consequently replacing \(\sum\lambda ef\) by \(\sum2\lfloor\lambda e/2\rfloor f\) loses at most \(G+2\cdot8400\). The full cross-group set contains \(G^2\) pairs of two non-small roots; deleting pairs outside the orbit loses at most 1 per pair. Hence \[
 \sum\lambda ef\ \ge\
A^2-[B\ {\rm even}]G(A+G)/2-(A^2-d_0).
\] Here we used \((A^2-G^2)/B=A+G\). Next estimate \(\sum f v_{\mathfrak p}(z^2)\). For even \(w\), each small root contributes \(1/B\), with \(B\) roots on each side and \(A\) possible partners each, giving at most \(2A\). For odd \(w\), on each side only one root has residue 1. Since \(P(w)\) is an even integer and \(v(t-1)=1/2\), we have \(v(P(w)-2t/5)\le3/2\), so that root contributes at most \(3/2\). The total is at most \(3A\). Summing the costs gives \(G+2\cdot8400+3A<26000\).

In summary, define \[
 \begin{split}
D_*&=A^2-26000-[B\ {\rm even}]G(A+G)/2+2N,\\
 H_*&=\begin{cases}
W_1+3A^2+A\lg5&\text{middle range},\\
V_++Q+A\lg5+8400-D_*&\text{upper cross-group},\\
V_-+Q+A\lg5+8400&\text{upper same-group}.
 \end{cases}
 \end{split}
\] Then \[
 \lg(\Delta_E/\Delta_K)\le H_*-\tfrac32(Q-d).
 \tag{9}
\] In the upper-range cross-group case, (5) and \(2d_0\) each save \(2(A^2-d_0)\), and the approximate-square estimate loses at most \(A^2-d_0\), leaving \(3(A^2-d_0)\). The middle and upper same-group cases retain larger savings. The 8400 in the cross-group expression is uniform slack. At each place above 2 use (8) in the upper cross-group case and (7) otherwise. Each selected bound is at least \(e\); consequently if \(\delta_{\mathfrak p}<e\) at some places, a further \(\sum(e-\delta_{\mathfrak p})f\) may be deducted from (9). Only this additional difference is used below.

\subsection{\texorpdfstring{Covolumes, congruence costs, and \(F\)}{Covolumes, congruence costs, and F}}\label{covolumes-congruence-costs-and-f}\label{sub:9.5}

Take \(u=33/32,\ \alpha=u/2=33/64\) and unit coordinates \(n_\sigma\lg|\sigma\eta|\), with weights 1 at real places and 2 at complex places. Omit the last place in the absolute branch; choose one from each pair of places exchanged by the involution in the quadratic branch. Denote the corresponding dimensions by \(p\), respectively \((d_0+r)/2-1\) and \((d_0+r)/2\). Use the following two preceding estimates.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By Subsection~\ref{sub:8.1} the base-field sum satisfies \(\lg Z_K(u)\le .406d_0+184000\).
\item
  Apply the absolute and relative covolume formulas (B) and (C), with \(I\) the index of the subgroup defined by the additional congruence conditions. The original group in the absolute branch is the full unit group; in the quadratic branch it is the subgroup \(\mathcal V_0\) of norm-one units admitting the expression \(\eta=x/\iota x\) with \(x\) a unit at every place above 2. Put \(D_m=\Delta_K\) or \(\Delta_E/\Delta_K\). Both formulas imply the weaker bound \[
   \lg\det\Lambda\le
   2-r-p\lg\log2+\lg G_K(u)+\lg Z_K(u)+\alpha\lg D_m+\lg I.
  \] Here in the absolute branch \(2u(u-1)<4\), and \(G_K(u)=(\pi^{-u/2}\Gamma(u/2))^r((2\pi)^{-u}\Gamma(u))^{(d_0-r)/2}\).
\end{enumerate}

Put \(c_*=2.65149u+.018\). Subsection~\ref{sub:8.7} gives
\[
 -r-p\lg\log2+\lg G_K(u)
 \le (.52878-c_*)d_0/2+((.52878+c_*)/2-1)r
 \le -1.110d_0+A .
\] The quantity controlled by \(F\) is \(\lg(\det\Lambda(2p+1)256Ad)\), where the logarithm of the last factor is less than 100. Thus the common bound \[
 \alpha\lg D_m-.704d_0+184000+2+A+100+\lg I \tag{10}
\] applies to both branches.

In the absolute branch impose \(v(\eta-1)\ge1/4\) at all places above 2, or \(1/2\) when \(d<4A\). Counting residues modulo \(\mathfrak p^{\lceil e/4\rceil}\) or \(\mathfrak p^{\lceil e/2\rceil}\) gives \(\lg I\le d/4+[d<4A]d/4+2d/B+G^2\). The rounding cost at places with small roots is at most \(2d/B\); there are at most \(G^2\) embeddings having two non-small roots, and the same-group orbit excludes the diagonal. Substitute (5) in (10), taking \(V=\max(V_+,V_-)\), and combine the terms linear in \(d\): since \(-.704+.25=-.454<-.445\) and \(2\alpha>.445\), replacing by \(d=A^2\) weakens the estimate. As \(2d/B\le Q/B<13000,\ [d<4A]d/4<A\), we may take \[
 F_{\rm abs,raw}=\alpha V-.445A^2+G^2+206000.\tag{11}
\]

In the quadratic branch, when \(d<2^{18}\), impose \(v(\eta-1)\ge1\) at all places above 2, with direct modulo-2 cost \(\lg I\le d\). Otherwise impose \(v(\eta-1)\ge1/2\), at all places above 2 in the middle range and the upper range with \(d<.7Q\), or only at the places with small roots in the upper range with \(d\ge.7Q\). For the condition with threshold \(1/2\), Subsection~\ref{sub:6.8} gives zero cost when \(\delta_{\mathfrak p}\ge e\). If \(\delta_{\mathfrak p}<e\), put \(\ell=\lceil(e-\delta_{\mathfrak p})/2\rceil\), \(q=2^f=N\mathfrak p\). After the reduction in (9), the net cost at this prime is at most \[
 \ell f+\lg(1+1/q)-\alpha(e-\delta_{\mathfrak p})f
 \le f/2+\lg(3/2)<1.1 f.
\]

By (9) and (10), the remaining linear allowance after replacing by \(d=Q\) is \((99/128-.352)(Q-d)\ge.4(Q-d)\) (both sides vanish for \(d=Q\)). When \(d<2^{18}\) this allowance exceeds \(d\) and covers the modulo-2 cost. The upper range requires only \(1.1\cdot8400\): the additional cost at places with two non-small roots, incurred only when \(d<.7Q\), is \(1.1G^2<.12Q\) and is covered by the linear allowance. Reserve \(1.1(13000+734^2)\) in the middle range uniformly. Since \[
 184000+2+2480+100+1.1\cdot8400<196000,
 \quad
 184000+2+2480+100+1.1(13000+734^2)<196000+2\cdot734^2 ,
\] we may take the common bound \[
 F_{\rm rel,raw}=\alpha H_*-.352Q+196000+[A\le2223]\,2\cdot734^2 .\tag{12}
\] For both (11) and (12), define \(F\) by rounding the upper bound up and adding 1. In the middle range (11) may use \(G^2\le734^2\).

\subsection{Spacing}\label{spacing}\label{sub:9.6}

For a unit \(\eta\) giving a nonzero lattice vector, write \(x_\sigma=\lg|\sigma\eta|\), with \(\sigma\) ranging over all embeddings. If the congruence is \(v(\eta-1)\ge1/j,\ j=1,2,4\), successive squaring increases precision \(h\) to at least \(\min(2h,h+1)\), hence \(v(\eta^{2j}-1)\ge2\). Let \(d_{\rm exc}\) be the number of embeddings counted by \(ef\) at the unconstrained places above 2. Taking the norm of the nonzero algebraic integer \(\eta^{2j}-1\), using the preceding lower bound and \[
 |\sigma(\eta^{2j}-1)|\le 2^{1+jx_\sigma}\cosh(jx_\sigma\log2)
\] together with \(\sum x_\sigma=0\), gives \[
 d-2d_{\rm exc}<\sum_\sigma\lg\cosh(jx_\sigma\log2). \tag{13}
\] There is a specified real embedding, and even \(2j\) makes the triangle inequality strict there.

In the absolute branch, if the projected vector has supremum norm at most .18, restoring the last coordinate gives \(\sum|x_\sigma|\le .36p\). Since \(\lg\cosh(y\log2)\le|y|\), for \(d<4A\) take \(j=2\) to bound the right side by \(.72p<d\). Otherwise \(p<(d+A)/2\le5d/8\) and \(j=4\) bounds it by \(.9d\). Both are contradictions.

In the quadratic branch, if the projected vector has supremum norm at most 1.42, anti-invariance ensures this bound at all places. For \(d<2^{18}\), \(\eta-\eta^{-1}\) is a nonzero integral element divisible by 4 at every place above 2. Its modulus at real places is at most \(2^{1.42}<4\) and at complex places at most \(2^{.71}+2^{-.71}<4\), contradicting the norm. In the remaining cases use \(j=2\). Each complex embedding contributes at most \(\lg\cosh(1.42\log2)<.64\) to the right side of (13), and each real embedding at most \(2.84<3\). When there are no exceptional places, \(2r/d\le2A/2^{18}<1/40\), so the right side is less than \((39\cdot .64+3)d/40<d\). With exceptional places, \(d\ge.7Q,\ 2r/d<1/100,\ d_{\rm exc}\le2G^2\), and the right side is at most \((99\cdot .64+3)d/100<.68d<d-2d_{\rm exc}\), again a contradiction. Here \(2^{71}<(27/10)^{50}\) and \(((27/10+10/27)/2)^{25}<2^{16}\) give the bound .64. For the exceptional places use \(4G^2\le4\cdot734^2<.224\cdot2\cdot2224^2\le.32d\). Thus the spacings .18, 1.42, and 1 required by the three propagation parameters hold. After choosing the lattice vector the sign may be changed to make the unit positive at the specified real embedding without changing logarithms; the spacing proof uses the original representative.

\subsection{Numerical verification}\label{numerical-verification}\label{sub:9.7}

The independent comparison uses \path{rebuilt/second.tsv}, obtained from the narrow table of Subsection~\ref{sub:12.12} by the first two batches of exclusions in Subsection~\ref{sub:13.2}. This leaves \(347928-333-33=347562\) rows. The middle- and upper-range rows coincide with those of the final table, since all 47 subsequent exclusions have \(A\le85\). The command \texttt{bash supplement/high.sh} runs \path{supplement/local_audit.py}, \path{supplement/signs.py} and the program built from \path{supplement/direct.cpp}.

The main program evaluates (2) with \(T(q,h)=\sum_{j=0}^{q-1}\max(0,\min(j,2j-h))\) and verifies (3) separately at each starting index, checking admissible ranges, exponents, and bounds. For both 5-adic pivot classes it enumerates actual indices and every expansion term, with an independent count by total degree. The second program recomputes the exact critical-value product and strict bound for the 34671 middle-range and 3692 upper-range opposite-parity pairs, for both \(s\) and both \(\tau\), totaling 153452 cases. The third program directly counts the 2-adic exponents for each upper-range \(i<j\), also checking the single-shift and double-shift targets and the pivot counts. The first and third programs agree on all 3692 rows in the eight columns \(A,B,n_0,n_1,H_5,J_5,N,N_{\rm double}\), where \(N_{\rm double}\) is the total additional exponent for the two-shift comparison in Subsection~\ref{sub:9.2}.

Logarithms are scaled by \(M_0=2^{72}\). First normalize using powers of 2 to make \(x\in[1,2)\), then use \(\log x=2\sum_{k\ge1,\ k\ {\rm odd}}((x-1)/(x+1))^k/k\) through \(k=53\), rounding each term down. Total rounding loss is less than 27 and the tail is less than 1, so add 28 for an upper bound. Divide by opposite endpoints of the bounds for \(\log2\) and restore the integer power. For \(\pi/4=\arctan(1/2)+\arctan(1/3)\) use the alternating lower bounds of the first 16 terms in each series; for \(e_{\rm nat}\) use the Taylor sum through degree 14 and twice the first omitted term. All decimal constants are checked as rationals.

Substitute \(k_0=210100000\) and take \((h,J_0)\) respectively as \((.290,4.18)\), \((.353,2.785)\), \((.353,1.53)\) for (i) both middle-range branches and the upper absolute branch, (ii) the upper cross-group quadratic branch and (iii) the upper same-group quadratic branch. Evaluate \[
 k_0-2(F+\lceil hD\rceil+13)-17\lg k_0-8-(D/2)\lg(J_0 k_0/D).
\] The following are the minima over the full tables of the lower bounds rounded down.

\begin{longtable}[]{@{}llrr@{}}
\toprule\noalign{}
Branch & Witness & \(F\) & Slack rounded down \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Middle absolute & \(A=2223\) & 68796066 & 34771114 \\
Middle quadratic & \(A=2223\) & 75691813 & 20979620 \\
Upper absolute & \((2480,1753)\) & 82502296 & 73025 \\
Upper cross-group quadratic & \((2480,1753)\) & 83562820 & 5977 \\
Upper same-group quadratic & \((2480,1753)\) & 85893542 & 661545 \\
\end{longtable}

The cross-group quadratic branch with even \(B\) comprises 1830 rows. Its minimum slack after the single shift is 112375, witnessed by \((2467,1744)\). The double-shift formula gives the same overall minimum in the upper-range cross-group quadratic branch as the single shift. The eight rows with 5-adic integral columns are listed below.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(A\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(B\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(H_5\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(J_5\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Single-shift exponent
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Absolute slack
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Cross-group quadratic slack
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Same-group quadratic slack
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2470 & 1737 & 277382 & 82064 & 0 & 1716947 & 1676322 & 2313731 \\
2470 & 1739 & 276888 & 81662 & 0 & 1727187 & 1680706 & 2320897 \\
2470 & 1741 & 276147 & 81460 & 0 & 1737189 & 1684868 & 2328071 \\
2470 & 1743 & 275653 & 81055 & 0 & 1747391 & 1689246 & 2335251 \\
2475 & 1742 & 278067 & 82157 & 394182 & 882240 & 437695 & 1477651 \\
2475 & 1744 & 277572 & 81753 & 392649 & 892486 & 442983 & 1484837 \\
2475 & 1748 & 276335 & 81143 & 389590 & 912706 & 453341 & 1499233 \\
2480 & 1753 & 277017 & 81230 & 0 & 73025 & 5977 & 661545 \\
\end{longtable}

Additionally \(38D_{1659}<k_0,\ 17D_{2480}<k_0\), with \(D_{1659}=2\cdot1659(1659+1)+4\) from Subsection~\ref{sub:7.2} and \(D_{2480}=2\cdot2480(2480+1)+64\) from Subsection~\ref{sub:9.1}. For both ranges of this section, \(4\mid D,\ 2A\le D,\ d\le2A^2<D\) and \(p+1\le(A^2+A)/2+1\le D/4\). The lattices have full rank by Subsections~\ref{sub:6.1} and~\ref{sub:6.6}, since the congruences have finite index. The propagation argument in Section~\ref{sec:10}, converting positive slack to \(\lceil\lg\lg(5w)\rceil<k_0\), gives by \(A<2^{12}\) the bound \(A\log w<2^{210100012}\). The key local conclusions are (5), (9), (11), (12), and (13); verification of the spectral input and proof of analytic covolume bounds are given separately in the corresponding sections.

\section{Variable-multiplicity interpolation and the height bound}\label{sec:10}\label{variable-multiplicity-interpolation-and-the-height-bound}

\subsection{Range of the parameters}\label{range-of-the-parameters}\label{sub:10.1}

Let \(A>B\ge1\) be the reduced exponents, \(w=x^q\), \(F_n=w^A+s w^B\), \(\tau=(-1)^n\), and \(\phi=(1+\sqrt5)/2\). We may take \(w>20\), as \(w\le20\) gives \(\lceil\lg\lg(5w)\rceil\le3\). Choose two distinct real roots or a pair of nonreal conjugate roots \(X,Y\) of \(5(T^A+sT^B)^2+4\tau\), and write \[
 K=\mathbb Q(X+Y,XY),\quad z^2=25(w-X)(w-Y),\quad E=K(z),\quad E'=E(\sqrt5).
\] Put \(d=[E:\mathbb Q],\ d'=[E':\mathbb Q]\). At the distinguished real embedding, choose \(z>0,\sqrt5>0\). Let \(e_i=1,2\) distinguish the real and complex places, and put \(\ell_i(\gamma)=e_i\lg|\sigma_i\gamma|\), where \(\lg\) denotes the base-2 logarithm and \(\log\) the natural logarithm. When \(E=K\), use the \(\ell\)-lattice of a finite-index subgroup of the unit group, with projection \(\pi\) omitting the last coordinate. All roots have modulus less than 2 by Subsection~\ref{sub:10.2}. Under a real embedding of \(K\), the roots of the corresponding quadratic are real or form a conjugate pair, so \(25(w-X)(w-Y)>0\). When \([E:K]=2\), the archimedean places occur in pairs, since \(z^2>0\) under each real embedding, while the two extensions of each nonreal embedding have the same restriction and are not complex conjugate to each other. Write \(\iota\) for the involution and let \(\pi\) retain one coordinate from each pair in the \(\ell\)-lattice of a subgroup of the norm-one units. The two coordinates in each pair are opposite on this group. In either case denote the projected lattice by \(\Lambda\subset\mathbb R^p\) and suppose that it has full rank. The case \(p=0\) is allowed, with empty covolume 1 and zero norm for the empty vector.

Choose positive integers \(D,F,k_0\) satisfying \[
 4\mid D,\quad D\ge16,\quad 2A\le D,\quad d<D,\quad p+1\le D/4,\quad
 k_0\ge\max(128,CD),\quad d'\le m_*d,
\] \[
 (2p+1)256Ad\det\Lambda<2^F,\qquad
 \|\mathbf v\|_\infty>\sigma_0\quad(0\ne\mathbf v\in\Lambda).
\] Here \(m_*\) is an upper bound for the degree \([E':E]\) of the extension obtained by adjoining \(\sqrt5\). In the high same-group range \(\sqrt5\in K\), as in Subsection~\ref{sub:9.1}, so \([E':E]=1\) and row 5 may take \(m_*=1\). All constants in the following table are rational.

\begingroup\small\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.32}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 22\tabcolsep) * \real{0.06180}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Application
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(m_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\sigma_0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\sigma_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(b_0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(c\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(t\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(J_0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(h\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\ell_-\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\ell_+\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Small parameters, low range, and both exponents odd & 8 & 2 & .50 & .490 & 3 & .50 & .319 & 3.48 & .350 & 1.44 & 1.45 \\
Alternative parameters for the denominator-six table & 8 & 2 & .47 & .469 & 3 & .50 & .319 & 3.48 & .350 & 1.44 & 1.45 \\
Middle range and absolute case in the high range & 17 & 2 & .18 & .179 & 8 & .60 & .384 & 4.18 & .290 & 1.730 & 1.74 \\
Quadratic case, cross-group pairs in the high range & 17 & 2 & 1.42 & 1.41 & 1 & .491 & .256 & 2.785 & .353 & 1.4165 & 1.418 \\
Quadratic case, within-group pairs in the high range & 17 & 1 & 1 & .99 & 2 & .248 & .140 & 1.53 & .353 & .714 & .72 \\
\end{longtable}
\endgroup

Let \(h_*=\lceil hD\rceil+10\), and define \[
 B(k)=F+h_*+3+8\lg k+(D/4)\lg(J_0 k/D).
\] If \(k_0>2B(k_0)+\lg k_0+8\), then \(k=\lceil\lg L\rceil<k_0\), where \(L=\lg(5w)\). To prove this, suppose to the contrary that \(k\ge k_0\). Then \[
 k>2B(k)+\lg k+8,\qquad 2^{k-1}<L\le2^k,\qquad w>20.
\] The derivative of the difference between the two sides of the first inequality is \(1-(17+D/2)/(k\log 2)>0\). Indeed \(k\ge128\), \(D\le k/8\), and \(17/128+1/16<\log2\).

\subsection{Algebraic construction and denominators in both directions}\label{algebraic-construction-and-denominators-in-both-directions}\label{sub:10.2}

Write \(\alpha=5X,\beta=5Y,\xi=5^{1/(2A)}\). From \[
 (T^A+s\xi^{A-B}T^B)^2+4\tau=0
\] it follows that \(\xi X,\xi Y\) are algebraic integers, and hence so are \(\alpha,\beta,z\). Every root has modulus less than 2, since otherwise \(|T^A+sT^B|\ge |T|^{A-1}(|T|-1)>1\). Put \[
 U=10w-\alpha-\beta+2z,\quad U'=10w-\alpha-\beta-2z,\quad
 Q=16^A5^{2A-1},\quad W_0=U^{2A}/Q.
\] We have \(UU'=(\alpha-\beta)^2\ne0\). Since \(\xi^{2A}=5\), we have \[ U/\xi^{2A-1}=2\xi w-\xi X-\xi Y+2z/\xi^{2A-1},\qquad (z/\xi^{2A-1})^2=(\xi w-\xi X)(\xi w-\xi Y). \] The second identity first gives the integrality of \(z/\xi^{2A-1}\), and then the first gives that of \(U/\xi^{2A-1}\). Thus \(16^A W_0\) is integral. If \(W_0\) were integral, then \((U/4)^{2A}\) and hence \(U/4\) would be integral. Likewise \(U'/4=U/4-z\) would be integral, so that both the square of \((\alpha-\beta)/4\) and the element itself would be integral. Consequently, \[
 \xi(\alpha-\beta)/20=\xi(\alpha-\beta)/4-\xi(X-Y)
\] would be a nonzero algebraic integer. For every conjugate, if \(A\ge3\), the root modulus is less than \(3/2\), since \((3/2)^{A-1}/2>1\). If \(A=2\), then \(B=1\), and \(|X+s/2|^2\le1/4+2/\sqrt5<5/4\). Hence the respective upper bounds for the difference of two roots in these cases are \(3,\sqrt5\). Every conjugate of the displayed element has modulus less than \(3\cdot5^{1/6}/4,\sqrt5\,5^{1/4}/4\), respectively, both strictly less than 1. This contradicts its nonzero integer norm. Therefore \(W_0\) has negative valuation at some prime ideal \(\mathfrak l\) of \(E'\) above 2. For the argument involving all conjugates, the norm may be taken in a larger field containing \(\xi,X,Y\).

At the distinguished real embedding, \(5(w-2)<z<5(w+2)\), including the case of nonreal conjugate roots, and so \(|U-20w|\le40\). The recurrence identity \(\phi^n=\sqrt5 F_n+(-1/\phi)^n\) yields \[
 \left|\frac{\phi^n}{\sqrt5 w^A}-1\right|
 \le w^{-1}+(\sqrt5w^A)^{-1}<6/(5w).
\] We have \(W_0=5w^{2A}(U/(20w))^{2A}\). Applying \(|\log(1+t)|\le2|t|\) for \(|t|\le1/2\) gives \[
 |\log W_0-2n\log\phi|\le 8A/w+24/(5w)\le64A\,2^{-L}.
\] Furthermore, \(\phi^{n-2}\le F_n\le(3/2)w^A\) follows by induction from the recurrence, and \(\phi^3>4\) immediately gives \(n<5AL\).

At every embedding, \(|\sigma U|<25w,\ |\sigma((\alpha-\beta)^2)|<400\). Since \(U,U'\) are nonzero algebraic integers, \(1\le|N_EU|\le400^d\); \(U'\) and \(U\) need not be conjugate within \(E\). Thus \[
 \|\ell(W_0)\|_\infty\le16AdL,\qquad
 \left|\sum_i\ell_i(W_0)\right|\le32Ad .
\] Indeed, \(\lg Q<9A\), and each \(\lg|\sigma U|<L+3\); the lower bound follows from the remaining \(d-1\) embeddings and the fact that the norm has absolute value at least 1. The sum is \(2A\lg|N_EU|-d\lg Q\). When there is an involution, \(W_0\iota W_0=((\alpha-\beta)^2)^{2A}/Q^2\), and \(|\sigma((\alpha-\beta)^2)|\ge400^{-(d-1)}\) gives an upper bound of \(128Ad\) for the absolute value of the sum of each pair of coordinates. Moreover, \[
 (Q|N_EU|^{2A})W_0^{\pm1}\ \text{is integral},\quad
 \lg(Q|N_EU|^{2A})\le27Ad.
\] For the reciprocal, use the fact that \(N_EU/U\) is the product of the other conjugates and belongs to \(E\). The factor \(Q\) alone need not clear the reciprocal denominator; the additional norm factor ensures integrality.

\subsection{Integer coordinates with controlled lengths}\label{integer-coordinates-with-controlled-lengths}\label{sub:10.3}

For \(p>0\) we successively choose a shortest nonzero vector of \(\Lambda\) and orthogonally project onto its perpendicular complement until the dimension of the projected lattice is zero. Each shortest vector is primitive, since a nontrivial common divisor of its integral basis coordinates would allow it to be shortened. Pairwise Euclidean division of its coordinates extends it to an integral basis; the projections of the other basis vectors form an integral basis of the projected lattice. Thus a shortest vector exists at every step, and the bases may be lifted successively. Denote the orthogonalized vectors by \(b_i^*\) and their lengths by \(l_i\). Then \(l_1>\sigma_0\). Lift the shortest vector of the next projected lattice and subtract an integer multiple of the current shortest vector so that the parallel component has length at most \(l_i/2\). It follows that \(l_{i+1}^2+l_i^2/4\ge l_i^2\).

By subtracting integral multiples of earlier basis elements in reverse order, each lifted vector \(b_j\) can be written as \(b_j^*+\sum_{i<j}\mu_{ji}b_i^*\), with \(|\mu_{ji}|\le1/2\). More precisely, process the basis elements in the order \(j=1,\ldots,p\), adjusting each \(j\) in the order \(i=j-1,\ldots,1\) so that the later coordinates already adjusted are unchanged. If \(\mathbf v=\sum c_i b_i\), backward substitution starting at \(i=p\) gives \[
 |c_i|\le R+\tfrac12\sum_{j>i}|c_j|\le R(3/2)^{p-i},\qquad
 R=\|\mathbf v\|_2/\min l_i.
\] Consequently, \(\max|c_i|\le6\cdot 2^p\sqrt p\,\|\mathbf v\|_\infty\), since \(\sigma_0\ge.18\) and \((3/2)(2/\sqrt3)=\sqrt3<2\). These are integral basis coordinates, so equality modulo \(2^m\) implies that the difference belongs to \(2^m\Lambda\). No coordinate bound is needed when \(p=0\).

\subsection{Selection of columns and sums over embeddings in both directions}\label{selection-of-columns-and-sums-over-embeddings-in-both-directions}\label{sub:10.4}

Set \[
 J=J_0k/D,\quad P_*=2^{F+h_*+1}k^8J^{D/4},\quad
 m=\lceil\lg(b_0P_*)\rceil,\quad
 P=1000k\left\lfloor\frac{\sigma_0 2^m}{1000k}\right\rfloor,\quad
 H_0=\left\lfloor\frac{P}{128Adk}\right\rfloor.
\] We have \(P_*>k^8\), \(b_0P_*\le2^m<2b_0P_*\), and \(1<\sigma_1 b_0<\sigma_0 b_0\le2\). The rounding loss is less than \(1000k<.001 P_*\le(\sigma_0-\sigma_1)2^m\). It follows that \[
 P_*<P<4P_*,\quad \sigma_1 2^m<P\le\sigma_0 2^m,\quad
 \lg P<B(k)<k/2,\quad L>128kP^2 .
\] The last inequality uses \(2^{k-1}>128k\cdot 2^{2B(k)}\). From \(128Ad<64D^2\le k^2\) we have \(P/(128Adk)>k^5\), so \(H_0\ge P/(256Adk)>k^4\).

Consider the lattice \(\{(\mathbf v+h'\pi\ell(W_0),h'):\mathbf v\in\Lambda,\ h'\in\mathbb Z\}\), whose covolume is \(\det\Lambda\). For the half-open box \([0,P)^p\times[0,H_0)\), integrate the translation parameter over a fundamental domain of the lattice. The average number of lattice points in a translate is the volume of the box divided by \(\det\Lambda\), so some translate contains at least that number. For \(p>0\), the sums of the first \(p\) coordinates lie in a half-open interval of length \(pP\). Divide it into \(p\) intervals of length \(P\) and keep a most populated one. For \(p=0\) retain every point, since every empty sum is zero. The loss factor is at most \(2p+1\).

Subtract any point in the lowest layer, so that \(0\le h'<H_0\). Each of the first \(p\) coordinates and their sum has absolute value at most \(P\), as does the difference of each such quantity between any two points. For the component \(\mathbf v\) of each point choose a corresponding unit \(\epsilon\), changing its sign so that it is positive at the distinguished real embedding. A change of sign changes only the representative, leaving the projection and norm-one condition unchanged; the congruence condition used to bound the lattice need not be imposed on this choice of representative. For every point include all integers \(0\le j<P/k\), obtaining the columns \[
 \gamma=\epsilon W_0^{h'}\phi^j.
\] Recover the omitted coordinates of \(\epsilon W_0^{h'}\) by using the total logarithm in the absolute case or the pairwise logarithmic sums in the relative case. The error is at most \(128AdH_0\le P/k\). Thus each weighted coordinate has absolute value at most \((1+1/k)P\). As \(\phi^{-1}=\phi-1\), the number \(\phi\) is a unit, and both conjugates have modulus in \((1/2,2)\). Put \(\lambda=\log\gamma\) at the distinguished real embedding. Then \(|\lambda|\le(\log2)(1+3/k)P<P\). Divide \([-P,P]\) into \(2^{h_*+1}\) equal intervals and retain the most populated one. Divide each remaining column by a column of the lowest layer of that interval; this takes quotients of units and differences of \(\mathbf v,h',j\), without increasing any of the widths. In the recovered coordinates the error now involves the difference of the two layer numbers and is again at most \(128AdH_0\). We retain \(0\le h'<H_0,\ |j|<P/k,\ |\lambda|\le2^{-h_*}P\).

Keeping the resulting identity column, retain exactly \[
 N=\left\lceil P^{p+2}2^{-F-h_*-1}/k^2\right\rceil
\] columns. This is possible because the lower bound \(P^pH_0(P/k)/((2p+1)\det\Lambda\,2^{h_*+1})\) exceeds the quantity inside the ceiling. Also \(N\le P^{p+2}\) and \(\lg N\le(p+2)\lg P<(k/32+2)k/2<k^2\). Put \(q_0=(Q|N_E U|^{2A})^{H_0}\). Both \(q_0\gamma^{\pm1}\) are integral, and \(\lg q_0\le P/k\). For either \(\delta=\pm1\), we have \[
 \lg|\sigma\gamma^\delta|\le(1+3/k)P,\qquad
 \sum_{\sigma:E'\to\mathbb C}\max_{\rm columns}\lg|\sigma(\gamma^\delta)|
 \le m_*(1/4+1.25/k)DP. \tag{1}
\] Each maximum is nonnegative by the presence of the identity column. In the absolute case, the sum of the weighted maxima of \(\epsilon W_0^{h'}\) in \(E\) is at most \((p+1)(1+1/k)P\). In the relative case the sum of the two maxima in each pair is at most \((1+1/k)P\): the width on one side is at most \(P\), and the coordinate on the other side is its negative plus an error of at most \(P/k\). The same reasoning applies to the inverse direction. Accounting for the extensions by \([E':E]\le m_*\) and the additional contribution \(d'P/k\) of \(\phi^j\) gives (1). Complex places already carry weight 2.

Write \(r=p+1\) and assign to every column \[
 \mathbf V=(c_1,\ldots,c_p,j+2nh')\in\mathbb Z^r,\qquad
 \lambda'=\log\epsilon+(j+2nh')\log\phi .
\] The first \(p\) entries are the integral basis coordinates of \(\mathbf v\). The quantity \(\lambda'\) is a fixed real linear form in \(\mathbf V\), since all logarithmic coordinates of the unit can be recovered linearly from their projection. By Subsection~\ref{sub:10.2}, \[
 |\lambda-\lambda'|\le64AP\,2^{-L},\qquad |\lambda'|<2P.
\] Furthermore, \(\|\mathbf v\|_\infty\le P+16AdLH_0\le2LP\), so the absolute value of each integral coordinate is less than \(2^{3k}\). Specifically, use \(p\le k/32,\ \sqrt p\le2^p,\ 12\cdot2^{2p}<2^k\), and \(|j+2nh'|\le P/k+10ALH_0<2LP\).

\subsection{Initial vanishing}\label{initial-vanishing}\label{sub:10.5}

Put \(S_0=k^4,E_0=k^3P,T_0=tkP\); the last quantity is an integer because \(1000k\mid P\). For \(\nu\in\mathbb Z_{\ge0}^{r}\), write \(|\nu|=\sum_j\nu_j\) and \(\mathbf V^\nu=\prod_j V_j^{\nu_j}\). We seek integers \(C_i\), not all zero, with \(|C_i|\le2^{E_0}\), such that \[
 f_\nu(l)=\sum_{i=1}^N C_i \mathbf V(i)^\nu e^{\lambda(i)l}=0
\] for \(|\nu|<T_0\) and integers \(l\) with \(-\lfloor S_0/2\rfloor\le l\le\lceil S_0/2\rceil-1\). Here \(0^0=1\), and the displayed sum defines \(f_\nu(y)\) for all real arguments \(y\). Appending a slack coordinate turns \(|\nu|<T_0\) into a decomposition of \(T_0-1\) into \(r+1\) nonnegative parts. Inserting \(r\) separators gives \(\binom{T_0+r-1}r\) choices. Using the factorial bound \(r!\ge(r/e)^r\), which follows from the series for \(\exp r\), and the monotonicity of \((a/y)^y\) for \(y<a/e\), we obtain \[
 P^{-r}\binom{T_0+r-1}r
 \le\left(\frac{e(T_0+D/4)}{Pr}\right)^r
 \le\left(\frac{4e(T_0+D/4)}{PD}\right)^{D/4}\le J^{D/4}.
\] The intermediate step uses \(T_0/P=tk>D/4\). Since \(D/(4kP)<10^{-5}\), the last inequality follows from \(4(2.719)(t+.00001)<J_0\), verified for each row.

Choose each candidate coefficient from \(0,\ldots,2^{E_0}\). Since \(\lg N<k^2,\ t<.4\), we have \(\lg N+E_0+3kT_0<2S_0P/k\). Multiplication of each condition by \(q_0^{|l|}\) gives an algebraic integer whose logarithmic modulus under every embedding is less than \(2S_0P/k+(1+4/k)S_0P<2kE_0\). Partition the space into boxes of width \(1/2\) in each real dimension, treating complex places as two-dimensional. The difference of two algebraic integers in the same box has modulus less than 1 at all conjugates, and hence is zero by its norm. Each condition therefore has at most \((4\cdot 2^{2kE_0}+2)^{d'}\le2^{3d'kE_0}\) possible values. Since \[
 \frac{3d'k S_0P^rJ^{D/4}}N
 \le\frac{3d'P_*}{kP}\le\frac{6D P_*}{kP}<1,
\] the number of possible vectors of values is at most \(2^{3d' k E_0 S_0 P^r J^{D/4}}<2^{NE_0}<(2^{E_0}+1)^N\). Subtract two distinct coefficient vectors giving the same values. Cancelling \(q_0^{|l|}\) in each difference gives all the required equalities.

\subsection{Variable-multiplicity induction}\label{variable-multiplicity-induction}\label{sub:10.6}

Write \(R_0=\lceil k^4/2\rceil\). If \(k^4=2u+1\), the initial nodes are \(-u,\ldots,u\). If \(k^4=2u\), discard \(-u\) and keep \(1-u,\ldots,u-1\). In each case Subsection~\ref{sub:10.5} supplies all \(|l|<R_0\). Let \[
 T_j=T_0-\lceil cP\lg\max(1,|j|)\rceil.
\] As \(\lg H_0<k/2-1,\ cP>1\), for \(|j|\le H_0\) we have \[
 T_j>(t-c/2)kP> DP/(4\sigma_1).
\] For the last inequality, the values of \(4\sigma_1 C(t-c/2)\) in table order are \(3381/3125,\) \(32361/31250,\) \(63903/62500,\) \(50337/50000,\) \(3366/3125\).

For \(R=R_0,\ldots,H_0\) we prove \(f_\nu(R)=f_\nu(-R)=0\) for every \(|\nu|<T_R\), using only the corresponding assertions at \(|j|<R\). The multiplicities in the interpolation below prescribe how many ordinary derivatives to estimate at each interior node. Fix \(|\nu|<T_R\) and put \[
 \mu_j=T_j-T_R,\qquad M=\sum_{|j|<R}\mu_j.
\] Each multiplicity is the difference of two ceilings; nodes of zero multiplicity are omitted. For \(j\ne0\), \(\mu_j\) differs from \(cP\lg(R/|j|)\) by less than 1, while at zero it differs from \(cP\lg R\) by less than 1. Integrating the decreasing function \(\log(R/y)\) over \([1,R]\) and \((0,R]\) bounds \(\sum_{j=1}^{R-1}\log(R/j)\) between \(R-1-\log R\) and \(R\). Hence \[
 \left|\frac{M}{RP}-\frac{2c}{\log2}\right|
 \le\frac{c(2+\log R)}{R\log2}+\frac2P <10^{-4}.
\] The last inequality uses \(\log2>.69314,\ P,R\ge10^6,\ \log10^6<14\), and the fact that \((2+\log R)/R\) decreases. Consequently, each row gives \(\ell_- RP<M<\ell_+ RP\). In particular, \(0.714RP<M<1.74RP\), and \(64kM<128kRP\le128kP^2<L\), since \(R\le H_0<P\).

Fix \(l\in\{-R,R\}\) and suppose \(f_\nu(l)\ne0\). Then \(q_0^R f_\nu(l)\) is a nonzero algebraic integer. For every embedding \(\sigma\), the following is an upper bound for its base-2 logarithmic modulus: \[
 B_\sigma=5RP/k+R\max_i\lg|\sigma(\gamma_i^{\operatorname{sgn}l})|.
\] Here \(\lg N+E_0+3kT_0<2S_0P/k\le4RP/k\), and the denominator contributes at most \(RP/k\). Let \(\sigma_*\) be the distinguished real embedding. Since the norm has absolute value at least 1 and \(B_{\sigma_*}\ge R\lg q_0\), we obtain \[
 \lg|f_\nu(l)|\ge-\sum_{\sigma\ne\sigma_*} B_\sigma-R\lg q_0
 \ge-\sum_\sigma B_\sigma
 \ge -m_*(1/4+6.25/k)DRP. \tag{2}
\] The last step uses (1) and \(d'\le m_*D\). In particular the sum of the \(5RP/k\) terms absorbs the distinguished denominator, since the identity column makes every maximum nonnegative.

For real \(|y|\le R\), the sum of the absolute values of the terms of \(f_\nu(y)\) is less than \(2^{3RP}\), since \(4/k+2^{-h_*}/\log2<3\). At each old node \(j\), take \(0\le i<\mu_j\). In the terms of \(f_\nu^{(i)}(j)/i!\), replace only the derivative factor \(\lambda^i\) by \((\lambda')^i\), leaving \(e^{\lambda j}\) unchanged. The resulting sum is zero because \(\lambda'\) is a fixed linear form and \(|\nu|+i<T_j\). In fact, expanding \(\mathbf V^\nu(\lambda')^i\) in monomials of degree \(|\nu|+i\) expresses that sum as a linear combination of the vanishing values \(f_\rho(j)\). When \(i>0\), the expansion of the difference of powers into \(i\) terms gives \[
 \frac{|\lambda^i-(\lambda')^i|}{i!}
 \le|\lambda-\lambda'|\frac{(2P)^{i-1}}{(i-1)!}
 \le64AP\,2^{-L}\exp(2P).
\] When \(i=0\) the error is zero. Consequently, \[
 |f_\nu^{(i)}(j)/i!| \le2^{3RP}64AP\,2^{-L}\exp(2P)<2^{-L/2}.
\] Here \(\lg(64AP)\le P\), \(2/\log 2<3\), and \(3RP+4P<L/2\).

Restrict now to the nodes of positive multiplicity. Define \[
 B_j(y)=\prod_{s\ne j}\left(\frac{y-s}{j-s}\right)^{\mu_s},
 \qquad
 \mathcal H(y)=\sum_j B_j(y)
 \sum_{i=0}^{\mu_j-1}(y-j)^i[v^i]\frac{f_\nu(j+v)}{B_j(j+v)}.
\] Square brackets denote formal coefficient extraction. Each summand has degree at most \(M-1\), vanishes at the other nodes to the prescribed orders, and agrees with \(f_\nu\) at the given node to order at least \(\mu_j\). In the expansion of \(1/B_j(j+v)\), since \(|j-s|\ge1\), the absolute values of the coefficients are bounded coefficientwise by those of \((1-v)^{-M}\). Through degree \(M-1\) these are at most \(\binom{2M-1}{M-1}<2^{2M}\). Convolution with the coefficients of \(f_\nu\) uses at most \(M\) terms per coefficient. There are \(M\) coefficients in total, and \(|l-j|\le2R,\ |B_j(l)|\le(2R)^M\). Therefore \[
 |\mathcal H(l)|\le M^2 2^{2M}(2R)^{2M}2^{-L/2}
 \le2^{(k+8)M-L/2},
\] using \(\lg R<k/2\) and \(\lg M\le M\).

Write \(\Pi(y)=\prod_j(y-j)^{\mu_j}\). Subtracting \((f_\nu(l)-\mathcal H(l))\Pi/\Pi(l)\) from \(f_\nu-\mathcal H\) yields at least \(M+1\) real zeros counted with multiplicity. Differentiation reduces each positive multiplicity by one and supplies one further zero between consecutive distinct zeros, since on the intervening closed interval a nonconstant function vanishing at both ends has an interior extremum with derivative zero. A constant zero interval gives the same conclusion. Thus a zero remains after \(M\) differentiations. At such a point \(v\in[-R,R]\), since \(\deg\mathcal H<M\) and \(\Pi^{(M)}=M!\), we have \[f_\nu(l)-\mathcal H(l)=\Pi(l)\,f_\nu^{(M)}(v)/M!.\] Each differentiation multiplies a summand by its \(\lambda\), of modulus at most \(2^{-h_*}P\). Thus \(|f_\nu^{(M)}(v)|\le 2^{3RP}(2^{-h_*}P)^M\). Using \(|\Pi(l)|\le(2R)^M\) and \(M!\ge(M/e)^M\) gives \[
 |f_\nu(l)-\mathcal H(l)|
 \le2^{3RP}\frac{(2R\,2^{-h_*}P)^M}{M!}
 \le2^{3RP}\left(2e\,2^{-h_*}RP/M\right)^M
 <2^{(8-h_*)M}.
\] For the last step use \(M>.714RP\), \(3/.714<5\) and \(2\cdot2.719/.714<8\). For every row, \[
 h\ell_--m_*/4>0,\qquad 2\ell_--25m_*/(4C)>1 .
\] Thus \((h_*-8)M>(m_*(1/4+6.25/k)D+1)RP\). Also \(L/2-(k+8)M>(31k-8)M\), which exceeds the same right-hand side because \(D\le k/8\) and \(M>.714RP\). Each of the two terms is less than half of the lower bound for the modulus in (2), a contradiction. This completes the induction in both directions.

\subsection{Nonvanishing of the final determinant}\label{nonvanishing-of-the-final-determinant}\label{sub:10.7}

Order the columns by their layer number \(h'\). If two columns in the same layer have \(\mathbf V\) congruent modulo \(2^m\), the difference of their projections lies in \(2^m\Lambda\) and has supremum norm at most \(P\le\sigma_0 2^m\). The strict minimum-distance bound makes this difference zero. Since \(|j_1-j_2|<2P/k<2^m\), the last coordinate gives \(j_1=j_2\), so the two columns coincide. Both operations of taking differences translate the entire collection and preserve the distinctness of the triples \((\mathbf v,h',j)\).

For an integer \(a\), the binomial coefficient \(\binom a{2^u}\) is integral and its reduction modulo 2 is the \(u\)-th bit of \(a\bmod 2^m\), for \(0\le u<m\). To see this, take the coefficient of degree \(2^u\) in \((1+v)^a\) in the ring of formal power series modulo 2. Since \((1+v)^{2^m}=1+v^{2^m}\), it suffices to consider \(0\le a<2^m\). Negative powers are treated by inverting a series with constant coefficient 1, with coefficients \(\binom{-a}{j}=(-1)^j\binom{a+j-1}j\) (\(a>0\)). The binary expansion of the nonnegative representative gives the desired coefficient by expressing the series as a product of the factors \(1+v^{2^i}\).

For a target column \(i\), choose the factor \(\binom{X_v}{2^u}\) or \(1-\binom{X_v}{2^u}\) according as the relevant bit of its coordinate is 1 or 0. Multiply over all \(1\le v\le p+1\) and \(0\le u<m\) to form \(Q_i(\mathbf X)\). It has rational coefficients, takes integer values, and on columns of the same layer has values modulo 2 forming the identity matrix. Its degree satisfies \[
 \deg Q_i\le(p+1)(2^m-1)<DP/(4\sigma_1)<T_{h'_i}.
\] Since \(0\le h_i^\prime<H_0\), the induction gives all the required vanishing relations at \(l_i=h_i^\prime\). Write \(b_j\) for the exponent of \(\phi\) in the \(j\)-th column and form the square matrix
\[
 \mathcal A_{ij}(Z)=Q_i(\mathbf V(j))(\epsilon_j\phi^{b_j})^{l_i}Z^{l_i h'_j}.
\] By the vanishing of the \(f_\nu(l_i)\), the matrix \(\mathcal A(W_0)\) has a nonzero kernel vector \((C_j)\). Each coefficient of its determinant is integral because \(\epsilon,\phi\) are units. For any permutation \(\rho\), the formal exponent of \(Z\) is \(\sum_i (h'_i)^2-\frac12\sum_i(h'_i-h'_{\rho(i)})^2\). Thus only permutations preserving the layers contribute to the highest-degree term. After extracting the unit factor from each column in each layer, its coefficient is the product of the determinants of the within-layer matrices of \(Q_i(\mathbf V(j))\), each congruent to 1 modulo 2. The coefficient is therefore a unit at \(\mathfrak l\). As \(W_0\) has negative valuation there, the highest-degree term has uniquely minimal valuation and cannot cancel with the other terms. The constant-polynomial case is also nonzero. This contradiction proves \(k<k_0\).

\subsection{Conversion to a height bound}\label{conversion-to-a-height-bound}\label{sub:10.8}

Take \(u=k_0+\lceil\lg A\rceil\). Because \(k\) is an integer, \(L\le2^{k_0-1}\). Hence \(A\log w<A\lg w<2^{u-1}\), and \(n\le2+(A\lg w+\lg(3/2))/\lg\phi<2^u\), using \(\phi^3>4\) and \(u>128\) in the last step. This is the index bound used for the individual divisibility products.

\subsection{Numerical bounds}\label{numerical-bounds}\label{sub:10.9}

The program \path{high/params.py} computes the propagation inequalities using integer and rational arithmetic. For the natural logarithm of \(1\le a/b\le2\), let \(z=(a-b)/(a+b)\) and use \(2\sum_{i=0}^{31} z^{2i+1}/(2i+1)\), whose tail is at most \(2z^{65}/(65(1-z^2))\). Each term is multiplied by \(10^{24}\) and rounded down; the total error including the tail is less than 33 units in the last place. For a base-2 logarithm, first extract an integral power of 2, then divide the upper bound from the series by a lower bound for \(\log 2\). An upper bound for \(e\) is obtained by truncating the series at index 9 with tail at most \(11/(10\cdot10!)\). The minimum slack in the first of the two inequalities in Subsection~\ref{sub:10.6} is \(49/2000000\), attained in the quadratic cross-group row. The minimum slack in the second occurs in the quadratic within-group row, where \(1.428-6.25/17>1\).

Using the table of independently computed covolume bounds, we evaluate \(k_0-2B(k_0)-\lg k_0-8\) for the respective \(D,F,k_0\). All 613 values are positive. Over the additional 33 rows the minimum is greater than \(.05622319\), at \((39,8)\); over the final 47 rows the minimum is greater than \(.00234658\), at \((36,13)\). For comparison, \path{high/params.py} with second argument \path{supplement} checks the earlier forms of the estimates. It takes \(\sigma_0=.47\) for the 16 rows marked \texttt{relative6} and \(.50\) for the remaining 31. The resulting exponents equal the comparison thresholds on the 35 relative rows and are smaller on the other 12. All the corresponding margins are positive.

For \(k_0=210100000,\ D=2A(A+1)+64\), the propagation margins at the five specified endpoint values of \(F\), rounded down, are as follows.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Case
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(A\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(F\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Margin rounded down
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Middle absolute & 2223 & 68796066 & 34771114 \\
Middle quadratic & 2223 & 75691813 & 20979620 \\
Absolute case in the high range with middle-range parameters & 2480 & 82502296 & 73025 \\
Quadratic cross-group case & 2480 & 83562820 & 5977 \\
Quadratic within-group case & 2480 & 85893542 & 661545 \\
\end{longtable}

The small indices and the four initial exponent pairs are resolved in Sections~\ref{sec:1} and~\ref{sec:13}.

\section{Two rounds of index projection and common divisibility}\label{sec:11}\label{two-rounds-of-index-projection-and-common-divisibility}

\subsection{Recurrences, signs, and divisibility targets}\label{recurrences-signs-and-divisibility-targets}\label{sub:11.1}

Put \[
 U=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 U^j=\begin{pmatrix}F_{j-1}&F_j\\F_j&F_{j+1}\end{pmatrix}.
\] We have \(\det U=-1\) and \(\det(U^j)=(-1)^j\). The off-diagonal entry of \((U^n)^{-1}\) is \(-F_n/(-1)^n\), giving \(F_{-n}=(-1)^{n+1}F_n\). From \(U^6=4U^3+I\) we obtain \(F_{3j+6}=4F_{3j+3}+F_{3j}\), with initial pair \((0,2)\). For an odd prime \(p\), the identity \(F_{3j+3}=F_{3j}+2F_{3j+1}\) shows that return to the initial pair is equivalent to \(U^{3j}=I\). If \(T\) is the order of \(U\) modulo \(p\), the period of the three-step recurrence is \(L=T/(T,3)\). For \(M=1053360\), the order of \(U^M\) is \[
 f=\frac{L}{(L,M/3)}=\frac{T}{(T,M)}.
\] The required periods are found by iterating the corresponding one-step or three-step recurrence until its first return. Loop bounds in the programs serve only as assertion thresholds.

Use the four rows of Subsection~\ref{sub:13.1} after the global projection. In rows I and III write \(N=h+Mk\), \(|N|=n\). Row I has \(h=0\) and even \(n\). For the plus sign take \(z=w,N=n\). For the minus sign with \(A-B\) odd set \(z=-w,N=(-1)^A n\), so
\[
 F_N=(-1)^A F_n=(-1)^A(w^A-w^B)=z^A+z^B.
\]
If \(A-B\) is even, both exponents are odd. Keep \(N=n,z=w\) and the original sign. In row III, \(n\) is odd. Choose \(N=\pm n\equiv3\pmod M\), so \(h=3\) and \(F_N=F_n=w^A+w^B\). A slot \((h,\sigma)\) now denotes the equation \(F_N=z^A+\sigma z^B\) with this residue \(h\). In row I, \(k\ne0\) since \(n>0\). In row III, \(k\ne0\) since \(F_3=2<2^A+2^B\). For any \(C>0\) with \(C\mid k\), row I gives \(MC\mid n\) and row III gives \(MC\mid N-3\), hence \(n/3\equiv\pm1\pmod{MC/3}\) in row III. In either row \(n\ge MC-h\).

Suppose row I holds with \(A,B\) odd, \(B\ge3\), \(A\le2772\), \(A/B\le15\) and \(s=1\). We construct a list as follows. Start with \(V=80\mid M\). Visit the primes \(p\equiv3\bmod4\) up to \(11867\) in increasing order. Set \(d=p-1\) for \(p\equiv\pm1\bmod5\) and \(d=p+1\) otherwise. Skip \(p\) if \(d\nmid V\). For every retained prime, raising \(U\) to \(d\) by repeated squaring modulo \(p^2\) gives \(p\parallel F_d\). Append \(p\) and replace \(V\) by \(Vp^2\). Trial division through \(\lfloor\sqrt p\rfloor\) suffices for primality, since the smaller factor in a nontrivial factorization is at most \(\sqrt p\). The computation in \path{checks/indices.py} gives 161 entries and \(\sum_p\lfloor\lg p\rfloor=1711\).

Inductively \(V\mid n\) before each update. As \(d\mid V\) and \(p\nmid d\), the lifting formula of Subsection~\ref{sub:5.1} gives \(v_p(F_n)=v_p(F_d)+v_p(n/d)=1+v_p(n)\). If \(p\nmid w\), then \((w^{(A-B)/2})^2\equiv-1\pmod p\), impossible by the order-four argument of Section~\ref{sec:1}. Thus \(1+v_p(n)=Bv_p(w)\), so \(p^{B-1}\mid n\). Since \(B-1\ge2\) and \(p\nmid V\), the updated \(V\) divides \(n\).
The fixed-exponent estimate of Subsection~\ref{sub:7.1} now gives
\[
 1700(B-1)<\lg n<33(2A+10)+12\le990B+342<1700(B-1).
\]
Here \(A\) odd gives \(A\le2771\), as required in Subsection~\ref{sub:7.1}, and \(710B>2042\) for \(B\ge3\). This excludes the positive sign in row I for these pairs.

\subsection{Preliminary projection and global projection}\label{preliminary-projection-and-global-projection}\label{sub:11.2}

The two projections are implemented in \path{cpp/prior.cpp} and \path{cpp/project.cpp}. For \(n=3m\), the base index is encoded as \(4m+\epsilon\), with the positive and negative bits equal to 1 and 2, respectively. The first step enumerates all residue classes \(m\bmod240\); padding in the final word is cleared by the image table of the first nonempty group. For each factor \(\lambda\) after 240, the classes \(r+jc\bmod \lambda c\), \(0\le j<\lambda\), partition the old class \(r\bmod c\). Copy its surviving sign bits to each lift. When \(L\mid\lambda c\), the Fibonacci residue \(F_{3(r+jc)}\) is fixed on that lift. Clear a bit exactly when that value is absent from the corresponding image of \(z^A+s z^B\), \(0\le z<p\). Apply the same test at the first modulus when \(L\mid240\). Intersect the masks at each step, so a cleared sign cannot reappear. The successive factors of the preliminary projection are \[
240,7,4,3,5,13,11,17,19,29,23,31,37,43,3.
\] Their final product, \(459492105307435200\), exceeds \(\lfloor2^{60}/3\rfloor\). One may therefore restrict to actual integers satisfying \(5000\le3m\le2^{60}\) and test them using the remaining small primes. The successive factors of the global projection are \[
240,7,11,19,3,4,5,13,17,29,23,31,37,43,3.
\] After the fourth factor the modulus is \(351120=M/3\); the already permitted classes \(0,\pm1\) are skipped, together with \(\pm3\) for \((5,1)\) and \(\pm4\) for \((7,4)\). Both main tables use the odd primes \(p\le2500\) for which \(L\) divides the final product, applying each test at the first modulus divisible by \(L\). The preliminary table additionally tests the final integers directly with unused odd primes \(p\le875\). The global table also uses all primes \(2500<p\le16000\) whose periods divide the final product. All masks include base zero; integer encodings and final-layer strides are smaller than \(2^{63}\). The scanning conditions on the coprime parameters \((A-B,B)\) are equivalent, respectively, to \(A\le8191,7B<5A,A\le31B\) and \(A\le16383,7B<5A,A\le15B\). There are exactly 27823346 and 105680004 signed entries. Both final lists are empty. Consequently \(n\ge5000\) implies \(n>2^{60}\) on the first domain, and on the second domain each solution lies in a skipped class.

\subsection{Induction on forced divisibility layers}\label{induction-on-forced-divisibility-layers}\label{sub:11.3}

The three slots are \((h,\sigma)=(0,+1),(0,-1),(3,+1)\), in this order. Write \[
 I_p(A,B,\sigma)=\{z^A+\sigma z^B\bmod p\mid 0\le z<p\}.
\] For each pair and slot start with \(d=1\), recording the successive prime-power layers of a divisor \(d\mid k\). If \(r\) is prime, \(r^e\parallel f\), and \(t=f/r\mid d\), then failure of \(r^e\mid k\) implies \(k\equiv tu\pmod f\) for some \(1\le u<r\). Necessarily \[
 F_{h+Mtu}\bmod p\in I_p(A,B,\sigma).
\] Each surviving \(u\) is recorded as \(tu/r^{e-1}\bmod r\), so that intersections across different primes \(p\) concern the same coordinate \(k/r^{e-1}\bmod r\). Empty intersection implies \(r^e\mid k\). For an unrecorded layer, \(t\mid d\) ensures \(v_r(d)=e-1\). Thus \(r^e\mid k\) gives \(rd\mid k\). Record the layer by replacing \(d\) by \(rd\). If no rule applies, the layer stays unrecorded. Primes \(r\) dividing \(M\) are permissible, since the controlled variable is \(k\).

If \(2^e\parallel f\) and \(e\ge2\), one may instead take \(t=f/4\mid d\) with target \(2^{e-1}\mid k\). If \(2^{e-1}\nmid k\), then \(k\equiv tu\pmod f\), and only \(u=1,3\) need be considered. Both project to 1 in the coordinate \(k/2^{e-2}\bmod2\), so this test takes the union of the two images. The bit is retained if either odd residue gives a value in the image, including zero. More generally, take \(t\mid d\), \(v=v_r(t)=v_r(d)\), and \(c=r\) or \((r,c)=(2,4)\). It suffices that \(U^{Mtc}=I\bmod p\). If \(r^{v+1}\nmid k\), then \(u=k/t\bmod c\) is defined and \(r\nmid u\). The class to retain for each admissible \(u\) is \(tu/r^v\bmod r\), since this is \(k/r^v\bmod r\). This rule also covers the subsequent tail table and the prefixes of the long tables for individual pairs.

\subsection{Actual range of the three-slot tables}\label{actual-range-of-the-three-slot-tables}\label{sub:11.4}

The exponent domain is \[
15\le A\le3124,\qquad3\le B<A,\qquad A-B\le915,\qquad
7B<5A\le75B,\qquad(A,B)=1.
\] There are 618029 rows ordered increasingly by \(A\) and then by \(B\). The first table orders its bits by the 53 odd primes from \(3\) through \(251\). Each odd prime \(p\le23700\) is examined, retaining only cases in which \(f>1\) is a squarefree product of these primes and the number of representatives described below is less than 65536. The sole prime satisfying the first two conditions but failing the representative bound is \(p=23311\), with 65664 representatives and \(f=37\). The actual table uses 1239 primes \(p\) and 1711 rules. Each pass scans in increasing position order, setting a bit immediately upon empty intersection. The successive four passes add 75989607, 394853, 7, and 0 bits, a total of 76384467. Counting nonzero bases, reconstruction of the representative images requires 374155461492 entries.

The second table appends the squares and higher powers of each odd prime, ordered first by prime and then by increasing exponent, up to 20000; it finally appends \(2,4,8,\ldots,16384\), giving 120 layers altogether. Only odd primes \(p\le8200\) with \(f\) divisible by a square or even, and with all layers representable, are retained. There are 114 actual primes \(p\) and 210 rules, requiring 4128810192 representative-image entries. The three passes add 11163826, 215546, and 0 layers, a total of 11379372. Each bit for \(r^j\) contributes precisely one factor \(r\). The lower layers are checked before adding an upper layer, so the layers are contiguous. The program \path{cpp/branch.cpp} uses the single-step recurrence, direct power tables, and reverse-order completion to derive every new layer independently from the initial table. For every odd prime \(p\le8200\) for which all prime divisors of \(f\) are at most 251, the largest power of each prime dividing \(f\) occurs in the bit table. This can be checked by powering \(U\) modulo \(p\) until its first return, then factoring \(f=T/(T,M)\) by trial division. The program \path{checks/table.py} checks the contiguity of the layers and the three minima. The minimum value of \(Md-h\) in each slot is, respectively, \[
14572142781422947163849862729041460394502712527952153292476000,
\] \[
14572142781422947163849862729041460394502712527952153292476000,
\] \[
46807091761188760163897583772683352840155182607860149358735997.
\] The first two minima occur at \((1473,1012)\) and the third at \((437,43)\).

\subsection{Tail table}\label{tail-table}\label{sub:11.5}

Number the rows \(i\) and slots \(j\) from 0. Put \(Z=Md\) after the second table. In \path{data/tail.txt} the keys \(3i+j\) increase strictly. Comparing the largest selected \(Z\) and smallest omitted \(Z\) with \(2^{256}+3\) gives precisely the 227051 slots with \(Z\le2^{256}+3\). For each slot process its successive blocks in order. A block specifies a prime \(r\nmid Z\) and a list of pairs \((p,t)\). Verify primality of \(p\), \(Mt\mid Z\), \((r,t)=1\) and \(U^{Mtr}=I\bmod p\). In \path{cpp/tails.cpp} the matrix is \(J U J\), with \(J\) interchanging the two coordinates. Since \(J^2=I\) and \(U\) is symmetric, this gives the same off-diagonal entries in all powers. For each \((p,t)\), form the set of \(tu\bmod r\) for which \(1\le u<r\) and \(F_{h+Mtu}\bmod p\in I_p(A,B,\sigma)\). The intersection of these sets over the pairs in each block is empty. Replace \(Z\) by \(rZ\). There are 354567 such updates, 3920445 local tests and 35252773471 bases with maximum \(p=75181\). Every final \(Z\) exceeds \(2^{256}+3\), giving \(n\ge Z-h>2^{256}\) for the slots under consideration. The common sieve below starts from the masks before these updates.

\subsection{Common sieve for two slots}\label{common-sieve-for-two-slots}\label{sub:11.6}

For each of the 361083 pairs in the wider exponent table, select \((3,+1)\) and one slot at \(h=0\). Choose \((0,+1)\) for \(A-B\) odd, and \((0,-1)\) for \(A-B\) even. In the latter case \(B\ge4\), \(A\le2652\) and \(A/B\le29/2\) allow the exclusion of \((0,+1)\) by Subsection~\ref{sub:11.1}. The masks, bit order, and ranges of all 722166 slots have been checked. The values of \(\lfloor\lg(Md-h)\rfloor\) range from 203 to 358; after selection, the entries below 256 in the three respective slot types number 42026, 162 and 48377. Before selection these counts were 72058, 71996 and 82997. The greatest common divisor of all \(d\) is \[
 C=4755834131838738585=3\cdot5\cdot7\cdot13\cdot17\cdot23\cdot29\cdot31\cdot37\cdot41\cdot43\cdot47\cdot53\cdot61.
\] The common sieve begins with \(r=2\), tests a second factor 2, and then handles the remaining missing odd primes through 397 in increasing order. For each slot we know \(C\mid k\) and seek to prove \(r\mid k/C\). If its mask contains \(r^{v_r(C)+1}\), then \(k\) is divisible by both this power and \(C\), hence by \(rC\). Otherwise put \(c=r\) (take 4 when \(r=2\)) and retain all residue classes \(j=k/C\bmod c\) satisfying \(r\nmid j\). Enumerate primes \(5<p<10^6\) with \(p\equiv\pm1\pmod r\) in increasing order until no class remains. First test period \(p-1\) and, if it fails, test \(2p+2\), certifying the period by an actual matrix identity. Let \(V=U^{MC}\bmod p\); require \(V\ne I,V^c=I\), and test whether the off-diagonal entry of \(U^hV^j\) lies in the modular image. Only classes not belonging to the image are removed. Within a pass \(C\) is fixed, and in the binary case 1 and 3 are retained separately throughout and intersected prime by prime. This is legitimate because \(j\) is now independent of \(p\). In \path{cpp/common.cpp} every such intersection is empty, proving \(rC\mid k\) in all slots.

Write \(C_0=4755834131838738585\) for the starting divisor. The first two binary tests give \(4C_0\mid k\). Starting again at \(2C_0\), multiply by each missing odd prime \(r\le397\) after its test to obtain \(\prod_{p\le397}p\mid k\). Altogether there are \(78-14+1=65\) successful steps. Taking the least common multiple of the two divisibility statements gives \[
 D_0=2M\prod_{p\le397}p\mid N-h.
\] The 9379 pending slots for the first 2 and the 120718 for the second 2 are handled separately. Direct calculation gives \(2^{555}\le D_0-4<2^{556}\); hence \(n\ge D_0-3>2^{555}\). The 65 steps in \path{cpp/common.cpp} use 26125732 initial pending slots in total and 2750 auxiliary primes counted with repetitions across steps. The largest is 235927. The representative images contain 1570304124975 base evaluations including zero. As an optional cross-check, \path{supplement/common_checks.py} reconstructs the eligible auxiliary primes through each logged stopping point and checks the initial slot count, prime count and last prime against the run log. The distinct count of pairs and the choice of the two slots are checked separately in \path{checks/slots.py}.

\subsection{Representative images and integer safety}\label{representative-images-and-integer-safety}\label{sub:11.7}

Let \(\lambda=p-1\). For a multiplicative generator \(\gamma\) modulo \(p\), the initial and tail tables enumerate its \(\lambda\) powers and check that they are distinct and nonzero. The common sieve need only verify \(\gamma^\lambda=1\) and \(\gamma^{\lambda/\ell}\ne1\) for each prime factor \(\ell\mid \lambda\). If the least positive return \(e\) were smaller than \(\lambda\), division with remainder would give \(e\mid \lambda\); a prime factor of \(\lambda/e\) would then contradict the tests. Thus all nonzero elements are again enumerated. Every program additionally includes base zero, which occurs in both modular images. The following representations are used.

\begin{itemize}
\tightlist
\item
  On each \(\ell^a=m\parallel \lambda\), the initial table uses \((1,B/A)\) if \(\ell\nmid A\), and \((A/B,1)\) otherwise; in the latter case the first coordinate is divisible by \(\ell\). There are respectively \(m\) and \(m/\ell\) choices. Coprimality guarantees that the simultaneous local scaling factors are units. Multiplying each local factor by \((\lambda/m)((\lambda/m)^{-1}\bmod m)\) and summing produces a unit modulo \(\lambda\); simultaneous multiplication by this unit merely permutes the generator exponents. The code verifies inverses and reconstruction. The preliminary projection similarly uses \((A-B,B)\), prioritizing the second coordinate, under the same principle.
\item
  The branch verification and common sieve classify by \(d=(A,\lambda)\), \(l=\lambda/d\), and \(B(A/d)^{-1}\bmod l\), with 0 used when \(l=1\). Given \(Ai\equiv dv\pmod \lambda\), all solutions are exactly \(i\equiv(A/d)^{-1}v\pmod l\). Since \((B,d)=1\), \(Bi\) runs over precisely the \(d\) lifts modulo \(\lambda\) of that class multiplied by \(B\). Hence both images coincide for identical keys; disjoint key segments are used for distinct \(d\). The branch program takes a representative \((d,j)\) with \(j\equiv B(A/d)^{-1}\pmod l\) and \((d,j)=1\). For every prime \(\ell\mid(d,l)\) we have \(\ell\nmid j\), since \((B,d)=1\). Impose \(j\equiv1\) modulo every other prime dividing \(d\), compatible by the Chinese remainder construction. The combined modulus divides \(\lambda\), so \(0\le j<\lambda\) suffices.
\item
  The common sieve takes \(\gamma^i\), \(0\le i<\lambda/2\), simultaneously handling \(-\gamma^i\). Put \(x=\gamma^{Ai},y=\gamma^{Bi}\). If both exponents are odd, the plus and minus signs give \(\pm(x+y),\pm(x-y)\), respectively. If \(A\) is even and \(B\) odd, both images include \(x+y,x-y\). If \(A\) is odd and \(B\) even, the plus image includes \(x+y,-(x-y)\) and the minus image includes \(x-y,-(x+y)\). The identity \(\gamma^{\lambda/2}=p-1\) is verified.
\item
  The initial table has \(p^2+p<2^{32}\), and the three-step return is checked within \(6p\) iterations; \(Mtu\) uses 64 or 128 bits. Indices are checked before shifting. The initial table uses at most 53 bits, the lifted table at most 120 bits, and the at most 251 classes for a single prime fit in four 64-bit words. The tail table has \(p\le896001,t\le2240,r\le800\), and the common sieve \(p<10^6\), so 64 bits suffice for matrix multiply-adds. In the common sieve the largest \(r\) is 397. The residue bit indices \(j\) are at most 396, so 512 bits suffice. The bound \(\sum_{d\le2660}\lambda/d\le(1+\log2660)\lambda<9\lambda\) bounds the length of the array of keys, by comparison with the integral of \(1/x\) and \(e^8>(27/10)^8>2660\). Extended-Euclidean coefficient-times-quotient products use 64 bits. Threads write to distinct primes, exponent records, or modular images; class clearing and state updates occur serially or within the single thread handling each slot. The full table requires a little-endian environment satisfying the layout assertions.
\end{itemize}

\subsection{Supplementary implementation checks for the individual-pair long tables}\label{supplementary-implementation-checks-for-the-individual-pair-long-tables}\label{sub:11.8}

The programs \path{cpp/plain.cpp} and \path{cpp/seed.cpp} first compute the initial \(A+1\) values of \(P(16m+j)\) in 16 columns, where \(P(X)=X^A+\sigma X^B\). Taking forward differences lowers the degree by at least one at each step, so the \(A\)th difference is constant. Updating \(D_i\leftarrow D_i+D_{i+1}\) from lower to higher order produces the next row. The final incomplete group of fewer than 16 bases uses only the remaining columns. Seed tables use \(M=30240\), with an additional \(h=6\) for \((4,3)\). Ordinary tables use \(M=1053360\), with additional \(h=9,12\) for \((5,1),(7,4)\), respectively. When both exponents are odd, the minus slot is separately included according to the actual records; the \texttt{bothodd} batch checks only row I with the minus sign and row III with the plus sign, and must therefore be combined with the above exclusion of row I with the plus sign. In the individual long tables the mask bits, starting with the least significant, address \((0,+),(3,+)\), then \((0,-)\) when both exponents are odd, followed by the exceptional positive slot when present. In \texttt{bothodd} the two bits address \((0,-),(3,+)\). For a triple whose bit is unset the corresponding set of surviving residues is left unchanged.

Prefixes appearing in the individual-pair long tables are fully checked by \path{local/products.py}. Every main-table triple is first checked to satisfy that \(t\) divides the previously obtained product, before the new prime \(r\) is adjoined. Since the mathematical proof proceeds by induction on row number, the local implications can in practice be established in parallel. The C++ checker for a table with a prefix reads the resulting initial product from the main header. All 171 prefixes concern pairs of opposite parity with slots \((0,+),(3,+)\), and start with \(d=1\).
For a prime-power prefix put \(Q=r^{v_r(d)}\) and require \(Q\mid t\mid d\) and \(U^{Mtc}=I\) modulo the auxiliary prime, with \(c=r\) or \((r,c)=(2,4)\). If \(r\nmid k/Q\), then \(j=k/t\bmod c\) is prime to \(r\). For each triple first take the union of \((t/Q)j\bmod r\) over its admissible \(j\). Intersect these unions across triples. In particular for \(r=2,c=4\) both odd residues must be tested. Empty intersections in each slot give \(rQ\mid k\), hence \(rd\mid k\), so replace \(d\) by \(rd\).

For example, in \path{data/next/33_8.pre} the row with \(r=Q=2\) contains the triples \((449,2,2)\) and \((641,2,4)\). The preceding rows have supplied exactly one factor 2. Repeated squaring gives
\[
 U^{2M}\equiv\begin{pmatrix}105&431\\431&536\end{pmatrix}\pmod{641},\qquad U^{4M}\equiv-I .
\]
For \(h=3\) the values at \(j=1,3\) are \(431+2\cdot536\equiv221\) and \(-221\equiv420\). To compute the image, start with the empty set and for each \(0\le z\le640\) set \(v_0=z,\ v_{i+1}=v_i^2\bmod641\) for \(0\le i<5\). Insert \((zv_5+v_3)\bmod641\). There are 406 distinct entries and none equals 221. At \(z=549\) the five successive squares are \(131,495,163,288,255\), and \(549\cdot255\equiv257\), giving \(257+163=420\). Thus the second triple retains the class \(1\bmod2\) at \(h=3\), even though \(j=1\) fails. At \(h=0\) neither \(431\) nor \(641-431=210\) is marked. For the first triple \(U^{2M}\equiv-I\bmod449\). The same enumeration with \(0\le z<449\) marks 293 residues, including \(0\) but excluding \(447\). The targets at \(h=0,3\) are \(0,-2\), respectively. Thus the first triple excludes the odd class at \(h=3\), and the second excludes it at \(h=0\), proving \(4\mid k\) separately in both slots.

The AVX-512 long tables use the quotient by signs. For an odd prime \(p\), first use the permutation of nonzero residues by multiplication to prove \(x^{p-1}=1\), then verify \(x^{(p-1)/(2\ell)}\ne\pm1\) for each prime factor \(\ell\mid(p-1)/2\). The first return modulo sign is exactly \((p-1)/2\). For exponents of opposite parity, adding and subtracting the odd-power term gives the additive images of the two bases. For both-odd exponents, after fixing the sign, an image is represented by \(\min(y,p-y)\). Excess indices in the last vector block still give legal bases. An initial zero target is always treated as reachable. The coarse bit arrays may have collisions; actual clearing modifies only exact bits addressed by the full value \(y\). The coarse tables of sizes 8192 and 131072 require right shifts of 13 and 17 bits, respectively, consistent with the packing code.

For vector modular multiplication, take \(R=2^{32}\), \(b=\lceil cR/p\rceil\), \(q=\lfloor xb/R\rfloor\). Since \(0\le x<p<R\), we have \(-p<xc-qp<p\). The low 32-bit residue \(z\), followed by the unsigned operation \(\min(z,z+p\bmod R)\), gives the correct result since \(2p<R\). The upper halves of products in even and odd lanes are obtained by multiplication in place or after a right shift of 32 bits, respectively, and interleaved using mask 0xaaaa.

In the two-slot opposite-parity programs, when testing only a small number of nonzero targets \(y\), a hit is detected by whether \(\gcd(X^A+X^B-y,X^{p-1}-1)\) has positive degree. Every nonzero element is a root of the latter polynomial, whose degree is exactly \(p-1\), so the criterion is equivalent in both directions. Remainders are computed by squaring and bitwise multiplication by \(X\), reducing high-degree terms via \(X^A=y-X^B\). Each column initially contains at most \(A\) products, and each of the two types of contributions from above occurs at most once. For the ordinary scalar test \(A\le64,\ p\le400000000\), and for its extended version \(A\le85,\ p\le300000001\). Thus \((A+2)p^2<2^{64}\). Scalar modular reduction estimates the quotient with \(\lfloor2^{64}/p\rfloor\), underestimating by at most one; at most one further subtraction is needed. Long division eliminates leading terms successively, does not revisit eliminated positions, and strictly decreases degree.

The eight-lane IFMA implementation uses \(R=2^{52}\), representing each field element as \(xR\bmod p\). Iteration \(t\leftarrow t(2-pt)\) squares \(1-pt\), so six steps from initial value 1 give \(pt=1\bmod2^{64}\). For an unreduced sum \(a\), take \(q=(-ta)\bmod R\); the low 52 bits of \(a+qp\) vanish, and the upper-half sum needs one carry precisely when \(a\bmod R\ne0\). Since \((A+2)p<R\), we have \((a+qp)/R<2p\), so one subtraction suffices. Symmetric terms of a square use \(2x_i x_j\), still with \(2x_i<2^{32}\). For successive degrees \(d+1,d\), one Euclidean step eliminates \(X^{d+1}\) and then \(X^d\), leaving degree at most \(d-1\). At the start of each step, an active lane missing its expected nonzero leading coefficient is checked by scalar division instead. After \(d=1\), a common linear factor exists exactly when the constant remainder vanishes. The target \(y=0\) is initialized as a hit. An additional script self-test comparing all residues uses the direct vector enumeration. Scalar and IFMA self-tests concern selected residues only; the full check uses the identities above and full record-by-record evaluation. For each slot a residue already excluded stays excluded upon further intersection. The polynomial test in \path{local/pair.sage} takes the gcd with \(X^p-X\), which includes the zero base.

The command \texttt{bash supplement/arithmetic.sh} compares the arithmetic kernels independently. Across 11 primes and 12 exponent pairs, eight targets each were taken, comparing an independent implementation using ordinary polynomial multiplication, long division, and least-significant-bit-first modular exponentiation against the scalar and IFMA kernels, for 1056 comparisons. A further 176000 vector modular multiplications were cross-checked, with maximum test prime 299999977.

\section{The second determinant for the original exponents and the narrow table}\label{sec:12}\label{the-second-determinant-for-the-original-exponents-and-the-narrow-table}

\subsection{Entry conditions and column definitions}\label{a.-entry-conditions-and-column-definitions}\label{sub:12.1}

By Sections~\ref{sec:3}, \ref{sec:5} and the first projection in Section~\ref{sec:11}, after the four seed pairs have been treated as in Section~\ref{sec:2}, we have \(a\le8191,n>2^{60},7/5<a/b\le15\). Put \(\ell=\log x,u_x=\lg x,\alpha=\log\phi,\kappa=\log\sqrt5,\ L=\lceil19\cdot1.26\ell\rceil\). From \(F_n\ge\phi^{n-2}\) and \(F_n\le3x^a/2\) we obtain \(a\ell\ge(n-2)\log\phi-\log(3/2)>.47\cdot2^{60}\). First prove the ratio bound over the entire range of original exponents \(a\ge580\). When \(b\ge400\) and \(b\ge.7072a\), the second spectral specialization P2 gives \(R_b b/a-1/3>1.6\cdot10^{-8}\), while \(a\ell>.47\cdot2^{60}\), contradicting \((R_b b/a-1/3)a\ell<5\) from (P2). If \(b<400\), then \(399<.7072\cdot580\) gives \(b<.7072a\). The numerical lower bound is verified by rational arithmetic below. Hence for every \(a\ge580\) we have \(g>.2928a\), without assuming \(g\ge580\). Now assume \(g=a-b\ge580\) only for the second determinant itself; since \(a\ge581\), \(b\ge39\). The preceding bound for \(a\ell\) implies \[\ell>((2^{60}-2)\cdot .48-1)/8192>2^{40},\qquad u_x>2^{40},\quad L>10^{12}.\] If every \(p\mid x\) were at most \(2^{22}\), the prime-by-prime initial multiplicity and binomial lifting established above, together with the formula for \(v_2(F_n)\) in Subsection~\ref{sub:5.1}, would imply \[x^{b-1}\le x^b/\operatorname{rad}(x)\le2n\le10a u_x.\] But \(2^{38u_x}>81910u_x\) (the difference of logarithms increases on \(u_x\ge1\) and \(2^{38}>81910\)), a contradiction. Hence there exists \(p>2^{22}\) dividing \(x\), and \(p\nmid5a\). The numerical lower bound follows by exact rational verification of \((.47134668-1.365\cdot.501/400^2)\cdot.7072-1/3>1.6\cdot10^{-8}\). Here \(1-\sqrt{1-1/b^2}\le .501/b^2\) for \(b\ge400\) by rationalizing the difference.

Set \(D=19,\mu=1.26,c=.06078,J=DL,N_0=DL(L+1)/2\). The column indices are \(j=0,\ldots,18\), \(r=0,\ldots,L-1\), \(i=0,\ldots,L-r-1\), and write \[t=r/L,\ \epsilon=(-1)^{r+1},\ d=\epsilon\lceil r/2\rceil,\ f(t)=\min(.59t,.245),\quad
w=i-\lfloor(L-r)/2\rfloor-\epsilon\lfloor Lf(t)\rfloor,\] \[K_j=\operatorname{nint}(-(j-9)\ell/(2\kappa)),\quad
\tau_j=\operatorname{nint}((j\ell+\kappa K_j)/\alpha),\] \[m=-3d-2w-\tau_j,\quad k=2d+w+K_j,\quad
U=am+nj,\ V=ak-j,\ \beta=\phi^m(\sqrt5)^k x^j.\] Here \(U\) is a column coordinate, local to this determinant. The row indices are \(-9\le l\le9,u,v\ge0,u+v<L\); the original matrix has determinant \[\mathcal D=\det[\binom{(U+nV)/a}{u}\binom Vv\beta^l].\] Since \((U+nV)/a=m+nk\), the proof of Subsection~\ref{sub:5.2} applies. The lowest Laurent term must pair \(j=9-l\), and the affine two-variable transformation in each block has determinant \(a\). Each prefix of \(d\) consists of consecutive integers and its new point is an endpoint. At fixed \(r\) the \(w\) are a translate of consecutive integers. Thus the lowest coefficient is a unit in \(\mathbb Z_{(p)}[\phi]\). Substitution gives \(\mathcal D\ne0\).

\subsection{Integral elements, local factors, and real changes of basis}\label{integral-elements-local-factors-and-real-changes-of-basis}\label{sub:12.2}

As in Subsection~\ref{sub:5.2}, let \(K_*,J_*\) be the maxima of \(-\sum kl,-\sum jl\) over permutations, respectively. For \(Y=(\sqrt5)^{K_*}x^{J_*}\mathcal D\) we have \(|\operatorname{Norm}Y|\ge1\). Put \(\Theta=n\alpha-\kappa-a\ell\), so \(|\Theta|\le4e^{-g\ell}\) by that same argument.

Fix \(p^e\Vert a\). For \(h\ge1\), consider the residues represented by \(0,-1,\ldots,1-h\) modulo \(p^e\). Put \[
 C_p(h,e)=\begin{cases}
 (p-1)^{-1},&h\ge p^e,\\
 \left(\sum_{i=0}^{\min(p,h)-1}\bigl(1+C_p(\lfloor(h+p-1-i)/p\rfloor,e-1)\bigr)^{-1}\right)^{-1},&h<p^e.
 \end{cases}
\] Induction gives \(1/(p-1)\le C_p(h,e)\le e+1/(p-1)\). For each integer \(0\le d<L\) construct a monic polynomial \(P_d\in\mathbb Z[Z]\) of degree \(d\) such that on these classes \[ v_p(P_d(z))\ge d C_p(h,e)-1-\log_2 L-e(e+3)/2 .\] In the full-set case the falling factorial satisfies this by \(\sum_{i\ge1}\lfloor d/p^i\rfloor=(d-s_p(d))/(p-1)\), where \(s_p(d)\) is the sum of the base-\(p\) digits. Among any \(d\) consecutive integers there are at least \(\lfloor d/p^i\rfloor\) multiples of \(p^i\); expansion in base \(p\) proves the displayed identity, and \(s_p(d)/(p-1)\le1+\log_2 L\). For the recursive bounds on \(C_p\), the reciprocal sum has at most \(p\) terms, each at most \((p-1)/p\), and its reciprocal is at most \(1+C_p\) for any one branch. In the recursion let \(h_i=\lfloor(h+p-1-i)/p\rfloor\) be the nonempty subclass sizes and assign to each branch a degree at least \(\lfloor d C_p(h,e)/(1+C_p(h_i,e-1))\rfloor\), distributing the remaining degrees arbitrarily to give total degree \(d\). Replace the subpolynomial \(P^{(i)}_{d_i}\) by \(p^{d_i}P^{(i)}_{d_i}((Z+i)/p)\) and multiply. Each factor is monic with integral coefficients, and on branch \(i\) its valuation is at least \[d_i(1+C_p(h_i,e-1))-1-\lg L-(e-1)(e+2)/2.\] The other factors are integral there. Rounding loses at most \(1+C_p(h_i,e-1)\le e+1\), exactly the difference of errors on the two levels.

For fixed \((l,u)\) in ascending order of \(v\), replace \(\binom Vv\) by \(P_v(V)/v!\). This is a rational unitriangular basis change. Since \(V\equiv-j\bmod p^e\), the valuation lower bound in each row is \[ v(C_p(D,e)-1/(p-1))-145-\log_2 L.\] Indeed \(v_p(v!)\le v/(p-1)\) and \(e\le12\), so \(1+e(e+3)/2\le91<145\). Round each row valuation bound up and factor out the corresponding power of \(p\); every denominator-cleared permutation term then belongs to \(\mathbb Z_{(p)}[\phi]\), including the cases \(p=5\) or \(p\mid x\). Writing \(b_p\) for the sum of the rounded row bounds, \(p^{-b_p}Y\) belongs to \(\mathbb Z_{(p)}[\phi]\). Taking the norm shows that \(v_p(\operatorname{Norm}Y)\ge2b_p\). Adding these contributions gives \[
 \frac{\log|\operatorname{Norm}Y|}{N_0J}\ge
 \frac2{57}(\Gamma(a)-10^{-6})_+,\qquad
 \Gamma(a)=\sum_{p^e\Vert a}(C_p(D,e)-1/(p-1))\log p .
\] The untruncated bound is \(\frac{2}{3D}[\Gamma(a)-(\Gamma(a)+3(145+\lg L)\log\operatorname{rad}a)/L]\); since the nonzero norm is an integer, its lower bound can also be replaced by its positive part. Here we use \(\bar v=(L-1)/3\), \(\Gamma(a),\log\operatorname{rad}a\le\log a<10\), and \(10[1+3(145+\log_2L)]/L<10^{-6}\). The independent choices at different primes do not affect the real determinant.

At the real places take directly \[
 y=\frac{\alpha U+\kappa V}{2caL},\quad \widehat K=\frac{V}{aL},\quad
 Q=-.38y+2.4\widehat K,\quad R=1.2y-.27\widehat K,\quad Z=-.18y+2.59\widehat K.
\] The ratio of the absolute Jacobians of the original two coordinates and \((y,\widehat K)\) is \(2caL^2/\alpha\). The two further basis changes use \((y,Q)\) and \((R,Z)\) and have determinants \(2.4\) and \(3.0594\). In the homogeneous block of total degree \(j\), the induced determinant is the \(j(j+1)/2\)-th power of the linear determinant, as verified by decomposition into shears, diagonal scalings, and swaps.

\subsection{Layered products and conjugate translations}\label{layered-products-and-conjugate-translations}\label{sub:12.3}

For each row, with \(B\) layers take \(e_i=\lfloor iL/B\rfloor\), \(d_i(j)=\min(j,e_i)-\min(j,e_{i-1})\). The polynomial row weight in the main embedding is \[
 y^u\prod_{i=1}^{64}T_{d_i(v)}(m_i(Q+\delta_i y)).
\] The conjugate polynomial weight is \[
 \prod_{i=1}^{64}T_{d_i(u)}(m'_i(R+\delta'_i Z))
 \prod_{i=1}^{24}T_{\widehat d_i(v)}(\widehat m_i(Z-\lambda_l)).
\] The hatted degrees use 24 layers. The four parameter columns are supplied in \path{det/scales.txt}; the hatted parameters and positive-index shifts in \path{det/trans.txt}. Divide the four parameter columns by \(10^4\) and the 24 hatted parameters and nine positive-index shifts by \(10^5\); \(\lambda_0=0,\lambda_{-l}=-\lambda_l\). Within each highest-degree homogeneous block, the shears only lower the degree in \(Q\) or \(R\); translation lowers total degree. Each layered product has leading coefficient at least \(2^{j-B}\prod m_i^{d_i(j)}\), since \(T_0=1\) and \(T_d\) has leading coefficient \(2^{d-1}\) for \(d>0\). Expand the principal determinant by row groups with fixed \(v\), assigning \(n_v=D(L-v)\) columns to each group. In each resulting minor the layered factor depends only on the column and \(v\), so it factors out columnwise.

Put \(\mathcal H(z)=\operatorname{arcosh}\max(1,|z|)\). For \(|z|\ge1\), the recurrence gives \(T_j(|z|)=\cosh(j\mathcal H(z))\) and \(T_j(-z)=(-1)^jT_j(z)\). Thus for every real \(z\) we have \(|T_j(z)|\le e^{j\mathcal H(z)}\). For the two 64-layer products with \((X,Y)=(Q,y),(R,Z)\), use the primed parameters in the second case, suppressing the primes. Let \(P_i(s)\) be the proportion of corresponding columns satisfying \(\mathcal H(m_i(X+\delta_i Y))>s\). For either degree \(j=u,v\), the number of rows at \(j\) is \(D(L-j)\). Writing \(b=\lfloor Lt\rfloor\), the proportion with \(j/L>t\) is \((L-b-1)(L-b)/(L(L+1))\) for \(0\le t<1\), within \(3/L\) of \((1-t)^2\). For \(H_i=\mathcal H(m_i(X+\delta_iY))\), the product \(d_i(j)H_i/L\) equals the integral of \(\mathbf{1}_{j/L>t}\mathbf{1}_{H_i>s}\) over \(e_{i-1}/L\le t\le e_i/L,\ 0\le s\le4\). Under any matching the joint probability is bounded by the smaller of the two marginal probabilities. The scale term \(d_i(j)\log m_i/L\) uses just the first indicator and the factor \(\log m_i\). Substitute \(z=1-t\). Write \(U_i=1-(i-1)/64,V_i=1-i/64\); after normalization by \(L\) each net cost is at most \[
 10^{-9}+\sum_i\left[\int_0^4\!\!\int_{V_i}^{U_i}\min(P_i(s),z^2)\,dz\,ds
 -\frac{U_i^3-V_i^3}3\log m_i\right].
\] Since \(\mathcal H<4,\ |\log m_i|<2\), endpoint shifts, replacement of the empirical degree tail, and leading-coefficient errors cost at most \((12B+18+B\log2)/L<10^{-9}\).

For the triangular column model take \(t\in[0,1]\), \(|w|\le(1-t)/2\) with density 2, and give equal weights to \(\epsilon=\pm1\) and \(\tilde j=j-9=-9,\ldots,9\). Put \(\alpha_0=.481211825060,\ \kappa_0=.804718956218,\ f(t)=\min(.59t,.245),\ d=\epsilon t/2,\ s=w-\epsilon f(t)\); then \[
 y\simeq\frac{\kappa_0(2d+s)-\alpha_0(3d+2s)}{2c},\qquad
 \widehat K\simeq 2d+s-\frac{\tilde j}{2\kappa_0\mu D}.
\] Here the errors of \(2cy,\widehat K\) are at most \(10^{-9}\) each.

\subsection{Validation of the continuous model}\label{b.-rigorous-validation-of-the-continuous-model}\label{sub:12.4}

The numbers \(\alpha=\log\phi,\kappa=\log\sqrt5\) differ from \(\alpha_0,\kappa_0\) by less than \(10^{-12}\), respectively. In the continuous model take \(t=r/L\), \(e=\epsilon=(-1)^{r+1}\), \(w_c=(i-(L-r-1)/2)/L\), \(d_0=et/2\), \(s=w_c-ef(t)\). The actual \(d/L\) differs from \(d_0\) by at most \(1/(2L)\), and \(w/L\) differs from \(s\) by at most \(3/(2L)\). Put \(e_j=j\ell+\kappa K_j-\alpha\tau_j\) and \(|e_j|\le\alpha/2\). Using \[\omega'=(\alpha U+\kappa V)/a=(2\kappa-3\alpha)d+(\kappa-2\alpha)w+e_j+j\Theta/a\] and rounding bounds, \(2cy_m=\kappa_0(2d_0+s)-\alpha_0(3d_0+2s)\) differs from the actual \(2cy\) by less than \(8\cdot10^{-12}\). Specifically, on the two pieces \(|2d_0+s|\le (1+t)/2-f(t)\le .755\) and \(|3d_0+2s|\le 1+.5t-2f(t)\le 1.01\), the aggregate constant error is \(<2\cdot10^{-12}\) (reserve \(4\cdot10^{-12}\)). Since \(|2\kappa-3\alpha|<.166,|\kappa-2\alpha|<.158\), the rounding errors in the two integer parameters are at most \(.166/(2L),.158\cdot3/(2L)\), \(|e_j|/L<.241/L\), respectively; the remaining term \(j\Theta/(aL)\) is negligible, with their sum less than \(4/L\). Thus \[|y-y_m|<1/15195000000<10^{-9}.\] The model \(K_{\mathrm m}=2d_0+s-(j-9)/(2\kappa_0\mu D)\) differs from \(V/(aL)\) by less than \(10^{-9}\), using \(|K_j+(j-9)\ell/(2\kappa)|\le1/2\), \(|\ell/L-1/(\mu D)|\le1/(\mu DL)\) and the rational error in the reciprocal of \(\kappa\). More explicitly, rounding \(2d+w\) costs at most \(2.5/L\) and rounding \(K_j\) at most \(.5/L\); also \(j/(aL)\le 18/(580L)\), and replacing \(\ell/L\) costs at most \(9/(2\kappa\mu DL)\). Their sum is \(<6/L\); the additional reciprocal error costs at most \(18\cdot10^{-12}/(2\mu D)\). For the two affine domains it suffices to check the five vertices \[ (0,-1/2),(0,1/2),(49/118,-69/236),(49/118,69/236),(1,0). \] Evaluating each for \(e=\pm1\) gives rigorously \[\max |y_m|=4051295621133/4052000000000<.999827,\] which remains strictly less than 1 after adding the errors. This establishes the spectral norm bound \(\|X\|,\|A\|\le1\) used in the Gram and unitary integrals below. For any integer \(580\le G\le g\) set \[E=\frac{\min(G,1200)-10^{-8}}{19(19\cdot1.26+10^{-10})}.\] The bounds for the full range are \[\frac{5799999999900}{4548600000019},\qquad\frac{11999999999900}{4548600000019}.\] Thus \(1.27<E<3\) and \(.12124+.01+1+.127<E\). All endpoints are verified by rational arithmetic in \path{checks/d2_preconditions.py}.

For either unscaled argument \(p y+q\widehat K=Q+\delta_i y\) or \(R+\delta_i^\prime Z\), \path{det/tri.py} verifies \(|p|/(2c)+|q|<16\), that the coefficient of \(t\) has modulus less than 8 on both pieces, and that the coefficient of \(w\) has modulus greater than 1. For fixed \(t\) each of the two signed inequalities cuts the cross-section by a half-line. Its moving endpoint has slope at most 8 in modulus. Clipping at \(\pm(1-t)/2\) leaves a width with Lipschitz constant at most 16 per sign, also across the breakpoint by continuity. In each row the midpoint grid of step \(1/L\) loses at most \(4/L\); converting the parity-separated sums of step \(2/L\) to integrals incurs a total loss less than \(1000/L\). Split the triangle into three smaller triangles along the breakpoint and a diagonal. If an affine function takes vertex values \(a<b<c\), the fraction of area exceeding \(z\) is \[ \sum_{x\in\{a,b,c\}}\frac{(x-z)_+^2}{\prod_{u\ne x}(x-u)} ,\] as obtained by expanding similar-triangle areas on \(z\in[a,b],[b,c]\) separately. Apply this to both signs. Use the lower bound for hyperbolic cosine through even degree 18, rounding each term down to \(10^{-11}\); subtract \(10^{-6}\) for coordinate errors and add \(10^{-7}\) for probability errors. The error in each scaled argument is less than \(7\cdot16\cdot10^{-9}<10^{-6}\). If the reduced threshold exceeds all model vertex values for both signs, the original threshold cannot be attained. The vertex moduli are below \(21<\cosh(4)-10^{-6}\). Round the three expansion coefficients up; since the threshold is positive the inequality direction is preserved. For every \(V\le r\le U\), \[ \int_V^U\min(P,z^2)\,dz\le P(U-r)+(r^3-V^3)/3.\] The script uses left Riemann sums with step \(1/32768\), obtaining upper bounds \(.080310618382,.009347712780\), with total bounded by \(.089663\).

The model coordinate in the conjugate embedding \[ X=\kappa_0(2d_0+s)+\alpha_0(3d_0+2s)+\tilde j/(\mu D) \] approximates \(\log|\beta^*|/L-18\ell/L\). Indeed
\[
 \log|\beta^*|=\alpha(3d+2w)+\kappa(2d+w)+2j\ell+2\kappa K_j-e_j
\]
in the integer column coordinates. Subtracting \(18\ell\) leaves \((j-9)\ell\) in the last three terms up to an error at most \(\kappa+\alpha/2\). This constant translation costs zero because each \(l\) occurs equally often. The coordinate error after division by \(L\) is below \(10^{-9}\) by the bounds of this subsection. For symmetric increasing thresholds \(r_1,\ldots,r_{18}\) and \(k=l+9\) define \[
 h_l(X)=\sum_{i\le k}(r_i-X)_++\sum_{i>k}(X-r_i)_+.
\] Indeed
\[
 lX=-9X+\sum_{i\le k}r_i+\sum_{i=1}^{18}(X-r_i)_+-h_l(X).
\]
For \(i\le k\), use \((X-r_i)_+-(r_i-X)_+=X-r_i\). For \(i>k\) the two positive parts cancel. Use the second list of thresholds in Subsection~\ref{sub:12.10}. The last term offsets the logarithm of the \(Z\) factor after division by \(L\). Bound their sum per column by \[
 \max_l\left(\frac1{24}\sum_i\mathcal H(\widehat m_i(Z-\lambda_l))-h_l(X)\right)_+
\] and then subtract the weighted logarithmic sum with the cubic-difference weights above. By \(\widehat d_i(v)/L\le1/24+1/L\) the error is less than \(1000/L\). For \(\epsilon=-1\) simultaneously reverse the signs of \(w,\tilde j,l\), so only the positive-sign model is required. With \(w=u_1-(1-t)/2\) subdivide \(t,u_1\ge0,\ t+u_1\le1\) into \(4096\) parts per axis. Full cells and the diagonal half-cells have weights 2 and 1 respectively. The steps are \(2/L,1/L\); a full cell contains at most \((L/4096+4)^2/2\) points, and in a half-cell, translating to the first point makes the remaining indices satisfy \(2i+j\le L/4096\), with at most \((L/4096+4)^2/4\) points. Hence an inflation factor \(1+10^{-7}\) suffices. Divide the sum of upper bounds for the absolute partial derivatives by 8192 to obtain the radius, and add \(200\cdot10^{-8}\) for rounding and model errors. If on a cell \(a_0\le X\le b_0\), clip \(k\) to \([\#\{r_i\le a_0\},\#\{r_i\le b_0\}]\) obtaining \(j_0\), and put \(S_i=\sum_{\nu\le i}r_\nu\). Retaining the positive parts between these cutoffs gives \[
h_l(X)\ge S_k-S_{j_0}+(j_0-k)\begin{cases}a_0&k<j_0,\\b_0&k\ge j_0.\end{cases}
\] The programs \path{det/shift.py} and \path{det/shift.cpp} round \(|Z-\lambda_l|\) upwards to \(10^{-5}\), round the hyperbolic cosine series through degree 18 termwise down, and divide by 8192 the number of grid points \(j/8192\), \(0\le j\le4\cdot8192\), where the lower bound for the hyperbolic cosine is strictly below the rounded scaled distance. The grid includes 0 and ends above every argument, so this gives an upper bound for \(\mathcal H\). Round the penalty down and net cost up. The code uses \(10^8\) as coordinate scale and \(10^5\) for the rounded distance. The three coefficient moduli are below \(4\cdot10^8\). The two integer multipliers forming the cell center have moduli at most \(100\cdot8192\) and \(59\cdot8192+50\cdot24576\), so the absolute numerator is below \(2^{51}\). Each penalty numerator before multiplying by \(24\cdot8192\) has modulus at most \((18+18\cdot3)10^8\). The grid sum is bounded by \(19\cdot4096^2\cdot24\cdot32768<2^{48}\). All these operations fit signed 64-bit integers. The computed weighted numerator is \(9032053004088\), the total grid weight is \(318767104\), and the net cost is bounded above by \(.032881449514\), so take \(.032882\). For both layer computations the subtracted logarithms require lower bounds. For \(z\ge1\) truncate \(\log z=\sum_{i\ge1}(1-1/z)^i/i\). For \(1/2\le z<1\), the negative series in \(1-z\) through degree 149 has remaining absolute value at most \((1-z)^{150}/(150z)\). Alternatively reduce to \([1,2]\) by powers of 2, using \(2\sum_{1\le i\le49,\ i\ \mathrm{odd}}3^{-i}/i\) for \(\log2\) with error at most \(2\cdot3^{-51}/(51(1-1/9))<10^{-21}\).

\subsection{Confluent integrations, diagonal entries, and the large circle for each full group}\label{confluent-integrations-diagonal-entries-and-the-large-circle-for-each-full-group}\label{sub:12.5}

Put \(z_l=2l/D,\ P(\zeta)=\prod_{l=-9}^9(\zeta-z_l),\ h=.06078^2/.0568,\ c_r=.0568\) and let \(y\) be as before. The remaining row weight in the main real matrix is \[
 y^u\exp(cJ z_l y)\exp(z_l\xi),\qquad \xi=-Dj\Theta/(2a).
\] With \(G,E\) as in Subsection~\ref{sub:12.4}, \(L/\ell\le D\mu+10^{-10}\) gives \(EJ\le(g-10^{-8})\ell\). Since \(|\xi|\le684 e^{-g\ell}/a\), \(10^{-8}\ell>100\), we have \(|\xi|<e^{-EJ}\) and \(|e^{z_l\xi}-1-z_l\xi|<e^{-2EJ}\). Split each column into three terms using \(1,z_l\xi,e^{z_l\xi}-1-z_l\xi\). Each local function is \(e^{cJ\zeta y}\) times one of those three constants at the node, and the value is \((cJ)^{-u}\) times its derivative of order \(u\). The latter two multipliers are held fixed when taking derivatives. At each node the three choices define analytic functions on its own small disc. For a fixed \(v\)-group expand multilinearly according to these choices of column type, and then by the row sets assigned to the three column types. The common triangular transformation below is applied before partitioning the rows.

Group by \(v\) and take \(t=u/L,\ V_0=\max(1,t/c_r)\). The confluent row transformation multiplies the local function at each node by \[
 \frac{B_u(\zeta)}{(\zeta-z_l)P(\zeta)^u},
 \qquad B_u(\zeta)=\prod_j(1-z_j\zeta/V_0)^u
\] and sums the coefficients of exponent -1. The highest derivative occurs only at node \(l\), with nonzero diagonal entry \(B_u(z_l)(cJ)^u/(u!P'(z_l)^u)\). For principal columns take a large circle of radius \(\sqrt{V_0}\), and for the other two terms take circles of radius \(1/D\) around the nodes. These identities follow by partial-fraction expansion of the rational function after truncating its exponential: only coefficients of exponent -1 at the enclosed poles survive the circle integral. Then pass to the limit by uniform convergence of derivatives and series.

On the large circle \(|1-z_j\zeta/V_0|=|\zeta-z_j|/\sqrt{V_0}\). Regard \(e^{cJ\zeta y}\) as the bilinear product of \((\sqrt{c_rJ}^{\,k}\zeta^k/\sqrt{k!})_k\) and \((\sqrt{hJ}^{\,k}y^k/\sqrt{k!})_k\). After integration the norm of the first vector is bounded by \(19e^{J R(t)}\), \[ R(t)=c_rV_0/2-t\log(V_0)/2 .\] The radius divided by the circle's distance from \(z_l\) is at most 19. In the finite truncations expand minors, retaining multi-indices of distinct coordinates only. Applying Cauchy--Schwarz to the two sets of minors bounds the determinant by the product of the row norms described above times \(\det[e^{hJ y_i y_j}]^{1/2}\). The row-side estimate follows by successive orthogonal projections, and finally pass to the truncation limit. The function \(R\) is nonincreasing with slope of modulus less than 2.

On a small circle \(\zeta=x+\mathrm i z\) satisfies \(|\zeta|\le1,\ |z|\le1/D\). For \(0\le b\le1\), \[ |1-b\zeta^2|^2=(1+bz^2)^2-bx^2(2-2bz^2-bx^2)\le(1+b/D^2)^2.\] Pairing symmetric nodes, using \(\log(1+x)\le x\) and \(t/V_0\le c_r\), gives \(J^{-1}\log|B_u|\le c_r\sum z_l^2/(2D^3)\). The additional diagonal cost \(-J^{-1}\log B_u(z_l)\), when first averaged over \(l\), is exactly \[ \frac t2\sum_{k\ge1}\frac{(\operatorname{avg}_j z_j^{2k})^2}{kV_0^{2k}} .\] Integrating with weight \(2(1-t)\) gives the coefficient before division by \(k\) as \[ I_k=\frac{c_r^2}2-\frac{c_r^3}3+
 \begin{cases}-c_r^2\log c_r&k=1,\\(c_r^2-c_r^{2k})/(2k-2)&k>1\end{cases}
 -\frac{c_r^3-c_r^{2k}}{2k-3}.
\] Before integration, each term as a function of \(t\) (with factor \(t/V_0^{2k}\)) is nonnegative and monotonic on either side of \(c_r\), with combined maximum less than \(-\tfrac12\log(1-(18/19)^4)<1\). Thus replacing the discrete average by the integral costs less than \(10/L\). Sum through \(k=60\) and multiply the last term by \(1/(1-(18/19)^4)\) to cover the tail. Including all small-circle row costs and slack \(10^{-8}\) gives upper bound \(.00097085568622\); take \(.00097086\).

\subsection{The unitary integral}\label{the-unitary-integral-and-three-estimates-for-the-main-columns}\label{sub:12.6}

In the following integral estimates \(m\) denotes the size of the minor under consideration. For strictly increasing real vectors \(x,y\) of length \(m\ge1\), put \(\Delta(x)=\prod_{i<j}(x_j-x_i)\) and similarly for \(y\). Let \(X,Y_1\) be the respective diagonal matrices. Use independent complex coordinates with density \(\pi^{-1}e^{-|z|^2}\). A unitary substitution preserves the real volume element and the squared norm. The rows are independent as vectors almost surely, since each successive row lies in a fixed proper subspace with probability zero after conditioning on the preceding rows. Apply Gram--Schmidt in reverse row order to independent standard complex Gaussian rows, and normalize to give a right-invariant unitary matrix; its inverse is left-invariant. For the product of independent right- and left-invariant matrices, taking expectations with one factor fixed and then the other proves equality of the distributions. Use standard Hermitian inner products and norms. Hermitian matrices admit unitary diagonalization by maximizing the real quadratic form on the unit sphere to find an eigenvector, then inducting on its orthogonal complement. Integrating in polar coordinates gives density \(e^{-t}\) for \(t=|z|^2>0\). Thus the squared moduli \(w_j\) of the normalized last row are obtained from independent equal-rate exponential random variables by division by their common sum. Changing variables to the sum and the first \(m-1\) proportions gives Jacobian equal to the \(m-1\)-th power of the sum, hence uniform simplex density \((m-1)!\). Delete the last row and column of \(A=UY_1U^*\); the remaining eigenvalues \(z\) satisfy \[ \frac{\prod_i(T-z_i)}{\prod_j(T-y_j)}=\sum_j\frac{w_j}{T-y_j}\] by the inverse matrix cofactor expansion. Between consecutive poles the right side decreases from positive infinity to negative infinity, proving strict interlacing. Residues give the inverse \(w_j=\prod_{i<m}(y_j-z_i)/\prod_{k\ne j}(y_j-y_k)\). These numbers are positive by interlacing and sum to 1 by comparing coefficients of \(T^{-1}\) at infinity. The Jacobian modulus associated to the partial derivatives \(-w_j/(y_j-z_i)\) is \(\Delta(z)/\Delta(y)\): clearing denominators in the Cauchy determinant gives an alternating numerator of exactly the degree of the two Vandermonde products. Letting \(z_i\to y_i\) and comparing diagonal terms gives constant modulus 1. Multiplication by \(\prod_{j<m}w_j\) cancels all mixed differences, leaving exactly \(\Delta(z)/\Delta(y)\).

Average the remaining block under conjugation by an independent unitary rotation of size \(m-1\). Inserting its block-diagonal extension on the left of \(U\) preserves the average. For each fixed block the inner average depends only on its eigenvalues, by right invariance. We can thus apply induction without any conditional independence assertion. Extract \(x_m\sum y_j\) from the trace, and use \(x_i-x_m\) for the remaining matrix. For \(s>0\) put \(x_i^\prime=x_i-x_m\) for \(i<m\). The interlacing density cancels \(\Delta(z)\) from the induction hypothesis, leaving the factor \[\frac{e^{s x_m\sum y_j}\prod_{k=0}^{m-1} k!}{s^{\binom{m-1}2}\Delta(x^\prime)\Delta(y)}\] multiplying the integral of \(\det(e^{s x_i^\prime z_j})_{i,j<m}\). Integrating column \(j\) over \([y_j,y_{j+1}]\) yields endpoint exponential differences with factors \(1/(s(x_i-x_m))\). This corresponds to factoring \(e^{sx_m y_i}\) from the original columns, subtracting from right to left and expanding along the final row. Beginning directly with \(m=1\) yields \[
 \det[e^{s x_i y_j}]=\frac{s^{\binom m2}\Delta(x)\Delta(y)}{\prod_{j<m}j!}
 \mathbb E e^{s\operatorname{tr}(XA)}.
\] The sign from expansion along the last row cancels the sign of \(\prod_{i<m}(x_i-x_m)\). We extend the identity separately to complex variables \(x_i\). Expand the exponential with a scalar parameter multiplying the entire vector. Coefficients agree on real vectors, so the complex polynomial identities hold variable by variable. Uniform absolute convergence on the compact group permits taking the parameter equal to 1. Coincident coordinates and other orderings follow by continuity and permutations. A zero minor contributes nothing, so we take logarithms only for nonzero minors.

\subsection{Vandermonde energy and rotation estimates}\label{c.-details-of-the-unitary-integral-induction}\label{sub:12.7}

For \(y_i=\cos\theta_i\) put \(p_j=\sum_i T_j(y_i)/J,\ \rho=.99999999\). Using \[
 |y_i-y_j|=\tfrac12|1-e^{\mathrm i(\theta_i+\theta_j)}||1-e^{\mathrm i(\theta_i-\theta_j)}|,\qquad
 |1-\rho e^{\mathrm i u}|^2\ge\rho|1-e^{\mathrm i u}|^2
\] and \(\log|1-\rho e^{\mathrm i u}|=-\sum_{\nu\ge1}\rho^\nu\cos(\nu u)/\nu\), obtained by integrating the geometric series, we obtain the cosine sum \(2T_\nu(y_i)T_\nu(y_j)\). Summing over \(i<j\) gives the square \(J^2p_\nu^2\) less the diagonal sum \(\sum_i T_\nu(y_i)^2\le m\). Hence \[ \log|\Delta(y)|\le-\binom m2\log2-J^2\sum_{\nu\ge1}\frac{\rho^\nu p_\nu^2}{\nu}+19m+10^{-8}m^2 .\] The error follows from \(-\log(1-\rho)<19,\ -\log\rho/2<10^{-8}\).

For a minor formed from principal columns, of size \(m\ge1\), take \(X=Y_1\). Put \(u=\operatorname{tr}X,\ V=\operatorname{tr}X^2,\ Z_1=\operatorname{tr}XA,\ P_1=\operatorname{tr}X^2 A^2,\ Q_1=\operatorname{tr}XAXA,\ D_1=P_1-Q_1\); then \(2D_1=\|[X,A]\|_F^2\). Here \([X,A]=XA-AX\) and \(\|B\|_F^2=\operatorname{tr}(B^*B)\). Write \(E_{ij}\) for a matrix unit. Use both \(K=E_{ij}-E_{ji}\) and \(K=\mathrm i(E_{ij}+E_{ji})\) for each \(i<j\), and one \(K=\sqrt2\,\mathrm i E_{ii}\) for each \(i\), writing \(D_K\) for the derivative at zero of left multiplication by \(\exp(vK)\). Put \(\mathcal L=\tfrac14\sum D_K^2,\ \Gamma(f,g)=\tfrac14\sum(D_K f)(D_Kg)\). Using \(D_K A=[K,A],\ \sum_K K_{ij}K_{kl}=-2\delta_{il}\delta_{jk}\) termwise gives \[
 \mathcal L A=uI-mA,\quad \mathcal L A^2=VI-mA^2,\quad
 \Gamma(A_{ij},A_{kl})=((A^2)_{il}\delta_{jk}+(A^2)_{kj}\delta_{il})/2-A_{il}A_{kj}.
\] To see this, use \(\sum K^2=-2mI\), \(\sum KAK=-2uI\) and \(D_K^2A=[K,[K,A]]\). For the quadratic term write \(Q_1=\sum_{i,j}y_i y_j A_{ij}A_{ji}\). Then
\[
 \sum_{i,j}y_i y_j\Gamma(A_{ij},A_{ji})=u\operatorname{tr}(XA^2)-Z_1^2.
\]
Using \(\mathcal L(fg)=f\mathcal Lg+g\mathcal Lf+2\Gamma(f,g)\) now gives \[
 \mathcal L Z_1=u^2-mZ_1,\quad\Gamma(Z_1,Z_1)=D_1,\quad
 \mathcal L P_1=V^2-mP_1,
\] \[
 \mathcal L Q_1=-2mQ_1+2u\operatorname{tr}(X^2A+XA^2)-2Z_1^2.
\]
\subsection{Integration by parts and three principal-column estimates}\label{d.-integration-by-parts-for-the-rotation-operators}\label{sub:12.8}

Write \(B=[X,A]\) (anti-Hermitian). Writing \(df=\operatorname{tr}(M\,dA)\) defines the gradient \(M\). Thus \(D_Kf=\operatorname{tr}(K[A,M])\). The gradient of \(P_1-Q_1/2\) is \(X^2A+AX^2-XAX\), hence \[[M,A]=[X^2,A^2]-[XAX,A]=XBA+ABX.\] Checking \(\sum_K K_{ij}K_{kl}=-2\delta_{il}\delta_{jk}\) termwise yields \[\Gamma(P_1-Q_1/2,Z_1)=-\operatorname{tr}((XBA+ABX)B)/2.\] Its absolute value is at most \(\|B\|_F^2=2D_1\) since \(\|X\|,\|A\|\le1\) (Subsection~\ref{sub:12.4}). For any smooth \(g\), left invariance gives \(\int D_Kg=0\) by differentiating under the integral, valid since the functions and derivatives are continuous on the compact group. With \(g=(D_Kf)e^{sZ_1}\) this gives \(\int D_K^2 f e^{sZ_1}=-s\int D_K f D_KZ_1 e^{sZ_1}\).
Write \(F(s)=\mathbb E e^{sZ_1}\) and \(\langle f\rangle_s=\mathbb E(fe^{sZ_1})/F(s)\). Invariance gives \(\langle\mathcal L f\rangle_s=-s\langle\Gamma(f,Z_1)\rangle_s\). For \(s\ge0\), apply this identity to \(Z_1,Z_1^2,P_1-Q_1/2\), using \(|\operatorname{tr}X^2A|,|\operatorname{tr}XA^2|\le V\) from the norm bounds. We obtain \[
 (\log F)'=(u^2+s\langle D_1\rangle_s)/m,\quad
 m\langle Z_1^2\rangle_s=u^2\langle Z_1\rangle_s+\langle(1+sZ_1)D_1\rangle_s,
\] \[
 (m-2s)\langle D_1\rangle_s\le V^2+2|u|V+\langle Z_1^2\rangle_s.
\] Indeed \(|Z_1|\le V\le m\) by Cauchy--Schwarz and \(u^2/m\le |u|\), so the middle equality gives
\(\langle Z_1^2\rangle_s\le |u|V+(1/m+s)\langle D_1\rangle_s\).
Inserting this bound into the last inequality gives
\[
 (1-m^{-2}-3s/m)m\langle D_1\rangle_s\le V^2+3|u|V.
\]

Put \(H=hJ\) and \(t=m/J\) for the rest of this subsection.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(Z_1\le V\) gives \(\log F(H)/2\le HV/2\).
\item
  \(D_1\le2\operatorname{tr}X^4\) follows from \(\sum_{i<j}(y_i-y_j)^2|A_{ij}|^2\le2\sum_i y_i^2(A^2)_{ii}\) and \(\sum_i y_i^2(A^2)_{ii}=\operatorname{tr}(X^2 A^2)\le\sqrt{\operatorname{tr}X^4\operatorname{tr}A^4}=\operatorname{tr}X^4\). Hence \(\log F(H)/2\le Hu^2/(2m)+H^2\operatorname{tr}X^4/(2m)\). When \(2\rho t\ge h\), the first term is absorbed by \(-\rho u^2\).
\item
  For \(t\ge1/4\) we have \(z=3h/t+10^{-12}<.79\) and \(m^{-2}<10^{-20}\). For \(0\le r\le1\), \(1/(1-m^{-2}-3Hr/m)\le(1+10^{-12})/(1-zr)\). Integrating termwise yields \[
   \frac{\log F(H)}2\le\frac{Hu^2}{2m}+w(V^2+3|u|V),\qquad
   w=\frac{h^2}{4t^2}(1+10^{-12})\sum_{i\ge0}\frac{2z^i}{i+2}.
  \] Subtract \(\rho u^2\) and complete the square, leaving at most \(vV^2\), where \(v=w+9w^2/[4(\rho-h/(2t))]\) is nonincreasing. The program truncates after the first 20 terms, bounding the tail by \(2z^{20}/(22(1-z))\) and rounding upwards in every step.
\end{enumerate}

Put \(b_2=.142,b_4=.0335\), \(W(y)=hy^2/2+b_2 T_2(y)+b_4 T_4(y)\), \(C(t)=t(1+\log(h/(4t)))/2,\ C(0)=0\) and take \[ B_*=.0031+b_2^2/(2\rho^2)+b_4^2/\rho^4,\qquad r_0=.9999994\le\rho^{60}.\] The baseline upper bound for the main columns is \[
 J\sum_i W(y_i)+J\sum_{k<m}(C(k/J)-.015)+B_*J^2+19m+10^{-8}m^2 .
\]

Indeed the determinant identity of Subsection~\ref{sub:12.6} gives, for the logarithm of the square root of the principal-column Gram determinant,
\[
  \frac12\sum_{k=0}^{m-1}\bigl(k\log(hJ)-\log(k!)\bigr)+\log|\Delta(y)|+\frac12\log F(H).
\]
Combining the first sum with \(-\binom m2\log 2\) bounds their total by \(J\sum_{k<m}C(k/J)\), using \(\log k!\ge k\log k-k\) and the convention \(0\log0=0\). With the three preceding estimates, we subtract from the displayed baseline upper bound the logarithm of the square root of the principal-column Gram determinant and divide by \(J^2\). The result is at least \[ B'+a'p_2+f'p_4+u_0p_2^2/2+\sum_{j=2}^{30}r_0p_{2j}^2/(2j).\] The coefficients follow from \(V/J=(t+p_2)/2,\ \operatorname{tr}X^4/J=(3t+4p_2+p_4)/8\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Estimate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(B'\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(a'\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(f'\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(u_0\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
First & \(B_*-.015t\) & \(b_2\) & \(b_4\) & \(r_0\) \\
Second & \(B_*+(h/4-.015)t-3h^2/16\) & \(b_2+h/4-h^2/(4t)\) & \(b_4-h^2/(16t)\) & \(r_0\) \\
Third & \(B_*+(h/4-.015)t-vt^2/4\) & \(b_2+h/4-vt/2\) & \(b_4\) & \(r_0-v/2\) \\
\end{longtable}

For any nonzero integer vector \(c_0,\dots,c_k\), \(k\le30\), put \(q_j=2\sum_i c_i c_{i+j}/\sum_i c_i^2\) for \(1\le j\le30\), extending the coefficients by zero outside the index range. With \(y_i=\cos\theta_i\), expansion of the squares gives \[\frac{\sum_{i=1}^m\left|\sum_{\nu=0}^k c_\nu e^{2\mathrm i\nu\theta_i}\right|^2}{J\sum_{\nu=0}^k c_\nu^2}=t+\sum_{j=1}^{30}q_jp_{2j}\ge0.\] Subtracting any nonnegative multiple \(\lambda\) of this expression and completing squares gives the lower bound \[ B'-\lambda t-\frac{(a'-\lambda q_1)^2}{2u_0}
 -\frac{(f'-\lambda q_2)^2}{r_0}
 -\lambda^2\sum_{j=3}^{30}\frac{j q_j^2}{2r_0} .\] We use 11 vectors of binomial coefficients and 16 integer vectors, specified in \path{det/witnesses.py}. The program \path{det/first.py} divides the interval into 4000 equal cells, chooses a vector and \(\lambda\) at each midpoint, and then establishes a bound on the entire cell. The first expression is affine. For the second, the linear terms are bounded below directly, and the negative squares in \(1/t\) are bounded below by the smaller endpoint value. For the third, \(v\) is replaced by its upper bound at the left endpoint; the resulting expression is a concave quadratic in \(t\). The first estimate applies throughout. Use the second on cells with \(2\rho t\ge h\) and the third on cells with \(t\ge1/4\). Taking the maximum of the applicable bounds and then the prefix minimum gives a nonincreasing lower bound \(H_*(t)\), including the empty matrix, for which the determinant is 1 and the normalized difference equals \(B_*\). Since \(m/J\le n_v/J\), each group admits a deduction of \(H_*(n_v/J)\). The sum of the deductions divided by \(N_0J\) is at least \(\frac{2}{L+1}\sum_{j=1}^L H_*(j/L)\). A right Riemann sum and the denominator error give at least \(2\int_0^1 H_*(t)\,dt-.06/L\), since \(0<H_*<.015\) and a right sum for a nonincreasing function loses at most its range times the mesh. The numbers of cells for which the three estimates are maximal are respectively 131, 869, and 3000. Twice the integral is bounded below by \(.004557132558097\), and we use \(.00455713\).

\subsection{First-order columns, remainder columns and a rational-root change of basis}\label{first-order-columns-remainder-columns-and-a-rational-root-change-of-basis}\label{sub:12.9}

Factor out \(\xi\) separately from each of the \(m\) first-order columns. Once a small circle has been chosen for each row, the remaining kernel in the column parameters is exactly \(\det(e^{cJ\zeta_i y_j})\). The factor \(z_q\) in the row factor vanishes identically on the circle \(q=0\), so only \(1\le |q|\le9\) remain. Apply Subsection~\ref{sub:12.6} with \(x_i=\zeta_i\), taking absolute values inside the unitary average. Write \(X=\operatorname{diag}\Re\zeta_i\) for the real parts, \(Y_1=\operatorname{diag}y_i\), and \(A=UY_1U^*\). For any real diagonal matrix \(T\), replacing \(X\) by \(T\) incurs an additional cost of at most \(cJ\sum_i|X_i-T_i|\), since \(|A_{ii}|\le1\). Put \(f=\operatorname{tr}(TA)\). Then \[
 \mathcal Lf=\operatorname{tr}T\operatorname{tr}Y_1-mf,\qquad
 \Gamma(f,f)=\sum_{i<j}(T_i-T_j)^2|A_{ij}|^2\le2\operatorname{tr}T^2 .
\] Integrating by invariance up to \(cJ\) gives \[
 \log\mathbb E e^{cJ f}\le \frac{cJ}m\operatorname{tr}T\operatorname{tr}Y_1+\frac{(cJ)^2}m\operatorname{tr}T^2.
\] Complete the square with the first-order columns' own term \(-\rho(\operatorname{tr}Y_1)^2\), using \((\operatorname{tr}T)^2\le m\operatorname{tr}T^2\). Put \(A_0=1+1/(4\rho)\) and minimize \(c|x-u|+A_0c^2u^2/s\) for each diagonal entry, where \(s=m/J,\ x=|\Re\zeta_i|\). This gives the following upper bound per row, normalized by \(J\): \[ H(s,x)=\begin{cases}
 cx-s/(4A_0),&s\le2A_0cx,\\
 A_0c^2x^2/s,&s>2A_0cx .
 \end{cases}\] It is convex and nonincreasing in \(s\), and convex and nondecreasing in \(x\). First use \(s=m/J\) for all rows. Before expanding \(\Delta(\zeta)\), make the monic change of basis described below. In each term the corresponding row's value of \(H\) may be increased by replacing \(s\) with its degree \(k/J\). For \(m=0\), use the empty product.

First consider the remaining energy of \(\Delta(y)\). Put \(W(y)=-.1085+w_2y^2+w_4y^4\), where \(w_2=h/2+2b_2-8b_4,\ w_4=8b_4\), and take \(s=m/J\). After extracting \(J\sum W(y_j)\), retain an additional \(.1085J\) per column. The remaining energy gives the deduction \[
 \sum_{j\ge1}\frac{\rho^{2j}}{2j}p_{2j}^2
 +(b_2+h/4-b_4)s+(b_2+h/4)p_2+b_4p_4
 \ge K(s)+\delta(s).
\] where \[
 K(s)=\min_{0\le u\le1}\bigl(\rho^2s^2(2u-1)^2/2+s(w_2u+w_4u^2)\bigr),\quad
 \delta(0)=0,\quad \delta'(s)=\min(.035,.122(s-.01)_+).
\] For the bound \(K\) alone, take \(u\) to be the mean of \(y^2\) and use \(\operatorname{avg}y^4\ge u^2\). For \(s\ge.01\), instead use the vectors of Subsection~\ref{sub:12.8} with \(a'=b_2+h/4\). Completing squares yields the lower bound \[
 (a'-b_4)s-\frac{(a')^2}{2r_0}-\frac{b_4^2}{r_0}
 +\lambda\left(\frac{a'q_1+2b_4q_2}{r_0}-s\right)
 -\lambda^2\sum_{j=1}^{30}\frac{j q_j^2}{2r_0}.
\] The program \path{det/second.py} chooses a vector and a nonnegative \(\lambda\) on each cell \([i/2000,(i+1)/2000]\), \(20\le i<2000\). At both endpoints, the preceding expression strictly exceeds \(K+\delta\), by at least \(.000034004458\). This compares an affine function with a convex function and hence covers the entire cell. Indeed, setting \(u=2\rho^2s\) and minimizing the quadratic explicitly gives \[ K'(s)=\begin{cases}
 u/2,&u\le w_2,\\
 w_2/2+w_4/4-w_4(w_2+w_4)^2/[4(u+w_4)^2],&u>w_2 .
 \end{cases}\] Thus \(0\le(K+\delta)'<.127\); the derivative is nondecreasing and Lipschitz with constant at most \(1.122\).

Replacing the powers in \(\Delta(\zeta)\) by arbitrary monic polynomials of the same degrees leaves the determinant unchanged. Let \(r_i=i/38,\ i=0,\ldots,38\). Given nonnegative weights \(w_i\) summing to 1, for degree \(k\) take \[
 P_k(Z)=Z^{k-2\sum n_i}\prod_{i=0}^{38}(Z^2-r_i^2)^{n_i},\qquad
 n_i=\lfloor k w_i/2\rfloor.
\] The weights may depend on \(k\), but a single set of weights must be used for all rows and circles. By symmetry the negative nodes have the same moduli as their positive counterparts. Write \(\zeta=(j+e^{\mathrm i\psi})/19,\ j=2,4,\ldots,18,\ v=\cos\psi\). On each interval between consecutive partition points \(v=\pm(1-(i/30)^3)\), the tangent at the midpoint bounds \[ \tfrac12\log|\zeta^2-r_i^2|=\tfrac14\log\frac{((j-i/2)^2+1+2(j-i/2)v)((j+i/2)^2+1+2(j+i/2)v)}{19^4}.\] Since the logarithm of a positive affine function is concave, the bound holds within the interval, with zero endpoint values interpreted by limits. Round the endpoint values of the tangents upward, and denote the endpoint bounds by \(b_{Ii}\). The script verifies \(-12<b_{Ii}<1\). Since \(|\zeta|\le1\), the remaining powers of \(Z\) have modulus at most 1. The endpoint cost is bounded by \(\sum2n_i b_{Ii}\le k\sum w_i b_{Ii}+936\), where \(936=2\cdot39\cdot12\); the contribution to the normalized determinant is at most \(936/J\).

Put \(d_*=\max_{j=1,3,\ldots,19}[-\log|P(j/19)|]/19\). Take the 21 integers in \path{det/direct.py}, divided by \(10^8\), as the values of \(D_2(t)\) at \(20/40,\ldots,40/40\); interpolate linearly on each interval and use the first value \(.538\) for \(t<1/2\). We verify \(0\le D_2'\le1\) on each open interval, and \(D_2(t)\ge d_*t-.01\). For each of the above tangent endpoints \(I\), define \[
 g_I=-\log|P(\zeta)|/19,\qquad x_I=|\Re\zeta|,\qquad
 u_I=\max_{i=20,\ldots,40}(g_I i/40-D_2(i/40)).
\] Use a rational upper bound for \(g_I\), which is positive and therefore also covers \(t<1/2\). With the row parameter \(t\) fixed, both \(-t\log|P|/19\) and \(H(s,|\Re\zeta|)\) are convex in \(v\), whereas the tangent cost is affine. It suffices to take the larger value of their combined expression at the two endpoints. The same tangent for each root must be used throughout the interval. Round \[
 \max_I\left(.1085+u_I+H(s,x_I)+s\sum_i w_i b_{Ii}\right)
\] upwards at the nodes \(32768s\) given in the first column of \path{det/weights.txt}, and join the resulting values by line segments to obtain \(M(s)\). The remaining 39 columns give \(10^8w_i\). Between successive nodes, interpolate the quantities \(sw_i\) linearly; their sum is \(s\), and for \(s>0\) division by \(s\) recovers nonnegative weights. At \(s=0\) the weights may be arbitrary. Convexity of \(H\) in \(s\) makes this interpolation valid. The program verifies that all chord slopes have absolute value at most 12.

The factor \(2^{-\binom m2}\) in \(\Delta(y)\) and the coefficients of the unitary integral give \((cJ/2)^k/k!\le\exp[J(c e^\lambda/2-\lambda k/J)]\). For \(\lambda=i/100,\ -350\le i\le350\), take \(e_i\ge ce^\lambda/2\), using the Taylor series through degree 68 with an additional copy of the last term for positive arguments, and reciprocals of the corresponding positive partial sums for negative arguments. Define \[
 B_0(s)=M(s)+\min_i(e_i-is/100),\qquad
 B(s)=\max(-1,\sup_{s\le u\le1}B_0(u)),\qquad
 P_*(s)=B(s)-(K+\delta)'(s).
\] The function \(B\) is nonincreasing and Lipschitz with constant at most \(15.5\), since discarding a left segment loses at most the original constant times the length discarded. Consequently \(P_*\) is nonincreasing and Lipschitz with constant at most \(16.622\). On each interval of length \(1/32768\), any one of the exponential lines gives an upper bound. The program uses the difference of adjacent costs and the midpoint degree to select a line, then takes the larger of the two endpoint values, followed by the suffix maximum and truncation. The calculation yields \(B(0)\le.109533\).

For an individual remainder column use \(c(1+1/19)|y|-W(y)<.12124\), verified by the endpoint bounds of the tangent to the concave function at \(|y|=.315\). On a small circle, \(-\log|P|/19\) is convex in \(v\) and therefore at most \(d_*\). Since \[ .12124+.01+1+.127<1.27<E,\] the remainder cost \(.12124+d_*t-2E\) is at most \(D_2(t)-E+B(s)-.127\). This extends the deduction \(K+\delta\) from the \(m_1\) first-order columns to all \(e'=m_1+m_2\) error columns. In fact, with \(T=K+\delta\) and \(e'=m_1+m_2\), we have
\[
 \frac1J\sum_{k<e'}T'(k/J)\le T(e'/J)\le T(m_1/J)+.127m_2/J.
\]
The first-order columns already supply \(J^2T(m_1/J)\), and the remainder columns supply the additional \(.127Jm_2\). The remaining cost is \(D_2(t)-E\) summed over all error rows, plus \(\sum_{k<e'}P_*(k/J)\). This sum is independent of the row assignment.

\subsection{Direct evaluation of the total cost and rowwise exclusion}\label{direct-evaluation-of-the-total-cost-and-rowwise-exclusion}\label{sub:12.10}

Order the \(n_v\) rows in the \(v\)-group by increasing \(u\). Fix the number \(m\) of principal columns. Since \(R\) is nonincreasing and \(D_2\) nondecreasing, the upper bound is maximized when the first \(m\) rows are assigned to principal columns. The sum involving \(C\) depends only on \(m\), and the sum involving \(P_*\) is independent of the assignment; it may be distributed in reverse order among the error rows. Index the rows by \(0\le k<n_v\), and put \(\tau=k/J,\ t=\lfloor k/D\rfloor/L,\ s=n_v/J\). The row cost is at most \[
 \max\{R(t)+C(\tau)-.015,\quad D_2(t)-E+P_*((n_v-1-k)/J)\}.
\] Take \(M=12000,\ N=32768\). For each interval \(x=i/M\le\tau\le y=(i+1)/M\), set \[
 b_0=\tfrac12\log(h/(4y)),\qquad F_i=R(x)+y/2+\max(x b_0,y b_0)-.015 .
\] The tangent to \(C\) at \(y\) is \(y/2+\tau b_0\). Since \(0\le\tau-t<1/L\) and \(16.622/J<2/L\), each term is at most \[
 \frac2L+F_i+\left(D_2(y)-E-F_i+P_*(s-\tau)\right)_+ .
\] First replace \(F_i\) by an upper bound within this maximum, and only then enlarge the domain of integration of the positive part. If the domain is enlarged before modifying \(F_i\), the weight of the positive-part integral exceeds the original area and monotonicity is no longer guaranteed.

Summing over the groups by \(s\) and normalizing is equivalent to applying \(2\int_0^1\int_\tau^1ds\,d\tau\) to the preceding piecewise expression, with an additional error of at most \(100/L+100M/J\). Specifically, for fixed \(\tau\), the available values of \(s\) lie on the \(1/L\) grid and are strictly greater than \(\tau\). The integrand is nonincreasing and has absolute value less than 8, so displacement of the inner endpoints and error of the one-sided sum contribute at most \(16/L\). The extra normalization factor \(L/(L+1)\) contributes at most \(16/L\). After the change of variable \(z=s-\tau\), on each open interval \(\tau\) changes only the upper limit of the inner integral; hence that integral is Lipschitz with constant at most 8. On each interval, using the \(1/J\) grid, the displacement at either end and the rectangle error together contribute at most \(24/J\). These are all included in the stated allowance.

Let \(p_j\) be a rational upper bound for \(P_*(j/N)\). Enlarge the upper limit \(1-\tau\) of the positive-part integral to \(\lceil N(1-x)\rceil/N\), and use the left Riemann sum for the monotone function. Thus \[
 I(E)=\sum_{i=0}^{M-1}\left[
 \frac{2(M-i)-1}{M^2}F_i+
 \frac{2}{MN}\sum_{0\le j<\lceil N(1-x)\rceil}
 (D_2(y)-E-F_i+p_j)_+\right]
\] is an explicit upper bound. The program rounds the two row costs and \(p_j\) upwards and \(E\) downwards to \(10^{-14}\), then locates the positive-part prefix by binary search and evaluates it by integer prefix sums. Since \(I(E)\) is nonincreasing in \(E\), only the smallest \(g\) of an excluded interval needs verification. For each logarithm in \path{det/direct.py}, first extract powers of 2 to reduce the argument to \(1\le v\le2\), and put \(z=(v-1)/(v+1)\); use \(2\sum_{j=1,3,\dots,71}z^j/j\). With fixed-point scale \(10^{28}\), the power error after downward rounding at each step is less than 2 units, since the error recurrence is bounded by the old error times \(1/9\) plus \(1+2/9\). The combined endpoint errors are fewer than 500 units, and the tail is bounded by \(2z^{73}/(73(1-z^2))\). Negative powers of 2 require subtracting 500 units for each corresponding exponent. An upper bound for \(\log v\) is obtained by negating a lower bound for \(\log(1/v)\).

All averages below refer to the continuous model of the subsection on layered products. Set \[
 X_i=\epsilon(a_it-c_i f(t))+c_iw+\tilde j/(\mu D),\quad
 (a_1,c_1)=(2\kappa_0,2\kappa_0),\quad(a_2,c_2)=(\kappa_0+3\alpha_0/2,\kappa_0+2\alpha_0).
\] Let \[
 v_j=\frac1D\sum_{i=1}^{18}
 \left(\frac{D-i}{D}r_{ji}+\mathbb E(X_j-r_{ji})_+\right),\qquad
 v_3=\frac{D^2-1}{6\mu D^2}.
\] The positive \(r_{ji}\) are the following integers divided by \(1000\); the negative ones are obtained by taking their negatives in reverse order. \[
 (43,130,217,305,395,490,596,721,886),\qquad
 (43,128,214,301,389,481,582,701,858).
\] For the first group the actual column value \(2\kappa k/L\) has the term \(-\tilde j/(\mu D)\) to within the rounding allowance. Replacing \(j\) by \(18-j\) preserves the multiset and gives the displayed sign. Replacing \(l\) by \(-l\) converts the negative matching to the positive one. Neither permutation is used for the conjugate cost. Thus the first group controls \(2\kappa K_*\), the second controls the conjugate exponent, retaining \(h_l\) as in the subsection on layered products, and the third controls \(2\ell J_*\) using the fact that \(l,\tilde j\) both have variance \((D^2-1)/12\). In the threshold identity of Subsection~\ref{sub:12.4} the fraction of rows with \(k\ge i\) is \((D-i)/D\). Each model \(X_j\) has a symmetric distribution of mean zero by sign reversal. This gives \(v_j\) after division by \(D\), discarding the penalty in the first case and accounting for it with the \(Z\) factor in the second. The identity \(\mathbb E(X+r)_+=r+\mathbb E(X-r)_+\) combines the thresholds in pairs.

For the integrations take \(\Psi_d(z)=z^d\) or \((z)_+^d\), \(d\ge1\). On a linear piece write the argument as \(A(t)+bw\), \(b\ne0\). Integration in \(w\) gives the endpoint difference of \(\Psi_{d+1}(A(t)+bw)/((d+1)b)\). For either endpoint function \(Y(t)=A(t)\pm b(1-t)/2\), with values \(y_0,y_1\) at the ends of the piece, the mean of \(\Psi_{d+1}(Y)\) equals
\[
 \frac{\Psi_{d+2}(y_1)-\Psi_{d+2}(y_0)}{(d+2)(y_1-y_0)}
\]
if \(y_1\ne y_0\), and \(\Psi_{d+1}(y_0)\) otherwise. Multiplying by the lengths and density 2, then averaging over both signs and the \(D\) offsets, gives the following upper bounds for \(v_1,v_2,v_3,\bar W=\mathbb E W(y)\) in order.
\[
 .15869958950863,\quad .15396001054134,\quad .13190871916634,\quad -.04251444160846 .
\] Here and in Subsection~\ref{sub:12.4} the midpoint mesh in \(w\) has step \(1/L\). A function bounded by \(C\) with Lipschitz constant \(C\) in each variable gives an error at most \(C/L\) per cross-section. Its cross-sectional integral has modulus at most \(C\) and Lipschitz constant at most \(2C\), including the motion of the endpoints. On each parity grid of step \(2/L\) extending to the endpoints costs at most \(4C/L\), and the rectangle error is at most \(4C/L\). Summing over both parities and restoring the factor \(L/(L+1)\) costs less than \(30C/L\) in total. For the sign widths above the bound \(C=32\) on the integrated widths and the midpoint counting error \(4/L\) give less than \(1000/L\). For the present averages \(C=100\) suffices. The coordinate error \(10^{-9}\) contributes at most \(2\cdot10^{-9}\) to each average since \(|W'(y)|<2\) on \([-1,1]\) and positive parts are 1-Lipschitz. Each allowance of \(10^{-7}\) covers both errors.

Write \[
 \theta=18\log(2/19)+\frac2{19}\sum_{i=0}^{18}\log(i!),\qquad \mathcal J=2.4\cdot3.0594 .
\] The first expression is the mean of \(\log|P'(z_l)|\). Restoring the real weights and accounting for the factorials in the confluent diagonal terms leaves \(-3\operatorname{avg}\log(u!)\). Since \(\bar u=\bar v=(L-1)/3\), expand the sum as \[
 \operatorname{avg}\log(u!)-\bar u\log L
 =\sum_{j=1}^{L-1}\left((1-t_j)^2+\frac{t_j(1-t_j)}{L+1}\right)\log t_j,\quad t_j=j/L
\] and use a right Riemann sum of the increasing function in the first term, and \(t\log t\ge-1\) in the second, to obtain the lower bound \(-11L/18-1\). Substitution cancels all terms in \(\log L\) and gives the row cost \[
 \frac1{19}\left(\frac{11}6+\frac{\log(ca^2/(2D\alpha^2\mathcal J))+\theta}3+.122545\right),
\] with an additional allowance of at most \(100/L\). The numerical upper bound also includes \(10^{-12}\) of slack. The leading-coefficient losses are included in the \(10^{-9}\) allowance for each 64-layer product and the \(1000/L\) allowance for the 24-layer product.

\subsection{Row-basis costs and the finite-place gain}\label{e.-combining-the-row-basis-costs-and-the-necessity-of-the-finite-place-gain}\label{sub:12.11}

Write \(B_0=2caL^2/\alpha,\mathcal J=2.4\cdot3.0594\). The homogeneous block of degree \(s\) has \(s+1\) rows. Combining the basis changes at the two real places gives a cost per row of \(B_0^s\mathcal J^{-s/2}\), with the leading factorial contribution \((u!v!)^{-2}\). For total degree \(j\), a product with \(b\) nonconstant layers has leading coefficient \(2^{j-b}\prod_i m_i^{d_i(j)}\) in the leading variable. The scale factors and the losses of \(b\log 2\) are charged in the net layered costs. The remaining powers of two are \(2^v\) at the principal place and \(2^{u+v}\) at the conjugate place. Put \(\bar u=(L-1)/3\). Multiplying back by the divided-difference diagonal \(u!P'(z_l)^u/[(cJ)^u B_u(z_l)]\), the mean logarithm, after excluding the separately accounted terms \(B_u\) and the layered \(\log m\), equals \[2\bar u\log(2caL^2/\alpha)-\bar u\log\mathcal J-3\bar u\log2-3\operatorname{avg}\log(u!)+\bar u(\theta-\log(cDL)).\] Using \(\operatorname{avg}\log(u!)\ge\bar u\log L-11L/18-1\), the coefficient of \(\log L\) is \(4\bar u-3\bar u-\bar u=0\). The remainder divided by \(J\) is \[D^{-1}\{11/6+[\log(ca^2/(2D\alpha^2\mathcal J))+\theta]/3\}+O(1/L).\] The two layered integral bounds \(.089663+.032882=.122545\) are included once. The logarithmic bracket has absolute value below 30, since \(1\le a\le8191\), \(0<\log\mathcal J<2\), \(-12<\theta<0\), and \(.48<\alpha<.49\). Replacing \(\bar u/L\) by \(1/3\) therefore costs at most \(10/(DL)\), and the factorial remainder contributes at most \(3/(DL)\).

We use the finite-place gain only for \(a\le2772\). In the range \(2773\le a\le8191\) we replace the lower bound for the normalized log norm by zero, which holds by integrality and nonvanishing.

In all three column types we have extracted \(J W(y)\) once per column. Their combined contribution divided by \(N_0J\) is the column average of \(W\). The \(B_*J^2\) term occurs once for each of the \(L\) groups, giving \(2LB_* /(L+1)\le2B_*\). Reserve a total error of \(10^{-5}\). The combined number of conjugate permutations, assignments of columns to groups, expansions within groups, and Vandermonde permutations after the unitary integration is at most \((N_0!)^6\,9^{N_0}\). Indeed each permutation or partition into prescribed sizes costs at most \(N_0!\), and the choices of the three types for columns and rows cost at most \(3^{2N_0}\). For the real Vandermonde factors the terms linear in the numbers of columns cost at most \(19N_0\) in the logarithm. On the small circles \(|\zeta-z_l|\ge1/19\), and the total circumference divided by \(2\pi\) equals one. Thus the remaining prefactor per row is at most \(19\), before the root-rounding cost \(936\). Because \(N_0\le L^3\), the logarithm of these factors divided by \(N_0J\), together with the row-basis remainder, is at most \((2000\log L+20000)/L<10^{-6}\). The combined squared-Vandermonde errors of the two types are counted as \(10^{-8}\) by \(m^2+m_1^2\le n_v^2\). Here \(\sum_v n_v^2\le J\sum_v n_v=JN_0\). Adding \(4\cdot10^{-7}\) for the model replacements, \(.06/L\) for the principal-column sum, and \(102/L+100\cdot12000/J\) for the two grid replacements gives a total below \(10^{-5}\), using \(L>10^{12}\). Therefore every solution satisfying the entrance conditions gives \[
\begin{aligned}
 0\le {}&
 v_1+v_2+v_3+\bar W+b_2^2/\rho^2+2b_4^2/\rho^4\\
 &+.00621-.00455713+.00097086+10^{-12}\\
 &+\frac1{19}\left(\frac{11}6+\frac{\log(ca^2/(2D\alpha^2\mathcal J))+\theta}3+.122545\right)\\
 &-\frac2{57}(\Gamma(a)-10^{-6})_++I(E).
\end{aligned}
\] Here \(.00621=2\cdot.0031+10^{-5}\). For \(a>2772\) omit the nonpositive term involving \(\Gamma\).

Let \(l(a)=\lfloor2a/7\rfloor+1\) for \(a<580\), and \(\lfloor183a/625\rfloor+1\) otherwise; put \(u(a)=\lfloor14a/15\rfloor\). For \(1\le a\le2772\) take \(h_a\) from digits \(3a-2,3a-1,3a\) of the pertinent table, counting from 1 and ignoring line breaks. For this endpoint, set \(G=\max(l(a),h_a+1)\); beyond 2772 take \(G=l(a)\). If \(G>u(a)\) no exclusion is needed. Otherwise the program checks both \(G\ge580\) and negativity of the total cost for each row. Indeed \(7/5<a/b\le15\) gives \(2a/7<g\le14a/15\), and Subsection~\ref{sub:12.1} gives \(g>183a/625\) when \(a\ge580\). Thus \(l(a)\le g\le u(a)\). If \(g\ge G\), then \(G\le u(a)\), so the verified \(G\ge580\) allows the determinant estimate with this \(G\). Its negative upper bound contradicts the displayed inequality. In particular \(a>2772\) is impossible, since then \(G=l(a)\). Both tables therefore give \(l(a)\le g\le\min(h_a,u(a))\). The following table gives the recomputation for \path{det/new.txt}. The values are upper bounds on the costs multiplied by \(10^{14}\) and rounded upwards.

\begin{longtable}[]{@{}lrrl@{}}
\toprule\noalign{}
Range of \(G\) & Rows checked & Maximum upper bound & \((a,G)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
580 to 724 & 1147 & \(-1485732569335\) & \((1996,724)\) \\
725 to 780 & 830 & \(-28619959\) & \((2520,739)\) \\
781 to 1199 & 1431 & \(-1198858250929\) & \((2691,788)\) \\
1200 to 2399 & 4097 & \(-3247139627309\) & \((8191,2399)\) \\
\end{longtable}

All excluded intervals in \path{det/old.txt} pass the same test; the worst bound is \(-954854851084\) at \((2660,781)\). Empty intervals admit several equivalent representations of their upper endpoints. To compare inclusion, first replace \(h_a\) by its maximum with \(l(a)-1\).

\subsection{Residual tables and restoration of perfect-power bases}\label{residual-tables-and-restoration-of-perfect-power-bases}\label{sub:12.12}

For each table enumerate \(2\le a\le2772\), \(l(a)\le g\le\min(h_a,u(a))\), \(b=a-g\), retaining \(7b<5a\) and \(2a\le29b\) by step (iv) of Section~\ref{sec:2}. Impose the exclusions of step (vi). For coprime representations, require \(A\ge20,\ B\ge4\), exclude both odd exponents when \(A\le43\), and exclude \((24,17)\). For each original representation put \(H_0=2^{58}\) and use \(R_j\) from Subsection~\ref{sub:3.2}.

Since \(a\log x>H_0\), (P2) and (H) give the strict inequalities \[
 a> \frac{bR_b}{1/3+5/H_0},\qquad
 b> a(R_a/2-1/6-50/H_0)\quad(a>14b).
\] The reader program \path{census.py} uses directed rational bounds at scale \(10^{30}\), bounding each radical below by an integer root and above by adding one; it checks term by term that the strict integer lower thresholds \(\lfloor t\rfloor+1\) of the two bounds coincide. The ratio \(222/157\) and the upper endpoint of the ratio range are both obtained from the resulting tables. For example, before excluding \((24,17)\), testing \((a,b)=(24j,17j)\) for \(1\le j\le\lfloor2772/24\rfloor=115\) against the displayed strict thresholds and each interval table leaves just \(j=1\). Indeed the same radical bounds give \(17R_{17}/(1/3+5/H_0)<23.919\) and \(17R_{34}/(1/3+5/H_0)>24.008\). The first strict threshold thus fails for every \(j\ge2\) by monotonicity. For \(j=1\), \(g=7\) lies in \([7,22]\) in both tables.

For \(q=\gcd(a,b)\), every \(d\mid q\) gives \[ F_n=(x^d)^{a/d}+s(x^d)^{b/d} .\] Enumerate in increasing order of \(a\). For \(q>1\) check all proper positive divisors \(j\mid q\), requiring \((jA,jB)\) to have survived. Equivalently, check each \((a/p,b/p)\) with \(p\) prime dividing \(q\). Indeed, for each proper divisor \(j\) of \(q\), choose \(p\mid q/j\). Then \(j\mid q/p\), so induction on \(a\) supplies the check for \(j\).

Multiplier lists need not be intervals. In \path{det/old.txt} the key \((20,9)\) fails at \(q=64\) since \(g=704>h_{1280}=703\). At \(q=65\) the divisors \(1,5,13,65\) give \((l(a),g,h_a)\) equal to
\[
(6,11,18),\quad(29,55,93),\quad(75,143,242),\quad(381,715,716).
\]
All four pass the first threshold since \(9R_b/(1/3+5/H_0)<27\cdot.47135<20\), and \(a<14b\). Thus \(65\) survives this test.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1250}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Interval table
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Coprime candidates
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Original candidates
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Three coprime upper endpoints
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Three original upper endpoints
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Upper endpoint of \(q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Ratio range
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
old.txt & 361083 & 584383 & 2652, 1873, 779 & 2660, 1881, 780 & 110 & \(222/157\) to \(681/47\) \\
new.txt & 347928 & 561490 & 2480, 1753, 734 & 2520, 1782, 738 & 104 & \(222/157\) to \(652/45\) \\
\end{longtable}

The two triples of upper endpoints refer respectively to \((A,B,A-B)\) and \((a,b,g)\). The narrow table is subsequently reduced by the individual exponent-pair exclusions, each of which removes every permitted \(q\) for the excluded coprime pair.

\section{Individual-pair vanishing certificates, substitution, and global counts}\label{sec:13}\label{individual-pair-vanishing-certificates-substitution-and-global-counts}

\subsection{The two projections and prime-by-prime vanishing certificates}\label{the-two-projections-and-prime-by-prime-vanishing-certificates}\label{sub:13.1}

We apply the signed-index identity of Subsection~\ref{sub:11.1} and the projection rules of Subsection~\ref{sub:11.2}. The seed projection uses a smaller modulus and is independent of the two projections there.

For the four initial pairs let \(M_0=30240\). Test the 41 odd primes \(p\le2210\) for which \(U^{60480}=I\bmod p\). The program uses the sieve of Eratosthenes and fast doubling to test the equivalent condition \((F_{60480},F_{60481})\equiv(0,1)\pmod p\). For each fixed sign and each such \(p\), mark all \(z^A+s z^B\bmod p\) with \(0\le z<p\). Starting at \((0,1)\), iterate the Fibonacci recurrence modulo \(p\) to index 60479. Keep a multiple of three precisely when its value is marked for every prime. Reducing the surviving indices modulo \(M_0\) gives the following table, computed in \path{checks/indices.py}.
\[
\begin{array}{c|cc}
(A,B)&s=-1&s=1\\\hline
(2,1)&0,\pm3&0,\pm3\\
(3,1)&0&0,\pm3\\
(4,3)&0,\pm3,6&0,\pm3,6\\
(7,5)&0&0,\pm3
\end{array}
\] For odd \(n\), the identity \(F_{-n}=F_n\) allows the choice of signed index \(N\) in the class \(3\); at the even \(4:3\) slot \(h=6\), take \(N=n\). For \(2:1\), use the plus polynomial at \(h=0,3\) (the minus sign is handled by \(w\mapsto-w\)); for \(3:1\), use both signs at \(h=0\) for both-odd exponents, and the plus sign at \(h=3\) for odd indices; for \(4:3\), also allow \(h=6\), with the two signs handled by changing the base; the case \(7:5\) is as for \(3:1\). The minus sign at odd indices in \(3:1\) and \(7:5\) has already been excluded by the elementary argument of Section 1. For a fixed pair \(A,B\) the small indices for both signs may be substituted directly; any additional solution must satisfy the corresponding certificate.

For the remaining pairs the second projection initially allows \(n\equiv0,\pm3\pmod M\), also \(\pm12\) for \((7,4)\) and \(\pm9\) for \((5,1)\). Odd indices require \(s=1\) by Section~\ref{sec:1}. Modulo 5 the images of \(z^7+z^4\) and \(z^7-z^4\), obtained by inserting \(0,1,2,3,4\), are \(\{0,2,3,4\}\) and \(\{0,1,2,3\}\), respectively. Since \(20\mid M\), \(U^{20}=I\bmod5\) and \(F_{\pm12}\equiv\pm4\pmod5\), the even exceptional class is \(12s\). Thus the four rows, with all congruences taken modulo \(M\), are
\[
\begin{array}{c|c|c|c}
 &n & s &(A,B)\\ \hline
 {\rm I} &0&\pm1 &\text{any}\\
 {\rm II}&12s&\pm1 &(7,4)\\
 {\rm III}&\pm3&1 &\text{any}\\
 {\rm IV}&\pm9&1 &(5,1)
\end{array}
\]
For row IV one can also rule out \(27\mid n\). Squaring \(U^3\) successively to \(U^{24}\) and multiplying by \(U^3\) gives, modulo 81,
\[
 U^{27}=\begin{pmatrix}55&74\\74&48\end{pmatrix},\quad
 U^{54}=\begin{pmatrix}77&8\\8&4\end{pmatrix},\quad U^{108}=-I .
\]
Hence \(F_{27},F_{81},F_{135},F_{189}\) are \(74,7,7,74\) modulo 81, and \(U^{216}=I\). The map \(z\mapsto z^5+z\) is odd, so it suffices to exclude 7. Reduction modulo 3 gives \(z=-1+3t\), and
\[
 z^5+z\equiv-2+18t-9t^2+27t^3\pmod {81}.
\]
Equality to 7 would imply \((t-1)^2\equiv3t^3\pmod9\). This forces \(t\equiv1\bmod3\), yielding \(0\equiv3\bmod9\).

In row II put \(N=sn,z=sw\). Since \(n\) is even, \(F_N=sF_n=z^7+z^4\) and \(N\equiv12\). In row IV choose \(N=\pm n\equiv9\) and put \(z=w\). Then \(F_N=F_n=z^5+z\). In both exceptional rows the certificate below forces \(N=h\), with \(h=12,9\), respectively. The first equality forces \(s=1\).

Rows I and III have the normalizations of Subsection~\ref{sub:11.1}. For two odd exponents in row I the early tables retain both signs, including the case \(B=1\). Among tables with two odd exponents, only the \texttt{bothodd} batch of 233 tables uses the two slots \((0,-1),(3,+1)\). Here \(B\ge5\) and the bounds in steps (iv) and (v) of Section~\ref{sec:2} justify the 161-prime argument.

Let \(M_*=M_0\) for the four seed tables and \(M_*=M\) otherwise. Write \(N=h+M_*k\) separately in each slot. Start with the divisor \(d=1\) of \(k\), then apply the prefix, if present, as in Subsection~\ref{sub:11.8}. A main row gives a prime \(r\nmid M_*d\) and triples \((p,t,\mathrm{mask})\) with prime \(p\), \(t\mid d\) and \(U^{M_*tr}=I\bmod p\). For each slot retain initially the classes \(1,\ldots,r-1\) modulo \(r\). For a triple whose bit is set in that slot, run through \(1\le j<r\). Since \(r\nmid t\), the classes \(tj\bmod r\) visit every nonzero class once. Moreover, \(k\equiv tj\pmod r\) and \(t\mid k\) imply \(k\equiv tj\pmod{tr}\). Thus
\[
 F_N\equiv F_{h+M_*tj}\pmod p.
\]
Delete \(tj\bmod r\) from this slot if the right side is absent from \(I_p(A,B,\sigma)\). Each table gives empty final sets in every slot of every row. Consequently \(r\mid k\), and \(rd\mid k\) since \(r\nmid d\). Use \(rd\) as the new divisor.

For instance, the first row of \path{data/seed/2_1.txt} has \(r=11\) and four triples with \(t=1\) and mask 3. Testing \(F_{h+30240j}\) against the values of \(z(z+1)\) for \(0\le z<p\) gives the following successive intersections.
\[
\begin{array}{c|cc}
p & h=0 & h=3\\\hline
43 & \{2,5,6,7,9\} & \{3,4,5,7,8,9\}\\
89 & \{7,9\} & \{3,4,7,8\}\\
197 & \{9\} & \{7\}\\
263 & \varnothing & \varnothing
\end{array}
\]
Hence \(11\mid k\) in each slot.

For the final divisor put \(D=M_*d\). With \(u\) as in Subsection~\ref{sub:7.1}, the fixed height gives \(n<2^u\) and the integer product satisfies \(D>3\cdot2^u+12\). Hence \(D\mid N-h\) and \(|N-h|\le n+12<D\), so \(N=h\). The case \(h=0\) contradicts \(n>0\). At \(h=3\) a sum is at least 6, whereas \(F_3=2\). For the two seed differences retained by the projection at this slot, \(w^2-w\) and \(w^4-w^3\) start at 2 and 8, respectively. At \(h=6\) the \(4:3\) sum starts at 24 and the difference at \(8=F_6\). The exceptional rows give \(2^5+2=F_9\) and \(2^7+2^4=F_{12}\). Each expression \(w^B(w^{A-B}\pm1)\) increases strictly for \(w\ge2\) since both factors are positive and strictly increasing. All attained values therefore have \(w=2\), hence \(q=1\) by Section~\ref{sec:1}. The programs \path{local/products.py}, \path{local/periods.cpp}, \path{long.py} and \path{compare.py} check the products, periods, images and thresholds of the 613 tables.

\subsection{Combining the three final constraints}\label{combining-the-three-final-constraints}\label{sub:13.2}

After the intermediate-divisor tests, delete a certified key \((A,B)\) together with every multiplier in its list. Summing one per key and then the lengths of the lists gives
\[
\begin{array}{l|rr|rr}
 &\multicolumn{2}{c|}{\text{deleted}}&\multicolumn{2}{c}{\text{remaining}}\\
 & (A,B)&(a,b)&(A,B)&(a,b)\\ \hline
\text{Narrow table}&0&0&347928&561490\\
\text{Mixed and both odd}&333&9629&347595&551861\\
\text{Next group}&33&938&347562&550923\\
\text{Final group}&47&962&347515&549961
\end{array}
\]
In the last group the restrictions \(B=5,A=36,A=37,A=38,B=6\) select respectively \(11,5,8,7,17\) keys. Only the third and fifth sets meet, in \((37,6)\), so their union has \(11+5+8+7+17-1=47\) members. The corresponding multiplier lists have total lengths \(132,158,260,226,207\), with \(q=1,\ldots,21\) for \((37,6)\). Thus \(132+158+260+226+207-21=962\). The file \path{rebuilt/delta.tsv} contains the 962 tuples \((A,B,q,qA,qB,q(A-B))\) in this deletion. Taking the extrema of the remaining candidate lists gives \[
39\le A\le2480,\qquad7\le B\le1753,\qquad15\le A-B\le734,
\] \[
a\le2520,\qquad b\le1782,\qquad15\le g\le738,\qquad q\le48,
\qquad222/157\le a/b\le652/45.
\] The program \path{census.py} ranges over every listed multiplier. For example, the candidate triples \((A,B,q)=(49,34,48),(140,99,18),(418,295,6)\) attain, respectively, the maximum \(q\), both maxima \(a,b\), and the maximum \(g\). All remaining keys satisfy \(B\ge7\), so every original representation not excluded satisfies \(b=qB\ge7\). In each of the four solutions verified by direct substitution, the smaller original exponent is at most 6. The preceding lemmas therefore give the low-exponent classification.

For the both-odd and low-range local lattices use the first height condition; for opposite parity use row 3 of Subsection~\ref{sub:10.1} throughout the middle range and in the upper absolute branch, and rows 4 and 5 in the upper cross-group and same-group quadratic branches respectively. The second-determinant narrow table gives \(A\le2480\), while the both-odd case is already covered by the first condition up to 2771. Thus all outstanding keys satisfy \(A<2^{12}\). For the uniform threshold \(k_0=210100000\), the margins in Subsection~\ref{sub:10.1} are positive. Indeed, in the low range and for both exponents odd, Subsection~\ref{sub:7.6} gives thresholds at most \(144665049\), and the derivative of the margin is at least \(1-(17/128+1/16)/\log2>.7\) thereafter. Thus at the uniform threshold these margins exceed \(45000000\). In the middle and upper ranges the smallest margin rounded down is 5977, for the quadratic cross-group case \((A,B)=(2480,1753)\) by Subsection~\ref{sub:9.7}. Hence the contradiction from variable-weight propagation yields \(k<k_0\), where \(L=\lg(5w)\) and \(k=\lceil\lg L\rceil\); consequently \(\lg(5w)\le2^{k_0-1}\). Since \(a=qA,w=x^q\), we obtain \[
a\log x=A\log w<A\lg w<2^{k_0+11}<H=2^{210100012},\qquad x<2^H.
\] Furthermore, the recurrence lower bound and \(F_n\le(3/2)w^A\) give \[
n\le2+\frac{A\log w+\log(3/2)}{\log\phi}<3H
\] (the last strict inequality follows also directly from \(\log\phi>4/9\), with \(\phi^3>4\)). The common sieve gives \(D_0\mid N-h\), where \(h=0,3\), \(|N|=n\), and the zero lift has been excluded. Since \(D_0-3>2^{555}\), we have \(2^{555}<n<3H\).

\hfill\(\square\)
\section{Exclusion by a determinant with paired blocks}\label{sec:P}
\subsection{Reduced exponents and two preliminary restrictions}
In this section write $a_0,b_0$ for the original exponents, $d_0=\gcd(a_0,b_0)$,
$(a,b)=(a_0,b_0)/d_0$, $g=a-b$ and $w=x^{d_0}$. A reduction to any of the four listed solutions gives $w=2$, hence $d_0=1$. For any further solution
\[
 F_n=w^a+\epsilon w^b,\qquad \epsilon\in\{1,-1\},
\]
we make no restriction on perfect powers or on the number of prime divisors of $w$.
By Subsections~\ref{sub:11.6} and~\ref{sub:13.2}, $(a,b)$ belongs to the set $\mathcal U_0$ of $347515$ reduced pairs representing $549961$ original exponent pairs, and
\[
 39\le a\le2480,\quad 7\le b\le1753,\quad 15\le g\le734,\quad n>2^{555},\]
\[
 n\equiv h'\pmod{D_0},\quad h'\in\{0,3,-3\},\qquad D_0=2106720\prod_{p\le397,\ p\ {\rm prime}}p .
\]
We will exclude $259757$ pairs for either sign and every multiplier. Throughout, $\log$ denotes the natural logarithm, $\lg$ the binary logarithm and $t_+=\max(t,0)$.

\begin{lemma}\label{lem:P-pre}
For $313\le a\le2520$ and $g\ge287$, we have $a\nmid n-2$. Also there is a prime $p\mid w$, $p>2^{22}$, for which either $p>10^4 n$ or $v_p(w)>10^{23}\lg n$.
\end{lemma}
\begin{proof}
The nondivisibility argument uses only the restriction on $a$, not $g\ge287$. Suppose $a\mid n-2$. Then $d=\gcd(a,D_0)$ divides $h'-2$, so $d=1,2,5$. Since the powers of $2,5$ in $D_0$ exceed those in $d$, no prime up to $397$ divides $r=a/d>1$. Thus $r<397^2$ is prime. For each even $k\le1200$ dividing $D_0$ retain $p=kr+1$ only if prime and $(F_{kr},F_{kr+1})\equiv(0,1)\pmod p$. This gives a period by the recurrence. As $k$ is invertible modulo $r$, compute
\[
 f=F_{(h'+k[(2-h')k^{-1}\bmod r])\bmod kr}\equiv F_n\pmod p.
\]
Doubling uses $(A,B)\mapsto(A(2B-A),A^2+B^2)$ for $(A,B)=(F_i,F_{i+1})$, by squaring the recurrence matrix. Skip $f=0$. Otherwise $Z=w^r$ is a $k$th root of unity in $\F_p$ and
$u=\epsilon(f-Z^d)=w^b\ne0$, $u^r=Z^b$. Testing powers of the $r$th powers of $2,\ldots,p-1$ supplies a root of exact order $k$; its first $k$ powers exhaust the roots by degree. For each $Z$ with $u\ne0$, let $i,j$ be the respective indices of $Z,u^r$. Keep $ib\equiv j\bmod k$: if $\gcd(i,k)\mid j$ this is one class modulo $k/\gcd(i,k)$ (all integers for modulus one), otherwise none. Take the union within a field, intersecting only the sets of $b$ across fields. Starting with $1\le b<a$ for each compatible $(a,h',\epsilon)$, the finite check \texttt{check\_resonance} leaves nothing: $435$ values of $a$, $2951678$ initial signed tests, $33742$ active prime uses.

Put $\phi=(1+\sqrt5)/2$, $\alpha=\log\phi$, $\kappa=\log\sqrt5$ and $\ell=\log w$. Since $\phi^{n-2}\le F_n<2^n$ and $w^a/2\le F_n\le3w^a/2$,
\[
 .47n<a\ell<n,\qquad \ell>2^{530},\qquad
 \Theta:=n\alpha-\kappa-a\ell,\quad |\Theta|\le4e^{-g\ell}.
\]
Indeed $\phi^n=\sqrt5F_n+(-1/\phi)^n$, so $\phi^n/(\sqrt5 w^a)$ differs from one by at most $1.5e^{-g\ell}$.

For an odd prime $p\ne5$ dividing $w$, the order $z$ of the ratio of the two roots of $X^2-X-1$ modulo $p$ divides $n$ and $p\mid F_z$. Frobenius fixes or interchanges the roots, so $p\equiv\pm1\bmod z$. By Subsection~\ref{sub:5.1}, $v_p(w)\le v_p(F_z)+\lg n\le z+\lg n$; the formulas there for $2,5$ also give multiplicities below $10^{23}\lg n$. Thus no $p\le2^{22}$ has larger multiplicity. If the assertion fails, every prime in question is at most $Y=10^4n$ and has multiplicity at most $10^{23}\lg n$. For fixed $z$ the sum of $\log p$ for $5<p\le Y$ dividing $w$ with this order is bounded by $\min(z,4Y\log Y/z)$, using $F_z<2^z$ and counting the two classes ($z\le Y+1$).
Moreover the number of positive divisors satisfies $\tau(n)\le729n^{1/4}$: $j+1\le q^{j/4}$ for primes $q\ge17$, and $(j+1)2^{-j/4}\le3$ for the six smaller primes, by checking through $j=6$ and then using monotonicity. Hence
\[
 \ell\le10^{23}\lg n\left(\log30+2000 n^{1/4}\sqrt{Y\log Y}\right)<.47n/2520,
\]
since $\log Y<2\lg n$ and $v^2 2^{-v/4}<10^{-35}$ for $v=\lg n\ge555$. This contradicts the lower bound.
\end{proof}

\subsection{Lines and interpolation rows}
For the determinant argument assume $313\le a\le2520$ and $g\ge287$, so $a\nmid n-2$ by Lemma~\ref{lem:P-pre}. Whenever an energy $E$ is required, retain only choices admitting such an $E$ in the stated range. Fix a prime $p$ as in Lemma~\ref{lem:P-pre}, and set $e=v_p(w)$, $D=19$, $I=\{-9,\ldots,9\}$ and $z_l=2l/D$. Use the parameters
\[
 \mu\in\{.625,.646,.665,.686,.68987\},\quad c=.07,\quad
 h=.06078^2/.0568,\quad h_{\rm G}=.087,\quad C=c^2/h_{\rm G}.
\]
Let $P_0$ be the greatest power of $p$ (including $1$) at most $10^{-16}\ell$, and $L$ the least multiple of $10^5P_0$ at least $D\mu\ell$. Then
$0\le L-D\mu\ell<10^{-11}\ell$, $10\ell<L<20\ell$ and we put $J=DL$.
For $|i|=0,\ldots,9$ respectively let
\[
 10^5 p_i=131520,\ 131513,\ 131511,\ 127478,\ 120365,\ 109730,\ 97364,\ 81950,\ 60873,\ 23456 .
\]
Set $H_i=p_iL$, $h_i=\sigma_i L$, $r_i=H_i-h_i$. In the column data, the row of \texttt{SH} indexed by $(i,\omega)$, $\omega=\pm1$, gives $10^5\sigma_i$ in its third entry, independent of $\omega$. We have $0\le 2h_i<H_i$; $-9$ stands alone with $h_{-9}=0$, and the pairs $(-8,-7),\ldots,(8,9)$ have equal $h_i$ within each pair. Write
\[
 \sum_i p_i=D,\qquad H=\sum_i p_i^2,\quad A_2=H/D,\quad
 \rho_i=p_i^2/H,\quad T_0=\tfrac13\sum_i p_i^3,\quad N_0=(HL^2+DL)/2 .
\]
Put $i'=i+9$ and let $\eta_i$ be the odd extension of the \texttt{off} entries of $\mathtt T[10^5\mu]$ divided by $10^5$. With nearest-integer rounding (ties arbitrary) set
\[
 K_i=\operatorname{nint}(-i\ell/(2\kappa)+\eta_i L),\qquad
 T_i=\operatorname{nint}((i'\ell+\kappa K_i)/\alpha).
\]
In block $i$ take $r_i$ lines indexed by $0\le k<r_i$. Their integer abscissae $d_{i,k}$ start at zero and extend the occupied interval at alternate ends in batches of $B=\lceil10^{-11}L\rceil$, first to the right (including zero), then to the left, truncating the last batch. Write $\omega=1,-1$ respectively. For $t=k/H_i$ put $q=h_i/H_i$, $U(t)=1-t+(q-t)_+$. On this line take $H_iU(t)$ consecutive integers $w'$ with center nearest to $-\omega H_i f_{i,\omega}(t)$. The continuous piecewise affine $f_{i,\omega}$ has ordinates from the remaining \texttt{SH} entries divided by $10^5$, at the increasing distinct knots
\[
 \{0,q,1-q\}\cup\{j/16:0\le j<16,\ j/16\le1-q-.01,\ |j/16-q|>.01,\ j\in\Z\}.
\]
The first $h_i$ lines recover exactly the lengths of the omitted last $h_i$ lines of the ordinary triangle. Thus the block contains $H_i(H_i+1)/2$ columns. For each column let
\[
 m=-3d_{i,k}-2w'-T_i,\quad k'=2d_{i,k}+w'+K_i,\quad
 V=ak'-i',\qquad \beta=\phi^m(\sqrt5)^{k'}w^{i'} .
\]
Let $\mathcal D$ be the determinant of order $N_0$ with rows $(l,u,v)$, $l\in I$, $u,v\ge0$ integers with $u+v<H_l$, and entries
$\binom{m+nk'}u\binom Vv\beta^l$. Binomials with negative integral upper arguments are integral by $\binom{-d}u=(-1)^u\binom{d+u-1}u$ for $d>0$.

\begin{lemma}\label{lem:Pdet}
The determinant $\mathcal D$ does not vanish.
\end{lemma}
\begin{proof}
Index row blocks by $j=-l$ and set
\[
 X=d_{i,k}+\delta_i,\quad \delta_i=-T_i+2K_i+(n-2)i'/a,\qquad
 Y=k'-i'/a .
\]
The two binomial arguments are $(X+(n-2)Y,aY)$, an invertible change. Adjacent blocks have disjoint $X$ by $a\nmid n-2$. Define
$F_{j,k}(X)=\prod_{t<k}(X-\delta_j-d_{j,t})/k!$, with indices starting at zero. Replace the polynomial factors in row block $j$ by
\[
 \begin{array}{lll}
 \text{lower rows:}&F_{j,k}(X)\binom Yv,&0\le k<r_j,\ 0\le v<H_j-k,\\
 \text{upper rows:}&F_{j,r_j}(X)F_{i,k}(X)\binom Yv,&0\le k<h_j,\ 0\le v<h_j-k,
 \end{array}
\]
where $i$ is the partner of $j$ in the second line. The leading bidegrees fill the triangle exactly, so this change is invertible. Each prefix is consecutive, making $F$ a translated binomial. All the rational arguments are $p$-integral since $p>a$; in a product of $k$ consecutive translates at least $\lfloor k/p^\nu\rfloor$ lie in $p^\nu\Z_{(p)}$ for every $\nu$. Hence all polynomial values are $p$-integral. Upper rows vanish on their own block.

Keep the lower rows only on their own block and the upper rows only on the partner block, calling the resulting matrix $\mathcal B$. Group by destination: the blocks are square since paired upper rows are equinumerous. In a block with destination $i$ first remove $w^{-ji'}$ from each row, then remove $(\phi^m(\sqrt5)^{k'})^{-i}$ from each column. Work over $\Z_{(p)}[\phi]$, not assumed to be a field. On line $k$ the incoming upper rows from $j$ have the extra factor
\[
 F_{j,r_j}(X)\lambda_d Q^{w'},\qquad Q=(\sqrt5\phi^{-2})^{i-j},
\]
with $\lambda_d$ a unit independent of $w'$. Both $Q$ and $Q-1$ are units since $i-j=\pm1$ and $\sqrt5-\phi^2=\phi-2$ has norm $1$. At level $k$ both sets of rows have $F_{i,k}(X)=\pm1$; higher levels vanish. On removing $F_{j,r_j}(X)$ temporarily, translating the consecutive $w'$ to start at zero and translating the binomials in $Y$ by the binomial addition formula, the level matrix acting on column vectors of polynomial coefficients gives the evaluation of the first $A=H_i-k$ and $B'=(h_i-k)_+$ Taylor coefficients at $1,Q$ of a polynomial of degree $<A+B'$, up to integral invertible factors. Indeed the coefficient of order $v$ of $Z^t$ at $Q$ is $\binom tv Q^{t-v}$. The two powers of the linear ideals are comaximal by raising $1=((Z-1)-(Z-Q))/(Q-1)$ to $A+B'-1$; reduction modulo their monic product gives an integral inverse. For $B'=0$ only translation at $1$ is needed.

For $k<h_i$ put $b_k=v_p(F_{j,r_j}(\delta_i+d_{i,k}))$. The numerator factors multiplied by $a$ are nonzero integers of modulus $<10^4n$, since $|d_{i,k}|,|w'|<10L$, $|K_i|<10\ell$, $|T_i|<100\ell$ and $a\ell<n$. For each $p^\nu\le10^4 n$ the contribution is zero or one, counting hits in $r_j$ consecutive positions less $\lfloor r_j/p^\nu\rfloor$. It is zero for $p^\nu\mid P_0$ since $P_0\mid r_j$. For a larger modulus, hence $>10^{-16}\ell$, it is an interval indicator modulo $p^\nu$, with at most two jumps per period in consecutive traversal. There are fewer than $3\cdot10^{11}$ batches, so even including batch boundaries its variation is at most
$2(2L/(10^{-16}\ell)+9\cdot10^{11})<10^{18}$.
When solving for coefficients of the rows in increasing levels, scale all earlier and current upper coefficients by the current $F_{j,r_j}(X)$. Writing $f_k=F_{j,r_j}(\delta_i+d_{i,k})$, the stored upper coefficients from earlier levels are multiplied by $f_k/f_{k-1}$, of valuation $b_k-b_{k-1}$; the lower coefficients are unchanged. The transposed level system then has integral inverse. Passing from level $k-1$ to $k$ thus loses at most $(b_{k-1}-b_k)_+$ powers of $p$; interpreting the coefficient without scaling loses $b_k$. The total denominator loss through level $k$ is thus at most
\[
 b_k+\sum_{t=1}^k(b_{t-1}-b_t)_+
 =b_0+\sum_{t=1}^k(b_t-b_{t-1})_+<10^{19}\lg n .
\]
Indeed fewer than $2\lg n$ powers contribute, since $\lg(10^4n)<2\lg n$, and each contributes at most one initially plus its variation. After the upper rows are exhausted, substitute the unscaled coefficients directly, with no further loss. For $p>10^4n$ there is no loss. Denote the applicable bound by $M$; in both cases $M<.01e$.

Set $\gamma_{-9}=.1$, and assign $(k/100,-k/100)$ to pair $k$, starting at zero. By
\[
 -j(i+9)=(i-j)^2/2-i^2/2-j^2/2-9j,
\]
compare $(i-j)^2/2+\gamma_i$ over destinations. A lower row pays at least $.1$ more off its destination; an upper row pays at least $.01$ more away from its partner, apart from its own zero block. These inequalities are checked over the $19$ indices. If $\mathcal E$ denotes the discarded matrix, each entry of $\mathcal B^{-1}\mathcal E$ from $i$ to $i_1$ therefore has order, measured by coefficientwise powers of $p$, at least
\[
 .01e-M-e\big((i_1^2-i^2)/2+\gamma_{i_1}-\gamma_i\big).
\]
In every nonconstant permutation term of $\det(1+\mathcal B^{-1}\mathcal E)$ the potential differences cancel. The determinant is consequently $1$ modulo $p$, proving nonvanishing before the changes of basis as well.
\end{proof}

\subsection{A norm lower bound from the exponent classes}
Freeze all integer parameters and replace $w$ in the exponential factors by a Laurent indeterminate. The preceding square identity and block symmetry give degree at least $-J_*$ in every permutation, where $J_*=\sum_j j^2 H_j(H_j+1)/2$. After the constant row change, each upper row must leave its own block, gaining at least $1/2$ in degree. Hence the minimum degree increases over the initial bound by at least $\Delta_0=\sum_j h_j(h_j+1)/4$, integral by pairing; this bound survives undoing the change. Let $K_*=\max_\pi(-\sum k'l)$, where the sum matches columns to rows by a permutation $\pi$. Thus
\[
 Y_*=(\sqrt5)^{K_*}w^{J_*-\Delta_0}\mathcal D
\]
is polynomial over $\Z[\phi]$ before evaluation, by integrality of the original binomials and invertibility of $\phi$, and nonzero after evaluation. Normalize logarithms of absolute norms by $N_0J$. Compared with using $J_*$, the upper bound saves $2\ell\Delta_0/(N_0J)\ge D_x=\sum_i\sigma_i^2/(D^2\mu H)-10^{-10}$ by the bounds on $L$.

Fix a prime power $p_1^e\Vert a$, using $e$ locally for this new valuation. Expand each Laurent coefficient by groups $s=(l,u)$ of original rows of size $M_s=H_l-u$. After factoring the terms independent of $v$ from the assigned columns, the minor is
$\prod_{i<j}(V_j-V_i)/\prod_{v<M_s}v!$ by alternation and leading terms. Repeated values give zero. Otherwise at level $Q=p_1^k$ the numerator contributes $(\sum_r C_{s,r}^2-M_s)/2$ to the valuation, where $C_{s,r}$ counts assigned columns by residue of $V$. The total denominator valuation is at most $\sum_s M_s^2/(2(p_1-1))$ by summing the factorial valuations.

For $k\le e$, $V\equiv-i'\bmod Q$. Sort the $m=\min(D,Q)$ classes by decreasing sums $A_1,\ldots,A_m$ of $p_i^2$ within a class. Then $0\le\sum_s C_{s,r}-A_r L^2/2\le10L$. Project onto the all-ones vector and the orthogonal contrasts $(1,\ldots,1,-j,0,\ldots,0)$ with $j$ ones to get
\[
 \sum_r C_{s,r}^2=M_s^2/m+\sum_{j=1}^{m-1}\frac{Z_{s,j}^2}{j(j+1)},\qquad
 Z_{s,j}=\sum_{r\le j}C_{s,r}-jC_{s,j+1}.
\]
With $d_j=\sum_{r\le j}A_r-jA_{j+1}$ one has $\sum_s Z_{s,j}\ge d_jL^2/2-400L$. Choose the last grid point $t=t_j$ in $[0,2]$ of step $10^{-6}$ satisfying $H-\sum_i(p_i-t)_+^2\le d_j$; the test is monotone and both adjacent inequalities are checked. Set $u_s=\min(M_s,tL)$. Since $Z_{s,j}\le M_s$ even if negative,
$Z_{s,j}^2-u_s^2\ge 2tL(Z_{s,j}-u_s)$ by completing the square or using $u_s=M_s\le tL$. The sizes in each block run from $1$ to $H_i$. Right endpoint sums for the increasing functions $\min(x,t)$ and its square, with first-sum excess at most $t$ per block before scaling, give
\[
 \sum_s u_s\le d_jL^2/2+38L,\qquad
 \sum_s u_s^2\ge L^3E_2(t),\quad
 E_2(t)=\sum_i\left(\min(t,p_i)^3/3+t^2(p_i-t)_+\right).
\]
Consequently $\sum_{s,r}C_{s,r}^2\ge L^3 B(Q)-2000L^2$ since $\sum_{j<m}1/(j(j+1))<1$, where
\[
 B(Q)=T_0/m+\sum_{j=1}^{m-1}\frac{E_2(t_j)}{j(j+1)},\qquad \delta(Q)=B(Q)-T_0/Q.
\]
For $Q>19$ we have $B(Q)=B(19)$ but still subtract $T_0/Q$.
For $k>e$ each class at level $e$ splits into at most $p_1^{k-e}$ classes, so multiply the square-sum lower bound by $p_1^{e-k}$ by Cauchy--Schwarz. Stopping at $e+\lceil\lg L\rceil$ loses at most $100L^2$ in the geometric main term since $B<2T_0<100$. As $\sum M_s^2\le T_0L^3+100L^2$, $N_0<20L^2$ and
$\sum_{k=1}^e p_1^{-k}+p_1^{-e}/(p_1-1)=1/(p_1-1)$, each coefficient has valuation at least
\[
 \tfrac12 L^3\left(\sum_{k=1}^e\delta(p_1^k)+\frac{\delta(p_1^e)}{p_1-1}\right)
 -10^6L^2(1+\lg L).
\]
The common power of $\sqrt5$ clears the exponential denominators in each term, including at $p_1=5$; evaluation at an integer $w$ preserves divisibility even when $p_1\mid w$. Taking norms doubles the exponents. Since $\log a<10$, $L>2^{530}$ and the norm is a nonzero integer, this proves
\[
 \frac{\log|\operatorname{Norm}Y_*|}{N_0J}\ge D_V=
 \left(\frac2{DH}\sum_{p_1^e\Vert a}\log p_1
 \left[\sum_{k=1}^e\delta(p_1^k)+\frac{\delta(p_1^e)}{p_1-1}\right]-10^{-10}\right)_+ .
\]

\subsection{Real bases and the distribution of the columns}
Set
\[
 y=\frac{\alpha(am+ni')+\kappa V}{2caL},\quad
 \widehat K=\frac V{aL},\quad Q=2.4\widehat K,\quad R=1.2y-.27\widehat K,\quad
 Z=2.59\widehat K-.18y-.026R .
\]
The absolute Jacobian from $(y,\widehat K)$ to the two original binomial arguments is $2caL^2/\alpha$; the product of those to $(y,Q)$ and $(R,Z)$ is $\mathcal J=2.4\cdot3.0594$. On homogeneous polynomials of degree $d$ the absolute determinant is the absolute Jacobian raised to $d(d+1)/2$, by factoring into shears, diagonal maps and interchanges.

For knots $0=b_0<\cdots<b_f$ write
$d_r(j)=\min(j,\lfloor Lb_r\rfloor)-\min(j,\lfloor Lb_{r-1}\rfloor)$.
A layered factor of order $j$ means $\prod_{r=1}^f T_{d_r(j)}(m_r X_r)$ with Chebyshev polynomials $T_d$. At the principal embedding take $y^u$ and a factor of order $v$ in $Q+\delta_r y$; at the conjugate embedding use factors of orders $u,v$ in $R+\delta'_r Z$ and $Z-\lambda_{lr}$ respectively. They are triangular in $Q$-degree and $R$-degree within each total degree, and translations affect lower degrees only. For $Q,R$ divide $[0,p_0]$ equally into $128$ layers if $\mu=.686$, otherwise $32$. For $Z$ divide $[0,p_l]$ into $16$ layers if $\mu=.68987$, otherwise $32$. Scales and shears for $Q,R$ are the entries \texttt{qs,qd,rs,rd} of $\mathtt T[10^5\mu]$, divided by $10^5$. Prices $B_l$, scales $m_{lr}$ and translations $\lambda_{lr}$ are the entries following the index in the corresponding row of $\mathtt Z[10^5\mu]$ divided by $10^5$, with even extension of prices and scales and odd extension of translations.

Let $\mathcal H(x)=\operatorname{arcosh}\max(1,|x|)$. The recurrence gives $|T_d(x)|\le e^{d\mathcal H(x)}$ with leading coefficient $2^{d-1}$ for $d>0$, costing at most $\log2$ per layer relative to $2^d$. At the principal embedding expand first by groups of fixed $v$, then extract the common $Q$ factor in each assigned column. For either $Q$ or $R$, $d_r(j)/L\le b_r-b_{r-1}+1/L$. In restoring scales the tail probability of $j/L$ differs from $\sum_i(p_i-t)_+^2/H$ by at most $30/L$, since twice the count above $t$ in a block is
$(H_i-\lfloor Lt\rfloor-1)_+(H_i-\lfloor Lt\rfloor)_+$. Thus the total normalized contribution is at most $\mathcal L_{QR}/D$ up to the discretization errors below, where $\mathcal L_{QR}$ sums over both sets of layers the bounds
\[
 (b_r-b_{r-1})\mathbb E\mathcal H(m_r X_r)-
 \log m_r\sum_i\frac{(p_i-b_{r-1})_+^3-(p_i-b_r)_+^3}{3H}.
\]
Expectations involving $\mathcal H$ here and below use upper enclosures allowing for coordinate errors.

Give block $j$ and direction $\omega$ weight $\rho_j/2$ and density $2$ on
$0\le t\le1-q$, $|w_0|\le U(t)/2$, where $q=h_j/H_j$ and $\int U=1/2$. Set $i=\omega j$, $s'=w_0-f_{j,\omega}(t)$,
$\alpha_0=.481211825060$, $\kappa_0=.804718956218$ (each exceeds its exact value by less than $10^{-12}$). The model for $(\omega y,\omega\widehat K)$ is
\[
 y_m=p_j\frac{(\kappa_0-1.5\alpha_0)t-(2\alpha_0-\kappa_0)s'}{2c},
 \qquad k_m=p_j(t+s')-\frac{i}{2\kappa_0\mu D}+\eta_i .
\]
Indeed substitute $m,k',K_j,T_j$ and $n\alpha=a\ell+\kappa+\Theta$; the terms from the center cancel up to rounding. On every affine piece the endpoint checks give $|f|<1$, $|f'|<2$ in its interior, and $2c|y_m|<2c-10^{-6}$ throughout, using both vertical extremes.

For each complete run of $2B$ lines, associate to the $B$ lines in each direction successive $t$-cells of width $2/H_j$ over the run. Match the smaller of the two masses proportionally within a cell. The discrete line mass is $2U(k/H_j)/(H_j+1)$, the continuous one $\int_{\rm cell} U(t)\,dt$. Since $U\le2$, $|U'|\le2$ on its pieces, complete runs together have discrepancy at most $8B/H_j+4/H_j$ and the final fragment on both sides has mass $<16B/H_j$, in total $<1.3\cdot10^{-9}$. Use the same uniform quantile for $w_0$ and the discrete midpoint on the line, reversing for negative direction. Since $|t-k/H_j|\le2B/H_j$, the center and half-width vary by at most $6B/H_j$ together. Quantization and center rounding cost at most $1/H_j$ together. Thus
\[
 |d_{j,k}/L-\omega p_jt/2|\le3B/L,\qquad
 |w'/L-\omega p_js'|\le6B/L+2/L .
\]
The same bounds hold for unmatched points using their own line parameter. Substitution bounds both coordinate errors by $10^{-9}$; hence $|y|\le1$. After scaling, the $Q,R$ argument errors are below $10^{-6}$ and the $Z$ coordinate error below $10^{-8}$.

For physical block $j$, $\log\beta=2cLy-(j+9)\Theta/a$. In the conjugate logarithm of the modulus subtract $18\ell$, harmless since row indices sum to zero. This leaves $2\kappa k'+2j\ell-2cLy+(j+9)\Theta/a$. After multiplication by $\omega/L$ use $X_2=2\kappa_0 k_m+2i/(\mu D)-2cy_m$; for the norm of the denominator multiplier use $X_1=2\kappa_0 k_m$ for $\omega\,2\kappa k'/L$. Both errors are below $10^{-8}$. For the \texttt{radii} entries divided by $1000$, denoted $r_\nu^*$, use
$|lX_1|\le\sum_{\nu=1}^{|l|}r_\nu^*+\sum_{\nu=1}^9(|X_1|-r_\nu^*)_+$.
The denominator and the unadjusted Laurent power have respective bounds
\[
 V_1=D^{-1}\sum_{\nu=1}^9\left[2r_\nu^*\sum_{j\ge\nu}\rho_j+
 \mathbb E(|X_1|-r_\nu^*)_+\right],\qquad V_3=\frac{2\sum_j j^2\rho_j}{\mu D^2}.
\]
Combine the conjugate exponential with the $Z$ factor, giving $\mathcal U/D$ with
\[
 \mathcal U=\mathbb E\max_{l\in I}
 \left\{lX_2-B_l+\frac{p_l}{f}\sum_{r=1}^f\mathcal H(m_{lr}(Z_m-\lambda_{lr}))\right\}
 +\sum_l\rho_l\left(B_l-\sum_{r=1}^f\omega_{lr}\log m_{lr}\right),
\]
\[
 \omega_{lr}=\frac{p_l((f+1-r)^3-(f-r)^3)}{3f^3}.
\]
Here $Z_m$ uses the model coordinates. The weights integrate the block tail $(1-t/p_l)_+^2$; prices cancel on summing over row multiplicities. For $\omega=-1$ replace $l$ by $-l$ in the maximum, using parity of the prices, scales and translations, not symmetry of $\sigma_j$.

\subsection{Enclosures for the column integrals}
Split each trapezoid of end widths $u,v$ along the diagonal from upper left to lower right for the joint bound, and along the other diagonal for $Q,R$. The masses are the direction weight times $\Delta t\cdot u,\Delta t\cdot v$; omit zero mass. For an affine function on a uniform triangle with vertex values $a'\le b'\le c'$, its $k$th moment is
$2\sum_{i+j+l=k}(a')^i(b')^j(c')^l/((k+1)(k+2))$ by integrating barycentric monomials. If $b'\le0<c'$, its positive part has mean $c'^3/(3(c'-a')(c'-b'))$ by similarity; for two positive values add the mean negative part to the signed mean. For distinct vertex values the probability of modulus at least $t>0$ is
\[
 \sum_{x\in\{a',b',c'\},\ |x|\ge t}\frac{(|x|-t)^2}{(x-y)(x-z)},
\]
where $y,z$ are the other values. This is the squared similarity ratio for one vertex; for two use the complement and the quadratic interpolation identity $\sum_x(x-t)^2/((x-y)(x-z))=1$, applying the same argument to the negative tail. The $Q,R$ vertices are checked distinct and of modulus $<21$. Round each coefficient of the quadratic upward for nonnegative thresholds, capping probabilities at one. Integrate $\Pr(|X|\ge\cosh t)$ over $[0,4]$ by left sums with $8192$ cells per unit for $Q,R$ ($32768$ for $\mu=.686$), $16384$ for the joint sections. Use the even Taylor terms through degree $18$ rounded down separately to multiples of $10^{-11}$ for $Q,R$ and $10^{-12}$ for the joint sum, then subtract $10^{-6}$; the last threshold exceeds $21$.

For the joint integral cut at the intermediate $Z$ height of each triangle. The two pieces have masses proportional to their height spans and normalized density $2t$ measured from each tip to the cut. Divide a span into $N'=\lceil M|\Delta Z|\rceil$ cells, $M=2048$ ($4096$ for $\mu=.686$). Rounding the left endpoint to the nearest multiple of $1/M$ after downward truncation gives error at most $(1.5+10^{-9})/M$ throughout the cell, below $2/M$ even after coordinate error. Thus use $m_{lr}(|Z_{\rm grid}-\lambda_{lr}|+2/M)$, checked $\le20$, to bound each intercept. The upper envelope in $X_2$ is the first line plus positive parts from successive slope jumps: remove a middle line whenever the new intersection precedes the preceding one. At fixed transverse quantile, $X_2$ is affine in height, so the endpoint chord bounds this convex envelope. Twice the transverse average of a positive part with endpoint values $u\le v$ is $0$, $u+v$, or $v^2/(v-u)$ if it crosses zero. For cell $k$ starting at zero the endpoint weights from integrating the chord against $2t$ are $(3k+1,3k+2)/(3N'^2)$; halve the doubled average. The two downward roundings of $X_2$ to the $10^{-9}$ mesh cost at most $2\cdot10^{-9}$ in position, so add $20\cdot10^{-9}$ for slopes of modulus at most $9$.

\subsection{Confluent rows and the leading factors}
Write $S(\nu)=D^{-1}\sum_l(p_l-\nu)_+$, $S_i=S(p_i)$ for $0\le i\le9$ and $S_{10}=1$. On $(S_i,S_{i+1})$ the negative inverse slope is $\beta_s=D/(2i+1)$. In the group indexed by $v$ set
\[
 \nu=v/L,\quad s=S(\nu),\quad q_i=\min(u/L,(p_i-\nu)_+),\quad
 \lambda=\sum_i q_i/D=s-S(\nu+u/L).
\]
Order the $Js$ rows by $u$, then by $0,1,-1,2,-2,\ldots$ among active nodes. For zero-based row number $j$,
$0\le j/J-\lambda<1/L$ because $J\lambda$ rows have strictly smaller order. Group logarithms are divided by $J^2$; conversion to global costs uses density $2\beta_s/A_2$ since $J^2L/(N_0J)=2/(A_2+1/L)$.

Take $1.27<E<3$ with $E\le(g-10^{-8})/[D(D\mu+10^{-10})]$. The principal columns after extraction have entries
\[
 y^u e^{cJz_l y} e^{z_l\xi},\qquad \xi=-Di'\Theta/(2a),\qquad |\xi|<e^{-EJ}.
\]
By column multilinearity split the last factor into $1,z_l\xi,e^{z_l\xi}-1-z_l\xi$; the last has modulus $<e^{-2EJ}$ by the exponential series. At each node regard the multiplier as fixed and the row as $(cJ)^{-u}$ times the derivative of order $u$ acting only on $e^{cJ\zeta y}$. Denote the three column counts divided by $J$ by $t,z_1,z_2$, and put $z=z_1+z_2=s-t$. Apply a common row transformation to the entire group before assigning rows to column types.

Locally let $a_j$ be the ordered nodes (not the original exponent) and $P_j(\zeta)=\prod_{i<j}(\zeta-a_i)$. Choose $(h_0^*,T)=(.30,.34)$ or $(.41,.45)$ and $b_*=\min(s,h_0^*)$; $b_*J$ is integral. For the first $b_*J$ rows take the sum of the residues at the nodes of the local functions divided by $P_{j+1}$. For later rows take the sum after multiplication by
\[
 \frac{B_q(\zeta)}{(\zeta-z_l)\prod_i(\zeta-z_i)^{Lq_i}},\qquad
 B_q(\zeta)=\prod_i(1-z_i\zeta/V_0)^{Lq_i},\qquad V_0=\max(1,\lambda/C).
\]
The derivative of order $u$ at the current node is the last one occurring. Thus the transformation is triangular with absolute inverse diagonal outside the prefix
\[
 u!(cJ)^{-u}\prod_{i\ne l}|z_l-z_i|^{Lq_i}/B_q(z_l).
\]
For the prefix omit $B_q$ and multiply by the distances to earlier nodes of the same order, with product at most $2^{18}$. Principal columns permit integration on one enclosing circle. For the other types sum over circles of radius $1/D$ centered at the nodes; tangencies do not affect individual integrals and the extra inverse factors cost at most $19^{19}$. The residue formulas also follow by partial fractions of truncated exponentials and uniform convergence on the circles.

Except for $B_q$, layered scales, pole distances and bounded remainders, the leading factors at both embeddings together with the inverse diagonal give average log per row, before division by $J$,
\[
 2\bar u\log(2caL^2/\alpha)-\bar u\log\mathcal J-3\bar u\log2
 -3\operatorname{avg}\log u!-\bar u\log(cJ).
\]
Indeed both original embeddings divide by $u!v!$, restoration returns one $u!$, and the Chebyshev degrees total $u+2v$, with $u,v$ identically distributed. Within block $l$, $\bar u_l=(H_l-1)/3$. From $\log u!\ge u\log u-u$ and $\int_0^1 2(1-x)x\log x\,dx=-5/18$ we obtain
$\operatorname{avg}_l\log u!\ge\bar u_l\log H_l-11H_l/18-10$:
the right-sum error for $2(1-x)x\log x$ is bounded by its variation divided by $H_l$ (variation at most $4$ by the product rule). The coefficient of $\log L$ cancels. For $l\ne i$ put $q_{li}=\min(p_l,p_i)$. The distance exponent uses
$\iint_{\nu,x\ge0,\ \nu+x\le p_l}\min(x,(p_i-\nu)_+)\,dx\,d\nu
=\int_0^{q_{li}} y(p_l-y)\,dy$,
by integrating the level indicators first. Hence the normalized constants are
\[
 \mathcal R(a)=
 \frac{(3T_0/H)\left(11/6+\tfrac13\log(ca^2/(2D\alpha^2\mathcal J))\right)
 -\sum_l\rho_l p_l\log p_l}{D},
 \qquad T_\theta=
 \frac{\sum_{l\ne i}(3p_l q_{li}^2-2q_{li}^3)\log|z_l-z_i|}{3D^2A_2}.
\]

\subsection{Volume of the initial divided differences}
The principal kernel $e^{cJ\zeta y}$ is the bilinear pairing of
$\mathbf v(\zeta)=((CJ)^{k/2}\zeta^k/\sqrt{k!})_{k\ge0}$ and the corresponding vector with $h_{\rm G},y$. Expanding minors in finite dimension and applying Cauchy--Schwarz, then taking limits, bounds each principal minor by the row volume times the square root of the column Gram determinant. Outside the prefix use $|\zeta|=\sqrt{V_0}$, where each ratio $(1-z_i\zeta/V_0)/(\zeta-z_i)$ has modulus $V_0^{-1/2}$. Since $\|\mathbf v(\zeta)\|=\exp(CJ|\zeta|^2/2)$ and $|z_l|\le18/19$, the row norm is at most $19e^{J R_0(\lambda)}$, where
\[
 R_0(x)=(C\max(1,x/C)-x\log\max(1,x/C))/2
\]
is nonincreasing with absolute slope below $2$ on $[0,1]$.

Prefix rows are successive divided differences. For $m=b_*J$ and $X=\operatorname{diag}(a_0,\ldots,a_{m-1})$ their full squared volume, by Subsection~\ref{sub:12.6} after cancelling the squared Vandermonde, is
\[
 \prod_{j<m}\frac{(CJ)^j}{j!}\,\mathbb E\exp(CJ\operatorname{tr}(XUXU^*)),
\]
where $U$ is unitary with the invariant probability measure. For repeated nodes take the limit of divided differences on a fixed enclosing circle by uniform convergence. Empty volume is one.
For a subset of prefix rows multiply the full volume by at most $\|P_j^\flat\|$ per missing $j$, where the flat vector multiplies coefficient $k$ by $\sqrt{k!}/(CJ)^{k/2}$. Indeed pairing it with divided difference $i$ gives $\delta_{ij}$: for $j>i$ all poles cancel, for $j<i$ the coefficient at order $-1$ at infinity vanishes, and for equality the residue is one. The orthogonal residual on reinserting row $j$ has norm at least $1/\|P_j^\flat\|$. Apply this only to the prefix, multiplying separately by the other row norms.

At most one nonzero node in each prefix is unpaired, so
$|P_j(\sqrt u\,e^{\mathrm i\theta})|^2\le2(1+u)^j$ by multiplying opposite pairs. Circle averaging and the factorial integral yield
\[
 \|P_j^\flat\|^2\le2CJ\int_0^\infty e^{-CJu}(1+u)^j\,du.
\]
For $j\le CJ$ the integrand is at most one up to $1$ and has logarithmic derivative at most $-CJ/2$ thereafter. For $j>CJ$ extend the shifted integral down to zero to get $2e^{CJ}j!/(CJ)^j$. Using $\log j!\le j\log j-j+1+\log j$ gives
$\log\|P_j^\flat\|\le J(C/2-R_0(j/J))+2\log J$. Thus one may charge each selected row $JR_0(j/J)$, take the full prefix saving, and return $.029J>CJ/2$ plus logarithmic errors for each omitted prefix row.

The factorial density is $r(x)=x(1+\log(C/x))/2$, $r(0)=0$, by the lower bound on $\log j!$. The saving $K(b)=\int_0^b(R_0-r)$ is
$Cb/2-b^2(3/2+\log(C/b))/4$ for $0<b<C$, then $C^2/8$. We must account for the unitary integral and for $B_q$. Let $M_k(s)$ be the mean of $z_l^{2k}$ for $|l|\le i$ on $[S_i,S_{i+1})$, using the last value at $1$. As the orders increase, the active nodes traverse these intervals in reverse. In a group-length cell $[u,v]$ put
\[
 a'=\min(u,h_0^*),\quad b'=\min(v,h_0^*),\qquad
 m_k=(b')^{-1}\int_{v-b'}^v M_k(s)\,ds .
\]
These bound the corresponding prefix moments from above by monotonicity, since the last partial layer takes nodes of smallest modulus first. Also $|\operatorname{tr}X|\le1$. By Subsection~\ref{sub:12.8} the rotation logarithm divided by $2J^2$ is at most $100/J$ plus the minimum of
\[
 Cb'm_1/2,\qquad C^2m_2/2,\qquad
 -\frac{C^2m_1^2(1+10^{-12})}{2y_*^2}\big(\log(1-y_*)+y_*\big),
\]
denoted $U_{\rm rot}$. For the first two bounds use respectively $\operatorname{tr}(XUXU^*)\le\operatorname{tr}(X^2)$ and $D_1\le2\operatorname{tr}(X^4)$ in the logarithmic derivative, with $D_1$ as in Subsection~\ref{sub:12.8}. Use the third term only for $a'\ge.2$, $y_*=3C/a'+10^{-12}<.85$. Indeed, writing $V=\operatorname{tr}X^2$ and $F$ for the rotation integral at parameter $r$, integrate
\[
 (1-m^{-2}-3r/m)m\langle D_1\rangle_r\le V^2+3|\operatorname{tr}X|V,
 \qquad (\log F)'=((\operatorname{tr}X)^2+r\langle D_1\rangle_r)/m
\]
with $r=CJt$, bounding the reciprocal of the parenthesis by $(1+10^{-12})/(1-y_* t)$.

For later layers $\lambda\ge h_0^*$ the earlier complete layers have second moment
$\lambda^{-1}\int_{s-\lambda}^s M_1\le m_1$ and the current layer has moment at most $M_1(s-\lambda)$. On a small circle $|\zeta|\le1$, $|\Im\zeta|\le1/D$, so $|1-b\zeta^2|\le1+b/D^2$ for $0\le b\le1$ by squaring. Pair the factors of $B_q$ with $b=z_i^2/V_0^2$ and bound the even series for $-\log B_q(z_l)$ by its quadratic term times a geometric sum. Thus the average per row of this layer divided by $J$ is at most
\[
 \frac{C^2m_1}{2\lambda}\left[\frac1{361}+
 \frac{M_1(v-\lambda)}{1-(C/h_0^*)^2}\right].
\]
Allow one exceptional layer straddling the cutoff, at most $19$ rows each costing one after division by $J$. Integrate the displayed bound from $h_0^*$ to $v$ (zero if empty) to obtain $B_{\rm tail}$: the constant uses $\log(v/h_0^*)$ and each jump at $S_i$ uses $\log\max(1,(v-S_i)/h_0^*)$. Divide each $[S_i,S_{i+1}]$ into $64$ equal cells and sum $2\beta_s(v-u)(K(a')-U_{\rm rot}-B_{\rm tail})$ to obtain $P_{\rm net}$. Including a constant offset cancelled below, the integer deduction is
\[
 \left\lfloor10^{14}(P_{\rm net}+.00053801467515)/A_2\right\rfloor-100000
 =\begin{cases}
 118992551318,&(h_0^*,T)=(.30,.34),\\
 125063696518,&(h_0^*,T)=(.41,.45).
 \end{cases}
\]
The $10^{-9}$ allowance covers at most two counts per cell, monotone layer sums of mesh at most $1/L$, the exceptional and incomplete layers and dual-vector errors, together bounded by $10^6(1+\log J)/L$.

\subsection{Cosine energy of the two column minors}
Extract $JW(y)$ in the logarithm once per column, where
\[
 W(y)=hy^2/2+b_2T_2(y)+b_4T_4(y),\qquad
 (b_2,b_4)=(.184,.044)\quad\text{or}\quad(.200,.048).
\]
Both have quadratic coefficient $h/2+.016\ge h_{\rm G}/2$, quartic coefficient $8b_4$ and $|W'|<2$ on $[-1,1]$. The first minus the second is $.012-.032y^4$.
Set $\rho=.99999999$, $r_0=.9999994\le\rho^{60}$. For $m$ columns let $p'_j=J^{-1}\sum_i T_j(y_i)$. By Subsections~\ref{sub:12.6}--\ref{sub:12.7}, for diagonal $X,Y$ with entries $x_i,y_i$,
\[
 \det(e^{H'x_i y_j})=\frac{(H')^{\binom m2}\Delta(x)\Delta(y)}{\prod_{k<m}k!}
 \mathbb E e^{H'\operatorname{tr}(XUYU^*)},\qquad
 \log|\Delta(y)|\le-\tbinom m2\log2-J^2\sum_{j\ge1}\rho^j(p'_j)^2/j+19m+10^{-8}m^2 .
\]
The first identity extends to complex $x_i$ by analyticity. Retain the first moment and the first $30$ even moments. For any nonzero real vector $(d_i)_{0\le i\le30}$ extended by zero, put
$q_j=2\sum_i d_i d_{i+j}/\sum_i d_i^2$. Summing $|\sum_k d_k\exp(2\mathrm i k\arccos y)|^2$ gives $m/J+\sum_{j=1}^{30}q_jp'_{2j}\ge0$. Add $e\ge0$ times this inequality and complete squares. Then $-Xp'_2-Yp'_4$ plus the negative even energy, using penalty $u/2>0$ on $(p'_2)^2$ and $r_0/(2j)$ on $(p'_{2j})^2$ for $j\ge2$, is at most
\[
 e\,m/J+\mathcal D_e(X,Y,u),\qquad
 \mathcal D_e(X,Y,u)=\frac{(X-e q_1)^2}{2u}+\frac{(Y-e q_2)^2}{r_0}
 +e^2\sum_{j=3}^{30}\frac{j q_j^2}{2r_0}.
\]

For the principal Gram square root take $X=Y$, $H'=h_{\rm G}J$, $m=tJ$. The factorials and the powers of two from the Vandermonde cost at most $J C_1(k/J)$ per degree, where $C_1(x)=x(1+\log(h_{\rm G}/(4x)))/2$, $C_1(0)=0$. With baseline $C_1-.015$ and $\Delta_h=(h_{\rm G}-h)/4$, bound the remaining correction $A(t)$ by the least applicable expression
\[
 \begin{aligned}
 &(.015+b_2-b_4)t,\\
 &(.015+e+\Delta_h)t+\mathcal D_e(b_2-\Delta_h,b_4,r_0),\\
 &3h_{\rm G}^2/16+(.015+e-h/4)t+
 \mathcal D_e(b_2+h/4-h_{\rm G}^2/(4t),b_4-h_{\rm G}^2/(16t),r_0),\\
 &(.015+e-h/4)t+v_*t^2/4+\mathcal D_e(b_2+h/4-v_*t/2,b_4,r_0-v_*/2).
 \end{aligned}
\]
The first two use half the rotation logarithm bounded by $h_{\rm G}J\operatorname{tr}X^2/2$, dropping the energy for the first. The third requires $2\rho t\ge h_{\rm G}$; then Subsection~\ref{sub:12.8} after absorption of the first moment leaves $h_{\rm G}^2J^2\operatorname{tr}X^4/(2tJ)$. For the last require $t\ge1/4$ and $3h_{\rm G}<.7899t$. Integrate the third rotation estimate as for the prefix, now with
\[
 y_*=3h_{\rm G}/t+10^{-12},\quad
 w_*=\frac{h_{\rm G}^2(1+10^{-12})}{4t^2}\sum_{i\ge0}\frac{2y_*^i}{i+2},\qquad
 v_*=w_*+\frac{9w_*^2}{4(\rho-h_{\rm G}/(2t))}.
\]
Indeed the mixed term $3w_*|\operatorname{tr}X|\operatorname{tr}X^2$ is absorbed by completing the first-moment square, leaving $v_*(\operatorname{tr}X^2)^2$ in total. Substitute $\operatorname{tr}X^2/J=(t+p'_2)/2$ and $\operatorname{tr}X^4/J=(3t+4p'_2+p'_4)/8$. On each $1/4000$ cell use separate endpoint maxima for the affine term and the convex quadratic in $1/t$ in the third expression. In the last, bound $v_*$ at the left endpoint, using the tail $2y_*^{20}/(22(1-y_*))$ from index $20$ and checking positivity of the denominators; then use the convex quadratic endpoint maximum. For any trial vector in the energy calculation, including the zero-padded vectors $(\binom{k}{j})_{j=0}^k$ for $k=1,2,3,4,5,7,9,12,16,22,30$, minimizing the quadratic in $e$ at the midpoint, subject to $e\ge0$, merely chooses a rational witness valid on the whole cell.

After extracting $\xi$ from first-order columns, the local contribution from the zero node vanishes. For fixed small-circle points $\zeta_i$ the remaining kernel is $\det(e^{cJ\zeta_i y_j})$ with extra row multipliers of modulus at most one. By Subsection~\ref{sub:12.9}, with $x=|\Re\zeta|$ and diagonal substitute of modulus $u$ and the same real sign, after absorbing $-\rho(\operatorname{tr}Y)^2$ the rotation cost per row divided by $J$ is bounded by $c|x-u|+A_0c^2u^2/z_1$, $A_0=1+1/(4\rho)$. Minimizing gives, at $v=z_1$,
\[
 H_*(v,x)=
 \begin{cases}cx-v/(4A_0),&v\le 2A_0cx,\\
 A_0c^2x^2/v,&v>2A_0cx .
 \end{cases}
\]
This function is separately convex, nonincreasing in $v$, with $-v\partial_v H_*\le.035$. Replacing $z_1$ by $z$ costs at most $.035z_2$ since $z_1\log(z/z_1)\le z_2$; the empty case contributes zero. Reserve $+.1085$ per degree. After offsetting it and subtracting $W$, the remaining bound is
\[
 U_*(v)=\min\{(b_2-b_4-.1085)v,\ (e-.1085-h/4)v+\mathcal D_e(b_2+h/4,b_4,r_0)\}.
\]
The first uses $W\ge b_4-b_2$; both slopes are at least $-.127$. Hence any selected affine bound at $z$ plus $.127z_2$ works at $z_1$, even across cells.

\subsection{Small circles and a common polynomial for each degree}
Reflect negative centers to write $\zeta=(j+e^{\mathrm i\psi})/19$, $j=2,4,\ldots,18$, $x=\cos\psi$. The remainder multiplier also vanishes at the zero node. Let $I'=(j,x)$ range over the $549$ endpoints with
$x=\pm(1-(k/30)^3)$, $0\le k\le30$, counting zero once. For $S_d<s<S_{d+1}$ let $G_{I'}(s)$ be the mean of $-\log|\zeta-z_l|$ over $|l|\le d$, rounded up to the grid $10^{-14}$ and checked in $[0,3)$. Write $F_{I'}(s)=\int_0^s G_{I'}(v)\,dv$. Each preceding complete layer contributes every active node once; hence the pole cost divided by $J$, apart from the single and same-order factors already bounded, is at most $F_{I'}(s)-F_{I'}(r)$ with $r=s-\lambda$.

Take knots $s_i$ from the union of $\{S_d\}$ with $.50,.55,\ldots,1$, and linear hat functions $\varphi_i$. Since the primitive is piecewise affine,
\[
 F_{I'}(s)-F_{I'}(r)=\sum_i\varphi_i(s)(F_{I'}(s_i)-F_{I'}(r)),
\]
allowing negative summands. The row data headers encode $s_i$ in units of $1/1900000$. The row and degree grids are respectively
\[
 \mathtt{rm}=(0,2,4,8,12,\ldots,160,180,200)/400,\qquad
 \mathtt{wg}=(0,1,2,4,8,12,\ldots,160,180,200,400)/400.
\]
Use offsets $L_{iI'}$ given by the upward-rounded maximum over the \texttt{rm} grid of $F_{I'}(s_i)-F_{I'}(q)-f_{iq}$, where $f_{iq}$ is the initial row of the corresponding data divided by $10^9$. Charge
$A_i(r)=\max_{I'}(F_{I'}(s_i)-F_{I'}(r)-L_{iI'})$ to the row. This nonincreasing $3$-Lipschitz function is a maximum of affine functions on each segment. Its chords $A_i^+$ on the union of \texttt{rm} and $\{S_d\}$ are majorants. Keep the offset at that same angle for the degree cost.

In $\Delta(\zeta)$ replace powers by monic polynomials with paired roots $\pm d/38$, $0\le d\le38$. For $w'=k/J$ use the $39$ nonnegative weights $a_{i,w',d}$ at the specified group knots and degree knots \texttt{wg}, scaling the weight entries by $10^{-8}$ and checking their sum is one. Interpolate $w'a_{i,w',d}$ first in degree and then by the group hats, dividing by $w'$ when positive. Use one polynomial per degree, independent of row and angle. Give pair $d$ multiplicity $\lfloor k a_d/2\rfloor$ and place the remaining roots at zero. The mean log per root of a pair is
\[
 \tfrac14\log\left(\frac{\prod_{\pm}[(j\pm d/2)^2+1+2(j\pm d/2)x]}{19^4}\right).
\]
It is concave in $x$. Use midpoint tangents on the arcs, rounding upward and taking the larger at shared endpoints for each pair, obtaining $b_{I'd}\in(-12,1)$. Dropping fractional pairs loses at most $2\cdot39\cdot12=936$ since $|\zeta|\le1$. The pole cost and $H_*$ are convex in $x$ and the tangents affine, so the two endpoints suffice for the combined expression.

For $m_0\in\{0,.01,\ldots,.40\}$ with $m_0\le z$, take at degree knots
\[
 C_i(w')=\max_{I'}\left\{.1085+L_{iI'}+H_*(\max(m_0,w'),(j+x)/19)
 +w'\sum_d a_{i,w',d}b_{I'd}\right\}.
\]
This bounds the contribution with $H_*(z,\cdot)$ for $w'\le z$. Interpolate by convexity separately on each side of $m_0$. For the factorial use
$(cJ/2)^k/k!\le\exp[J(ce^q/2-qw')]$ from the exponential series, with $q$ chosen in steps of $.01$ from $-3.50$ to $3.50$. For positive arguments truncate at degree $68$ and add the last term again to cover the tail by the ratio bound; for negative arguments invert the positive truncation. On $20000$ equal cells add the separate cell maxima of the chord and factorial line and take the maximum with $\max_{I'} L_{iI'}-.928$, giving cell cost $B_i^{m_0}$.

Indeed for a remainder column the nonpole cost after subtracting $W$ is at most $.18-2E$: the tangent at $.34$ of the concave function $c(1+1/19)y-W(y)$ on $[0,1]$ is below $.18$ at both endpoints. Since $.18+.127+.035-1.27=-.928$, the floor covers the remainder and both replacements of $z_1$ by $z$ after charging $-E$ separately to all error columns. Assign degrees $0,\ldots,z_1J-1$ to first-order columns and the rest up to $zJ-1$ to remainders, irrespective of permutation. Start with $m_0=0$ and on $z\in[j/4000,(j+1)/4000]$ take $m_0=\min(.40,\lfloor j/40\rfloor/100)$. Deduct the downward-rounded integral $d_i(m_0)$ of the cost difference on $[0,m_0]$, verified nonnegative cell by cell; the rest is unchanged.

\subsection{Concave bounds and summation over the groups}
By monotonicity use the first $tJ$ rows for $R_0$ and independently the last $zJ$ rows for $A_i(s-\lambda)$; these maxima need not coincide. Replacing $\lambda$ by $j/J$ costs at most $1/L$ in the argument. For error rows use the Lipschitz bound before passing to $A_i^+$ and its left-endpoint staircase. Construct concave polygonal functions
\[
 G(t)\ge A(t)+\int_0^t(R_0+C_1-.015),\qquad
 H_i^*(z)\ge U_*(z)-d_i(m_0)+\int_0^z(A_i^++B_i^0).
\]
In the first integral use $12000$ cells, left values for $R_0$ and the larger endpoint of the right-end tangent for $C_1$, also on the first cell. For the second use $20000$ cells. Accumulate to the common $1/4000$ grid, taking the larger correction from either neighboring cell at each knot. Add the largest within-cell spread of fine increment rates divided by $4000$ to bound departure from a chord, take the upper concave hull by removing vertices with increasing successive slopes, and round slopes upward. The grids are nested, so this bounds the functions between knots too.

To include missing prefix rows, first pay $.029 b_*$ and choose the largest $tJ$ values of $R_0(j/J)-.029\,\mathbf{1}_{\{j<b_*J\}}$. As $R_0(h_0^*)-.029>R_0(T)$ for both choices, the maximizing selection misses at most a proportion $\min(z,(T-t)_+)$ of the $J$ positions in prefix rows. In fact no omitted prefix position can be replaced by a selected one at or beyond $TJ$. Write
$E_j=(j-10^{-8})/[19(19\cdot .68+10^{-10})]$. At every group knot let $s_i^-$ be its predecessor or zero at the left endpoint. The slope checks give
\[
 G'_-(T)-(H_i^*)'_+((s_i^--T)_+)+E_{\min}>.029 .
\]
For $E_{\min}=E_{312},E_{385}$ respectively, paired with the two successive prefix lengths, the lower bounds for the first weight are $.09124468478221,.03822009152437$ and for the second $.08338427330221,.02992795736437$.
Since $\varphi_i(s)>0$ implies $s\ge s_i^-$, concavity shows that when $t<T$ increasing $t$ to $\min(T,s)$ at the expense of $z$ absorbs the omission cost. Thus before deducting the net saving the group bound is $\sum_i\varphi_i(s)V_i(s)$ with
\[
 V_i(s)=\max_{t+z=s,\ t,z\ge0}(G(t)+H_i^*(z)-Ez).
\]
Only after combining the rows, degrees and both energies at the same $t$ do we maximize separately at the knots. The slopes of $V_i$ are the decreasing merge of the two slope lists, subtracting $E$ from the second, since each list contributes a prefix. Compute
\[
 \mathcal B(E)=\int_0^1 2\beta_s\sum_i\varphi_i(s)V_i(s)\,ds
\]
on the common refinement by integrating affine products exactly: multiply the length by $(2ac+ad+bc+2bd)/6$ for respective endpoint pairs $(a,b),(c,d)$. The nonnegative weights make this nonincreasing and convex in $E$ as an integral of maxima of affine functions. The tabulated upper bound is for $(\mathcal B(E)-.02939918422252)/A_2$. At $E_j$, $312\le j\le436$, reducing the argument to the preceding $10^{-14}$ grid value supplies an upper bound at the original knot. Use chords between the original knots for each weight separately and the last value thereafter. Do not interpolate the minimum over weights or the discontinuous prefix deduction.

\subsection{Error allowance and the resulting partition}
The total discrepancy in block weights is $<10/L$ by the triangle counts. Unmatched mass is $<1.3\cdot10^{-9}$; the coordinate checks, $|\log m_r|<2$, $\mathcal H<6$ on the arguments used and $|X_1|,|X_2|<11$ bound the absolute normalized column cost by $100$, so the combined discrepancy is $<3\cdot10^{-7}$. For matched coordinates the $Q,R,Z$ thresholds already include the errors. The remaining slopes for $V_1,\mathcal U,W$ are bounded by $9,9,2$, respectively, giving error $<10^{-7}$ with the indicated normalizations. The two quadratic Vandermonde smoothing errors together cost at most $10^{-8}$ since $(tJ)^2+(z_1J)^2\le(Js)^2$ and $\sum_v(Js)^2\le JN_0$.

All other errors fit within $10^{12}(1+\lg L)/L$. Indeed there are at most $288$ layers with mean normalized degree errors $\le50/L$ each and leading coefficient loss $\le\log2$ each. For at most $342$ ordered pole pairs the integrands on a square of side two are piecewise linear with slopes of modulus at most one in each coordinate and log factors of modulus $<3$; counting boundary cells and bounding interior variation costs $<10^5/L$. In the staircases the count error per fine cell is at most two, the $12000$ and $20000$ rates have modulus below $20$, giving $<10^7/J$ per group including row shifts ($|A_i^+|<4$, degree costs of modulus $<10$). Each of the $21$ hats has variation at most two; the polygonal slopes have modulus at most ten after shifting and initial values below $100$ in modulus by the small-group linear bounds and the increment construction. Hence total variation along monotone $S$ is below $10^4$. Factorials, the density denominator and cutoff errors are covered by the same allowance. Permutations, column choices, row assignments and Vandermonde expansions have at most $(N_0!)^6 9^{N_0}$ terms, by bounding each ordering by $N_0!$ and each three-way assignment by $3^{N_0}$. Root rounding, linear energy remainders, circle lengths and extra poles together cost below $2000+2\log J$ per row. Thus $10^{-5}$ suffices for all the errors.

\begin{proposition}\label{prop:P}
Of the $347515$ pairs of $\mathcal U_0$, at most the disjoint union of a both-odd set of size $2584$, an odd-difference set of size $171$ and a middle set of size $85003$ can remain.
\end{proposition}
\begin{proof}
By the two embeddings and the norm lower bound a solution in the tested range requires
\[
 0\le\mathcal R(a)-D_V-D_x+V_1+V_3+\mathbb E W+T_\theta
 +(\mathcal L_{QR}+\mathcal U)/D+(\mathcal B(E)-P_{\rm net})/A_2+10^{-5}.
\]
All quantities on the right use the indicated outward bounds. The column calculation bounds the sum
\[
 V_1+V_3+\mathbb E W_{\rm second}+T_\theta+
 (\mathcal L_{QR}+\mathcal U_{\rm upper})/19+
 (.02939918422252+.00053801467515)/A_2+10^{-5},
\]
using the second weight and the joint upper enclosure. The two offsets cancel against the row bound and the prefix deduction respectively; the $10^{-5}$ allowance is included only once. Switching to the first weight adds the upward-rounded moment difference. With $P=10^{14}$ the column ceilings in increasing $\mu$ order are
\[
 15124045290032,\quad14387520142786,\quad13763701694717,\quad
 13112284882347,\quad13023081326010;
\]
the switching adjustment $\lceil P(.012-.032\mathbb E y_m^4)\rceil$ is $768084889084$ in each case.
The calculations use rational bounds with logarithms enclosed by $160$-bit real intervals, rounding lower endpoints down to $10^{-28}$ and using negative lower bounds at reciprocals for upper bounds. Primality and factorization require proofs.

The first two sets are specified by the two auxiliary lists of pairs in the certificate. We check absence of duplicates, disjointness, containment in $\mathcal U_0$ and the indicated parities. Their selection makes no assertion about solutions. In the complement attempt exclusion only if
\[
 313\le a\le2520,\qquad 287\le g\le738,\qquad
 (a<580\ \text{or}\ 625g>183a),\qquad (g\ge312\ \text{or}\ a<1063).
\]
For $a<1872$ take $E=(\min(g,443)-10^{-8})/[19(19\mu+10^{-10})]$. Retain only choices with $E\ge E_{312}$, using the second prefix if $E\ge E_{385}$. Take the least complete bound over $\mu$ and the two weights, rounding costs up and deductions down to the $1/P$ grid. For $a\ge1872$, $625g>183a$ implies $g\ge549$. Use $\mu=.68987$, $E=(549-10^{-8})/[19(19\mu+10^{-10})]$ and a separate evaluation for the second weight, not extrapolation. Even with $\mathcal R(2520)$ and omitting $D_V,D_x$ and the positive prefix deduction including its offset, the bound is $-2167686117302/P$.

The strictly negative counts are
\[
\begin{array}{c|rrrrrr|r}
 10^5\mu&62500&64600&64600&66500&68600&68987&\text{separate}\\
 1000b_2&184&184&200&200&200&200&200\\ \hline
 \#&652&1703&7096&10641&29615&178111&31939
\end{array}
\]
The largest bound among them is $-492803241/P$ at $(561,214)$. Thus $259757$ pairs are impossible independently of the sign and multiplier. Taking the complement of these and the two reserved sets in $\mathcal U_0$ gives the stated $85003$ middle pairs, with disjoint union checked pair by pair.
\end{proof}
\section{Three slope bounds and a determinant on nineteen nodes}\label{sec:Q1}
\begingroup
\newcommand{\qpos}[1]{\left(#1\right)_+}
\newcommand{\qav}{\mathop{\rm Av}}
\newcommand{\qE}{\mathbb E}
\newcommand{\qlg}{\mathop{\rm lg}}
\newcommand{\qvp}{\nu_p}
\newcommand{\qH}{\mathcal H}
\newcommand{\qD}{\mathcal D}
In the middle set of Section~\ref{sec:P} write $x=x_0^{\gcd(a_0,b_0)}$,
$(a,b)=(a_0,b_0)/\gcd(a_0,b_0)$, so that
\[
 F_n=x^a+s x^b,\quad s=\pm1,\qquad
 n\equiv r\pmod{D_0},\quad D_0=2106720\prod_{p\le397,\ p\ {\rm prime}}p,\quad r=0,\pm3.
\]
Take all three residues and both signs independently. We have $39\le a\le1400$,
$b\ge7$, $n\ge D_0-3>2^{555}$. Write $\phi=(1+\sqrt5)/2$,
$\alpha=\log\phi,\ \kappa=\log\sqrt5,\ \ell=\log x$, and $\qlg=\log_2$.
Induction gives $\phi^{n-2}\le F_n\le\phi^{n-1}$, whence
$a\ell\ge .48(n-2)-1$ and $\ell>2^{540}$. The computations below require
neither a bound from above on $n$ nor any restriction on perfect powers in $x$.

\subsection{The cyclic inequality with nonunit coordinates}
We use the general proof term of Section~\ref{sec:3} for both shapes.
The auxiliary file \nolinkurl{anc/R2Spectral.lean} instantiates only
the hexagonal specialization in \nolinkurl{R2Check.verified}; the square
case below uses the general term directly. In the external
\nolinkurl{OpenAI/math} checkout at the commit of Section~\ref{sec:3}, relative to
\nolinkurl{lean/OAI/NumberTheory/Beal/}, the declarations in
\nolinkurl{Cyclic/Bridge.lean}, \nolinkurl{SpectralBound/Inequality.lean}
and \nolinkurl{Cyclic/LocalEstimate.lean} are composed as
\[
 \texttt{Cyclic.global\_of\_spectral @Spectral.inequality Cyclic.localBridge}
\]
of type \texttt{Cyclic.Global Cyclic.Shape.Local} in the namespace \nolinkurl{OAI.NumberTheory.Beal}. The definitions are those of
\nolinkurl{Jets.lean} and \nolinkurl{Cyclic/Global.lean},
\nolinkurl{Cyclic/Cover.lean}, \nolinkurl{Cyclic/Local.lean}.
For the hexagonal and square shapes take respectively $d=3,2$ and a root
$w$ of $w^2+[d=3]w+1=0$. Here and below brackets denote indicators.
A finite frame $\mathcal R\subset\overline\Q\setminus\{0,\pm1\}$ must contain
$\tau Z$ if $\tau w=w$, and $(\tau Z)^{-1}$ otherwise, for every member $Z$
and every field endomorphism $\tau$ of $\overline\Q$. We impose both inclusions.
Use a nonempty finite list of pairs $(P,R)$ of nonzero algebraic numbers with $Z=P/R\in\mathcal R$;
the list, unlike the frame, counts repetitions. Fix $Q>1,A_0$ and finitely
supported real functions $g_p,C_p$ of primes, allowing negative $g_p$. Require
\[
 \log(|P|^{2/d}+|R|^{2/d})\le A_0,\qquad
 9+\sum_p C_p\log p\le A_0
\]
at every complex embedding. At each $p$ and each embedding into
$\overline{\Q}_p$, put $v(p)=1$, $\operatorname{pad}=2\min(vP,vR)/d\le C_p$.
Choose scores for all indices at this embedding such that
$\qav(\text{score}+\operatorname{pad})\ge g_p$.
Then the input gives
\[
 \sum_p g_p\log p\le A_0+\log\sqrt{4-[d=3]}
 +\max\{0,\log(d|\mathcal R|/2)+2\log Q+
 2(Q\log Q/(Q-1)-\log(Q-1))-4.83\}.
\]
For $Q=1.8^2,1.511^2$ the terms following $\log(d|\mathcal R|/2)$
sum to less than $3$ (use $\log Q<1.18,.83$, respectively, and $Q-1>1$);
thus the excess over $A_0$ is less than $12$ for $|\mathcal R|\le144$.

A jet $\qD:\overline{\Q}_p\to\C_p$ has additive and Leibniz errors of order
at least $\min(vu,vz)$ and $vu+vz$ on $u,z$. All bounds on jets are uniform.
Applying multiplication to $0^2,1^2$ gives $\qD0=0,\ v\qD1\ge0$.
Addition gives integral jets on integers and
$v(\qD(-z)+\qD z)\ge vz$. Induction by multiplication gives
$v(\qD(z^k)-kz^{k-1}\qD z)\ge k vz$ for $k\ge1$.
Say a nonzero $z$ has loss $E\ge0$ if $v\qD z\ge vz-E$.
Products and quotients take the larger loss (multiply a quotient back);
a $k$th root costs an additional $v(k)$. Factoring out the $p$-power thus
gives loss $1$ for rationals, $0$ for rational units. An algebraic unit
need not have integral jets.

For $b_0=[p=d],\,v_d=b_0/(d-1)$, the short flag $\sigma=1$ has $f=v_d$,
the long flag $\sigma=-1$ has $f=[d=2]b_0/2$. The three allowed scores are:
\begin{itemize}
\item Inactive: $\min(-v_d,v_d-b_0-E+|vZ|/d)$ for loss $E$ of $Z$.
\item For $v(Z-\sigma)\ge m,\ v\qD(Z-\sigma)\ge m-1$,
$m>b_0+v_d$, set $L'=m-b_0+v_d-2f$. The light score is
$2f+\min(0,L'-1)$.
\item Under the same hypotheses, for $0\le z\le c\le L'$, $z\le L'-1$,
the active score is
\[
 2f+2(\sqrt Q\,\kappa_\sigma\sqrt{z(2c-z)}-c)/(Q-1).
\]
The ordered weights $(\kappa_+,\kappa_-)$ are
$((3/4)^{1/8},12^{-1/8})$ for $d=3$ and $(1,2^{-1/4})$ for $d=2$.
\end{itemize}
A smaller score is admissible. Write $\chi=[p\in\{2,3,5\}]$ and call the
other primes good.

\subsection{Two hexagonal bounds}
Put $K_h=1.8((3/4)^{1/8}+12^{-1/8})$. Define $h(\pm1)=-1/2$,
$h(j)=0$ for other $j\le0$, and
$h(j)=\qpos{K_h\sqrt{j^2/4-1}-j}/2.24$ for $j\ge2$.
\begin{lemma}\label{q1:hex}
Both of the following left sides are less than $81$:
\[
 \left(h(a)-\frac{5b+a}6\right)\ell,\qquad
 \left(\frac{h(a)+h(a-2b)+\min(a,2b)}2-
       \frac{5\max(a,2b)+2a}{12}\right)\ell .
\]
\end{lemma}
\begin{proof}
Write $\epsilon=(-1)^n$, $W^2=x^a$, $r_0=\eta/\sqrt5$, $\eta^2=-\epsilon$.
Take both $r_0$ and both roots $T^2=F_n+2r_0$. In the first construction
take $U=T$; in the second take both $U_\pm=T\pm\sqrt{2r_0}$.
Set $P=U+W,\ R=U-W,\ D_U=PR$, and use coordinates
$(\pm\sqrt P,\sqrt R)$, quotients $Z$ and $z=Z^2=P/R$.
Here $U_+U_-=F_n$ and $D_{U_+}D_{U_-}=x^{2b}-8r_0x^a$;
in the first construction $D_T=sx^b+2r_0$. Multiplication over $r_0$
gives respectively $x^{4b}+64\epsilon x^{2a}/5$ and $x^{2b}+4\epsilon/5$,
both nonzero by reduction after multiplication by $5$. As $U,W\ne0$,
$Z\notin\{0,\pm1\}$. Changing the sign of $W$ gives inversion up to sign;
all conjugates and inverses fit in a frame of size at most $32$.
For $d=3,Q=1.8^2$ take $A_0=12+a\ell/6$: indeed $|U|\le4x^{a/2}$.
Writing $k=vx$, we have $\operatorname{pad}=\min(vP,vR)/3
\le ak/6+[p=2]/3=C_p$ by subtraction, as required.

Let $\lambda=\min(vU,vW)$, $u=vP-\lambda,\ t=vR-\lambda$,
$E=u+t=vD_U-2\lambda$. If $H'\ge0$ and $v\qD U,v\qD W\ge\lambda-H'$ then $Z$
has loss $H'+\max(u,t)+[p=2]$ and $|vZ|=|u-t|/2$.
The inactive score is therefore at least
$-[p=3]/2-H'-[p=2]-5E/6$, since $\max(u,t)-|u-t|/6\le5E/6$.

To control cancellation set $\gamma^2=\phi^n,\ \theta^2=\sqrt5$.
Binet's identity gives $\theta T=\pm(\gamma+\eta/\gamma)$,
$\theta\sqrt{2r_0}=\pm\sqrt{2\eta}$. The polynomial of $\phi$ gives
$v\qD\phi\ge-v(2\phi-1)=-[p=5]/2$. Thus away from $2,5$ all $U$
are integral with integral jets, and $W$ has loss at most $1$, zero if $k=0$.
If $k>0$ then $vF_n=bk$; the two branches have orders $0,bk$ by their
unit difference and product, and the second also has loss at most $1$ by
division. In the first construction $vT=0$ there.

At $2,5$ the two $\theta U_\pm$ have jets of order at least $-2$
by the root rules; the smaller order is at most $3/2$ by subtraction.
The product $\sqrt5 F_n$ has loss at most $1$, so both have loss at most
$3.5$, and $\theta$ has loss at most $3$. For $U=T$, $v_5(T)=-1/4$;
at $2$ only $F_n=2m'$ with $m'$ odd can cause extra cancellation.
Then $(\sqrt5m'+\eta)(\sqrt5m'-\eta)=5m'^2+\epsilon$ has order at most $2$
by reduction modulo $8$, so $v_2(T)\le3/2$. Consequently $H'=4$ suffices
at all bad primes. For $k>0$ label the branches by increasing order of $U$
with $j=a,a-2b$, or simply $a$ in the first construction. We have
\[
 |vW-vU-jk/2|\le2\chi .
\]
Indeed all $U$ have order at least $-\chi/4$ by the formulas, the smaller
order at $2,5$ lies between $-1/4$ and $3/2$, and the sum is $bk$ for the
pair. For $k=0$ set $j=0$; we need only $\lambda\ge-\chi/4$.

We claim a mean score over the two signs of $Z$ of at least
$kh(j)-12\chi-5E/6$. For good $p$ with $k=0$ use $H'=0$.
For good $p$, $k>0$, $j=0$, divide $U,W$ by $x^b$;
$U/x^b=(x^{a-b}+s)/U_{\rm other}$ and $W/x^b=\pm1$ are units with
integral jets, leaving $E$ unchanged. For $j<0$, $E=0$ and
$z+1=2U/R$ has order $|j|k/2$ and loss at most $1$.
Hence $v\qD z\ge\min(0,|j|k/2-1)$ and taking the square root costs
nothing. These inactive bounds suffice, including $j=-1$.

For good $p$ and $j,k>0$, $E=0$, and $z-1=2W/R$ has order $m=jk/2$
and loss at most $1$. The signs meet opposite flags at depth $m$ since
$2$ is a unit. With $H_0=Z-\sigma$, differentiating
$H_0^2+2\sigma H_0=z-1$ gives $2Z\qD H_0$ with error of order at least $m$.
Thus the required jet bound holds. For $j\ge2$ take $c=m,z_{\rm par}=m-k$
or the light bound zero, whichever gives the better mean; for $j=1$ take
the light bound.

At bad primes write $\tau=jk/2$. If $\tau\le10$, the inactive estimate
suffices since $kh(j)\le .472\max(0,\tau)$ (raise the radical bounds
to the eighth power, or use $(3/4)^{1/8}<.9647,\ 12^{-1/8}<.7331$).
Otherwise $d_0=vW-vU\ge\tau-2$, and $z-1$ has order $d_0+[p=2]$
and loss at most $4$. Of $Z\pm1$ the lower order is $[p=2]$ by difference
and product, so the greater is $d_0$. The same differentiation has error
of order at least $d_0$, giving $v\qD H_0\ge d_0-4$ even at $2$.
Take $m=d_0-3,\ c=m-1.5[p=3],\ z_{\rm par}=c-1$.
Then $c\ge\tau-6.5>3.5$ and $\sqrt{c^2-1}\ge c-1/c$;
the loss against $(K_h-2)\tau/2.24$ is at most
$.472\cdot6.5+K_h/(2.24\cdot3.5)<4$, proving the claim.

Combining $\operatorname{pad}\ge\lambda/3$ with $-5E/6$ gives
$2\lambda-5vD_U/6$. The mean of $2\lambda$ is at least $-4\chi$ for
the first construction, $k\min(a,2b)/2-4\chi$ for the pair. Use these
lower bounds plus the mean of $kh(j)-12\chi-5vD_U/6$ for $g_p$.
The mean $vD_U$ is the order of the rational product above divided by
$2$ or $4$ respectively, independent of embedding and finitely supported.
Its prime sum is at most $b\ell+\log17$ or $\max(a/2,b)\ell+\log17$
by the absolute size of the numerator. Substitution in the cyclic
inequality gives the assertions since $24+16\log30+(5/6)\log17<81$.
\end{proof}

\subsection{Interchanging the flags}
For $t=1.511,\ \kappa_-=2^{-1/4}$ put $H_s(j)=0$ for $j\le0$,
$H_s(1)=-1/3$, and for $j\ge2$ put
\[
 H_s(j)=\frac{2}{3(t^2-1)}
 \qpos{t(\sqrt{j^2-1}+\kappa_-\sqrt{j^2-4})-2j}.
\]
\begin{lemma}\label{q1:square}
Suppose $1/4\le b/a\le .41$. With $L'=a-3b,\ r'=\min(a,3b)$ and
$V'=[L'<0]\qpos{1+L'/3}$ one has
\[
 \left(\frac{2H_s(a)+H_s(L')-V'}3+\frac{r'-2|L'|}9-\frac a3\right)\ell<160 .
\]
\end{lemma}
\begin{proof}
Since $3\mid n$, put $m=n/3,\ Y=F_m,\ V=\phi^m+(-1/\phi)^m$,
$\epsilon=(-1)^m$. Expansion gives $V^2=5Y^2+4\epsilon$ and
$5Y^3+3\epsilon Y=F_n$. The roots $y_i$ of the latter cubic are
$Y,(-Y\pm\sqrt{-15}\,V/5)/2$. For each root put
\[
 C=-5y_i^3,\quad D_i=C+x^a=3\epsilon y_i-sx^b,\qquad
 J'=27\epsilon x^{a-r'}-5s x^{3b-r'}.
\]
Substitution in the cubic gives $\prod D_i=x^{r'}J'/5$;
$0<|J'|\le32x^{|L'|}$ since neither $27/5$ nor $5/27$ is integral.
As $2Y^3\le F_n\le2x^a$, $V\le3Y$, we have $|y_i|\le2x^{a/3}$ and
$|D_i|\le7x^{.41a}<x^a/3$. Thus $D_i/C\notin\{0,\pm1\}$.

Fix $\iota^2=-1,\ \omega^2+\omega+1=0$. Choose one $V_0^3=C$ for each $i$,
all three $U^3=D_i$ and both roots in each of
\[
 T^2=-\omega^2(U-\omega V_0),\qquad S^2=U-\omega^2V_0 .
\]
Use coordinates $(-(T-\iota S)^2,(T+\iota S)^2)$ and quotient $-Z$.
Indeed $T^2-S^2=\omega(U-V_0)$ and $T^2+S^2=(1-\omega^2)(U+V_0)$
show the exclusions. Changing $V_0$ allows the same scaling of $U$,
and the common factor cancels upon taking square roots up to signs.
Changing $\iota$ inverts and changing $\omega$ adds at most another list.
There are $36$ indices and at most $144$ frame elements. Take $d=2,Q=t^2$.
Both $|U|,|V_0|\le2x^{a/3}$, so the sum of the coordinate moduli is at most
$32x^{a/3}$ and $A_0=12+a\ell/3$ suffices. Set
\[
 k=vx,\quad w=[p=2],\quad h=[p=3]/2,\quad
 \lambda=\min(ak,vC)/3=\min(vU,vV_0),\qquad m_0=\min(vT,vS).
\]
The difference of the factors $U-\omega^j V_0$, $j=1,2$, has order
$h+vV_0$; if $vV_0>\lambda$ both factors have order $\lambda$.
Hence $\lambda\le2m_0\le\lambda+h$. Recovering $2T,2\iota S$ by addition
and subtraction yields $\lambda\le\operatorname{pad}\le\lambda+h+2w
\le ak/3+h+2w=C_p$, with $9+\sum C_p\log p\le A_0$.

Here is the jet bound in the quadratic field. At $3,5$ the element
$\delta=\sqrt{-15}$ has loss at most $1$; the two summands of $A+B\delta$
for rational $A,B$ have distinct orders if both are nonzero. Elsewhere
$\tau=(1+\delta)/2$ and its conjugate have integral jets by
$\tau^2-\tau+4=0$ with unit derivative. Write a nonzero element
as $p^j z$ with $z=A+B\tau$, $A,B$ rational $p$-integral, one a unit.
Then $z$ and its conjugate have integral jets and at least one is a unit,
by subtraction if $B$ is a unit. If $z$ is not a unit use
$p^j z=(p^j z\bar z)/\bar z$, a rational divided by a unit.
Thus at $p\notin\{3,5\}$ orders are integral, losses at most $1$, and units have
integral jets even after restoration of the scale.
Consequently $U,V_0$ have loss at most $1+[p=3]$; $\omega,\iota$ have
loss at most $1$ by their root equations, zero at good primes.
The three factors $U-\omega^j V_0$, $j=0,1,2$, have product $x^a$;
at most one has order above $\lambda+h$ by differences (if $vV_0>\lambda$
all have order $\lambda$). The other two have loss at most $2+h$,
and division gives the same bound for the third. Thus $T,S$ have loss
at most $3.5$.

If $v\qD T,v\qD S\ge m_0-E$ with $E\ge w$, write
$v(T\mp\iota S)=m_0+u_{\mp}$. Since $\min u_\pm\le w$,
$|vZ|/2=|u_--u_+|$, and $Z$ has loss at most $E+\max u_\pm$,
the inactive bound gives $-E-w$ or better, in particular $-5$ at bad primes.
At good primes with $k=0$ the monic cubic after division by $5$
forces $vy_i\ge0$, so all three factors are units. If $vC>0$ it is
at least $3$, giving integral jets for $V_0$; if $vD_i>0$ then
$v\qD U\ge vD_i/3-1\ge-2vD_i/3$. In the unit cases the jets are integral.
Taking unit square roots therefore gives score at least $-2vD_i/3$,
on average $-2vJ'/9$.

For good $p$ and $k>0$ any positive-order root has order $bk$
by $y(5y^2+3\epsilon)=F_n$; the product $F_n/5$ gives exactly one.
Thus $vC=0,0,3bk$, with mean $\lambda=kr'/9$; assign labels $j=a,a,L'$.
We have $L'\ne0$ by coprimality and $a\ge39$, and $vJ'=0$.
If $j>0$ put $M=ak-vC=jk$. One factor has order $\lambda+M$,
the others $\lambda$, and the high factor cycles with $U$.
Each has loss at most $1$ using division for the high one. If the high
factor supplies $T^2$ or $S^2$, then
$Z-1=-4\iota TS/(T+\iota S)^2$ has depth $M/2$. If it is $U-V_0$,
then $v(T^2+S^2)=\lambda$, so both $T\pm\iota S$ have order $m_0$ and
$Z+1=2\omega(U-V_0)/(T+\iota S)^2$ has depth $M$.
The contacts have loss at most $1$. For $-Z$ the half-depth is at the
long flag. For $j\ge2$ take $c$ equal to the depth and $z=c-k$,
or take light scores throughout. The better mean, with multiplicities
$2:1$, is $kH_s(j)$. For $j=1$ the light scores give at least $-k/3$.

For $L'<0$ on the third branch $v(V_0/U)=|L'|k/3$, with loss at most $1$.
Now $(T/S)^2=-\omega^2(1-\omega V_0/U)/(1-\omega^2V_0/U)$ is a unit,
so $v\qD(T/S)\ge-\qpos{1-|L'|k/3}$. Rewriting the quotient using
$T/S$ and $1$ in the inactive estimate costs at most $kV'$.

For bad primes with $k=0$, $vC\ge-1/2$ by the displayed roots at $3,5$
and the monic cubic at $2$. With $k>0$, at $2$ the same monic argument and
product as for good primes still give $0,0,3bk$. At $3$ the cubic modulo
$3$ forces $3\mid Y$, so $vY=bk-1$, and $V$ is a unit; at $5$ we get
$vY=bk$ and $V$ a unit. Thus the orders of $C$ are respectively
$(3bk-3,3/2,3/2)$ and $(3bk+1,-1/2,-1/2)$. Label by the corresponding
good-prime values. Each $\lambda$ differs by at most $1$ from its nominal
value and $M=ak-vC$ differs from $t_0=jk$ by at most $3$.
If $t_0<44$, then $kH_s(j)\le .407\max(0,t_0)$
(use $2^{-1/4}<.841$); the loss using $-5$ is less than $23$.
Otherwise $M>3h$. Pairwise differences and the product give orders
$\lambda+h,\lambda+h,\lambda+M-2h$. When $T^2$ or $S^2$ is high the
denominator has order $\lambda+h$ and $Z-1$ has depth $2w+(M-3h)/2$.
When $U-V_0$ is high, $v(U+V_0)=\lambda+w$; the product $T^2+S^2$
has order $\lambda+h+w$, each factor order at least $(\lambda+h)/2$.
Thus the denominator has order at most $\lambda+h+2w$ and $Z+1$ has
depth at least $M-3h-w$. In both cases cancellation before squaring
costs at most $w$, hence the denominator has loss at most $4.5$ and
the contact at most $5$. With $A'=t_0/2$ or $t_0$ as appropriate,
depth is at least $A'-5.5$ and jet order at least $A'-10.5$.
Use $m_{\rm flag}=A'-10,\ c=A'-12,\ z=c-1$. Since $c\ge10$,
the loss against $2(t\kappa_\sigma-1)A'/(t^2-1)$ is at most
$2(12(t-1)+t/10)/(t^2-1)<11$ by $\sqrt{c^2-1}\ge c-1/c$.
Averaging in the ratio $2:1$ suffices also for these primes.

We may therefore take
$g_p=k((2H_s(a)+H_s(L')-V')/3+r'/9)-2vJ'/9-32\chi$,
independent of the embedding. The asserted inequality follows from the
cyclic bound and $24+32\log30+(2/9)\log32<160$.
\end{proof}

\subsection{The partition and congruence tests}
Rows in the two interval tables give $a$ and successive closed intervals
for $b$; expand them with the coprimality test, checking strict order,
disjointness and inclusion of the trial set in the middle set.
For each applicable slope $S$ (coefficient of $\ell$ in
Lemmas~\ref{q1:hex} and~\ref{q1:square}) replace every positive radical
$(n'/m')^{1/k}$ by $q/2^{112}$, verifying
$m'q^k\le n'2^{112k}<m'(q+1)^k$. All radical coefficients are
nonnegative; keep the exceptional negative values exactly.
For every resulting $S_->0$ use $n\le2+\lceil(1+aC/S_-)25/12\rceil$
with $C=81$ or $160$. The least such bound, breaking ties by the labels
\texttt{pair}, \texttt{swap}, \texttt{zero} in lexical order, never exceeds
$197902055<D_0-3$. The two hexagonal bounds in order and the square bound
account for $391,12121,10642$ pairs. Of the $23154$ exclusions, $16068$
have odd and $7086$ even difference. The trial set has $2457$ pairs,
$100$ already excluded. We treat all $7371$ trial residues, of which
$7071$ are needed. Outside these two tests the middle set has
$41026$ odd and $18466$ even differences.

For each trial triple we need $a\nmid n-2$. Put $d=(a,D_0)$; unless
$d\mid r-2$ this is immediate. For the $1050$ remaining triples ($963$
needed), verify that $q=a/d>397$ is prime, $(q,D_0)=1$.
For even $k\le1200$ dividing $D_0$ with $(k,q)=1$ use only proven primes
$p=kq+1$ for which the Fibonacci matrix $B=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$
satisfies $B^{kq}=1$ modulo $p$. If $a\mid n-2$, take $t\equiv r\bmod k$,
$t\equiv2\bmod q$ in $[0,kq)$; then $f=(B^t)_{12}=F_n\bmod p$.
Keep both signs if $f=0$; otherwise $z=x^q$ satisfies
\[
 z^k=1,\qquad [s(f-z^d)]^q=z^b .
\]
Indeed $x\not\equiv0$ and $s(f-z^d)=x^b$. Try bases $2,\ldots,p-1$
until the first $k$ powers starting with exponent zero of their $q$th
power are distinct; check that each is a root. These exhaust the roots
by degree. Each sign is rejected in some field, the largest $k$ used
being $472$.

For the $28$ pairs assigned the integral projection below, $20$ have
$a\mid D_0$. For the other eight verify the same conditions on $q$.
For each sign and residue start with all $j=1,\ldots,q-1$ and repeat
with $k\le1800$ and $t\equiv r+j\bmod q$ in place of $2$.
Intersect the surviving $j$ over successive fields. All intersections
are empty, so $q\mid n-r$; together with $d\mid n-r$ this gives
$a\mid n-r$. This includes $(818,473),(1227,854)$ with $q=409$.
The refined projection additionally checks $5\mid a$.
No test uses minimality of a matrix period or treats survival as existence.

\subsection{The common integer determinant}
Restrict now to trial pairs. Check $313\le a\le1400,\ 287\le g=a-b\le415$,
$a<580$ or $625g>183a$, and $g\ge312$ or $a\le1062$.
For $(1365,953),(1386,971),(1400,989)$ take only step $d_0=0$
and the third principal weight; all other trials have $a\le1386,g\le411$.
Fix a step $0\le d_0\le850$ from the table for the given triple. Put
\[
 K=.804718956218,\quad A=.481211825060,\quad
 u_0=500/343,\quad 1/\mu=u_0+38K d_0/10^5,\quad \mu_0=1/u_0 .
\]
Here $K,A$ exceed $\kappa,\alpha$ by less than $10^{-12}$, by squaring
rational bounds for $\sqrt5$ and using
$\log z=2\sum_{j=1,3,\ldots,91} t^j/j$ up to error $3\cdot3^{-93}$
for $1\le z\le2$, $t=(z-1)/(z+1)$, by the geometric tail.
Strip powers of two first. The same bounds with an outward allowance
$10^{-34}$ on each side apply below for binary exponents of modulus $<40$.

As in the proof of Lemma~\ref{lem:P-pre}, $.47n<a\ell<n$ and
$\Theta:=n\alpha-\kappa-a\ell$, with $|\Theta|\le4e^{-g\ell}$.
Its large-prime argument uses only these size and divisibility hypotheses,
so choose $p\mid x$, $p>1400$, with $p>10^4n$ or $v_p(x)>10^{23}\qlg n$.
Retain the construction of Lemma~\ref{lem:Pdet} with this prime and
$w=x$ there. In detail, put $I=\{-9,\ldots,9\}$, $P_0$ the largest
$p$-power at most $10^{-16}\ell$ including $1$, and $L$ the least
multiple of $10^5P_0$ not below $19\mu\ell$. Then $.58<\mu<.72$,
$0\le L-19\mu\ell<10^{-11}\ell$, $10\ell<L<20\ell$,
$|\ell/L-1/(19\mu)|<10^{-13}$, and $J=19L$.
Use the same $10^5p_j$ for $|j|=0,\ldots,9$:
\[
 (131520,131513,131511,127478,120365,109730,97364,81950,60873,23456).
\]
Take $\sigma_{-9}=0$ and on successive pairs $(-8,-7),\dots,(8,9)$
take $\sigma_j=(17,28,34,37,37,36,32,23,10)/100$ in order.
Write $H_j=p_jL,\ h_j=\sigma_jL,\ r_j=H_j-h_j$; $2h_j<H_j$.
Put $H=\sum p_j^2,\ \rho_j=p_j^2/H,\ T_0=\sum p_j^3/3,\ A_2=H/19$,
$N=(HL^2+19L)/2$ since $\sum p_j=19$.
For the offsets use odd extension from $i=0,\ldots,9$:
\[
 10^5\eta_i=(0,550,1530,2930,4100,4970,5990,7090,9040,12700),\qquad
 \eta'_i=\eta_i+i d_0/10^5 .
\]
For column block $i$ write $i'=i+9$ and
\[
 K_i=\operatorname{nint}(-i\ell/(2\kappa)+\eta'_i L),\quad
 T_i=\operatorname{nint}((i'\ell+\kappa K_i)/\alpha).
\]
As before, take successive abscissae $d_{it}$ by batches of
$B_0=\lceil10^{-11}L\rceil$ starting at zero to the right, then left,
alternately extending the interval until $r_i$ lines have been taken.
On line $0\le t<r_i$ in direction $\varepsilon=\pm1$ take
$H_i-t+(h_i-t)_+$ consecutive integers $w$ with center nearest to
$-\varepsilon H_i f_{i,\varepsilon}(t/H_i)$ among centers of this parity.
Ties may be broken either way. The functions $f$ are specified below.
On writing $d=d_{it}$, set
\[
 m=-3d-2w-T_i,\quad k=2d+w+K_i,\quad U=m+nk,\quad V=ak-i',
 \quad \beta(X)=\phi^m(\sqrt5)^k X^{i'} .
\]
The matrix $M(X)$ has entries $\binom Uu\binom Vv\beta(X)^l$
for $l\in I,\ u,v\ge0,\ u+v<H_l$. Each column block has
$H_i(H_i+1)/2$ points by summing its line lengths, giving order $N$.

\begin{lemma}\label{q1:det}
$\det M(x)\ne0$ and all Laurent degrees of $\det M(X)$ are at least
$-J_*+\Delta_0$, where
$J_*=\sum_j j^2 H_j(H_j+1)/2$ and $\Delta_0=\sum_j h_j(h_j+1)/4$.
\end{lemma}
\begin{proof}
We check the parameter changes in the proof of Lemma~\ref{lem:Pdet}.
As $|\eta'_i|\le .2035$ and $|f|<1$, we have
$|K_i|<10\ell,\ |T_i|<100\ell,\ |d|,|w|<10L$. Here one can use
$19\mu\le19\mu_0<14$ for $K_i$.
The shear $Y=V/a,\ Z=U-(n-2)Y=d+\delta_i$ has
$\delta_i=-T_i+2K_i+(n-2)i'/a$. It is $p$-integral and adjacent
blocks have disjoint $Z$ since $a\nmid n-2$. The aligned lower rows in
block $j=-l$ are $\prod_{q<t}(Z-\delta_j-d_{jq})\binom Yv/t!$
for $t<r_j,v<H_j-t$; upper rows use the full product divided by $r_j!$
times the partner's corresponding lower polynomial with $t<h_j,v<h_j-t$.
Thus all triangular changes, unit Taylor inversions at $1$ and
$(\sqrt5\phi^{-2})^{i-j}$, and the zero on the upper rows' own block
are unchanged. Indeed after multiplication by $a$ each partner product
factor is a nonzero integer of modulus $<10^4n$ by the preceding bounds.
Also $P_0\mid r_j$, and the number of batches is $<3\cdot10^{11}$.
The variation estimate of that proof therefore gives inverse loss
$<10^{19}\qlg n$ or zero for $p>10^4n$, strictly less than $.01v_p(x)$.
The comparison prices $.1$ at $-9$ and $(j/100,-j/100)$ for pair
$j=0,\ldots,8$ depend only on the pairing, so the same determinant
modulo $p$ proves nonvanishing.

For degree, each assignment of a row in block $j$ to block $i$ contributes
$-ji'=(i-j)^2/2-i^2/2-j^2/2-9j$. Summing the last three terms gives
$-J_*$ by symmetry; every upper row gains at least $1/2$ from the first.
There are $2\Delta_0$ such rows, with $\Delta_0$ integral by pairing.
The row change is over $\Q$, independent of $X$, so the degree bound
holds also before the change.
\end{proof}

Put $K_*=\max_\pi(-\sum lk)$ over row--column bijections.
Then $\mathcal Y(X)=(\sqrt5)^{K_*}X^{J_*-\Delta_0}\det M(X)\in\Z[\phi][X]$
by the original integer binomials and $\phi$ a unit. We normalize
logarithms of absolute norms by $NJ$. The norm of $\mathcal Y(x)$ is
a nonzero integer. The cost $2\ell(J_*-\Delta_0)/(NJ)$ is at most
\[
 (Y-X_0)/\mu+10^{-10},\qquad
 Y=2\sum j^2\rho_j/361,\qquad X_0=\sum \sigma_j^2/(361H).
\]
Indeed the node weights $H_j(H_j+1)/(2N)$ differ in total from $\rho_j$
by at most $38/L$ and $\sum\sigma_j^2/H<1$.
All finite-place estimates are coefficientwise before specializing:
one discards identically zero low degrees first. In particular $p\mid x$
causes no problem. Any improved denominator exponent at $5$ below
replaces $K_*$ for the entire determinant; the bounds away from $5$
are unaffected. Subtracting proven lower bounds for the prime contributions
from the log norm must leave a nonnegative number.

\subsection{Lower bounds away from five}
Here $p^e\Vert a,\ p\ne5$. In $\Z_{(p)}[\phi]$ use order for the filtration
by $p^j$, requiring only superadditivity under multiplication.
A lower bound $CL^3$ on coefficient orders saves $4C\log p/(19H)$
in the norm, up to the errors specified below. We take the largest
available bound at each prime, never adding bounds for the same prime.

First use the row expansion of Section~\ref{sec:P} with $s=(l,u)$,
$M_s=H_l-u$. The Vandermonde quotient there counts pairs of equal
$V$ modulo $p^k$. In the notation $B(Q),\delta(Q)$ of that expansion
use the finer threshold mesh $10^{-7}$ in $[0,2]$; the same proof
applies since it used only $\sum(p_i-t)_+^2\ge H-d_j$.
Bisection checks both endpoints and strictly shortens the integer interval.
Thus one choice is $2C=\sum_{k=1}^e\delta(p^k)+\delta(p^e)/(p-1)$,
with coefficient error $10^6L^2(1+\qlg L)$.
For $p^e\ge19$ the final classes are distinct blocks. Let $b_s$ count
columns of each block assigned to $s$ and let
\[
 M_{ij}'=\sum_{k=1}^e(1+[k=e]/(p-1))[p^k\mid i-j].
\]
The same expansion, retaining the nested counts, gives twice the order
at least $\sum_s b_s^t M'b_s-T_0 L^3/(p-1)$ up to twice that error:
each lower level merges the indicated entries and deeper levels give the
geometric tail. The final level contributes the identity, all others
sums of outer products. For a vector $\lambda$ in the table divided
by $10^8$ put
\[
 Z(t)=\max_{c\ge0,\ \sum c_i=t}(2\lambda\cdot c-c^t M'c),\qquad
 2C=\sum_j\lambda_j p_j^2-\sum_l\int_0^{p_l} Z(t)\,dt-T_0/(p-1).
\]
This follows by taking $c=b_s/L$ and summing. On a proposed support
solve $M'c=\lambda-\nu\mathbf1$ there, with $c$ zero elsewhere and
$\lambda-M'c\le\nu\mathbf1$ off it. The two linear systems for
$\lambda,\mathbf1$ give $c=z-\nu d$, $\nu=(\sum z_i-t)/\sum d_i$;
check $d_i>0$ on the support. Descend from $\max p_i$ to zero, removing
components at the first zero and checking both endpoints of every piece.
Each step either ends or shrinks the support. The constraints are affine
and any feasible perturbation $w$ changes the objective by
$2(\lambda-M'c)\cdot w-w^tM'w\le0$. Hence $Z=\lambda\cdot c+\nu t$
is quadratic on each piece and Simpson integration is exact.
Writing $c=tC'$ in the maximum gives Lipschitz constant $36$ on
$[0,1.4]$ since $|\lambda_i|<2,\ M'_{ij}\le11$. Thus right sums,
the linear term's weight error and the preceding tail together cost
less than $10^7L^2(1+\qlg L)$.

\subsection{Two degrees within a column block}
Each vector of the second table gives $p,m,e$, a level and ten prices
$t_j$ for $|j|=0,\ldots,9$ in units $10^{-7}$, with $0\le t_j\le1$.
Group row indices $l$ by residue modulo $m$ and choose the least $|h|$
in each group, breaking ties downward. For $m=19$ groups are singletons, so $l=h$ and no congruence is needed.
Otherwise verify $\phi^m=(\sqrt5)^m=1\bmod p$ by the Fibonacci recurrence
and $\sqrt5=2\phi-1$. The case $(p,m)=(19,9)$ uses only the root
$\phi=5\bmod19$. Put $A'=\phi^{l-h},\ B'=(\sqrt5\phi^{-n})^{l-h}$.
Both differ from $1$ to order at least $1+v_p((l-h)/m)$ by successive
$p$th powers, with infinite bound for $h=l$.
Translate $U,k$ by fixed integers to nonnegative $U',k'$; then
$V=ak'+C'-j'$ on block $j$, $j'=j+9$. Translation of the horizontal
binomial basis is unit triangular at fixed $v$. Expand each row in
\[
 {\bf1}_{j}\beta^h\binom{U'}I\binom{k'}{J'} .
\]
Indeed the residual exponential is a constant unit times a Laurent
monomial times $(A')^{U'}(B')^{k'}$ on the block.
For any allowable order $c$ of the two differences, the horizontal
coefficient vanishes for $I<u$ and otherwise has order at least $c(I-u)$:
expand $(A')^{U'}$ in powers of $A'-1$ and use that the product of
binomials of degrees $d,u$ has integral binomial coefficients through
$d+u$ by triangular evaluation, vanishing below $u$.
The vertical coefficient is
\[
 [z^v](1+z)^{C'-j'}(B'(1+z)^a-1)^{J'} .
\]
It suffices to truncate both degrees at the largest actual arguments.
Allow $(c,\lambda)=(1,p^{-e})$ or
$(k_0+1/(p-1),p^{k_0-e}/(p-1))$ for $1\le k_0\le e$, within the order bound.
For the coefficient of $z^i$ in the parentheses, order plus $\lambda i$
is at least $c$: at $i=0$ use the congruence, otherwise use
$i\binom ai=a\binom{a-1}{i-1}$. For the second choice set
$w=\min(e,v_p(i))-e+k_0$; $p^w/(p-1)-w\ge1/(p-1)$ by successive
differences $p^w-1$. Hence a term costs at least
$c(I-u)+(cJ'-\lambda v)_+$. Nonzero terms have no repeated
$(j,h,I,J')$ by equality of basis rows, and occupy each physical block
exactly to capacity by support.

For nonnegative level use the greatest available $k_0$ up to that level,
or the first choice if none. Within one group order the distinct slopes
$c_i$ increasingly; write $\lambda_i$ for the associated coefficient,
$w_i=1/c_i-1/c_{i+1}$ with last reciprocal followed by zero.
Write $c(l)$ for the slope of row node $l$. Define
\[
 S_i(x)=\sum_{c(l)\le c_i} c(l)(p_l-x)_+,\quad
 \sum_j(t_j-D_i(x))_+=S_i(x),\qquad
 E_i(x)=c_i\sum_{h\ge i} w_h D_h(x),
\]
using the highest price at zero mass. Ordering prices decreasingly gives
$D_i$ as the maximum of $(\sum_{j\le k}t_j-S_i)/k$ over nonempty prefixes.
Cut at heights and $S_i=\sum_j(t_j-t_h)_+$ for each $h$. Verify
$\sum w_i D_i'\le1$ on the affine pieces. Each $D_i$ is nondecreasing
in $x$, nonincreasing in $i$, so $0\le E_i'\le c_i$.
Charge each distinct output $L\pi_j(I/L,J'/L)$ where
$\pi_j(x,y)=\max(0,\max_i(t_j-E_i(x)-c_i y))$.
Its charge plus order is at least $L(t_j-E_i(u/L))-\lambda_i v$
by the slope bound. The same holds at each lower slope; the trivial
bound zero also holds.

For fixed $x$ the length on $y\ge0$ where $\min_i(E_i+c_i y)<t$
equals $\sum_i w_i(t-D_i)_+$: maximize the tail sums
$\sum_{h\ge i}w_h(t-D_h)$ and zero. Integrating in $t$ gives total
output cost $\sum_i w_i\sum_j(t_j-D_i)_+^2/2$ at $x$.
The input $E_i$ terms sum to $\sum_i w_i D_i S_i$ by interchanging sums.
Thus from the common return $\sum_j t_jp_j^2/2$ subtract for each group
\[
 \sum_{l\ {\rm in\ group}}\lambda(l)p_l^3/6+
 \int_0^{\max p_l}\sum_i w_i\left(D_i S_i+\tfrac12\sum_j(t_j-D_i)_+^2\right)\,dx .
\]
This gives $C$ by exact quadratic integration. For $p^e=4,8$ reduce
the input cost $E_i(x)+\lambda_i y$ to the minimum with all lower
slopes' costs and $\max t_j$ on $0\le y\le p_l-x$. Clip each trapezoid
by the affine comparisons; integrate each winning plane once by area
times mean vertex value on triangles, identifying coincident planes.
For $19$, the roots $5,15$ lift uniquely one digit at a time since
$2\phi-1$ is a unit there. The norm modulo every power is the product
of the two evaluations by the quadratic relation. Thus use the mean
of the gains for $m=9$ at $5$ and $m=18$ at $15$ for the two norm factors together, not as a bound for either factor alone. Precision exceeding $10^{12}L^3$ suffices
since the order bounds are below this.

\subsection{A second elimination for two prime powers}
For negative level, only $(p,m,e)=(3,8,2),(11,10,1)$ occur. Take
$c=1,\ Q=p^e,\ d=j'\bmod Q$. For fixed $(l,u)$ first collect
permutations of the selected basis rows over $v$ as a minor, extracting
horizontal coefficients and block constants from columns.
Modulo $p^M,z^{2L}$, $M>10^{12}L^3$, choose $b\ge0$ with
$ab\equiv d-j'\bmod p^{M+e+2L}$; this exists since $Q\mid d-j'$.
For $Y'=B'(1+z)^a-1$ the vertical series can be written
\[
 (1+z)^{C'-j'}(Y')^{J'}=
 (B')^{-b}(1+z)^{C'-d}(1+Y')^b(Y')^{J'} .
\]
Indeed in a shift by an exponent $N'$ divisible by $p^{M+e+2L}$,
the coefficients of positive degrees $i<2L$ vanish modulo $p^M$
by $i\binom{N'}i=N'\binom{N'-1}{i-1}$. Expand the right side by columns:
in each $(l,u,d)$ the powers $K'\ge J'$ of $Y'$ cannot repeat because
the corresponding columns would be proportional. Expanding next over
$v$ costs at least $I-u+(K'-v/Q)_+$ while preserving the first
distinctness condition.

Use both conditions for every tag at $11$, and tags $2,\ldots,6$ of
$l\bmod8$ at $3$. In such groups there are at most two nodes.
For each residue $d$ let $\sigma_d$ be its second highest column price
or $-3$ if absent; take $-3$ throughout in single-condition groups.
For $x=u/L$ let $n_x$ count the active heights $p_l>x$ in the group.
Take the top $n_x$ prices in each residue class (all in single-condition
groups), forming a multiset $D(x)$. Define
\[
 \sum_{t\in D(x)}(t-E(x))_+=S(x)=\sum_{l\ {\rm in\ group}}(p_l-x)_+ ,
\]
taking $E=t_{\max}$ at zero mass. At heights use the right limit.
The same cuts and endpoint checks give $-2\le E\le t_{\max}$, slopes
in $[0,1]$ and only downward jumps, hence $E(I/L)\le E(x)+I/L-x$.
Charge the first and second distinct outputs, respectively, by $L$ times
\[
 (t_j-\max(E(I/L)+J'/L,\sigma_d))_+,\qquad
 (\sigma_d-E(x)-K'/L)_+ .
\]
Together with the order this supplies at least
$L[t_j-\min(t_{\max},E(x)+v/(LQ))]$: replace $E(I/L)$ by the upper
bound just obtained, use $K'\ge J'$, and absorb $I-u$ and
$(K'-v/Q)_+$ by the order. For fixed $x$, integrating the first
charge in $J'/L$ removes all but the top price in each double class
and subtracts the second price's positive square divided by two.
The second charge restores $n_x$ such half-squares by integration in
$K'/L$. Thus the combined integral is $\sum_{t\in D(x)}(t-E)_+^2/2$,
also valid when $n_x=0$ or in single classes.
The group's cost to subtract from the common return is consequently
\[
 \sum_l\frac{p_l^3}{6Q}+
 \int\left(ES+\tfrac12\sum_{t\in D(x)}(t-E)_+^2
 -\tfrac Q2\sum_{l:p_l>x}(E+(p_l-x)/Q-t_{\max})_+^2\right)\,dx .
\]
The last term integrates the saving at the cap over $0\le y\le p_l-x$.
For affine endpoint values $b,d$ the mean positive square is
$(b^2+bd+d^2)/3$ when both are nonnegative, zero when both nonpositive,
and $\max(b,d)^3/(3|b-d|)$ otherwise by integrating up to the zero.

Here and in the preceding two-degree bound the passage to integrals costs
less than $10^{10}L^2$ in order. Indeed $c_i\le7$, $S_i\le7\cdot19$
since the heights sum to $19$, so $D_i,E_i\ge-7$ by averaging all
prices. Output supports are in $[0,2]\times[0,8]$, with amplitude
at most $8$ and oscillation at most $14/L$ per mesh square of side
$1/L$. Double-elimination jumps are on mesh lines; use half-open mesh rectangles including the lower endpoints, bounding oscillation on the closure of each piece separately, never across a jump. There are fewer
than $800$ output rectangles ($19^2$ for each of the two conditions),
and each input triangle meets at most $20L$ boundary squares.
The affine maxima have the same mesh oscillation bound on inputs,
and multiplying by $L$ restores order units. These bounds also cover
the $O(L)$ differences in the column counts.

\subsection{Real changes of basis and the local total}
Use $c=.07$ and the real coordinates
\[
 y=\frac{\alpha U+(\kappa-n\alpha)V/a}{2cL},\qquad
 \widehat k=\frac{V}{aL},\qquad
 R=1.2y-.27\widehat k,\quad Z=2.59\widehat k-.18y-.026R.
\]
The inverse Jacobian in the first pair is $2caL^2/\alpha$;
the principal second coordinate is $2.4\widehat k$ up to shear, and
the conjugate pair has determinant $3.0594$ relative to $(y,\widehat k)$.
On the homogeneous block of degree $j$ a linear change of determinant
$D$ contributes $D^{j(j+1)/2}$, first for diagonal maps, exchanges
and elementary shears by the monomial basis, hence generally by elimination.
Translations affect only lower degrees.
For node $l$, $\bar u=\qav u=\qav v=(H_l-1)/3$.
As in Subsection~\ref{sub:12.11}, the two binomial changes cost
$-4\qav\log(u!)$ in log norm; restoring the principal divided-difference
diagonal adds $\qav\log(u!)-\bar u\log(cJ)$ apart from the node distances
and the separate row correction. The principal Chebyshev leading powers
supply $v\log2$ and the conjugate ones $(u+v)\log2$, with missing
powers and scales charged to the layers. The common cost per row is thus
\[
 2\bar u\log(2caL^2/\alpha)-\bar u\log(2.4\cdot3.0594)
 -3\bar u\log2-3\qav\log(u!)-\bar u\log(cJ).
\]
Using $\log(u!)\ge u\log u-u$ by integration, $0\log0=0$,
$\int_0^1 z(1-z)\log z\,dz=-5/36$, gives
$\qav\log(u!)\ge\bar u\log H_l-11H_l/18-10$.
Indeed $z(1-z)\log z$ has variation at most $2$ by the product rule
for variation, and replacing $H_l+1$ by $H_l$ in normalized weights
costs at most $2$ after scaling. The $\log L$ terms now cancel.

In units $P^{-1}=10^{-14}$ define
\[
 \mathcal L(a)=10000+
 \left\lceil\frac{P}{19H}\sum_l p_l^3
 \left(\frac{11}6+\frac13\log\frac{.07a^2}{38\cdot2.4\cdot3.0594\cdot(.481211825059)^2}
 -\log p_l\right)\right\rceil
 -\sum_{\substack{p^e\Vert a\\p\ne5}}
 \max_C\left\lfloor\frac{4PC\log p}{19H}\right\rfloor .
\]
Include zero among the choices. The refined tables supply $27$ distinct prime-power keys: $22$ in the two-degree table after identifying repeated keys, and five further keys in the nested-count table. The logarithmic evaluations
use $192$-bit enclosing intervals with identical directed integer roundings
at both endpoints. The allowance $10000/P$ covers the preceding errors:
$\sum_{p\mid a}\log p<10$, $|C|\le10^6$ by the displayed bounds,
$NJ=19(HL^3+19L^2)/2$, so even $10^{13}(1+\qlg L)/L$ suffices
and is smaller than the allowance. Node distances and the prime $5$
are not included.

\subsection{Continuous coordinates for the same columns}
Write $j$ for a physical block and $\varepsilon$ for its direction,
$i=\varepsilon j$. Put $q=\sigma_j/p_j$ and $u(t)=1-t+(q-t)_+$,
$0\le t\le1-q$. The strip
$|s+f_{j,\varepsilon}(t)|\le u(t)/2$ has density $\rho_j\,dt\,ds$.
The piecewise affine $f$ has ordinates equal to the strip entries
after the width divided by $10^5$, on the increasing distinct knots
\[
 \{0,q,1-q\}\cup
 \{k/16:0\le k<16,\ k/16\le1-q-.01,\ |k/16-q|>.01\}.
\]
Check $|f|<1,\ |f'|<2$ on pieces. Since $\int u=1/2$, the $38$
strips have total mass one. In the $(t,s)$ plane denote the lower
and upper ends on the left and right by $L_-,L_+$ and $R_-,R_+$.
For the projections and principal layers use the triples
$(L_-,L_+,R_+)$ and $(L_-,R_-,R_+)$; for the conjugate mesh use
$(L_-,L_+,R_-)$ and $(L_+,R_-,R_+)$ before vertex rounding.
Either diagonal partitions the same uniform strip measure: the masses
are $\rho_j\Delta t/2$ times the left and right widths respectively.
Omitting zero areas gives $1002$ triangles in each case. Use the model coordinates
\[
 \begin{aligned}
 k_m&=p_j(t+s)-i u_0/(38K)+\eta_i,&
 y_m&=p_j((K-3A/2)t+(K-2A)s)/.14,\\
 R_m&=1.2y_m-.27k_m,& Z_m&=2.59k_m-.18y_m-.026R_m,\\
 X_m(d_0)&=2Kk_m+2i u_0/19-.14y_m+4Kid_0/10^5,&
 \tau_m&=\varepsilon(.14 y_m/A+(r-K/A)k_m).
 \end{aligned}
\]
Here $k/L,\widehat k,y,R,Z$ correspond to $\varepsilon$ times their
models. In particular the step cancels in $-i/(38K\mu)+\eta'_i$,
not in $X_m$. With $j'=j+9$ the exact identities are
\[
 \begin{aligned}
 .14Ly&=\log\beta(x)+j'\Theta/a,\\
 \frac{\log|\beta^*(x)|-18\ell}L&=
 2\kappa k/L+2j\ell/L-.14y+j'\Theta/(aL),\\
 \frac{U-(n-r)V/a}L&=.14y/\alpha+(r-\kappa/\alpha)\widehat k .
 \end{aligned}
\]
The star denotes the other real embedding. The common $18\ell$ cancels
since node multiplicities are symmetric. The map to
$(\varepsilon k_m,\tau_m)$ has absolute Jacobian $p_j^2/2$ by subtraction,
so the density there is $2/H$ on each mapped strip, counting multiplicity.

For clarity, condition on the block. A line at index $t'H_j$ has
mass $2u(t')/(H_j+1)$. In each complete batch pair assign the lines
of either direction successive intervals of length $2/H_j$ on that
direction's strip. Then $|t-t'|\le2B_0/H_j$. As $u$ has Lipschitz
constant $2$, the sum of absolute mass discrepancies is at most
$(8B_0+4)/H_j$; the remaining tail costs at most $8B_0/H_j$ on either
side. The lost fraction is thus at most $(24B_0+4)/H_j$, averaged
over blocks, not summed. Keep the common mass on each side proportionally.
Draw $t$ by its strip density and $\zeta$ uniformly on $[0,1)$.
For a line of length $M'$ match index $\lfloor M'\zeta\rfloor$
in increasing order to $s=\varepsilon u(t)(\zeta-1/2)-f(t)$.
Replacing $\zeta$ by the bin midpoint costs at most $1/(2H_j)$ at
$t'$, and rounding the center another $1/(2H_j)$.
Since the half-width and center have slopes bounded by $1,2$,
\[
 |d/L-\varepsilon p_jt/2|\le3B_0/L,\qquad
 |w/L-\varepsilon p_j s|\le6B_0/L+2/L.
\]
For unmatched discrete points use their own line and midpoint to bound
the range, without assigning new mass to the integral.

With $b_0=1.01\cdot10^{-11}\ge B_0/L$, the resulting errors are bounded by
\[
 \delta_y=\frac{|2K-3A|3b_0+|2A-K|(6b_0+2/L)+2\cdot10^{-11}+10/L}{.14},
 \qquad \delta_k=12b_0+5\cdot10^{-12}+22/L .
\]
Indeed the numerator before division by $.14$ contains
$(2\kappa-3\alpha)d/L+(\kappa-2\alpha)w/L$ and only the rounding
of $T_j$ and $j'\Theta/(aL)$ besides. Use $|d|<L,\ |w|<3L$ and
the bounds for $K,A,\ell/L$ for these replacements and the one in $K_j$.
The conjugate error is at most $2K\delta_k+.14\delta_y+2\cdot10^{-11}$.
Direct substitution bounds lost mass and the errors in $y,k,X$
by $(1034,248,127,260)10^{-12}$ respectively; for $\tau_m$ one can use
$.14\delta_y/.48+(3+.81/.48)\delta_k+4\cdot10^{-11}<10^{-8}$.
Node weights differ from $\rho_j$ individually by $<10/L$.
Vertex checks give $|R_m|,|Z_m|,|X_m(0)|<3$, $|X_m(d_0)|<6$,
$|y_m|+\delta_y<1,\ |k_m|+\delta_k<4$; affine interpolation includes
all interior points. Use $\qE$ for expectation on these triangles.

\subsection{The denominator at five}
Here and below write $[z]_0^h=\min(h,\max(0,z))$.
For a baseline let $r_l$ be the sum of the first $|l|$ entries of
$(89,266,450,630,799,958,1101,1245,1409)$ divided by $1000$.
Maximizing for each column independently after subtracting the constant
for its assigned row gives the model cost for $K_*$:
\[
 V_1=\frac1{19}\left(\qE\max_l(-2Kl\varepsilon k_m-r_l)+\sum_l\rho_l r_l\right).
\]
The actual upper estimate also uses the matching errors. For an affine
projection with sorted vertex values $a'\le b'\le c'$, $a'<c'$,
the mass below $x$ between $a'$ and $b'$ is
$(x-a')^2/((b'-a')(c'-a'))$ by similar triangles; reverse the formula
for the upper tail and omit zero-length pieces. Integrate the affine
maximum against this piecewise linear density. In order of increasing
slope, discard the preceding line while the intersection precedes
its active interval, since it then never wins. Round each weighted triangle
up to $10^{-31}$; the two endpoints including the $1002$ rounding units
give $\lfloor PV_1\rfloor=14597638902494$.

For $e=v_5(a)>0$, expand again by $s=(l,u)$ and retain only nonzero
minor products. Within each group the $V$ are distinct; write
$W_s=\prod_{i<j}(V_j-V_i)/\prod_{v<M_s}v!$, an integer by the binomial
determinant. One may replace $K_*$ by
\[
 d_*=\max\left(-\sum lk-2\sum_s v_5(W_s)\right)
\]
on these assignments. Nonvanishing supplies an assignment and even
a negative $d_*$ works by factoring powers of $5$ from each minor.
For $q=1,\ldots,e$ let $m_q=\min(19,5^q)$ and $C_{sqr}$ count
$j'\bmod m_q$ for that group. These are exactly the classes of
$V\bmod 5^q$ up to relabelling. Put $w_q=1+[q=e]/4$.
As above each deeper level splits into at most five subclasses,
so its square sum is at least one fifth of the preceding one.
Stopping after $\lceil\qlg L\rceil$ extra levels loses at most
$M_s^2/L$ in the geometric sum per group. Deduct $M_s$ per level
and use $v_5(v!)\le v/4$ to get
\[
 2\sum_s v_5(W_s)\ge
 \sum_{s,q,r}w_q C_{sqr}^2-\tfrac14\sum_s M_s^2-10^6L^2(1+\qlg L).
\]
For $\sum C_r=M_s,\ C_r\ge0$, completing squares gives
$-\sum C_r^2\le-2L\lambda\cdot C+L^2 Z(\lambda,M_s/L)$, where
\[
 Z(\lambda,t)=\min_z\left(\sum_r(\lambda_r-z)_+^2+2tz\right).
\]
For descending $\lambda$ and active prefix of length $h$, sums $b,c$
of entries and squares, the minimizer is $(b-t)/h$ and the value
$c-(b-t)^2/h$; break at $b-h\lambda_{h+1}$.
Read $B_l,\lambda_{l,q,r}$ in units $10^{-7}$ from the corresponding
$e$ table. Maximizing the remaining column terms with
$f_j(k)=\max_l(-lk-B_l-2\sum_q w_q\lambda_{l,q,j'\bmod m_q})$ gives
the full normalized upper cost
\[
 \frac{2K}{19}\left(\qE f_j(\varepsilon k_m)+\sum_l\rho_l B_l+
 \frac2H\sum_{l,q}w_q\int_0^{p_l} Z(\lambda_{l,q},t)\,dt+\frac{T_0}{2H}\right)
 +10^{-7}.
\]
Indeed $\sum M_s^2$ differs from $T_0 L^3$ by at most $100L^2$.
Here $|B_l|<8,\ |\lambda|<1$, so $|f_j|\le54$ with Lipschitz constant
$9$; $z\in[-3,1]$ suffices, giving $|Z|\le320$ and Lipschitz constant
$6$. Thus sums, normalization and tail cost at most
$10^{10}(1+\qlg L)/L$ and the matching error at most
$1.61(9\delta_k+108\delta_{\rm mass})/19$ with
$\delta_{\rm mass}=1034\cdot10^{-12}$. The bracket is checked positive,
so $K\ge\kappa$ is in the required direction. Multiplying by $P$,
rounding up and subtracting $\lfloor PV_1\rfloor$ gives for $e=1,\ldots,4$
\[
 -1851424195,\quad-271757171401,\quad-746243790313,\quad-1216475619970.
\]
Use zero adjustment at $e=0$.

\subsection{Integral projections}
When $a\mid n-r$, $T=U-((n-r)/a)V$ is integral and
$\binom Ti\binom Vv$ replaces the original basis by a unit triangular
change in total degree and then increasing $i$. Reverse $l$ to $-l$
in this paragraph and the refined projection. On expansion in groups
$(l,v)$ the $T$ must be distinct within a group, since equal arguments
give proportional columns. Use $d=24,\ h=p_l/(2d)$ and table values
$B_l,z_{li},A_{li}$ in units $10^{-6}$ with $A_{li}\ge0$, $0\le i<d$;
negate the centers at negative nodes. Set
\[
 G_l(t)=\sum_i A_{li}[|t-z_{li}|-ih]_0^h,\qquad
 F(k,t)=\max_l(lk-B_l+G_l(t)).
\]
The $(u+1)$st distance from any fixed center among $T/L$ is at least
$u/(2L)$, since an interval of length $<u/L$ holds at most $u$ such
points. Sort separately for each center. Group sizes run from $1$ to $H_l$,
so summing the distance bounds for $G_l$ gives the integral main term
\[
 L^2\int_0^{p_l}(p_l-x)\sum_i A_{li}[x/2-ih]_0^h\,dx
 =L^2p_l^2 R_l/2,\quad
 R_l=p_l\sum_i A_{li}\frac{(d-i)^3-(d-i-1)^3}{6d^3}.
\]
It is subtracted because $lk\le F+B_l-G_l$ in scaled coordinates.
The normalized upper cost is therefore
\[
 \frac{2K}{19}\left(\qE F(\varepsilon k_m,\tau_m)
                  +\sum_l\rho_l(B_l-R_l)\right)+2\cdot10^{-7}.
\]

For $5\mid a$ we also use a refinement with $d=6$, $c=j\bmod5$,
$V=b_c+5W'$ where $0\le b_c<5,\ b_c\equiv-j'\bmod5$.
In the expansion of $\binom Vv$ the coefficient of $\binom{W'}w$ is
$[z^v](1+z)^{b_c}((1+z)^5-1)^w$, of order at least $(5w-v)/4$:
each factor dropping from degree five costs one power for at most four
degrees lost. This holds for negative $W'$ too by truncation in $z$.
Expand rows supported on class $c$ with fixed $w$.
In each group $(l,c,w)$ the $i$ must be distinct by row independence;
in its minor the $T$ must be distinct as well. To the column cost
$lk/L$ add $v/(2L)-5w/(2L)$, twice the negative order bound divided by $L$.

Now $F,G,B,R$ use class-specific data. Read the $95$ already signed rows in zero-based order $(l+9)\cdot5+c$. Neither negate these centers again nor reflect $c$. Put
\[
 P_c(x)=B_{lc}-\sum_i A_{lci}[x/2-ih]_0^h,\qquad
 \eta(x)=\qav_c P_c(x)-(p_l-x)/2 .
\]
The active ramp intervals do not overlap and $0\le A_{lci}\le1$,
so $\eta$ is nondecreasing. In a group, sorting separately by the
two distinctness conditions gives
\[
 \sum_{\rm group}\left(B_{lc}-G_{lc}(T/L)-\eta(i/L)-5w/(2L)\right)
 \le\sum_{u=0}^{H_l-1}\qpos{P_c(u/L)-\eta(u/L)-5w/(2L)} .
\]
Indeed sorted $i$ at position $u+1$ is at least $u$; extend the bound
with positive parts. Sum over $w\ge0$ by
$\sum_w(X-5w/(2L))_+\le X_++LX^2/5$ using the decreasing integral.
Restore $\eta(i/L)$ with multiplicity $H_l-i$ and expand the resulting
average square. The integrand multiplying $L^2$ is
\[
 (p_l-x)\qav_c P_c(x)-(p_l-x)^2/4+\operatorname{Var}_c(P_c(x)).
\]
The middle term cancels the main term of
$\sum_{\rm rows}v/(2L)=L^2T_0/4-19/12$.
Hence use $F_c$ for the actual column class, replace $B_l-R_l$ by
its class average, and add $(2/H)\sum_l\int_0^{p_l}\operatorname{Var}_c(P_c)\,dx$
inside the bracket. On intervals of length $2h$ a deviation with endpoints
$a',b'$ contributes $2h(a'^2+a'b'+b'^2)/3$ before averaging.
For both projections table checks give $|F|<100$ on the required domain
and Lipschitz bounds $(9,40)$, using $|B|\le6,\sum A<40$.
For the refinement $|P_c|<7,|\eta|<8$ and both are $1/2$-Lipschitz;
the ordinary sorted ramps $A_{li}[x/2-ih]_0^h$ have slopes bounded by $3/2$ (before sorting, a summand in $G_l$ may have slope of modulus $3$). Thus boundary terms
and mesh sums over at most $19\cdot5$ groups cost $<10^5/L$
after normalization. Together with $1.61(9\delta_k+40\cdot10^{-8}
+200\delta_{\rm mass})/19$ this fits in $2\cdot10^{-7}$.

Cut each triangle by the bands through $z_{li}\pm ih,z_{li}\pm(i+1)h$
(with class indices as needed) within $[-25,25]$ containing the projected
vertices. In a band all planes are affine. A plane strictly beaten on
all vertices by one plane can be discarded; otherwise clip by all
competitors, counting equal planes once. Fan triangulation integrates
by area times mean vertex value. Round area and integral down to $10^{-32}$
per triangle and add one unit per triangle for the upper bounds.
Check the area interval contains $H/2$ and both cost endpoints have
the same scaled ceiling. In order $r=-3,0,3$ the ceilings are
$14591550477859,14465406062315,14384078114286$; the refinement at
$r=-3$ gives $14588880687720$. Use one replacement only, subtracting
$\lfloor PV_1\rfloor$ from that ceiling. All $28$ projection pairs
have $e\le1$, so no further gain is used.

\subsection{Column weights and the principal polynomial layers}
For Chebyshev polynomials $T_j(\cos t)=\cos(jt)$ put
$h=.06078^2/.0568$ and $W_*(y)=hy^2/2+.2T_2(y)+.048T_4(y)$.
The three weight polynomials $W_i$ use the same quadratic and the ten
tabulated coefficients of $T_{2j}$, $j=1,\ldots,10$, divided by $10^5$.
On a uniform triangle the mean of $y^n$ is the complete homogeneous
polynomial in the vertex ordinates divided by $\binom{n+2}2$.
Indeed integration in barycentric coordinates gives
$2i!j!k!/(n+2)!$ for the monomial of exponents $i+j+k=n$
by two integrations of powers (or successive integration by parts).
The cosine recurrence now gives ceilings of $P\qE(W_i-W_*)$
equal to $549104946472,19686285021,-557664670510$.
For the divided-difference diagonal the distance of nodes $l,i$
has logarithm $\log|2(l-i)/19|$. At row $(l,u,v)$ the multiplicity
of the other node among preceding levels is $\min(u,(H_i-v)_+)$.
Its scaled triangular integral is $\int_0^z t(p_l-t)\,dt$,
$z=\min(p_l,p_i)$, by integrating the lengths of horizontal slices
of the minimum. Hence the normalized weight is
$(3p_l z^2-2z^3)/(57H)$, with boundary error $<10^5/L$ summed over nodes.
The scaled ceilings of $Yu_0,\qE W_*$ and the summed distance term
are respectively $13028609363127,-8714826141989,-25754278784206$.

Divide $[0,p_0]$ into $128$ equal layers $[a',b']$. In each, read
$b,\delta$ in units $10^{-5}$ from the two scale and shear rows.
Use degree $\min(v,\lfloor Lb'\rfloor)-\min(v,\lfloor La'\rfloor)$
of $T_j$ in $X=b(2.4\widehat k+\delta y)$, taking the product over layers.
The leading diagonal remains triangular by increasing $v$ within total
degree. The average degree divided by $L$ is
$\sum_l((p_l-a')_+^3-(p_l-b')_+^3)/(3H)$ up to $50/L$
by summing the counts of rows with $v$ at least each degree index.
Deduct this weight times $\log b$; the loss of $\log2$ per nonempty
layer from the leading coefficient $2^{j-1}$ is $<128/L$.
The column charge is at most the layer width times
$\qE\qH(X)$ up to rounding the degree, where
$\qH(z)=\operatorname{arcosh}\max(1,|z|)$, since the cosine recurrence
also gives $|T_j(z)|\le\exp(j\qH(z))$ for real $z$.
For paired columns evaluate with the model $X=b(2.4k_m+\delta y_m)$.
Use the decreasing tail integral on $[0,4]$ at left endpoints
$j/65536$; evaluate $\cosh$ by terms through degree $18$, each rounded
down to $10^{-11}$, then subtract $10^{-6}$ to absorb the error
$6(2.4\delta_k+\delta_y/2)$ since $1/4<b\le6,\ |\delta|<1/2$.
The last threshold exceeds $21$, larger than all model moduli.
For distinct vertex projections $x_i$ the one-sided probability above
$t$ is $\sum_i(x_i-t)_+^2/\prod_{j\ne i}(x_i-x_j)$ by the triangle
formula above. Include the reflected tail; the denominators are unchanged.
Prefix sums of thresholds and their squares evaluate this finite sum,
checking distinct vertices per layer, rounding each weighted triangle up
to $10^{-23}$. After the leading scale deductions the scaled upper
bound before division by $19$ is $20121180208944$.

\subsection{Conjugate polynomial layers}
We now work locally in $(R,Z)$, with the letters $a,b,c,h$ denoting
the entries of a new linear map, not the exponents or principal parameters.
Choose the group closest to $d_0$ among the eleven tabulated numbers,
breaking ties downward. For $|l|$ read $a,b,c,h,f_0,g_0,o$ and forty
center corrections, each divided by $10^6$. Put $\sigma=-1$ for
$l<0$ and $1$ otherwise, and
\[
 U=aR+bZ+\sigma f_0,\quad V=cR+hZ+\sigma g_0,\quad
 W=V+\epsilon U,\qquad J_l=ah-bc .
\]
The price row after node and unused intercept gives $\epsilon$ and
forty triples $(c_j,\text{center},\lambda_j)$ in units $10^{-6}$.
Check $c_j\ge0$ and $\sum_{\rm both\ families}c_j\le6$ at each node.
Here $j$ indexes the terms within a family, independently of the column block in $X_m$.
Add the corresponding correction to each center and clip to $[-2,2]$
to obtain $z_j$. For each family number its entries from zero through $19$:
\[
 (A_j,r_j)=(U+\lambda_j W-\sigma z_j,.066j)
 \quad\text{or}\quad (W-\sigma z_j,.123j),
 \qquad H_l^{\rm hinge}(R,Z)=\sum_{\rm both\ families}c_j(|A_j|-r_j)_+ .
\]
Set $B_l$ equal to the step offset for $|l|$ divided by $10^6$, plus $o$.
Node zero has zero translations and centers. In the following expression
evaluate at $(R_m,Z_m)$; for negative direction negate $l$ as well as
the coordinates. The translations and signed centers are odd in $l$ and the offsets even, so this preserves absolute values and offsets without assuming symmetry of the strips.
Up to the unmatched-mass allowance in Section~\ref{sec:Q3}, the conjugate contribution before division by $19$ is bounded by
\begin{equation}\label{q1:U}
 \qE\max_l\{lX_m(d_0)-B_l+p_l H_l^{\rm hinge}(R_m,Z_m)\}
 +\sum_l\rho_l\{B_l-p_l(G_l+\log(J_l)/3)\}+10^{-6},
\end{equation}
using the grid upper bound on the expectation specified below;
$G_l$ is the sum of two scale gains. Indeed one subtracts $B_l$
per assigned column and restores it by the fixed row counts.
The homogeneous determinant rule already proved contributes
$-(H_l-1)\log J_l/(3L)$ by summing degrees, including when $J_l<1$;
$3/4<J_l<5/4$ is checked. The shear defining $W$ is fixed within each
node. Ordering by $U$-degree in $(U,W)$ permits the additional
$\lambda_j W$ to vary factor by factor since only lower $U$-degrees
are added. Translations change only lower total degrees.

\begin{lemma}\label{q1:layers}
The two families admit polynomial bases with column charges and
leading scale gains as in \eqref{q1:U}.
\end{lemma}
\begin{proof}
For $r\ge0$,
\[
 (|z|-r)_+=\frac2\pi\int_r^\infty
 \qH(z/s)\frac{s\,ds}{\sqrt{s^2-r^2}} .
\]
Indeed write $\qH(z/s)=\int_s^{|z|}(u^2-s^2)^{-1/2}du$ for
$s\le|z|$, zero otherwise. Exchange nonnegative integrals and set
$s^2=r^2+(u^2-r^2)t$; the inner integral is
$\int_0^1 dt/(2\sqrt{t(1-t)})=\pi/2$.
Within one family define
\[
 F(s)=\min\left(1,\frac{226}{355}\sum_j c_j\sqrt{(s^2-r_j^2)_+}\right),
 \qquad P_1(x)=(1-(1-x)^3)/3 .
\]
Since $\pi<355/113$ (also checked by interval arithmetic), the right
side is at most the combined cumulative capacity from the integral.
For $\Delta=10^{-12}$ set $s_i=i\Delta$ through $4$;
integer lower bounds verify $F(4)=1$.
Assign each increment $F(s_i)-F(s_{i-1})$ among the directions without
exceeding any cumulative capacity: the capacities increase and the sum
of the unused capacities suffices. Each direction's discrete mass integrated
against the decreasing kernel $\qH(A_j/s)$ is bounded by the corresponding
weighted positive part, by summation by parts (before each next grid
point the allocated mass is bounded by the preceding capacity).

Order the segments by grid point and then direction on $[0,1]$.
For a segment $[a',b']$ of direction $j$ at $s_i$ and axis degree $v$,
use the Chebyshev polynomial in $A_j/s_i$ of degree
$\min(v,\lfloor H_l b'\rfloor)-\min(v,\lfloor H_l a'\rfloor)$.
They sum to $v$ and the product has the stated column bound after
division by $L$, with at most $34/L$ added per segment because
$|A_j|<100$ and $s_i\ge\Delta$. For leading terms the fraction of rows
of axis degree at least $k$ is
$(H_l-k)(H_l-k+1)/(H_l(H_l+1))$, within $1/H_l$ of $(1-k/H_l)^2$.
Summing over the segment by upper and lower rectangles and allowing
both rounded endpoints gives mean degree within $5$ of
$H_l(P_1(b')-P_1(a'))$. Thus after accounting for $\log2$ per degree
the additional scale gain, divided by $p_l$, is
\[
 -\log(4)/3+\int_0^4 P_1(F(\Delta\lfloor s/\Delta\rfloor))\,\frac{ds}s .
\]
This is discrete summation by parts of the increments of $P_1(F)$
times $-\log s_i$. The missing leading power and rounding cost at most
$(1+5\cdot28)/L$ per segment as $|\log s_i|<28$.
There are at most $8\cdot10^{13}$ segments per axis, giving a combined
error below $3\cdot10^{16}/L$.

To evaluate a lower bound replace the left grid by continuous $F$
and deduct $10^{-9}$. Indeed the first interval costs at most $4\Delta$,
up to the first nonzero threshold the further cost is at most
$4\Delta\log(4/\Delta)$ since the initial slope is bounded by
$6\cdot226/355<4$, and later the variation bound is $\Delta/(3\cdot.066)$.
Between thresholds $P_1(F)$ is concave: the active radicals have
second derivative $-r_j^2/(s^2-r_j^2)^{3/2}$ and capping and composition
with a nondecreasing concave function preserve concavity.
For endpoints $x<y$ and lower values $u,v$, integrate their chord
times the nonnegative midpoint tangent to $1/s$, obtaining
\[
 (u+v)(y-x)/(y+x)-(v-u)(y-x)^2/[3(y+x)^2].
\]
This includes $x=0$. Subdivide each threshold interval by relative
positions $(j/m)^2$, $m=8192$ on the first, $1024$ thereafter.
Use integer coordinates of scale $S=1000\cdot8192^2\cdot10^{18}$,
round square roots down by integer roots, and round $F,P_1$ and each
chord contribution down successively at scale $10^{18}$.
Once full capacity is certified at integer endpoint $x$, the remaining
integral and $-\log(4)/3$ combine to $\log(S/x)/3$.
Logarithms use the lower end of a $160$-bit interval rounded down
to $10^{-22}$. Adding the resulting two lower bounds gives $G_l$.
\end{proof}

\subsection{A finite upper sum for the conjugate maximum}
In each triangle in $(R_m,Z_m,X_m(0))$ choose $P_0$ opposite the edge
with smallest sum of absolute coordinate differences (first in case of
ties), then $P_1,P_2$ in cyclic order. The initial triples are lower
left, upper left, lower right; and upper left, lower right, upper right.
Use $(1-t)P_0+t((1-y)P_1+yP_2)$ for $t,y\in[0,1]$, with density $2t$.
The maximum of the affine terms plus nonnegative multiples of positive
parts is separately convex in $t,y$. Bounding by successive chords on
the grid $t=u/n,\ y=v/m$, $n=768,m=40$, gives product weights:
$1,6u,3n-1$ at first, interior, last points divided by $3n^2$,
and $1,2,1$ divided by $2m$, by integrating the linear hats.

Round vertex coordinates to $10^{-8}$ with midpoint upward, then each
signed affine $A_j$ at vertices to that mesh, and separately round
$l\,4Kid_0/10^5-B_l$. Split each $(|A_j|-r_j)_+$ into its two
positive parts. A part zero at all three vertices vanishes throughout.
For each node a global affine lower bound takes the affine argument
of each part positive at the centroid and zero for the rest.
If another node's three vertex values are strictly below this one
lower bound, its convex interpolant cannot win anywhere; the argument
does not require keeping the dominating node.

At fixed $v$ the positive part of a vertex-affine triple $(P_0,P_1,P_2)$
in integer mesh units becomes $z_u=(a+bu)_+$ after multiplying by $nm$,
where $a=nmP_0,\ b=(m-v)P_1+vP_2-mP_0$.
Start from $z_0,z_1-z_0$. For $a<0<a+nb$ the second differences
$z_{u+1}-2z_u+z_{u-1}$ are zero except at
$j=\lfloor-a/b\rfloor,j+1$ with values $a+b(j+1),-a-bj$;
for $a>0>a+nb$ they are $-a-b(j+1),a+bj$ there.
This follows by substitution and includes integer roots.
Ignore $u=0,n$ since only interior updates are needed; an endpoint
zero needs no update. Accumulate the differences twice, add the
linear node part and step intercept, then maximize pointwise.
The weights $p_lc_j$ are multiples of $10^{-12}$, so the integer
scale is $10^{20}nm$. Recombine quotient and signed remainder modulo
$10^{18}$, multiply by triangle mass and divide by $10^{20}nm\cdot6mn^2$
after the integer hat weights.

For the fixed-width computation the input checks give
$|P_i|<1.1\cdot10^9$, linear vertex and intercept integers of modulus
$<2\cdot10^9$, weight integers $\le9\cdot10^{12}$.
Hence $a,b$ and their indexed combinations are bounded by $1.1\cdot10^{14}$
in signed $64$ bits. Products, differences, sums and maxima use signed
$128$ bits: even $80$ terms of size $1.1\cdot10^{14}\cdot9\cdot10^{12}$
with second differences accumulated $769$ times are below $10^{33}$.
The lower sentinel is $-10^{36}$. The separate bound on each evaluated
value is $10^{24}nm$, so the hat sum has modulus below
$10^{24}\cdot30720\cdot6\cdot40\cdot768^2<4.36\cdot10^{36}<2^{127}$.
Quotient and remainder have moduli below $4.36\cdot10^{18}$ and
$10^{18}$ respectively and fit signed $64$ bits. The remaining rational
and integer operations use unbounded precision.

Finally, for matched coordinates $R,Z$ the error is at most $4\cdot10^{-9}$
and in the conjugate logarithm at most $10^{-8}$. The affine row sums
in absolute value are at most $1.2$, the combined shears at most $1.85$,
$\sum c_j\le6$, and positive parts and maxima do not enlarge uniform
errors. Including vertex and intercept rounding the total in units
$10^{-9}$ is bounded by
\[
 1.4\cdot6\big((4+5)1.2\cdot1.85+5\big)+9(10+5)+5<351 .
\]
Each recovery term has modulus below $100$ since $|B_l|<10$,
$|\log J_l|<1$ and $|\log s_i|<28$. Thus the node weight errors and
leading terms cost less than $10^{-12}$, covered together by the
$10^{-6}$ in \eqref{q1:U}. For unmatched columns,
$|R|<4,|Z|<12$ and conjugate modulus in normalized logarithmic coordinates
$<10$ give $|A_j|\le1.85(1.2\cdot12+.15)+2<100$.
Each actual column costs at most $90+10+2\cdot1.4\cdot34<200$
before division by $19$, using the two degree bounds.
The corresponding model bound is
$54+10+1.4\cdot6(1.85(1.2\cdot3+.15)+2)<200$.
Both sides of this unmatched mass are charged separately in
Section~\ref{sec:Q3}.

Let $\mathcal U_{d_0}$ be the ceiling of $P$ times the computed upper sum
in \eqref{q1:U}, including the recovery terms and $10^{-6}$ before division
by $19$. Take this ceiling only after adding the terms. The last entry
$u_{d_0}$ of each row of \texttt{tune.dat} is a comparison bound:
check $\mathcal U_{d_0}\le u_{d_0}$ for all $50$ steps. For example,
$\mathcal U_{168}=312387135560288$ whereas $u_{168}=312387264743553$.
Use the former, computed price in Section~\ref{sec:Q3}. Thus on each of the $7071$
required triples the same nonzero determinant supplies the nonnegative
norm remainder, the local bound $\mathcal L(a)$, one denominator
adjustment at five, the principal column costs and this conjugate
upper bound. It remains to bound the principal minors for that step
and weight in Sections~\ref{sec:Q2} and~\ref{sec:Q3}.
\endgroup
\section{Principal minors at the positive real embedding}\label{sec:Q2}
\begingroup
\def\qt{\operatorname{tr}}
\def\qe{\mathbb E}
\def\qv{\operatorname{Var}}
\def\qc{\operatorname{Cov}}
\def\qa#1{\langle #1\rangle}
\def\qf{\mathcal F}
\def\qr{\mathcal R}
\def\qb{\mathcal B}
\def\qu{\mathcal U}
\def\qx{\mathcal X}
\subsection{An ordering of the derivative functionals}
In the notation of Section~\ref{sec:Q1}, put $D=19$, $J=DL$, $c=.07$,
$z_l=2l/D$ for $-9\le l\le9$. We write $p_l=H_l/L$ temporarily.
Expansion by the second degree $v$ gives groups of sizes
$n_v=\sum_l(H_l-v)_+$ for $0\le v<H_0$, with $\sum_v n_v=N$.
In each group the transformed entries contain the factor of degree $v$
from the layered Chebyshev construction in $Q$. It depends on the
column but not on $l,u$. Extract it once, as estimated in
Section~\ref{sec:Q1}; it is not differentiated. By the definition of $y$,
\[
 \beta(x)^l=e^{cJz_ly}e^{z_l\xi},\qquad
 \xi=-19(i+9)\Theta/(2a)
\]
in physical block $i$. The remaining powers $y^u$ are obtained by
differentiating $e^{cJ\zeta y}$ at $z_l$ and dividing by $(cJ)^u$.
More precisely, use three column types, with this exponential multiplied
in a neighbourhood of each $z_l$ by the respective \emph{constants}
\[
 1,\qquad z_l\xi,\qquad e^{z_l\xi}-1-z_l\xi .
\]
The last two vanish at the central node. Write $g=a-b$ and
$E=(g-10^{-8})/[19(19\mu+10^{-10})]$ with $\mu$ the step parameter.
Since $L\le(19\mu+10^{-11})\ell$, $|\Theta|\le4e^{-g\ell}$ and
$\ell>2^{540}$, we have $|\xi|\le684e^{-g\ell}/a<e^{-EJ}$.
The exponential series bounds the third multiplier by $e^{-2EJ}$
as $\sum_{j\ge2}1/j!<1$. The vertex bounds of the piecewise affine
model, including the column errors of Section~\ref{sec:Q1}, give
$|y|\le1$; the same-line comparison applies also to unmatched columns.

We take logarithms divided by $J^2$ in each group. Put $s=n_v/J$.
By multilinearity and expansion in row subsets the three minors have
orders $tJ,v_1J,(z-v_1)J$, where $t+z=s$, $0\le v_1\le z$.
The bounds must apply to \emph{arbitrary} row subsets. We first order
and transform the entire group, before any such allocation. Locally set
\[
 H=.087,\quad C=c^2/H,\quad h=.06078^2/.0568,\qquad
 W(y)=hy^2/2+\sum_{j=1}^{30} b_j T_{2j}(y).
\]
Here $T_j(\cos\theta)=\cos(j\theta)$, and $b$ is one of the three
rows of \texttt{plans.dat} in the certificate (ten integers divided
by $10^5$, padded with zeros). The same choice is used in every group: extract
$e^{JW(y)}$ from each column and subtract the corresponding weight
in all estimates below. Its total contribution is taken separately.

For $0\le\nu\le p_0$ define
\[
 S(\nu)=D^{-1}\sum_l(p_l-\nu)_+,\qquad
 Y_l(S(\nu))=(p_l-\nu)_+/D .
\]
Thus $S(0)=1$, $S(p_0)=0$, $Y_l(0)=0$ and $\sum_lY_l(r)=r$.
For $\nu=v/L$, $S(\nu)=s$; the multiplicity at $z_l$ is $JY_l(s)$.
For any ordering $a_j=z_{l_j}$, $0\le j<sJ$, of this multiset, take
the derivative order at position $j$ equal to
$u=\#\{i<j:a_i=a_j\}$. Put $\lambda=j/J$, $r=s-\lambda$.
For a cutoff $h_0$ in $\{.300,.340,.370,.390,.405,.414\}$ use an
ordinary Newton prefix of length $J\min(h_0,s)$, an integer. Set
\[
 P_j(\zeta)=\prod_{i<j}(\zeta-a_i),\qquad
 B_j^*(\zeta)=
 \begin{cases}1&\lambda<h_0,\\
 \prod_{i<j}(1-a_i\zeta/V_\lambda)&\lambda\ge h_0,
 \end{cases}
 \qquad V_\lambda=\max(1,\lambda/C).
\]
Replace row $j$ by the sum of the residues at the distinct nodes of
the local function times $B_j^*(\zeta)/[(\zeta-a_j)P_j(\zeta)]$.
As in Subsection~\ref{sub:12.5}, truncate the exponential, use
partial fractions to extract the terms of degree $-1$ by circle
integration, and pass to the limit by uniform convergence on the
circles and convergence of the required derivatives at the nodes.
The pole order at $a_j$ is $u+1$ and all other poles use only earlier
derivatives. This is an invertible triangular operation: its inverse
diagonal in absolute value is
\[
 \frac{u!}{(cJ)^u B_j^*(a_j)}\prod_{i<j,\ a_i\ne a_j}|a_i-a_j|,
\]
with $B_j^*(a_j)>0$. The factorial product and the entire distance product
$\prod_{l<k}|z_l-z_k|^{J^2Y_l(s)Y_k(s)}$ do not depend on the order.
Counting by increasing degree, the number of strictly earlier degrees
at $k$ for row $(l,u)$ is $\min(u,(H_k-v)_+)$. Thus the distance term
is the one giving $\theta$ in Section~\ref{sec:Q1}, up to at most
$18\log 2$ per row from equal degrees for an upper bound.
The factors $1/B_j^*(a_j)$ must still be included.

For the order itself take the 21 distinct knots $s_i$ in
$\{S(p_l)\}_l\cup\{j/20:10\le j\le20\}$, in increasing order, and
their piecewise linear hat functions $\varphi_i$. For each knot choose
$0\le R_i\le(s_{i-1}-.415)_+$ (zero for the first knot).
Use symmetric, nondecreasing piecewise affine functions $U_{il}(r)$,
$0\le r\le1$, summing to $r$ and equal to $Y_l(r)$ for $r\ge R_i$.
The vertex tests for these functions are given in Section~\ref{sec:Q3}.
Then $U_l(r)=\sum_i\varphi_i(s)U_{il}(r)$ is nondecreasing and
$1$-Lipschitz since all increments sum to the increment of $r$.
For $0\le r\le s$ with $s-r\le.415$ it equals $Y_l(r)$, by the
support of the hats.

Mark each $(l,k)$, $1\le k\le JY_l(s)$, at the first $r$ with
$U_l(r)=k/J$. Sort by decreasing mark, breaking ties in the order
$0,1,-1,2,-2,\ldots$. In reverse order the number marked up to $r$
is $\sum_l\lfloor JU_l(r)\rfloor$, differing from $Jr$ by less than
19. At a cut with exactly $Jr$ remaining, comparison with this list
(and at most 19 tied marks) gives an error less than 40 per node from
$JU_l(r)$; opposite nodes differ by at most one. On the prefix, the
marks coincide with those for increasing $u$: for $k=JY_l(s)-u$
they are $S(p_l-k/L)=S(\nu+u/L)$. Indeed at a prefix cut the mark
position differs from the nominal $r$ by at most $38/J<.001$,
and on the positive part of $Y_l$ its slope is at least $1/19$,
so no earlier plateau changes this first hitting time. The tail may
therefore redistribute the remaining poles without changing the prefix.

\subsection{Gram factors and the scalar contribution}
The kernel $e^{cJ\zeta y}$ is the bilinear pairing of the sequences
$((CJ)^{k/2}\zeta^k/\sqrt{k!})_{k\ge0}$ and
$((HJ)^{k/2}y^k/\sqrt{k!})_{k\ge0}$. Cauchy--Binet followed by
Cauchy--Schwarz bounds a minor by the product of its row and column
volumes. Indeed, for finite matrices with $A$ having $d$ rows and
$B$ having $d$ columns,
\[
 \det(AB)=\sum_{|I|=d}\det(A_{:,I})\det(B_{I,:}).
\]
Expand the columns by multilinearity: repeated indices vanish and
collecting the permutations of each increasing index set gives the
second determinant. Apply Cauchy--Schwarz to this sum; the two
squared norms are Gram determinants by the same identity. Pass to
the limit by uniform convergence on the contours. For a principal row in the
tail integrate on $|\zeta|=\sqrt{V_\lambda}$. There
$|1-a\zeta/V_\lambda|=|\zeta-a|/\sqrt{V_\lambda}$ and
$\sqrt{V_\lambda}/(\sqrt{V_\lambda}-18/19)\le19$. The row norm is at most
\[
 19e^{J\qr(\lambda)},\qquad
 \qr(\lambda)=CV_\lambda/2-\lambda\log(V_\lambda)/2.
\]
This nonincreasing function defines a reference sum over $j<tJ$.
It is \emph{not} an individual norm bound for Newton rows. The
prefix volume, the rows removed from it, and the tail diagonal factors
are treated jointly in Section~\ref{sec:Q3}.

From now on write $m=tJ$, $Y=\operatorname{diag}(y_1,\ldots,y_m)$,
$\theta_i=\arccos y_i$, and use $p_j=J^{-1}\sum_i\cos(j\theta_i)$
for moments instead of heights until the end of this section; in particular $p_0=t$ here. The square of the column volume,
before subtracting the weights, is by Subsection~\ref{sub:12.6}
\[
 \det(e^{HJy_i y_j})=\Delta(y)^2\prod_{j=0}^{m-1}\frac{(HJ)^j}{j!}
 \ \qe e^{HJ\qt(YUYU^*)},
\]
where $U$ is Haar unitary and $\Delta$ is the Vandermonde product.
Repeated original points give zero. Put $\rho=.99999999$,
$r_0=.9999994\le\rho^{60}$ and $\varepsilon=.015$. In the identity
$2|y_i-y_j|=|1-e^{\mathrm i(\theta_i-\theta_j)}|
 |1-e^{\mathrm i(\theta_i+\theta_j)}|$ use
$|1-\rho e^{\mathrm iu}|^2\ge\rho|1-e^{\mathrm iu}|^2$.
Expansion of the regularized logarithms and addition of the diagonal
terms give
\[
 \log|\Delta(y)|\le-\binom m2\log2
 -J^2\sum_{j\ge1}\rho^jp_j^2/j+19m+10^{-8}m^2 .
\]
Indeed the diagonal correction is at most $-m\log(1-\rho)$ and the
pair correction $-\binom m2\log\rho$.

Set $\qb_q(t)=t^2(3/2+\log(q/t))/4$ with value zero at zero.
Using $\log j!\ge j\log j-j$ by integration, the factorial and
constant Vandermonde terms have integrand
$x(1+\log(H/(4x)))/2$ at $x=j/J$. Adding the reference row integral
and reserving $\varepsilon t$ gives
\[
 \qf(t)=\qb_{H/4}(t)-\varepsilon t+
 \begin{cases}Ct/2&t\le C,\\ C^2/8+\qb_C(t)&t\ge C.\end{cases}
\]
The integral errors are at most $10/J$ by total variation
($x\log x$ has variation $2/e$ on $[0,1]$). The remaining quantity is
\begin{equation}\label{eq:Q2-res}
 (\varepsilon-h/4)t-\sum_{j=1}^{30} B_jp_{2j}
 -\sum_{j\ge1}\rho^jp_j^2/j+\frac1{2J^2}\log\qe e^{HJ\qt(YUYU^*)},
 \qquad B_j=b_j+[j=1]h/4.
\end{equation}
Here $[\,\cdot\,]$ denotes the indicator. For $m=0$ this is zero.
Since $\qf'$ is continuous on $(0,1)$ and
$\qf''=(\log(H/(4t))+[t>C]\log(C/t))/2\ge-4$
(the two limits agree at $C$), interpolation on spacing $1/K$, $K=4000$, needs at most
$1/(2K^2)$ per group: apply convexity to $\qf+2t^2$.

\subsection{A uniform unitary integral inequality}\label{sub:Q2-haar}
\begin{lemma}\label{lem:Q2-haar}
For $m\ge10^6$, real diagonal $T,Y$ with $\|Y\|\le1$, and
$T_0=T-\qt(T)I/m$, one has
\[
 \log\qe e^{J\qt(TUYU^*)}\le
 J\qt(T)\qt(Y)/m+\frac{259J^2}{500m}\qt(T_0^2).
\]
\end{lemma}
\begin{proof}
Use the invariant probability of Subsection~\ref{sub:12.6}.
In this proof let $k=9/250$, $q=1+k$, $Z=JT_0$, $A=UYU^*$.
The scalar part separates. By convexity of the exponential in each
eigenvalue of $Y$ it suffices to treat $Y^2=I$. If the bound fails,
fix such a $Y$ and maximize over traceless real diagonal $Z$ the function
\[
 \log\qe e^f-\frac q{2m}\qt Z^2,\qquad f=\qt ZA .
\]
Since $|f|\le\sqrt{m\qt Z^2}$ the positive maximum is attained at some
$Z\ne0$. Write $\qa{\cdot}$ for expectation weighted by $e^f/\qe e^f$,
and use this law for all covariances. Differentiation under the integral
is justified by compactness and local boundedness of the derivatives.
For every traceless real diagonal $L$ the first and second variations give
\[
 \qa{\qt LA}=q\qt(LZ)/m,\qquad
 \qv(\qt LA)\le q\qt L^2/m .
\]
Group the equal values $\lambda_i$ of $Z$ into blocks $I_i$ of size
$r_i=m\alpha_i$. Write $C_{il}=A[I_i,I_l]$, $X_i=\qt C_{ii}/r_i$,
$y=\qt Y/m$. Testing a coordinate or a block average less $I/m$
shows that each diagonal entry in block $i$ has mean
$\mu_i=y+q\lambda_i/m$ and $\qv X_i\le q/(m^2\alpha_i)$.

For $s\in I_i,t\in I_l$, $i\ne l$, write $D_K$ for differentiation
under left multiplication by $e^{\tau K}$ at $\tau=0$, and put
\[
 \mathcal D=\tfrac12(D_{E_{st}-E_{ts}}
          -\mathrm i D_{\mathrm i(E_{st}+E_{ts})}).
\]
Then $\mathcal DA=[E_{st},A]$, $\mathcal Df=(\lambda_i-\lambda_l)A_{ts}$
and invariance gives $\qa{\mathcal DG+G\mathcal Df}=0$.
For $G=A_{st}$ this gives $\qa{|A_{st}|^2}=q/m$.
By $A^2=I$ and the mean-square inequality,
\[
 d_i=\qa{\qt C_{ii}^2}/r_i=1-q(1-\alpha_i)=q\alpha_i-k\ge\mu_i^2.
\]
There are at least two blocks, so $d_i<1$, $\alpha_i\ge k/q$ and
$\sqrt{\qv X_i}\le q/(m\sqrt k)<7\cdot10^{-6}$.
In particular $|\qc(X_i,X_l)|\le\epsilon=10^{-7}$.

\smallskip\noindent\emph{Extreme blocks.}
Let the largest and smallest means be $x,-z$, $\xi=x+z>0$.
Changing the signs of $Y,Z$ simultaneously permits $x\ge z$;
the calculation for one end applies also with the two ends exchanged.
At the largest end $i$ use the local notation
\[
 H=C_{ii},\quad Y_j=\qt H^j/r_i,\quad m_j=\qa{Y_j},\quad
 (m_0,\ldots,m_5)=(1,x,d,e,g,f_5),\quad X=Y_1,\quad V=Y_2,
\]
\[
 D=1-d,\quad a=d+k=q\alpha_i,\quad L=k+x^2-\epsilon,\quad
 u=\frac q\xi\sum_{l\ne i}\alpha_l(\mu_l+z).
\]
Use primes for the other end after the sign change. Summing the
intermediate block weights yields
\[
 u,u'\ge0,\qquad u+u'=h=1-k-d-d',\qquad qy=qx-\xi D+u\xi .
\]
With $W_l=C_{il}C_{li}$ take $G=(H C_{il})_{st}$.
Then $\mathcal DG=(C_{li}C_{il})_{tt}-(H^2)_{ss}+A_{ss}A_{tt}$.
Sum over $s,t$ and use $\lambda_i-\lambda_l=m(x-\mu_l)/q$ to find
\[
 \frac{\qa{\qt HW_l}}{qm\alpha_i\alpha_l}
 =\frac{d-q\alpha_i-x\mu_l-\qc(X_i,X_l)}{x-\mu_l}
 =x-\frac{k+x^2+\qc(X_i,X_l)}{x-\mu_l}.
\]
Multiply by $q\alpha_l$ and sum, using $\sum_{l\ne i}W_l=I-H^2$
and $(x-\mu_l)^{-1}\ge1/\xi+(\mu_l+z)/\xi^2$. Thus
\[
 e\ge xd+(D+u)L/\xi .
\]
The trace of $(I-H)(H-tI)^2$ is nonnegative. At $t=(x-d)/(1-x)$
this gives $e\le d-(x-d)^2/(1-x)$. Subtract $xd$ and divide by
$D>0$ to obtain $\xi(d-x^2)\ge L(1-x)$, whence
$a\xi\ge L(1+z)$.

\smallskip\noindent\emph{A positive residual measure.}
For $0\le j\le3$ apply the same derivative to $(H^j C_{il})_{st}$.
Sum over $s$ and all $t\notin I_i$, then divide by $mr_i$.
Before division each differentiated factor of $H$ contributes
$\qt H^b\,\qt(H^{j-1-b}-H^{j+1-b})$ for $0\le b<j$;
the last factor contributes
$\qt H^j(my-\qt H)-(m-r_i)\qt H^{j+1}$.
Reindexing and using $x-\mu_l=\xi-(\mu_l+z)$ gives
\[
 \begin{aligned}
 B_j&=ym_j-m_{j+1}+\alpha_i\sum_{b=0}^{j-1}\qa{Y_bY_{j-1-b}}
                   -\alpha_i\sum_{b=1}^{j}\qa{Y_bY_{j+1-b}},\\
 R_j&=\xi(m_j-m_{j+2})+qB_j
       =\sum_{l\ne i}(\mu_l+z)\qa{\qt(H^j W_l)/r_i}.
 \end{aligned}
\]
The sums at $j=0$ are empty. In an eigenbasis of $H$, the diagonal
weights of $W_l$ are nonnegative. Thus these are moments of one positive
measure on $[-1,1]$; in particular $R_2\ge0$, $R_2-R_3\ge0$.

Repeat $j=0$ after multiplying $G$ by $V$.
Since $\mathcal DV=2(C_{li}H)_{ts}/r_i$, the extra term has magnitude
at most $2q/(mr_i)$ by $|\qt(H-H^3)|\le r_i$. The residual mass
weighted by $V$ remains nonnegative, so
\[
 0\le q(yd-\qa{XV})+\xi(d-\qa{V^2})+2q/(mr_i).
\]
With $\eta=10^{-5}$ we have
$q|\qc(X,V)|+2q/(mr_i)<\eta$ from $0\le V\le1$ and the variance
bound for $X$. Substituting $qy$ now gives
$\xi\qv V\le u\xi d+\eta$.

Next $B_2=yd-e+2\alpha_i(x-\qa{XV})$ and
$2a|\qc(X,V)|\le2q\sqrt{q\alpha_i}/m<\eta$. Consequently
$\xi g\le\xi d+qyd-qe+2axD+\eta$. Set
\[
 \begin{aligned}
 E&=xd\xi+DL,& E_u&=E+uL,\\
 G&=d^2\xi^2+2axD\xi-qDL+\eta\xi,& G_u&=G+u(d\xi^2-qL).
 \end{aligned}
\]
Then $e\ge E_u/\xi$, $g\le G_u/\xi^2$.
Under the joint law of the matrix and a uniformly chosen eigenvalue
of $H$, Cauchy--Schwarz gives $(g-d^2)(d-x^2)\ge(e-xd)^2$.
Since $E_u-xd\xi\ge0$, a necessary affine inequality is
\[
 M(u):=(G_u-d^2\xi^2)(d-x^2)-(E_u-xd\xi)^2+u^2L^2\ge0.
\]

\smallskip\noindent\emph{The fifth moment.}
Expand $R_2-R_3$ using
$B_3=ye-g+\alpha_i(2d+\qa{X^2}-2\qa{XY_3}-\qa{V^2})$.
Use $\qa{X^2}\ge x^2$, the bound on $\qv V$ and
$2a(|\qc(X,V)|+|\qc(X,Y_3)|)\le4q\sqrt{q\alpha_i}/m<2\eta$.
It follows that
\[
 0\le \xi(d-g-e+f_5)+qy(d-e)-q(e-g)
      +a(2xD-2d-x^2+2xe+d^2+ud)+a\eta/\xi+2\eta.
\]
For $\ell=27/100$, $b=2/25$, positivity of
$(I-H)(H^2-bH-\ell I)^2$ implies
\[
 f_5\le g-2\ell(d-e)-2b(e-g)+\ell^2(1-x)+2\ell b(x-d)+b^2(d-e).
\]
After substitution the coefficient of $g$ is $q+2b\xi>0$ and that of
$e$ is
$-q(1+x)+2ax+\xi(D-u-1+2\ell-b^2-2b)\le0$:
the last term is at most $D(1+x)$ and $q-D=a$.
Use the bounds for $e,g$, multiply by $\xi^2$ and put
$C=qx+\xi(1-2\ell+b^2-D)$. The necessary condition is
$0\le A_0+uT_1-u^2L\xi^2\le A(u):=A_0+uT_1$, with
\[
 \begin{aligned}
 A_0={}&C(d\xi-E)\xi+\xi^3[\ell^2(1-x)+2\ell b(x-d)]
            +(q+2b\xi)(G-E\xi)\\
       &+a[(2xD-2d-x^2+d^2)\xi^2+2xE\xi]+\eta(a\xi+2\xi^2),\\
 T_1={}&\xi^2(d\xi-E)-CL\xi+(q+2b\xi)(d\xi^2-qL-L\xi)
            +a(d\xi^2+2xL\xi).
 \end{aligned}
\]

\smallskip\noindent\emph{Excluding the parameter box.}
Use the following nine groups of polynomials. Each of
$a\xi-L(1+z),d-x^2$ and its two reflected counterparts forms a
singleton. For each of $M(u),M'(u),A(u),A'(u),A(u)+A'(h-u)$
take the pair of its values at $0,h$; primes here mean reflection,
not differentiation. At least one member of each group must be
nonnegative by affinity and $u+u'=h$. The certificate computes
the expressions before expansion, adding back $u^2L^2$ and
$u^2L\xi^2$, respectively, and checks affinity. The substitution
\[
 x=s+(1-s)t,\quad z=s-(1-s)t,\quad h=(1-k)v,\quad
 d=(1-k-h)w,\quad d'=(1-k-h)(1-w)
\]
covers the possible values on $[0,1]^4$: $s=\xi/2\in(0,1)$,
$0\le x-s\le1-s$ and $d,d'\ge0$.

The degrees in these four coordinates are at most $(4,4,3,3)$,
checked by rational polynomial expansion. In the degree $n$
Bernstein basis the coefficient of the monomial $t^b$ at index $j$ is
$\binom jb/\binom nb$, since summing against
$\binom nj t^j(1-t)^{n-j}$ gives $t^b$ by the binomial formula.
Apply this in each variable and clear positive denominators.
Bisect cyclically in $t,v,s,w$, starting with $t$.
For controls $c_0,\ldots,c_n$ the left control $j$ is
$2^{-j}\sum_{l=0}^j\binom jl c_l$ and the right one is
$2^{j-n}\sum_{l=0}^{n-j}\binom{n-j}l c_{j+l}$, by substitution of
$t/2,(1+t)/2$; multiply both lists by $2^n$.
The basis is nonnegative and sums to one. A closed box is excluded
only if every control of every member of some group is strictly
negative. A group with one member having all controls nonnegative
may be ignored on descendants. The finite test stops with failure
if unresolved at depth 44; it gives 160 excluded leaves of maximum
depth 20 and total dyadic volume one. Both closed children are used
at each split, so this is a contradiction also on the boundaries.
\end{proof}

\subsection{Bounds from the first variations and from spectral clipping}
Write $\mu=m^{-1}\sum y_i$, $V=m^{-1}\sum y_i^2$ locally for $m>0$.
All upper bounds in this and the next subsections refer to
\eqref{eq:Q2-res}. For a vector $d$ of length 30, put
\[
 D(X,U;d)=\frac{(X_1-d_1)^2}{2U}
           +\sum_{j=2}^{30}\frac{j(X_j-d_j)^2}{2r_0},\qquad
 e(d;f)=\sup_{0\le\theta\le\pi}
 \left(f(\cos\theta)-\sum_{j=1}^{30}d_j\cos(2j\theta)\right).
\]
Write $e(d)=e(d;0)$; any certified upper bound may replace a supremum.
Indeed the part $-\sum d_j p_{2j}$ together with $J^{-1}\sum f(y_i)$
is at most $te(d;f)$, and the remaining linear term with coefficients
$-(X_j-d_j)$ costs at most $D(X,U;d)$ against the negative squares
with weights $U/2,r_0/(2j)$, by completing squares. Here
$\rho^{2j}\ge r_0$ for $j\le30$. We use $\mathbf e_j$ for coordinate
vectors, $\Delta_0=(H-h)/4$, and $\mathcal I$ for the last term in
\eqref{eq:Q2-res}.

The doubly stochastic weights $|U_{ij}|^2$ give
$\mathcal I\le H\sum y_i^2/(2J)$ by $2y_i y_j\le y_i^2+y_j^2$.
Since $J^{-1}\sum y_i^2=(t+p_2)/2$, the first bound is
\[
 (\varepsilon+e(d)+\Delta_0)t+D(b-\Delta_0\mathbf e_1,r_0;d).
\]
By the commutator identities of Subsections~\ref{sub:12.7}--\ref{sub:12.8},
\[
 \mathcal I\le\frac{H p_1^2}{2t}
           +\frac{H^2}{2tJ}\sum y_i^4,\qquad
 A_4=J^{-1}\sum y_i^4=(3t+4p_2+p_4)/8 .
\]
For $2\rho t\ge H$ the first moment is absorbed, giving the second bound
\begin{equation}\label{eq:Q2-second}
 (\varepsilon+e(d)-h/4)t+3H^2/16+
 D(B-H^2\mathbf e_1/(4t)-H^2\mathbf e_2/(16t),r_0;d).
\end{equation}

For a third bound let $t\ge.252$ and first assume $p_2\le0$.
Use $V_1=\sum y_i^2\le m/2$, $u=\sum y_i$, $b_4=m^{-1}\sum y_i^4\le1/2$
in this paragraph only. With tilt $s$ from 0 to $HJ$,
Subsection~\ref{sub:12.8} gives
\[
 (m-2s)\qa{D_1}_s\le V_1^2+2|u|V_1+\qa{Z_1^2}_s,\qquad
 m\qa{Z_1^2}_s=u^2\qa{Z_1}_s+\qa{(1+sZ_1)D_1}_s .
\]
Use $|Z_1|\le V_1$, $0\le D_1\le2mb_4$ and
$sZ_1D_1\le m Z_1^2/2+s^2 D_1^2/(2m)$. Hence
\[
 (m-2s-2/m-2b_4s^2/m)\qa{D_1}_s
 \le V_1^2+2|u|V_1+2u^2V_1/m\le(V_1+|u|)^2.
\]
Set $z=(2+H/t)H/t+10^{-12}<.82$. For $r=s/(HJ)\in[0,1]$
the left coefficient divided by $m$ is at least
$(1-zr)/(1+10^{-12})$ by $r^2\le r$ and $m>.25J$.
Integrate $(u^2+s\qa{D_1}_s)/m$, the logarithmic derivative of
the unnormalized integral. The geometric expansion of $1/(1-zr)$,
using $1/(j+2)\le1/28$ for $j\ge26$, gives
\[
 \begin{aligned}
 w(t)&=\frac{H^2(1+10^{-12})}{4t^2}
 \left(\sum_{j=0}^{25}\frac{2z^j}{j+2}
       +\frac{2z^{26}}{28(1-z)}\right),\\
 \mathcal I&\le H p_1^2/(2t)+w(t)(V_1/J+|p_1|)^2 .
 \end{aligned}
\]
Subtract $\rho p_1^2$ and complete the square. The result is at most
$v(t)(t+p_2)^2/4$, where
$v=w+w^2/(\rho-H/(2t)-w)$ is nonincreasing (the denominator exceeds
$.7$ at $.252$ and increases). On a fine interval $[l,u]$ use $v=v(l)$,
giving
\[
 (\varepsilon+e(d)-h/4)t+vt^2/4+
 D(B-vt\mathbf e_1/2,r_0-v/2;d).
\]
When $p_2\ge0$ instead use \eqref{eq:Q2-second} without its first
square, since the tested inequality $B_1-d_1-H^2/(4l)\ge0$ makes
both terms in $p_2$ nonpositive. The third bound takes the larger
of these two alternatives with a common $d$.

We also use $G_i=g_A(y_i)$, $g_A(y)=\max(-A,\min(A,y))$,
$0<A\le1$, $G=\operatorname{diag}(G_i)$. Subtract the two identities
$2uv=u^2+v^2-(u-v)^2$ before and after clipping. Since clipping does not
increase distances, summation gives
\begin{equation}\label{eq:Q2-clip}
 \qt(YUYU^*)-\qt(GUGU^*)\le\sum_i(y_i^2-G_i^2).
\end{equation}
For $t\ge.045$ apply Lemma~\ref{lem:Q2-haar} with $T=HAG$ and
spectrum $G/A$; $m\ge10^6$. Put $B'=(259/500)A^2H^2/(2t)$, and
require $B'\le H/2$. Dropping the negative centering term gives
\[
 \mathcal I\le\frac H{2t}\left(\frac{\qt G}J\right)^2+
 J^{-1}\sum_i f_A(y_i),\quad
 f_A(y)=\max\{B'y^2,\ Hy^2/2+(B'-H/2)A^2\}.
\]

Here and below put $N_o=10^6$ and
$B_o=\sum_{j\le N_o,\ j\ {\rm odd}}\rho^jp_j^2/j$.
For the cosine coefficients $q_j$ of $g_A(\cos\theta)$ only odd
indices occur by symmetry. Integrating by parts gives sine coefficients
$-jq_j$ of its derivative. Integration of the nonnegative square of
the difference from a finite sine projection yields
\[
 \sum j^2q_j^2\le\frac4\pi\int_0^A\sqrt{1-x^2}\,dx\le\min(1,1.3A).
\]
Here $\pi>40/13$ follows from the inscribed regular dodecagon.
A second integration on the smooth pieces, counting the jumps,
gives $|q_j|\le4/j^2$ since the derivative has variation at most two
on $[0,\pi]$. The absolutely uniformly convergent series equals the
function: the difference, extended evenly, has all Fourier coefficients
zero, so its normalized convolution with
$n^{-1}|\sum_{j<n}e^{\mathrm i j\theta}|^2$ is zero. These nonnegative
kernels have mean one and are $O(1/n)$ outside every fixed neighbourhood
of zero modulo $2\pi$, whence the convolutions converge uniformly to
the difference by uniform continuity.
Cauchy--Schwarz and $\rho^{N_o}\ge.99$ give
$|\qt G|/J\le\sqrt{B_o/.99}+4t/N_o$.
For $\alpha=H/(2t)\le.087/.09$,
\[
 \alpha(\sqrt{B_o/.99}+4/N_o)^2-B_o
 \le .99\alpha(4/N_o)^2/(.99-\alpha)<10^{-9}.
\]
Thus the clipped bound is
$(\varepsilon-h/4+e(d;f_A))t+D(B,r_0;d)+10^{-9}$.
After multiplication by $t$ each expression in the maximum defining
$f_A$ is affine in $t$.

\subsection{Missing degrees in an exponential Gram determinant}
We give a different upper bound on $\mathcal I$ when
$|\mu|\le\delta$ and $V\le R$. In this subsection use real spectral
values $y_i$ with mean $\mu$; the formulas apply also to a clipped
spectrum with its own mean. For $0<\gamma<1$ set
\[
 a_i=\sqrt{H/(t\gamma)}(y_i-\mu),\quad
 D_j=(m\gamma)^j/j!,\qquad T_{ji}=a_i^j,\quad j\ge0.
\]
Assume $|a_i|\le L_*<1$, $m^{-1}\sum a_i^2\le v_*$. Work first
with distinct points. Centering the integral extracts $e^{HJm\mu^2}$
because the centered trace vanishes. The matrix of entrywise exponentials is
\[
 \left(\exp\{HJ(y_i-\mu)(y_j-\mu)\}\right)_{i,j=1}^m=T^*DT.
\] Moreover
\[
 \det(T^*T)=\det\left(\frac1{1-a_i a_j}\right)
            =\frac{\Delta(a)^2}{\prod_{i,j}(1-a_i a_j)} .
\]
Indeed with two sets of variables, clearing denominators gives an
alternating polynomial in each set of degree at most $m-1$ in each
variable, hence the product of Vandermondes times a constant. The
lowest total degree in the first set in the geometric expansions uses
exactly the exponents $0,\ldots,m-1$ by alternation, giving constant one.

Write $Q=T(T^*T)^{-1/2}$. Cauchy--Binet makes the squared $m$-row
minors of $Q$ a probability law on sets $I$ of $m$ nonnegative indices.
All infinite sums here follow by truncating rows, since the Gram
entries converge and the sums of squared minors are monotone.
The identity
$\Delta(a)^2\prod_{j<m}D_j=\Delta(y)^2\prod_{j<m}(HJ)^j/j!$
cancels the determinant prefactor of Subsection~\ref{sub:12.6}.
Expanding $-\log(1-a_i a_j)$ and using $\sum a_i=0$, we obtain
\begin{equation}\label{eq:Q2-missing}
 \mathcal I=\frac{Ht\mu^2}{2}
   +\frac1{2J^2}\sum_{j\ge2}\frac{(\sum_i a_i^j)^2}{j}
   +\frac1{2J^2}\log\qe_I\frac{\prod_{i\in I}D_i}{\prod_{j<m}D_j}.
\end{equation}

Let $[m]=\{0,\ldots,m-1\}$. The event that all indices in
$S\subset[m]$ are absent has probability
$\det(I-Q_S^*Q_S)=\det((I-QQ^*)_{S,S})$, by deleting these rows
before Cauchy--Binet and taking the two Schur complements of the
block matrix with identity diagonal and off-diagonal blocks $Q_S,Q_S^*$.
To identify the projection, put
\[
 B(w)=\prod_i\frac{w-a_i}{1-a_i w}=\sum_{j\ge0}\omega_j w^j,\qquad
 U_{ij}=\omega_{i-j}\quad(\omega_k=0\text{ for }k<0).
\]
For the unilateral
shift $V$ on square-summable sequences, $(V-aI)(I-aV)^{-1}$ is an
isometry: the inverse is the norm-convergent geometric series and
$\|(V-aI)x\|=\|(I-aV)x\|$. Its range has orthogonal complement the
kernel of $V^*-aI$, spanned by $(a^j)_{j\ge0}$. In the power-series
picture the range is closed (preimages of a convergent sequence
are Cauchy) and consists exactly of the functions vanishing at $a$.
Indeed the factor vanishes there; conversely, if $f(a)=0$, the
coefficient of $w^j$ in $f(w)/(w-a)$ is
$\sum_{k\ge0}a^k f_{j+1+k}$, by subtracting $f(a)$ termwise.
The coefficient vector is square-summable by norm convergence of
$\sum_{k\ge0}a^k(V^*)^{k+1}f$; multiplying by $1-aw$ gives the
required preimage. Dividing out one factor preserves the other distinct zeros; induction
therefore gives $I-QQ^*=UU^*$. For rows in $[m]$ only the first $m$
columns of $U$ occur.

Suppose $k-1\ge k^2L_*^2/4$. For $|w|=r<1$, the numerator over
$|1-aw|^2$ of
\[
 (1-a^2)/|1-aw|^2-1-2a\Re w+(r^2+k)a^2
\]
is $a^2[(2\Re w-(r^2+k/2)a)^2+k-1-k^2a^2/4]\ge0$.
Since $|(w-a)/(1-aw)|^2=1-(1-r^2)(1-a^2)/|1-aw|^2$,
arithmetic above geometric mean and $\sum_i a_i=0$ give
\[
 |B(w)|^2\le [r^2+(1-r^2)(r^2+k)v_*]^m,\quad
 b_r(x)=\log[r^2+(1-r^2)(r^2+k)v_*]-2x\log r .
\]
Each $b_r$ may be replaced by its affine upper estimate with intercept
rounded up and $\log r$ rounded down. For $i_1<\cdots<i_q$ in $S$,
scale the matrix entries to $r^{i-j}U_{ij}$. The squared row norms
are bounded by the circle mean of $|B|^2$ by orthogonality.
In a minor the sum of column indices is at least $q(q-1)/2$.
Undoing the scaling and summing squares shows that the probability
of simultaneously omitting these rows is at most
\[
 \exp\left(m\sum_{\ell=1}^q b_r((i_\ell-\ell+1)/m)\right).
\]
For disjoint blocks of omitted rows the full Gram determinant is at
most the product of the block determinants: successive projections
off all earlier rows give no longer residuals than projection only
within a block. In the dependent case the full determinant is zero.

\subsection{Bounds for the missing-degree contribution}
For each \emph{exact} missing set $S=[m]\setminus I$ use its
simultaneous omission probability as an upper bound. Each vacant
degree $i$ costs at most $D_m/D_i\le\exp(md(i/m))$ before charging
the distinct replacements, where
\[
 d(x)=(1-x)(1+\log\gamma)+x\log x,\qquad 0\log0=0.
\]
This follows by bounding $\sum_{j=i+1}^m\log(j/m)$ below by the
integral right-sum comparison. Each replacement $m+j$ contributes
at most $\gamma^j$ relative to $D_m$.

First use a common radius. Require $0<1+\log\gamma<1$,
$0<x_2\le x_0\le x_1\le1$ and
\[
 b_r(0)+d(0),\quad b_r(x_2)+d(x_2),\quad b_r(x_0),\quad d(x_1)
 \quad\text{all nonpositive}.
\]
Either take $y=0,x_*=x_0$, or take $y=x_2$ and treat rows $i/m\le y$
separately as singleton blocks. Their cost is nonpositive by convexity
of $b_r+d$ on $[0,x_2]$. In the latter case a second common radius
is allowed on the remaining rows, with affine bound $b$, $y<x_*<1$,
$b(y)+d(y)\le0$, $b(x_*)\le0$; in the first case use $b=b_r$.
The second squared radii tested are
$.45,.50,\ldots,.90,.92,.94,.96,.98$; keep only logarithm arguments
below one, taking $x_*$ at the zero of the affine bound and checking
the stated conditions.

Order the remaining $h'$ rows increasingly and put
$u=(\ell-1)/m$, $x=i_\ell/m\in[y+u,1]$.
The sequence $x-u$ is nondecreasing. Apply the joint omission bound
to its initial segment with $b(x-u)<0$, using at most one for the
remaining Gram determinant. The simultaneous log cost divided by
$m$ is bounded by the sum of $d(x)+\min(0,b(x-u))$.
On $[y+u,\min(1,x_*+u)]$ use convexity of $d(x)+b(x-u)$:
the left endpoint is nonpositive since $d(y+u)\le\max(d(y),0)$
and $b(y)\le0$; the right endpoint is nonpositive if it is 1,
and otherwise costs at most $d(x_*+u)$. Beyond it use convexity
of $d$ alone. If $x_*\ge x_1$ or $d(x_*)\le0$, all these costs
are nonpositive. Otherwise choose $1\ge M\ge d(x_*)$, $w=x_1-x_*>0$.
The chords to $x_1$ and then 1 bound the cost by $M(1-u/w)_+$.

Choose $0<c_0\le-\log\gamma$, $c_0<1$. Distinct replacements save
at least $c_0h'(h'-1)/2$ in the logarithm. For $0\le s\le M$ the
sum of the last row bounds is at most
$h's+mw(M-s)^2/(2M)+M$, by integrating the excess over $s$
and adding the first term for the left-sum error.
Set $s=Mc_0w/(M+c_0w)$ and use
$mh's-c_0(h')^2/2\le m^2s^2/(2c_0)$.
There are at most $2^m$ exact sets. The last term of
\eqref{eq:Q2-missing} is therefore at most
\[
 t^2\frac{M^2w}{4(M+c_0w)}+10^{-9},
\]
with zero fraction when $M=0$; the error is at most
$(1+1/2+\log2)m/(2J^2)$. Take the smaller of the valid bounds.

For the three-interval construction below we allow several radii
inside a single determinant. In addition to the given $r^2$ take
larger squared radii from $.35,.40,\ldots,.95,.98,1$, skipping
logarithm arguments exceeding one. Use the lower envelope
$\psi=\min_r b_r$ including $b_1=0$. It is concave, nondecreasing
and nonpositive. Insert the lines in decreasing slope order;
if the intersection with the last line is no later than that line's
start, remove the last line and retry. This removes only segments
which cannot minimize on the positive half-line, and each insertion
involves finitely many deletions. The circle coefficient bound gives
$|\omega_j|^2\le\exp(m\psi(j/m))$ simultaneously for all $j\ge0$.
For a minor with ordered columns $j_1<\cdots<j_q<m$, only permutations
with all differences $i_\ell-j_{\sigma(\ell)}\ge0$ contribute.
Swapping adjacent inverted columns preserves the sum of the two
differences and puts both new differences between the old ones.
Concavity cannot decrease their summed $\psi$. Sorting and using
$j_\ell\ge\ell-1$, then summing the squared determinants, gives
\[
 \det((UU^*)_{S,S})\le
 2^m(m!)^2\exp\left(m\sum_{\ell=1}^q
            \psi((i_\ell-\ell+1)/m)\right).
\]
Thus no orthogonality of rows scaled at different radii is required.

Put $u=(\ell-1)/m$, $x=(i_\ell-\ell+1)/m\in[0,1-u]$.
The $\ell$th replacement is at least $m+\ell-1$, of relative
log cost at most $m[u\log\gamma-(1+u)\log(1+u)+u]$ by integration
of $\log(1+s)$ below its right sum. Adding $m[d(x+u)+\psi(x)]$
gives $mQ_x(u)$ with
\[
 Q_x(u)=(1-x)(1+\log\gamma)+(x+u)\log(x+u)
                  -(1+u)\log(1+u)+\psi(x).
\]
For fixed $u$ this is convex in $x$ on each linearity interval.
At $x=1-u$ the vacancy and replacement costs are nonpositive;
at $x=0,u=0$ use the tested intercept condition. For fixed
$x\in[0,1]$ the derivative in $u$ is $\log((x+u)/(1+u))$, so $Q_x$
is nonincreasing and convex, with endpoints by continuity.
Consequently the maximum $Q(u)$ of zero and the values at all
interior breakpoints $0<x<1$ suffices, even including $x>1-u$.

At a breakpoint the second derivative is at most $(1-x)/x$, hence
$Q_x(u)\le Q_x(0)+u\log x+u^2(1-x)/(2x)$.
Take $u=n/200$, $0\le n\le32$, rounding up each coefficient of
$1,n,n^2$ to a multiple of $10^{-18}$ with upper logarithms.
Ignore breakpoints with nonpositive upper value at zero. Let $z_n$
be the maximum of zero and these bounds. Use the estimate only if
$z_{32}=0$, so the later values of $Q$ vanish. Convexity bounds
the integral by trapezoids and monotonicity bounds the left-sum
excess by $Q(0)\le1$. The last term of \eqref{eq:Q2-missing} is at most
\[
 t^2(2\textstyle\sum_{n=0}^{32}z_n-z_0)/800+10^{-9},
\]
since counting all $2^m$ sets and the determinant factors costs,
with the left-sum error, at most $(1+2\log2+2\log J)/(2J)<10^{-9}$.
Take the smaller complete bound, writing it as $\Pi t^2+10^{-9}$.
If the last test fails the fallback coefficient 1 cannot improve
the common-radius coefficient, which is at most $1/4$.

\subsection{Partition by the first two moments}
Fix a fine interval $[l,u]\subset(0,1]$, $l>H/(2\rho)$, and two
angular vectors $d,g$. The following alternatives together give one
bound on that entire interval.

If $|\mu|\ge\delta$ or $V\ge R$, subtract from
\eqref{eq:Q2-second} the quantity
\[
 \min\left\{(\rho l-H/2)l\delta^2,\
 \frac{r_0}{2}\left[\min_{\tau=l,u}\tau(2R-1)
          +\frac{B_1-d_1-H^2/(4l)}{r_0}\right]_+^2\right\}.
\]
Indeed the first condition leaves the negative square in $p_1=t\mu$,
and the second gives $p_2=t(2V-1)\ge t(2R-1)$ in the negative square
from completing the first even moment.

Otherwise $|\mu|\le\delta$, $V\le R$. Use one interval $[0,R]$ or
three consecutive intervals $[R_-,R_+]$ covering $[0,R]$, with the
same $\delta$ in all three. In the one-interval case $R_-=0,R_+=R$.
Write $R'=R_+<1/2$. A witness consists of
$\gamma,\delta,R',k,r,x_0,x_1,x_2$ in units of $10^{-5}$.
If $l_0$ is the left endpoint of the coarse interval containing this
fine interval, use $v_*=HR'/(l_0\gamma)$ and
$L_*^2=H(1+\delta)^2/(l_0\gamma)<1$ in the missing-degree test.
This is valid throughout because the centered second moment is at
most $R'$. Use the finer constants
\[
 c_*=\frac H{l\gamma},\qquad L_1^2=c_*(1+\delta)^2,\qquad
 w=\frac{c_*^2}{4},\qquad
 w_4=\frac{c_*^4}{8}\left(1+\frac{4L_1^2}{5(1-L_1^2)}\right).
\]
Set $S_j=J^{-1}\sum(y_i-\mu)^j$. The second-degree contribution in
\eqref{eq:Q2-missing} is at most $w(t+p_2)^2/4$, since
$S_2\le(t+p_2)/2$. The third is at most $c_*^3 S_3^2/6$.
For $j\ge4$ we have $|\sum a_i^j|/J\le c_*^2L_1^{j-4}S_4$,
so summing the geometric tail using $1/j\le1/5$ for $j\ge5$
gives at most $w_4S_4^2$. Now
\[
 S_4=A_4-\mu p_3+(6V-3)t\mu^2-3t\mu^4,\qquad
 S_3=p_3/4+(3/4-3V+2\mu^2)p_1.
\]
Thus $S_4-A_4\le|\mu p_3|$ and $S_4+A_4\le t(2R'+\delta)$,
whence $S_4^2\le A_4^2+(2R'+\delta)(p_1^2+p_3^2)/2$.
Put $\tau=w_4(2R'+\delta)/2$ and
$A_*=\max(3/4+2\delta^2,|3/4-3R'|)$. The certificate checks
\[
 c_*^3\left(\frac{A_*^2}{\rho-H/(2l)-\tau}
          +\frac1{16(r_0/3-\tau)}\right)\le6
\]
with both denominators positive. Weighted Cauchy--Schwarz therefore
absorbs the cubic term by the remaining odd squares after paying the
mean and the fourth-moment increment.

For clarity, let $D=2r_0-w$, $s=B_1-g_1-wt/2$, $v=B_2-g_2$,
$\theta=w_4/64$. Subtracting $g$ pointwise and completing the
squares leaves the following part depending on $p_2,p_4$:
\[
 \theta(3t+4p_2+p_4)^2
      -D(p_2+2s/D)^2/4-r_0(p_4+2v/r_0)^2/4 .
\]
Its supremum is $fW^2$ where
\[
 f=\frac{\theta}{1-\theta(64/D+4/r_0)},\qquad
 W=3t-8s/D-2v/r_0 .
\]
Indeed, first maximize in $p_4$, which replaces $\theta$ by
$\theta/(1-4\theta/r_0)$ and $p_4$ in the positive square by
$-2v/r_0$. The remaining negative square has coefficient in magnitude
$D'=D/4-16\theta/(1-4\theta/r_0)$ and center
$P(t)=(-2s+16fW)/D$. The tests $D>0$, $1-\theta(64/D+4/r_0)>0$
ensure both eliminations are valid. For three intervals subtract
$Z=D'[\min_{\tau=l,u}\{\tau(2R_--1)-P(\tau)\}]_+^2$, since the
argument is affine and $p_2\ge t(2R_--1)$. Otherwise set $Z=0$.
Thus the bound in this case is
\begin{equation}\label{eq:Q2-small}
 \begin{aligned}
 &(\varepsilon+e(g)-h/4)t+\sum_{j=2}^{30}
     \frac{j(B_j-g_j)^2}{2r_0}
       +wt^2/4+s^2/D+\Pi t^2+fW^2-Z+10^{-9}.
 \end{aligned}
\end{equation}

\subsection{Clipping on the short intervals}
A further alternative uses $t\le.18$, $R<1/4$ and $1/2\le A<1$.
Leave the large-moment case unchanged. In the small case apply
\eqref{eq:Q2-clip} and charge $H(y^2-A^2)_+/2$ in the angular
supremum. Write $V_G,\mu_G$ for the raw second moment and the mean
of the clipped spectrum. Then $V_G\le V$,
$|\mu_G|\le\delta+(1-A)R$ by $(|y|-A)_+\le(1-A)y^2$ on $[-1,1]$
(the difference factors as $(1-|y|)(A-(1-A)|y|)$ for $|y|\ge A$).
Use $T=A+\delta+(1-A)R$ instead of $1+\delta$ in both $L_*,L_1$.
The moment estimate from \eqref{eq:Q2-missing} also holds for repeated
clipped values: approximate the centered spectrum by distinct centered
points scaled slightly inward, retaining the two upper bounds on
$|a_i|$ and the average of $a_i^2$ by taking the perturbations
sufficiently small. Pass to the limit only in the upper bound for
the unitary integral, by continuity of the integral and the moments.
No probability law on coincident spectral values is needed. Then use
the odd moments of the original spectrum.

For the functions $g_A$ and $g_A^3-\lambda g_A$ with
$0\le\lambda\le3R<3/4$, the respective derivative-square bounds for
$\sum j^2q_j^2$ in the angle variable are
\[
 b=\min(1,1.3A),\qquad
 c_3=\min\{9/8,\ 1.3(9A^5/5+\max(0,9R^2A-6RA^3))\}.
\]
Indeed for the second function bound
$(4/\pi)\int_0^A(3x^2-\lambda)^2\sqrt{1-x^2}\,dx$
either by extending to 1, giving $9/8-3\lambda/2+\lambda^2\le9/8$
by $x=\sin\theta$, or by dropping the radical and maximizing the
quadratic at the endpoints of the $\lambda$ interval.
The jumps of the angular derivative total at most 6, and its
interior variation at most 10: on the active interval use
$|3x^2-\lambda|\le3$ times the variation of $\sin\theta$ (at most 2)
and integrate $6|x|\sqrt{1-x^2}$ over $[-1,1]$ for the other term.
Two integrations by parts thus bound the coefficient by $16/j^2$.
As $16t/N_o\le2.88\cdot10^{-6}$ and $b,c_3\ge.09$ by the tests,
the two absolute sums divided by $J$ are at most
$\sqrt b\,D_o,\sqrt{c_3}\,D_o$, respectively, where
$D_o=\sqrt{B_o/.99}+10^{-5}$.

Take $\lambda=3V_G-2\mu_G^2$ for the centered cubic sum, then
$\lambda=3V_G/2$ for the fourth moment. Both are permitted since
$\mu_G^2\le V_G$. With $S_4$ now centered at $\mu_G$ for $G$, we have
\[
 S_4\le A_4+|\mu_G|\,\left|J^{-1}\sum_i(4G_i^3-6V_GG_i)\right|
       \le A_4+4\sqrt{bc_3}\,D_o^2/t,\qquad
 S_4+A_4\le(1+T^2)tR .
\]
The last inequality uses $|G_i-\mu_G|\le T$ and the variance bound.
The total increment from the mean, cubic and fourth moments is
at most $qD_o^2$, since $2\sqrt{bc_3}\le b+c_3$, with the tested
\[
 q=Hb/(2l)+c_*^3c_3/6+2(b+c_3)(1+T^2)Rw_4\le.95.
\]
Consequently $qD_o^2-B_o+10^{-9}\le
.99q\,10^{-10}/(.99-q)+10^{-9}<2\cdot10^{-8}$.
Use \eqref{eq:Q2-small} with $Z=0$, $e(g;H(y^2-A^2)_+/2)$
in place of $e(g)$ and $2\cdot10^{-8}$ in place of $10^{-9}$.

\subsection{Assembly on complete intervals}
Use coarse intervals $[j/200,(j+1)/200]$, each containing 20 fine
intervals. For each of the three vectors $b$, the first three
variation estimates use their respective angular vectors through
$j=159$ and the zero vector thereafter; the second and third require
$2\rho l\ge H$ and $l\ge.252$, respectively. The direct clipped
estimate uses $9\le j\le158$ with $100A^2$ specified as an integer.
The one-interval, three-interval and short alternatives use respectively
$36\le j\le199$, $25\le j\le199$ and $18\le j\le35$, where the
corresponding witnesses are supplied.

In the certificate, number the plans from zero. Rows of \texttt{f.dat}
begin with $(\mathrm{plan},\mathrm{mode},j)$: modes $0,1,2$ correspond
in order to the three variation estimates and mode $3$ to the uncut
first-order estimate of Section~\ref{sec:Q3}. Rows of \texttt{poly.dat}
begin with $(\mathrm{plan},j,100A^2)$. The remaining entries in both
files are angular coefficients in units of $10^{-9}$.
For the one-interval, three-interval and short alternatives, respectively,
pair \texttt{w0.dat}, \texttt{w1.dat}, \texttt{w2.dat} with the
correspondingly numbered \texttt{dual0.dat}, \texttt{dual1.dat},
\texttt{dual2.dat}. Read the eight final witness entries as above;
the third entry of a short row specifies $10^5A$, and in a
three-interval row it is the zero-based subinterval index $0,1,2$. Each pair of angular vectors uses the
last 60 entries, divided by $10^9$, following four indexing entries
in the one-interval case and two otherwise. All the angular suprema
use the circle bounds in Section~\ref{sec:Q3}.

Every term quadratic and convex in $1/t$ is first bounded by its chord
in $1/t$. Write the resulting function as $a+b/t$. If $b\ge0$ take
the chord in $t$; otherwise take the tangent at $(l+u)/2$.
The remaining convex quadratics in $t$ use endpoint chords directly.
For a split into cases take the larger endpoint values over all
cases before interpolating; this dominates each case throughout.
Round the two endpoints upwards in units $1/P$, $P=10^{14}$.
Among complete alternative pairs choose one with smallest sum, never
the two separate endpoint minima. For the scalar $\qf$ start at zero
and accumulate successive increments rounded up with an extra $2/P$
each, using logarithms from 175-bit intervals with lower endpoints
rounded down to $10^{-32}$ (upper bounds by negating the lower bound
at the reciprocal). The padding exceeds the possible loss from
subtracting two such evaluations. Add these scalar ordinates and
take the concave majorant described in Section~\ref{sec:Q3}.

Thus for $0\le t\le s\le1$ the resulting $G(t)$ bounds the principal
column contribution together with the reference row sum, subject to
the scalar interpolation allowance $1/(2K^2)$, the integral and
Vandermonde errors displayed above, and the joint row correction of
Section~\ref{sec:Q3}. This applies to every allocation of the principal
rows and columns at the fixed plan; no assumption on their moments
remains.
\endgroup
\section{The error minors and exclusion in the intermediate range}\label{sec:Q3}
\begingroup
\newcommand{\qceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\qfloor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\qex}{\mathbb E}
\newcommand{\qtr}{\operatorname{tr}}
\newcommand{\qosc}{\operatorname{osc}}
\subsection{First-order columns and Taylor remainders}
Keep the row order of Section~\ref{sec:Q2}. We use natural logarithms, divided by $J^2$ within a
group and by $NJ$ for the full determinant. Recall that
\[
 c=.07,\quad C=c^2/.087,\quad h=.06078^2/.0568,\quad
 \rho=.99999999,\quad r_0=.9999994,\quad P=10^{14}.
\]
Write $sJ$ for the group size, $tJ$ for the number of principal columns,
$m=vJ$ for the number of first-order columns and $(z-v)J$ for the number of remainders, so $t+z=s$.
Here $v$ denotes the proportion $v_1$ of Section~\ref{sec:Q2}, not the derivative index. Fix the
column weight
$W(y)=hy^2/2+\sum_{j=1}^{30}b_jT_{2j}(y)$ for the whole matrix.

At each nonzero centre $z_l=2l/19$ use the circle of radius $1/19$. These circles may touch but
contain no other pole. Expand the residue sums of Section~\ref{sec:Q2} by rows,
using the circle integrals justified in Subsection~\ref{sub:12.5}. The local multipliers are constant in the
integration variable, so for the first-order minor one can take $\xi$ out by columns and $z_l$ out by
rows. For the points $\zeta_i$ on the chosen circles put $X_i=c\Re\zeta_i$ and
$Y=\operatorname{diag}(y_i)$. The exponential determinant is bounded in modulus by
\[
 |\Delta(\zeta)\Delta(y)|\prod_{k<m}\frac{(cJ)^k}{k!}\,
 \qex \exp\{J\qtr(XUYU^*)\}.
\]
Indeed, after multiplication by the Vandermondes the identity in Subsection~\ref{sub:12.6} is entire,
first in one coordinate and then in each of the others; take absolute values inside the integral. The
term $-\log 2$ per degree from $\Delta(y)$ combines with the factorial: for $w=k/J$ the resulting
logarithm divided by $J$ is at most
\[
 w(1+\log(c/(2w)))\le .035e^d-dw \qquad(d\in\R),
\]
by minimizing in $d$, with value zero on the left at $w=0$. We shall expand $\Delta(\zeta)$ in a
monic basis, using each degree exactly once.

\begin{lemma}\label{lem:Q3clip}
Let $g_A(y)=\max(-A,\min(A,y))$, $1/2\le A\le1$, $p=259/500$, $N_0=10^6$,
$p_j=J^{-1}\qtr T_j(Y)$, and
$B=\sum_{j\le N_0,\ j\ \mathrm{odd}}\rho^jp_j^2/j$. For $m\ge N_0$,
\[
 J^{-2}\log\qex e^{J\qtr(XUYU^*)}-B
 \le J^{-1}\sum_i\{H_p(v,A|X_i|)+c(|y_i|-A)_+\}
 +3\cdot10^{-7}v\,\mathbf1_{A<1},
\]
where
\[
 H_p(v,x)=
 \begin{cases}
 x-v/(4p),& v\le2px,\\
 px^2/v,&v>2px .
 \end{cases}
\]
For $0<m<N_0$ add $v^2/(4p)$ to the right of the inequality.
\end{lemma}
\begin{proof}
The cosine coefficients $q_j$ of $f(\theta)=g_A(\cos\theta)$ vanish for even $j$ by reflection. For
odd $j$,
\[
 |q_j|\le4/j^2,\qquad
 \sum_{j\ \mathrm{odd}}j^2q_j^2\le
 D=\frac4\pi\int_0^A\sqrt{1-x^2}\,dx=q_1\le\min(1,1.3A).
\]
Indeed $f'$ vanishes at the endpoints and has total variation at most two, including both jumps, so
integrate twice by parts. The sine coefficients of $f'$ are $-jq_j$; integrating the square of the
difference from any finite orthogonal projection gives the second bound. Substitution on the interval
where $f'=-\sin\theta$ gives both integral formulas, and the inscribed regular dodecagon gives
$\pi>40/13$. The absolutely convergent series equals $f$: the continuous difference has all Fourier
coefficients zero, hence its normalized circular convolution with $n^{-1}|\sum_{k<n}e^{ik\theta}|^2$
vanishes. The kernels are nonnegative of mass one and are $O(1/n)$ off every neighbourhood of zero,
so the convolutions converge uniformly to the difference.

For $S=\sum_{j\le N_0,\ j\ \mathrm{odd}}q_jp_j$ and $G_A=g_A(Y)$ this gives
\[
 |J^{-1}\qtr G_A-S|\le4v/N_0,\qquad
 S^2\le \frac{B}{.99}\min(1,(2D^2+D)/3)\le\frac{2A^2B}{.99}.
\]
Here $\rho^{N_0}\ge.99$ by Bernoulli's inequality. Apply Cauchy--Schwarz and use $j\le j^2/3$ for
$j\ge3$; finally $(2\cdot1.3^2+2.6)/3<2$. The tail vanishes for $A=1$.

For real diagonal $T$ with $|T_i|\le|X_i|$, the unitary matrix has squared moduli with all row and
column sums one. Thus
\[
 \qtr(XUYU^*)\le\qtr(TUG_AU^*)+
 A\sum_i|X_i-T_i|+c\sum_i(|y_i|-A)_+.
\]
For $m\ge N_0$ apply Section~\ref{sec:Q2} to $G_A/A$ and $AT$. With $\bar T=m^{-1}\qtr T$, the
normalized logarithm for the first term is at most
$\bar T J^{-1}\qtr G_A+(pA^2/m)\sum_i(T_i-\bar T)^2$.
Since $\bar TS-B\le 2A^2\bar T^2/(4\cdot.99)\le pA^2\bar T^2$ and
$4cv/N_0\le3\cdot10^{-7}v$, the remaining minimum per coordinate is that of $pu^2/v+|x-u|$ at
$u=\min(x,v/(2p))$, $x=A|X_i|$, taking $T_i$ of the sign of $X_i$. This is $H_p$. For smaller $m$
take $T=0$, using $x-H_p(v,x)\le v/(4p)$. Repeated eigenvalues cause no difficulty by continuity.
\end{proof}

Empty minors have determinant one. Since $\sum m\le N$, the total small-dimension allowance is below
$10^6/J<1/P$ after normalization, also when averaging bounds for the same minor. Choose $e$ majorizing
$c(|y|-A)_+-\sum d_jT_{2j}(y)$ on $[-1,1]$, with $3\cdot10^{-7}$ added for $A<1$. Completing squares
in the even moments, using $\rho^{2j}\ge r_0$ for $j\le30$, gives the scalar contribution
\begin{equation}\label{eq:Q3side}
 (e-.1085-h/4)v+
 \sum_{j=1}^{30}\frac{j(b_j+\mathbf1_{j=1}h/4-d_j)^2}{2r_0}.
\end{equation}
Indeed $y^2=(1+T_2(y))/2$ and each remaining negative square has coefficient at least $r_0/(2j)$ in
modulus. The offset $.1085$ is restored in the angular term. The certificate checks
$e-.1085-h/4\ge-.127$. At each knot fix the cutoff $A$ and dual vector
selected for $z$ and use them already at $v$, even if $v$ lies in another
cell. The function $H_p$ is convex nonincreasing in $v$ and $-v\partial_v H_p\le
x/2\le.035$ here. Thus replacing $v$ by $z$ in \eqref{eq:Q3side} and in the $vJ$ first-order angular
terms costs at most $(.127+.035)(z-v)$, since $v\int_v^z du/u\le z-v$ for $v>0$.
Only the affine scalar and the first argument of $H_p$ change, not the row count.
For $m=0$ retain the nonnegative constant in \eqref{eq:Q3side}; there are no
first-order angular terms to evaluate.

After removing $W$ and disregarding the pole factors, each remainder costs at most $.18-2E$ in units
of $J$. For each of the three weights, $c(20/19)y-W(y)+21/10240<.18$ at $y=k/1024$, $0\le k\le1024$;
the derivative has modulus below $2.1$ by $h+\sum(2j)^2|b_j|<2$. Give the remainder rows the unused
degrees so that all degrees $0,\ldots,zJ-1$ occur once. With a common subtraction $-E_0z$, $E_0\le
E$, $2E-E_0\ge1.27$, the remaining cost per remainder is at most $.18+.127+.035-1.27<-.927$. One may
take $E_0=E$.

\subsection{Separate bounds for the poles and the degrees}
For a positive centre set $I=(j,q)$, $j=2,4,\ldots,18$, $\zeta=(j+e^{i\theta})/19$, $q=\cos\theta$.
The angular grid consists of the 61 distinct numbers $\pm(1-(k/30)^3)$, $0\le k\le30$. Reflection and
conjugation cover negative centres. Put $\gamma_{Il}=-\log|\zeta-z_l|$. The paired mean
$\gamma^*_{Il}=(\gamma_{Il}+\gamma_{I,-l})/2$ is nonnegative. In fact for $\zeta=x+iy$, $\tau=z_l^2$,
the square
$|\zeta^2-\tau|^2=(x^2+y^2)^2-2\tau(x^2-y^2)+\tau^2$
is convex in $x^2$ on $[0,1-y^2]$. The endpoint values $(\tau+y^2)^2$ and $1+\tau(\tau-2+4y^2)$ are
at most one since $|y|\le1/19$ and $\tau\le(18/19)^2$. With superscripts $+,-$ on logarithms denoting
upper and lower bounds, set
\[
 \gamma^-_{Il}=\max\left(0,P^{-1}\qfloor{-(P/4)\log^+\bigl(|\zeta-z_l|^2|\zeta+z_l|^2\bigr)}\right).
\]
Let $\bar F_I$ vanish at zero and have slope on the interval of activity $|l|\le k$ equal to the
upper-rounded average of $\gamma_{Il}$ over those $2k+1$ indices, using $\log^-$ of the squared
distances and rounding up to $P^{-1}\Z$.

At the length knots $s_i$ of Section~\ref{sec:Q2} write $\varphi_i$ for the linear hat functions. Put
\[
 D_{iI}(r)=\bar F_I(s_i)-
 \begin{cases}
 \sum_l\gamma^-_{I,|l|}U_{il}(r),&\text{modified path},\\
 \bar F_I(r),&\text{original path},
 \end{cases}
 \qquad A_i(r)=\max_I(D_{iI}(r)-L_{iI}).
\]
Here $r=s-j'/J$ for row $j'$, and the $L_{iI}$ are arbitrary fixed offsets.
To see why the bound works, keep the angle fixed first. On an original path
$\bar F_I(s)-\bar F_I(r)$ bounds the integral of the active average on $[r,s]$. Interpolation of
$\bar F_I(s)$ is exact because the knots include every change of activity. If $r\ge R_i$ at all
contributing knots then $\sum_l\gamma^-_{I,|l|}Y_l(r)\le\bar F_I(r)$, so the same bound applies; a
signed difference for $r>s_i$ is used only in this interpolation. Otherwise $r$ lies below both
neighbouring lengths by the restriction on $R_i$. At each modified knot take an upper bound for the
entire pole sum and a lower bound for the remaining part; at an original knot integrate the upper
average on $[r,s_i]$. This proves the interpolated bound by symmetry and linearity of the paths. The
discrepancy in the actual counts costs at most $19\cdot40\cdot3$ in unnormalized logarithm per row,
since $|\gamma_{Il}|<3$. The extra factor $(\zeta-a_{j'})^{-1}$ has modulus at most 19.

Put $Q=1900000$. In \texttt{root.dat} match each block by its header,
not by position: the header lists $Qs_i$ followed by $10^9 f_{ik}$ on the
original offset grid. For each numerator on the original degree grid below,
the next corresponding row gives that numerator and 39 root weights in units
of $10^{-8}$. For $i=10,\ldots,20$ replace the block by the data in
\texttt{joint.dat}. Its first three integers per row are $Qs_i,QR_i,Qr$.
The next ten encode $U_{i0}$ and the nine paired sums $U_{il}+U_{i,-l}$, all multiplied
by $100Q$. They are followed by $10^9 f_{ik}$ at $r=r_k$ and the 39 integer root weights
described below. The joint data at $i=10,\ldots,20$
start at zero and are completed by the original values at $R_i$ and thereafter. Coordinatewise
monotonicity, nonnegativity, total $r$ and the endpoint conditions are checked at every breakpoint,
which suffices by interpolation. Before $R_i$ use just the listed path
knots, since the modified path is affine between them; at $R_i$ revert to
the original path and include its subsequent activity breaks. Other knots
use the original path throughout. For prescribed numbers
$10^9f_{ik}$ in integer units use
\[
 L_{iI}=\max_k\{P^{-1}\qceil{P D_{iI}(r_k)}-f_{ik}\}.
\]
The maxima defining $A_i$ are recomputed; no majorization by $f_{ik}$ is required. Each $A_i$ is
nonincreasing and convex between successive path and activity breaks as a maximum of affine
functions. Use chords on these intervals. Hence the sum over any $zJ$ rows is bounded by taking the
last $zJ$ rows.

For a pair of roots $\pm d/38$, $0\le d\le38$, its mean logarithmic modulus is
\[
 \frac14\log\frac{(1+u^2+2uq)(1+u'^2+2u'q)}{19^4},
 \qquad u=j-d/2,\quad u'=j+d/2 .
\]
This is concave where finite. Take the tangent at each angular interval midpoint, rounding endpoint
values up and using the larger adjacent value at a common endpoint; call the result $b_{Id}$. This
also bounds singular endpoints. For degree $k$ put $w=k/J$. The 39 nonnegative weights $v_{iwd}$ sum
to one and are recorded in units of $10^{-8}$. Interpolate $wv_{iwd}$, not $v_{iwd}$, keeping weights
fixed beyond the last prescribed knot. At a given $s$ take the hat average of these weights before
forming the monic polynomial. Use $\lfloor k\sum_i\varphi_i(s)v_{iwd}/2\rfloor$ copies of pair $d$,
putting all remaining roots at zero. Since $|\zeta|\le1$ and $-12<b_{Id}<1$, rounding the
multiplicities costs at most $2\cdot39\cdot12=936$ per row. This comparison uses the finite tangent
values, not lower bounds on the actual logarithms. The triangular change from powers to these monic
polynomials preserves the Vandermonde.

Fix the actual length $s$, the circle points and a degree permutation. The normalized
logarithm of the first-order trace integral less the odd energy, and the remaining even
moment contribution after extracting the column weights, do not depend on the cutoff $A$
or the even dual vector. For each knot we may therefore bound these same quantities
with its own cutoff and dual and take the hat-weighted sum of the bounds.
In contrast, the root logarithms are bounded by the weighted sum above for a
\emph{single} monic polynomial per degree with averaged root counts. The pole bound too
holds only after interpolation: an individual signed difference with $r>s_i$ need
not bound the actual pole sum. Combine these three weighted sums before splitting off
the offsets $L_{iI}$ and taking separate maxima. This gives for each $i$ the degree bound
\[
 B_i(w,z)=\max\left\{\max_I L_{iI}-.927,\
 .035e^d-dw+\max_I\left(L_{iI}+.1085+H_p(z,A|X_I|)
 +w\sum_{\ell=0}^{38}v_{iw\ell}b_{I\ell}\right)\right\},
\]
where $X_I=c(j+q)/19$ and $d$ now parametrizes the factorial bound. For an interior angle, the true
negative logarithms of pole distances are convex in $q$ and $H_p(z,A|X_I|)$ is convex in $q$; use
their chords and the root tangents. At the same endpoint subtract $L_{iI}$ from the pole contribution
and add it to the degree contribution before taking the two maxima. The first alternative covers
remainders. Thus the ordering for the poles can be independent of the degree permutation. The bounds
for the different length knots concern the same minor, not different choices of its actual rows.

\subsection{Certified interpolation of the two minor bounds}
Use $K=4000$, $M=20000$. For the group bounds a lower logarithm is obtained by taking the lower
endpoint of a 175-bit interval logarithm and rounding down to $10^{-32}\Z$; for an upper logarithm
negate the lower logarithm of the reciprocal. The successive differences of the principal primitive
in Section~\ref{sec:Q2} are rounded upwards with $2/P$ added per cell to cover endpoint evaluation.

Here are details of the angular maximizations for both minors. Put $\vartheta=2\arccos|y|$, so that
$T_{2j}(y)=\cos(j\vartheta)$. Write $\cos\vartheta=\pm(1-u^2)/(1+u^2)$ and take $u=k/2048$, $0\le
k\le2048$, with both signs. Each of $|\vartheta'|,|\vartheta''|$ is at most two by the double-angle
formula. Thus the second derivative of $\cos(j\vartheta)$ is bounded in modulus by $6j^2$. A function
with second derivative bounded by $D$ differs from its chord by at most $D$ times the squared
interval length divided by eight, by comparison with the two quadratics of curvature $\pm D$ through
the endpoints. Hence $j^2/2048^2$ suffices here. For the cutoff terms use the two smooth branches
separately before taking the maximum. The extra bounds are $.022/2048^2$ for $.087(y^2-A^2)_+/2$ and
$.07/2048^2$ for $.07(|y|-A)_+$, using $y^2=(1+\cos\vartheta)/2$ and $|y|=\cos(\vartheta/2)$.

Round the cosine recurrence down to $10^{-15}\Z$ at each step. The error from one step propagates
after $k$ further steps with multiplier
$\sin((k+1)\vartheta)/\sin\vartheta$, by the recurrence, with continuous endpoint values. Its modulus
is at most $k+1$ by the geometric sum of unit complex numbers. Summation gives error $\le j^2
10^{-15}$. On rounding down further to $10^{-10}\Z$, add the corresponding absolute coefficient sum
times $10^{-10}$. For the linear cutoff use $T=10^{10}$ and the coarse integer $a$ for
$\cos\vartheta$; then
$(1+\lfloor\sqrt{\lfloor(T+a+2)T/2\rfloor}\rfloor)/T$ bounds $|y|$ above. For the quadratic cutoff
use $(T+a+2)/(2T)$ for $y^2$. In the uncut maximization one may evaluate a coarse maximizer on the
finer grid and retest all points whose coarse upper bounds reach this attained value; all other
points are dominated. The recurrence error is added separately. Integer coefficient vectors in units
$10^{-9}$ have absolute sum at most $8\cdot10^8$, so the coarse products including the cutoff fit
below $2^{63}$ in modulus.

For the pole bound interpolate the maximum at the prescribed breaks on the $1/M$ mesh; on cells
containing a break in their interior use the upper left value throughout. The original degree grid
has numerators
$0,1,2,4,8,\ldots,160,180,200,400$ over 400 (multiples of four from 4 to 160). The original offset
samples use this list without the numerators 1 and 400; the original pole grid adds the activity
breaks to those samples. The joint degree data are supported on a subset of the degree grid. Round up
the affine degree expressions there and at 1, then interpolate upwards. Evaluate the angular maximum
at these grid points and $z=k/100$, $0\le k\le100$. Interpolate to the $1/K$ degree mesh, using on
each fine cell one fixed factorial line, chosen from $d=-3.50,-3.49,\ldots,3.50$ by its midpoint
value. Take the maximum with the remainder floor at both ends. These operations majorize the degree
function by convexity on each such interval. For \eqref{eq:Q3side} the vector may depend on the plan,
$A\in\{.50,.55,\ldots,1\}$ and $\lfloor200z\rfloor$ on half-open cells below $.8$; thereafter use the
zero vector. For $A<1$ the rows of \texttt{side.dat} begin with
$(100A,\mathrm{plan},j)$, $j=\lfloor200z\rfloor$, followed by the 30 coefficients in
units of $10^{-9}$; for $A=1$ use mode $3$ of \texttt{f.dat}.
Endpoints of a chosen cell use that cell's vector.

In the following integrals and oscillations let $A_i,B_i$ denote the resulting upper
interpolants, not the original functions. Use affine interpolation on each integration
mesh cell, except for the constant left value on a pole cell with an interior break.
Use the respective one-sided values at shared boundaries. For the degree term, interpolate
each fine cell's two endpoint ceilings linearly between adjacent coarse $z$-lines.
The ceilings are checked to be nonincreasing in $z$ at each endpoint, so the larger
of the two values on the lower line and the smaller on the upper line enclose the
whole cell by linear interpolation. Trapezoids in the integration variable are thus
exact before upward rounding. In units of $J^2$ the row and degree sums are bounded,
up to the discretization below, by
$\int_0^z A_i(r)\,dr+\int_0^z B_i(w,z)\,dw$.
On a cell $n/K\le z\le(n+1)/K$ use trapezoids in the integration variable and chords in $z$ on the
complete intervals up to $n/K$, since the degree interpolant is affine between coarse $z$-lines. For the last interval write
$\lambda=Kz-n$. For an integrand bounded between $a$ and $b$ on that interval and the relevant
parameter range, the difference of its integral over the initial fraction $\lambda$ and $\lambda$
times its full integral is at most $\lambda(1-\lambda)(b-a)/K$, by comparing the averages of the two
pieces. For a varying parameter use the joint range. Explicitly, bound the partial integral by the
mixture of the two endpoint partial integrals. The lower endpoint contributes at most
$(1-\lambda)\lambda b/K$, while completing the upper endpoint integral subtracts at least
$\lambda(1-\lambda)a/K$. Thus add $(\qosc A_i+\qosc B_i)/(4K)$ at both ends, taking the degree range
over both bounding $z$ grid lines. Choose one cutoff for both ends by minimizing their sum after
adding \eqref{eq:Q3side}. Cumulative integer sums are checked by multiplying the largest absolute
summand by their length; the affine products use interval lengths at most $K/2$ in mesh units, with
$11P(K/2)<2^{63}-1$.

Raise each shared endpoint to the larger adjacent bound. In increasing abscissa order remove a middle
vertex whenever the successive slopes fail to decrease, replacing the two segments by their upper
chord. Round resulting slopes upwards to $P^{-1}\Z$ and check monotonicity and domination at every
vertex. This produces concave majorants $G$ for the principal contribution (including the primitive)
and $H_i$ for the error contribution. The resulting expression before the prefix correction is
\begin{equation}\label{eq:Q3pair}
 G(t)+\sum_i\varphi_i(s)H_i(z)-E_0z,\qquad t+z=s .
\end{equation}
At an empty group of either kind a nonnegative completion-of-squares bound can be retained.

\subsection{A single prefix for arbitrary row subsets}
Choose $h_0$ from $.300,.340,.370,.390,.405,.414$, and set $b=\min(h_0,s)$, $n=bJ$. All these lengths
in rows are integral. Recall the row vectors
$V(X)=((CJ)^{k/2}X^k/\sqrt{k!})_{k\ge0}$ and write $w_j$ for their divided differences at
$a_0,\ldots,a_j$ in the prefix. Put $P_j(X)=\prod_{k<j}(X-a_k)$.

\begin{lemma}\label{lem:Q3prefix}
If $D_n$ is the volume of all $n$ prefix vectors and $X=\operatorname{diag}(a_0,\ldots,a_{n-1})$, then
\[
 D_n^2=\prod_{j<n}\frac{(CJ)^j}{j!}\,\qex e^{CJ\qtr(XUXU^*)},\qquad
 \operatorname{vol}(w_i:i\in S)\le D_n\prod_{j<n,\ j\notin S}\|P_j^\flat\|
\]
for every subset $S$, where $(\sum c_k X^k)^\flat=(c_k\sqrt{k!}/(CJ)^{k/2})_k$. Empty volumes and
products are one.
\end{lemma}
\begin{proof}
For distinct nodes the triangular divided-difference map has diagonal entries $1/P_j(a_j)$, so the
Gram determinant is divided by the Vandermonde squared. Apply Subsection~\ref{sub:12.6}. On a fixed
enclosing circle the vector series converges uniformly in norm, and the contour formula for divided
differences from the partial fractions of Subsection~\ref{sub:12.5} and the compact unitary integral pass continuously to coincident nodes. The pairing of
$w_i$ with $P_j^\flat$ is the divided difference of $P_j$. If $j>i$ all poles cancel, if $j=i$ only
$(X-a_i)^{-1}$ remains, and if $j<i$ the rational function decays as $O(X^{-2})$ at infinity. Thus
the pairing is $\mathbf1_{i=j}$. When adjoining a missing $w_j$ its orthogonal residual pairs to one
with $P_j^\flat$, so its length is at least $\|P_j^\flat\|^{-1}$. Multiplying these length bounds
proves the assertion.
\end{proof}

Every full layer contains zero and pairs of opposite nodes; a partial layer in order of increasing
modulus has at most one unmatched nonzero node. The mean of their squares is at most
$4\cdot9\cdot10/(3\cdot361)<1/3$, since removing the largest moduli cannot increase the mean. With
$u=|X|^2$ each pair contributes at most $(u+a^2)^2$ to $|P_j(X)|^2$ and the unpaired term at most
$2(u+a^2)$. The arithmetic--geometric mean inequality gives $|P_j(X)|^2\le2(u+1/3)^j$. Angular
averaging eliminates unequal powers, and integration against $CJ e^{-CJu}\,du$ gives precisely the
squared coefficient norm, since the $k$th moment is $k!/(CJ)^k$ by successive integration by parts.
Translating $u$ by $1/3$ and extending the resulting integral to zero gives
\[
 \|P_j^\flat\|^2\le 2e^{CJ/3}j!/(CJ)^j,\qquad
 \log\|P_j^\flat\|\le J(C/6-r(j/J))+2\log J,
 \quad r(x)=x(1+\log(C/x))/2,\quad r(0)=0 ,
\]
using $\log j!\le j\log j-j+1+\log j$ for $j\ge1$. If $j\le CJ$, use $2(1+u)^j$ instead. After
multiplication by $e^{-CJu}$ this is at most two on $[0,1]$, and thereafter has logarithmic
derivative at most $-CJ/2$. Hence $\log\|P_j^\flat\|\le2\log J$ in this case.

Recall that $R(\lambda)=C/2$ up to $C$ and $r(\lambda)$ thereafter. Relative to charging $R$ for
selected rows and subtracting the full prefix saving, each omitted prefix row costs
$R(j/J)+J^{-1}\log\|P_j^\flat\|$. Apart from $2\log J/J$ this is bounded by $\delta=.029$ up to $C$
and by $C/6$ thereafter. Set aside the $2\log J$ allowance per row in unnormalized
logarithms and replace the penalties by these bounds. Put $T=h_0+.012$.
If all the relaxed omission penalties are first included, selecting a
prefix row contributes $R$ less its penalty, at least
$\min(C/2-\delta,r(h_0)-C/6)>R(T)$, verified by interval logarithms for the six choices. Nonprefix
rows have nonincreasing value $R$. In a selection maximizing this relaxed sum over
$tJ$ rows, an omitted prefix row precludes selecting any row at $\lambda\ge T$, by exchange.
If there is such an omission, all selections and the omitted prefix rows thus lie among
at most $JT$ positions, and there are only $zJ$ omissions in total. Hence in a maximizing
selection the number of omitted prefix rows is at most $J\min(z,(T-t)_+)$; no such
restriction is imposed on arbitrary minors. Now bound the sum of $R$ by its first
$tJ$ values, independently of the last $zJ$ rows used for the pole estimate.

On a length cell $[u,v]$ require
\begin{equation}\label{eq:Q3slopes}
 G'_-(T)-\max_i H'_{i,+}\bigl(\lfloor K(u-T)_+\rfloor/K\bigr)+E_0>\delta
\end{equation}
over hats with support meeting its interior. By concavity, increasing $t<T$ to $\min(T,s)$ in
\eqref{eq:Q3pair} increases it by at least $\delta\min(z,T-t)$, since $s-t\ge(u-T)_+$ throughout.
Thus the maximum without omissions already covers their penalties. The certificate checks the
existence of a choice even for the smallest energy used. A single such choice must govern both the
saving and the associated rotation and recovery costs.

\subsection{The signed prefix correction}
The logarithm of the factorial product in Lemma~\ref{lem:Q3prefix}, divided by $2J^2$, is at most
$\int_0^b r(x)\,dx+2/J$, by $\log j!\ge j\log j-j$ and variation below two. Before the rotation term
the saving is the nondecreasing function
\[
 K_0(b)=\int_0^b(R-r)=
 \begin{cases}
 Cb/2-b^2(3/2+\log(C/b))/4,&0<b<C,\\
 C^2/8,&b\ge C,\\
 0,&b=0.
 \end{cases}
\]
Here $K_0$ denotes only this function. From here on $p_l=H_l/L$ denotes the
physical height, not a cosine moment. Let $M_j(s)$ be the mean of $z_l^{2j}$ on the active set,
right continuous, and put
$m_j(s;w)=w^{-1}\int_{s-w}^s M_j(y)\,dy$ for $0<w\le s$, taking zero for the empty prefix. Each full
layer gives exactly its contribution to this integral with $w=b$, in units $J^{-1}$ before division
by $b$. The last incomplete layer has no larger average than the whole layer. Thus $\qtr X^{2j}\le
bJm_j(s;b)$, $j=1,2$, even for one row, and $|\qtr X|\le1$ by pairing. Both means increase weakly
with $s$ for $w=\min(s,h_0)$, by averaging a nondecreasing function over a growing initial or sliding
interval.

On $[u,v]$ let $a=\min(h_0,u)$, $d=\min(h_0,v)$, $\mu_2=m_1(v;d)$ and $\mu_4=m_2(v;d)$, where
subscripts on the left denote the actual powers. The first two estimates of Subsection~\ref{sub:12.8}
bound the logarithm of the rotation factor divided by $2J^2$ by either $Cd \mu_2/2$ or $C^2\mu_4/2$,
up to $100/J$; the trace term is at most $C/(2J)$ for $bJ\ge1$. For $a\ge.03$ also use either
\[
 y=3C/a+10^{-12}\quad\text{or}\quad
 y=8i^2 C/(361a)+2\mu_4(C/a)^2+10^{-12},
 \qquad
 U_3=-\frac{C^2\mu_2^2(1+10^{-12})}{2y^2}(\log(1-y)+y)
\]
when $y\le.85$, where $i$ is the largest active absolute index on the cell interior.
Indeed for $V=\qtr X^2$, $\tau=\qtr X$, $\sigma=CJw$, $0\le w\le1$, the first choice uses
$(1-n^{-2}-3\sigma/n)n\langle D_1\rangle_\sigma\le V^2+3|\tau|V$
from Subsection~\ref{sub:12.8}. For the other use the elimination of Section~\ref{sec:Q2}, with
spectral radius at most $2i/19$ and fourth mean at most $\mu_4$. The factor multiplying $n\langle
D_1\rangle_\sigma$ is then
$1-2(2i/19)^2\sigma/n-2/n^2-2\mu_4(\sigma/n)^2$, with right side $V^2+2|\tau|V+2\tau^2V/n$. Since
$w^2\le w$, both reciprocal factors are at most $(1+10^{-12})/(1-yw)$. Insert these bounds in $(\log
F)'=(\tau^2+\sigma\langle D_1\rangle_\sigma)/n$ for the rotation integral $F(\sigma)$. The integral
$\int_0^1 w/(1-yw)\,dw=-(\log(1-y)+y)/y^2$ gives $U_3$; the terms additional to $V^2$ are at most
$4n$, hence contribute less than $100/J$ since $n\ge.03J$ and $1-y\ge.15$. Use the least applicable
bound.

\subsection{The diagonal factors after reordering}
Let $\mathcal B(u)=\sum_l z_l^2Y_l(u)$ and
$B(\lambda)=\mathcal B(s)-\sum_l z_l^2U_l(s-\lambda)$; denote by $B_0$ the original path, with $Y$ in
place of $U$. Both are nondecreasing and 1-Lipschitz because the coordinate increments are
nonnegative and sum to the argument increment. On $[s_i,s_{i+1}]$ put $R_*=\max(R_i,R_{i+1})$. The
paths agree for $\lambda\le s-R_*$ and at $\lambda=s$; on the remaining part both belong to
$[\mathcal B(s)-\mathcal B(R_*),\mathcal B(s)]$.

For $\lambda\ge h_0$ the small-circle numerator and the diagonal recovery factor cost respectively at
most
\[
 \frac{C^2 B(\lambda)}{2\cdot361\,\lambda^2},\qquad
 \frac{C^2 B(\lambda)a_j^2}{2(\lambda^2-C^2)}
\]
in logarithm divided by $J$, up to $10^4/J$. Indeed put $V=\lambda/C$ and pair opposite nodes in the
numerator polynomial of Section~\ref{sec:Q2}. For $\zeta=x+iy$ on a small circle and $t=z_l^2/V^2$,
$|1-t\zeta^2|^2=(1+ty^2)^2+tx^2(t|\zeta|^2+ty^2-2)\le(1+t/361)^2$.
For recovery use $-\log(1-u)\le u/(1-u)$ at $u=z_l^2a_j^2/V^2$. At most nine factors are unmatched,
each with absolute logarithm below one; the discrepancy of at most 40 per node is covered by the
stated error.

In summing recoveries one may integrate against $dB(\lambda)$ instead of the discrete mass $a_j^2/J$.
Indeed the cumulative masses differ by at most $760/J$ on grid points and $761/J$ between them. On
$\lambda\ge.300$ the weight $B(\lambda)/(\lambda^2-C^2)$ has supremum at most 12 and total variation
at most 24 by monotonicity of its two factors in opposite directions. Summation by parts therefore
costs less than $10^5/J$ after normalization. On the original path
$B_0(\lambda)/\lambda=m_1(s;\lambda)$ and $B'_0(\lambda)=M_1(s-\lambda)$ almost everywhere. Both
increase weakly with $s$, and the first decreases weakly in $\lambda$. For the upper end $v$ of a
length cell cut $[h_0,v]$, if nonempty, at $v-S(p_i)$ and multiples of $1/32$. On each resulting
interval $[w,t]$ bound the integral by
\[
 \frac{C^2}{2}m_1(v;w)\log(t/w)
 \left(\frac1{361}+
 \frac{M_1(v-(w+t)/2)}{1-(C/w)^2}\right).
\]
The midpoint samples a constant part of $M_1$.

For the increment from reordering, set
$D(r)=(\mathcal B(r)-\min_{k=i,i+1}\sum_l z_l^2U_{kl}(r))_+$.
Then $B-B_0\le D(s-\lambda)$ and $B^2-B_0^2\le2\mathcal B(s_{i+1})D(s-\lambda)$. For $R_*>0$
integrate the difference of the terms $BB'/(\lambda^2-C^2)$ by parts on $[s-R_*,s]$. The boundary
terms cancel, leaving $(B^2-B_0^2)/(\lambda^3(1-(C/\lambda)^2)^2)$. Cut $[0,R_*]$ at the breaks of
both paths and of $\mathcal B$. On $[v,w]$ in this partition, $D$ is a maximum of affine functions,
so use the mean of its endpoint values. With $l_0=s_i-w\ge.415$, the additional charge is at most
\[
 \frac{C^2}{2}(w-v)\frac{D(v)+D(w)}2
 \left(\frac1{361l_0^2}+
 \frac{2\mathcal B(s_{i+1})}{l_0^3(1-(C/.415)^2)^2}\right).
\]
The unmodified diagonal costs and the rotation bound are deducted from the lower bound
$K_0(\min(h_0,u))$ on $[u,v]$. Take the largest signed difference among choices satisfying
\eqref{eq:Q3slopes}, even if negative. The last reordering charge is accounted for separately.

\subsection{Integration over group lengths}
Write $H=\sum_l p_l^2$, $A_2=H/19$. The group-length density
$\beta(s)$ equals $19/(2i+1)$ while $|l|\le i$ are active, since $dS/d\nu=-1/\beta$. For a group
function $f$ replace
\[
 \frac{J^2}{NJ}\sum_{v=0}^{H_0-1}f(S(v/L))
 \quad\text{by}\quad \frac{2}{A_2}\int_0^1\beta(s)f(s)\,ds.
\]
Indeed $N=(HL^2+19L)/2$ and $J=19L$. We quantify the error of this replacement at the end of the
subsection.

Subdivide each of the twenty hat intervals into sixteen equal parts. At a refined knot fix its
interpolated error function $H_*$ and define
\[
 \mathcal M_*(s)=\max_{t+z=s,\ t,z\ge0}(G(t)+H_*(z)-E_0z).
\]
Here $s$ is still variable. Between refined knots first express the error function as a convex
combination for fixed $t,z$, then move the maximum inside that combination to get an upper bound. For
each fixed knot merge, in decreasing order, the slopes of $G$ and those of $H_*$ decreased by $E_0$.
This gives the slopes of $\mathcal M_*$: any selected segment can be preceded by all earlier segments
of its own list without decreasing the value, and the last selected segment may be fractional. The
initial value is $G(0)+H_*(0)$. For a slope at position $j$ (starting at zero) integrate the ramp
$\min((s-j/K)_+,1/K)$ against the refined hat times $2\beta$. Splitting at both ramp ends gives a
piecewise quadratic integrand, integrated exactly. On the initial run of equal weights it suffices to
check the two boundary comparisons between the last selected and first unselected slopes of opposite
lists, ignoring missing neighbours; merge the rest individually. The weights are nonnegative, with
total hat mass $2p_0$ (height $p_0=1.31520$) and total ramp mass $A_2$, since $\int 2\beta s\,ds=2\int S(\nu)\,d\nu=A_2$.
For the prefix correction split each activity interval into 128 equal parts, rounding the signed
saving down after multiplication by its $2\beta$-mass and $P$.

The column adjustment $\qex(W-W_*)$ is computed on the 38 oriented strips of Section~\ref{sec:Q1}.
Integrating $y^{2k}$ first across the strip gives the difference of the two endpoint powers $2k+1$
divided by $2k+1$ and the absolute transverse slope. The mean of an affine function to power $m$ with
endpoints $u,v$ is $(v^{m+1}-u^{m+1})/((m+1)(v-u))$ for $u\ne v$ and $u^m$ otherwise. Apply this on
every linear piece and use $T_{2j+2}=2T_2T_{2j}-T_{2j-2}$; the zeroth moment checks total mass one.

For the discretization, each concave majorant has slopes below six in modulus and the tabulated $E_0$
lies in $(0,3)$. Thus the merged slopes have modulus at most nine. The grid bounds at zero give
initial absolute values below 100, so on a refined interval the variation after multiplication by a
linear hat is below 500; the combined bound over 320 intervals is below $2\cdot10^5$ (on each
interval the two hat derivatives have opposite signs, so their joint contribution to variation is at
most twice the largest absolute value of the merged functions). Each of the 1280 prefix pieces has
absolute value below 100 by the displayed bounds and $\int_{.3}^1\lambda^{-2}\,d\lambda<3$, and the
reordering bound is constant on each length interval after summation. A left sum of mesh $1/L$
differs from the integral by at most variation divided by $L$, plus endpoint contributions for
partial cells. In $r,w$ the piecewise bounds have absolute values at most 20 on at most $20000+4000$
cells, giving error at most $10^6/J$ by the same argument. Including normalization, the linear
logarithmic errors and endpoint terms, $10^{15}(1+\log J)/L$ suffices. The separate charge for
reordering, the principal primitive chord bound $1/(2K^2)$ and the rounding allowance is at most
$39997795/P$: sum the displayed reordering increments with weights $2\beta(s_i)(s_{i+1}-s_i)$, add
$p_0/K^2$ with the same height $p_0$, divide by $A_2$, round upwards to $P^{-1}\Z$ and add $10^5/P$.

\subsection{Comparison of physical and continuous columns}
Henceforth put $K_0=.804718956218$, $\alpha_0=.481211825060$. Use the physical
block $i$ and direction $\varepsilon$ as a pair. Only the translations and oriented coordinates use
$e=\varepsilon i$; the widths and grids use $i$. For example the widths for $(-9,+)$ and $(9,-)$ are
respectively zero and $.10$. Write
\[
 q=h_i/H_i,\qquad u(t)=1-t+(q-t)_+,\qquad
 0\le t\le1-q,\qquad s=w_0-f_{i,\varepsilon}(t),\quad |w_0|\le u(t)/2 .
\]
Each direction has area $\int u=1/2$. At line parameter $t'=k'/H_i$ there are $M'=H_i u(t')$
consecutive integers centred as near to $-\varepsilon H_i f_{i,\varepsilon}(t')$ as parity permits.
The line mass within the block is $2u(t')/(H_i+1)$. In each complete run of $2B_0$ lines assign to
the $B_0$ lines of each direction successive intervals of length $2/H_i$ in that run. Then
$|t-t'|\le2B_0/H_i$. As $|u'|\le2$ on each piece, the total absolute mass discrepancy on complete
runs is at most $(8B_0+4)/H_i$, using also $u\le2$ for the denominator change. Each unfinished end
costs at most $8B_0/H_i$ on either side. Thus per block the unmatched mass is at most
$(24B_0+4)/H_i<1.3\cdot10^{-9}$, and averaging the blocks preserves this bound.

Retain the same smaller mass proportionally on each paired line and interval. Draw $t$ with density
proportional to $u(t)$ there, and independently choose $\zeta$ uniformly on $[0,1)$. Use discrete
index $j=\lfloor M'\zeta\rfloor$ in increasing order and continuous offset $w_0=\varepsilon
u(t)(\zeta-1/2)$. At $t'$ replacing $\zeta$ by $(j+1/2)/M'$ costs at most $1/(2H_i)$ in the
transverse coordinate, and rounding the centre costs at most another $1/(2H_i)$. The half-width and
centre slopes are bounded by 1 and 2 respectively. The alternating horizontal enumeration differs
from $\varepsilon k'/2$ by at most $B_0+1$, giving
\[
 |d/L-\varepsilon p_i t/2|\le3B_0/L,\qquad
 |w/L-\varepsilon p_i s|\le6B_0/L+2/L .
\]
For any unmatched discrete point use its own line and the midpoint quantile to verify the domain
bounds, charging its mass separately.

For the physical columns, with $\Theta=n\alpha-\kappa-a\ell$, recall the identities
\[
 .14Ly=\log\beta(x)+(i+9)\Theta/a,\qquad
 \widehat K=(k-(i+9)/a)/L,
\]
\[
 \frac{\log|\beta^*(x)|-18\ell}{L}
 =2\kappa k/L+2i\ell/L-.14y+(i+9)\Theta/(aL).
\]
With step $d_0$ the model for $\varepsilon\widehat K$ is $p_i(t+s)-e/(38K_0\mu)+\eta'_e$.
Since $1/\mu=500/343+38K_0d_0/10^5$ and $\eta'_e=\eta_e+ed_0/10^5$, the step cancels here, but not in
$2e/(19\mu)$ in the conjugate coordinate. Substituting $m,k$ from Section~\ref{sec:Q1} gives
coefficients $2K_0-3\alpha_0$ and $K_0-2\alpha_0$ in the numerator of $y$. Replacing $\alpha,\kappa$
costs at most $2\cdot10^{-11}$ there since $|d|/L<1$, $|w|/L<3$; the integer translations contribute
separately, and $|\ell/L-1/(19\mu)|<10^{-13}$. With $b=1.01\cdot10^{-11}\ge B_0/L$, valid absolute
errors are
\[
 \begin{aligned}
 d_y&=(3b|2K_0-3\alpha_0|+(6b+2/L)|2\alpha_0-K_0|+2\cdot10^{-11}+10/L)/.14,\\
 d_k&=12b+5\cdot10^{-12}+22/L,\qquad
 d_x=2K_0d_k+.14d_y+2\cdot10^{-11}.
 \end{aligned}
\]
These are below $.25,.13,.26$ in units of $10^{-9}$, respectively. All domain checks reduce to the
endpoints of both widths on each trapezoid by affinity.

For unmatched mass the principal Chebyshev argument is bounded by $6(2.4\cdot4+.5)<100$, giving
positive inverse hyperbolic cosine at most six. The conjugate arguments before scaling are bounded by
100, so a scale at least $10^{-12}$ gives at most 34. The two conjugate degrees are each at most
$1.4L$, with additional cost at most $9\cdot10+10$ before division by 19. The ordinary bound at five
is at most $45\cdot1.61/19$ and $|W|<1$. Thus 200 per side in normalized units suffices, or
$520\cdot10^{-9}$ in all. The projection alternatives at five use their own allowances.

On matched mass the principal argument error $6(2.4d_k+.5d_y)<10^{-6}$ is covered by the lowered
thresholds, without differentiation at the inverse hyperbolic cosine cutoff. From $|\sin(j\theta)|\le
j|\sin\theta|$ we have $|W'|\le h+\sum(2j)^2|b_j|<2$. Including the ordinary positive-part bound gives
$2d_y+9\max(d_x,1.61d_k)/19<100\cdot10^{-9}$.
The conjugate affine and vertex errors cost at most
$1.4\cdot6(9\cdot1.2\cdot1.85+5)+140<1000$ in units of $10^{-9}$ before division by 19, already
covered by the conjugate estimate. The projection coordinate error is at most
$.14d_y/.48+(3+.81/.48)d_k+4\cdot10^{-11}<10^{-8}$.
The two quadratic Vandermonde errors total at most $10^{-8}$ after normalization: the two disjoint minor sizes
$m_0,m_1$ in a group satisfy $m_0^2+m_1^2\le n_v^2\le J n_v$ and $\sum_v n_v=N$.

Expansion at both real places, assignment to three classes, the monic determinant and the remainder
permutations admit the bound $(N!)^6 9^N$ terms, by allowing a full permutation for each determinant
or subdeterminant expansion and two independent class assignments. Its normalized logarithm is below
$(18\log L+3)/J$ since $N<L^3$. The remaining linear Vandermonde, circle, root and pole terms cost at most
$(19+19+936+19\cdot40\cdot3)/J$. The first $19/J$ pays for
$19(m_0+m_1)$ per group since $m_0+m_1\le n_v$. The radius $1/19$ in
the normalized circle integral cancels the factor $19$ from the last pole.
The second $19/J$ covers the logarithms of at most $18$ circle choices per
error row and the factor $19$ in each principal row norm. For the conjugate squared mesh down to scale $10^{-12}$ there are at
most $8\cdot10^{13}$ intervals per direction, with leading-term error at most $(34+5\cdot28+1)/L$
each, hence at most $3\cdot10^{16}/L$ for both directions. Block weight errors total at most $38/L$.
Since $L>2^{530}$, we may allow $200\cdot10^{-9}$ each for expansion, row discretization and column
changes, and $500\cdot10^{-9}$ further for the model. In units of $10^{-9}$ the total is
$100+520+10+3\cdot200+500=1730$. This does not reduce the separate allowances for the Chebyshev
thresholds, the estimates at five, the conjugate bound, local primes or Laurent powers.

\subsection{Combining the bounds for each exponent pair}
Use reduced exponents $a,b$, $g=a-b$, residue $r\in\{0,-3,3\}$ and the prescribed witness consisting
of a step $d_0$, a weight plan $i\in\{0,1,2\}$ and a choice of estimate at five. The checks concern
this particular witness; optimality is unnecessary. Set
\[
 u=500/343+38K_0d_0/10^5,\quad \mu=1/u,\quad
 E=\frac{g-10^{-8}}{19(19\mu+10^{-10})},\qquad
 e_j=\frac{j-10^{-8}}{19(19\cdot.68+10^{-10})},\quad 312\le j\le436.
\]
Check $E\ge e_{312}>1.27$ in each case, not merely $g\ge287$. The three pairs
$(1365,953),(1386,971),(1400,989)$ outside the narrower step range use only $d_0=0$, plan 2 and the
ordinary estimate at five. The zero-step coordinates coincide with those of Section~\ref{sec:Q1}
throughout $313\le a\le1400$, $287\le g\le415$. The $k$-coordinate cancellation leaves the term $4K_0
e d_0/10^5$ in the oriented conjugate coordinate.

Use energy $\lfloor Pe_j\rfloor/P$ at grid knot $j$. Let $I_{ij}$ denote the hat integral of the
merged upper bounds with weight $2\beta$ in units $P^{-1}$, i.e., $P$ times the integral before
division by $A_2$. Let $D_{ij}$ denote the sum of the rounded signed prefix savings in the same
units. For the three plans define the integer entries
\[
 \begin{aligned}
 M_{ij}&=\qceil{(I_{ij}-2939918422252)/A_2+P\qex(W_i-W_*)}+2540176002,\\
 D'_{ij}&=\qfloor{(D_{ij}+53801467515)/A_2}+2500774907-100000 .
 \end{aligned}
\]
For $e_j\le E<e_{j+1}$ take $M_i(E)$ by linear interpolation of the two $M$ values with weight
$(E-e_j)/(e_{j+1}-e_j)$ on the right; take $D'_i(E)=D'_{ij}$. Beyond $e_{436}$ use the last entries,
including equality. Indeed before the signed subtraction each maximum is a supremum of affine
nonincreasing functions of the energy. The positive weighted sum is convex nonincreasing, so downward
rounding at the knots and interpolation give an upper bound. Condition \eqref{eq:Q3slopes} holds at
the actual energy for the choice at the left knot; no better right-hand saving is interpolated.

For the final addition write $X=X_0$ for the Laurent correction of
Section~\ref{sec:Q1}, not the model coordinate $X_m$, and use
\[
 Y=\frac{2\sum_l l^2p_l^2}{361H},\qquad X=\frac{\sum_l\sigma_l^2}{361H},\qquad
 \theta^+=\frac1{57H}\sum_{l\ne k}
 (3p_l w_{lk}^2-2w_{lk}^3)\log^+(2|l-k|/19),
 \qquad w_{lk}=\min(p_l,p_k).
\]
These final upper logarithms can be obtained by writing $x=2^j y$, $1\le y<2$, $|j|\le40$, and using
$2\sum_{k=0}^{33} t^{2k+1}/(2k+1)$, $t=(y-1)/(y+1)$, also for $\log 2$. The omitted tail is at most
$3\cdot3^{-69}$ by the geometric series. Since $41\cdot3\cdot10^{25}<3^{69}$, rounding the combined
approximation down to $10^{-25}\Z$ and adding $2\cdot10^{-25}$ gives an upper bound; subtracting
$10^{-25}$ instead gives a lower one. The scaled upper distance term rounds up to $-25754278784206$.

Let $\mathcal L(a)$ be the scaled local bound away from five, including its own $10000$ allowance,
and use the recomputed ceiling $\mathcal U_{d_0}$ from Section~\ref{sec:Q1},
not the comparison value $u_{d_0}$. In the ordinary case take $\mathcal J$ from
\[
 (0,-1851424195,-271757171401,-746243790313,-1216475619970)
\]
at index $\ord_5(a)=0,\ldots,4$. For the integral projection with $\ord_5(a)\le1$ use the
corresponding entry for $r=-3,0,3$ in
$(14591550477859,14465406062315,14384078114286)$ minus $14597638902494$. For the refined projection
use $14588880687720-14597638902494$ only at $r=-3$, $\ord_5(a)=1$. These alternatives subtract the
lower bound for the baseline, not its upper bound. They are not added to one another.

In units of $P^{-1}$ the combined upper bound before the final reserve is the ceiling of
\begin{equation}\label{eq:Q3total}
 \begin{aligned}
 &\mathcal L(a)+\mathcal J+14597638902495-8714826141989
      +P\theta^++P(Y-X)u+10000\\
 &\quad+\frac{2939918422252+53801467515}{A_2}
      +\frac{20121180208944+\mathcal U_{d_0}}{19}
      +M_i(E)-D'_i(E)+1000000+1 .
 \end{aligned}
\end{equation}
The two offsets over $A_2$ exactly compensate the shifts in $M$ and $D'$. Only $W_*$ is charged
outside $M$. The displayed $10000$ is for the Laurent correction, and
$2540176002-2500774907+1000000=40401095\ge39997795$ covers the reordering and interpolation terms.
The last unit covers small dimensions. The conjugate estimate replaces the entire conjugate
contribution, so there is no second recovery subtraction.

The finite check matches the shared integer data for the strips, weights, translations and conjugate
bounds before combining entries. It enumerates the prescribed pairs and checks that the required
triples are exactly their Cartesian product with $\{0,-3,3\}$, without duplication. For the $2357$
pairs, hence $7071$ triples, the largest ceiling in \eqref{eq:Q3total} is $-340571127$, attained for
all three residues of $(1259,890)$, with $P\theta^+$ kept rational through the addition. The uniform
reserve of $3000\cdot10^{-9}$ exceeds $1730\cdot10^{-9}$ and leaves an upper bound of $-40571127/P$.

Consequently, under the intermediate-range hypotheses of Section~\ref{sec:P}, the spectral input and
the local and determinant bounds of Sections~\ref{sec:Q1} and~\ref{sec:Q2}, each of these triples
contradicts the nonnegative normalized norm remainder of Section~\ref{sec:Q1}. Removing these pairs
and the $23154$ positive-slope pairs from $85003$ leaves $59492$: $18466$ with both exponents odd and
$41026$ with odd difference. Adjoining respectively the separate $2584$ and $171$ pairs of
Section~\ref{sec:P} gives $21050$ and $41197$ pairs for the two subsequent sieves.
\endgroup
\section{A height bound when both reduced exponents are odd}\label{sec:O}
\begingroup
We work with $F_n=w^A+s w^B$, $s=\pm1$, where $A,B$ are odd,
$(A,B)=1$ and $7\le B<A<15B$. There is no restriction on the prime
factorization of $w=x^q$, including when $q>1$. In particular the
passage to coprime exponents does not discard any of the lifts in
Subsection~\ref{sub:1.1}. Put $L=\lg(5w)$, $k=\lceil\lg L\rceil$.
We use $L\le n+3$ and $k<2^{28}$, from the recurrence and
$n<3\cdot2^{210100012}$ in Sections~\ref{sec:1} and~\ref{sec:13}.

\begin{proposition}\label{O:height}
For the following two families of pairs the bound is $k<k_0$, hence
$n<2^U$, where $U=k_0+\lceil\lg A\rceil$.
Membership is specified by the first two columns of
\path{reports/pairs/keys.in} and \path{reports/even_sieve/short_keys.tsv},
respectively, in the extracted certificate. All paths in this section
are relative to \path{audit/} after extraction by \path{verify.sage}. The long parameters come from
the data block of \path{reports/even_native/odd_degree.sage}.
The following ranges are bounds, not membership tests.
\begin{itemize}
\item Short family: $2584$ pairs with $75\le A\le355$;
$k_0=\lceil32004A/1613\rceil$.
\item Long family: $18466$ pairs with $173\le A\le1365$;
$k_0=N-\lceil\lg A\rceil$, where $N$ is taken from the row for $A$
in the table of $562$ parameter choices in the arithmetic certificate.
\end{itemize}
For each parameter choice the height proof applies to every $B$ as above,
without any modular or sign exclusion. The two pair sets are disjoint;
their sets of first coordinates need not be.
\end{proposition}
We first bound a lattice determinant, then choose a single set of
columns. For the shorter argument it suffices to propagate vanishing in
one variable. For the longer one we keep track of a second order of
differentiation, first in rectangles and then in triangles. Both
arguments end with the same determinant.

\subsection{The quadratic extension and the local indices}\label{O:local}
Put $l=(A-B)/2$, $\tau=(-1)^n$ and
\[
 H(X)=X^B(X^l+s)^2+4\tau/5,\qquad
 H'(X)=X^{B-1}(X^l+s)(AX^l+sB).
\]
The reciprocal polynomial of $5H$ is Eisenstein at $5$. At every
real critical point $H$ has sign $\tau$: the nonconstant part is
either zero or has modulus
\[
 (1-b)^2 b^{2b/(1-b)}\le ((1-b)/(1+b))^2<4/5,\qquad b=B/A>1/15,
\]
by $\log b\le b-1$ and $e^b\ge1+b$. Thus the odd-degree polynomial
has exactly one real root $T$ (consider the extrema between consecutive
roots). In an extension take $X=-Y=\sqrt T$; all conjugates satisfy
$|X|<1.5$, since $|X|^B(|X|^{2l}-1)\le2/\sqrt5$. Set
\[
 K=\Q(T),\qquad z=5\sqrt{w^2-T}>0,\qquad E=K(z),\qquad E'=E(\sqrt5).
\]
The identity $N_{K/\Q}(z^2)=5^{2A}H(w^2)=5^{2A-1}L_n^2$ for the Lucas
number $L_n$ shows that $z^2$ has nonzero nonsquare norm. Thus $E/K$
is quadratic with involution $\iota$, and the real place splits. Write
\[
 d=2A=[E:\Q],\quad d'=[E':\Q]\le2d,\quad p=(A+1)/2,\quad
 D=2A+6,\quad r=p+1=D/4.
\]

Let $\Delta$ denote absolute discriminant. Multiplying the derivative
at the roots gives
\[
 |\disc H|=(4/5)^{B-1+l} A^A\prod_{t^l=-sB/A}|H(t)|
 <2(4/5)^{A-1}A^A .
\]
Indeed $(B,l)=1$, so the nonconstant terms in the last product are
equally spaced on a circle, and the product is at most
$(4/5)^l+((1-b)^2 b^{2b/(1-b)})^l$. Start with
$1,5T,\ldots,5T^{A-1}$; for $i\ge l$ replace $5T^i$ by
$5T^{i-l}(T^l+s)$ and for $i\ge p$ divide this replacement by $2$.
At $5$ the equation forces $v_5(T)<0$, hence $v_5(T)=-1/A$, so
there is a unique prime of residue degree one. At $2$, with
$v_2(2)=1$, either $v_2(T)=2/B>0$ and $i-l\ge(B+1)/2$ for columns
divided by $2$, or $T$ is a unit and $v_2(T^l+s)=1$. Integrality
elsewhere follows from the equation. The resulting lattice in
$\OO_K$ has index $h$ with
\[
 \lg(h^2\Delta_K)<V=(A-1)(1+\lg5)+1+A\lg A,
\]
by the triangular change of determinant $5^{A-1}2^{-(A-1)/2}$.

For a prime $\mathfrak p$ of $K$ write $e,f$ for its ramification
index and residue degree, $\delta$ for its relative discriminant
exponent in $E/K$ and $t_{\mathfrak p}=v_{\mathfrak p}(z^2)$.
Over an odd prime $P$, removing square powers of a uniformizer from
the radicand and using the resulting quadratic basis gives
$\delta\le(t_{\mathfrak p}\bmod 2)$ (least nonnegative residue).
The contribution at $5$ is thus at most $\lg5$. Elsewhere a nonzero
contribution requires $T\mapsto w^2$. As in Subsection~\ref{sub:7.2},
the characteristic polynomial of multiplication by $T$ on
$\OO_K\otimes_{\Z}\Z_{(P)}$ reduces to $H\bmod P$ (here $5T$ is
integral and $P\ne5$). Its roots count each residue embedding
$e$ times, by filtering the residue
algebra by prime ideal powers; $T$ need not generate the residue field.
If just one embedding gives this value, $f=1$ and the norm identity
gives $t_{\mathfrak p}=2v_P(L_n)$. If two embeddings do, they agree
on the lattice above but not on $\OO_K$, so $P\mid h$. The multiplicity
is at most two: at a root $T(T^l+s)\ne0$ modulo $P$, so $P\mid ABl$
precludes a repeated root by coprimality, and otherwise the last
derivative factor has simple roots. All these odd primes other than
$5$ therefore contribute at most $2\lg h$.

Group the residue embeddings over $2$ by the image $\xi$ of $T$.
At $0$ the multiplicity is $B$ and $B\mid e$, so there is at most
one embedding. At $1$ there are at most four, since
$\sum_{\mathfrak p\mid2} f v_{\mathfrak p}(1-T)=v_2(H(1))\le4$.
For other images $\xi^l=1$, $\xi^B\ne1$. The reduction of
$((T^l+s)/2)^2$ is $\xi^{-B}\notin\F_2$; thus the reduction of
$(T^l-1)/2$ is not in $\F_2$ either. Set
\[
 y=2/(T^{(B-1)/2}(T^l+s)),\qquad y^2=-5\tau T.
\]
It follows that $v_2(y^{2l}-1)=1$, since multiplication of $T^l$ by
the odd integer $(-5\tau)^l$ changes the indicated half-difference
modulo $2$ by an element of $\F_2$. Write $l=2^j l'$ with $l'$ odd;
$\bar y^{l'}=1$. Squaring doubles $v_2(u-1)$ if it lies in $(0,1)$
and gives valuation at least $2$ if it is at least $1$. Hence
$v_2(y^{l'}-1)=2^{-j-1}$ and $2^{j+1}\mid e$, exhausting the
multiplicity of $\xi$ in $H\bmod2$. Each such image occurs just once.
In particular $\sum_{e\ {\rm odd}} f\le5$ above $2$. For
$a_f=\lg((2^f+1)/(2^f-1))$ we obtain
\[
 \sum_{\mathfrak p\mid2} a_f<10.2+.01A:
\]
the first two images cost at most $5a_1$, and for the others there
are at most $(2^f-2)/f$ ideals for $f=2,3,4$, while
$a_f<.02f$ for $f\ge5$ and $e\ge2$.

Also $\sum_{\mathfrak p\mid2} f t_{\mathfrak p}\le4$. In fact for
even $w$, or odd $w$ and a difference, $4\mid F_n$, so
$v_2(L_n^2)=2$. For odd $w$ and a sum, $F_n=2u$ with $u$ odd and
$5u^2+\tau\equiv6$ or $4\bmod8$. Put $\Theta=5(w+y)$; then
$\Theta^2-z^2=25(2wy+(1-5\tau)T)$ is divisible by $2$ locally.
For a uniformizer $\pi_{\mathfrak p}$, the second element of the local
full-rank pair $1,(\Theta+z)/\pi_{\mathfrak p}^{\lfloor e/2\rfloor}$ has
integral trace and norm. The discriminant of this pair has exponent
$2e+t_{\mathfrak p}-2\lfloor e/2\rfloor$, exceeding $\delta$ by twice
the local index exponent by the squared change of determinant. Thus
$\delta\le e+t_{\mathfrak p}+[e\text{ odd}]$, with even difference.

In the group $\mathcal V_0$ of Subsection~\ref{sub:6.6} of relative
norm-one units $x/\iota x$ with $x$ a unit above $2$, impose
$v_2(\eta-1)\ge1/2$ everywhere above $2$ on the quotient $\eta$.
Let $I$ be the subgroup index. By Subsection~\ref{sub:6.8} the index is
one locally if $\delta\ge e$, and otherwise the local logarithmic index
is at most $f\lceil(e-\delta)/2\rceil+\lg(1+2^{-f})$. Twice the
ceiling is at most the unused margin in the preceding discriminant
bound. With $c_K=\prod_{\mathfrak p\mid2}(1-2^{-f})$, the tower
formula of Subsection~\ref{sub:6.7}, $\sum ef=A$ above $2$ and
$5+4+\lg5<12$ give, for $u>1$,
\begin{equation}\label{O:cost}
 \lg I-\lg c_K+\tfrac u2\lg(\Delta_E/\Delta_K)
 \le\tfrac u2(V+A+12)+10.2+.01A .
\end{equation}

Project the logarithms to one place from each pair above infinity,
including the specified real embedding, with weights $1,2$ for real
and complex places, using $\lg$. The omitted coordinates are the
negatives of the retained ones. By Subsection~\ref{sub:6.6} this gives
a lattice $\Lambda$ of rank $p$. Its minimum nonzero sup norm is
greater than $1.4$: otherwise $\eta^2-\eta^{-2}$ is nonzero and has
absolute norm at least $4^{2A}$ since $v_2(\eta^4-1)\ge2$. The two
real embeddings each give modulus at most $2^{2.8}$ and the others
at most $2^{1.4}+2^{-1.4}<2^{1.7}$, a contradiction.

\subsection{A covolume estimate with a smoothed prime sum}\label{O:volume}
Take $a_*=12$ in the short family and $20$ in the long family, and set
\[
 j=\lfloor\sqrt{3a_*A}\rfloor+1,\quad
 u=1+1/j\le1.02,\quad v=2u-1,\quad \lambda=1/(2a_*\log2).
\]
Use the completed functions of Subsections~\ref{sub:6.4} and~\ref{sub:6.5},
writing $s$ temporarily for a complex variable. Both
$D_K(s)=\Delta_K^{s/2}G_K(s)Z_K(s)$ and $H_{\rm rel}=D_E/D_K$
are invariant under $s\mapsto1-s$, with $s(s-1)D_K$ and $H_{\rm rel}$
entire. Here
\[
 G_K(s)=\pi^{-s/2}\Gamma(s/2)((2\pi)^{-s}\Gamma(s))^{p-1},
 \qquad \det\Lambda\le2I(\log2)^{-p}H_{\rm rel}(1)
\]
by the volume calculation before (C) in Subsection~\ref{sub:6.6},
with one real place of $K$.

For $1-u\le\Re s\le u$ put
\[
 C_y(s)=\frac{\cosh((s-1/2)y)}{\cosh((u-1/2)y)},\qquad
 B_\chi(s)=\sum_{\mathfrak p}\sum_{m\ge1}
 \frac{\chi(\mathfrak p)^m C_{m\log Q}(s)}{m Q^{mu}},
 \qquad Q=N\mathfrak p ,
\]
where $\chi$ denotes either the splitting character $\chi_0$ of
Subsection~\ref{sub:6.5} (including the factors at primes dividing
$\mathfrak m$) or the constant $+1$.
We have $|C_y|\le1$; even on a slightly wider strip the series is
dominated by the corresponding series with $u-\epsilon>1$. At either
edge its real part is the logarithm of the modulus of the Euler
product on the right edge at the same ordinate. Applying the rectangle
argument of Subsection~\ref{sub:6.5} to $H_{\rm rel}e^{-B_{\chi_0}}$,
bounding the gamma factors by their defining integrals on the right
and reflecting on the left, gives
\[
 H_{\rm rel}(1)\le(\Delta_E/\Delta_K)^{u/2}G_K(u)\exp B_+(1).
\]
The real factor is at most $1$ by the derivative bound below, and each
complex factor is at most $(2\pi)^{-u}$ by integrating the tangent
bound on $t^{u-1}$ at $1$ against $e^{-t}$.

For $x>0$ define
\[
 J_x(s)=\int_0^\infty(1-C_y(s))e^{-xy}\frac{dy}{y},\qquad
 \mathcal J(s)=
 \begin{cases}0&\text{short},\\
 \sum_{i=0}^{63}J_{u+i}(s)&\text{long}.\end{cases}
\]
The numerator is locally $O(y^2)$ at zero; the tail decays exponentially
also in a small neighborhood of the strip, allowing differentiation.
Splitting at $1/(2+|s|)$ and using the quadratic estimate below this
point gives $O(1+\log(2+|s|))$ growth on the strip. Differentiating in
the ordinate and integrating back gives boundary real part
$\tfrac12\log(1+(\Im s)^2/x^2)$. Also $J_x(u)=0$ and
$-1/x\le J'_x(u)\le0$. Now apply the same comparison to
\[
 s(s-1)D_K(s)\exp\{-B_+(s)-J_u(s)-J_{u-1}(s)+(p-1)\mathcal J(s)\}.
\]
The two negative $J$ terms cancel the growth of the linear factors;
in the long case $\Gamma(s+64)=\Gamma(s)\prod_{i<64}(s+i)$
absorbs the positive terms. Thus the boundary modulus is bounded by
the value at $u$. Multiply by $\exp(\epsilon(s-u)^2)$ on rectangles,
send the height to infinity and then $\epsilon$ to zero. The real
logarithmic derivative from the left at $u$ is nonnegative. Combining
the Euler derivative with $B'_+(u)$ gives
\[
 \mathcal D=\sum_{\mathfrak p}\sum_{m\ge1}
 \frac{2(\log Q)Q^{-mu}}{1+Q^{-mv}}
 \le\tfrac12\log\Delta_K+G'_K(u)/G_K(u)+(p-1)\mathcal J'(u)+2/u+2j .
\]
Indeed $1+\tanh((u-1/2)m\log Q)=2/(1+Q^{-mv})$.
For $\psi=\Gamma'/\Gamma$, integrating the tangent bound for $\log$
under the gamma density of mean $t$ gives $\psi(t)\le\log t$.
The recurrence therefore gives
\[
 \psi(u)\le7\log2+2/128-\sum_{i=0}^{127}1/(1.02+i)<-.5.
\]
The real logarithmic derivative is at most
$(.51-1-\log\pi)/2<-.8$ by $\psi(u/2)=\psi(1+u/2)-2/u$
and $\log(1.51)-2/1.02<.51-1$. Each complex one is at most $-2.32$.
In the long case $\tanh((u-1/2)y)\ge\tanh(y/2)$ gives
\[
 -\mathcal J'(u)\ge
 \int_0^\infty\frac{e^{-uy}(1-e^{-64y})}{1+e^{-y}}\,dy
 \ge\sum_{i=0}^{15}\frac{(-1)^i}{1.02+i}-\frac1{65}>.60,
\]
by the even partial sum and monotonicity of each paired difference.
Hence $\mathcal D\le V\log2/2-\sigma A+3+2j$, with $\sigma=1.15,1.45$
respectively.

Return to $s=\pm1$ in $H$. For $N'=Q^m$ the summand of $B_+(1)$
is at most $1/(mN')$. Subtracting its counterpart in $\lambda\mathcal D$
leaves
\[
 \frac{1+1/N'-(\lg N'/a_*)(N')^{u-1}}{m((N')^v+1)}
 \le\frac{(1-\lg N'/a_*)_++1/N'}{mN'} ,
 \qquad t_+=\max(t,0).
\]
Charge the original terms above $2$ to $-\log c_K$ and those above
$5$ to $1/4$. For odd $P\ne5$ and distinct roots $x,y$ of $H$ in
the field of size $Q=P^f$, put
\[
 R=\frac{y^l+s}{x^l+s}(x/y)^{(1-B)/2}.
\]
The two equations give $R^2=x/y$, $R^B=(y^l+s)/(x^l+s)$ and
$(R^A-1)y^l=s(1-R^B)$. If $R^A=1$ then $R^B=1$, hence $R=1$,
impossible. Thus $R$ determines $y^l$, then $y^B$, hence $y$ and
$x$. For $m$ distinct roots this gives $m(m-1)\le Q-2$. At most
one root is double, since the derivative determines its $l$th power
and $H$ its $B$th power. Consequently there are at most
$C(Q)=\lfloor(3+\sqrt{4Q-7})/2\rfloor$ residue embeddings of degree
$f$ and at most $C(Q)/f$ such ideals.

Define
\[
 W=\sum_{\substack{2<P<2^{a_*}\\ P\ne5}}\frac{C(P)}P(1-\lg P/a_*)
\]
over primes. For the other terms at $P\le97$ use
\[
 \frac14+\sum_{\substack{2<P\le97\\P\ne5}}
 \left[C(P)\left(P^{-2}+\frac1{2P(P-1)}\right)+
 \sum_{f=2}^8\frac{C(P^f)}{f(P^f-1)}\right]<2 .
\]
Here the first bracket covers the error at $i=1$ and the geometric
tail for $i\ge2$ in degree one. Degrees $f\ge9$ cost at most
$1/(9(P^9-1))$ per embedding. For $P>97$ the remainder per embedding
is at most $2/P^2$, in degree one by the same bracket and in higher
degree by the geometric series. Summing to $10000$ and adding
$2/10000$ by integration gives, together with the small-prime terms
of degrees $\ge9$, a coefficient below $.004$; there are at most $A$
embeddings per prime. Combining with \eqref{O:cost} gives
$\lg((2p+1)256Ad\det\Lambda)<F$, where
\begin{equation}\label{O:F}
\begin{aligned}
 F={}&(V+A+12)u/2+10.2+.01A+1-p\lg(\log2)-2.651u(p-1)\\
 &+\lg((A+2)512A^2)+
 \frac{W+2+.004A+\lambda(V\log2/2-\sigma A+3+2j)}{\log2}.
\end{aligned}
\end{equation}
The finite inequalities here and below are detailed in
Subsection~\ref{O:checks}.

\subsection{One choice of columns and a fixed denominator}\label{O:columns}
Suppose $k\ge k_0$, so $w>20$. With $z,\sqrt5>0$ in the distinguished
embedding, put
\[
 U_0=10w+2z,\quad Q_0=16^A5^{2A-1},\quad W_0=U_0^{2A}/Q_0,
 \qquad \theta=\log W_0-2n\log\phi .
\]
These specialize Subsection~\ref{sub:10.2} at $\alpha=5X,\beta=5Y$,
$\alpha+\beta=0$, $z^2=(5w-\alpha)(5w-\beta)$; $X$ need not be real
or belong to $K$. For $\xi=5^{1/(2A)}$, $\xi X,\xi Y,z/\xi^{2A-1}$
are integral, hence so is $16^AW_0$. If $W_0$ were integral then
$U_0/4$ and $U_0/4-z$ would be integral, whereas their product
$(5X/2)^2$ is not, since $T$ has a nonzero residue at some prime
above $2$. Thus $W_0$ has negative valuation at a prime above $2$;
in particular $\theta\ne0$ since $\phi$ is a unit.

By Subsection~\ref{sub:10.2},
$n<5AL$, $|\theta|\le64A2^{-L}$, every conjugate of $U_0$ has
modulus $<25w$, and $1\le|N_{E/\Q}U_0|\le400^d$.
For $q_1=Q_0|N_{E/\Q}U_0|^{2A}$, both $q_1W_0^{\pm1}$ are integral
and $\lg q_1\le27Ad$. The weighted binary logarithm coordinates
of $W_0$ have moduli $\le16AdL$ and pair sums of modulus $\le128Ad$,
using $U_0\iota U_0=(10X)^2$. Every conjugate of the nonzero integer
of $E'$ given by $Q_0(W_0-\phi^{2n})$ has modulus at most $2^{20AL}$.
Thus its norm, $d'\le2D$ and $|e^\theta-1|\le2|\theta|$ give
\begin{equation}\label{O:theta}
 L/2<B_*=-\lg|\theta|\le40ADL+9A+2n+1<k^4L.
\end{equation}

\smallskip\noindent\emph{Short scales.}
Here $k\ge9D$. Set
\[
 t=.2601,\quad h_*=\lceil.35D\rceil+10,\quad
 J_*=2.83k/D,\quad P_*=2^{F+h_*+2}k^7J_*^r .
\]
We have $k-1-7-\lg k-2(\lg P_*+2)>0$: it holds at $k_0$ and the
derivative is $1-(15+D/2)/(k\log2)>0$. Take
\[
 m=\lceil\lg P_*\rceil,\qquad
 P=10^6 k\left\lfloor\frac{1.4\cdot2^m}{10^6 k}\right\rfloor.
\]
As $P_*>2k^7$, this gives $P_*<P<4P_*$ and $128kP^2<L$.

\smallskip\noindent\emph{Long scales.}
Read the integer parameters $(A,N,U_c,1000t_0,H_*,1000t)$, putting
$u_0=U_c$ except that $21$ represents $2.1$. We have
\[
 k\ge\max(2448,4D),\quad D\ge352,\quad
 \max(.31D,160)\le H_*<5D,\quad .2\le t\le2.5.
\]
Put $h_*=H_*+1$, $J_*=11tk/D$. Then
$k>F+H_*+70+8\lg k+r\lg J_*$, by the checks at $k_0$ and
$1-(8+r)/(k\log2)>0$. Take
\[
 m=\lfloor k-3\lg k-18\rfloor,\qquad
 P=1000k\left\lfloor\frac{1.4\cdot2^m}{1000k}\right\rfloor.
\]
Thus $k-3\lg k-19<\lg P<k-3\lg k-17$, $P>k^{20}$ and
$2^{15}k^3P<L/2<B_*$.

\smallskip
In both cases $1.39\cdot2^m<P\le1.4\cdot2^m$, $P<2^k$, and
\[
 H_0=\lfloor P/(128Adk)\rfloor>k^4,\qquad H_0\ge P/(256Adk),
\]
since $128Ad<k^2$ or $128Ad<4k^2$, respectively. Let $\mathbf l$
denote the projection of the weighted binary logarithms. The lattice
$(v+b\mathbf l(W_0),b)$, $v\in\Lambda$, $b\in\Z$, has determinant
$\det\Lambda$. Averaging translates of $[0,P)^p\times[0,H_0)$ over a
fundamental domain gives one with at least $P^p H_0/\det\Lambda$
points. Sort the sums of the first $p$ coordinates into intervals of
width $P$, retaining a largest class, losing at most a factor $2p+1$.
Subtract a point of least last coordinate. For $v$ choose a
representative unit $\epsilon$, changing its sign if necessary to be
positive at the distinguished embedding, which preserves the relative
norm and logarithms. For every point and integer $0\le j<P/k$ form
$\gamma=\epsilon W_0^b\phi^j$. Before multiplication by $\phi^j$,
the retained weighted binary-log coordinates have modulus
at most $P$, and the opposite ones differ from their negatives by
at most $128AdH_0\le P/k$. Thus the natural logarithm
$\lambda_i=\log\gamma_i$ at the distinguished place satisfies
$|\lambda_i|\le P\log 2+(P/k)\log\phi<P$.
Subdivide into $2^{h_*+1}$ equal intervals and keep the largest class,
giving at least $P^{p+2}/(k^2 2^{F+h_*+1})$ columns by \eqref{O:F}.

Write $c_{iv}$ for the integral basis coordinates of $v_i$ as in
Subsection~\ref{sub:10.3}, and put
$V_i=(c_{i1},\ldots,c_{ip},j_i+2nb_i)$. Translate all $V_i$ by the
same integral vector $d_0$ modulo $2^m$, writing $u_i$ for the standard
residue vectors. A uniform translation makes each such vector uniform.
Pairing $u$ with $(2^m-1)\mathbf1-u$ shows that some translation
retains at least half the columns with $\sum_v u_{iv}\le r2^m/2$.
Divide by a retained column of least $b$; subtract its vector from all
$V_i$ and add it to $d_0$ so the $u_i$ do not change. Retain the
identity column and take exactly
\begin{equation}\label{O:N}
 N_c=\left\lceil P^{p+2}/(k^2 2^{F+h_*+2})\right\rceil
\end{equation}
columns. In the long case $N_c>2^{48}k^3P^r J_*^r$ by the lower
bound for $\lg P$ and $70-19-3=48$. The translation is used only for
interpolation, not differentiation.

We still have $0\le b_i<H_0$, $|j_i|<P/k$, and each selected
coordinate before the $\phi$ factor lies in an interval of width at
most $P$ containing zero. The integer $q_0=q_1^{H_0}$ clears all
$\gamma_i^{\pm1}$, with $\lg q_0\le P/k$. Put
\[
 \lambda_i'=\log\epsilon_i+(j_i+2nb_i)\log\phi,\qquad
 \lambda_i=\lambda_i'+\theta b_i,\qquad |\lambda_i|\le2^{-h_*}P.
\]
The first expression is a fixed real linear form in $V_i$ by positivity
and the logarithmic coordinates. In the long case
$|\lambda_i'|\le2^{-H_*}P$ by \eqref{O:theta}.
The spacing proved above allows the successive projection basis of
Subsection~\ref{sub:10.3}; thus
\[
 |c_{iv}|\le6\cdot2^p\sqrt p\,\|v_i\|_\infty,\qquad
 \|v_i\|_\infty\le P+16AdLH_0\le2LP .
\]
Since $p\le k/16$ and $n<5AL$, all entries of $V_i$ have modulus
$<2^{3k}$, and $\lg N_c<k^2$. In either direction,
$\lg|\sigma\gamma_i^{\pm1}|\le(1+3/k)P$ and
\begin{equation}\label{O:arch}
 \sum_{\sigma:E'\hookrightarrow\C}\max_i\lg|\sigma\gamma_i^{\pm1}|
 \le(.5+2.5/k)DP.
\end{equation}
Before the $\phi$ factor each pair sum is $b_i$ times the
corresponding sum for $W_0$, hence ranges over an interval of length
at most $128AdH_0\le P/k$ containing zero. Thus in either direction
the two weighted maxima sum to at most the selected width plus $P/k$.
The extension multiplicity is at most two, and the identity column
makes all maxima nonnegative. Including the $\phi$ factor gives
$2p(P+P/k)+d'P/k\le(.5+2.5/k)DP$.

In a fixed layer $b$, congruent $V$ give a difference in $2^m\Lambda$
of sup norm at most $P$, hence zero by spacing. Since $2P/k<2^m$,
the $j$ also agree, giving the same column. Set
\[
 Q_i(V)=\prod_{v=1}^r\binom{V_v+d_{0v}}{u_{iv}},\qquad
 \deg Q_i\le r2^m/2<DP/(8\cdot1.39).
\]
These polynomials take integral values on integral vectors. Their
parities depend only on the residues, by
$(1+z)^{2^m}\equiv1+z^{2^m}\pmod2$ in formal series, where negative
powers of $1+z$ are defined as well. In each layer order by increasing
sum of residues. The diagonal is one modulo two and every earlier
column has some coordinate strictly smaller than the target. Thus the
layer matrix is upper triangular modulo two.

In both cases the horizontal order $T_0=tkP$ is integral. There are
$\binom{T_0+r-1}r<(PJ_*)^r$ multi-indices $\nu\ge0$ with $|\nu|<T_0$,
by $r!\ge(r/e)^r$, $r/(kP)<10^{-5}$ and
$4\cdot2.719(t+.00001)<J_*D/k$. Write
\[
 f_{\nu,h}(\ell)=\sum_i C_i V_i^\nu b_i^h\gamma_i^\ell,
 \qquad 0^0=1 .
\]
To obtain integers $|C_i|\le2^{E_0}$ not all zero, first vary them
independently from $0$ to $2^{E_0}$. Clear each required moment by
$q_0^{|\ell|}$. If all conjugates are bounded by $2^Y$, dividing each
real coordinate into intervals of width $1/2$ gives at most
$(4\cdot2^Y+2)^{d'}$ boxes, using two coordinates per complex pair.
Two values in a box differ by an algebraic integer with all conjugates
of modulus $<1$, necessarily zero. We match all moments simultaneously
and subtract two distinct coefficient vectors.

\subsection{Propagation in one variable for the short family}\label{O:short}
Take $S_0=k^3$, $E_0=k^2P$, $R_0=\lceil S_0/2\rceil$ and impose
vanishing for $|\ell|<R_0$, $h=0$, $|\nu|<T_0$.
Since $\lg N_c+E_0+3kT_0<2S_0P/k$, we may take $Y=2kE_0$ after
clearing denominators. The logarithm of the total box count divided
by $N_c E_0$ is bounded by
\[
 3d' k S_0(PJ_*)^r/N_c\le3d'P_*/(kP)<1,
\]
so the required difference exists.

Put $T_j=T_0-\lceil(P/2)\lg\max(1,|j|)\rceil$ for $|j|\le H_0$.
Since $\lg H_0<k/2-1$,
$T_j>(t-.25)kP>DP/(8\cdot1.39)$. Successively for
$R=R_0,\ldots,H_0$ we show $f_{\nu,0}(\pm R)=0$ for $|\nu|<T_R$.
Let $\mu_j=T_j-T_R$, $M=\sum_{|j|<R}\mu_j$. Upper and lower sums
bound $\sum_{j=1}^{R-1}\log(R/j)$ between $R-1-\log R$ and $R$.
Including zero and rounding gives
\[
 \left|M/(RP)-1/\log2\right|\le
 (2+\log R)/(2R\log2)+2/P<10^{-4}.
\]
Thus $1.442<M/(RP)<1.444$ and $64kM<L$. If the target is nonzero,
\eqref{O:arch} and its cleared norm give
\[
 \lg|f_{\nu,0}(\pm R)|\ge-(.5+12.5/k)DRP:
\]
beyond the maxima each embedding costs at most
$2S_0P/k+RP/k\le5RP/k$, including the distinguished denominator.

Extend the sum to real arguments in $[-R,R]$; the sum of the absolute
values of its terms is $<2^{3RP}$. In the Taylor coefficient of
order $i<\mu_j$ at an old node $j$, replacing only the differentiated
factors $\lambda_v^i$ by $(\lambda'_v)^i$ gives zero by linearity
and the old moments, since $|\nu|+i<T_j$. The actual coefficient is
bounded by $2^{3RP}64AP\,2^{-L}\exp(2P)<2^{-L/2}$, by the difference
of powers, $|\lambda'_v|<2P$ and division by $i!$.

For $\mu_j>0$ put $B_j(y)=\prod_{t\ne j,\,|t|<R}
((y-t)/(j-t))^{\mu_t}$. Sum $B_j$ times the first $\mu_j$ Taylor
terms of $f_{\nu,0}/B_j$ at $j$ to form the Hermite polynomial.
Its value at $\pm R$ has modulus at most
\[
 M^2 2^{2M}(2R)^{2M}2^{-L/2}\le2^{(k+8)M-L/2},
\]
since the reciprocal coefficients are majorized by those of
$(1-y)^{-M}$ and $2R<2^{k/2}$. Subtract the interpolant and then
a multiple of $\prod_{|j|<R}(y-j)^{\mu_j}$ making the difference
vanish at the target. Applying Rolle's theorem $M$ times counting
multiplicities bounds the remainder by
\[
 2^{3RP}(2R\,2^{-h_*}P)^M/M!<2^{(8-h_*)M}.
\]
As $(h_*-8)1.442>D/2+12.5D/k+1$ and $L>64kM$, the two bounds sum
to less than the nonzero lower bound. This proves the induction.

\subsection{Rectangular propagation for the long family}\label{O:rect}
Take $S_0=2^{16}k^2$, $R_0=32768k^2-1$, $E_0=8k^2P$ and
$s_0=60000$. Impose the moments for $|\ell|\le R_0$, $0\le h<s_0$
and $|\nu|<T_0$. Since
$\lg N_c+E_0+3kT_0+kP<16k^2P$ (even $h\le P$ is covered by the last
term), take $Y=2S_0P$. Using $d'\le k/2$ and \eqref{O:N}, the
logarithm of the box count divided by $N_cE_0$ is less than
\[
 \frac{3d'S_0^2s_0P(PJ_*)^r}{E_0N_c}<
 (3/16)60000/2^{16}<1 .
\]
Fix the resulting nonzero vector of differences. For
$R'\ge R_0$, $|\ell|\le R'$, $h\le P$, $|\nu|<T_0$,
the norm bound \eqref{O:arch} gives
\begin{equation}\label{O:lower}
 f_{\nu,h}(\ell)\ne0\ \Longrightarrow\
 \lg|f_{\nu,h}(\ell)|\ge-\alpha DR'P,\qquad \alpha=.504,
\end{equation}
since $.5+2.5/k+2(16/32767+1/k)<\alpha$. With
$c=\alpha DP/B_*$ we have $cR_0<.1261$ by \eqref{O:theta} and the
long scales, so $-(c|\ell|+1)B_*$ is another lower bound.

We record the elementary circle arguments used below. For $f$ analytic
on a disc about $a$, let $I_j(r)$ be the mean of
$f(a+re^{it})e^{-ijt}$ for $0\le t\le2\pi$, $j\in\Z$.
Differentiating and integrating by parts gives
$rI'_j(r)=jI_j(r)$ since $r\partial_r f=-i\partial_t f$ on the circle.
Thus $r^{-j}I_j(r)$ is constant, equal by the local Taylor series to
the $j$th coefficient for $j\ge0$ and zero otherwise. Its modulus is
bounded by $r^{-j}$ times the circle maximum; iteration gives the
polydisc bounds. A nonconstant analytic function
has no interior modulus maximum: the first nonconstant Taylor term can
be aimed along the constant term, dominating the higher terms for small
radii (if the constant is zero any direction works). The same argument
with opposite direction excludes a positive interior minimum. Local
constancy propagates on a connected domain since the set with a prescribed
value and all higher derivatives zero is both closed and open.
For an entire numerator over a product of linear factors, subtract
the finite principal parts at its poles, leaving an entire function.
Thus a circle integral divided by $2\pi i$ sums the enclosed residues:
the entire remainder integrates to zero by $I_{-1}=0$, higher pole powers
have primitives, and a simple pole contributes its coefficient inside
and zero outside by geometric expansion about the circle center.

\begin{lemma}\label{O:scalar}
Let $R\ge10^6$ be integral, $\xi_l=l/R$ for $|l|\le R$, $n_R=2R+1$.
For nonnegative integers $m_l$ put
$\Pi(z)=\prod_l(z-\xi_l)^{m_l}$ and $W=\sum_l m_l$. Suppose
$n_R\max m_l\le aW$ and $W\ge n_R-1$. If the first $m_l$ Taylor
coefficients of an entire function $f$ at each $\xi_l$ have modulus
$\le E_1$, then for $1.1\le r_2\le21$, $\mathcal R\ge64$,
\[
 \max_{|u|\le r_2}|f(u)|\le
 2^{(\lg(1+r_2)+1.45a)W+6}
 \left(E_1+\mathcal R^{-W}\max_{|z|=\mathcal R}|f(z)|\right).
\]
For a polynomial of degree $<W$ the outer term may be omitted.
\end{lemma}
\begin{proof}
On $|u|=r_2$ integrate $\Pi(u)f(z)/((z-u)\Pi(z))$ on the outer
circle less the circles of radius $1/(4R)$ around the nodes, dividing
by $2\pi i$. The result is $f(u)$, and on the small circles the
Taylor truncation of modulus $\le2E_1$ gives the same residues.
There the product over all nodes of distances truncated above at one
is at least
\[
 (4R)^{-1}\left(\frac{R!}{R^R(R+1)}\right)^2>2^{-1.45 n_R}.
\]
Indeed there are at most two nodes $j$ steps away,
$1-1/(4j)\ge j/(j+1)$, and $R!\ge(R/e)^R$. Raise the lower bound
to the largest multiplicity. The small radii sum to less than one
and the distance to $u$ exceeds $.09$; the outer circle costs at most
$2(64/63)^W$ in addition to $\mathcal R^{-W}$. Use
$|\Pi(u)|\le(1+r_2)^W$ and the maximum principle. For the polynomial
let $\mathcal R\to\infty$.
\end{proof}

Starting from a rectangle of vanishing $|\ell|\le R$, $h<s$,
$|\nu|<T$ with initial values $(R_0,s_0,T_0)$, put
\[
 R_f=\left\lfloor\frac{s_0 B_*}{6DP}\right\rfloor,\quad
 R'=\min(2R,R_f),\quad \Delta_R=\lceil1.15DRP/B_*\rceil,\quad
 s'=s-\Delta_R,\quad T'=T-2P .
\]
For new $h,\nu$ put
\[
 \mathcal F_h(u,v)=\sum_i C_i V_i^\nu b_i^h
  \exp(R\lambda_i'u+R\theta b_i v),\qquad g(u)=\mathcal F_h(u,u).
\]
At $(\xi_l,\xi_l)$ Taylor coefficients of horizontal order $a<2P$
and vertical order $b<s-h$ vanish: the linear form increases degree
by $a$, the layer power increases by $b$, and the exponential equals
$\gamma_i^l$. We have $RP<2^{2k}$ by $B_*<k^4 2^k$. On the
polydisc of radii $1,2^{B_*-3k}$ centered at the node, the logarithm
to base two of the modulus is at most $16k^2P+6RP$. In the first
$2P$ diagonal coefficients only vertical orders at least $\Delta_R$
can contribute. Cauchy's bounds and a geometric sum thus allow
\[
 \lg E_1=16k^2P+6RP+1-\Delta_R(B_*-3k).
\]
On $|u|=\mathcal R=2^{H_*}$, $\lg|g|\le16k^2P+2RP$ by the bound
on $\lambda_i$. Apply Lemma~\ref{O:scalar} with $r_2=2$, $a=1$ and
$W=2Pn_R$, so $4RP<W<4.001RP$. Bounding the interpolation cost
by $6W$, all positive terms total at most
$6W+16k^2P+6RP+2<31RP$. Since
\[
 \min(1.149,4H_*/D)-31/D>1.008=2\alpha ,
\]
both sources of error give a bound strictly below \eqref{O:lower}
for $g(\ell/R)=f_{\nu,h}(\ell)$ when $|\ell|\le R'$. This proves
the enlarged rectangle.

Using $L/P<2^{19}k^3$ gives $R_f/R_0<2^{18}k^5/D$, so at most
$20+5\lg k\le160$ steps suffice. If $R$ is the last pre-step radius,
the pre-step radii sum to $R+R/2+\cdots<2R\le2R_f$, so the vertical
loss is at most $23000+160$. As
$S/c<R_f$ for $S=2000$, we have proved
\[
 \mathcal Y(S,T_{\rm box}):\quad f_{\nu,h}(\ell)=0
 \quad\text{if}\quad h+c|\ell|<S,\quad |\nu|<T_{\rm box},
 \qquad T_{\rm box}\ge T_0-2(20+5\lg k)P .
\]
The next argument verifies that the horizontal orders remain positive
throughout.

\subsection{Triangular propagation and the choice of tangents}\label{O:tri}
Continue in the long family. Write $\delta=1/u_0$, $a_0=1-\delta$ and
$C_0=u_0\log(u_0/(u_0-1))$. Put
$C=(\lceil10000 C_0\rceil+1)/10000$ except that for $u_0=2.1$
take $C=1.3581$. In all cases $.00001<C-C_0<.0003$. Define
\[
 \beta=.998/C,\qquad X_0=t_0/(1.997-Ct_0),\qquad
 c_1=\begin{cases}9.1&u_0=2.1,\\34&\text{otherwise}.\end{cases}
\]
The parameter inequalities are $2\le u_0\le10$, $1.03\le t_0\le1.44$,
$1<X_0<4$, $.621<\beta/t_0<.93$ (upper bound $.715$ if $c_1=9.1$),
and
\begin{align}
 t&>(40+10\lg k)/k+.023+
 (3467+17000/k)\alpha DX_0/(20000\delta H_*)+10^{-6},
 \label{O:hor}\\
 t_0&-.0001-4\delta/D-c_1\cdot1.00001 X_0/H_*>1.004.
 \label{O:ver}
\end{align}
The right side of \eqref{O:hor} decreases with $k$. Put
\[
 M=\left\lceil\frac{\alpha DX_0P}{20000\delta H_*}\right\rceil,\quad
 Z=\lceil\sqrt{H_0}\rceil,\quad \rho=1.0001,\quad
 s_i=S\rho^i,\qquad T_i^{\rm tri}=T_{\rm box}-(17000+i)M.
\]
We have $\mathcal Y(s_i,T_i^{\rm tri})$ for $-17000\le i\le0$.
We extend it until $s_i\ge2Z$ for the first time. Since
$2Z<2^{k/2}$ and $\rho^{6934}>2$, at most $3467k$ steps are needed.
Rounding $M$ costs less than $3500/P$ after division by $kP$.
Thus \eqref{O:hor} ensures $T_i^{\rm tri}>.023kP>DP/(8\cdot1.39)$.

Fix $s=s_i<2Z$ with $i\ge0$ and put
$R=\lfloor\delta s/c\rfloor>10^{13}$ by $cR_0<.1261$;
$RP<2^{2k}$ by \eqref{O:theta} and $s<2^{k/2}$. With $\xi_l,n_R$
as in Lemma~\ref{O:scalar} put
\[
 x_l=c|l|/s,\quad w_1(x)=1/(x+a_0),\quad
 v_1(x)=-\log(x+a_0)+a_0 w_1(x),
\]
\[
 m_l=\lfloor10000M v_1(x_l)\rfloor,\qquad
 \mu_l=\lceil10000M w_1(x_l)/s\rceil+1,\qquad
 J=\sum_l m_l,\qquad H=\sum_l\mu_l.
\]
For $|\nu|<T_i^{\rm tri}-M$ use $\mathcal F_0$ of
Subsection~\ref{O:rect}. At $(\xi_l,\xi_l)$ its Taylor coefficients
of orders $a,h$ vanish whenever $a+h(\mu_l-1)<m_l$.
Indeed $j=\lfloor a/M\rfloor<16940$ since $v_1(0)\le1+\log2$,
and, if $x_l+h/s>0$, the tangent to $-\log$ at $x_l+a_0$ gives
\[
 j<10000(v_1(x_l)-h w_1(x_l)/s)\le-10000\log(x_l+h/s).
\]
As $\log\rho<1/10000$, we have $h+c|l|<s\rho^{-j}$, also true
when $x_l+h/s=0$. Moreover $|\nu|+a<T_{i-j}^{\rm tri}$.
Thus even for $j=0$ only previously obtained moments are used.

The means of $w_1,v_1$ on $[0,\delta]$ are respectively $C_0,1$
by integration. Their ratios of maximum to mean are at most $1/\log2$
and $1+\log2$, the first by monotonicity of $(b-1)/\log b$ for
$1<b\le2$. Both functions decrease and are bounded by $2$; upper and
lower sums differ from the respective means by at most $20/R$
after counting the central node once and using
$|n_R-2\delta s/c|\le1$. Since $10000M>.05P$ and
$s<2\lceil\sqrt P\rceil$, rounding errors in the means normalized
by $10000M/s$ and $10000M$ are $<10^{-9}$, and the relative rounding
error in $M$ is $<200000/P$. Consequently
\begin{gather*}
 sH/J<C,\quad n_R\max_l m_l<1.70J,\quad
 n_R\max_l\mu_l<1.45H,\quad n_R/H<10^{-6},\\
 X=JH_* /(sB_*),\qquad |X/X_0-1|<10^{-5}.
\end{gather*}
For the last estimate use $|J/(10000Mn_R)-1|<2\cdot10^{-9}$
and $|n_R-2\delta sB_*/(\alpha DP)|\le1$ in the formula for $X$.
Set
\[
 N_v=\lfloor t_0s\rfloor,\qquad
 d_a=\lfloor\beta H/t_0\rfloor,\qquad
 d_b=\lfloor(1-\beta/t_0)H\rfloor .
\]
Then $H-2<d_a+d_b\le H$, $.62H<d_a<.93H$ and
$N_v d_a\le s\beta H<J$. Also $n_R\min_l\mu_l/H\ge1/C-10^{-6}$
since $w_1\ge1$. Hence $1.01(d_a+1)<n_R\min_l\mu_l$ by
$1.01\cdot.998/1.03<.979$.

Truncate $\mathcal F_0$ in $v$ to
$Q(u,v)=\sum_{j=0}^{N_v} f_j(u)v^j$. On $|u|=\mathcal R=2^{H_*}$,
expansion of the exponential and $RP<2^{2k}$ give
\[
 \lg\max_{|u|=\mathcal R}|f_j(u)|
 \le16k^2P+2RP-j(B_*-2k).
\]
For $|u|\le1.01u_0$, $|v|\le12$ the tail has modulus at most $E_1$,
where
\[
 \lg E_1=16k^2P+2RP-(N_v+1)(B_*-3k).
\]
Indeed $12RP<2^{3k}$ and on the smaller disc
$1.01u_0\,2^{-H_*}/\log 2<1$, so the horizontal exponential costs at
most $RP$ bits and the remaining $RP$ absorbs the factor two in the
geometric sum. These discs include the unit polydiscs
at the nodes. Thus by Cauchy's bound $E_1$ also bounds the Taylor
coefficients of $Q$ at the orders just proved to vanish for
$\mathcal F_0$. In the next subsection we prove
\begin{equation}\label{O:recover}
 \max_{\substack{|u|\le1.01u_0\\0\le j\le N_v}}|f_j(u)|
 \le2^{c_1J}\left(E_1+\max_{0\le j\le N_v}
 \mathcal R^{(N_v-j)d_b+jd_a-J}\max_{|u|=\mathcal R}|f_j(u)|\right).
\end{equation}
In particular $d_b$, not $d_a$, occurs at $j=0$.

To apply this, set $y=j/s$. Before the errors $16k^2P+2RP+2kj$,
the outer contribution has logarithmic decay in units of $sB_*$
at least
\[
 y+X[1-C(t_0-\beta+(2\beta/t_0-1)y)]\ge t_0-.0001 .
\]
Here we used $sH/J<C$ and the degree bounds; it suffices to compare
at $0,t_0$. At zero $1.998-Ct_0$ exceeds the denominator of $X_0$
by $.001$, and at $t_0$ we have $1-C\beta=.002$. For the tail the
corresponding decay is at least $t_0$. Since
$2RP\le(2/\alpha)\delta sB_*/D$, $4-2/\alpha>.03$,
$B_*>2^{15}k^3P$ and $D\le k/4$,
\[
 \frac{16k^2P+2RP+3k(N_v+1)+2}{sB_*}<4\delta/D .
\]
Thus \eqref{O:ver} yields $\lg\max|f_j|<-1.004sB_*$.
For $h+c|\ell|<\rho s$ we have $|\ell|/R<1.01u_0$ and $h\le N_v$.
At $u=\ell/R$, recover the Taylor coefficient of order $h$ on the
unit circle centered at $v=u$. For the full function it equals
$f_{\nu,h}(\ell)(R\theta)^h/h!$. The tail satisfies the same small
bound; summing the polynomial on $|v|\le12$ and using $h!\le2^{kh}$
costs at most $hk+5N_v+3<.001sB_*$ bits besides $hB_*$.
Thus a nonzero moment would have
$\lg|f_{\nu,h}(\ell)|<(h-1.003s)B_*$, contradicting
\eqref{O:lower} since $\rho s+1<1.003s$. This proves the step.

\subsection{Distortion on the sphere and recovery of the coefficients}\label{O:sphere}
\begin{lemma}\label{O:distort}
For polynomials of degree at most $d\ge1$ use the homogeneous norm
$\|g\|_{[d]}=\sup_z |g(z)|(1+|z|^2)^{-d/2}$, including infinity
by homogenization. Suppose $L_g=\|g\|_{[d]}>0$ is attained at $x$
and $|gh'-g'h|\le K(1+|z|^2)^{d-1}$. Then
\[
 \|h-(h/g)(x)g\|_{[d]}\le128d\,2^d K/L_g .
\]
\end{lemma}
\begin{proof}
Use $ds=|dz|/(1+|z|^2)$, $dA=dx\,dy/(1+|z|^2)^2$ of total area
$\pi$; unitary changes of homogeneous coordinates preserve both and
the normalized modulus (by taking the quotient of the two transformed
coordinates). For a domain bounded by finitely many smooth simple
closed curves, of area $\pi a$ and perimeter $b$, we first show
$b^2\ge4\pi^2 a(1-a)$. Move infinity outside and parametrize each
oriented boundary circle at constant speed on $0\le t\le1$. Put
\[
 w=(1,z)/\sqrt{1+|z|^2},\quad
 \theta'=\Im(\bar z z')/(1+|z|^2),\quad\theta(0)=0,\quad
 v=e^{-i\theta}w .
\]
Direct differentiation gives $\langle v,v'\rangle=0$, $|v'|=b_j$
the length of that component. For $\alpha=\{\theta(1)/(2\pi)\}$
the function $f=e^{2\pi i\alpha t}v$ is periodic and
\[
 b_j^2+4\pi^2\alpha^2=\int_0^1|f'|^2\,dt
 \ge2\pi\int_0^1\Im\langle f,f'\rangle\,dt=4\pi^2\alpha .
\]
For trigonometric polynomials this is $k^2\ge k$ at every frequency.
Convolution with $|\sum_{j=0}^m e^{2\pi ijt}|^2/(m+1)$ approximates
both $f$ and $f'$ uniformly since the kernels are nonnegative, have
integral one and tend uniformly to zero away from the integers.
For clarity, the boundary identity
$\int_{\partial\Omega}P_1\,dx+Q_1\,dy
=\int_\Omega(\partial_x Q_1-\partial_y P_1)\,dx\,dy$
follows by slicing. Localize to interior rectangles or boundary
rectangles in which the domain lies on one side of a graph, by smooth
weights summing to one (cover the compact closure by smaller rectangles,
take bumps positive there and supported in the larger ones, then divide
by their sum). For a localized form below $y=g(x)$, integrating
$-\partial_y P_1$ gives $-P_1(x,g(x))$ and integrating $\partial_x Q_1$
gives $-g'(x)Q_1(x,g(x))$ after the total derivative of
$\int_{-\infty}^{g(x)}Q_1(x,y)\,dy$ integrates to zero. These are the
oriented graph terms; reverse signs above, rotate for vertical graphs,
and both integrals vanish on interior patches. By this identity and
$d((x\,dy-y\,dx)/(1+x^2+y^2))=2dA$ we have
$\sum_j\alpha_j\equiv a\bmod1$. The function $\sqrt{a(1-a)}$ is
concave, symmetric and zero at the endpoints, hence subadditive for
addition modulo one (take complements when the sum exceeds one).
This gives the perimeter bound.

For a nonzero degree-$d$ form $P$, let
$u=\log|P(z)|-(d/2)\log(1+|z|^2)$. We claim that two points with
$u\ge0$ lie in the same component of $\{u>c\}$ for any
$c<-(d/2)\log2$. First suppose the roots distinct, $d\ge3$ and
infinity not a root. Away from the roots, a critical point satisfies
$\bar z=T(z)=P'/(dP-zP')$. This rational map has degree $d-1$,
since the homogeneous partial derivatives have no common zero.
Composing with the map obtained by conjugating its coefficients
gives a map of degree $(d-1)^2$ fixing the critical points, so they
are finite. Indeed composition multiplies degrees since the composed
homogeneous pair still has no common zero.

Within one component of $\{u>c\}$ let $a(t)$ denote the area fraction
where $u>t$, and let $M$ be the maximum there. For regular $c<t<M$
compactness and the local graph description give finitely many smooth
boundary curves. Move infinity outside the closed superlevel set and
write $\omega=(1+|z|^2)^{-1}$. In a boundary rectangle with
$u_y\ne0$ the levels $u=t'$ near $t$ are graphs $y=g(x,t')$ by
strict monotonicity, with $g_{t'}=1/u_y$, $g_x=-u_x/u_y$ by
differentiation. Thus for each fixed weight $\psi$ as above the
negative area derivative is
$\int\psi\omega^2\,dx/|u_y|=\int\psi\,ds/|\nabla u|$ on the level,
since $ds=\omega\sqrt{1+g_x^2}\,dx$ and
$|\nabla u|=|\nabla_{\rm Eucl}u|/\omega$. The difference quotients
converge uniformly on the compact graph patches by continuity and
the lower bound on $|u_y|$; rotate axes if needed. No area away from
these patches changes for small increments by compactness and $t>c$.
For the flux apply the boundary identity to $u_x\,dy-u_y\,dx$:
$\Delta_{\rm Eucl}u=-2d\omega^2$ by differentiation away from zeros,
and the outward flux is $-|\nabla u|\,ds$. This gives
\[
 -\pi a'(t)=\int ds/|\nabla u|,\qquad
 2d\pi a(t)=\int|\nabla u|\,ds ,
\]
where gradients are spherical and the outward derivative is negative.
Cauchy's inequality and the perimeter bound imply
$-2d\pi^2a'a\ge4\pi^2a(1-a)$, hence
$(\log(1-a))'\ge2/d$. Across critical values $\log(1-a)$ can only
jump upwards. Integrate on the finitely many regular intervals between
$c+\varepsilon$ and $M-\varepsilon$, taking one-sided limits.
Since $\log(1-a)\le0$, monotonicity and $\varepsilon\downarrow0$ give $M-c\le-(d/2)\log(1-a(c))$.
For $M\ge0$ the area therefore exceeds half the sphere, excluding two
such components. In general take $P^3$, multiply by a constant slightly
above one and perturb its roots to distinct ones. Choose a threshold
strictly between $3c$ and $-(3d/2)\log2$. Uniform approximation in
normalized modulus on the sphere ensures that the perturbed superlevel
set at that threshold contains both points and lies in the original
one at $c$, proving the claim.

For the original $P$ we may choose a regular $c$ below the stated
threshold by less than $\log2$. To see this, with $e$ distinct roots,
cancellation of the common partial derivative factors gives degree
$e-1$ (each root of multiplicity $m$ contributes $m-1$). For $e=1$ the map is constant, giving at most one finite critical
point; infinity can add at most one. Only $e=2$
needs further consideration: after clearing denominators in
$\bar z=T(z)$, the real and imaginary equations are of circle or
line type, allowing degeneracies. At least one is nontrivial, and
after removing roots and poles their intersection consists of finitely
many points or smooth pieces, with constant critical value on each.
The regular boundary has length at most $16d$. In each of the two unit
disc charts its equation is a nonzero real polynomial of degree at
most $2d$ after squaring the modulus. Except for finitely many lines,
each axis-parallel line meets it at most $2d$ times. Integrating
coordinate variation by change of variables on intervals of positive
or negative derivative bounds the sum of both variations by $8d$
per chart, which dominates spherical length.

Now set $G=g/L_g$ and $H=(h-(h/g)(x)g)/M_h$, with $M_h$ the norm of
the numerator; if zero we are done. At a point $y$ maximizing the
normalized modulus of $H$ choose $|\lambda|=1$ so that the terms
of $P=G+\lambda H$ align. The normalized moduli at $x,y$ are $1$
and a number in $[1,2]$. They lie in the same component just found.
On its closure $H/P$ is holomorphic, without any cancellation of
common factors needed, and its derivative relative to $ds$ is at
most $4\cdot2^dK/(L_gM_h)$ by the Wronskian bound and $e^{2c}>2^{-d}/4$.
The images of $x,y$ are separated by at least $1/2$. The bounded
connected image is open: on a small circle about any interior point
the map stays a positive distance from its central value by its first
nonconstant term. For a target closer than half this distance, the
modulus of the difference attains its minimum inside, hence vanishes.
By compactness the image boundary lies in the image of the domain
boundary. It projects onto at least the
interval between those two images on their joining line: every
perpendicular through an interior point meets the boundary.
Multiplying the derivative bound by $16d$ thus gives at least $1/2$,
as required.
\end{proof}

\begin{proof}[Proof of \eqref{O:recover}]
In this proof only put $d=d_a$ and $n_*=n_R$. Since
$d_a+d_b+2>H$, there exist polynomials $a,b$ not both zero, of degrees
at most $d_a,d_b$ respectively, with $a+\xi_l b$ vanishing to order
at least $\mu_l$ at each $\xi_l$: these are $H$ homogeneous linear
conditions. Normalize the larger coefficient absolute sum to one,
calling its polynomial $g$ and the other $h$. Write $\|\cdot\|_1$
for that sum. Then
\[
 W=ab'-a'b=B\prod_l(z-\xi_l)^{\mu_l-1},\qquad \deg B\le n_*-1,
\]
by subtracting $\xi_l$ multiples in the determinant and using
$\deg W\le H-1$. Symmetry of the nodes and multiplicities gives
\[
 |W(z)|\le\|B\|_1(1+|z|^2)^{(H-1)/2}
 \le\|B\|_1(1+|z|^2)^{d-1},
\]
pairing opposite factors and using $d>.62H$.

Suppose $\|B\|_1<2^{-4d}$. The unit circle coefficient estimate
gives $L_g\ge2^{-d/2}/(d+1)$. Lemma~\ref{O:distort} yields a constant
$\gamma$ with
$\|h-\gamma g\|_{[d]}<128d(d+1)2^{-2.5d}$. On circles of radius
$.001$ about the nodes, removing the weight costs at most
$2^{.501d}$ and the first $\mu_l$ coefficients cost a further
$1000^{\mu_l}$. Since $n_*>2\cdot10^{13}$, $d\ge10^6$ and
$\mu_l<1.45H/n_*$, each such Taylor coefficient has modulus
$<2^{-1.998d}$.

If $g=b$ omit a node nearest $-\gamma$; if $g=a$, $|\gamma|\ge1/2$,
omit a node nearest $-1/\gamma$, and otherwise omit any one node.
At the remaining nodes $|\xi_l+\gamma|$ or $|1+\xi_l\gamma|$,
respectively, is at least $1/(4R)$ by separation. The conditions on
$a+\xi_l b$ bound the first $\mu_l$ coefficients of $g$ by
$4R2^{-1.998d}$. Distribute $d+1$ conditions evenly among the remaining
nodes with counts differing by at most one. The maximum count is
$\le1.01(d+1)/n_*<\min\mu_l$ since $n_*/H<10^{-6}$.

Use the small-circle integral in Lemma~\ref{O:scalar} for this
polynomial, with no outer term, at $|z|=1.001$. The distance to the
small circles exceeds $.0009$, so the prefactor can be taken as
$10000$. Complete the numerator product to the maximum multiplicity
at all nodes; the number added is at most
$n_*+(d+1)/(n_*-1)+1<10^{-5}d$. After pairing, each factor costs
at most $\lg(1+1.001^2)/2<.501$ bits, and removing each added factor
costs less than ten more. With $1.45\cdot1.01(d+1)$ bits for the
denominator the total loss is $<1.98d$. Hence
$|g|<4R\,2^{-.018d}<1/2000$ there, using $d>.62\cdot10^6 n_*$.
Cauchy's coefficient bound summed over degrees gives
$\|g\|_1<1001/2000$, a contradiction. Thus $\|B\|_1\ge2^{-4d}$.

For $|\zeta|\le1$ make the homogeneous substitution
\[
 Q_\zeta=\sum_{j=0}^{N_v} f_j
 (b+\zeta b'/d)^{N_v-j}(-a-\zeta a'/d)^j .
\]
In the expansion about $(\xi_l,\xi_l)$ a vertical difference contributes
$-a-\xi_l b-\zeta(a'+\xi_l b')/d$, of order at least $\mu_l-1$.
Thus the first $m_l$ coefficients use only the orders bounded by
$E_1$ above. On a unit circle about the node the difference and
the first factor both have modulus at most $2^{d+2}$ by the
coefficient normalization. Cauchy's bound gives Taylor data at most
$(N_v+1)\max_l m_l\,2^{(d+2)N_v} E_1\le2^{1.01J}E_1$ by $N_vd<J$
and the size bounds on $d,J$. On the outer circle the additional
factor is at most $(N_v+1)2^{N_v}$ besides the powers
$\mathcal R^{(N_v-j)d_b+jd_a}$. Write $\mathcal E$ for the parentheses
in \eqref{O:recover}. By Lemma~\ref{O:scalar} with $a=1.70$ and
$r_2=3$ for $c_1=9.1$, $r_2=21$ otherwise,
$|Q_\zeta|\le2^{b_*J}\mathcal E$ on $|u|=r_2$, where
$b_*=5.48,7.94$ respectively, since
$\lg(1+r_2)+1.45\cdot1.70+1.01+6/J<b_*$ in each case. The same holds for each coefficient
in $\zeta$.

Homogenize again and substitute the adjugate of the matrix with rows
$(b,b'/d)$ and $(-a,-a'/d)$. Its adjugate has row absolute sums at
most $2r_2^d$, and the determinant is $W/d$. Thus on that circle
\[
 |f_j W^{N_v}|\le(N_v+1)(2d\,r_2^d)^{N_v}2^{b_* J}\mathcal E.
\]
By symmetry $|W|\ge2^{1.5(H-n_*)}|B|$, since $r_2^2-1\ge8$.
In $B$ replace each factor $u-\alpha$ for $|\alpha|<r_2$ by
$(r_2^2-\bar\alpha u)/r_2$, giving $B^\sharp$ of equal boundary
modulus. In $|u|\le1.01u_0$ every retained or replaced factor has
modulus at least $(1+|\alpha|)/8$ since
$(r_2-1.01u_0)/(1+r_2)>1/8$. The leading coefficient of $B$ in
absolute value times $\prod(1+|\alpha|)$ dominates $\|B\|_1$,
so $|B^\sharp|\ge2^{-3n_*-4d}$. Apply the maximum principle to
$f_j(B^\sharp)^{N_v}$ before dividing. As
$\lg(N_v+1)+N_v\lg(2d)<.01J$, the total cost divided by $J$ for
$c_1=9.1$ is at most
\[
 5.49+\max\{0,\lg3+4-(1.5-4.5\cdot10^{-6})/.715\}<9.1
\]
by $d<.715H$ and $N_v d<J$. Otherwise even omitting the pairing
gain gives less than $7.95+4.4+4+.001<34$. This proves
\eqref{O:recover}.
\end{proof}

\subsection{The last determinant and the two possible signs}\label{O:finish}
\begin{proof}[Conclusion of the proof of Proposition~\ref{O:height}]
Use $Z=1$ in the short family and $Z=\lceil\sqrt{H_0}\rceil$ in
the long family. Put
\[
 g_i=\lfloor b_i/Z\rfloor,\qquad a_i=Zg_i,\qquad d_i=a_i+Z-1,\qquad
 P_i(Y)=\binom{Y-a_i}{b_i-a_i}\binom{d_i-Y}{d_i-b_i}.
\]
This polynomial of degree $Z-1$ is integral on all integers; on the
integer interval $[a_i,d_i]$ it is the indicator of $b_i$. In order
of increasing layer, using the residue ordering within each layer,
form the square matrix with column index $v$
\[
 \mathcal A_{iv}(X)=Q_i(V_v)P_i(b_v)
    (\epsilon_v\phi^{j_v})^{g_i} X^{g_i b_v}.
\]
At $X=W_0$ the nonzero vector $(C_v)$ is in its kernel: expand the
two polynomials into moments at $\ell=g_i$. In the short case
$g_i=b_i<H_0$, $h=0$ and the degree of $Q_i$ is below $T_{g_i}$.
In the long case $g_i<Z$, $h<Z$ implies $h+cg_i<2Z$ and the
horizontal bound of Subsection~\ref{O:tri} suffices.

The largest possible power in the determinant comes only from
permutations preserving the intervals of length $Z$. Indeed each
interval has equally many rows and columns, and an inversion between
distinct row intervals with strictly inverted column layers can be
swapped to increase $\sum_i g_i b_{\pi(i)}$ strictly. Within an
interval $P_i$ then forces equal layers. After extracting column
units there, the layer determinants of $Q_i(V_j)$ are odd integers
by Subsection~\ref{O:columns}. Hence the leading coefficient is a unit
above $2$ and all coefficients are integral. At a prime where $W_0$
has negative valuation the leading term alone has smallest valuation,
so the determinant cannot vanish, also when constant. This contradiction
proves $k<k_0$. Finally $L\le2^{k_0-1}$, $\phi^3>4$ and
$F_n\le(3/2)w^A$ give
\[
 n\le2+(A\lg w+\lg(3/2))/\lg\phi<2^{k_0+\lceil\lg A\rceil}.
 \qedhere
\]
\end{proof}

\begin{corollary}\label{O:slots}
For pairs in these two families arising from the projections of
Subsection~\ref{sub:13.1}, only $(0,-)$ and $(3,+)$ are possible.
More precisely, with the global modulus $M=1053360$ of
Subsection~\ref{sub:11.1},
\[
 D_0=2M\prod_{p\le397}p\mid I-h,
\]
where $I=n,h=0$ for an even index and $I=\pm n,h=3$ for an odd index,
with the sign of the latter index chosen to give the congruence.
\end{corollary}
\begin{proof}
For odd $n$ we have $3\mid n$ and $F_n\equiv2\bmod4$ by
Subsection~\ref{sub:1.1}. A difference is divisible by four, by
$B\ge7$ for even $w$ and by evenness of $A-B$ for odd $w$.
Only rows I and III of Subsection~\ref{sub:13.1} occur, since rows
II and IV require $(7,4)$ and $(5,1)$ respectively. Thus for even $n$
we have $M\mid n$, and for odd $n$ we may choose $I=\pm n$
congruent to $3$ modulo $M$ since $F_{-n}=F_n$.

For the even index suppose the sign is positive. We give a shorter
alternative to the $161$-prime argument of Subsection~\ref{sub:11.1}
for these two families. Start with $V=80\mid n$
and successively test primes $p\equiv3\bmod4$ up to $1327$.
Select $p$ once if $d=p-1$ or $p+1$ divides the current $V$
and $p\parallel F_d$. Then $v_p(F_n)=1+v_p(n)$. Indeed in
$\mathsf M^d=F_{d-1}I_2+F_d\mathsf M$ for the recurrence matrix $\mathsf M$, the scalar
is invertible modulo $p$. If the off-diagonal valuation is $t\ge1$,
raising to the $p$th power gives valuation $t+1$ from the linear
term; terms $2\le j<p$ have valuation at least $1+jt\ge t+2$
and the last at least $pt\ge t+2$. Raising to a power prime to $p$
leaves the valuation unchanged. Iterating and using $p\nmid d$
gives the assertion. If $p\nmid w$, then $w^{A-B}\equiv-1\bmod p$,
giving an element of order four in contradiction to $4\nmid p-1$.
Thus $1+v_p(n)=Bv_p(w)$ and $p^{B-1}\mid n$. As $p\nmid V$ we may
update $V\gets Vp^2$. The $47$ selected primes have product exceeding
$2^{378}$, while $U\le336(B-1)$ for the height exponent of each
listed pair. This contradicts Proposition~\ref{O:height}.
We may now apply the common divisibility argument of
Subsection~\ref{sub:11.6} to precisely the two stated slots, without
using that divisibility to exclude the other sign.
\end{proof}

\subsection{Finite parameter inequalities}\label{O:checks}
The certificate routine \path{continuation39/freeze/00e.sage}
uses exact integers and
rationals and outward-rounded real intervals of $160$ bits. It
enumerates the $82023$ odd primes other than $5$ below $2^{20}$,
using certified successive primes. For $C(Q)$ use integer square root
in the square case and otherwise the unambiguous interval floor.
The two small-prime and tail sums above are below $1.837$ and $.003824$
respectively, and $W<6.012,32.690$ for $a_*=12,20$ respectively.
The finite gamma bounds use the displayed $128$ and $16$ terms;
the dyadic estimate uses
$5a_1+a_2+2a_3+(7/2)a_4<10.2$, $a_5<.1$ and monotonicity.

For every odd $A$ from $75$ through $355$ inclusive, evaluate
\eqref{O:F} at $a_*=12$ and test the short scale inequality at
$k_0$, its positive derivative, the horizontal degree bound and the
last remainder inequality of Subsection~\ref{O:short}. The least
scale margin among the $141$ choices is $>7.490$. For the $562$
distinct long rows use $a_*=20$ and test the scale inequality,
derivative, rectangular and triangular inequalities at $k_0$.
The least scale margin exceeds $1.955$; the least difference in
\eqref{O:hor} before subtracting $10^{-6}$ exceeds $.01342$.
In \eqref{O:ver} the least difference, at $A=811$, is
$176205437/647944565730000>0.000000271$.

For both lists check uniqueness, coprimality, oddness, $7\le B<A<15B$
and membership of $A$ in the corresponding parameter range or table.
For the long list its recorded third entry is at least $N$ and
may replace it in the upper bound. The minimum of $336(B-1)$ minus
the chosen bound exponent (using that third entry when present) is
$5$ and $1315$, respectively. In the increasing prime test starting at
$V=80$ use $d$ recurrence steps modulo $p^2$ from $(0,1)$ for each
eligible $d$ in order $p-1,p+1$, stopping at the first success for
that prime. Success requires a nonzero first entry divisible by $p$;
check that the second is prime to $p$ and that $p\nmid dV$ before
updating. The separate test starting with $D_0$ is not used here.
The product has bit length $379$. These loops are finite by the
specified endpoints. Thus for every pair in the two lists, all its
lifts satisfy the stated height bound, and with the preceding index
projection only the two indicated slots require further exclusion.
\endgroup
\section{Two simultaneous residue representatives in one arithmetic model}\label{sec:H1}
\begingroup
\DeclareUrlCommand\path{\def\UrlFont{\small\ttfamily}\def\Urlmuskip{0mu plus .2mu}\def\UrlBreaks{\do\/\do\.\do\_\do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M\do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z}}
\newcommand{\bx}{\mathbin{\boxplus}}
\newcommand{\ent}{\operatorname{Ent}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\rat}{\operatorname{Rat}}
\newcommand{\pre}{\operatorname{pre}}
\newcommand{\shp}{\operatorname{shiftProj}}
\newcommand{\prb}{\mathbb P}
\newcommand{\ex}{\mathbb E}
\newcommand{\lgx}{\log_2}
\newcommand{\iin}{\mathbf 1}
\newcommand{\degg}{\mathcal D}
\newcommand{\lec}{\preccurlyeq}
\newcommand{\Aa}{\mathcal A}
\newcommand{\ppp}{\mathcal P}
\newcommand{\hh}{\mathfrak h}
\subsection{The hypothetical solution and the three scales}
Write $d_0=\gcd(a,b)$, $A=a/d_0$, $B=b/d_0$, $G=A-B$ and $w=x^{d_0}$. Thus
\[
 F_n=w^B(w^G+s),\qquad s\in\{-1,1\}.
\]
The four representations of $F_3,F_6,F_9,F_{12}$ are respectively
$4-2,16-8,32+2,128+16$. Reduction to any one of them forces $w=2$, hence $d_0=1$. A further solution therefore gives a further reduced solution; we allow arbitrary multiplicities in $w$, including perfect powers. In particular $B\ge7$ by Section~\ref{sec:1}. We do not need the additional congruence of Sections~\ref{sub:11.6} and~\ref{sec:13} here.

Fix one entire row of the height construction of Sections~\ref{sec:H5a}--\ref{sec:H5b} and one actual pair in that row. The input inequalities we use are
\[
 1\le\ell\le7,\qquad 122\le h=2A\ell\le2730,\qquad G\ge15\ \text{odd}.
\]
Off the family $Y$ (a label, distinct from the numerical scale $Y$ below) we have $A\ge51$, $G\ge25$; on it $39\le A\le78$, $\ell=4$, $L=254$. Thus the two short scales $1/h,1/(2A)$ are bounded by $1/122,1/102$ in the former case but by $1/312,1/78$ in the latter. In both cases their sum is at most $1/51$, giving the common allowance $(3+2/51)M+16<3.04M$ for the total length used below. These are restrictions on the input rows, not consequences of the eventual exclusion. Parameters are always taken from the same row.

The right side is even; the recurrence modulo $2$ repeats $0,1,1$, so $3\mid n$. The Lucas numbers with initial values $2,1$ and the same recurrence satisfy $L_n=2F_{n+1}-F_n$. Since $F_{n+1}^2-F_{n+1}F_n-F_n^2$ starts at $1$ and changes sign at each step,
\[
 U=F_n/2,\quad V=L_n/2,\quad u_0=-(-1)^n,\qquad V^2=5U^2-u_0 .
\]
Here $U,V$ are positive coprime integers. If $V$ is even then $U$ is odd and $V^2\equiv4\bmod 8$, so the odd part $V'$ of $V$ is at least $V/2$. The factors $V',w,(w^G+s)^2$ are pairwise coprime: every odd prime of the last two divides $U$, and $\gcd(w,w^G+s)=1$. They divide $V,w,20U^2$, respectively; the prime support of the product $Vw(20U^2)$ is contained in that of $10Vw(w^G+s)$.

Set
\[
 H=\ln\max(5U^2,V^2),\qquad J=(1+2^{-24})H,\qquad t=J^{1/d}.
\]
For $\phi=(1+\sqrt5)/2$, induction gives $F_n\ge\phi^{n-2}$. Putting $z_0=(\phi-1)/(\phi+1)$ gives $2\ln\phi\ge4(z_0+z_0^3/3)>.95$ since $\phi>1.618$, whence $H>.95(n-2)$. Also
\[
 5(1-2^{-15})^2/4\le e^H/w^{2A}\le 6(1+2^{-15})^2 .
\]
Consequently $0<H-2A\ln w<4$, $|\ln V'-H/2|<2$, $|\ln w-H/(2A)|<2/A$ and $|2\ln(w^G+s)-GH/A|<6$.

All terminating decimals are exact. The letters $k,b_0,\sigma$ are scale exponents, unrelated to the sign or the original exponents.
\begin{center}\small
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{rrrrrrrrrrrrrr}\toprule
$L$&$N$&$d$&$\sigma$&$b_0$&$k$&$u_*$&$z$&$z'$&$q$&$g$&$r_1$&$r_2$&$r_3$\\\midrule
216&8530&39.49&.0458&1.4593&15.9793&15.9197&.1181&.1202&64.2353&7.885&33&82&196\\
219&8638&39.44&.0451&1.4578&15.9621&15.9033&.1166&.1187&64.1625&7.885&33&82&196\\
254&9983&39.30&.043&1.458&15.914&15.857&.111&.113&63.955&7.840&32&80&192\\\bottomrule
\end{tabular}
\end{center}
Suppose $n\ge2^N$. In order, $N-dL=.16,.64,.80$, so $J>.94\cdot2^N>2^{dL}$ and $t>2^L$. Put $R_0=\lfloor2^{(4L-32)/39}\rfloor$, $M=R_0^{13}$. Then $M<t^{1.30}$, $R_0^{60}<t^6$, $M^2<2^{N-20}$, and $2t^2\le J/M^2$ since $J=t^d$. We use
\begin{align*}
 Y&=82\ln t+4,& r&=2+b_0/2+\sigma,& v&=2+\sigma/2,& f&=2r+v,\qquad c=2-b_0/2,\\
 \rho&=4Yt^r,& \Theta&=64\rho,& \varepsilon&=2^{-22}t^{-f}/Y^3,& \delta&=\Theta^2\varepsilon=t^{-v}/(64Y),\\
 \lambda&=.7t^k,&\Lambda&=\lceil t^{k-\sigma/2}\rceil,& D_*&=t^q,& \xi&=.94t^{-\sigma}.
\end{align*}
From now on $Y$ in formulas denotes the logarithmic parameter. For clarity, the routine strict numerical comparisons here can all be made as follows. For $CY^i(\ln t)^j/t^\omega$ with $i,j\ge0$ and $\omega\lfloor L\ln2\rfloor\ge i+j$, the logarithmic derivative is nonpositive. At $2^L$ use
$.6931471805599453<\ln2<.6931471805599454$ (sum $2\sum_{i=0}^{19}3^{-2i-1}/(2i+1)$ with remainder below $3/3^{41}$). Bound $2^{L\omega}$ below by extracting its integer exponent and summing the exponential series through degree $24$ at $\{L\omega\}\cdot.6931471805599453$. In particular the upper bounds for $319000\ln t/t^z$ in the three rows are $.999805,.995724,.182899$.

Let $\ppp$ consist of all primes in $[J^{10},2J^{10}]$ and put $I=|\ppp|$. Every fraction discarded will have denominator $I$. To see $I\ge J^9$, let $P(m)$ be the product of the primes up to $m$. The new primes give $P(2k)\le P(k)\binom{2k}k$ and $P(2k+1)\le P(k+1)\binom{2k+1}k$. The two middle entries in the odd row are equal, so each is at most $4^k$; induction from $0,1$ gives $P(m)\le4^m$. For $m=\lfloor J^{10}\rfloor$ the central binomial coefficient is at least $4^m/(2m+1)$. Each valuation is the sum of $\lfloor 2m/p^i\rfloor-2\lfloor m/p^i\rfloor\in\{0,1\}$ over $i\ge1$, so each prime power contributes at most $2m$, with exponent at most one for $p>\sqrt{2m}$ and zero for $2m/3<p\le m$. Using $P(\lfloor2m/3\rfloor)$ gives
\[
 I\lgx(2m)\ge 2m/3-\lgx(2m+1)-\sqrt{2m}\lgx(2m)>m/2 .
\]
Indeed for $a_0=\lgx J>100$ the losses are at most $33a_0J^5<J^{10}/12\le m/6$ (induct on the integer part for $2^{a_0}>100a_0$). Thus $I>J^{10}/(44a_0)>J^9$.

\subsection{Fixed models, rules and quantifiers}
Throughout this section the input \texttt{AAC11} is the readable source at commit
\path{d4095ece07abc1a29b3b774a14932f72dc158b13}.
For precise declaration references in this section use paths under \path{src/P}, suppressing \path{.lean}. Write
$F=$\path{Framework}, $T=F/$\path{PrimePowerFiltrations},
$B'=T/$\path{GoodRuleTowers}, $E'=T/$\path{EquivariantRules},
$R'= $ \path{ResidueGeometry}, $N'=R'/$\path{DenseGeometryEstimates},
$A'=R'/$\path{ResidueApproximation}, $V_*=R'/$\path{ScaleRegimes},
$I_0=$\path{GaussianGeometryEstimates/BoundedFiltrationIntegrals}.
These abbreviations apply only to source references; they are not variables in formulas. A file followed by a dot specifies the declaration therein, with the local namespace understood.

{\rightskip=0pt plus 3em For the first choice use \path{GaussianGeometryExistence/Diophantine/BinaryGaussianModel.nonempty_binaryGaussianModel} in \path{Arithmetic.G}, then $F/$\path{GaussianModels/StepRankIntegrals/SurjectiveIffValuation.nonempty_arithmeticGaussianGeometry_of_binaryModel},
$F/$\path{SubmoduleSystems/LatticeSystemsAndDegrees/NonemptyArakelovDegree.nonempty_arakelovDegree} and $I_0/$\path{DegLog3.degLog_2} in \path{ExplicitBounds.EffectiveInequalities.FiltrationHeightBounds}. Fix the resulting arithmetic Gaussian geometry $\Aa$, Arakelov degree $\degg$ and its \path{NumberFieldAlgebraMapCondition} with constant $2000$. The degree is the negative integral of step degrees, nonnegative on generated points by $F/$\path{ArakelovDegreeBounds/FiltrationHeights/MvPolynomialLog}:23. Write $\rat(u;R,B)$ for $I_0/$\path{IsRat.IsRat}: finite step generation, first moment zero, step support in $[-R,R]$, $\degg(u)\le B$.\par}

For each $p$ apply $F/$\path{PointHyperplaneModels/EmbeddingsAndLimits/Core.coreInProof_6} to this reduction geometry with \path{existsAlgebraicClosureZMod} at $p$. On the resulting dense $W_p=c_p.W'$ use $T/$\path{StableGLAndDigitModels/PrimeDigitModel.nonempty_primeDigitModel} and, since $p\ge7$, $B'/$\path{PrimePowerFiltrationSystem.nonempty_primePowerFiltrationSystem_of_seven_le}. Fix the embedding $\iota_p=c_p.$\path{evalEqZero_2}, its image $C_p$, the digit model and the system $S_p$ once for that prime, not per depth, window or test.

Distances $d_1,d_2$ are the absolute first and quadratic mean norms of the difference under the joint rank distribution of two filtrations. Write $|x|=d_2(x,0)$, $\langle x,y\rangle=(|x|^2+|y|^2-d_2(x,y)^2)/2$ and $x\bx y$ for twice the geodesic midpoint. We retain parentheses. Local variables depend on finitely many coordinates of the mixed product of uniform alphabets, with arbitrarily many independent copies of each alphabet. Write $P_Z$ for projection onto the fixed cone of the stabilizer of $Z$ under renamings, $\pi$ for projection onto all invariants, and $\ent(Z)$ for the entropy filtration of the partition. A point is polar if its pairing with every invariant is nonpositive; on uniform local inputs a centered equivariant rule commutes with renamings and takes polar values. This last condition is stronger than a zero first moment.

Reduction preserves the rank law of one point; for pairs we use nonexpansion, not preservation of intersections. In the above \path{Core}:38--52 the fields \path{isometryInProof.dist_eq}, \path{coneIdentityMatrixEq}, \path{isometryDistEqEq}, \path{valueEqZero_31} give preservation by $\iota_p$ of distance, $\bx$, nonnegative dilation and zero. The fields \path{isometryDistEqEq_2}, \path{submoduleLocEq_2} preserve pairing and radius, rank measure and first moment; \path{submoduleLocEq}, \path{submoduleLocEq_3}, \path{rangeStepEq} commute with renaming, clipping and local entropy. For negative coordinates take $c_p.F$ with the partition path of the block supplied by \path{PartitionPath.submoduleCondition_2} applied to \path{le_top}. Constant translation and integer resampling revisit old levels and preserve the levelwise criterion \path{rangeIff_10}. The image is closed by completeness and isometry, convex by midpoints and dyadic approximation. Interpolation will require distinct reduced nodes; commutation for finite group projections follows by simultaneous ordered averaging in Section~\ref{sec:H2a}, without surjectivity.

Fix $\lambda\le l\le.7007t^k$, $0<\eta\le\xi$. Define
\[
 \eta_+=\eta+2/\rho,\quad L_0=l(1-\eta/4),\quad
 \theta=l(2-\eta_+/2),\quad R=l(1+\eta_+/2).
\]
Thus $\eta_+<.001$, $\theta+R=3l$ and $2\ln p\le Y^2\le t^2\le J$. Binary entropy satisfies $\hh(x)\le x(1-\ln x)$, so $\hh(2J^{-3})+2J^{-2}\le4J^{-2}$ and $16l\sqrt{4J^{-2}}<1$. This proves $V_*/$\path{SourceIdx.NumberFieldLogHeightCondition} at depth two for either $t$ or $Y$. For widths $\eta,\eta_+$ take towers $L^-,L^+$ by $B'/$\path{GoodRuleTower.strictMonoEqUniv} on the same digit model. The open windows $(l(1-\eta/4),l(1+\eta/2))$ and its wider counterpart lie in $(2,p/2)$ since $2<.999l<1.001l<p/2$. For every such tower the \path{link} field of $B'/$\path{PrimePowerFiltrationSystem}:13--28 identifies $G^\pm_j=L^\pm.G\,j$ at uniform inputs with $S_p.Z$ for its window indicator. For a common uniform input of depth at least $j,j'$ the field \path{gram} gives $\min(j,j')$ times the weight inner product. No disjointness of windows is required.

Put $D_i=\lceil J^{80}\rceil^i+2$. Then $2D_iJ^{45}\le D_{i+1}$, $p^2\le D_1$ and $800\ln D_{57}\le800\cdot4618\ln J\le t^2$. A good name is a local integer variable $V$ admitting for each $p$ a local uniform variable modulo $p^2$ differing from $V$ modulo $p^2$ with probability at most $2J^{-5}$. A compatible test $E$ is uniform local with mismatch at most $J^{-4}$; no independence from the name is required. Least nonnegative representatives of uniform variables modulo $D_i$, $i\ge1$, are good names: reduce full blocks of $p^2$ and redraw the tail with an independent uniform letter, costing at most $p^2/D_i$. Reduction to lower digits preserves uniformity and does not increase mismatch.

For rules on the same group let $C_a(x,y)$ mean that for every jointly uniform local pair $U_1,U_2$,
\[
 d_2\big(x(U_1+U_2)\bx y(U_2),x(U_1)\bx y(U_2)\big)\le a .
\]
Write $x\lec y$ for $C_0(x,y)$, the relation \path{Le}. Negative shears follow by replacing $U_1$ by $U_1-U_2$ and reversing the distance, not the rules.
\begin{proposition}\label{prop:H1output}
For each window pair one can fix, off a fraction $10\varepsilon$ of the primes, two equivariant rules $y_j$, $j=1,2$, per prime. For each good name $|V|\le D_{52}$ one can then fix two arithmetic points $v_j$ and discard at most a further $2\varepsilon$. For all remaining primes and all compatible tests simultaneously,
\begin{align*}
 &\rat(v_j;6\Theta^2lt^2,3\Theta^2D_*),\qquad
 d_2(\red_p v_j,\iota_p y_j(E\bmod p^j))\le l\delta,\\
 &\exists b_{pj}\in C_p:\ d_2(\red_p v_j,b_{pj})\le10\Theta^2,\qquad
 C_{l\delta}(lG^-_j,y_j),\quad C_{l\delta}(y_j,lG^+_j).
\end{align*}
\end{proposition}
We prove this in the remainder of the section. We use only the finite-input arithmetic operations of Section~\ref{sec:H2a} (addition, ordered projection samples and matrix evaluation), whose proofs require the fixed models but not this proposition.

\subsection{A common starting point for both shears}
Set $q_i=D_{\max(57-i,0)}$ and choose distinct letters supporting independent uniform coordinates $X_i\bmod q_i$ ($i=0,1,2$). Use $[\,\cdot\,]$ for a least nonnegative representative and $f_i=[X_i]\bmod p^2$. For $h=0,1$ let $g_h(v)$ add $v[X_{h+1}]$ to coordinate $h$ modulo $q_h$ and fix the rest. These renamings add in $v$ and have inverses $g_h(-v)$. They are the two boxes of $V_*/$\path{SourceIdx}:54--62. The finite support $\mathcal I$ contains the first two letters; at every new step choose a fresh third letter outside it. Put
\begin{align*}
 H_0&=2^{21}\ln t,& K&=\lceil t^k\rceil,&
 N_0&=\lceil .8\cdot 2^{72}Y^7t^{2f}\rceil,&
 \Delta&=t^{3k+2z+z'},\\
 \tau&=l\varepsilon/64,& \tau'&=.99\tau,&
 \alpha&=1-2i/K ,
\end{align*}
where $i$ counts updates. The scale comparisons above give $N_0<t^{u_*}$, $7500N_0<K$, $\varepsilon>t^{-g}$.

Maintain an arithmetic point $u$, and for each retained $p$ a test $a_p\in W_p$ and a copy $b_p\in C_p$. The first moments of $u,a_p$ vanish; that of $b_p$ need not. The test is fixed by the stabilizer of the support partition $Z=\operatorname{submoduleSize}(\mathcal I)$. For a uniform pair $A$ modulo $p^2$ independent of $Z$, write (distinguishing the function $X_\alpha(\cdot)$ from the letters $X_i$)
\[
 X_\alpha(A)=\alpha L_0G^-_2(A_0)\bx\alpha L_0G^-_1(A_1\bmod p).
\]
Our invariant, with $\mathbf f=(f_0,f_1)$, is
\begin{equation}\label{eq:H1hermite}
 d_2\big(X_\alpha(A+\mathbf f)\bx a_p,X_\alpha(A)\bx a_p\big)
 \le12ilJ^{-3/4}.
\end{equation}
The test $a_p=L_0\ent(X_0,X_1)$ satisfies it initially by $N'/$\path{NamesSubmoduleSize.namesSubmoduleSize}, since $q_{i+1}J^{45}\le q_i$ for the two boxes and $q_i\ge2$.

The squared radius of the arithmetic entropy point is the entropy, at most $2\ln D_{57}\le9236\ln J\le H_0/4$. Discretize at mesh $l^{-2}$, clip at $\pm b$ with $b=t^z-1$, center by subtracting the first moment, then multiply by $L_0$. Indeed $F/$\path{ArakelovDegreeBounds/BoundedStepFiltrations/ExactModel.submoduleSizeSubmoduleCondition} gives the Gaussian moment condition, and \path{IntegrableDoubleFactorialCondition.distIdentity_15} there, at $\sqrt{H_0},b$ and $m=\lceil100\ln t\rceil$, bounds the squared clipping error of the original point by
\[
 b^2(2mH_0/b^2)^m\le b^2t^{-100}\le l^{-4},
 \qquad 10\sqrt{mH_0}\le159500\ln t<t^z/2\le b .
\]
Discretization adds at most $l^{-2}$ in distance, clipping is nonexpansive, and centering cannot increase distance to a zero-mean point. The centering correction is at most $2l^{-2}$ before dilation. Thus the support half-width is at most $lt^z$ and the \path{filterLocal} field of \path{NumberFieldAlgebraMapCondition} gives degree at most $2000l(\sqrt{H_0}+l^{-2})\le l^2$. Both reduction and embedding preserve the partition; resampling and clipping use old levels or the top and bottom. Thus the true reduction belongs to $C_p$ and can serve as $b_p$, at distance at most $1$ from $\iota_pa_p$. Initially $|u|^2\le l^2H_0$.

\subsection{One rounding phase and a joint potential}
In the potential, $A_1$ denotes a scalar constant, not a coordinate. Put $A_1=2^{32}N_0$, $\beta=1/(4096N_0)$, $\Phi(e)=(1+e^2/A_1)^{128}$ and $e_p=d_2(\red_p u,\iota_pa_p)$. Use the potential
\[
 \mathcal V=\frac{\degg(u)}{N_0\Delta}
 +\frac1I\sum_{p\ {\rm retained}}\big(\Phi(e_p)+l^3d_1(\red_p u,b_p)\big).
\]
Initially $\mathcal V\le3$. For a uniform $\theta_0\in[0,1)$ resample $u,b_p$ at levels $a\mapsto\theta_0+\lceil a\rceil$, obtaining $w_0,b'_p$; keep $a_p$ unchanged. The resampled inputs have finite step ranges: the initial copy is the actual reduction, and integer-step evaluation, dilation, translation and clipping preserve finiteness. Thus the rounded tuple is constant between finitely many phase breakpoints, with endpoint choices immaterial for integration. Its potential is measurable even if the fixed tests are not finite-step. From the bound $R_i=lt^z+4i$ the new half-width is at most $R'=\lfloor R_i+2\rfloor$. Integrating step degrees over unit intervals gives expected degree $\degg(u)$. The integral for $d_1$ uses twice the rank of the join minus the two ranks at each level; hence its expectation after common resampling is the old $d_1$. This comparison is made after actual reduction.

Under the joint rank law $(X,Z')$ of the reduction and test, the first coordinate becomes $\lfloor X-\theta_0\rfloor$, as is seen by testing all upper quadrants. Its increment has mean $-1$, second moment $1+\{X\}(1-\{X\})\le5/4$ and absolute value at most $2$. The two old first moments agree, so the cross term vanishes in expectation. For the new distance $x_p$,
\[
 \ex(x_p^2-e_p^2)\le5/4,\qquad |x_p^2-e_p^2|\le4e_p+4 .
\]
The quotient $v_0=(x_p^2-e_p^2)/(A_1+e_p^2)$ has magnitude at most $6/\sqrt{A_1+e_p^2}$. The quadratic remainder coefficient in $(1+v_0)^{128}$ is bounded by $8128\exp(756/65536)<2^{14}$. Since $128\cdot5/4+36\cdot2^{14}<2^{20}$, we get $\ex\Phi(x_p)\le(1+\beta)\Phi(e_p)$. Sum before choosing a phase: one $\theta_0$ gives rounded potential at most $(1+\beta)\mathcal V$ for both directions and all primes together.

\subsection{Nodes, integral matrices and reduction}
For either $h=0,1$ use this same $w_0$. Let $m'=\lceil8J^{10}/K\rceil$. The integer-step points $g_h(s)w_0$ have common radius $r_0$. Apply $A'/$\path{DropFinProdFinEquiv.neZeroSupportMonomial} in characteristic zero over $\Q$ with $K,m'$ and this family. As specified by $A'/$\path{NameIsRat}:11--16 this supplies $K$ nodes $1\le v\le Km'$ with matrices $\left(\begin{smallmatrix}1&-v\\0&1\end{smallmatrix}\right)$ and rows $g_h(v)w_0$. Write $F_h(s)$ for the fiber of this one saturated filtration at $(s,1)$ divided by $K$. Then
\[
 \Psi_h=\frac1{Km'}\sum_{s=1}^{Km'}d_2(g_h(s)w_0,F_h(s))^2
 \le r_0^2-|F_h(0)|^2+4r_0^2/K.
\]
Equal nodes would give identical matrices and points, contradicting \path{Data.pairwise_point_ne}. The nodes and nonzero differences have absolute value at most $9J^{10}$ and each has at most $11\ln J/\ln2$ prime factors. Excluding zeros and collisions costs at most $44t^{2k}\ln J/J^9<t^{-30}$ per direction. At other primes take the reduced matrices and the true reductions of the rows, with the same $R'$. Determinant one and distinct first-row nodes give \path{ResCondition}. If $s$ avoids the nodes modulo $p$, then $(s,1)\ne0$ and every $s-v$ is nonzero, giving \path{subalgebraMvPolynomial}, in particular at $s=0$. Over $\Q$ we use the saturated arithmetic family itself: off its nodes, $F/$\path{BinaryFormFiltrations/SaturatedFamilies/ValueEqZero.stepIdentityUnusedVariablesEq}:33 gives its evaluation. Only for the residue family do we further identify this off-node fiber with the finite projective reading \path{hZImpl}, by the same identity and $E'/$\path{MulIdentity.rangeBoundOnePointEq}.

Put $S=KR'$, $B_1=K\degg(w_0)$, $H'=Km'$. For $S=0$ all rows vanish and there is no error. Otherwise $h'=\ln(2H'S)\le11\ln J\le t$. Inductively $\mathcal V<5$ before rounding, so $\degg(w_0)\le6N_0\Delta\le D_*/4$. For $i<N_0$ we have $R'\le.702t^{k+z}$, $K\le1.00001t^k$, thus $S\le t^{r_1}$, $B_1\le t^{r_2}$ and $K(R')^2\le t^{3k+2z}/2$. By $F/$\path{ArakelovDegreeBounds/MapDegreeDefects/ScalarColumnImage}:110--117,147--157, \path{goodReduction} gives nonnegative costs $f_p$ independent of $s$ with
\[
 \sum f_p\ln p\le2S(B_1+2000S^2h')\le4t^{40}J^2 .
\]
The squared distance between actual reduced evaluation and local evaluation before division by $K$ is at most $4Sf_p$. Discarding $f_p>t^{-r_3}$ costs at most $8t^{40+r_3}/J^7\le t^{-30}$, leaving distance at most $l^{-5}$ even before normalization.

The pair $(0,1)$ is primitive of height zero, so \path{clsInProof} bounds the degree by $B_1+2000S^2h'$. After division the increase is at most $11000\ln J\cdot t^{3k+2z}\le\Delta$. Finite generation follows from \path{ArithmeticGaussianGeometry.imageSubset}; the total order bounds support by $S$ before division. By \path{ValueEqZero.sumIdentity_3}:51 the characteristic-zero fiber has first moment the sum of row moments. Thus $F_h(0)$ has the first moment of $w_0$, of magnitude at most $2$; centering restores support within $R_{i+1}$ without changing degree.

\subsection{The exact local Hermite update}
Fix a retained prime. Let $\mathcal H$ be the unnormalized \path{hZImpl} at zero of the reduced node list. For a uniform triple $A$ independent of the enlarged support $Z$, let $A(v)$ change coordinate $h$ to $A_h+vA_{h+1}$ and restrict to the first two coordinates. Put $j=1-h$, $r'=\alpha L_0$, and write $I'$ for the narrow window. For arbitrary labels $z_v$ fixed by the stabilizer of $Z$, we claim that a rule $y_h$ independent of the labels satisfies
\begin{equation}\label{eq:H1update}
 \frac1K\mathcal H\big((X_\alpha(A(v))\bx z_v)_v\big)
 = y_h(A)\bx\frac1K\mathcal H((z_v)_v).
\end{equation}

Reduce the two active coordinates to depth $j+1$, obtaining $B_1,B_2$ (local notation); reduction commutes with the linear expressions. Use the single lifting model $O$ of $L^-.\mathrm{step}\ j$. The rule $Q=r'G^-_{j+1}$ has base $r'$ and new weight $\gamma=r'\iin_{I'}$. Take auxiliary windows of width $1/8$ at $l'=.98l,1.01l$, with $2\le l'\le p/2$. In each application multiply the indicator lift by $l'$ and use $(1/8,l')$ as the second admissible window, keeping $O$, $(\eta,l)$ and $L^-.\mathrm{good}\ j$. Use the first conjunct of $R'/$\path{LiftingModels/LiftEqLab.liftEqLab_3} with measurable set $I'$. The lifts $U_1,U_2$ so obtained on $O$ have bases $1.04125l,1.073125l$ and weights
\[
 (1.04125l-\mu)\iin_{I'},\qquad (2\mu-1.956875l)\iin_{I'} .
\]
Indeed $I'$ lies on the descending and ascending segments respectively of the tents in $B'/$\path{IsAdmissibleWindow}:15--28. Use $T/$\path{LiftingModels/Isomorphic}:140,154 and \path{Shift.liftGtAdd} to form
\begin{align*}
 Q_0&=U_1/K\bx(r'-1.04125l/K)G^-_{j+1},\\
 Q_1&=\big(U_2/(2K)\bx(.9784375l/K)G^-_{j+1}\big)
       \bx(r'-1.515l/K)(G^-_j)^\uparrow .
\end{align*}
Here $\uparrow$ reads the required low digits. All coefficients are nonnegative. Both bases are $r'$ even for $j=0$, and the weights are $\beta_0=(r'-\mu/K)\iin_{I'}$ and $\beta_1=(\mu/K)\iin_{I'}$.

Set $D_v=Q(B_1+vB_2)\bx r'(G^-_j)^\uparrow(B_2)$. Equal bases allow $T/$\path{LiftingModels/Shift.Lift.shift}, giving invariance under addition of a $p$-multiple on every uniform pair. This is \path{SrcSubMembershipConstSrcData.OnePointCondition} of $E'/$\path{Trans}; its public \path{OnePointCondition.labIdentity_2} identifies $D_v$ with the label of $\bar v\bmod p$, without asserting $v\equiv[\bar v]\bmod p^2$. For $C=\{\bar v\}$, $|C|=K$, lines 91,98 there turn $\mathcal H$ into \path{fibZMod} on $C$ evaluated at $0$. By $B'/$\path{LabDist.Lift.labIdentity}, independent outer labels split off:
$\mathcal H((D_v\bx z'_v)_v)=\mathcal H(D)\bx\mathcal H(z')$.

By one common renaming use the standard uniform columns and then transport back. Write $d_0,d_1$ for their linear coordinates modulo $p$, $V'$ for the box sum of the two $O.G'$ columns, $e=O.\mathrm{embed}$ and $F=O.Z.F$. The coordinates are independent by $B'/$\path{SubgroupZModOnePointZModPairAddData}:25. With $d(s)$ the corresponding projective linear label, $B'/$\path{MemLabel.addEqAevalIdentity} gives
\[
 e\mathcal H(D)=\operatorname{fibZMod}_{p,C}(s\mapsto F(\gamma,d(s)))(0)\bx(Kr')V'.
\]
On $I'$ we have $\gamma\le\mu$, $K\gamma\ge2\mu$, and outside it $\gamma=0$. By $B'/$\path{IsAdmissibleWindow.cardIdentity_11} the two new weights at $0,\infty$ on $[1,p)$ are $(K\gamma-\mu)_+$ and $\iin_{\gamma\ne0}\mu$, exactly $K\beta_0,K\beta_1$. Use $B'/$\path{SubgroupZModOnePointZModPairAddData.onePointZMod_15} for the passage from the finite point $0$ to infinity. The field $O.$\path{huMatrixEq} of $T/$\path{LiftingModels/NegZeroBoxCondition} extracts $1/K$. Common dilation, $O.Z.$\path{smulEq} and $B'/$\path{MemLabel.finsuppSingleEqMatrixIdentity} yield
\[
 e(\mathcal H(D)/K)=(F(\beta_0,d_0)\bx F(\beta_1,d_1))\bx r'V'
 =e(Q_0(B_1)\bx Q_1(B_2)).
\]
In $T/$\path{StableGLAndDigitModels/Congr} take $G=G^-_j$, $g=1$, $T=O.T$. Both preimages belong to \path{subInProof_15} at $G,1$: on the left use the first part of \path{addEqAevalIdentity} and scaling closure from \path{isClosedInProof_3}; on the right use the first part of \path{finsuppSingleEqMatrixIdentity} and $B'/$\path{MemLabel.AtTopMatrixCondition.uMembership}. The first conjunct of \path{distIdentity_9} pulls zero image distance back to zero distance. No homogeneity of $\mathcal H$ is needed.

For $h=0$ take $y_0=Q_0(B_1)\bx Q_1(B_2)$. For $h=1$ put $P=r'G^-_2(A_0)$. Apply $E'/$\path{MatrixCondition.distIdentity_3} to use $D_v\bx(P\bx z_v)$, and apply $N'/$\path{HcInjective.hcInjective} at depth two to the inactive coordinate with constant $r'$, giving $\mathcal H((P\bx z_v)_v)=KP\bx\mathcal H(z)$. Thus $y_1=P\bx(Q_0(B_1)\bx Q_1(B_2))$. The extracted terms are polar and fixed by their respective stabilizers by centered equivariance of lifts and independence; \path{injectiveAlgebraicClosure} preserves the stabilizer condition for $\mathcal H(z)$. This proves \eqref{eq:H1update}, still with a third coordinate in $y_1$.

\subsection{Passing the invariant to a smaller coefficient}
Set $\alpha'=\alpha-2/K$, $x(A)=X_{\alpha'}(A_0,A_1)$, $y=y_h$. The comparison of base and weight in $T/$\path{LiftingModels/Shift.Lift.mono} applies since $\alpha'L_0\le r'$,
$\beta_0-\alpha'L_0\iin_{I'}=(2L_0-\mu)\iin_{I'}/K\ge0$, $\beta_1\ge0$. Compare the inactive digit using its own indicator lift. To obtain $x\lec y$ for jointly uniform triples $A,B$, group by columns $(A_i,B_i)$. Different columns are independent. Within each column $(A_i+B_i,B_i)$ and $(A_i,B_i)$ are both uniform, also after reduction to the required digits. The two summands on either side in one column are polar and fixed by that column, and their box sum is polar by the second part of $E'/$\path{MatrixCondition.polynomialIffMatrixCondition} and within-column independence. The last part of \path{distIdentity_2} there therefore allows regrouping this column against the rest. At each further combination the combined columns remain independent of the next, with the same polarity argument for their sums. Insert zero for an absent term. The columnwise equalities now combine to give $x\lec y$.

Suppose a point $w'$ fixed by the stabilizer of $Z$ satisfies
$d_2(y(B+\mathbf f)\bx w',y(B)\bx w')\le a$ for all uniform triples $B$ independent of $Z$, extending $\mathbf f$ by $f_2$. Given $A$, choose $B$ independent of $(A,Z)$ and compare
\[
 (x(A+\mathbf f)\bx y(B+\mathbf f))\bx w',
 \qquad (x(A)\bx y(B))\bx w'.
\]
Using $\lec$ with $(A-B,B+\mathbf f)$ and $(A-B,B)$ changes the first terms to the common polar $x(A-B)$, independent of $(B,Z)$. By \path{distIdentity_3} associate $w'$ with the $y$ terms: distance is at most $a$. Alternatively $B+\mathbf f$ and $B$ are each independent of $(A,Z)$. By commutativity and the second part of the same declaration move the $y$ terms outside the parentheses. Projection onto $(A,Z)$ removes these independent polar terms by $E'/$\path{IsCenteredEquivariant.projectionToBaseCongrMatrixEq}; the remaining parentheses are fixed by $(A,Z)$. Nonexpansion proves the same bound for $x$.

Include the fresh third letter in the enlarged support and take $z_v=g_h(v)a_p$. Apply the old \eqref{eq:H1hermite} to $A(v)$ transported by the inverse renaming, then transport forward. Only the $h$th representative can wrap in its addition, with probability at most $vq_{h+1}/q_h\le J^{-5}$ since $v\le9J^{10}\le J^{40}$. The linear forms on either side are uniform. Entropy comparison ($B'/$\path{IsGoodRule}:342 and $E'/$\path{BinEntropyLogCondition}:98) charges at most
$4r'\sqrt{\hh(2J^{-3})+2J^{-2}}\le12lJ^{-3/4}$.
Sum over $K$ rows by $E'/$\path{MulIdentity.distBound_19} and divide by $K$. Apply \eqref{eq:H1update} both at $A+\mathbf f$ and at $A$, since conditional translation preserves uniformity and independence from $Z$. This gives the test for $y$. The comparison just proved, followed by $N'/$\path{BoxBox.zModIdentity_161} to adjoin an independent third letter to any first two, gives \eqref{eq:H1hermite} at $i+1$ for $a'_p=\mathcal H(z)/K$. This point has first moment zero by the sum of row moments. Retain the used third letter in the support and replace it only at the next step.

\subsection{Copies along the same operations and simultaneous stopping}
If some $\Psi_h>(\tau')^2$, use such an $h$, choosing $0$ in case of a tie in eligibility, independently of $p$. First pay $l^{-5}$ for true reduction. Replace the true rows by $\iota_p z_v$ using $E'/$\path{MulIdentity.distBound_19}; each row costs $x_p$, hence the normalized cost is $x_p$. The nodes remain injective in the algebraic closure. By \path{MulIdentity.appInProof}:52, with this injectivity, $c_p.\varphi$, $c_p.$\path{logLeNatAbs} at \path{Unit}, labels $z$ and argument zero, interpolating in the core and embedding agrees with interpolating the images. Dilation by $1/K$ commutes with $\iota_p$. Thus before centering the new distance to $\iota_p a'_p$ is at most $x_p+l^{-5}$ and centering cannot increase it.

For the copy use the preimage of $b'_p$ from the level criterion and apply the very same renamings, matrices, nodes, $\mathcal H/K$ and \path{appInProof}. Subtract the \emph{arithmetic} first moment and clip back to $R_{i+1}$; the copy remains in $C_p$. To estimate it, for two integer row families $X,Y$ form the levelwise join $W=X\vee Y$. At a non-node, unnormalized evaluation $F$ is monotone by intersection of section conditions followed by image. Thus
\[
 d_1(FX,FY)\le2\operatorname{mean}(FW)-\operatorname{mean}(FX)-\operatorname{mean}(FY)
 =\sum_v d_1(X_v,Y_v).
\]
Indeed $F/$\path{PointHyperplaneModels/ProjectiveLineConfigurations/AppRangeCondition.stepBoundInProof_9} and \path{sumIdentity_12} apply locally in characteristic $p$. In $E'/$\path{TowerConstants.hZImpl} each node in the image has a unique preimage and other labels are zero, so reindexing gives the original rows. Apply the three first-moment identities and integrate the join formula; the join is still integer-step. After normalization $l^{-5}$ also bounds the true reduction error in $d_1$. Common translation and clipping are nonexpansive, so the extra potential is at most $l^{-2}\le\beta$. Since $(\ln\Phi)'\le256$ on $[0,\infty)$ and $256l^{-5}\le\beta/2$, $\Phi(x+l^{-5})\le(1+\beta)\Phi(x)$. Discarding terms only helps. Thus
\[
 \mathcal V'\le(1+\beta)^2\mathcal V+1/N_0+\beta,\qquad
 \mathcal V_i\le(3+1+1/4096)e^{1/2048}<5\quad(i\le N_0).
\]

For $|u|^2\le l^2H_0$ rounding gives $r_0\le|u|+2$, hence
$r_0^2-|u|^2+4r_0^2/K\le24lH_0\le(\tau')^2/2$.
Centering cannot enlarge radius, so each update decreases squared radius by at least $(\tau')^2/2$. From the initial bound both directions must pass together after at most
$8192H_0/(.99\varepsilon)^2<N_0$ updates. Use the \emph{old unrounded} point and intersect both last screens. Exclude $e_p>\tau'$ or $d_1(\red_p u,b_p)>l^{-2}$ at cost
\[
 5/\Phi(\tau')+5/l\le\varepsilon/2,\qquad
 (\tau')^2/(2^{32}N_0)>t^{.065}.
\]
For the copy $d_2^2\le4lt^2l^{-2}$ by the support bound. Use $R'/$\path{UnipotentAveraging/RankFuncCarrier.distBound_56} with $m+1=Km'\ge4p$, $8K\le p$, additive $g_h$ and the same reduction error at all avoiding integers. Movement by $g_h(p)$ of $\red_p w_0$ is at most $3\sqrt{\Psi_h}+2l^{-5}$, hence that of $a_p$ is at most $3\tau'+2e_p+5\le6\tau'$.

Since $12N_0lJ^{-3/4}\le\tau'$ and $7500N_0<K$, dilate all three points by $1/\alpha$ at stopping. The error in \eqref{eq:H1hermite} with coefficient restored to $1$ is at most $\tau$, movement at most $6\tau$, distance to the test at most $\tau$, copy distance at most $1$, support half-width at most $2lt^2$ and degree at most $D_*/2$. At each update only the chosen direction needs to survive; the full loss is at most $2(N_0+2)t^{-30}+\varepsilon/2\le2\varepsilon$. Keep the current unused third letter outside $\mathcal I$ for both directions. No terminal name or test has been used.

\subsection{Reading a name without choosing a test}
We specify source references for local implications to distinguish them from definitions. For the numbered conditions in $N'/$\path{PrimeNeZeroCondition} we write $[i]$ locally for the following proofs, all in $N'$:
\begin{center}\small
\begin{tabular}{rlrl}\toprule
$6$&\path{SpanIdentityNotMemErase.spanIdentityNotMemErase}&$8$&\path{PreHx.preHx} applied to $[15]$\\
$12$&\path{ZModLoc2.zModLoc}&$13$&\path{ZModLoc3.zModLoc_2}\\
$15$&\path{HxShiftZMod.hxShiftZMod}&$19$&\path{NamesSubmoduleSize.namesSubmoduleSize}\\
$20$&\path{SubmoduleZMod.submoduleZMod_54}&$23$&\path{ValuationIdentitySize.valuationIdentitySize}\\
$24$&\path{InsertNameValuePos.insertNameValuePos} on $[6]$&$26$&\path{ZModAbel.zModAbel}\\
$32$&\path{ZModLoc.zModLoc_3}&$33$&\path{HcInjective.hcInjective}\\
$35$&\path{LocHat.locHat}&$37$&\path{HyZMod2.hyZMod}\\
$52$&\path{HEInd.hEInd}&&\\\bottomrule
\end{tabular}
\end{center}
In $[23],[35]$ supply \path{DependsOn.dependsOnInProof_7}. We prove the stronger splitting and comparison statements needed below rather than assuming the numbered conditions.

Let $Z$ be local, $x(Z)$ uniform modulo $Q$, $a_p$ fixed by the stabilizer of $Z$, $j\le2$, $2p^j\le m$, $mJ^5\le Q$, $\ln Q\le J$. These are the hypotheses of $V_*/$\path{SourceIdx}:36. Write $\operatorname{Pderiv}(d)$ if for every $T$ independent of $Z$ and integer $S$ determined by $T$ with $|S|\le m$, $p^j\mid S$, there is a renaming $g$ fixing $T$ with
\[
 \prb(gx(Z)\ne x(Z)+S\bmod Q)\le J^{-3},\qquad d_2(ga_p,a_p)\le d .
\]
By $[12]$ first fix an equivariant $Y_p$ satisfying for uniform $E\bmod p^j$ independent of $Z$
\[
 Y_p(E)=P_E\big(a_p\bx l\ent(x(Z)+[E]\bmod Q)\big).
\]
For the arithmetic readout impose also $Q\le D_{57}$, and assume $v_0$ is centered and finitely step-generated, with support half-width at most $H_A/16$ and degree at most $t^{D_u}$ in the type A notation below. Suppose $\red_p v_0$ is within $e_0$ of $\iota_pa_p$ and $h_0$ of a core copy, and $\operatorname{Pderiv}(d)$ holds. For a good $|V|\le m/2$, move its support to a fresh disjoint block, obtaining $V'$ independent of $Z$. Then $U=x(Z)+V'\bmod Q$ is uniform. Add the arithmetic approximation of $l\ent(U)$ to $v_0$, use the ordered projection sample of type A in Section~\ref{sec:H2a} for $V'$, then undo the move. The one sample compares to the already fixed $P_{V'}(a_p\bx l\ent(U))$, not to a future test value.

For type A use $h_A=t^{-60}$, $H_A=t^{a_1}$, $n_A=\lceil t^{n_1}\rceil$, $64s_A=t^{E_0}=\eta_*$, $64f_A=t^{-g}$, $W_A=t^{Q_0}$. Denote the three-row support allowance by $T_*=t^{H_3}$ and degree ceiling by $t^{D_u}$, where
\[
 (a_1,n_1,E_0,Q_0,H_3,D_u)=
 \begin{cases}
 (23.83,39.95,7.96,63.96,21,72)&L=216,219,\\
 (23.70,39.75,7.93,63.60,20.90,70)&L=254 .
 \end{cases}
\]
For entropy and negative coordinates use mesh $l^{-3}$ and clip at $\pm(t^2-1)$. The latter coordinates are negative-order partitions of $T/$\path{AsymptoticGeometry/GaussianGeometryIsDense.negCoordinateFiltration}, not negatives of arbitrary cone points. Entropy is bounded by $\ln D_{57}$ or the sum of two coordinate logarithms, at most $t^2$, and radius by $t$. The moment bounds are \path{ExactModel.submoduleSizeSubmoduleCondition} and \path{powEqSubmoduleSize}:129,131, the latter also giving squared radius equal to block entropy. At scale $t$, cutoff $t^2-1$ and moment order $\lceil t\rceil$, line 67 there gives tail square at most $t^4e^{-t}\le l^{-6}$ since $10\sqrt{\lceil t\rceil}\,t<t^2-1$. Total error before centering is at most $2l^{-3}$; dilation by $l$ or $\theta\le2l$ leaves error at most $1$, support at most $lt^2$ or $2lt^2$, degree at most $l^2$ or $2l^2$. The reduced partitions remain in the same core.

Thus the error to the comparison point is at most $e_0+1+9h_A+3s_A$, copy distance at most $h_0+5$, new loss at most $h_A+2f_A\le\varepsilon$, extra support at most $lt^2+2$, and extra degree at most $l^2+2W_A$. Only now choose any compatible test $E$, move it with $V$, and reduce to $j$ digits. In $[35]$ the independence hypothesis concerns $V'$ and $Z$, \emph{not} $E$ and $Z$. It gives additional error at most $d+1$ to $Y_p$. Undo the move by equivariance. The readout costs at most $e_0+d+4\eta_*$ with loss independent of $E$.

\subsection{Triangular induction and initial row}
Set
\[
 \pre_c x(A)=c\ent(\operatorname{digit}_0 A)\bx x(\operatorname{down} A),\quad
 G(0,j)=G^+_j,\qquad G(i+1,j+1)=\pre_1G(i,j),
\]
where $\operatorname{down}$ drops the lowest digit. At $(k_0,j)$, $0\le k_0\le j\le2$, put $P=\Theta^{k_0}$, $e=Pl\varepsilon$. First fix an equivariant $y$ with
\[
 C_e(lG^-_j,y),\qquad C_e(y,lG(j-k_0,j)).
\]
For a good $|V|\le D_{54-k_0}$ the point read must have support at most $R_1=6Plt^2$, degree at most $B_1=3PD_*$, copy distance at most $10P$ and error at most $e$ to every compatible test value. Each read adds at most $\varepsilon$ loss; previous exceptional sets are counted only once.

At $(0,0)$ take zero. For $j=1,2$ use the common starting point with $i=2-j$. Insert the fresh third letter in the support partition $Z$, take $x$ the $i$th coordinate, $Q=q_i$, $m=2D_{54}$. Then $mJ^5\le q_2$ and $j\le2\le J$. The old $a_p$ is fixed at the coarser partition, the inserted letter was unused, so $[24]$ gives $\operatorname{Pderiv}(48\tau)$ for $(l/L_0)a_p$ and movement at most $2\tau$ of its box sum with $lG^-_j(E)$ when $E$ is shifted by $[x(Z)]\bmod p^j$ for independent uniform $E$. Choose $y$ by $[12]$. By $[13]$ the lower comparison costs at most $2\tau+1$; by $[32]$ the comparison to $l\ent$ costs at most $48\tau+1$, and $[20]$ gives $G(j,j)=\ent$ at uniform inputs. Dilate the arithmetic point and copy by the same $l/L_0<1.001$. Readout error is at most $50\tau+4\eta_*\le l\varepsilon$, copy distance at most $2+5$. Support and degree are bounded by $2.002lt^2+lt^2+2$ and $.501D_*+l^2+2W_A$, respectively, as required.

\subsection{Exact projection on independent blocks}
Let $\mathcal F_6$ denote \path{hZImpl} with nodes $0,2,3$ and evaluation at $6$, and $T_\theta$ the operation $E'/$\path{ShiftProj.aevalEqRange} of adjoining $\theta$ times the negative coordinate and projecting. Put $\mathcal B_\theta=T_\theta\circ\mathcal F_6$. All four residues are distinct since $p\ge7$. For pairs write $A[s]=A_1+sA_2$; here $A_1$ again denotes a coordinate.

\begin{lemma}\label{lem:H1ind}
Suppose $x,y$ are supported on independent blocks, with $Z,Z'$ determined by the respective blocks. If $x,x_0=P_Zx$ are polar, then
\begin{equation}\label{eq:H1ind}
 P_{(Z,Z')}(x\bx y)=x_0\bx P_{Z'}y .
\end{equation}
\end{lemma}
\begin{proof}
First take disjoint finite blocks $I,I'$ supporting $x,y$ in the sense of \path{RenamingDisjointCondition}. Each projection onto the stabilizer of its variable is supported on that block. For independent local sources fixing the respective points by their stabilizers, $E'/$\path{Right.pairwiseGtDisjoint} gives one renaming to disjoint supports; equivariance then transports the result back.

For any invariant $h$ we first show $\langle x\bx h,x_0\rangle=\langle x,x_0\rangle$. Every point of the segment from $x$ to $x_0$ still projects to $x_0$: a shorter distance would contradict the triangle inequality for the original projection, and equality uses uniqueness. By $T/$\path{AsymptoticGeometry/ProjectionToBaseCongr.projIdentity} its pairing with any invariant $h'$ is at most $\langle x_0,h'\rangle\le0$. Hence the cone $\{a x\bx b x_0:a,b\ge0\}$ is polar, since for $a+b>0$ the point is $a+b$ times the point at fraction $b/(a+b)$ on the segment. It is supported on $I$; invariants have empty support. Use $E'/$\path{MatrixCondition.matrixEqZero_6} on $I,\varnothing$ for pairwise orthogonality of the cones. In $T/$\path{AsymptoticGeometry/AsymptoticDist}:72--94, \path{smulBoxIdentityGe} gives \path{SmulBoxMatrixInfixlData}; take its zero, dilation and box fields for \path{SmulBoxSpanDisjointUnionRightData}. Invariants also have those three closures. The second conjunct of \path{distIdentity_39} on $(x,x_0,h,0)$ proves the desired identity without bilinearity.

Set $v=P_Z(x\bx h)$, $s=d_2(v,x_0)$ and $r=|h|$. The four-point inequality $F/$\path{SubmoduleSystems/CAT0Geometry/TendstoLimUnderEqGe2.matrixLeDist_3} applied to $(x\bx h,x,v,x_0)$, the pairing identity and projection variation give
\[
 |v|^2=\langle x\bx h,v\rangle\le\langle x,v\rangle+rs
 \le\langle x_0,v\rangle+rs,\qquad
 |v|^2\le|x_0|^2+r^2-(s-r)^2.
\]
Here $d_2(x\bx h,x)\le r$ by nonexpansion in one summand. Projection Pythagoras yields $d_2(x\bx h,v)\ge d_2(x,x_0)$.

Write $y_0=P_{Z'}y$. For any jointly fixed $u$ first project to the first block by \path{lipschitzWithProj}, $E'/$\path{Subgroup.projMatrixEqPolynomialIff_2} and $T/$\path{AsymptoticGeometry/ProjectionToBaseCongr.projMatrixIdentity}:312. The projected $u$ is $Z$-fixed, so
\[
 d_2(x\bx y_0,u)\ge d_2(x\bx\pi y_0,P_Zu)\ge d_2(x,x_0).
\]
By $E'/$\path{Subgroup.matrixBound_100} and \path{projBound}, replacing $y$ by $y_0$ cannot decrease the joint projection radius: for any jointly fixed test $u$, renamings fixing the first block and $Z'$ fix $u$, exactly the required hypothesis. Thus the original projection has radius squared at most $|x_0|^2+|y_0|^2$. Conversely $x_0\bx y_0$ is jointly fixed with this squared radius; cross terms vanish by independence and polarity of $x,x_0$. Superadditivity of pairing under $\bx$ and the projection identities give pairing with $x\bx y$ at least this same value. By projection variation the squared distance of this candidate to the projection is at most zero.
\end{proof}

\begin{corollary}\label{cor:H1split}
If $U,V$ are fixed by the stabilizers of independent local sources, with $U$ on a uniform block and $U,T_\theta U$ polar, then
\begin{equation}\label{eq:H1split}
 T_\theta(U\bx V)=T_\theta U\bx T_\theta V .
\end{equation}
\end{corollary}
\begin{proof}
Use one $g$ from $E'/$\path{Right.pairwiseGtDisjoint} to move the sources to disjoint blocks $I,I'$. Put $u=gU$, $v=gV$; let $Z_D$ denote the full coordinate partition of $D$, and $n_D$ its negative coordinate. By $E'/$\path{DistBound.submoduleSize_7}, $u,v,u\bx v$ are fixed by the stabilizers of $Z_I,Z_{I'},Z_{I\cup I'}$, respectively, and satisfy the corresponding disjointness conditions. For the three pairs $(D,w)=(I,u),(I',v),(I\cup I',u\bx v)$ apply $E'/$\path{ShiftProj.iocIdentity} with $B=$\path{FamElimInrDepNilData.cardLeMul} at $D$, $T=Z_D$, the reflexive equality for $hB$ and the identity renaming. Thus $T_\theta w=P_{Z_D}(w\bx\theta n_D)$. Finite support allows \path{monoSubsetUnionRightEq}; in particular $u,T_\theta u$ are polar by transport.

By $E'/$\path{DistBound.lamSubmoduleIdentity_2} the combined argument is
$(u\bx\theta n_I)\bx(v\bx\theta n_{I'})$ with its two parts supported on the respective blocks by \path{leTopMatrixCondition} and cone closure. The inverse coordinates $\ent(Z_I),n_I$ are polar by \path{matrixCondition}, \path{matrixCondition_11}, with support by \path{submoduleMatrix_3}, \path{leTopMatrixCondition}. Support of $u$ gives the levelwise cancellation in \path{comapBound}. The second part of $E'/$\path{MatrixCondition.matrixCondition_5} makes $u\bx\theta n_I$ polar, and its projection $T_\theta u$ is polar as well. By $E'/$\path{DistBound.submoduleSize_15} and \path{zInProof}, $Z_{I\cup I'}$ and $(Z_I,Z_{I'})$ determine each other. Formula \eqref{eq:H1ind} now applies. Transport back by the same $g$ using \path{monoSubsetUnionRightEq} and equivariance of $\bx$.
\end{proof}

\subsection{The two triples for the three-point transition}
We require rules $(x,x',Q)$ of depths $j+1,j,j+1$ which are centered equivariant, with $x,x'\lec\ent$ at their respective depths and $Q\lec R\ent$. Fix $Q$ \emph{before} the following inputs. For every jointly uniform pair $A$ independent of a local $Z$ and any three $c_s$ fixed by the stabilizer of $Z$, require, with $s=0,2,3$,
\begin{equation}\label{eq:H1three}
 \begin{aligned}
 D_s&=l x(A[s])\bx l(x')^\uparrow(A_2),\\
 \mathcal B_\theta((D_s\bx c_s)_s)&=
 \big(Q(A[6])\bx R(x')^\uparrow(A_2)\big)\bx\mathcal B_\theta(c).
 \end{aligned}
\end{equation}

\emph{Lower comparison.}
Take $x=G^-_{j+1}$, $x'=G^-_j$. On the lifting model $O$ of $L^-.\mathrm{step}\ j$ multiply the indicator lift by $l$ and apply $R'/$\path{LiftingModels/LiftEqLab.liftEqLab_3} with set $I'$ and the \emph{wider} tent. Use its $Q^-$ and cut identity on the same $O$. The declarations \path{Lift.isCenteredEquivariant}, \path{Lift.le} give centered equivariance and $Q^-\lec R\ent$; the tower's \path{good} and $N'/$\path{Split.PrimeNeZeroCondition_49.succHG} give the corresponding facts for $x,x'$. Throughout $I'$,
\[
 2\rho(\mu-l(1-\eta_+/4))\ge l,\qquad
 \rho(l(1+\eta_+/2)-\mu)\ge l .
\]
Outside $I'$ the lower weight vanishes, and $l\le\rho R$. Hence \path{Lift.mono} gives $lx\lec\rho Q^-$.

Use \path{Lift.shift} at the equal bases $l$ for the input pair and $R$ for the output pair, and the public \path{OnePointCondition.labIdentity_2} as in \eqref{eq:H1update} to interpret all three rows and the value at $6$. The nodes are distinct, so $c$ extends to the full label set. By \path{Lift.labIdentity},
$\mathcal F_6(D\bx c)=U\bx V$ with $U=\mathcal F_6(D)$, $V=\mathcal F_6(c)$, the box on lists taken componentwise. The cut identity gives
$T_\theta U=Q^-(A[6])\bx R(x')^\uparrow(A_2)$.
The pair $(A[6],A_2)$ is uniform, so centered equivariance, the respective stabilizers and $E'/$\path{MatrixCondition.polynomialIffMatrixCondition} imply polarity of $T_\theta U$. For $U$ itself use the indicator lift's \path{spanUnivGeMatrixCondition} at the three nodes and $6$ ($N'/$\path{HGStep}:98--110). By \path{injectiveAlgebraicClosure} the two stabilizer conditions persist. Now \eqref{eq:H1split} proves \eqref{eq:H1three}.

\emph{Upper comparison at the initial depth.}
Take $x=\pre_1G^+_j$, $x'=G^+_j$, $Q=L^+.q\,j$. On this tower's step $j$ use the \path{lowDigitExtension} branch of \path{PrimeCharPCondition_3.measurableSetGtToNNReal} for the lift's measurable set and $B'/$\path{MatrixConditionEqLab.matrixConditionEqLab} for the three-point formula with that lift and $Q$. Interpret both labels by the same shift argument, or directly by $0,2,3,6<p$. Extend outer labels and split $\mathcal F_6$ exactly as before. The formula gives polarity of $U$ and $T_\theta U=Q(A[6])\bx R(x')^\uparrow(A_2)$. Polarity of $T_\theta U$ follows separately from independence of $A[6],A_2$, polarity of their terms and $E'/$\path{MatrixCondition.polynomialIffMatrixCondition}. Thus \eqref{eq:H1split} gives \eqref{eq:H1three}. Here $N'/$\path{Split.toNNRealToNNRealCoe} with the wider window, $n=2$, $j<2$, the scale bounds above and $\rho\ge1$ gives centered equivariance and the three orders for this same triple. It also gives that $\shp_l(\rho Q)$ is centered equivariant and $\lec lG^+_{j+1}$. Its approximate splitting estimate is not used in place of \eqref{eq:H1three}.

\emph{Adjoining digits.}
Replace the triple by $(\pre_1x,\pre_1x',\pre_RQ)$; $[8]$ preserves centered equivariance and order. Let $N'$ denote the pair of new lowest digits and $B'$ the pair of quotients. The quotient-remainder bijection makes $N'$ independent of $(B',Z)$ and $B'$ uniform independent of $Z$. We must retain
$\operatorname{down}(A[s])=B'[s]+\kappa_s(N')$
with its carry. By $[15]$ and $x\lec\ent$ this carry disappears beside $\ent(N')$, and $E'/$\path{MatrixCondition.distIdentity_3} writes the new input as
$l\ent(N')\bx(D_s(B')\bx c_s)$.
By $E'/$\path{MulIdentity.mulIdentity_104} the entropy coefficient becomes $3l$ after evaluation, and \path{lamSubmoduleIdentity} leaves $3l-\theta=R$ after $T_\theta$. On the right use $[15]$ for $Q,R(x')^\uparrow$ at coefficient $R$ and node $6$, obtaining the same $R\ent(N')$ added to the old right side. Substitution proves \eqref{eq:H1three} at the new depth.

By $[52]$ and $l\le\rho R$ we have
$\shp_l(\rho\pre_R Q)=\pre_l(\shp_l(\rho Q))$
on uniform inputs. Indeed $E'/$\path{ShiftProj.liftLeCard} for the old equivariant $\rho Q$ gives $\shp_l(\rho Q)\lec l\ent$; together with old centered equivariance this permits $[8]$. The upper rule $lG(i,j+1)$ is also centered equivariant. Use order preservation by $[8]$ and $\pre_l(lG)=l\pre_1G$ by common scaling. Uniform inputs suffice because all comparison variables are uniform and the new shifted projection is equivariant by \path{eqvInProof_6}. Thus for $0\le i\le j$ the upper triple satisfies
\[
 x=G(i+1,j+1),\quad x'=G(i,j),\quad Q^+=\pre_R^i(L^+.q\,(j-i)),\quad
 \shp_l(\rho Q^+)\lec lG(i,j+1).
\]

\subsection{One transition rule and one arithmetic source}
From the rules $y,y'$ at $(k_0,j+1),(k_0,j)$ first fix $y_4$ by $[37]$. For any uniform pair $E,F$,
\[
 y_4(E)=P_E\mathcal B_\theta
 \big((y(E+(s-6)F)\bx(y')^\uparrow(F))_{s=0,2,3}\big).
\]
This choice involves neither $Q$. Use the lower and upper triples of \eqref{eq:H1three}, the latter with $i=j-k_0$. In both cases the fields of $V_*/$\path{SourceIdx.EqvReflSubmoduleIndepSourceData}:23--28 at $l,\theta,R,t,x,x',Q$ are satisfied: centered equivariance and the three orders were just proved, and \eqref{eq:H1three} gives zero squared distance for every independent $Z$ and every fixed label list, at most $20lt|\pi\mathcal B_\theta(c)|$.

Take independent uniform pairs $A,F$ and $c_s=y(F[s])\bx(y')^\uparrow(F_2)$. Apply \eqref{eq:H1three} and project onto $(A[6],F[6])$. The result is $Q(A[6])\bx y_4(F[6])$ by $N'/$\path{HyZMod.PrimeNeZeroCondition_42.eqvIdentity_4} with $p\ge7$, the triple data, equivariance of $y,y'$ and the \path{EqvEqvCondition} from $[37]$. Here \path{eqvEqAdd} gives $F[s]=F[6]+(s-6)F_2$, and independence and polarity remove $R(x')^\uparrow(A_2)$. At a node use \path{supportMonomialLeDist_4} in the same file to regroup matching positions of the two pairs; the first two terms and their sum are polar by $x,x'$ and the independent linear columns. Shear $A\mapsto A+F$ or $F\mapsto F+A$, respectively. Each node costs $2e$ from the two input comparisons; reduction of the second column preserves joint uniformity. Both shears are invertible on the four columns, so the new pairs remain independent uniform and both row lists are fixed by the joint stabilizer. Thus $V_*/$\path{SubringLamCondition.ShareDistSmulTheory.distBound_42} at $p\ge7$ costs $6e$ on three rows; it does not require the lists to be renamings of each other. The output partition is unchanged, projection is nonexpansive and all uniform pairs are obtained by renaming. Applying the exact formula \emph{on both sides} of each shear gives
\begin{equation}\label{eq:H1shears}
 C_{6e}(Q^-,y_4),\qquad C_{6e}(y_4,Q^+).
\end{equation}

Let $h=54-k_0$. Use a box $\mathfrak B$ with independent coordinates $X,X'$ modulo $D_h,D_1$, and put $X_s=X+s[X']\bmod D_h$. Read $y,y'$ at the two integer representatives. For a retained prime project one compatible value of $y$ onto $X$ to get $a$, and similarly get $a'$ from $X'$. To justify this step, if $r_p$ is the first true reduction the set
\[
 K_p=\{v\in W_p:d_2(r_p,\iota_pv)\le e\}
\]
contains $y(E)$ for a compatible $E$. It is closed by isometry and convex since isometric images of geodesics are the unique geodesics in the full cone and CAT(0) balls are convex. Any renaming $g$ fixing $X$ preserves compatibility by joint distribution; hence $g y(E)=y(gE)\in K_p$ by simultaneous readout. This does not require $g r_p=r_p$. Apply $E'/$\path{Subgroup.DependsOnIndATheory.aMembership_9}:54--57 with empty initial block, a finite block containing the supports of $X,E$, and $Z=X$. The stabilizer of $E$ fixes $y(E)$, giving the block's \path{RenamingDisjointCondition}. Thus $a=P_Xy(E)\in K_p$ and the triangle inequality gives distance at most $2e$ to every compatible value. The same holds in the other column.

Combine the two arithmetic points. Evaluate the three rows obtained by $\mathfrak B.g(s)$ at $6$, add $\theta$ times the negative coordinate of the box, and take successive type A projection samples to the coordinate partition of $\mathfrak B.I$ and to $X_6$. In Section~\ref{sec:H2a} the local targets follow this same sequence of exact operations; $R'/$\path{ResidueFamilies/ExistsSubIffIsRat.Lift.labelMonoGt} gives the target
\[
 b=P_{X_6}\mathcal B_\theta\big((\mathfrak B.g(s)(a\bx a'))_s\big).
\]
There is no further move by $\mathfrak B.g(6)$ or its inverse. After combining the inputs the support is at most $2R_1+1\le T_*$ and the degree at most $2B_1+W_A\le t^{D_u}$. Integer rounding costs at most $2$ per row, centering at most $6$, true reduction at most $1$, and the negative coordinate and combination at most $2$ more. The resulting point $u_0'$ therefore satisfies
\begin{align*}
 d_2(\red_p u_0',\iota_pb)&\le3(2e+1)+15+6s_A\le7e,\\
 \operatorname{dist}_2(\red_p u_0',C_p)&\le3(20P+1)+15+2\le60P+30 .
\end{align*}
In the second estimate a particular copy realizes the bound: follow each ordered sample on the copies, paying at most $9n_Ah_A\le1$ per sample rather than the target projection error. The additional loss is at most $2h_A+t^{-30}+4f_A\le\varepsilon$. Total evaluation order is at most $3(\lceil2R_1+1\rceil+2)\le6T_*$. Including centering by at most $6$, the negative coordinate of support at most $2lt^2$ and both projections and additions gives support at most $6R_1+4lt^2$. The degree is at most
\[
 6B_1+12006(6T_*)^3+2l^2+6W_A\le6B_1+2D_* .
\]
After multiplying by $\rho$ these support and degree bounds are still at most $H_A/16$ and $t^{D_u}$, respectively, as required for readout.

Take any full-depth uniform $E$ differing from $[X_6]$ modulo $p^2$ with probability at most $J^{-4}/2$. Use \path{DependsOn.dependsOnInProof_7} first fixing $X_6$ to move $E$ to $E_1$ with $X'$ independent of $(E_1,X_6)$, then fixing $X'$ to move its good coupling to $E_2$ with $(E_2,X')$ independent of $(E_1,X_6)$. The first move uses that $(X_6,X')$ is uniform independent. At each node the mismatch from $E_1+(s-6)E_2$ to $[X_s]$ is at most
\[
 J^{-4}/2+2J^{-5}+2J^{-5}\le J^{-4},
\]
where the last term covers both wraps at $6,s$, each at most $6D_1/D_h\le J^{-5}$. Move the compatible test back to $X$ while fixing the second coordinate. The two projected column estimates charge $4e$ per node, and each list is fixed by its two columns. By $V_*/$\path{SubringLamCondition.distBound_42}, $\mathcal B_\theta$ costs at most the sum $12e$ before projection.

Project now onto $(E_1,X_6)$. The left side is fixed by $(X_6,X')$, with $X'$ independent of $(E_1,X_6)$, so this is projection onto $X_6$. The right side is fixed by the lower digits of $(E_1,E_2)$ at depth $j+1$, with $E_2$ independent of $(E_1,X_6)$, so this is projection onto the lower digits of $E_1$. More precisely in $E'/$\path{BinEntropyLogCondition.eqvEq}:68 take $(V,E,Z)=(X',X_6,(E_1,X_6))$ and then $(\overline E_2,\overline E_1,(E_1,X_6))$ with bars denoting this truncation. In each case $V$ is independent of $Z$, $E$ is determined by $Z$, and the stabilizer of $(V,E)$ fixes the point by $V_*/$\path{SubringLamCondition.submoduleLoc} and invariance of the partition under column exchange. Undo the first move, which fixes $b$, to obtain
\[
 d_2(b,y_4^\uparrow(E))\le12e .
\]
These auxiliary moves do not affect the arithmetic construction or exceptional set.

\subsection{Both comparisons after the readout}
Use $Z=X_6$, $x=\mathrm{id}$, $Q=D_h$, $m=2D_{h-1}$, so $2p^2\le m$, $mJ^5\le Q$, $\ln Q\le J$. With error $12e$, $[23]$ gives $\operatorname{Pderiv}(24\rho e)$ for $\rho b$. Fix the output rule $Y_1$ by $[12]$. Reading $\rho u_0'$ at any good name in range costs at most $31\rho e+4\eta_*\le\Theta e$; the copy distance is at most $\rho(60P+30)+5\le10\Theta P$. Adding the readout increments gives support and degree at most $6\Theta Plt^2$ and $3\Theta PD_*$.

If $X,Z'$ are equivariant and $Y'$ is centered equivariant, $C_a(X,Y')$ and $C_b(Y',Z')$ imply $C_{2a+2b}(X,Z')$. Indeed fix the second uniform variable $D$; $Z'(D)$ is fixed by its stabilizer. Use $E'/$\path{IsCenteredEquivariant.iffHEIndepIff} to turn the second comparison into an independent translation, apply $[26]$ with outer source $D$, identity translation and endpoint $Z'(D)$, and turn back. For the lower comparison take intermediate rule $\rho Q^-$, centered equivariant by the triple construction. From $lG^-_{j+1}\lec\rho Q^-$ and \eqref{eq:H1shears} scaled by $\rho$ this costs $12\rho e$. The second part of $[23]$ adds $24\rho e+1$, and $[13]$ adds $1$. Thus $C_{36\rho e+2}(lG^-_{j+1},Y_1)$ holds.

For the upper comparison, the third part of $[23]$ and \eqref{eq:H1shears} give \path{SubmoduleIndepCondition} at $d'=30\rho e$. Namely, for any outer variable independent of $Z$ and integer $S$ it determines, uniform modulo $p^{j+1}$ and $|S|\le m$, a renaming fixing the outer variable translates the source by $S$ except on probability $J^{-3}$ and moves
$\rho b\bx Q'(S\bmod p^{j+1})$ by at most $d'$, where $Q'=\rho Q^+$.

Take uniform $E$ independent of $Z$, and a uniform pair $(A,B)$ independent of $(E,Z)$, all at depth $j+1$. Both $E'=E$ and $E'=E+A$ are uniform conditionally on $(A,B,Z)$, so $(A,B)$ is independent of $(Z,E')$. Put $U=Q'(B)\bx l\ent(A+B)$, polar by independence of $(B,A+B)$. Since $Q'$ is equivariant and $(A,B)$ uniform, $E'/$\path{ShiftProj.addIdentity_17}:120 allows $B$ as the copy in the definition, giving $P_AU=\shp_l(Q')(A)$, also polar by the upper construction. Let
\[
 H'=X_6+[E']\bmod Q,\qquad V(E')=\rho b\bx l\ent(H').
\]
Formula \eqref{eq:H1ind} gives
$P_{(A,E')}(U\bx V(E'))=\shp_l(Q')(A)\bx Y_1(E')$.

Use outer variable $(A,B,E)$ and
$S=[A+B]+[E]-[E+A]$, so $|S|\le2p^{j+1}\le m$ and $S\bmod p^{j+1}=B$.
Exchange the two terms within each of $U,V(E')$. Apply $E'/$\path{BinEntropyLogCondition.indepIndepGtEq}:136 with $(A+B,B,(Z,E'))$ and $(l\ent(A+B),Q'(B),l\ent(H'),\rho b)$. The first two partitions are independent and jointly independent of the third. The first two points are polar and fixed by the respective stabilizers; both remaining points are fixed by the third. This gives
\[
 (Q'(B)\bx\rho b)\bx\big(l\ent(A+B)\bx l\ent(H')\big)
 =(Q'(B)\bx\rho b)\bx l\ent(A+B,H')
\]
by \path{entropyFiltration_pair_and_orthogonal_of_indep} and common dilation. Apply the renaming to the side $E'=E+A$. The first parenthesis moves by at most $d'$; except on probability $J^{-3}$ the second coordinate now exceeds that on the $E$ side by $[A+B]$ modulo $Q$. Subtracting it preserves the joint partition. The moved joint variable and the $E$-side variable with this addition are both uniform: conditionally on the outer letters the independent $X_6$ undergoes translation, and renaming preserves distribution. The alphabet has log size $\ln(p^{j+1}Q)\le2J$. By \path{distLeBinEntropy_2}, \path{eqvSubmodule} and \path{ENNRealIsDenseTheory.oneSmulGe} with \path{submoduleInProof_68}, the scaled entropy distance is at most
$4l\sqrt{\hh(J^{-3})+2J^{-2}}\le1$
by monotonicity of $\hh$ on $[0,1/2]$. The projections use equivalent partitions and the renaming fixes $(A,E)$. We obtain $C_{d'+1}(Y_1,\shp_l(Q'))$. The centered intermediate rule $\shp_l(Q')$ is $\lec lG(i,j+1)$, so $[26]$ as above gives upper cost at most $60\rho e+2$. Neither use of transitivity assumes centered equivariance of $y_4$ or $Y_1$.

Both costs are at most $64\rho e=\Theta e$. The transitions indexed by $(k_0,j)=(0,0),(0,1),(1,1)$ have $i=j-k_0$; their upper $Q^+$ are respectively $L^+.q\,0,\pre_R(L^+.q\,0),L^+.q\,1$, with targets $G(0,1),G(1,2),G(0,2)$.

\subsection{Order of choices and exceptional sets}
Write $ij$ for the node $(i,j)$. One start provides $00,01,02$ with fixed loss at most $2\varepsilon$. The first box, with moduli $D_{54},D_1$, uses the three reads $01(X),02(X),01(X')$ and the free $00(X')=0$. Constructing $11,12$ costs at most $5\varepsilon$ more including the reads. The second box, with moduli $D_{53},D_1$, uses $12(X),11(X')$ and constructs $22$ at additional cost at most $3\varepsilon$. Only within-box independence is needed. Use the very same witness at a repeated predecessor. The fixed loss is thus at most $10\varepsilon$. Finally read $11(V),22(V)$ at the same $|V|\le D_{52}$ for at most $2\varepsilon$ more. Both have $P\le\Theta^2$ and $e\le\Theta^2l\varepsilon=l\delta$. All losses refer to the original $I$, and no subsequent test or prime chooses the representatives. This proves Proposition~\ref{prop:H1output}. For several windows retain the same geometry and systems, perform the construction separately with the same name and take the union of the actual exceptional sets. The conclusion supplies representatives under $n\ge2^N$; the contradiction to this assumption still requires the subsequent height estimates.
\endgroup
\section{Arithmetic realization of sums, projections and interpolation}\label{sec:H2a}
\begingroup
\def\UrlFont{\small\ttfamily}
\newcommand{\bx}{\mathbin{\boxplus}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\rat}{\operatorname{Rat}}
\newcommand{\degg}{\mathcal D}
\newcommand{\ppp}{\mathcal P}
\newcommand{\ex}{\mathbb E}
Use the arithmetic geometry, prime set $\ppp$ of cardinality $I$, scale table and fixed
$\iota_p:W_p\to C_p$ of Section~\ref{sec:H1}, but not Proposition~\ref{prop:H1output}.
Retain its \texttt{AAC11} source notation and write $G'=$\path{GaussianGeometryEstimates},
$A''=F/$\path{ArakelovDegreeBounds}. Suppress $\iota_p$ only when working in its image.
In particular it is $\iota_p$, not the reduction $\red_p$, that commutes with $\bx$.
All radii and distances in this section are quadratic. A support bound means a half-width in the step parameter, not a bound on the number of letters supporting a point.

\subsection{The cost of a binary sum}
\begin{lemma}\label{lem:H2a-sum}
Let $\rat(u_i;R_i,B_i)$, $i=1,2$, where any nonnegative coefficients have already been absorbed by \path{IsRat.smul}.
For $h>0$, $S\ge\max_i R_i+2h$, there are a point $y$ and nonnegative $f_p$ such that
\begin{align*}
 \rat(y;R_1+R_2+8h,B_1+B_2+W),&\qquad W=2000S\ln(2S/h),\\
 d_2(y,u_1\bx u_2)&\le8h,\\
 \degg(y)+\sum_{p\in U} f_p\ln p&\le B_1+B_2+W,\\
 d_2(\red_p y,\red_p u_1\bx\red_p u_2)&\le8h+\sqrt{8Sf_p}
\end{align*}
for every finite prime set $U$ and every $p$, respectively.
\end{lemma}
\begin{proof}
Apply $I_0/$\path{IsRat.inlBound} separately with parameters $R_i+2h$.
The resulting generated steps $u'_i$ lie on the integral $h$-grid, with degree at most $B_i$,
support at most $R_i+2h$, and distance from $u_i$ and absolute first moment at most $2h$ each.
The two phases need not agree. Put $q'=u'_1\bx u'_2$ and center $q'$ to obtain $y$.
By \path{IsRat.isMaximalIffAlgebraMap} and $F/$\path{SubmoduleSystems/LatticeSystemsAndDegrees/SubHI}:85--108,
the degree is unchanged, generation is finite and the translation costs at most $4h$, giving the stated support and global error.

Both rows satisfy \path{StepLogCondition} with the same $h,S$. Use $f_p=$\path{scalarColumnImage} of these two steps at $p$.
Expand \path{box} in $A''/$\path{MapDegreeDefects/ScalarColumnImage}:71--80,147--151 by \path{primesLog}.
The nonnegative series is summable by \path{DivRightStep.summableGtLog_2} in the same directory.
Restriction to $U$ gives the third inequality with the logarithm intact, without the relaxation to $2S/h$.
By $A''/$\path{FiltrationHeights/MvPolynomialLog}:23,114, $\degg(y)\ge0$ and
$d_2(\red_p q',\red_p u'_1\bx\red_p u'_2)^2\le8Sf_p$.
Centering costs at most $4h$ and replacing the two reduced rows costs at most $4h$ by nonexpansion.
\end{proof}

If $B_1+B_2+W\le3J^2$, at most $6J^2t^{170}$ primes have $f_p>t^{-170}$, since $\ln p>1/2$.
In the applications below take $S=4(H+1)$ with $H$ the local support allowance.
Then $8St^{-170}\le h^2$ and $6J^2t^{170}\le hI$. Thus the additional loss is at most $h$ and the local error at most $9h$.
On this same retained set the two reduced rows may now be replaced by any comparison points at the sum of their scaled distances, with no further loss for different comparisons.

\subsection{One ordered sample for the global and local projections}
For renamings $\theta=(\theta_1,\ldots,\theta_n)$ put
\[
 A_0(\theta,u)=0,\qquad
 A_i(\theta,u)=\left(\frac{i-1}{i}A_{i-1}(\theta,u)\right)\bx
                 \left(\frac1i\theta_i u\right).
\]
Common dilation distributes by $F/$\path{SubmoduleSystems/CAT0Geometry/TendstoLimUnderEqGe2}:49--57,
so this is $T/$\path{AsymptoticGeometry/ProjectionToBaseCongr.spanToList}:24--27.

\begin{lemma}\label{lem:H2a-sample}
Let $\rat(x;R_0,B_0)$, $R_0\le H$, $B_0\le2J^2$, and let $Z$ be a local variable.
For each previously retained $p$ fix $z_p\in W_p$ with $d_2(\red_p x,\iota_pz_p)\le e_p$.
Use either projection parameter set below. There are one ordered sample $\theta$ in the stabilizer of $Z$ and one
$\rat(y;R_0+1,B_0+W_0)$ such that, with additional loss at most $2f_0$,
\begin{align*}
 d_2(y,P_Zx)&\le3s_0,\\
 d_2(\red_p y,\iota_pP_Zz_p)&\le e_p+3s_0,\\
 d_2(\red_p y,\iota_pA_n(\theta,w_p))&\le b_p+9nh
 \quad\text{whenever }w_p\in W_p,\quad d_2(\red_p x,\iota_pw_p)\le b_p.
\end{align*}
The $w_p$ need not be centered and may be specified afterwards.
\end{lemma}
\begin{proof}
By $B'/$\path{RenamingSubgroup}:13--60 take the group \path{subgroupInProof_23} fixing $Z$ and acting only in a finite block; it is finite by \path{subgroupInProof_26}.
For each point \path{distBound_27} supplies a block threshold beyond which the finite group projection is within $s_0$ of $P_Z$.
Take the union of the support of $Z$ and these thresholds for $x$ and the finitely many $z_p$ in their own spaces.
Call the group $\Gamma$. There is no prescribed bound on its order. For $n\ge1$,
\path{distLePow} there gives, over the uniform distribution on $\Gamma^n$ with replacement,
\[
 \ex d_2(A_n(\theta,u),P_\Gamma u)^2\le |u|^2/n.
\]
For $u\in W_p$, $\iota_p A_n(\theta,u)=A_n(\theta,\iota_p u)$ by induction using preservation of zero, sum, dilation and renaming.
Apply the last estimate in $W_p$ and in the full residue cone to the same sample space.
Some sample has sum of the squared errors at most $2|u|^2/n$.
The triangle inequality then gives $d_2(\iota_pP_\Gamma u,P_\Gamma\iota_pu)\le2|u|/\sqrt n$.
Let $n$ tend to infinity; the projections are independent of $n$. This proves commutation without surjectivity.

Now fix the prescribed $n$ and minimize on $\Gamma^n$ the quantity
\[
 d_2(A_n(\theta,x),P_\Gamma x)^2+
 I^{-1}\sum_{p\in\ppp}d_2(A_n(\theta,\red_p x),P_\Gamma\red_p x)^2 .
\]
Its mean is at most $2H^2/n\le(2/3)f_0s_0^2$ by radius preservation.
Thus for a minimizer the first error is at most $s_0$ and at most $2f_0I/3$ local errors exceed $s_0$.
On the remainder, \path{distBound_59} (nonexpansion), commutation and the threshold for $z_p$ yield
\[
 d_2(A_n(\theta,\red_p x),\iota_pP_Zz_p)\le s_0+e_p+s_0.
\]
Globally the same estimate holds without $e_p$. For a copy $w_p$ the distance to $\iota_pA_n(\theta,w_p)$ from the local average is at most $b_p$ by the weighted Lipschitz bound at each step. We have not commuted reduction with projection.

Realize the recurrence from zero by Lemma~\ref{lem:H2a-sum}, using the previous arithmetic output and $\theta_i x$.
By \path{IsRat.g}, \path{IsRat.smul} and the sum of the two weights, the support after step $i$ is at most $R_0+8ih$ and the degree plus the weighted prime costs of that step alone is at most $B_0+iW_1$, where $W\le W_1$.
The global error from $A_i(\theta,x)$ is at most $8ih$.
Each step costs at most $hI$ new primes and the local error satisfies
$E_i\le(i-1)E_{i-1}/i+9h\le9ih$.
Now $9nh\le\min(1,s_0)$, $nh\le f_0$, $nW_1\le W_0\le J^2$.
Intersecting the events for this one sample costs at most $(2f_0/3+nh)I$ primes. In particular the copy bound concerns its actual ordered average, not its exact projection.
\end{proof}

Here are the parameter sets; $n=\lceil t^{N'}\rceil$, $W_1=t^{w'}$, $W_0=t^{D'}$.
For type A take $H=t^\alpha$, $64f_0=t^{-g}$, $64s_0=t^{E_0}$, $h=t^{-60}$;
for B take $H=32t$, $64s_0=64f_0=t^{-k}$, $h=t^{-75}$, $w'=2$.
\[
\begin{array}{c|rrrrrr|rr}
 &\multicolumn{6}{c|}{\mathrm A}&\multicolumn{2}{c}{\mathrm B}\\
 L&\alpha&N'&g&E_0&w'&D'&N'&D'\\\hline
216,219&23.83&39.95&7.885&7.96&23.97&63.96&50.4&52.5\\
254&23.70&39.75&7.840&7.93&23.83&63.60&50&52.10
\end{array}
\]
Write $W_A,W_B$ for the two $W_0$. Short averages without projection take $H=t^{26}$, $h=t^{-50}$, $w'=26.14$.
Indeed $S\le8H$, $\ln(2S/h)\le400\ln t$ for projections and $\le77\ln t$ for short averages.
For the sampling bound it suffices in A that $t^{N'+2E_0-g-2\alpha}\ge3\cdot64^3$ and in B that
$t^{N'-3k-2}\ge3\cdot32^2\cdot64^3$; the exponents are at least $.325$ and $.258$, respectively.
The remaining inequalities follow by $n\le1.001t^{N'}$ and the numerical comparisons of Section~\ref{sec:H1}.

\subsection{One reduction defect for each integral matrix family}
Consider finitely generated integral steps with bounds $R_i$, degree sum $B$ and $T_0=\sum R_i>0$. Let $H'$ bound the matrix heights.
Use the \path{goodReduction} field of $A''/$\allowbreak\path{MapDegreeDefects/ScalarColumnImage}:154, whose assertion is \path{EvalPrimesCondition}:110--117.
Write $Y_0$ for the arithmetic evaluation and $Y_p$ for the local evaluation on the actual reduced rows with the reduced matrices. The result supplies one nonnegative function $f_p$ with
\[
 \sum_{p\in U}f_p\ln p\le2T_0(B+2000T_0^2\ln(2H'T_0)),
 \qquad d_2(\red_pY_0,Y_p)^2\le4T_0f_p .
\]
The first bound holds simultaneously for all finite sets $U$. For the second one needs \path{ResCondition} and an admissible evaluation.
If $T_0=0$ all rows vanish. The matrices are $\left(\begin{smallmatrix}1&-v\\0&1\end{smallmatrix}\right)$.
Remove the primes dividing a difference of distinct nodes or any evaluation difference $s-v$.
The first rows then give distinct projective points, the determinants are one, and
\path{supportMonomialRes} gives the required support of each reduced row. Since the rows, matrices and bounds agree term by term, this verifies \path{ResCondition}.
Over $\Q$, $Y_0$ is a fiber of the saturated arithmetic family, evaluated off the nodes by \path{stepIdentityUnusedVariablesEq}. For the residue family only, combine that identity with \path{rangeBoundOnePointEq} to identify $Y_p$ with \path{hZImpl}, using the substitutions in
$R'/$\path{ResidueBoundAssembly/HaveILeRfl}:30--43; for the analogous identification at three points use \path{InjectiveGtMatrix.finIdentity}.

After fixing this defect and the primes, $E'/$\path{MulIdentity.distBound_19} permits substitution at the sum of the individual distances.
For rows $\iota_p z$, write $h_c$ for injectivity of the nodes in the algebraic closure. With the fixed $c_p$,
$E'/$\path{MulIdentity.appInProof}:52 applied to $p,h_c,c_p.\varphi,c_p.\texttt{logLeNatAbs}(\mathrm{Unit}),z,s$ in reverse gives
\[
 \iota_p\big(\operatorname{hZImpl}_p((v),z,s)\big)
 =\operatorname{hZImpl}_p((v),\iota_p\circ z,s).
\]
The first moments add, and centering preserves degree. Integral evaluation preserves finite generation by
\path{ArithmeticGaussianGeometry.imageSubset}; support is at most $T_0$ before translation and increases by at most the absolute first moment on centering.

For the following three applications use the row exponent $r_3$ from Section~\ref{sec:H1}.
In each $\ln(2H'T_0)\le t$, $T_0(B+2000T_0^2t)\le2t^{40}J^2$.
Thus discarding $f_p>t^{-r_3}$ costs at most $8t^{40+r_3}J^2/I\le t^{-30}$.
With $T_0\le t^{r_1}$ the squared error is at most $4t^{r_1-r_3}\le l^{-10}$:
the exponent differences are $-163,-163,-160$, while $10k=159.793,159.621,159.14$ and $l\le.7007t^k$.
Collision losses are separate.

\emph{Initial family.}
Take $K=\lceil t^k\rceil$ and $m'=\lceil8J^{10}/K\rceil$. The choice of nodes by $A'/$\path{DropFinProdFinEquiv.neZeroSupportMonomial}
in Section~\ref{sec:H1} uses all natural $s$ and the same rounded $w_0$ in $g_h(s)w_0$.
In characteristic zero over $\Q$ this gives \path{CharZeroSupportMonomialCondition}, hence the average bound as well as the required matrices,
with $H'=Km'\le9J^{10}$, $s=0$ for the new point.
By \path{pairwise_point_ne} the nodes are distinct; counting factors in $\ppp$ costs at most $11K(K+1)\ln J$ primes.
The prior potential bound gives $B\le K D_*/4\le t^{r_2}$ since $k+q=80.2146,80.1246,79.869$.
Use $R'\le.702t^{k+z}$, $T_0=KR'\le t^{r_1}$.
For the primitive pair $(0,1)$, \path{clsInProof} in \path{ScalarColumnImage} gives after division by $K$ the single row cost plus
$2000K(R')^2\ln(2H'T_0)\le11000t^{3k+2z}\ln J$.

\emph{Three points.}
For nodes $0,2,3$, $s=6$, $H'=3$, all $p\ge7$ avoid collisions.
From combined centered support $2R_1+1\le T_*$ round each renamed row with mesh one.
The new bounds are $\lceil2R_1+1\rceil+2\le2T_*$, $T_0\le6T_*$, where
$T_*=t^{21},t^{21},t^{20.90}$ and $B\le3t^{72},3t^{72},3t^{70}$ respectively.
At $(6,1)$ the same degree estimate adds at most
$T_0^2(\ln6+2000\ln(6T_0))\le(6+6\cdot2000)(6T_*)^3$.
Rounding, centering and reduction cost $6+6+1=13$ besides the three original errors.
The identical operations on copies give a separate estimate.

\emph{Long family.}
Take $N\le t^3$, $v=0,-1,\ldots,1-N$, $s=Q$, $1\le Q\le\exp J$, $H'=N$.
Here $T_0\le t^{20.2}$ and $B\le t^{19.2}J^2$ are established before evaluation in Section~\ref{sec:H2b}.
Differences of nodes are units modulo $p$; at most $2NJ$ primes divide $\prod_v(Q-v)$ since $\ln p\ge1$.
The preceding reduction bounds apply, while for degree we retain the signed term of
$R'/$\path{ScaleRegimes/DataExtIff.logBound_79} as shown next.
\endgroup
\section{Simultaneous integral representatives at two depths}\label{sec:H2b}
\begingroup
\def\UrlFont{\small\ttfamily}
\newcommand{\bx}{\mathbin{\boxplus}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\rat}{\operatorname{Rat}}
\newcommand{\degg}{\mathcal D}
\newcommand{\iin}{\mathbf 1}
\newcommand{\lgx}{\log_2}
\newcommand{\hh}{\mathfrak h}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\subsection{Nested windows}
Use the models, scales and \texttt{AAC11} paths of Sections~\ref{sec:H1} and~\ref{sec:H2a}.
Locally let $a=k$, $s_*=\sigma$, $b=b_0$ in the scale table; none is an original exponent or sign.
Here $n$ denotes a depth, $d_0$ a logarithm and $H$ a window endpoint, not the Fibonacci index, exponent gcd or arithmetic height. Put
\[
 u=t^{-v}/Y=64\delta,\qquad \Lambda_+=\lceil t^a\rceil,\qquad D=\lceil J^{80}\rceil,\qquad d_0=\ln D.
\]
Thus the earlier name bound $D_{52}$ is $D^{52}+2$.
Call a witness with mismatch at most $2J^{-5}$ strong; the compatibility threshold remains $J^{-4}$.
Throughout, weights $f,g$ for these readings are nonnegative and measurable, bounded on $[1,p)$ and zero outside $(2,p/2)$ ($B'/$\path{WindowRange.IsWindowRangeWeight}); integration against $dm$ is over $[1,p)$.
Take a uniform local input $V$ at depth at least every depth being read. Let $S_j(f,V)$ read $f$ at depth $j$ with $V$ first reduced modulo $p^j$; $S_0=0$.
By $B'/$\path{PrimePowerFiltrationSystem}:13--28 and $B'/$\path{LowLam}, these rules are polar and equivariant, with
\[
 \ang{S_i(f,V)}{S_j(g,V)}=\min(i,j)\int fg\,dm,\qquad dm=d\mu/\mu .
\]
At a fixed depth addition of weights gives $\bx$: the image of the sum and the sum of the images have the same squared radius by the radius formula, and their pairing is at least this number by superadditivity, so their distance is zero. The \path{link} field identifies the readings of window indicators with their towers.

Use the following local endpoints and mesh:
\begin{align*}
 L_0&=\lambda(1-\xi/4),& H&=\lambda(1+\xi/2),&
 w&=\ln(H/L_0),& m&=\lceil t^b\rceil,\\
 P&=\lceil2Yt^c\rceil,& \omega&=w/(mP),&
 x_i&=L_0e^{iw/m},& d_*&=\lceil mt^{-b/2}\rceil .
\end{align*}
For each retained suffix $0\le i\le m-d_*$ use the windows
$I_h=(x_i e^{h\omega},H e^{-h\omega})$, $0\le h<P$.
Given endpoints $A,B$, put $l=(2A+B)/3$, $\eta=4(B-A)/(2A+B)$;
$I_h^+$ has the same center and parameter $\eta+2/\rho$.
Since $2A>B$, the center increases with $h$ and $\lambda\le l\le H\le.7007t^a$.
The derivative of $\ln((1+z/2)/(1-z/4))$ lies in $[.749,.75]$ on $[0,.001]$.
In particular
\[
 w/m>.703t^{-b-s_*},\qquad \omega>.35t^{-r}/Y>1/\rho,\qquad
 w(t^{-b/2}-2/m)>.70t^{-b/2-s_*}.
\]
The last left side bounds the logarithmic length of the common part of the inner windows from below.
All $\eta\le\xi$, $\eta+2/\rho<.001$, and the windows lie in $(2,p/2)$, as required by $B'/$\path{IsAdmissibleWindow}.
The extensions on the left and right are $l/(2\rho),l/\rho$ with logarithmic lengths at most $.51/\rho,1/\rho$.
Successive extensions on either side are disjoint; the common part separates the two sides.
For $f=f_i=P^{-1}\sum_h\iin_{I_h}$ and $f^+=P^{-1}\sum_h\iin_{I_h^+}$ this gives for $j=1,2$
\[
 d_2(S_j(f,V),S_j(f^+,V))^2=j\int(f^+-f)^2\,dm\le4/(P\rho)\le u^2/2 .
\]

Apply Proposition~\ref{prop:H1output} to each window pair with one good name of magnitude at most $D^{52}+2$.
The two depths together cost at most $12\varepsilon$ per pair.
The arithmetic points have bounds $6\Theta^2lt^2,3\Theta^2t^q$ for support and degree.
At each retained prime their reductions are within $10\Theta^2$ of copies in $C_p$ and within $l\delta$ of the images of the rules $y_h$ for every compatible input.
In the pairs $(lS_j(\iin_{I_h}),y_h)$ and $(y_h,lS_j(\iin_{I_h^+}))$, denote the first and second rules by $A,B$.
For independent uniform $U,V$ at depth $j$,
\[
 d_2(A(U+V)\bx B(V),A(U)\bx B(V))\le l\delta.
\]
After the fixed $10\varepsilon$ exclusion per window pair, fix the rules before choosing the name, its arithmetic points and the further name-dependent exclusions. The tests come last.

\subsection{Short names and the invariant component}
For any $z\ge10d_0$ the standard name $X_z$ is uniform on the integers from $-\lfloor e^z\rfloor$ to $\lfloor e^z\rfloor$ on any designated coordinate ($E'/$\path{Box}:30).
Reducing whole blocks of $p^2$ and redrawing the last partial block independently costs at most $p^2/e^z\le J^{-5}$.
First suppose $10d_0\le z\le30d_0$; the magnitude is then at most $D^{30}$.
At fixed depth $j$ scale each arithmetic point, rule and copy by $\lambda/l$ and average them in the same order with prefix weights $(i'-1)/i',1/i'$ at step $i'$.
For arithmetic sums use Lemma~\ref{lem:H2a-sum} with $h_0=t^{-50}$; retain the exact parentheses for both other averages.
The centered output $V$ has
\[
 \operatorname{suppwidth}(V)\le6\Theta^2\lambda t^2+8Ph_0\le t^{26}/2,\qquad
 \degg(V)\le3\Theta^2t^q+Pt^{26.14}\le3\Theta^2t^q+t^{27.55}\le J^2 ,
\]
where support width denotes half-width.
The distances of $\red_p V$ to the image of the rule average $y(E)$ and to the copy average are at most
$\lambda\delta+9Ph_0$ and $10\Theta^2+9Ph_0$, respectively.

{\rightskip=0pt plus 2em We bound the invariant projection $\pi y$ by an auxiliary construction.
At each step choose a common finite generating block for all levels of the current centered arithmetic point by $F/$\path{SubmoduleSystems/LatticeSystemsAndDegrees/SubHI.IsFiniteStepGenerated.existsElimInrSubring}:99--105. Exchange it with a disjoint fresh block of identical alphabet sizes by a renaming $g$.
By $F/$\path{GaussianModelRealization/GaussianModels/Closed.IndependentRanksMultiply.pEqZero}:149--152 the ranks of intersections of steps multiply:
under $\mathrm{Unit}\times\mathrm{Unit}\simeq\mathrm{Unit}$, the single row and single column constraints in \path{rectProd} impose exactly membership in both step spaces, and relabeling preserves rank.
Difference the resulting upper-quadrant ranks once in each variable to obtain the product law of the two marginal rank tables.
Hence the pairing is the product of the first moments, zero. The two radii are equal, so the cone midpoint identity gives half the original squared radius for the true midpoint with the renamed copy. We need this only in the arithmetic geometry.
Realizing this midpoint as above adds at most $8h_0$ to the radius and support and $t^{26.14}$ to the degree.
After $k_0=\lceil30\lgx t\rceil\le Y$ steps the radius is at most $t^{11}/2+8k_0h_0$; throughout, the support is bounded by $t^{26}$ and the degree by $2J^2$.\par}

For a starting core point $y$ follow these renamings with exact midpoint operations.
Pairing with the invariant $\pi y$ never decreases by superadditivity, and starts at $|\pi y|^2$ by minimizing distance on its ray.
Thus the last radius is at least $|\pi y|$.
The distance between the two final points after reduction and embedding is at most the initial distance plus $9k_0h_0$.
For a strong witness this gives
\[
 |\pi y(E)|\le\lambda\delta+9Ph_0+t^{11}.
\]
It holds for every uniform input at this depth by equivariance: equally distributed finite local uniform variables are exchanged by a permutation of a common refinement into equiprobable atoms.
The total loss is at most $12P\varepsilon+(P+k_0)h_0\le t^{-3.28}$.
This test does not change $V$ or add any midpoint cost to its degree.

Write $X=\lambda S_j(f)$, $Z=\lambda S_j(f^+)$.
Both shear inequalities average with the original parentheses: apply $E'/$\path{MatrixCondition.distIdentity_2} at each node to separate the two independent blocks.
In the lower shear take the $X$ terms first, in the upper the $Z$ terms first.
Both children and their sum in this block are polar by addition of weights; the other block need only be fixed under the corresponding stabilizer.
Each averaged shear costs at most $\lambda\delta$.
For independent uniform $A,B$ compare in sequence
\[
 X(A)\bx y(B),\quad X(A-B)\bx y(B),\quad Z(A-B)\bx y(B),\quad Z(A-B)\bx y(A).
\]
Use the lower shear on $(A-B,B)$ and the upper one after interchange on $(B,A-B)$.
The pairs at the ends of the two shears are $(A,B),(A-B,B)$ and $(A-B,B),(A-B,A)$, all jointly uniform by invertible triangular changes and interchange.
The middle step costs at most $\lambda u/\sqrt2<.71\lambda u$ by the common $B$ and the window comparison.
Project to $A$. By $E'/$\path{IsCenteredEquivariant}:102--109,
\path{distBoundUIdentityEq} with the other variable constant gives the first projection $X(A)\bx\pi y(B)$;
\path{projectionToBaseCongrMatrixEq} gives the last one $y(A)$ since $A-B$ is independent of $A$.
Using nonexpansion, the invariant estimate and the distance from $V$ to $y$, we obtain for all compatible $E$
\[
 d_2(\red_p(V/\lambda),\iota_p S_j(f,E))
 \le .71u+4\delta+(18Ph_0+t^{11})/\lambda.
\]
The separate distance to a core copy is at most $(10\Theta^2+9Ph_0)/\lambda<t^{-9.5}$.

We use the following clipping operation here and at every longer name.
The target $S_j(f,E)$ is centered, with variance $j\int f^2\,dm\le2w<1$.
Use $R'/$\path{FiltrationSystems/GramEqDet.spanGeDigits} on a single coordinate and depth to obtain a Gaussian law. For variance $\sigma_0^2>0$, integration by parts gives $m_{2r}=(2r-1)\sigma_0^2m_{2r-2}$ for its moments, with $m_0=1$. Thus $m_{40}\le39!!$, also trivially for zero variance.
Thus clipping at $\pm t$ costs at most $\sqrt{39!!}\,t^{-19}<1/\lambda$ on the target.
Clip the arithmetic point there and center it. By \path{IsRat.inlConditionLeDist} the degree does not increase.
Reduction preserves clipping and translation; by nonexpansion of clipping and the Pythagorean identity for centering, the distance to the original centered target increases by at most its tail bound.
One witness at one retained prime suffices to bound the absolute first moment before centering by $1$ (the pre-centering distance to the centered target is less than $1$).
Thus the support is at most $t+1$.
Clip the core copy and subtract the same arithmetic first moment; its distance does not increase and it remains in the image by
$F/$\path{PointHyperplaneModels/EmbeddingsAndLimits/Core.rangeIff_10}: translation changes only the level, and clipping uses original levels or endpoint lattice elements.
This yields short representatives with target error $<.78u\le.79u$.
Renaming transports the name to any designated coordinate together with the copies.

\subsection{Two estimates for the same interpolation}
Fix a retained prime, suffix $i$, depth $n=j+1\in\{1,2\}$ and jointly uniform $E_1,E_2$ modulo $p^n$.
Put
\[
 Q_f(s)=S_n(f,E_1+sE_2)\bx S_j(f,E_2).
\]
Independence and the Gram identity give
$\ang{Q_f(s)}{Q_g(s)}=(2j+1)\int fg\,dm$, with addition of nonnegative weights again corresponding to $\bx$.
The system field \path{sh} at depth $n$, levels $n,j$ and gap one gives \path{LeShift} for $s$ to $s+p$ and conversely;
thus this original expression depends only on $s\bmod p$. We make no such assertion for the separate lifts below.
Fix $N$ integer directions distinct modulo $p$. Let $\mathcal T$ send a family to its \path{hZImpl} on those inputs evaluated at $s$, divided by $N$.
In $E'/$\path{Trans}, the public \path{OnePointCondition.labIdentity_2}, \path{onePointIdentity}, \path{univIdentity_3} identify the finite projective reading at $s_0=[s\bmod p]$.
By $E'/$\path{MulIdentity.distBound_19}, $\mathcal T$ is nonexpanding between the families used here, since all input distances are equal.
For $C>0$ set
\[
 X=CQ_f(s),\quad P_I=B_0Q_{\iin_I}(s),\quad
 h=d_2(X,\mathcal TX),\quad d_X=(|X|^2-|\mathcal TX|^2)/2 ,
\]
where $I$ ranges over the inner windows, $0<B_0\le x_i$ and $NB_0\ge4H$.
Define $h_I,d_I$ similarly for $P_I$.
Here $\mathcal TX$ means evaluation of the family with the same $C$; the notation does not assume homogeneity.
Write
\[
 A=\int\mu f\,dm,\quad B_2=\int\mu^2 f\,dm,\quad
 C_1=\int\mu f(1-f)\,dm,\qquad h_*=\sqrt{2B_2}/N .
\]
\begin{lemma}\label{lem:H2b-probe}
With these choices,
\[
 B_0=C\ \Longrightarrow\ h\le h_*+\sqrt{2CC_1/N},\qquad
 B_0=2C\ \Longrightarrow\ d_X\le C(H-x_i)/N .
\]
\end{lemma}
\begin{proof}
Take the tower of $I$ by $B'/$\path{GoodRuleTower.strictMonoEqUniv}, identify both levels by \path{link} and fix its lifting model $O$ from $j$ to $j+1$.
At depth $n$ use $B'/$\path{SubgroupZModOnePointZModPairAddData.algebraicNumbersEqConj}:87 to send the original ordered pair to the first two standard coordinates $e_1,e_2$ of the identity matrix by one renaming.
Equivariance uses this same change at all nodes and the evaluation.
The node directions are still the original residues, with evaluation direction $s_0$ and second direction $\infty$.
The readings there are $e_1+s_0e_2,e_2$, giving $U=E_1+s_0E_2,V=E_2$ on transport back.
Standardizing $(U,V)$ before reading the original nodes would change the directions.

Apply $B'/$\path{MemLabel.addEqAevalIdentity} to the original first-coordinate lift scaled by $B_0$ and the old second-coordinate level pulled up and scaled by $B_0$.
The old level in the embedding of $O$ acquires factor $NB_0$.
In $B'/$\path{IsAdmissibleWindow.cardIdentity_11} the finite and infinite directions are distinct, and $B_0\le\mu$, $2\mu\le NB_0$ on $I$, with zero weight outside.
The new digits are $(NB_0-\mu)\iin_I,\mu\iin_I$.
Cancel the old levels by \path{MemLabel.powEqCard} and \path{distIdentity_49} and divide squares by $N^2$ to get
\[
 h_I^2=\frac2{N^2}\int_I\mu^2\,dm,\qquad
 d_I=\frac{B_0}N\int_I\mu\,dm-\frac1{N^2}\int_I\mu^2\,dm .
\]

To compare different windows in the original core, construct two lifts in this same $O$.
In $R'/$\path{LiftingModels/LiftEqLab.liftEqLab_3} take measurable set $I$ and auxiliary centers $.98\lambda,1.01\lambda$ with parameter $1/8$, scaling the original lift first by the respective center.
The windows $(.949375\lambda,1.04125\lambda)$ and $(.9784375\lambda,1.073125\lambda)$ contain $I\subset(.999\lambda,1.001\lambda)$; centers lie in $[2,p/2]$, parameters in $(0,1/4)$.
The positive part of the minimum of the upper endpoint minus $\mu$ and twice $\mu$ minus twice the lower endpoint changes branch at the center.
Hence the tents on $I$ are $1.04125\lambda-\mu$ and $2\mu-1.956875\lambda$, with bases $1.04125\lambda,1.073125\lambda$.
Scale the first by $1/N$ and add $B_0-1.04125\lambda/N$ times the original lift.
Scale the second by $1/(2N)$ and add $.9784375\lambda/N$ times the original lift, then complete the base by a zero-last-digit lift of coefficient $B_0-1.515\lambda/N$.
Indeed $(2\mu-1.956875\lambda)/(2N)+.9784375\lambda/N=\mu/N$ and $1.073125/2+.9784375=1.515$.
All coefficients are nonnegative by $NB_0\ge4H$.
Thus $T/$\path{LiftingModels/Isomorphic} (\path{smul}, \path{box}) and \path{MemLabel.liftGtAdd} give lifts of base $B_0$ and new digits
$\beta=(B_0-\mu/N)\iin_I$, $\beta'=\mu\iin_I/N$.

Apply \path{MemLabel.finsuppSingleEqMatrixIdentity} at $s_0,\infty$ in the standard coordinates after multiplying both lifts by $N$.
Their bases become $NB_0$ and their digits $N\beta,N\beta'$, so the embedded sum agrees with the undivided interpolation above.
Membership of both terms by \path{AtTopMatrixCondition.uMembership} and of the interpolation by \path{subInProof_15} allows us to apply
$T/$\path{StableGLAndDigitModels/Congr.distIdentity_9} in that subcone, then divide by $N$ and transport back.
This identifies $\mathcal TP_I$ without assuming that $\mathcal T$ commutes with scaling.

The first $j$ digits of both lifts are $B_0\iin_I$, with last digits $\beta,\beta'$; in
$B'/$\path{IsGoodRule.liftDigitWeight} the extra term at zero vanishes by the zero exterior weight, also for $j=0$.
For $X$, $B'/$\path{LowLam.matrixGt_6}, \path{addIdentity_39}, \path{powIdentity_10} give $Cf$ on the first $j$ digits of each coordinate, and $Cf,0$ on the last; $f$ is a finite indicator average and level zero reads zero.
Take $T/$\path{StableGLAndDigitModels/Chart.chartImpl} for both systems with the same $U,V$ and the identity matrix. Its Lean depth parameter is $n-1$, since the inputs have depth $n$.
By $T/$\path{StableGLAndDigitModels/ZModOnePoint.submoduleZMod_14} it reads the coordinate digits directly. Both directions are $\Xi=\operatorname{spanUniv}_4(W_p,n,(U,V))$.
Equivariance gives invariance under each coordinate stabilizer.
Use \path{IsUniformLocal.existsIndRangeIdentity} once on this pair; \path{Chart.existsSpanUnivMatrixCondition_2}:21--25 gives a common opposite element for $\Xi$.
Each digit point is fixed by its digit-pair stabilizer by the digit model's \path{eqv}.
Apply \path{SubmoduleMatrixCondition.evalIffSmul} and \path{spanInProof} first in one coordinate and then both to retain \path{PairingsCancelOnSteps}.
Consequently $T/$\path{AsymptoticGeometry/AsymptoticDist.matrixInProof_107} bounds the original pairing \emph{above} by the digit pairing.
Jointly uniform independent digits are orthogonal by the model's \path{flat}, giving
\[
 \ang{X}{\mathcal TP_I}
 \le 2j B_0 C\int_I f\,dm+C\int_I f(B_0-\mu/N)\,dm
 =\ang{X}{P_I}-\frac C N\int_I\mu f\,dm .
\]

Nonexpansion gives $\ang{\mathcal TX}{\mathcal TP_I}\ge\ang{X}{P_I}-d_X-d_I$;
the four-point inequality \path{matrixLeDist_3} bounds the left side above by
$\ang{\mathcal TX}{P_I}+\ang{X}{\mathcal TP_I}-\ang{X}{P_I}+hh_I$.
Average over $I$. By superadditivity the mean of $\ang{\mathcal TX}{P_I}$ is at most $(B_0/C)\ang{\mathcal TX}{X}$;
the mean of $\ang{X}{P_I}$ equals $(B_0/C)|X|^2$ and that of $h_I$ is at most $h_*$.
Insert $\ang{\mathcal TX}{X}=|X|^2-d_X-h^2/2$ to obtain
\[
 (B_0/C-1)d_X+(B_0/C)h^2/2
 \le ((B_0-C)A+CC_1)/N-h_*^2/2+hh_* .
\]
For $B_0=C$ complete the square.
For $B_0=2C$ use $hh_*-h^2\le h_*^2/4$ and $A+C_1\le H-x_i$ since $2f-f^2\le1$.
Neither comparison changes the family $X$, directions or interpolation.
\end{proof}
The two transition strips each have logarithmic width $w/m$; the weights in their fine cells run through the multiples of $1/P$.
Consequently
\[
 C_1\le2H\omega\sum_{h=1}^P(h/P)(1-h/P)\le Hw/(3m)\le(H/4)t^{-b-s_*}.
\]
We use both estimates for $C=c_0=x_i/2$ and only the first for $C=c_0/2$.

\subsection{Coupling the two shorter names}
For $30d_0<z\le2J$ put
\[
 U=e^{z/2},\quad Q=\lfloor U\rfloor,\quad z_1=z/2+d_0,\quad z_2=z-\ln Q.
\]
Use standard names $X,Y'$ at $z_1,z_2$ on coordinates $0,1$, hence independent even for equal alphabet sizes.
Set $T_0=X+QY'$ and $A=\lfloor DU\rfloor$, $B=\lfloor U^2/Q\rfloor$, $M_0=\lfloor U^2\rfloor$.
Then $Q\ge D^{15}/2$, $DQ\le A\le D(Q+1)$, $QB\le M_0<Q(B+1)$.
Given $T_0=l$, the conditional law of $Y'$ is uniform on the integers of
$[-B,B]\cap[(l-A)/Q,(l+A)/Q]$.
For $|l|\le QB-A$ the count differs from $(2A+1)/Q$ by at most one and is at least $D$.
There the discrepancy of the point mass from the standard one is at most
\[
 \frac1{(2A+1)(2B+1)}
 +\frac{|(2M_0+1)-Q(2B+1)|}{Q(2B+1)(2M_0+1)} .
\]
Its sum is at most $2/D$, using $|(2M_0+1)-Q(2B+1)|\le Q$ and $B\ge Q$.
The remaining standard mass is at most $4D/Q$ and the remaining mass of $T_0$ at most $4D/Q+2/D$.
Thus total variation is at most $4/D+8D/Q\le J^{-5}$.

Inside this central region redraw only the remainder outside complete blocks of $p^2$ in the conditional interval; outside, redraw everything.
This gives a uniform $E_2$ independent of $T_0$ with mismatch from $Y'$ modulo $p^2$ at most $p^2/D+4D/Q+2/D\le J^{-5}$.
Couple $T_0$ to the standard name by total variation and then to a uniform $L'$ modulo $p^2$ by the block construction; the total mismatch is at most $2J^{-5}$.
Realize the conditional law of $L'$ given $T_0$ with a fresh independent coordinate (all distributions are finite rational, so use a common denominator).
Then $(L',T_0)$ is independent of $E_2$ and $E_1=L'-QE_2,E_2$ are jointly uniform, with no unit condition on $Q$.

For nodes $-h$, $0\le h<N\le t^3$, shift $X$ cyclically by $-hY'$ for each $Y'$.
This permutation induces a renaming $g_h$ for which $g_h(X,Y')$ disagrees with $(X-hY',Y')$ with probability at most $NB/(2A+1)\le J^{-5}$.
The mismatch from $E_1$ to $X$ modulo $p^2$ is at most $3J^{-5}$.
For the pair at a node use $E_1-hE_2=L'-(Q+h)E_2$ directly: on the intersection of $L'\equiv T_0$, $E_2\equiv Y'$ and no wraparound, both coordinates agree.
Thus the pair mismatch is at most $(2+1+1)J^{-5}$.
After inverse renaming each uniform marginal satisfies the child test threshold $J^{-4}$.
Apply the two child estimates there and transport forward by isometry, equivariance and commutation of reduction with renaming.
The coupling was fixed once; these tests cause no additional prime losses.

Suppose the two children supply representatives for readings of $S_n(f)$ at $X$ and $S_j(f)$ at $Y'$,
with target errors $\epsilon_1,\epsilon_2$, copy distances $b_1,b_2$, degrees at most $D_1,D_2$ and support at most $t+1$.
Here $D_1,D_2$ bound degrees, not alphabet sizes. At depth zero use zero.
Combine without scaling by Lemma~\ref{lem:H2a-sum} with type B parameters, giving $w_0$ with support at most $2t+3$, degree at most $D_1+D_2+W_B$ and both additional error and loss at most $1/\lambda$.
Hence with the single pair above,
\[
 Y_h=\red_p(g_h(c_0w_0)),\qquad
 d_2(Y_h,\iota_p c_0Q_f(-h))\le c_0(\epsilon_1+\epsilon_2)+1,\qquad |Y_h|=r'.
\]
Following the same operations on copies gives distance at most $c_0(b_1+b_2+1/\lambda)$.

\subsection{Radius and degree of the integral evaluation}
Use
\[
 N=\begin{cases}\lceil4Y^4t^{2c}\rceil& n=1,\\
                 \lceil44Y^2t^{2c}\rceil& n=2.\end{cases}
\]
Both choices are at most $t^3$ and satisfy $NB_0\ge4H$ in all the preceding probe applications.
Round $c_0w_0/2$ once at mesh one and rename by $g_h$ to form integral steps $z_h$.
Each row has support at most $R=\lceil c_0(2t+3)+2\rceil\le4\lambda t$, $R/c_0\le3t$, absolute first moment and rounding error at most $2$.
Use the evaluation at $(Q,1)$ with the matrices of Section~\ref{sec:H2a}.
The order $NR\le t^{20.2}$ and the row degree sum is at most
$Nc_0(D_1+D_2+W_B)/2\le t^{19.2}J^2$ under the child bounds $D_1,D_2\le J^2/2$ proved inductively below.
Thus the reduction and collision estimates apply to these very rows.
Fix any remaining prime.

Take positive directions $1,\ldots,k_1$ with $k_1=\lceil t^{36}\rceil\ge3$.
They are disjoint modulo $p$ from the main nodes since $k_1+N<p$.
For $c_0Q_f(s)$ the radius $\nu$ satisfies
\[
 .70c_0^2t^{-b/2-s_*}\le\nu^2=(2j+1)c_0^2\int f^2\,dm\le3c_0^2w,\qquad
 \nu-1\ge.49c_0t^{-.41},
\]
using the common part of the windows.
The positive interpolation $g(s)$ before normalization has radius $G$ independent of $s$ by \path{sqEqSqValueNonnegEq} as in $R'/$\path{ResidueBoundAssembly/LogBoundUnfold}:96--104.
Write $\gamma_s=g(s)/k_1$, $\mu_0=G/k_1$, embedding the positive family by $\iota_p$.
Lemma~\ref{lem:H2b-probe} gives
\begin{align*}
 d_2(\gamma_s,\iota_pc_0 Q_f(s))&\le\sqrt{2B_2}/k_1+\sqrt{2c_0C_1/k_1}<1/2,\\
 k_1^2\nu^2-G^2&\le2k_1D',\qquad D'=c_0(H-x_i),\qquad
 k_1\nu-G\le D'/(\nu-1).
\end{align*}
Indeed $G/k_1\ge\nu-1/2$ gives $k_1\nu+G\ge2k_1(\nu-1)>0$.

Let $a_h$ be the centered reduction of $z_h$, and $A$ its family's local interpolation at $Q$ (not the first exponent).
Apply $G'/$\path{Ultralimits} (\path{OnePointComm.distLeMatrix_3}) only to centered columns.
Use the main nodes first, the positive nodes second, zeros off the supports, the other comparison column identically zero, multiplier $k_1$ and direction $Q$.
The positive rows are already centered and their radii sum to $k_1\nu$.
As in \path{LogBoundUnfold}:136--166, this gives
\[
 \ang{A}{g(Q)}
 \ge\sum_h\big(G^2/k_1-Gd_2(a_h,\gamma_{-h})\big)-G(k_1\nu-G).
\]
Only the main evaluation requires avoiding the nodes for actual reduction; $Q$ may coincide with a positive direction.
Divide by $G>0$ and apply Cauchy to obtain
$|A|\ge\sum_h(\mu_0-d_2(a_h,\gamma_{-h}))-D'/(\nu-1)$.
This positive family is a comparison, not a second arithmetic choice.

Set $e'=c_0(\epsilon_1+\epsilon_2)+6$ and $F'=\nu+e'+8$.
Use $e'\le\nu/10$ as justified below.
By nonexpansion of centering, $d_2(a_h,Y_h/2)\le2$.
The CAT(0) midpoint inequality gives
\[
 d_2(Y_h/2,\gamma_{-h})^2\le\mu_0^2/2+e'^2/2-r'^2/4
 \le(\mu_0-r'/2)^2+e'^2/2 .
\]
Since $|r'-\nu|\le e'$ and $\mu_0\ge\nu-1$, we have $\mu_0-r'/2\ge\nu/4$.
Taking square roots adds at most $e'^2/\nu$, so
$|a_h|-\mu_0+d_2(a_h,\gamma_{-h})\le4+e'^2/\nu$.
Let $S$ denote the sum of the centered arithmetic row radii and $M'$ the centered arithmetic output radius.
Reduction preserves these radii. The reduction defect is at most $1$; centering all rows costs at most $2N$ and centering the output at most $2N$.
Thus
\[
 S\le NF'/2,\qquad S-M'\le D'/(\nu-1)+Ne'^2/\nu+9N=:B'_{\!0}.
\]
Both radii are independent of the retained prime. If $S<M'$ the product $M'(S-M')$ is nonpositive; otherwise it is at most $NF'B'_{\!0}/2$.

Use $R'/$\path{ScaleRegimes/DataExtIff.logBound_79} with matrices
$\left(\begin{smallmatrix}1&h\\0&1\end{smallmatrix}\right)$, height $N$, common bound $R$ and $Q\ge1$.
The terms $\ln Q-\ln|Q+h|$ are nonpositive.
After dividing by $Nc_0/2$, the cost beyond the normalized rows is at most
\[
 (F'B'_{\!0}/c_0)\ln Q+
 \frac{2(N+1)\cdot2000}{Nc_0}\big(N^3R^2\ln(2N)+(NR)^2\ln(2NR)\big).
\]
The last term is at most $2^{26}\lambda^2t^{19}\le W_B$, using both logarithms $\le t$, $N\le t^3$, $c_0\ge1$.
The child estimates below give $e'+9\le1.1c_0t^{-v}$, so $F'/(\nu-1)-1\le3t^{-v+.41}\le100t^{-1.55}$.
For $n=1$, $e'\le1.46c_0u$, $N\le5Y^4t^{2c}$; for $n=2$, $e'\le c_0t^{-v}$, $N\le45Y^2t^{2c}$.
Since $2c+b+s_*=2v$, both give $Ne'^2/c_0\le45c_0Y^2t^{-b-s_*}$.
Using $F'/\nu\le1.001$, $c_0\le.501\lambda$ and $9NF'/c_0\le54N\le\lambda Y^2t^{-b-s_*}$, we have
\[
 F'B'_{\!0}/c_0\le\sigma_i:=(H-x_i)(1+100t^{-1.55})+24\lambda Y^2t^{-b-s_*}\le\lambda.
\]
Thus the centered normalized output has degree at most $D_1+D_2+2W_B+\sigma_i\ln Q$ and support at most $2(R+2)/c_0<8t$.

\subsection{Recovering the name and controlling the copy}
For the same actual rows compare to $c_0Q_f(-h)/2$ at total cost at most $2N+(N/2)(c_0(\epsilon_1+\epsilon_2)+5)$.
Add $1$ for actual reduction and $2N$ for centering the output.
After division by $Nc_0/2$ the cost is at most $\epsilon_1+\epsilon_2+14/c_0$.
Use Lemma~\ref{lem:H2b-probe} now at $C=c_0/2$; normalizing adds at most
\[
 2\sqrt{2B_2}/(Nc_0)+2\sqrt{C_1/(Nc_0)}
 \le24/N+1.74\sqrt{t^{-b-s_*}/N}.
\]
The fixed target in the core is $Q_f(Q)=S_n(f,L')\bx S_j(f,E_2)$.
For copies use the same defect and their actual interpolation without the probe; the added cost is at most
$1/\lambda+2(4N+1)/(Nc_0)\le1/\lambda+9/c_0$.
Apply Lemma~\ref{lem:H2a-sample} of type B with $Z=T_0$ and this target and copy.
The extra target and copy costs are each at most $1/\lambda$ and the degree increases by at most $W_B$.
The copy uses only the chosen ordered sample.

By independence of $E_2$ from $(L',T_0)$ and polarity of the second term,
$E'/$\path{IsCenteredEquivariant.projectionToBaseCongrMatrixEq} gives
$P_{T_0}Q_f(Q)=P_{T_0}S_n(f,L')$.
For a uniform $E$ compatible with $T_0$, compare this last expression to $S_n(f,E)$.
Use $B'/$\path{LowLam.lamGt_2} with weight bound one for domination by entropy.
In $E'/$\path{ZilberPinkHeightsIdentity.distLeAdd_6} and \path{isOpenMemTarget} take scale $(J,1)$, multiplier one and tolerance zero.
For the projection take $\tau=2J^{-5}$ for the mismatch of $L'$ with the residue of $T_0$, so $2\tau=4J^{-5}\le J^{-3}$. For the direct comparison of $L'$ and $E$ the mismatch is at most $2J^{-5}+J^{-4}\le J^{-3}$.
Since $\ln(p^2)\le J$ and $\hh(J^{-3})\le J^{-3}(1+3\ln J)\le J^{-2}$,
the two costs of $4\sqrt2/J$ together are at most $1/\lambda$.
Clip and center as for short names, adding at most $1/\lambda$ to the target distance and nothing to the copy distance.

To return from $T_0$ to the prescribed standard name, maximally pair equal values in a common refinement into equiprobable atoms, pairing the leftovers arbitrarily.
By the total variation estimate the resulting renaming $g$ has $gT_0$ differing from the standard name with probability at most $2J^{-5}$.
First pull back a strong witness of the standard name; its mismatch is at most $4J^{-5}$, admissible in the preceding estimate.
Transport forward together with the arithmetic representative and the core copy.
This witness and any compatible standard test differ with probability at most $J^{-3}$, costing at most $1/\lambda$ by the same entropy estimate.
Pulling back an arbitrary test at the boundary of the threshold would not justify the first step.

Thus a merge restores support $t+1$, with degree at most $D_1+D_2+3W_B+\sigma_i\ln Q$ and copy distance at most $b_1+b_2+20/c_0$.
The additional prime loss is at most $8/\lambda$ since the sum, matrix defect, collisions and projection each cost at most $1/\lambda$.
The target error increases beyond $\epsilon_1+\epsilon_2$ by at most
\[
 24/N+1.74\sqrt{t^{-b-s_*}/N}+14/c_0+4/\lambda
 \le\begin{cases}.95u/Y&n=1,\\ .275u&n=2.\end{cases}
\]
Indeed the first term is at most $.005u/Y$, the last two together at most $.01u/Y$,
and the square-root term at most $.87u/Y$ and $.265u$, respectively.

\subsection{Induction on the same tree}
Both child lengths belong to $[10d_0,z/2+d_0]$ since $Q\ge e^{z/2}/2$.
After $i'=\lceil\lgx J\rceil\le.70Y$ levels the length is bounded by $2d_0+2J/2^{i'}$, in the short range.
Depth zero stops immediately. With $h$ remaining levels, a depth-one tree has one positive-depth leaf and at most $h$ internal nodes.
A depth-two tree has at most $h+1$ positive-depth leaves and $h(h+1)/2$ internal nodes: each split produces one depth-one chain.
The short bounds and the increments give by simultaneous induction the errors
\begin{align*}
 \mathcal E_1(h)&\le(.79+.95h/Y)u\le1.455u,\\
 \mathcal E_2(h)&\le(.79(h+1)+.275h+.475h(h-1)/Y)u\le.98t^{-v}.
\end{align*}
Indeed the second coefficient is at most $.79+(.79\cdot.70+.275\cdot.70+.475\cdot.49)Y=.79+.97825Y\le.98Y$ for $Y\ge452$.
Here $Y>12000$; hence before the merge $c_0(\epsilon_1+\epsilon_2)+6$ is bounded by $1.46c_0u$ at depth one and $c_0t^{-v}$ at depth two, in either case below $\nu/10$.
The accumulated copy distance is at most $Yt^{-9.5}+20Y^2/(.3t^a)<t^{-9}$
and the discarded fraction at most $Yt^{-3.28}+8Y^2/\lambda<t^{-3.10}$.
These estimates apply in every subtree, so a retained prime exists whenever needed.

For the degree put
\[
 B_*=2^{19}Y^2t^{q+2r-a},\qquad
 \alpha=\frac{15}{28}+\frac{t^{27.55-q-2r}}{.7\cdot2^{19}Y^2}.
\]
Each positive-depth leaf costs at most $\alpha B_*$ after division by $\lambda$.
Subtract the allowance $n\sigma_i z$. The identity
\[
 nz_1+(n-1)z_2+\ln Q-nz
 =nd_0+(2-n)(\ln Q-z/2)\le2d_0
\]
bounds the remaining increase per merge by $3W_B+\lambda^2$ since $\sigma_i\le\lambda$ and $2d_0\le\lambda$.
Consequently the representative for each suffix and depth has degree at most
\begin{align*}
 n\sigma_i z+(.70Y+1)\alpha B_*+
 \tfrac12(.70Y)(.70Y+1)(3W_B+\lambda^2)
 &\le n\sigma_i z+.375045YB_* .
\end{align*}
For the last inequality, the constant term after division by $YB_*$ is $.70\cdot15/28=.375$;
the other terms are bounded by inserting $Y\ge82\cdot216\ln2+4$ in $15/(28Y)$ and bounding the positive powers of $Y$ times negative powers of $t$ as in Section~\ref{sec:H1}.
This bound for each child is at most $4\lambda J+.375045YB_*<J^2/2$.
In particular the child and pre-projection degree hypotheses (the latter at most $2J^2$) follow before using the parent estimate.

\subsection{The fine cells and the two weights}
Let $\delta_0=L_0$, $\delta_i=x_i-x_{i-1}$ for $i>0$ and let $\mathcal U$ be the union of the $mP$ open cells
$(L_0 e^{h\omega},L_0 e^{(h+1)\omega})$ for $0\le h<mP$.
Put
\[
 \gamma=\iin_{\mathcal U}\sum_{i=0}^{m-d_*}\delta_i f_i,\qquad
 \gamma'=\mu\iin_{\mathcal U},\qquad
 \kappa=\int\gamma^2\,dm,\quad\kappa'=\int(\gamma')^2\,dm,\quad
 D_\gamma=\int\gamma(\gamma'-\gamma)\,dm .
\]
Both weights vanish at the endpoints. Removing cell endpoints from window indicators does not change integrals and gives distance zero by the Gram identity on the same uniform input.
With every hard suffix $(x_i,H)$ included the height on coarse cell $i$ is $x_i$ by telescoping.
Hence $0\le\gamma\le\gamma'$ and each fine-cell value is at most the cell's left endpoint.
The coarse discretization costs at most $Hw^2/m$ in the integral of the difference since $\mu-x_i\le Hw/m$.
Omitting the final $d_*$ coarse cells' suffix increments costs at most $H(d_*w/m)^2$.
The two smoothed ends cost at most $\sum_i 2\delta_i w/m\le2Hw/m$.
Thus
\[
 \int(\gamma'-\gamma)\,dm\le Ht^{-b-s_*}\big(.75^2(1+1.001^2)+1.5\big)<3Ht^{-b-s_*}.
\]
Each of $D_\gamma,\int(\gamma'-\gamma)^2\,dm,\kappa'-\kappa$ is bounded by $6H^2t^{-b-s_*}\le3\Lambda^2t^{-b}$.
Since $\kappa'=(H^2-L_0^2)/2=.3675\cdot.94\,t^{2a-s_*}(1+\xi/8)$,
\[
 \Lambda^2/3\le\kappa\le\kappa'<.4\Lambda^2 .
\]
Restoring all hard suffixes and interchanging finite sums gives
$\sum_i\delta_i(H-x_i)\le\sum_{h=0}^{m-1}x_h(x_{h+1}-x_h)\le\kappa'$.
Therefore
\[
 \sum_i\delta_i\sigma_i\le(1+\Delta)\kappa,\qquad \Delta=38Y^2t^{-b},
\]
using $\kappa'/\kappa\le1+9t^{-b}$, $3\cdot24\cdot.701\cdot.7<36$ and $9t^{-b}+200t^{-1.55}\le2Y^2t^{-b}$.

\subsection{A common cell table}
For each open fine cell $(l,h)$ use the tower with center $c'=(2l+h)/3$ and parameter $\eta=4(h-l)/(2l+h)\le2\omega$.
These are admissible: $c'(1-\eta/4)=l$, $c'(1+\eta/2)=h$, the common ratio $h/l$ gives the same parameter, and adjacent endpoints may agree.
Take the towers $L'$ in the same digit model and apply $R'/$\path{PrimeErrorTerms/LamSubmoduleCondition.existsZeta}:35--37 at depth two to each.
This supplies \path{SubReadSurjReadData} $T_{c'}$ with $T_{c'}.G\,j=(L'.G\,j)^\uparrow 2$ for every $j$.
Use this family in $R'/$\path{PrimeErrorTerms/CombEqAdd.combEqAdd}:104--109 and identify readings by \path{link}.
This gives a disjoint cell table $\mathcal J$ in $W_p$ and its \path{SubmoduleZModCondition_2};
$F/$\path{PointHyperplaneModels/EmbeddingsAndLimits/Core.zModEqComb} transfers the table to the full residue cone, giving $\mathcal J_+$.

For a jointly uniform family $E$ at depth two and nonnegative coefficients $a'(\beta,j)$ indexed by a finite column set and $j=0,1$, let
$\zeta=\iota_p S_p.\operatorname{gramEqDet}(\gamma,2,E,a')$, and define $\zeta'$ similarly with $\gamma'$.
Both weights vanish off $\mathcal U$; only $\gamma$, not $\gamma'$, is read from a table of cell constants.
If $g_l$ is the fine-cell value of $\gamma$ on the cell with left endpoint $l$, then
\[
 \zeta=\mathcal J_+.\operatorname{comb}(E,w'),\qquad
 w'(\beta,l,j)=a'(\beta,j)g_l .
\]
Indeed select $\beta$ by an embedding from $\mathrm{Unit}$ into the column set.
For a single label $(\beta,l,j)$ with coefficient one, $\mathcal J.\mathrm{sub}$ and vanishing at all other labels give the one-column value, namely $S_{j+1}(\iin_{(l,h)},E_\beta)$ by \path{CombEqAdd} and \path{link}.
Scale by $w'$ via \path{spanIdentityEq}, then add labels inductively by $\mathcal J.$\path{addIdentity_7}; the empty table follows by scaling by zero.
By $B'/$\path{LowLam.matrixEqZero_5} on all of $E$, $R'/$\path{FiltrationSystems/PrimePowerFiltrationSystemLow.wittVectorMemAdd} and the resulting flat cone's membership field, all terms lie in one flat cone.
Only there do we reorder the sums, grouping by $(\beta,j)$ before summing over cells.
By $B'/$\path{LowLam.powIdentity_10} and \path{sumEqSpan} each group becomes $a'(\beta,j) S_{j+1}(\gamma,E_\beta)$.
This is the defining sum of \path{gramEqDet}; apply the same $\iota_p$.
The argument needs nonnegative cell values, not equality to the left endpoints.

By $R'/$\path{FiltrationSystems/GramEqDet.distLeSum}:198 and isometry,
\[
 d_2(\zeta,\zeta')^2\le2\Big(\sum a'\Big)^2\int(\gamma-\gamma')^2\,dm,\qquad
 d_2(\zeta,\zeta')\le16\Lambda t^{-b/2}\sum a'.
\]
Both comparisons use joint uniformity.
For $\zeta$ use \path{GramEqDet.lamInProof_3} with weight bound $\Lambda_+$ and \path{BackLine.smulGram}.
Only $\zeta'$ carries the exact flag used in Section~\ref{sec:H3}.

\subsection{Integral representatives and a simultaneous test}
\begin{proposition}\label{prop:H2b-output}
For at most $M+3$ prescribed distinct sizes $t^2\le z\le2J$ with $M\le2^{(4L-32)/3}$, there are standard names $X_z$ and finitely generated integral steps $u_{zj}$, $j=0,1$, of support at most $\rho_c=\lfloor t^{18.60}\rfloor$, with
\[
 \degg(u_{zj})\le(j+1)z(1+\Delta)\kappa+A_0,\qquad A_0=.266\cdot2^{19}Y^3t^{q+2r}.
\]
Off one set of fraction at most $2(M+3)(mt^{-3.10}+2J^{-5})<2^{-69}$,
every compatible $E$ for $X_z$ gives, simultaneously for both $j$,
\[
 d_2(\red_p u_{zj},\iota_p S_{j+1}(\gamma,E))\le.70\Lambda/t^2,\qquad
 \operatorname{dist}_2(\red_p u_{zj},C_p)\le\Lambda/t^6 .
\]
\end{proposition}
\begin{proof}
Fix all suffix representatives on the same name at each depth $n=j+1$.
Apply $G'/$\path{PrimeResidueTransfer/BoxCondition.supportMonomialLeDist} to round the $\delta_i$ multiples at the leaves.
The support is at most $\lceil\Lambda_+(t+2)\rceil+1$, the error at most $2$, and the degree at most $\delta_i$ times the previous degree.
The support sum plus $2m$ is smaller than $\rho_c$.
Combine in order of increasing $i$ by successive uncentered sums; integral steps remain integral.
Let $f_p$ now be the sum of \path{scalarColumnImage} over actual internal nodes.
By \path{scalarColumnImageLePow} in the same file at bound $\rho_c$, the intermediate degrees cancel, so for the result $y$ and every finite prime set $U$,
\begin{align*}
 \degg(y)+\sum_{p\in U} f_p\ln p
 &\le nz(1+\Delta)\kappa+H\cdot.375045Y B_*+4000m\rho_c^2\\
 &\le nz(1+\Delta)\kappa+A_0<J^2 .
\end{align*}
Here $.7007\cdot.375045<.263$ and $4000m\rho_c^2\le.003\cdot2^{19}Y^3t^{q+2r}$.
Discard $f_p>J^{-2}$, costing at most $2J^4$ primes.
On the remainder reduction along the same tree adds at most $m\sqrt{8\rho_c J^{-2}}\le1$.
Replace the leaves separately by smooth targets and by copies. The former add by their weights; the latter retain their parentheses.
There are $m-d_*+1\le m$ leaves and each originally centered leaf acquires absolute first moment at most $2$ on rounding.
First moments add, so the resulting integral representative has absolute first moment at most $2m$.
We retain this uncentered step as $u_{zj}$; its centered comparison need not be integral.
Even allowing the extra $2m$ for centering, the two distances are bounded respectively by
\[
 .98Ht^{-v}+4m+1\le.70\Lambda/t^2,\qquad Ht^{-9}+4m+1\le\Lambda/t^6 .
\]
Take the union of the exclusions for both depths and all distinct sizes, using $I\ge J^9$ and the stated bound for $M$.
The representatives and retained set are thus fixed before a compatible test is chosen.
A strong witness exists for each standard name; at any retained $p$ use one and the same test for both readings.
When transporting to an independent block transport each column as a whole, including both depths.
\end{proof}
\endgroup
\section{Integral representatives and a common finite place}\label{sec:H3}
\begingroup
\DeclareUrlCommand\path{\def\UrlFont{\small\ttfamily}\def\Urlmuskip{0mu plus 1mu}\def\UrlBreaks{\do\/\do\.\do\_\do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M\do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z}}
\newcommand{\brh}[2]{\langle #1,#2\rangle}
\newcommand{\red}{\operatorname{red}}
\newcommand{\clp}{\operatorname{clip}}
\newcommand{\bx}{\mathbin{\boxplus}}
\newcommand{\posc}{C_{\rm pos}}
\newcommand{\hh}{\mathcal H}
\newcommand{\cmb}{\operatorname{comb}}
\newcommand{\labh}{\mathcal L}
\newcommand{\zh}{\mathfrak z}
\newcommand{\ith}{\mathbf1}
\newcommand{\rrh}{\mathrm{r}}
\newcommand{\trh}{\mathrm{t}}
\newcommand{\falh}{\mathrm{f}}
\subsection{The three ranges of weights}\label{sub:H3.1}
Keep one row and the arithmetic geometry of Sections~\ref{sec:H1}--\ref{sec:H2b}.
Write $\mathcal N$ for the exponent $N$ of Section~\ref{sec:H1}, $D$ for its degree, $R=R_0$, $a_*=k$ and $q_*=q$ for the two real exponents in the table of Section~\ref{sec:H1}; below $k$ denotes an integer multiplicity and $q$ a prime. Put
\[
 h_f=a_*-\sigma/2,\quad \Lambda_+=\lceil t^{a_*}\rceil,\quad
 n_0=\lceil\log_2 M\rceil,\quad j_*=2\lfloor2.3L\rfloor,\quad
 U=\Lambda/M,\quad X_*=\Lambda^2J,\quad P_0=X_*/M .
\]
Here $R=2642245,3270377,39374799$, respectively, by raising consecutive integers to the power $39$. We have $M=R^{13}>2^{200}$, $M^3\le 2^{4L-32}$ and $t^{h_f}\le\Lambda\le1.001t^{h_f}$, $\Lambda>2^{3300}$. Our sizes are
\[
 \xi_z=J/M^2+2t^2,\qquad \zh_j=\xi_z+jJ/M\quad(0\le j\le M+1),\qquad \zh_{\trh}=t^2 .
\]
They lie in $[t^2,2J]$, with consecutive gaps at least $t^2$ by $2t^2\le J/M^2$.
Set $\pi=J^{-1/2},\ \mu=J^6,\ \eta_0=J^{-2}$. The prime set $\mathcal P$ has original cardinality $I\ge J^9/2$. Use the retained set $\mathcal P'$ of Section~\ref{sec:H2b}, removing exceptions for the two levels once per distinct size, not per copy:
\[
 |\mathcal P\setminus\mathcal P'|/I
 \le 2(M+3)(\lceil t^{b_0}\rceil t^{-3.10}+2J^{-5})<2^{-69}.
\]
For each size $z$ the two finitely generated integral steps $u_{zj}$, $j=0,1$, with the same integer name, have support radius $\rho_c=\lfloor t^{18.60}\rfloor$ or less and satisfy
\[
 D(u_{zj})\le(1+\Delta)(j+1)\kappa z+A_0,\qquad
 \Delta=38Y^2t^{-b_0},\quad A_0=.266\cdot2^{19}Y^3t^{q_*+2r}.
\]
For every retained $p$, one uniform witness $E_{zp}$ modulo $p^2$ has mismatch at most $J^{-4}$ and works simultaneously for both levels. Their reductions are within $.70\Lambda/t^2$ of the respective smooth readings and within $\Lambda/t^6$ of the same closed core $C_p$. Write $\zeta,\zeta'$ for the smooth and exact readings. Recall
\[
 \Lambda^2/3\le\kappa=\int\gamma^2\le\kappa'=\int(\gamma')^2\le.4\Lambda^2,\qquad
 D_\gamma=\int\gamma(\gamma'-\gamma)\le3\Lambda^2t^{-b_0}.
\]
Let $D_0=t^2J^2$, $D_1=t^{d_1}J$, $\rho=\lfloor t^{p_0}\rfloor$, $m_d=\lfloor t^{m_0}\rfloor$, with
$(d_1,p_0,m_0)=(34.65,20.20,26.34)$ for $L=216,219$ and $(34.45,20.05,26.20)$ for $254$.
The table fixes the support $\rho_0$, multiplicity $k$ and distance allowance $E$:
\begin{center}\small
\begin{tabular}{lrrrrr}\toprule
Range&weight cap&$\rho_0/\Lambda$&$\log_2 k$&$E/\Lambda$&exponent bounding $\rho_0$\\\midrule
Short&24&$2^{17}$&$4L-6$&$31\cdot2^{-2L}$&$16.06,\ 15.98$\\
Adjacent&$3M$&$2^{n_0+15}$&$2n_0+12$&$2^{-135},\ 2^{-145}$&$17.40,\ 17.40$\\
Long&$13M^2$&$2^{2n_0+16}$&30&$2^{-12}$&$18.73,\ 18.60$\\\bottomrule
\end{tabular}
\end{center}
Each pair refers to the first two rows of Section~\ref{sec:H1} and the last, respectively. Denote the allowances by $E_s,E_p,E_l$. The last range also requires the column bounds below. In scalar estimates we use the endpoint rule of Section~\ref{sec:H1}; even $2^{\lfloor Lx\rfloor}(1+v+v^2/2)$ with $v=.693\{Lx\}$ suffices as a lower bound for $2^{Lx}$ here. In particular $M\Delta<.023$, $A_0/P_0<.00012$ by using
$.266\cdot2^{19}MY^3/t^{2h_f+d-q_*-2r}$ for the latter ratio.

For the fixed \texttt{AAC11} source of Section~\ref{sec:H1}, paths below are relative to \path{P}; write
\path{F} for \path{Framework}, \path{B} for \path{F/PrimePowerFiltrations/GoodRuleTowers},
\path{C} for \path{ResidueGeometry/PrimeErrorTerms},
\path{A} for \path{AbcPolynomialMethod},
\path{G} for \path{GaussianGeometryEstimates}, and \path{X} for \path{G/ExplicitResidueBounds}.
A dot after a file stem identifies a declaration.

\subsection{The position inequality on the small intervals}\label{sub:H3.2}
There are $D_*=\lceil t^{b_0}\rceil\lceil 2Yt^c\rceil$ cells (here $D_*$ denotes a count).
Use their endpoints $L_l,H_l$, common logarithmic width $\omega$ and shape parameter $\eta$ of Section~\ref{sec:H2b}. On $\mathcal U=\bigcup_l(L_l,H_l)$, $\gamma'(u)=u$, $\gamma(u)=g_l$ on cell $l$, with $0\le g_l\le L_l$; both vanish elsewhere, including the endpoints. We use the same inner table $\mathcal J$ in the dense model and its image $\mathcal J_+$ under $\iota$, with $\cmb=\mathcal J_+.\mathrm{comb}$. Only on jointly uniform frames do we identify $\zeta(E,a)$ with $\cmb(E,W)$, $W_{ilj}=a_{ij}g_l$.

\begin{lemma}\label{H3:pos}
Let $\alpha\ne\beta$ be columns of nonnegative weights $a_{ij}$ of total mass $w$. Write $A_j,B_j$ for their respective tails starting at level $j$, $A_2=B_2=0$. Suppose
\[
 0\le d_j=A_j-B_j\le1,\qquad A_{j+1}\le B_j\qquad(j=0,1).
\]
For $2k+8\le\lceil J^{10}\rceil$, the error in \path{C/OnePointZMod.ArithmeticCondition_5} can be taken to be
\[
 \posc(k,w)=r_d(D_\gamma+\eta\kappa')
 +\frac{2r_d k(2+2r_d+r_dw)(D_*+1)^2\Lambda_+^2}{\lceil J^{10}\rceil},\qquad r_d=2.
\]
When $k,w\le J$, $\mu'=\kappa\sum_jd_j+\posc(k,w)\le\Lambda^2$.
\end{lemma}
\begin{proof}
Replace both columns at $j$ by $B_j-A_{j+1}$, keeping the others, to obtain $b^0$. Let $U_{lj}$ put $L_l$ in cell $l$ at $(\alpha,j)$ and, if $j>0$, also at $(\beta,j-1)$, and zero elsewhere. Then
\[
 W=b^0g+\sum_{lj}C_{lj}U_{lj},\qquad C_{lj}=g_ld_j/L_l\in[0,1].
\]
Indeed $B_j-A_{j+1}+d_j=A_j-A_{j+1}$ and $B_j-A_{j+1}+d_{j+1}=B_j-B_{j+1}$.
The tail difference of $U_{lj}$ is $L_l$ just at $(l,j)$; removing that summand leaves a nonnegative table with nonnegative tail differences, zero there. The interlacing of the original tails persists on multiplying by $g_l$.

For a jointly uniform frame $E$ let $E[v]$ replace $E_\alpha$ by $E_\alpha+v.\mathrm{val}\,E_\beta$ for $v\in\F_p$. Take any $k$ nodes $N$ modulo $p^2$ distinct modulo $p$, with reduced set $T$. For any evaluation direction $u\in\F_p$, possibly a node, unit $\beta_0$ modulo $p^2$, and $\chi\equiv\beta_0u\bmod p$, write $\chi=\beta_0u.\mathrm{val}+p\chi'$ modulo $p^2$ by dividing the difference of representatives by $p$. The replacement $\beta_0 E_\alpha+\chi E_\beta$ preserves joint uniformity by invertibility. By \path{B/ExistsLift.combIdentity_3} with the interlacing just proved, its reading is $\cmb(E[u],W)$. For the nodes take $\beta_0=1,\chi=N(v)$. Hence by \path{C/ExpMemC.evalIdentityEqUniv} the interpolated point in the pairing is
\[
 h=\operatorname{expMemC}(T,v\mapsto\cmb(E[v],W),u).
\]
Write $Q(P,W)=\sum_{iljj'}\omega(1+\min(j,j'))P_{ilj}W_{ilj'}$.
With $P=U_{lj}$, $c'=C_{lj}$ and remainder $W-c'P$, apply \path{C/ExpMemC.toNNRealComb}; all centers are positive, $\Lambda_+\ge H_l$, $0<\eta<1/4$ and the required zero difference holds. Including $k=0$ or $c'=0$ this gives
\[
 \brh{h}{\cmb(E[u],c'P)}
 \ge kQ(c'P,W)-c'(1+\eta)L_l^2\omega
 -2\{k(2+2r_d)\Lambda_+^2+|h|\Lambda_+\}/p .
\]
The same $h$ occurs every time since the full table is always $W$.
For $b^0g$ the tails agree; \path{A/AllDegreesAbcConstants/NumberFieldNonneg.cardLeMatrix_10} gives $kQ(b^0g,W)$ as a lower bound. Combining by \path{matrixBound_169} in the same file bounds the full pairing below by $kQ(W,W)=k|\zeta(E,a)|^2$ less the errors. The first sum of errors is at most
\[
 (1+\eta)\sum_j d_j\sum_l g_l\omega L_l
 \le \sum_jd_j(\kappa+D_\gamma+\eta\kappa')
\]
since $\sum_l g_l\omega L_l\le\int\gamma(u)u\,dm=\kappa+D_\gamma\le\kappa'$. Here $\kappa\sum d_j=\kappa\sum(j+1)(a_{\alpha j}-a_{\beta j})$ is the prescribed degree difference.
The node Gram formula and \path{C/ExpMemC.sumBound_29} give
$|h|\le k\sqrt{r_d\kappa}\,w\le kr_dD_*\Lambda_+w$.
The other sum is at most $2r_dD_* k(2+2r_d+r_dD_*w)\Lambda_+^2/p$, proving the stated choice. Only for $k,w\le J$ do we simplify: $\omega\ge.749\eta$, $\omega\le.75\cdot.94t^{-\sigma}/D_*$, so $\eta\le2t^{-b_0}$; also $D_*+1\le5t^{b_0+c+.064}$ and $\Lambda_+^2\le4t^\sigma\Lambda^2$. Consequently
\[
 \posc/\Lambda^2\le8t^{-b_0}+3200t^{2(b_0+c+.064)+\sigma}/J^8<t^{-1.10}.
\]
Now use $\kappa\le.4\Lambda^2$ and $\sum d_j\le2$.
\end{proof}

We specify the data of \path{A/MultiPrimeLifting/CardRootAckLamSizesData.RootAckPrimesLogSizesData}, not the stronger size proposition of that file. Use depth two, $\mathcal P'$, the sizes above, and the following fields:
\begin{center}\small
\begin{tabular}{ll}\toprule
\path{rootAck}, \path{naturalInProof_17}, \path{realInProof_18}&$2000,\lceil J^{10}\rceil,11t$\\
\path{lam}, $\kappa$ (variance), first integral, exact variance&$\Lambda_+,\kappa,\int\gamma,\kappa'$\\
\path{matrixNeZero}, \path{hResIdentity}&$\zeta,\zeta'$\\
\path{subringMembershipScale}, \path{subringMembershipScale_2}&$16\Lambda t^{-b_0/2},\posc$\\
\path{logScale}, \path{logScaleRootAck}, \path{logScale_2}, \path{realInProof_26}&$\Delta,A_0,.70\Lambda/t^2,J^{-4}$\\
\path{lift}, \path{hEvenInProof}&$u_{zj},\rho_c$\\
\path{dimCondition}, \path{ackCondition}, $\eta$ (tolerance)&$m_d,J^3,\eta_0$\\\bottomrule
\end{tabular}
\end{center}
Indeed $\ln p\le\ln2+10d\ln t<11t$. Use zero outside the specified sizes or primes. For \path{lamInProof_16} use \path{ResidueGeometry/FiltrationSystems/GramEqDet.lamInProof_3} and \path{C/BackLine.smulGram}. The smooth-to-exact estimate of Section~\ref{sec:H2b} gives \path{carrierInProof_10}. For \path{carrierInProof_11}, multiplication by an arbitrary unit separately in each column is a bijection on the product, so both frames admit the cell formula; use the unit field of \path{C/SubmoduleZModCondition}. The exact weight on the finite open union $\mathcal U\subset(2,p/2)$ is measurable, nonnegative and bounded by $\Lambda_+$ with square integral $\kappa'>0$. Thus \path{ResidueGeometry/FiltrationSystems/WittVectorLow.SubringLamCondition} holds; \path{C/Exact} applied in the dense model at depth two, then \path{C/BackLine.ValuationSubringMvPolynomial.evalEqZero_2} with $\iota$, gives exactness for $\zeta'$ only. For \path{lift_spec} take the uncentered integral steps, the standard name at coordinate index $0$ and the simultaneous witnesses above, using the one-label equality. Lemma~\ref{H3:pos} supplies \path{rangeInProof_3}.

Consequently \path{X/ScalarColumnImageDistCondition.hyPrimes} applies to each pair $y,z$ of finitely generated integral steps with supports bounded by $m_d$ and degrees by $J^3$. Outside at most $4(J^3+2000m_d^2)J^2<5J^5$ retained primes the scalar column image is at most $\eta_0$ and, writing $\nu=\sqrt{8m_d}/J<2^{-5500}$,
\begin{equation}\label{H3:transfer}
\begin{aligned}
 d_2(\red(y\bx z),\red y\bx\red z)&\le\nu,\\
 d_2(y,z)&\le d_2(\red y,\red z)+\nu,\quad
 \brh{\red y}{\red z}\le\brh y z+\nu^2/2.
\end{aligned}
\end{equation}
The last two comparisons are one-sided. When the conclusion is purely arithmetic we may choose an auxiliary prime anew for the particular finite comparison, using one prime and embedding for all its terms.

\subsection{Integral representatives on disjoint coordinates}\label{sub:H3.3}
Let $\Sigma$ be the finite set of names in the integer frame, $K'=2|\Sigma|\le2R^{15}$. Fix in advance a finite collection of tables including any alternatives, subintervals and differences to be used. The following choices are simultaneous for that collection.

First, for each column $i$, level $j$ and required coefficient $a_{ij}$, use \path{F/ArakelovDegreeBounds/BoundedStepFiltrations/LogBound.existsAlgebraMapRange} to choose a finitely generated integral step at distance at most $2$ from $a_{ij}u_{\zh_i j}$ of degree at most $a_{ij}D(u_{\zh_i j})$ and support at most $\lceil a_{ij}\rho_c\rceil+1$. Use zero for zero weight. Here and below $\zh_i$ denotes the assigned size when $i$ indexes columns. Rounding need not keep the old coordinates.

For each column collect the coordinates of its actual generating expressions, including rounded steps, names, both levels and all distinguished witnesses $E_{\zh_i p}$. These blocks are finite by finite generation at the finitely many steps and locality of the variables. Choose mutually disjoint fresh blocks, disjoint also from the union of the old ones, with matching alphabets coordinate by coordinate. Exchange each column's entire collection with its fresh block by a permutation specific to that column. This separates even coincident sizes with overlapping old blocks. Equivariance preserves degree, reductions, distances, membership in the core and all witness estimates, with no new exceptions. Thus the integer frame $Z$ has the product box law and at each $p$ the distinguished frame is jointly uniform. Both levels in a column still use one witness. We sum only after these choices, with fixed parentheses.

For a weight table put $L_i=\sum_j a_{ij}$, $w=\sum_iL_i$ and
\[
 \hh(a)=\kappa\sum_{ij}(j+1)a_{ij}\zh_i.
\]
A compatible frame at tolerance $\epsilon$ means a jointly uniform frame modulo $p^2$ differing from the reduced integer names somewhere with probability at most $\epsilon$.
\begin{lemma}\label{H3:short}
For a short or adjacent table there is a finitely generated integral step $y$ of support at most $\rho_0$ with
\begin{align*}
 D(y)&\le(1+\Delta)\hh(a)+w A_0+4000K'm_d^2<D_1,\\
 d_2(\red y,\zeta(E,a))&\le e(w):=.701w\Lambda/t^2+3K'+2^{-8000}\Lambda
\end{align*}
for all $100\pi$-compatible frames at each retained prime outside a set of cardinality at most $\mu$ depending on the tree. The second estimate holds also after simultaneous renaming of $y,Z$, with the same exceptional set.
\end{lemma}
\begin{proof}
Every subtree has support bounded by $K'(\lceil w\rho_c\rceil+1)\le m_d$. At each sum apply \path{G/PrimeResidueTransfer/BoxCondition.scalarColumnImageLePow} with radius $m_d$ and empty prime set. The degree is at most the sum of child degrees plus $4000m_d^2$. All leaf and node allowances are nonnegative; $\hh\le1.6wX_*$ and $4000K'm_d^2\le t^{-3}X_*$. Hence the same degree bound $<D_1<J^3$ applies to each subtree. By \eqref{H3:transfer}, fewer than $5K'J^5<\mu$ primes suffice to discard all failures in the at most $K'-1$ internal nodes. Nonexpansion in each input bounds accumulated reduction errors by $K'\nu$; an empty sum is zero.

A compatible frame differs from the distinguished one with probability at most $100\pi+K'J^{-4}\le200\pi<t^{-19}$. Apply \path{X/ExplicitBoundsCondition2.hEAddNonneg} to the two frame conditions (sum of tolerances below $1/2$). For each unit of weight the entropy error is at most
\[
 4\Lambda_+\sqrt{t^{-19}(1+19\ln t+22t)}\le\Lambda/t^6
\]
by $-(1-v)\ln(1-v)\le v$, monotonicity and $\ln(p^2)\le22t$ for the full residue variable. Rounding adds at most $2K'$. Together with the distinguished errors this costs at most $.701 w\Lambda/t^2+3K'$. The argument after renaming follows by pulling the compatible frame back.
The Gram formula gives
\[
 |\zeta(E,a)|^2=\kappa\sum_{i,j,l}a_{ij}a_{il}(1+\min(j,l))\le.8\Lambda^2\sum_i L_i^2.
\]
The target has centered normal rank law by \path{ResidueGeometry/FiltrationSystems/GramEqDet.spanGeDigits} and preservation of rank law by $\iota$. For variance $V>0$ the $4096$th moment is $4095!!\,V^{2048}$, by integrating the Gaussian density by parts successively; for $V=0$ the target vanishes. Thus
$d_2(X,\clp_A X)\le A(4096V/A^2)^{1024}$
by bounding the squared tail by $|X|^{4096}/A^{4094}$. For $A=\rho_0$ the parenthesis is below $2^{-9}$ in both ranges and the distance below $2^{-8000}\Lambda$. Truncation is nonexpanding, commutes with reduction and does not increase degree. This gives the claimed representative.
\end{proof}

Direct substitution gives $e(w)\le E_s,E_p$ in the respective ranges; $e(3)<4\Lambda/t^2+2^{-2980}\Lambda$ and $e(3.04)\le.069E_s$. The relative tail term is kept independent of $t$. We record in particular the terminal frame. Let
\[
 i\in\{S,T,V,Z\},\quad
 \tau=(1/(2A\ell),1/(2A),1/2,1),\qquad n_i=\lceil M\tau_i\rceil+1 .
\]
For each slot $\beta=(i,j)$, $j=0,1$, use two distinct names, false and true, of sizes $\zh_{n_i}$ and $t^2$, respectively. Place $s_\beta,u_\beta\in[0,1]$ at level $j$ only, on these two names. Then
\[
 \hh=\kappa\sum_\beta(j+1)(s_\beta\zh_{n_i}+u_\beta t^2),
 \qquad V=\kappa\sum_\beta(j+1)(s_\beta^2+u_\beta^2).
\]
As $\sum_i\tau_i\le1.5+1/51$ by Section~\ref{sec:H1},
\[
 \hh/X_*\le1.2(1.5+1/51+8/M+4/M^2+12t^{-36})<1.83,\qquad V\le9.6\Lambda^2.
\]
One weight at least $1/2$ implies $V\ge\Lambda^2/12$, so the density is at most $2/\Lambda$.
The degree surplus divided by $P_0$ is bounded by
$.023\hh/X_*+.00012w+Mt^{-3}$.
This is below $.98$ for $w\le24$, below $.069$ for $w\le16,\ \hh\le2.28X_*$, and below $.045$ for the terminal table itself (in particular below $.058$ for its fifteen-weight subtable).

\subsection{Long tables and mixed pairings}\label{sub:H3.4}
\begin{lemma}\label{H3:long}
Suppose at most $8(M+2)$ columns are active, $L_i\le M+2$, $\sum L_i\le13M^2$ and $\sum L_i^2\le9M^3$. There is a finitely generated integral representative of support at most $\rho_0$ in the long range and degree at most $52M^2X_*<D_1$. With the quantifiers of Lemma~\ref{H3:short} its distance error is at most $E_l$. If moreover $1\le l\le4M$, at most $2l$ columns are active, $\sum L_i\le4l^2$ and $\sum L_i^2\le8l^3$, the same construction gives the additional bound
\[
 e_l=(4l^{3/2}/t^2+2^{-2980})\Lambda .
\]
\end{lemma}
\begin{proof}
Use the chosen rounded steps, adding the two levels within each column. The supports sum to at most $2(\lceil(M+2)\rho_c\rceil+1)\le m_d$, each degree is at most $(M+2)(4\kappa J(1+\Delta)+A_0)<J^3$. Thus \eqref{H3:transfer} and the core estimates bound the distance to $C_p$ by
$h_i=L_i\Lambda/t^6+4+\nu$:
use two rounding errors, one reduction error and closure under scaling and sum. Clip the column at $2^{n_0+11}\Lambda$. Since $4096\cdot.8(M+2)^2 2^{-2n_0-22}<2^{-9}$, the target tail distance is at most $2^{-8000}\Lambda$. Subtract the nearest integer to the new first moment to obtain $y_i$ with first moment of modulus at most $1/2$ and support at most $2^{n_0+12}\Lambda$. Neither operation increases degree. Write $^\circ$ for subtraction of the entire first moment. With $z_i=(\red y_i)^\circ$ and $X_i$ the target in the distinguished frame we have
\[
 d_2(z_i,C_p)\le h_i,\qquad d_2(z_i,X_i)\le b_i=L_i\Lambda/t^2+7+2^{-8000}\Lambda .
\]
Indeed apply identical clipping and translations to a core approximant; the core is the complete isometric image under \path{F/PointHyperplaneModels/EmbeddingsAndLimits/Core.evalEqZero_2}, preserving sums, truncations and renamings, and translations follow by shifting the levels in \path{rangeIff_10}. Centering contracts distance, and $X_i$ has mean zero. No commutation of projection with truncation is needed.

The outer sum $U_0$ of the $y_i$ has support at most $8(M+2)2^{n_0+12}\Lambda\le\rho_0\le m_d$. The linear charge of Lemma~\ref{H3:short} with $w\le13M^2$, even allowing two overheads of $4000K'm_d^2$, is at most $52M^2X_*<D_1$, also for every subtree. With $c'>0$ active columns there are at most $c'+(c'-1)\le K'$ additions; \eqref{H3:transfer} applies throughout outside fewer than $\mu$ primes. For $c'=0$ take zero.

Project $z_i$ to $v_i$ in $C_p$. The core is closed and midpoint-stable, hence convex. The CAT(0) midpoint inequality makes a minimizing sequence Cauchy and the minimizer unique. Equivariance therefore fixes $v_i$ under every finite renaming outside its column block. Its preimage $\widetilde v_i$ has the same invariance by injectivity and equivariance. In the dense model the preimage $\widetilde X_i$ is the single-column value of \path{aevalNeIdeal} for $(\gamma,2,a_i,E_i)$; it belongs to the column subcone by \path{ResidueGeometry/FiltrationSystems/PrimePowerFiltrationSystemLow.coneInProof_12}. By \path{B/LowLam.matrixEqZero_5} it is polar and invariant under the name stabilizer, in particular under changes outside that block. On the full frame the same declaration and the weight expansion of Section~\ref{sec:H2b} put the $X_i$ in the common flat cone with pairwise zero cross pairings. For $i\ne j$ apply \path{F/PrimePowerFiltrations/EquivariantRules/MatrixCondition.matrixEqZero_6} to $\widetilde X_i,\widetilde v_j$ on their disjoint blocks; only the first argument needs polarity. Transporting by $\iota$ gives $\brh{X_i}{v_j}=0$. This uses neither density of the outer geometry nor invariance of $v_j$ under its entire name stabilizer.

Let $Z_*=(\red U_0)^\circ$ and let $V_*,X$ be the sums of $v_i,X_i$ with the same parentheses. For arithmetic steps on disjoint blocks the model's \path{prod} field concerns rectangular products. In \path{Framework/GaussianModelRealization/GaussianModels}, use \path{BinaryGaussianModel.IndependentRanksMultiply} and \path{Closed.IndependentRanksMultiply.pEqZero} on the disjoint finite supports to obtain independence of the two generated systems. These systems are closed by generation. Apply \path{Closed.FiniteMassSubmoduleSystem.Indep.matrixSub_11} with index \path{Unit}: the power of the second subspace indexed by a singleton identifies with that very subspace. Thus at every pair of levels the intersection rank is the product of ranks. These joint upper tails give the product law, hence zero centered pairing. Each parent step uses only finite joins and meets from its two blocks. Induction, preservation of individual rank laws under reduction, and the Gram identity give
\[
 |Z_*|^2=\sum_i|z_i|^2,\qquad |X|^2=\sum_i|X_i|^2,\qquad
 d_2(Z_*,V_*)\le\sum_i h_i+K'\nu .
\]
The last estimate adds the reduction errors along the fixed tree (centering removes additive constants). Use superadditivity of the pairing first on $X$, then on $V_*$, and the mixed zero pairings. Since $|X_i|\le|X|$,
\begin{align*}
 \brh{Z_*}{X}&\ge\sum_i\brh{z_i}{X_i}-(2\textstyle\sum h_i+K'\nu)|X|,\\
 d_2(Z_*,X)^2&\le\sum_i b_i^2+2(2\textstyle\sum h_i+K'\nu)|X|.
\end{align*}
Here $\sum h_i\le14M^2\Lambda/t^6$, $K'\nu\le M^2\Lambda/t^6$, $|X|\le\sqrt{7.2}M^{3/2}\Lambda$. The mixed term thus costs at most $\sqrt{174}M^{7/4}\Lambda/t^3$ in distance. The Euclidean triangle inequality bounds the first square root by $3M^{3/2}\Lambda/t^2+\sqrt{8(M+2)}(7+2^{-8000}\Lambda)$. Restore the mean at cost at most $4(M+2)$ and pass to any compatible frame at cost $\sum L_i\Lambda/t^6$ as in Lemma~\ref{H3:short}. The result is at most
$(8M^{3/2}/t^2+2^{-2980})\Lambda<E_l$ by $M^3\le2^{4L-32}$.

For the additional bound use $\sum h_i\le5l^2\Lambda/t^6$, $K'\nu\le l^2\Lambda/t^6$, $|X|\le3l^{3/2}\Lambda$. The mixed term costs at most $\sqrt{66}l^{7/4}\Lambda/t^3$; now
$\sqrt8+\sqrt{66}(4M)^{1/4}/t+4\sqrt{4M}/t^4<4$ and
$7\sqrt{2l}+l+\sqrt{2l}\,2^{-8000}\Lambda<2^{-2980}\Lambda$.
\end{proof}

\subsection{Two families of integral evaluations}\label{sub:H3.5}
Fix a representative $y$ in any of the three ranges, with $\zh_\alpha-\zh_\beta\ge t^2$ and the two-column conditions of Lemma~\ref{H3:pos} before multiplication by $k$. For an integer $u$ let $U(u)$ add $u$ times column $\beta$ to column $\alpha$. For $v=0,\ldots,k-1$ take nodes $-v-1$ for the positive evaluation family and $v+1$ for the negative one. By \path{X/SubmoduleCondition2.keySubgroupEquiv_2} with product law (initial mismatch zero) and node bound $H=k$, choose each family once, with node mismatch
$\pi'\le2k\exp(-t^2)\le2\pi$.
Use its \path{subringInProof_68} evaluated at $(u,1)$, $u\ge0$, or $(-s',1)$, $s'\ge0$, respectively, writing $f(v')$ for the value at $(v',1)$. Each pair is primitive and avoids its family's nodes.

Put $P=k\rho_0$, $T=kD(y)+2000P^2\ln(2kP)$. By \path{X/SubmoduleSubringCondition.submoduleConditionSupportMonomial}, $f(v')$ is a finitely generated integral step of support at most $P$, first moment $k$ times that of $y$, and degree at most $T+P^2\operatorname{ht}(v',1)$. The three support exponents and multiplicities give
\[
 P\le\rho,\qquad \ln(2kP)\le37\ln t<t^{w_0},\qquad T<J^{1.99},\qquad T+3P^2J\le D_0,
\]
where $w_0=.064,.064,.058$ in the respective scale rows. Indeed $2kD_1<J^{1.99}$, $4000t^{2p_0+w_0}<J^{1.99}$ and $6t^{2p_0}<t^{2+d}$.
For $u\le e^J$ or $s'\le e^{3J}$, $\operatorname{ht}(v',1)+\ln(k+1)\le2J^{1.5}$.
Use the first conclusion of \path{X/LocCondition.locCondition} with this last height bound, not $T$. Its renaming-uniform hypothesis follows from Lemmas~\ref{H3:short} and~\ref{H3:long}. We have depth $2>0$, $\alpha\ne\beta$, $k\ge2$, $k,w\le J$, $2k+8\le\lceil J^{10}\rceil$, $2H<\lceil J^{10}\rceil$. With $\delta=kE+\sqrt{4P\eta_0}$,
\[
 \delta/k+\sqrt{2\mu'/k}\le E+1+\Lambda\sqrt{2/k}\le2E,
 \qquad \mu+4PTJ^2+4(k+1)J^{1.5}<2\mu .
\]
The former uses $2^{1-\log_2 k}<(.9E/\Lambda)^2$. Thus at each evaluation separately, outside at most $2\mu$ exceptions, $f(v')/k$ approximates the same weighted reading on every frame compatible with $U(v')Z$ at tolerance $98\pi$, with error at most $2E$. To apply \eqref{H3:transfer} we compare integral steps before dividing by $k$.

\begin{lemma}\label{H3:positive}
For the positive family, outside fewer than $\mu$ primes $q$, whenever $m\ge1$ is integral and
$m\ln q\le\min(J,\zh_\alpha-\zh_\beta-t^2)$, a renaming $g$ realizes $U(q^m)Z$ up to mismatch $\pi/R^{20}$ and satisfies
\[
 d(g I_q(my),I_q(my))\le9mE ,
\]
where $I_q$ is the place map on centered filtrations.
\end{lemma}
\begin{proof}
By \path{X/SubmodulePrimesCondition.kposAdm} the negative nodes give nonnegative $\tau_0(q)$ with every finite sum of $\tau_0(q)\ln q$ at most $T$. Remove $\tau_0(q)>1$, fewer than $2T<\mu$ primes. With $u=q^m$, $v_q(u)=m$, the centered radius of $f(0)$ is at most $P$ and $4m(\rho_0+1)/k\le4m^2(\rho_0+1)$, so the same declaration gives
\[
 d(I_q(m f(0)/k),I_q(m f(u)/k))
 \le m(2+\sqrt{12\rho_0+8})\le m\Lambda/R^{60}\le mE .
\]
Here $80R^{120}\rho_0<t^{2h_f}$ by the support exponents. The excluded places do not depend on $m$.

To realize the shear, fix all integer coordinates except the $\alpha$-coordinate and cyclically translate its interval $[-\lfloor e^{\zh_\alpha}\rfloor,\lfloor e^{\zh_\alpha}\rfloor]$ by $u Z_\beta$. At most $|uZ_\beta|$ integers wrap around. Pair the equal-mass fibers after a common finite subdivision to obtain the measure-preserving renaming (the construction of \path{hZAddBound}). Mismatch is at most $2|u|e^{\zh_\beta-\zh_\alpha}\le2e^{-t^2}<\pi/R^{20}$.
At a temporary retained $p$ couple each box to the uniform law modulo $p^2$ by matching the smaller mass in every residue class; the counts differ by at most one. Independent auxiliary coordinates give joint mismatch at most $2|\Sigma|p^2e^{-t^2}<\pi$. Shearing the whole vector is invertible modulo $p^2$, hence preserves uniformity. Thus use the same compatible frame for $gy$ and $f(u)/k$, and the original for $y$ and $f(0)/k$, omitting the finitely many sets of exceptions for these evaluations and integral pairs. By \eqref{H3:transfer} on $kgy,f(u)$ and $ky,f(0)$, both normalized distances are at most $3E+\nu/k\le4E$. Use nonexpansion and equivariance of $I_q$ and the triangle inequality.
\end{proof}

For the negative family one may replace the starting pair by $gZ,gy$ for a fixed renaming. The product law is unchanged; if the desired integer names differ by another $\pi$, the later tolerance $90\pi$ still gives $90\pi+\pi\le98\pi$. The product law is not asserted for a linear shear of the integer boxes.
For $s'>0$ and a positive integer $u\mid s'$, any $G\in\N_0$, $L_0\ge1$ integral and $a_0\in\Z$, \path{LocalDegreesAtPrimes/PrimeWeightedDegrees/StepCondition.stepCondition_23} gives one integer $a_0<c\le a_0+L_0$ such that
\begin{equation}\label{H3:negative}
 L_0\operatorname{logFactorization}_2(u,G; f(0)_c,f(-s')_{c-Gk})
 \le kD(y)-D(f(0))+186P^2\ln(2kP).
\end{equation}
Here the subscript denotes a step. Indeed $s=-s'\ne0$, $u\mid s$, both evaluations are admissible, $k\ge2$, the node inputs are renamings of $y$ of equal degree and their support bounds sum to $P$. The last term is below $.001P_0$ since $186000M<t^{2h_f+d-2p_0-w_0}$. Both steps use the same $c$.

\subsection{Chains, difference tables and the common prime}\label{sub:H3.6}
For each $\beta=(i,o)$ take an outer false root $j=0$, internal names $j=1,\ldots,n_i$ of sizes $\zh_j$ and a separate true name. The terminal false name is $j=n_i$, not the outer root. Let $\mathcal I$ contain all internal generating and name coordinates, disjoint from the outer roots and true blocks. Use the following two weight vectors:
\[
 W_0(j)=(j,0),\qquad W_1(0)=(0,0),\qquad W_1(j)=(1,j-1)\quad(j\ge1).
\]
Take $y_0$ for the full internal table $W_o(j)$, $\Theta_\omega$ for the table with $W_o(n_i)$ only on true names selected by $\omega_i=\tau_i$ ($\omega_i\in\{0,\tau_i\}$), and $Y_0=y_0\bx\Theta_\tau$. For $x$ use the short representative with just $\tau_i$ at level $o$ of each true name. These are fixed choices. The long tables satisfy Lemma~\ref{H3:long} since $8(M+2)^3\le9M^3$. The product law gives $\brh{x^\circ}{y_0^\circ}=0$, and renamings outside $\mathcal I$ fix $y_0$ and $I_q(my_0)$. For $x$, $w<3.04$ and $1.2\sum\tau_i^2$ bounds its model variance divided by $\Lambda^2$, whence
\[
 |x^\circ|<1.24\Lambda,\qquad D(x)/P_0\le9.6Mt^{-36}+3.04A_0/P_0+Mt^{-3}.
\]
Compare $\Theta_\tau$ and the arithmetic dilation $Mx$ at one auxiliary prime, using support $\le R^{13}\rho$ and degree $\le R^{13}D_0$. On each first or second slot their model differences are $(n_i-M\tau_i,0)$ or $(1,n_i-1-M\tau_i)$, of absolute sum at most two. In the common flat cone the Gram bound on squared distance is $.8\Lambda^2\cdot8\cdot4$. Hence
\[
 d_2(\Theta_\tau^\circ,Mx^\circ)\le13\Lambda+E_l+.069ME_s+\nu<14\Lambda .
\]
For $Y_0$ the two errors and one reduction comparison cost at most $2E_l+\nu$.

Concatenate the edges $j-1\to j$, in increasing order within a slot, and bisect recursively into lengths differing by at most one. The length is
\[
 T_*=2\sum_i n_i\le[3+(1+1/\ell)/A]M+16<3.04M .
\]
If a segment meets a slot in edges $[l,r]$, keep only columns $l-1,\ldots,r$, with weights $(j-l+1,0)$ for $o=0$ and, for $o=1$, $W_1(j)$ if $l=1$ or $(1,j-l+1)$ if $l\ge2$. Write $Y_I$ for its point, with the whole word represented by $y_0$. On a child's columns let $l'$ be that child's first edge in the slot. The parent minus child weights are constant there:
$(l'-l,0)$ in the first slot, and respectively $0,(0,l'-2),(0,l'-l)$ if $l=l'=1$, $l=1<l'$ or $l\ge2$ in the second. Elsewhere keep the parent's weights. This nonnegative difference table has equal columns along every child shear. Construct its point $B_{IC}$ independently, without subtracting filtrations. For length $l_*$ there are at most $2l_*$ active columns of mass at most $l_*+1$, giving the segment bounds of Lemma~\ref{H3:long} for the parent and difference. A single edge has weights $0\to(1,0)$ or $(1,0)\to(1,1)$; with target $\alpha$, source $\beta$, these satisfy Lemma~\ref{H3:pos}. Use Lemma~\ref{H3:short} for each leaf, which also achieves $e_1$.

The prime choice is conditional only on an auxiliary list constructed in Section~\ref{sec:H4} before choosing the prime. Fix the row, the integer multipliers $k_\pm$ with $Mk_\pm<2^{L-8}\Lambda$, all required short points, the positive families for the leaves and the preceding long points. The auxiliary thresholds use the original denominator $I$; the two trees have $16$ and $25$ leaves with fewer than $2^{121}$ choices each, thus fewer than $2^{3026}$ alternatives in the two lists together ($2^{121\cdot16}+2^{121\cdot25}$ is an upper bound; no Cartesian product is required). Each auxiliary origin $H'$ must be generated with $-\deg(H')+4\le100D_0$. Then $N\ith_{H'}$, $N=1$ or $Mk_\pm\le\rho$, has support at most $\rho$ and degree at most $100\rho D_0$ by integrating the steps.

For \eqref{H3:transfer} discard exceptions simultaneously for
\[
 (2^{j_*}Y_C,B_{IC}),\quad (R^{24}y_0,\Theta_\omega),\quad
 (R^{28}y_0,\Theta_\omega),\quad(R^{28}Y_0,Mk_\pm\ith_{H'}).
\]
Include any individual $R^{20}$ comparisons separately, not compounded. The support and degree tests follow from
\[
 2^{j_*}<R^{50},\quad R^{60}\rho\le m_d,\quad R^{60}\rho D_0\le J^3,\quad
 4000m_d^2\le D_0,\quad 2^{j_*}D_1<J^2 .
\]
There are fewer than $2T_*$ parent-child pairs, at most $16$ types of $\Theta$ and fewer than $2^{3027}$ auxiliary choices including signs, costing at most $5J^5$ each. Also omit the exceptional places of Lemma~\ref{H3:positive} for the $T_*$ leaves and all prime divisors of the specified nonzero integer $M_0$ with $\ln|M_0|\le RJ$ (at most $2RJ$). Total loss, including the initial bad set, is at most $2^{-69}I+2^{3402}\mu<I$. Choose $q=q_0$ in the remainder, not yet the final reduction prime. Set
\[
 m=\left\lfloor\frac{J/M-t^2}{\ln q}\right\rfloor,\qquad
 \lambda_q=m\ln q,\qquad\delta_q=J/M-\lambda_q .
\]
Then $m>0$, $t^2\le\delta_q\le t^2+11t\le J/R^{60}$, and $\tau_iJ\le n_i\lambda_q\le2J$ since $n_i-M\tau_i\ge1$ and $(M+1)M<R^{60}$.

\subsection{Displacement along the chain}\label{sub:H3.7}
Let $\Lambda_0=I_q(my_0)$. For each leaf take the renaming of Lemma~\ref{H3:positive} with this $m$; consecutive sizes differ by $J/M$. Write $gZ=Z\circ g^{-1}$. If $g_C Z,g_D Z$ realize $U_C Z,U_D Z$ with given errors, then $g_Cg_D Z$ realizes $U_DU_C Z$ with at most their sum, by invariance of measure. Multiply the renamings from left to right in edge order. Every subword, in particular the whole word $g_*$, has error at most $T_*\pi/R^{20}<\pi/4$.
For a child $C$ of $I$, $U_C$ is invertible modulo $p^2$. Thus for a $10\pi$-compatible frame $E$, $U_C E$ is jointly uniform and $11\pi$-compatible with $g_C Z$. For the difference table $b$ of $B=B_{IC}$ we have $\zeta(U_C E,b)=\zeta(E,b)$: apply \path{C/OnePointZMod.mvPolynomialDvdAeval} on each edge with unit one and the reduced shear coefficient, using identical weights on the source and target. This does not require the sheared integer frame to have the product law.

After fixing the renamings, compare at an auxiliary prime. For parent length $l$,
\begin{equation}\label{H3:compare}
 d_2(g_C B,B)\le2e_l+1,\qquad
 d_2(Y_I,Y_C\bx B)\le3e_l+2,\qquad |B^\circ|\le4l^{3/2}\Lambda .
\end{equation}
Indeed the first comparison uses the invariant reading just obtained. For the second, weights add exactly on the common uniform frame. Apply \eqref{H3:transfer} to the sum and again to the distance, costing $2\nu$. Supports and degrees here are at most $3\rho,3D_0$, respectively, including the addition cost $4000m_d^2\le D_0$; only a fixed number of sets of at most $\mu$ exceptions are needed. The last estimate follows from the segment variance bound and the centered distance. In particular $B$ is not assumed fixed by $g_C$.

\begin{lemma}\label{H3:disp}
The whole word satisfies $d(g_*\Lambda_0,\Lambda_0)<.021m\Lambda$, and $d_2(g_*x,x)\le.138E_s+1$.
\end{lemma}
\begin{proof}
For any arithmetic point $x'$ put $r_B=|B^\circ|$ and
$c=c(x',B)=b_q(B,I_q(x'))-\brh{(x')^\circ}{B^\circ}\ge0$, with $b_q$ the place Busemann reading. By \path{F/GaussianModels/StepRankIntegrals/GeometryPlace}, $I_q$ contracts centered distance and $b_q(B,\cdot)$ is $r_B$-Lipschitz.
Let $P_h=I_q(x'\bx hB)$ and let $C_h$ be the point at fraction $1/h$ from $P_0$ to $P_h$ for $h\ge1$ (here $P_0$ denotes the initial point only). For $r_B>0$, nonexpansion of addition and the lower bound on the place pairing give
\[
 d(P_0,P_1)\le r_B,\quad d(P_1,P_h)\le(h-1)r_B,\quad
 r_B d(P_0,P_h)\ge h r_B^2-c .
\]
For the last inequality pair with $B$ at $P_h$ and use superadditivity. If $hr_B^2\ge c$, the CAT(0) inequality gives
\begin{align*}
 d(P_1,C_h)^2
 &\le (1-h^{-1})r_B^2+h^{-1}(h-1)^2r_B^2
      -h^{-1}(1-h^{-1})(hr_B-c/r_B)^2\\
 &=(1-h^{-1})(2c-c^2/(h r_B^2))\le2c.
\end{align*}
Convexity of the distance between geodesics gives
\[
 d(C_h,gC_h)\le(1-h^{-1})d(P_0,gP_0)+h^{-1}d(P_h,gP_h),\qquad
 d(P_h,gP_h)\le d_2(x',gx')+h d_2(B,gB).
\]
Let $h\to\infty$ and use the triangle inequality at $P_1$ to obtain an increase in displacement at most $d_2(B,gB)+2\sqrt{2c}$. For $r_B=0$, $P_0=P_1$ and no increase occurs.

Now take $x'=mY_C$ and replace $B$ by $mB$. Apply \path{G/IndependenceAndRenaming/SubmoduleHN.submoduleHN_4} to the unscaled finitely generated integral inputs $Y_C,B$ of support at most $\rho$, with $N=2^{j_*}>0$. The choice of $q$ controls the scalar column image of $(NY_C,B)$, not $(Y_C,NB)$, so
\[
 c(mY_C,mB)\le m\eta_0+m^2r_B^2/(2\cdot2^{j_*}) .
\]
Hence the increase is at most $m[d_2(B,gB)+2(\sqrt2/J+r_B2^{-j_*/2})]$. Here $h$ in the limit is independent of $N$. Passing to $mY_I$ costs another $m(6e_l+4)$ for the round trip by \eqref{H3:compare}. Dividing by $m$, the total increment per child is at most
\[
 8e_l+5+2\sqrt2/J+8l^{3/2}\Lambda\,2^{-j_*/2}.
\]
Only after both child displacements have been evaluated at the same parent point do we add them, using isometry of the action. Each split has fractions in $[1/3,2/3]$; their $3/2$ powers sum to at most $(1+2\sqrt2)/(3\sqrt3)<3/4$ by convexity. Thus the sum of $l^{3/2}$ over all parents is at most $4T_*^{3/2}$. Starting with the leaf estimates, at the root we get
\[
 \frac{d(g_*\Lambda_0,\Lambda_0)}{m\Lambda}\le
 9T_* E_s/\Lambda+(256\cdot2^{-2L}+64\cdot2^{-j_*/2})T_*^{3/2}+T_*2^{-2600}<.021 ,
\]
since $T_*<3.04M$ and $M^3\le2^{4L-32}$. Indeed the term with coefficient $256$ is at most $256(3.04)^{3/2}2^{-16}<.02072$. Using $j_*/2\ge2.3L-1$ and $E_s/\Lambda=31\cdot2^{-2L}$, the other terms sum to at most
\[
 9(3.04)31\cdot2^{-2L/3}+128(3.04)^{3/2}2^{-.3L-16}
 +3.04\cdot2^{4L/3-2600}<.0001 .
\]
This is an analytic strengthening of the movement test $<.023$ used per row. On the true names the ideal word does nothing. Comparing $x$ and $g_*x$ on coupled frames as in \eqref{H3:compare} gives $2e(3.04)+\nu\le.138E_s+1$.
\end{proof}

For $p\ne q$ couple all columns, including the internal ones, separately with disjoint auxiliary coordinates as in Lemma~\ref{H3:positive}. This gives a jointly uniform $E^0$ with mismatch at most $\pi$. Put $E^*=U_*E^0$; invertibility gives joint uniformity and the mismatch with $g_*Z$ is at most $\pi+\pi/4$. The terminal false entry is
\[
 q^{mn_i}E^0_{\beta,0}+\sum_{a=1}^{n_i}q^{m(n_i-a)}E^0_{\beta,a}.
\]
Condition on all internal coordinates and their auxiliary coordinates. The outer roots remain independent and their displayed coefficients are units modulo $p^2$; true entries are untouched by the conditioning. Hence the sixteen terminal names still have the fixed uniform product law conditionally, not the internal chains themselves. Each $p$ has its own coupling; the inverse move on the whole frame in Section~\ref{sec:H4} can spend a further $\pi$.

\subsection{Terminal movements and the lower bound at the origin}\label{sub:H3.8}
For integer coordinates $z_i$ with $|z_i|\le q^{mn_i}\exp(J/M^2)$ shear each terminal false entry by $z_i$ times the corresponding true entry. Since
\[
 |z_i|\exp(2t^2)\le\exp(\xi_z+n_iJ/M),
\]
the eight disjoint box permutations of Lemma~\ref{H3:positive} give a movement $g_z$ with mismatch at most $16e^{-t^2}<\pi$; take $g_0=1$. For $z_i=y_i q^{mn_i}$ with $y_i\in\mathbb Z$ and $|y_i|\le e^{J/M^2}$, also shear the outer root by $y_i$ times the true name, obtaining $b$. The same bound with $n_i=0$ gives mismatch below $\pi/4$ for the full frame, with internal names unchanged up to that error. Thus $d_2(by_0,y_0)\le2E_l+1\le3E_l$ by one compatible internal frame comparison. For $h_z=g_*^{-1}bg_*$ the matrix word on names is $U_*B_yU_*^{-1}$ where $B_y$ denotes the outer shear; it increments terminal false by $q^{mn_i}y_i$ times true. Inversion preserves the mismatch bound by invariance of measure, so the three errors sum to at most $3\pi/4$. We have
\[
 (\ln q)d(h_z\Lambda_0,\Lambda_0)\le(2\cdot.021\Lambda+3E_l)J/M .
\]
The two movements need agree only on the intended terminal operation. For a rational input $y/q^e$, $0\le e\le mn_i$,
$\ln\max(1,|y|)-e\ln q\le J/Q_{\rm sm}$ with $Q_{\rm sm}=2^{\mathcal N-20}\ge M^2$ ($\mathcal N$ the index threshold exponent of Section~\ref{sec:H1}), the integer $y q^{mn_i-e}$ meets the required size bound.

\begin{lemma}\label{H3:origin}
For the unshifted terminal table $a$ of Section~\ref{sub:H3.3}, suppose $y$ is a finitely generated integral representative of $Na$, $N\ge1$, within the support and degree hypotheses of \eqref{H3:transfer}, with error at most $2NE_s$ on a common compatible frame at an auxiliary prime good for $y,y_0$ and their pairing, in particular outside the exceptional set for the approximation of $y_0$ itself. Then
\begin{equation}\label{H3:reverse}
 (\ln q)b_q(y,\Lambda_0)\ge N\hh(a)-1.617NP_0 .
\end{equation}
For an entirely true table one can replace $1.617$ by $.017$.
\end{lemma}
\begin{proof}
Embed the terminal frame in the complete frame by zero extension of the weights. Use one coupling fixed before movement or level choice, and do not change it from column to column. With $W$ the internal table the model radii are at most $24N\Lambda$ and $3.5M^{3/2}\Lambda$. Thus \eqref{H3:transfer}, preservation of first moments and the Lipschitz bound for the pairing give
\[
 \brh{y^\circ}{y_0^\circ}\ge
 \brh{\zeta(E,Na)}{\zeta(E,W)}
 -2NE_s\cdot3.5M^{3/2}\Lambda-E_l(24N\Lambda+4NE_s)-1 .
\]
The first moments agree before and after reduction, hence so do the products subtracted to center each pairing. The place inequality gives $(\ln q)b_q(y,\Lambda_0)\ge\lambda_q\brh{y^\circ}{y_0^\circ}$, with propagated error, in units of $NP_0$, at most
$7M^{3/2}E_s/\Lambda+25\cdot2^{-12}+2^{-3300}<1/64$.
At the terminal false entries the Gram pairings per unit with $W$ are $\kappa n_i$ and $\kappa(2n_i-1)$, respectively. The deficits relative to the linear degree after multiplying by $\lambda_q$ are
\[
 \kappa(\xi_z+n_i\delta_q),\qquad
 \kappa(2\xi_z+(2n_i-1)\delta_q+J/M).
\]
The true entries cost just $\kappa t^2,2\kappa t^2$. Since $n_i\le M+1$ and $\delta_q\le J/R^{60}$, summing over four pairs of slots gives at most
$.4\cdot4[1+3/M+9Mt^{-36}+3(M+1)/R^{47}]P_0<1.601P_0$ per unit of $N$. The true part alone costs at most $4.8Mt^{-36}P_0$. Adding the pairing error gives both assertions.
\end{proof}

\subsection{A shorter truncation and the terminal costs}\label{sub:H3.9}
For the genuine $W$ the two slots contribute, in units of $\kappa$ and with $n=n_i$,
\[
 \sum_{j=1}^n(j^2+1+2(j-1)+2(j-1)^2)=n^3+n^2/2+n/2.
\]
Even allowing $2n^2+(n-1)^2$ for true terminals, the total variance is at most $.451M^3\Lambda^2$: use $n\le M\tau_i+2$ with $\tau_i$ bounded respectively by $1/102,1/78,1/2,1$. Put
\[
 (D'/\Lambda,r',B_*)=
 \begin{cases}
 (.38\cdot2^{2L-10},1312,.096\cdot2^{2L-7}/M),&L=216,219,\\
 (2^{2L-10},2048,.251\cdot2^{2L-7}/M),&L=254 .
 \end{cases}
\]
Multiplying the odd integers from $1$ to $r'-1$ gives
$(r'-1)!!(.451M^3)^{r'/2}<2^{-44}(D'/\Lambda)^{r'-2}$.
For clarity this uniform estimate is separate from the per-profile variance test in the certificate. With $c=D'/(\Lambda 2^{2L-10})$, the quotient of the left side by $(D'/\Lambda)^{r'-2}$ is at most
\[
 2^{4L-20-6r'}c^{2-r'}(451/1000)^{r'/2}\prod_{i=1}^{r'/2}(2i-1)<2^{-90}
\]
by direct integer multiplication for the three indicated rows, replacing $M^3$ by $2^{4L-32}$. The distance of $y_0$ to its clipping is computed by its own rank law, hence also on a good reduction. In the joint law with the target, $u\mapsto(|u|-D')_+$ is $1$-Lipschitz. By the even moment just bounded we obtain
\[
 d_2(y_0,\clp_{D'} y_0)\le E_l+2^{-22}\Lambda<.00025\Lambda .
\]
The first moment after clipping has modulus at most $4(M+2)+.00025\Lambda$, so the centered support is at most $1.001D'$. Put $a'=1.004D'J/M$. We have
\[
 2a'\le B_*\Lambda J,\qquad B_*E_s/U<.063,\qquad
 d(g_*\Lambda_0,\Lambda_0)/(m\Lambda)+.0005+1.004(D'/\Lambda)2^{-j_*/2}<.03 .
\]
This truncation estimates a cost; the prime choice still uses $y_0$.

For clarity we give the following implication, using the two-tree upper bound proved in Section~\ref{sec:H4} only when it is available. Put $\labh(y)=D(y)-(\ln q)b_q(y,\Lambda_0)$. Suppose a point $y'$ after removing levels satisfies
\begin{equation}\label{H3:upper}
 -\labh(y')/J\le.03U |(y')^\circ|+B_*\Lambda e+\Lambda/R^{40}.
\end{equation}
Here $e$ is its own error, not an inference from \eqref{H3:reverse}. If $|(y')^\circ|\le3.1\Lambda$ and $e\le2E_s$, then $-\labh(y')/P_0\le.03\cdot3.1+.126+.001=.220$, since $1/(UR^{40})<.001$. The radius bound for the original terminal representative follows from $\sqrt{9.6}\Lambda+2E_s<3.1\Lambda$ and persists under nonexpanding scalar clipping. By Lemma~\ref{H3:short} and \eqref{H3:reverse} the net charge $(\labh(y)-\labh(y'))/P_0$ is bounded by $.069+1.617+.220+.001<.93\cdot2.1$. Likewise when \eqref{H3:upper} holds for the uncut $g^{-1}f(0)$ of the negative family with radius and error multiplied by $k$, apply \eqref{H3:reverse} at $N=k$ after undoing the renaming. This yields $D(f(0))\ge k(\hh-1.837P_0)$; together with \eqref{H3:negative} the same allowance $2.1$ suffices.

Three narrower charges use the following exact assignments. The first has a single true unit at either level, the second one false and one true unit both at level zero, the third one false unit at level one and one true unit at either level. The names are distinct. Let $i,j$ now count the false units at levels zero and one.
\begin{center}
\begin{tabular}{rrrrrr}\toprule
$w$&$i$&$j$&radius factor $a''$&error factor $\epsilon$&threshold $k_0$\\\midrule
1&0&0&.90&.033&.055\\
2&1&0&.90&.065&.070\\
2&0&1&1.27&.065&.53\\\bottomrule
\end{tabular}
\end{center}
The model squared radii are at most $2\kappa,2\kappa,4\kappa$ respectively, and adding $e(w)\le\epsilon E_s$ to the radii leaves them below $a''\Lambda$. In particular the second line would not cover a true unit at level one. Set $d_0'=i+2j$. Bounding in turn the linear degree, its surplus, the deficit in Lemma~\ref{H3:origin} and the right side of \eqref{H3:upper} gives
\begin{align*}
 H_0&=.4[d_0'(1+1/M+1/M^2+2t^{-36})+2wt^{-36}],\\
 F_0&=.023H_0+wA_0/P_0+Mt^{-3},\\
 F_1&=.4[d_0'(1/M+2Mt^{-36}+(M+1)/R^{47})+j+2wMt^{-36}]+1/64,\\
 F_2&=.03a''+.063\epsilon+.001 .
\end{align*}
Substitution gives $F_0+F_1+F_2<.93k_0$ in each line, provided the post-removal error and radius obey the indicated bounds. These are charges for the common place only. The selection of levels and of a single final comparison prime is made in Section~\ref{sec:H4}.
\endgroup
\section{Arithmetic degrees and seven simultaneous relative ranks}\label{sec:H4}
\begingroup
\DeclareUrlCommand\path{\def\UrlFont{\small\ttfamily}\def\Urlmuskip{0mu plus .2mu}\def\UrlBreaks{\do\/\do\.\do\_\do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M\do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z}}
\newcommand{\bx}{\mathbin{\boxplus}}
\newcommand{\rel}{\operatorname{rel}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\ind}{\mathbf1}
\newcommand{\dg}{\mathcal D}
\newcommand{\llc}{\mathcal L}
\newcommand{\topc}{\mathsf{top}}
\newcommand{\cosc}{\mathsf{cost}}
\newcommand{\pts}{\mathsf{pts}}
\newcommand{\rate}{\mathsf{rate}}
\newcommand{\fls}{\mathsf f}
\newcommand{\tru}{\mathsf t}

\subsection{Common data and order of choice}\label{sub:H4.1}
Take a putative solution with Fibonacci index $n_f\ge 2^{\mathcal N}$, one sign and one entire parameter row as in Section~\ref{sec:H1}. The pairs $(L,\mathcal N)$ are $(216,8530),(219,8638),(254,9983)$; paired constants below refer to the first two scales together and the last separately. Use the same arithmetic model, projections, reductions, and prime set $\mathcal P$ of cardinality $I\ge J^9/2$ throughout Sections~\ref{sec:H1}--\ref{sec:H3}. Write
\[
 R=\lfloor2^{(4L-32)/39}\rfloor,\quad M=R^{13},\quad
 \mu=J^6,\quad D_0=t^2J^2,\quad r_*=R^{-60},\quad
 \pi=J^{-1/2},\quad \nu=2^{-5000},\quad W=2^{162}.
\]
Here $J=t^d>.94\cdot2^{\mathcal N}$, $t\ge2^L$, $M^2\le2^{\mathcal N-20}$. Use $\rho_0,\rho,m_d$ of Section~\ref{sub:H3.1}, and put
\[
 U=\Lambda/M,\quad P_0=U\Lambda J,\quad E_s=31\cdot2^{-2L}\Lambda,\quad
 E_l=2^{-12}\Lambda,\quad \sigma=\sqrt{\kappa'},\quad N=N_*\sigma,\quad L_0=(1-e)N .
\]
Here $N_*,e$ are the row data of Section~\ref{sec:H5a}, $N$ is now a level and $\sigma$ denotes a standard deviation, not the scale exponent of Section~\ref{sec:H1}. We have $\Lambda\ge\max(2^{3100},t^{15})$, $\Lambda^2/3\le\kappa\le.4\Lambda^2$ and $.57\Lambda\le\sigma\le.64\Lambda$. At each retained prime use one smooth and one exact window on the same kernel. The common exceptional set of Sections~\ref{sec:H2a}--\ref{sec:H2b} costs $2^{-69}I$, not $\mu$.

For lattice elements use rank $r$, $\rel(X,Y)=r(X)-r(X\wedge Y)$ and $d_r(X,Y)=\rel(X,Y)+\rel(Y,X)$. On filtrations $r(v)=\|v^\circ\|$ denotes centered radius. Write $\dg$ for arithmetic degree in the nonnegative cost convention and
\[
 \Phi_n(v)=-\llc_n(v)=(\log q)b(v,n)-\dg(v),\qquad
 \deg_n T=\Phi_n(\ind_T).
\]
Here $n$ is a place realization, not $n_f$. Reduction preserves rank laws and first moments. Paths for \texttt{AAC11} are relative to \path{P}; abbreviate
\path{Framework} by $F$, its \path{PrimePowerFiltrations} by $U_f^{\rm fil}$,
\path{ResidueGeometry} by $R_g$,
\path{GaussianGeometryEstimates/LevelPackages} by $G_0$,
\path{GaussianGeometryEstimates/ExplicitResidueBounds} by $X_0$,
\path{LocalDegreesAtPrimes/LipschitzStepBounds} by $L_1$ and
\path{LocalDegreesAtPrimes/PrimeWeightedDegrees} by $P_s$.
Write $\mathcal S,\mathcal T$ for $G_0$/\path{SumCongrMatrixBound.sumCongrMatrixBound} and $L_1$/\path{AtomExpExpNonpos.atomExpExpNonpos}, using the component types in $L_1$/\path{StepConditionEvalIdentityLipschitz} and \path{SqrtConditionCondition}. We use their local operations, not an estimate with its scale parameters unchanged.

Use slots $\beta=(i,j)$, $i=S,T,V,Z$, $j=0,1$, with a false and true terminal name per slot, written $\fls,\tru$. Put
\[
 h=2A\ell,\quad \tau=(1/h,1/(2A),1/2,1),\quad
 n_i=\lceil M\tau_i\rceil+1,\quad \xi=J/M^2+2t^2,\quad z_i=\xi+n_iJ/M.
\]
In the base frame use the last false name and the true name itself, of sizes $z_i,t^2$. For weights $(s_\beta,u_\beta)\in[0,1]^2$ on the indicated digits use the integer-step generated point $y(s,u)$ of Section~\ref{sub:H3.3}. With $w_0=\sum(s_\beta+u_\beta)$ the ideal degree and model variance are respectively
\[
 \mathcal H=\kappa\sum_\beta(j+1)(z_i s_\beta+t^2u_\beta),
 \qquad \kappa\sum_\beta(j+1)(s_\beta^2+u_\beta^2).
\]
Simultaneously in the admissible frames the reduction error in $d_2$ is at most $E_s$, more precisely $.701w_0\Lambda/t^2+6R^{15}+2^{-8000}\Lambda$. We have $\dg(y)\le D_0$ and
\[
 \dg(y)\le(1+\Delta)\mathcal H+w_0A_0+Mt^{-3}P_0,\qquad
 M\Delta<.023,\qquad A_0/P_0\le.00013 .
\]
Indeed $\sum_i\tau_i\le1.5+1/51$ also for $1/312+1/78\le1/51$. Thus
$\mathcal H/(\Lambda^2J)\le1.2(1.5+1/51+8/M+4/M^2+12t^{-36})<1.83$,
$r(y)<3.1\Lambda$ and $\dg(y)-\mathcal H<.069P_0$ (in fact $<.058P_0$ for $w_0=15$). A weight at least $1/2$ gives standard deviation at least $\Lambda/\sqrt{12}$ and density at most $2/\Lambda$.

Use the long point $y_0$ with weights $(a,0)$ at chain position $a$ in a first slot, and zero at the outer root and $(1,a-1)$ at $a\ge1$ in a second slot. Put the terminal weights on the true names for $\Theta$, and $Y_0=y_0\bx\Theta$. Their common-frame errors are at most $2E_l+1$, that of $y_0$ alone at most $E_l$ (restore at most $1/2$ per column for first moments if centered). Fix
$x=y(0,\tau)$ with $\tau$ repeated at both digits, and the eight unit true points, once and for all. Before combining trees separate the blocks of the original names and the generating supports including rounding, as in Sections~\ref{sub:H3.3} and~\ref{sub:H3.6}. Thus a finite set $\mathcal I$ contains the whole generating support of $y_0$ and all internal name blocks, no outer root or true coordinate. By the singleton-index argument in Section~\ref{sec:H3}, intersection ranks multiply across independent blocks, giving $\langle x,y_0\rangle=0$ for centered pairing. The eight true names are distinct; $w_0<3.04$ and variance at most $1.2\Lambda^2\sum\tau_i^2$ give $e_x\le.069E_s$ for the error and $r(x)<1.24\Lambda$. Comparing $\Theta$ with $Mx$, each terminal weight difference has $1$-norm at most $2$, so the Gram bound gives $13\Lambda$ in the model. Adding $E_l+2ME_s+1$ gives $d_2(\Theta^\circ,Mx^\circ)\le14\Lambda$ by the arithmetic comparison of Section~\ref{sec:H3}.

First prescribe the trees, costs and auxiliary candidates below using only row data of Sections~\ref{sec:H5a}--\ref{sec:H5b}. Only then choose the prime $q=q_0$ of Section~\ref{sub:H3.6}. Put
\[
 m_q=\lfloor(J/M-t^2)/\log q\rfloor,\quad
 J/M-J/R^{60}\le\lambda=m_q\log q\le J/M-t^2,\quad n=I_q(m_q y_0)
\]
with centered realization $I_q$. The positive word $g_*$ of Section~\ref{sub:H3.7} realizes the triangular change within $\pi/4$ and $(\log q)d(g_*n,n)\le.023UJ$. The individual movements $g_y$ of Section~\ref{sub:H3.8} realize the prescribed terminal shears within $\pi$, with $g_0=1$; the negative families use Section~\ref{sub:H3.5}. After fixing movements choose levels and the corresponding auxiliary candidates; the common comparison prime $p$ is chosen last.

\subsection{First distance and amplification}\label{sub:H4.2}
For two filtrations $d_2^2$ is the second difference moment in the joint rank law and $d_1=\int d_r(v_l,w_l)\,dl$ the absolute first difference moment. Thus $d_1\le d_2$, but for indicators $d_1=d_r=d_2^2$. For finite steps take the levelwise join $u$ in a common refinement. For comparable points $d_1$ equals the first moment difference. Since $v\bx z,w\bx z$ lie below $u\bx z$, their distance in $d_1$ is at most $2\mu_1(u)-\mu_1(v)-\mu_1(w)=d_1(v,w)$ by first moment addition and modularity. Approximation in $d_2$ and continuity give this separately in either argument on the completion, without associativity.

The normal variance for $y_0$, divided by $\Lambda^2$, is at most
\[
 .4\sum_i[n_i^3+n_i^2/2+n_i/2+2n_i^2+(n_i-1)^2]<.451M^3
\]
by $n_i\le M\tau_i+2$ and $\sum\tau_i^3\le1.125+(1/51)^3$. Clip at $\pm D'$ by $C$, where $D'=c2^{2L-10}\Lambda$, $(c,l)=(.38,1312)$ or $(1,2048)$. The squared tail in units of $\Lambda^2$ is bounded by
$(l-1)!!(.451M^3)^{l/2}/(D'/\Lambda)^{l-2}<2^{-44}$ by the normal even moment (successive integration by parts) and the rational product in Section~\ref{sec:H3}; this majorizes the per-profile variance calculation. In the joint law $|Y-CY|\le |Y-CX|\le |Y-X|+|X-CX|$. Rank preservation gives $d_2(y_0,Cy_0)/\Lambda\le2^{-12}+2^{-22}+16(M+2)/\Lambda<.00025$. The centered clip is supported in $\pm1.004D'$.

Temporarily put $n'=I_q(m_q Cy_0)$. The supremum defining realization by level scales $-s$ puts it between the translates of the origin by $\pm1.004m_qD'$. Both places have total logarithmic index zero by $F$/\path{GaussianModels/StepRankIntegrals/GeometryPlace.integralIdentityIdentity}. Take pure images preserving order and rank. For nested pure terms $F$/\path{ArakelovDegreeBounds/FiltrationHeights/BoundedDegree.subLeMul_2} bounds the absolute difference of local degrees by $1.004m_qD'$ times rank difference. Compare each term to the image of their join in the original lattice to replace this difference by $d_r$; no preservation of join by realization is needed. Integrate by \path{GeometryPlace.grpOverIdentity_2} in the same step-rank directory. Since constants have $b=0$, $\dg(v)\ge0$, and the place change is Lipschitz, for each finitely step-generated $v$ and any constant $c_0$,
\[
 \Phi_n(v)\le a d_1(v,c_0)+a_0 r(v),\qquad a=1.004D'J/M,\quad a_0=.00025UJ.
\]
Write $B_*=(.096\text{ or }.251)2^{2L-7}/M$; then $2a\le B_*\Lambda J$ and $B_*E_s/U<.063$.

\paragraph{Conditional names.}
For each available $p\ne q$ couple all integer names, including internal ones, columnwise on fresh disjoint coordinates to jointly uniform names $E^0$ modulo $p^2$. Keep the smaller mass in each residue and couple the two remainders. Counts per residue in an integer interval differ by at most one and finite rational subdivisions are realized on fresh blocks; the total mismatch is at most twice the number of columns times $p^2\exp(-t^2)<\pi$. The invertible ordered shear $E^*=U_*E^0$ is still jointly uniform and differs from $g_*Z$ by at most $\pi+\pi/4$, $Z$ denoting the original frame. Thus the base comparison frame $E=g_*^{-1}E^*$ is admissible and a further inverse movement by $g_y$ costs at most another $\pi$ with the corresponding shear. Choose all auxiliary blocks disjoint, also across primes. Enlarge $\mathcal I$ by the auxiliary coordinates at every internal position $j=1,\ldots,n_i$ for all primes, including the last false position. Exclude both original and auxiliary blocks of outer roots $j=0$ and true names. Given this enlarged block, the terminal false names of $E^*$ are
\[
 q^{m_q n_i}E^0_{\beta,0}+\sum_{a=1}^{n_i}q^{m_q(n_i-a)}E^0_{\beta,a}\pmod{p^2}.
\]
Only the sum over $a$ is fixed; the outer coefficient is a unit. The eight outer roots and eight true names are independent uniform, so the conditional law of these sixteen terminals is constant. This is not claimed for all internal names or for the inverse transport $E$. Read the base input in $E$ and move its witness forward by $g_*$; equivariance gives the witness in $E^*$. The conditional assertion is needed only for the latter frame. The internal zero weights drop out; restriction to the nonzero columns is by \path{SubmoduleZModSmulOnePointData.sub}. Deterministic paired shears, taking levels, lattice operations and box sums preserve invariance under the terminal stabilizer. Inverting the triangular shear subtracts the target coefficients.

\begin{lemma}\label{H4:amplification}
Suppose an integer-step generated $y$ has support bound $R^{10}\rho$ and degree bound $R^{10}\rho D_0$. Fix a finite subset of retained primes other than $q$. At each of these primes suppose its reduction has first distance at most $e_0$ from a witness fixed by the stabilizer of names with the constant conditional law above. For $j=2\lfloor2.3L\rfloor$, if at least one prime survives the losses below (at most $2j\cdot5J^5$ primes),
\begin{equation}\label{H4:amp}
 \Phi_n(y)\le(2^{-j/2}a+a_0)r(y)+2a(e_0+\nu)+J/R^{60}.
\end{equation}
For $v$ such that $y=g_*v$ satisfies the same generation, support, degree, witness and survival hypotheses,
\begin{equation}\label{H4:amp2}
 \Phi_n(v)/J\le.03U r(v)+B_*\Lambda e_0+\Lambda R^{-40}.
\end{equation}
\end{lemma}
\begin{proof}
Start $A=B=y$. At each layer use only primes surviving the preceding layers and unite all finite dependence coordinates over these primes. Keep the enlarged conditioning block fixed and take all new copies outside it. Swap the finite union of dependence coordinates outside the enlarged $\mathcal I$ into fresh coordinates by $s$ in the first tree. In the other tree swap all, including the generating support of $B$ and all name supports, by $h'$. Use just one arithmetic swap per tree across primes, replacing $A,B$ by $A\bx sA,B\bx h'B$. The first ordered pair of name tuples is conditionally independent with constant conditional product law, hence has the same unconditional product law as the second pair of name tuples. This asserts no product law for the arithmetic filtrations in the first tree. At each prime match equal-value fibers on a common finite subdivision by a local permutation $\gamma'$ ($F$/\path{GaussianModelRealization/PartitionPaths/Renaming.residualByPowEqDecayLog}). If $\gamma$ carried the preceding first names to the second, $\gamma^{-1}\gamma'$ and $\gamma^{-1}(h')^{-1}\gamma's$ fix the preceding first names. Thus $\gamma'$ sends both first witnesses to the corresponding second ones. Use the same bracketing for the new witnesses, fixed by the new pair stabilizer.

For supports $\le m_d$ and degrees $\le J^3$, $X_0$/\path{ScalarColumnImageDistCondition} and \path{hyPrimes} lose at most $4(J^3+2000m_d^2)J^2\le5J^5$ primes per pair for box reduction with error $\nu$, since $8m_d/J^2<2^{-10000}$. There are two pairs per layer, without doubling earlier losses. Support doubles and $\dg_{i+1}\le2\dg_i+4000m_d^2$. Indeed $\rho\le t^{20.20}$ or $t^{20.05}$, $m_d=\lfloor t^{26.34}\rfloor$ or $\lfloor t^{26.20}\rfloor$;
$2^{j+1}<R^{50}$, $R^{60}\rho<m_d/2$, $R^{60}\rho D_0<J^3/2$ and $2^j4000m_d^2<J^3/2$. Thus the bounds persist. Each error is at most $e_i=2^ie_0+(2^i-1)\nu$. First moments double, while $r(A_i)\le2^ir(y)$ and $r(B_i)=2^{i/2}r(y)$ by applying the singleton-index product law of Section~\ref{sec:H3} at every second-tree split. At a surviving prime with $c_0$ the common first moment, conjugacy and the marginal law give
$d_1(A_j,c_0)\le2e_j+d_1(B_j,c_0)\le2e_j+2^{j/2}r(y)$.
Since $s$ fixes the generating support of $y_0$, $\Phi_n(sA)=\Phi_n(A)$. The trace loss by $\mathcal S$.\path{succBoxMem} (\path{PrimesIntegralIdentityCondition_9}) is at most $2000m_d\ln(2m_d)\le J/R^{60}$ since $\ln(2m_d)<t$ and $d-\log_t m_d-1-240/39>5$. Sum $\Phi_n(A_{i+1})\ge2\Phi_n(A_i)-J/R^{60}$ after division by $2^{i+1}$, then use the clip bound. This proves \eqref{H4:amp}. For $y=g_*v$ use the inverse-frame witnesses just constructed and return at cost $.023UJr(v)$, giving \eqref{H4:amp2}.
\end{proof}

\subsection{Trees and auxiliary choices before the place}\label{sub:H4.3}
Use the nominal thresholds of Section~\ref{sec:H5a} in units of $\sigma$. Put
\[
 \epsilon=\min(.018eN_*,4.92\cdot10^{-8}),\quad u_b=.55\epsilon,\quad
 V=u_b\Lambda,\quad r_0'=2^{-51},\quad z=.4/(Mu_b).
\]
For each nominal threshold multiplied by $\sigma$ form a starting value $b$: subtract $\epsilon\sigma$ at lower $m$ ends, add it at upper $m$ ends and add $2^{-47}\Lambda$ elsewhere. Use $\lceil V\rceil$ consecutive integers from $\lceil b\rceil$, all $<b+V+1$. Since $u_b>2^{-38}$ and $2^{-47}+u_b+\Lambda^{-1}+r_0'<.57\epsilon$, even after shifting by $\pm r_0'\Lambda$ the non-$m$ displacement is in $[0,\epsilon\sigma]$. Outward displacements at the two $m$ ends are respectively in
\[
 [\epsilon\sigma-V-1-r_0'\Lambda,\epsilon\sigma+r_0'\Lambda],\quad
 [\epsilon\sigma-r_0'\Lambda,\epsilon\sigma+V+1+r_0'\Lambda],
\]
both contained in $[0,2\epsilon\sigma]$.

For a point $z'$ and two slot-weight vectors $s',t'$, denote the level $c$ of the moved representative $g_{z'}y(s',t')$ by $Y(z',s',t',c)$, and use the same notation for its counterpart in a specified model. The arithmetic shear uses the denominator-cleared point defined below. In the exact frame after unit absorption the false column receives $z_i'$ times the true column, in both slots for $i$, and at zero the level reads $s'\cdot u+t'\cdot v\ge c$ for false and true readings $u,v$. 

Write $e_I$ for a slot indicator, $\mathbf1$ for all slots. For $v$ levels use $(0,e_\beta)$, for $m$ levels $(e_\beta,e_\beta)$ on seven slots omitting $(S,1)$ and $(\mathbf1,\mathbf1)$ for the total. Let $M_v,M_m$ be the meets of the eight respective lower ends at the low choices below, $M_a=M_v\wedge M_m$, and $O$ the meet of $M_a$ with the join of the eight upper ends and the $(0,W')$ level where $W'_{i0}=\tau_i/2$, $W'_{i1}=(1+\tau_i)/2$. Set $\mathcal A(Y)=(M_a\wedge Y)\vee O$. These words have $8,8,16,25,42$ leaves. Let $M_s$ take the sixteen lower ends at their high choices. For point leaves indexed by $I$ take $(\mathbf1,\mathbf1-e_I)$. Let $S^0$ meet $M_s$ with the all-slot, two six-slot and three single first-slot leaves at the target, and $S=S^0\vee O$ ($22,47$ leaves). The six-slot sets use both positions of $S,V,Z$ and $S,T,Z$ respectively. The singles $v,t,z_0$ correspond to the first slots of $V,T,Z$; we write $i=v,t,z$ for the three directions.

Let $C$ be the join of five $\mathcal A$ terms at the origin: $C_{\deg}$ uses the very same $x=y(0,\tau)$, $C_{\rm lo}$ uses $(\mathbf1,\mathbf1-\tau)$ and the others $(0,e_I)$ for the $S$ pair, $T$ pair and $(V,1)$. Let $T_i=\mathcal A(Y_i)$ and $O_i=\mathcal A(Y'_i)$ use the single first-slot leaves at target and origin; $Y_i$ is exactly the leaf used in $S^0$. Thus $S\le T_i$ arithmetically, not necessarily after opposite shifts. Keep the indicated parentheses:
\[
 \begin{aligned}
 P_j&=O\vee\left[M_m\wedge\bigvee_{y\in\mathrm{grid}_j}(M_v\wedge Y_y)\right]\vee C_{\deg}\vee C_{\rm lo}\quad (j=v,w),\\
 D_v&=P_v,\quad D_t=D_z=P_v\wedge P_w,\qquad
 K=C\vee\bigvee_i(D_i\wedge O_i),\qquad T_+=S\vee K,\quad T_-=S\wedge K.
 \end{aligned}
\]
In particular $O\le K,S\le M_a$. With grid cardinalities $n_v,n_w$ and $\pts=3n_v+2n_w$ each $P_j$ has $9n_j+117$ leaves, so $m=|S|+|K|=47+210+9\pts+5\cdot117+3\cdot42=9\pts+968$, counting multiplicity.

Use the row bounds $(\mathrm{pos},\mathrm{neg})=(\pi_+^0,\pi_-^0)$ of Sections~\ref{sec:H5a}--\ref{sec:H5b}, not measured ranks. Add $500(2^{-144}+z)$ to each to get $\pi_+,\pi_-$. With $\rate=.003$ or $.0105$, independently on each side put
\[
 \chi=2^{-220}\min\left\{\left\lceil\sqrt{\frac{2\rate\,2^{440}}{M\pi_\pm}}\right\rceil,
 \left\lfloor\frac{.999\cdot2^{L+212}}{M}\right\rfloor\right\},\qquad k=\lceil\chi\Lambda\rceil .
\]
Use rows with $0<\chi$, $\chi+2^{-3100}<\min(1.001\chi,2^{-62},2^{L-8}/M)$, so $Mk<t\Lambda\le\rho$.

\paragraph{A reduction bound independent of the place.}
Use the row checks $\lceil\log_2\pts\rceil+13\le H\le170$ and $50m<19W$. In particular $\pts\le2^{157}$ and $4m+148<2W$ by $m=9\pts+968$; this is a cardinality estimate, not a bound on grid coordinates.

For integer steps $\dg(y)=\sum_l-\deg_{\rm geom}(y_l)$ by constancy on $(l-1,l]$ with top and bottom of degree zero. All terms are nonnegative, so each leaf of the stated words, also after renaming, has $-\deg_{\rm geom}+4\le3D_0$. For generated $T_1,T_2$, $\mathcal T$ (\path{SubPrimesLogCondition}) bounds either join or meet degree below by $\deg_{\rm geom}(T_1)+\deg_{\rm geom}(T_2)-4$, and the sum of $\ln p$ times the local join defect above by the negative of this lower bound (summability by $L_1$/\path{RelGrpOver.summableGtLog_3}). Both operations preserve generation. In $-\deg_{\rm geom}+4\le cD_0$ use $c=3$ at leaves and $c=c_1+c_2+1$ internally, so $c\le4m'-1$ for $m'$ leaves. The defect sum is at most $(c_1+c_2)D_0$. By \path{PrimesSubCondition_23} the same local defect bounds either rank-distance error upon reduction, by order, rank and modularity. Discarding defects $>r_*$ costs at most $2(c_1+c_2)D_0R^{60}<\mu$ per node since $\ln p>1/2$ and $16WR^{60}t^2<J^4$; all trees considered have at most $W$ leaves. For integer $0\le N'\le\rho$, $N'\ind_T$ is generated, supported up to $N'$, of degree $-N'\deg_{\rm geom}(T)\le4m'\rho D_0$. Adding $x$ by one box sum costs an additional $4000m_d^2\le D_0$ besides $\dg(x)$, and renaming costs nothing in geometric degree. This gives the entry bounds of Lemma~\ref{H4:amplification} since $8W<R^9$.

\paragraph{Auxiliary lattice terms.}
All leaves of $O$ use the low choice at their own starts, including the upper $m$ ends and $W'$; the high choices for $M_s$ are distinct. Before choosing $q$, prepare copies $H'=M',O'$ of $M_a,O$ using, for each low level, an integer in each interval $[b+ju_*,b+(j+1)u_*)$, $u_*=2^{-144}\Lambda$, $0\le j\le\lceil2V/u_*\rceil$. At each available prime take a fixed admissible $10\pi$ frame $E_0$ (the coupling $E^0$ does not need $q$). Missing witnesses count as zero in averages and their primes are discarded separately. For reduction and smooth witness of distance at most $4E_s$, the sum of level distances over an interval is at most
\[
 1+4E_s\sqrt{2.004u_*/\Lambda}+16000E_s^2/u_* .
\]
Indeed in the joint law $(X,Y)$ at most $1+|X-Y|$ integers are crossed. When $|X-Y|\le u_*/1000$ and a crossing occurs, $Y$ lies in the enlarged interval; apply the density bound $2/\Lambda$ and Cauchy--Schwarz. For larger differences use the second moment. Average over the original $I$ and divide by $.999u_*$ to select one level per interval. All choices precede the temporary prime selection.

For each word at least $I/101$ primes have total distance at most $1.01$ times the bound on its mean. At one such prime require all three pairings of $B_H=\ind_{H'}$ with $y_0,\Theta,Y_0$: the fourth part of $X_0$.\path{hyPrimes} bounds the reduced pairing by the arithmetic one plus $\nu^2/2$, and $F$/\path{SubmoduleSystems/LatticeSystemsAndDegrees/SubHI.matrixBound_4} gives the reverse inequality without loss. Allow $\Lambda$ error per pairing after scaling. Each unmoved leaf costs at most $\mu$ by the final truncation of Section~\ref{sub:H3.3}, as does each internal node, each long representative and each pair. Here $25+24+3+3<100$ and $I(1/101-2^{-69})>100\mu$. Since $1.01\cdot25(4\cdot1.416+.001)/.999<150$, the distance of the reduced term from the smooth word is bounded by
\[
 r_H=150\cdot2^{72}E_s/\Lambda+24r_*<2^{-144}.
\]
Different words can use different primes, but each uses one prime for all three pairings.

\begin{lemma}\label{H4:flat}
For these auxiliary terms, with $D_c=2^{2L-9}\Lambda$,
\[
 0\le\langle Y_0,B_H\rangle-\langle y_0,B_H\rangle-\langle\Theta,B_H\rangle
 \le C_H\Lambda,\qquad C_H=2^{56}+3(D_c/\Lambda)r_H,\quad C_H+14.084<2^{77}.
\]
The ranks of the smooth origin words are the probabilities for independent centered normal terminal coordinates of variances $(1+j)\kappa$.
\end{lemma}
\begin{proof}
The lower bound is superadditivity. In the smooth model use one flag per independent name. For nonterminals retain the full integer weights; at terminals keep the specified digit, dropping the extra first digit $1$ in long second-slot columns. The resulting norm errors are at most $8\Lambda,8\Lambda,16\Lambda$ respectively. Each individual flag is polar for the invariant cone and fixed by its name stabilizer by \path{PrimePowerFiltrationSystemLow.coneInProof_12} and \path{LowLam.matrixEqZero_5} with singleton index, as in Section~\ref{sec:H3}. For one flag $X$, terms $H,K'$ made of the other flags and the box sum of their indicators are invariant under the stabilizer of the other names. All three have zero pairing with $X$ in the common dense model by $U_f^{\rm fil}$/\path{EquivariantRules/MatrixCondition.matrixEqZero_3}. By $F$/\path{PointHyperplaneModels/EmbeddingsAndLimits/MatrixIdentity.matrixIdentity_373} additivity persists for the indicator of any level $U'$ of $X$. The two levels of the indicator sum are join and meet, giving
\[
 r(U'\wedge(H\vee K'))+r(U'\wedge H\wedge K')=r(U'\wedge H)+r(U'\wedge K').
\]
Modularity and strict rank give distributivity here.

For clarity, on adjoining a finite chain $0=U_0\le\cdots\le U_a=1$ to an already distributive lattice, map descending tuples $H_i$ to $\bigvee_i(U_i\wedge H_i)$. This preserves joins by the preceding identity. Its rank is $\sum_i[r(U_i\wedge H_i)-r(U_{i-1}\wedge H_i)]$, since the previous join lies below $U_{i-1}$ and contains $U_{i-1}\wedge H_i$. This sum is modular on tuples; hence meets are preserved by rank equality and inclusion. The image contains the old lattice and the chain. Induction gives distributivity for finitely many levels. Represent a term $X'$ by the nonzero join-irreducibles $c\le X'$ of masses $r(c)-r(\bigvee_{d<c}d)$. Distributivity makes them join-prime; removing maximal elements successively and using modularity gives total mass $r(X')$. Finite-step box sums are thus ordinary sums, with additive pairing. Clip at $\pm n'$ and round down in units $1/n'$; convergence holds in $d_2$. For levels use
$d_r(U_l,V_l)\le d_2(U,V)^2/a^2+\Pr(|V-l|\le a)$, first letting $n'\to\infty$ then $a\downarrow0$ by atomlessness. Thus the table words converge without assuming distributivity of the whole kernel.

To replace the smooth word by its actual reduction, clip the three smooth readings at $\pm D_c$. Pairing changes by at most $D_c r_H$ each. Indeed the uncentered integrands against $H$ on positive and negative levels are $r(A_l\wedge H)$ and $-[r(H)-r(A_l\wedge H)]$. Upon subtracting those for $H'$ their upper differences are bounded respectively by $\rel(H,H')$ and $\rel(H',H)$ by comparison with the common meet, and similarly in reverse. Thus only one $D_c d_r$ is required. The three radii are at most $3.51M^{3/2}\Lambda$; for the normal tails use variance $\le.46M^3\Lambda^2$ since $.4\sum_i[2n_i^2+(n_i-1)^2]\le4M^2$ for $\Theta$ and use the triangle inequality for $Y_0$. The preceding even moment with $D_c$ gives each first tail at most $\Lambda$. Restoring each long representative costs at most $2E_l+1$, and first moment corrections cancel by addition. The non-clipping errors just listed sum to less than $2^{56}\Lambda$, proving the estimate.

For the law, take only the designated unit flag per terminal. Their discretized intersection ranks form consistent finite probability tables by the representation above. For nonnegative coefficients $t_i$ the box sum in the common flat cone has the same-frame weights $t_i$ and is centered normal of variance $\kappa\sum_i(1+j_i)t_i^2$ by the Gram calculation below and \path{GramEqDet.spanGeDigits}. The discretized sums converge in second moment distance and in every fixed moment: the coordinate magnitudes are bounded by the original ones plus one on each flag, and two extra moments control tails. The moment of order $b'$ is a homogeneous polynomial in $t_i$; interpolation on $1,\ldots,b'+1$ in each variable implies convergence of every coefficient, hence convergence for arbitrary real $t_i$ to the moments of the independent normal sum. The discretized means of $\exp(2\sum|t_iX_i|)$ are uniformly bounded by convexity and the marginal normal exponential moments. Thus the expected absolute series tail after order $b'$ is $O(2^{-b'})$ and characteristic functions converge. To recover rectangles, add independent normal noise of standard deviation $\eta$ in every coordinate. The density is the inverse Fourier integral of the characteristic function times $\exp(-\eta^2|t|^2/2)$ by the one-dimensional Gaussian integral (differentiate in frequency and integrate by parts). Integrable domination gives convergence on bounded rectangles; second moments control unbounded tails. Enlarge and shrink faces by $\sqrt\eta$ at cost at most the dimension times $\eta$ for noise crossing, then let $\eta\downarrow0$. The same proof applies to the vector of linear readings since each marginal variance is positive. Finite inclusion-exclusion and level convergence give the asserted ranks, with no independence assumption between different points.
\end{proof}

Each leaf has at most $2\cdot.55\cdot4.92\cdot10^{-8}2^{144}+2<2^{120}$ intervals. Thus there are fewer than $2^{1920}+2^{3000}<2^{3001}$ words, all at the origin. The reduction bound gives $-\deg_{\rm geom}(H')+4\le100D_0$ and supports $\le\rho$, degrees $\le100\rho D_0$ for the indicators multiplied by $1$ or $Mk$. Prescribe $(R^{24}y_0,\Theta_\omega),(R^{28}y_0,\Theta_\omega)$ for the at most sixteen terminal choices of Section~\ref{sub:H3.6}, and $(R^{28}Y_0,Mk B_H)$ for both signs (fewer than $2^{3002}$). Single-column $R^{20}$ tests can be included separately. Section~\ref{sub:H3.6} charges $5J^5\le\mu$ per pair; including the parent-child pairs, leaves, common exceptions and prime divisors of $M_0$ below costs at most $2^{-69}I+2^{3402}\mu$. Choose one $q$ now. Temporary prime sets need not intersect. Once the actual low level $l$ is chosen, take $j=\lceil(l-b)/u_*\rceil\le\lceil2V/u_*\rceil$; its selected integer satisfies $l\le l'<l+2u_*$. Lift every occurrence in the two origin copies this way. Raising a threshold shrinks its leaf even for an upper face entering a join, so monotonicity gives $M'\le M_a,\ O'\le O$.

\paragraph{The two graphs.}
Use $U_f=F_{n_f}/2,\ V_f=L_{n_f}/2,\ H_f=\ln\max(5U_f^2,V_f^2)$ and the reduced base $w$ of Section~\ref{sec:H1}. Then
\[
 2U_f=w^B(w^G+s),\quad V_f^2+u=5U_f^2,\quad u=(-1)^{n_f+1},\qquad
 M_0=10V_fw(w^G+s),\quad \ln M_0<2H_f\le RJ .
\]
Here $q\nmid M_0$. The three coprime factors $u_i$ in order $v,t,z$ are the odd part of $V_f$, $w$, $(w^G+s)^2$; their prime support, not necessarily all multiplicities, lies in $M_0$. Put
\[
 l_q=1+\left\lceil\frac{H_f+10}{h\ln q}\right\rceil,\qquad
 Z_1=(S,T,V',Z)=(q^{-l_q},wq^{-\ell l_q},V_fq^{-hl_q/2},20U_f^2q^{-hl_q}).
\]
Then $Z=4((V')^2+uS^h)=5T^{2B}(T^G+sS^{\ell G})^2$. The radial ratios $V'/S^{h/2},T/S^\ell$ are $V_f,w$; $Z/S^h-4u=4V_f^2$ and $Z/S^h=20U_f^2$ are units at $p\nmid M_0q$.

Since $\ln q\le11\ln J$, $h\ln q/H_f<2^{-40}$ by decreasing $\ln J/J$. Hence $H_f+10\le hl_q\ln q\le H_f+10+2^{-39}H_f$. Denominator exponents $e_i=h\tau_i l_q$ satisfy $e_i\ln q\le(\tau_i-2^{-157})J$ by $1/\tau_i\le2800$ and $10/H_f+2^{-39}+5600\cdot2^{-157}<2^{-24}$. The bounds of Section~\ref{sec:H1}, including $|2\ln V_f-H_f|\le1$ and $|2\ln U_f-H_f|\le3$, make all four coordinates at most one in absolute value. Also
\[
 d_i=\ln u_i/J,\qquad
 (\bar d_v,\bar d_t,\bar d_z)=\frac{(1/2,1/(2A),1-B/A)}{1+2^{-24}},\qquad
 |d_i-\bar d_i|\le40/H_f\le2^{-80}.
\]
As $n_i\le M+1$, $n_i\lambda\ge(M\tau_i+1)J/M-(M+1)J/R^{60}\ge\tau_iJ$. Multiplying each coordinate by $q^{m_q n_i}$ gives positive integers; the three specified ones $s_0$ are divisible by their $u_i$ and $\ln s_0\le(1+1/M)J<3J$.
The small points, in the same order, are
\[
 (r,0,Xr^{h/2},4r^h(X^2+u)),\qquad
 (r,Xr^\ell,0,5r^hX^{2B}(X^G+s)^2)
\]
with $r,X$ starting at $1$ up to the grid bounds of Section~\ref{sec:H5b}, at most $2^{92}$. Since $2B+2G=2A$, $\log\max(1,|y_i|)\le(92(h+2A)+20)\ln2<480000<.94\cdot2^{20}<J/2^{\mathcal N-20}\le J/M^2$. Zeros are allowed. After the same multiplication all points qualify for Section~\ref{sub:H3.8}. For a small point also take the outer-root renaming $b_y$ and $h_y=g_*^{-1}b_yg_*$. Names act in reverse order, so $U_*B_yU_*^{-1}$ has terminal increments $q^{m_qn_i}y_i$ and displacement cost $\le(.042+3\cdot2^{-12})UJ<40UJ$. This gives the same shear as $g_y$, not equality of the movements.

\subsection{Selecting levels uniformly in the movements}\label{sub:H4.4}
For fixed $u=\red_p y$ and smooth witness $v$ at the averaging frame $E_0$ (which may be the coupling $E^0$) put $r_0=2^{-18}E_s$ and
\[
 D_{pl}=d_r(u_l,v_l)+r(v_{l-r_0})-r(v_{l+r_0})+2(24\Lambda/(t^6r_0))^2 .
\]
Count exceptions as zero and discard separately. For any compatible frame of tolerance $90\pi$, shear and pull back to the original point, within $91\pi$. Its entropy comparison with $E_0$ costs $24\Lambda/t^6$ in second distance. The new smooth level $v'_l$ has outward defect against $v_{l-r_0}$ and inward defect against $v_{l+r_0}$ each at most $(24\Lambda/(t^6r_0))^2$ by the gap $r_0$. Using nesting and the original comparison to the unchanged $u_l$ gives $d_r(u_l,v'_l)\le D_{pl}$ for all these frames before selection. All changes here are integral; undo the unit factors only at the exact window below.

Sum across the window as for the auxiliary intervals, with distance $E_s$; the strip contributes at most $2r_0+1$ per sample. Omitting the final squared term the sum divided by $E_s$ is at most
\[
 2/E_s+\sqrt{2.004u_b}+1000E_s/V+2^{-17}<2^{-12}.
\]
Averaging over $I$ then the levels shows at least $15/16$ of levels have mean $D_{pl}$ at most
\[
 D_{\rm av}=E_s/(256V)+200(24\cdot2^{18-6L}\Lambda/E_s)^2.
\]
For any subset $T$ of these levels use
$f(u)=u-\sum_{l\in T}\min(1,\max(0,u-l+1))$.
The unit intervals have disjoint interiors; $f$ is nondecreasing, $1$-Lipschitz and integer preserving. Flatten from high to low, so the next upper endpoint retains its original level. Thus $y'=f(y)$ remains generated, support $\le\rho_0+\lceil V\rceil\le\rho$, degree and radius nonincreasing. Apply the same function to witnesses without additional error or exceptions. By $\mathcal S$.\path{stepIdentityDeg} ($L_1$/\path{StepIdentityDeg}, $a=l-1$, length one, only possible integer $c=l$), each $-\deg_n y_l$ is at most $\llc_n$ before flattening minus its value after. Thus
\[
 -\sum_{l\in T}\deg_n y_l\le\llc_n(y)-\llc_n(y')
 <(.069+1.617+.220+.001)P_0<.93\cdot2.1P_0.
\]
Use \eqref{H3:reverse} before deletion, and \eqref{H4:amp2} afterwards with radius $\le3.1\Lambda$ and error $\le E_s$. For the following exact weight patterns the improved constants of Section~\ref{sub:H3.9} give instead $.93k'P_0$:
\[
\begin{array}{lccc}
 &r(y)/\Lambda\ \text{bound}&e_0/E_s\ \text{bound}&k'\\
 \text{one true unit, either digit}&.90&.033&.055\\
 \text{one false and one true at the same first slot}&.90&.065&.070\\
 \text{second-slot false and either true unit}&1.27&.065&.53
\end{array}
\]
Indeed the variances are at most $2\kappa,2\kappa,4\kappa$, respectively; the second line does not allow a second-digit true unit. Add to the forward and reverse costs the bound $.03r(y)/\Lambda+.063e_0/E_s+.001$ with the displayed upper values. Elsewhere take $k'=2.1$. Taking $T$ to consist of eligible levels with $\deg_n y_l<-k'P_0/V$ gives $|T|<.93V$. Thus more than $.001\lceil V\rceil$ levels meet both requirements. Take the least and greatest as the low and high choices in this same window, separated by at least $.001V-1>8r_0'\Lambda$. Use the identical level for repeated occurrences with the same point, start and choice, and the same movement for both choices. In particular $M_s\le M_a$.

\subsection{Two degree estimates}\label{sub:H4.5}
Put $g=g_{Z_1}$ and $\Psi_a(X)=\deg_{an}(X)/(\sigma J)$ for $a=1,g$. For any fixed $m'$-leaf word, four times the mean bound on the sum of the $D_{pl}$ with multiplicities loses at most $I/4$. By nonexpansion of lattice operations and the reduction defect bound the whole rank distance is at most
$\delta(m')=m'(4D_{\rm av}+r_*)$.
The witness is fixed by the sixteen-name stabilizer; for $\Psi_g$ the input is pulled back by $g^{-1}$. Write $U_y$ for the cleared integral terminal shear of a leaf and $U_g$ for the target shear. Before transport back the leaf is read on $U_yU_g^{-1}(gE)$; applying $g^{-1}$ to these names gives $U_yU_g^{-1}E$, since deterministic matrix operations commute with renaming. It is the shear-corrected frame, not necessarily $gE$ itself, that is close to the original box, with an extra $\pi$ of tolerance. For an indicator $d_1=d_r$, radius $\le1$, so \eqref{H4:amp2} gives
\[
 \Psi_a\le m'z\topc,\qquad
 \cosc=B_*(4D_{\rm av}+r_*),\qquad
 \topc=\frac{.03/M+R^{-40}+\cosc}{.57z},\qquad 170\topc<.72 .
\]
This arithmetic upper bound only needs the auxiliary primes for one word.

For lower bounds, when place and leaf move together use equivariance. For an origin leaf at the moved place require $s_\beta\le u_\beta$. In each pair add a multiple of the lower column to the upper. The corresponding tails satisfy the same inequality and earlier operations leave this lower column unchanged. Thus $R_g$/\path{FiltrationSystems/PrimePowerFiltrationSystemLow.submoduleInProof_261} and \path{GramEqDet.lamInProof_3} (\path{mvPolynomialDvdAeval}) give invariance one pair at a time. This applies to $v,m,W'$; the origin leaf for $C_{\rm lo}$ is only used at the unmoved place. For a small point at the unmoved place compare $g_y,h_y$ and pay $(\log q)d(h_y n,n)\le40UJ$. In the latter two comparisons use two renamings of the same level at one prime and frame with the same model target. Four times the separate means leaves $I/2$ before fixed exceptions; each image is within $4D_{\rm av}$. The original ranks agree, and one-way relative rank is at most $8D_{\rm av}+r_*$ by the directed triangle inequality and reduction of the original meet. Thus actual $d_r\le2(8D_{\rm av}+r_*)$. Geometric degrees agree, so the clip argument for the difference costs at most $2\cosc\Lambda J+.0005UJ$. Consequently for an adapted leaf
\[
 -\Psi_a\le\big[k'/(Mu_b)+2\cosc+40.5/M\big]/.57\le\zeta z,
 \qquad \zeta=.26,.32,2.34,9.24
\]
in the three displayed cases and the general case, respectively.

\subsection{Transfers in one first slot}\label{sub:H4.6}
For $i=v,t,z$ use the row increments $g_i$ and
\[
 G_i=(1-e)N_*g_i-5\epsilon>0,\qquad .64G_i<1,\quad
 a_i=G_i\sigma,\qquad c_i=d_iG_i .
\]
Here $c_i$ denotes a transfer coefficient, not a graph budget of Section~\ref{sec:H5a}. Let $I_i(X,Y)$ be $L_1$'s \path{logFactorization_2} at $(u_i,a_i;X,Y)$ divided by $\sigma J$ and $I_0$ the normalized \path{logInProof_60}. For slot $\beta$ of direction $i$, both $Y_i,Y'_i$ use $(\mathbf1,\mathbf1-e_\beta)$. Their thresholds $l_1,l_2$ satisfy $l_1-l_2\ge a_i+5\epsilon\sigma-2V$ by the nominal gap $(1-e)N_*g_i\sigma$ and cancellation of the common inward shift. Let $s_0>0$ be the multiplied target coordinate; $u_i\mid s_0$ and $\ln s_0\le3J$.

Use the negative family at $\beta$ only, with $k_0=2^{4L-6}$, nodes $1,\dots,k_0$, and evaluations $f_0,f_-$ at $0,-s_0$. Starting at digit zero the tails at this pair are $(1,0)$ above and $(0,0)$ below. Thus lower $\le$ upper $\le$ lower $+1$ and next upper $\le$ current lower; elsewhere both tails agree. These depth-two conditions hold before multiplication by $k_0$. At the moved point $gy$, $gZ$ is within $\pi$ of the integral shear and applying the same integer map does not increase mismatch. Section~\ref{sub:H3.5} gives errors $\le2k_0E_s$, exceptions $\le2\mu$ each, support $\le P=k_0\rho_0\le\rho$, degree $\le2D_0$. The first reads the target; the second cancels only $\beta$, and equal-tail invariance cancels the other seven pairs to read the origin. No identity $f_0=k_0gy$ is required.

For $g^{-1}f_0$, \eqref{H3:reverse} at multiplier $k_0$ gives $(\log q)b\ge k_0(\mathcal H-1.617P_0)$. Indeed the first and second diagonals are $n_i\kappa,(2n_i-1)\kappa$; per position the deficit before multiplication is at most
$\kappa[3\xi+(3n_i-1)(J/M-\lambda)+J/M+3t^2]$, summing to $<1.601P_0$. Reading error is $\le(7M^{3/2}E_s/\Lambda+25\cdot2^{-12}+2^{-3100})P_0<P_0/64$ before multiplication. With radius $\le3.1k_0\Lambda$ and error $\le2k_0E_s$, \eqref{H4:amp2} gives $\Phi_n\le.220k_0P_0$. Thus
\[
 k_0\dg(y)-\dg(f_0)\le(.058+1.617+.220)k_0P_0 .
\]
Also $186P^2\log(2k_0P)<.001P_0$ since $\log(2k_0P)<t$, $P\le t^{20.20}$ and $P_0\ge t^{68-4/3}$.

Put $G'=\lceil a_i\rceil$, $d'=\lceil V\rceil$. Apply $P_s$/\path{StepCondition.stepCondition_23} ($\mathcal S$.\path{stepCondition_20}) with $k_0\ge2$, nonzero $-s_0$ divisible by $u_i$, both evaluations outside the positive nodes, signed left endpoint $k_0(l_1-d')$, length $k_0d'$ and level difference $k_0G'$. For some $k_0(l_1-d')<c\le k_0l_1$, with $D_1=(f_0)_c$, $D_2=(f_-)_{c-G'k_0}$,
\[
 k_0d'\operatorname{logFactorization}_2(u_i,G';D_1,D_2)
 \le k_0\dg(y)-\dg(f_0)+186P^2\log(2k_0P).
\]
The factor cost is thus $\le2.1P_0/d'$. We have $c/k_0\le l_1$, $c/k_0-G'\ge l_2$ by $5\epsilon\sigma>5V$, $V>2$. This uses the full family statement, not the depth-one specialization.

Put $h_s=2^{-\lfloor(4L-16)/3\rfloor}\Lambda$, $\theta=16h_s/\Lambda$. For $Y_i\to D_1$ and $D_2\to Y'_i$ use a temporary prime for each comparison with the same smooth reading within a comparison. Divide the family by $k_0$ to compare real levels. The first ideal term lies below the second by antitonicity. Splitting at discrepancy $h_s$ and a boundary strip costs at most $2(6E_s/h_s)^2+4h_s/\Lambda<\theta$ per leaf. Thus each directed rank is $\le3\theta+r_*$ including meet defect. The first part of $\mathcal S$.\path{logFactorization_2} reduces $G'$ to $a_i$; $\mathcal T$'s \path{SubLogFactorizationCondition_2} and \path{SubLogFactorizationCondition} charge $\log(u_i)a_i$ times relative rank and give directed triangle inequalities. Using the two arithmetic ranks yields
\begin{equation}\label{H4:arrow}
 I_i(Y_i,Y'_i)\le[2.1/(Mu_b)+3(6\theta+2r_*)]/.57<10z .
\end{equation}

\subsection{One comparison prime for both directions}\label{sub:H4.7}
The first list consists of $S,M_a,O,C$ and $S^0\wedge D$ for
$D=K,D_v,D_t,D_z,T_v,T_t,T_z$. Its leaf count with multiplicities is
\[
 C_{\rm tot}=47+16+25+210+7\cdot22+(m-47)+(m-47-8\cdot42)+126=2m+148 .
\]
The second list is $S,K$ with $m$ leaves. Both $T_\pm$ have this same multiset and their final operations require the same defect. With all movements, levels and trees fixed, the sums of $D_{pl}$ have means at most $C_{\rm tot}D_{\rm av}$ and $mD_{\rm av}$. Four times each bound loses at most $I/4$ each, including zero means. This controls totals, not each leaf separately. Discard $\le3\mu$ per leaf and $\le\mu$ per internal node; even counting both roots separately $C_{\rm tot}+2m=4m+148<2W$, so these losses are $<8W\mu$. Discard the at most $2RJ+1$ primes dividing $M_0q$.

Now construct both amplifications of Lemma~\ref{H4:amplification} for the inputs in the next subsection on the surviving sets before choosing $p$. All extra losses for $x$, box sums, renamings and both trees in both directions are at most $10000\mu$: $j\le1168$ with four pairs per layer costing $\le\mu$ each, plus the initial sums and short and long points. Since
\[
 I(1/2-2^{-69})-(8W+3+10000+2^{3402})\mu>0 ,
\]
choose one surviving $p$ with its base frame $E=g_*^{-1}E^*$, smooth kernel and exact window. The discarded sets may depend on the actual arithmetic words and movements; the selected $D_{pl}$ bounds hold uniformly over compatible frames. In particular the smooth witnesses $U_\pm$ satisfy $d_r(\red T_\pm,U_\pm)\le\delta(m)$ and are fixed by the frame stabilizer. The inverse frames needed for $g_*$ and the individual movements also satisfy the uniform level bounds; the positive word uses the conditional terminal names without a new selection.

For the seven comparisons use a deterministic bound instead. Each leaf has second distance $\le6E_s$ to the smooth model; the split at $h_s$ gives rank distance $<8h_s/\Lambda$ at the same level. In the same $S_p$ and embedding of Sections~\ref{sec:H2b} and~\ref{sub:H3.2}, let $X_f$ be the reading for the fixed integrally sheared uniform frame, nonnegative weights $W_{ij}$ and window $f$. For $f,g'$ equal to $\gamma,\gamma'$ or their nonnegative combinations, expand $R_g$/\path{FiltrationSystems/GramEqDet.gramEqDet} by columns. Use $U_f^{\rm fil}$/\path{GoodRuleTowers/LowLam.matrixEqZero_5} once on the frame. Denote its five outputs by $\mathcal L$, \path{flat} (flat cone structure), column membership, \path{hN} (polarity and stabilizer invariance) and \path{supportIdentity} (distinct-column orthogonality); these are local names. Both windows enter that cone columnwise by \path{PrimePowerFiltrationSystemLow.coneInProof_12}. Expansion on \path{flat} by $U_f^{\rm fil}$/\path{StableGLAndDigitModels/SpanIdentity.matrixIdentity_76}, disappearance of distinct columns by \path{supportIdentity} and the same-column formula $R_g$/\path{FiltrationSystems/PrimePowerFiltrationSystemLow.matrixEqMin_9} with the uniform marginal give
\[
 \langle X_f,X_{g'}\rangle
 =\sum_{i,j,k} W_{ij}(1+\min(j,k))W_{ik}\int fg'\,dm .
\]
Here $i$ ranges over names; \path{hN} gives polarity and stabilizer invariance, applied anew with the singleton uniform law for an individual column. Each normal law follows from \path{GramEqDet.spanGeDigits}. For $u,v>0$, $X_{u\gamma+v\gamma'}$ and $uX_\gamma\bx vX_{\gamma'}$ have equal squared norm, and pairing at least that norm squared by superadditivity, hence coincide. Only closure under nonnegative combinations of the weights satisfying \path{IsWindowRangeWeight} and the Gram and normal laws are used for combinations, not the height-restricted \path{lamInProof_3}. The sixth moment in the joint law is a polynomial in $u,v$ by the sum pushforward. Its identity with fifteen times the cubed variance on the positive quadrant permits substitution $(1,-1)$, without negative geometric weights. The difference of window coefficients has $2$-norm $\le16\Lambda t^{-b_0/2}$ by the squared window-difference and reading estimates of Section~\ref{sec:H2b}; the Gram weight is at most $2\cdot24^2$. Thus lowering thresholds by $r_0'\Lambda$ for upper comparison or raising them for lower comparison costs in each direction at most
\[
 15\left(2\cdot24^2\cdot16^2\cdot2^{102-\lfloor b_0 L\rfloor}\right)^3<h_s/\Lambda,\qquad
 256\cdot36\cdot2^{-\lfloor b_0 L\rfloor}<1/M
\]
where the latter is the shell requirement and $b_0$ the window exponent of Section~\ref{sec:H1}. Directed errors are subadditive under joins and meets: compare each argument first via its common meet and use modularity and the directed triangle inequality. For a word $A$ with $n'$ leaves, write $A^+,A^-$ for the exact words with \emph{all} thresholds raised, respectively lowered, by $r_0'\Lambda$; low and high choices stay nested. Adding $r_*$ per internal node yields
\[
 \max\{\rel(A^+,\red A),\rel(\red A,A^-)\}
 \le 16n'h_s/\Lambda+(n'-1)r_*<n'z-r_* .
\]
For each of the seven $D$, $O\le D$ in the arithmetic lattice, hence $\rel(S,D)=\rel(S^0,D)$ by modularity. Rank preservation, order and the good root of $S^0\wedge D$ in the first list give
\[
 0\le\rel(S^0,D)-\rel(\red S^0,\red D)
 =r(\red S^0\wedge\red D)-r(\red(S^0\wedge D))\le r_* .
\]
Apply the directed bounds separately to $S^0$ and $D$, each with at most $m$ leaves. At this one prime for all seven terms,
\begin{equation}\label{H4:seven}
 \rel((S^0)^+,D^-)-2mz\le\rel(S,D)\le\rel((S^0)^-,D^+)+2mz .
\end{equation}
Indeed the upper path is $\red S^0\to(S^0)^-\to D^+\to\red D$, with the single arithmetic root defect absorbed by the two saved $r_*$. The lower path $(S^0)^+\to\red S^0\to\red D\to D^-$ discards that nonnegative defect. In particular one need not interpret a mixed-direction meet as a uniform lower bound.

For the two auxiliary comparisons, inclusion gives
\begin{align*}
 d_r(T_+,M')&\le r(M_a)-r(C)+r(M_a)-r(M'),\\
 d_r(T_-,O')&\le r(S)-r(O)+r(O)-r(O').
\end{align*}
Neither expression now mixes the terms of $K$. The first uses the origin including $C_{\rm lo}$, the second the target reading for $S$ with the common $v,m,W'$ leaves invariant by paired shears. The displayed terms count $242,97$ leaves respectively. The formal-prime comparison to the same-level smooth word costs $z$ per leaf; shifting the auxiliary levels upward by at most $2u_*$ costs at most $4\cdot2^{-144}$ each by density. For the auxiliary word use $r_H<2^{-144}$ and Lemma~\ref{H4:flat} across primes. Thus by triangle comparison with the smooth probabilities at the allowed levels bounded by $\mathrm{pos},\mathrm{neg}$ in Section~\ref{sec:H5b}, these two distances are at most $\pi_+,\pi_-$, respectively. This implication only needs the row bounds, not the later exact rank estimates.

\subsection{Two twists with a common intermediate place}\label{sub:H4.8}
Use centered pairings and norms below. Set
\[
 n_1=I_q(m_qY_0),\quad n_2=I_q(m_q(Y_0\bx Mk B_H)),\quad
 \beta_n=(\log q/J)b(\cdot,n),\quad A'=\Theta/M,\quad a_x=\|x\|.
\]
Take $(T,H')=(T_+,M'),(T_-,O')$ with separate $(\chi,k)$ for the two signs. Put $C_T=\ind_T$, $V_T=x\bx kC_T$. Its first distance to the witness in $E$ (equivalently, after $g_*$, to its conjugate in $E^*$) is $\le e_x+k\delta(m)+\nu$ by first-distance nonexpansion. Put $X^*=-\llc_n(g_*V_T)$, $Y^*=\llc_n(g_*x)$ and $(h_x,\eta,a_v)=(3.04,.069,1.25)$ or $(3.8,.124,1.6)$. By \eqref{H4:amp}, $r(V_T)\le a_v\Lambda$ and the common comparison,
\begin{align*}
 \frac{X^*-JB_*\Lambda k\delta(m)}{P_0}
 &\le a_v(.00025+1.004(D'/\Lambda)2^{-j/2})
 +B_*M(\eta E_s+2\nu)/\Lambda+M/(R^{60}\Lambda^2),\\
 \frac{Y^*}{P_0}
 &\le h_x A_0/P_0+2^{-180}+3.51 M^{3/2}(2\eta E_s+1)/\Lambda .
\end{align*}
For the second line $g_*$ preserves true names within $\pi/4$, so the two short comparisons give $d_2(g_*x,x)\le2e_x+1$. Use the realization pairing lower bound with $\langle x,y_0\rangle=0$ and the short degree estimate (only true weights). More precisely, $\mathcal H\le9.6\Lambda^2t^2/2$ for these weights. Since $1+\Delta<2$ and $t^2/J\le t^{-36}$, the degree contribution beyond $h_x A_0/P_0$ is bounded by $9.6Mt^{-36}+Mt^{-3}<2^{-180}$; retain the smaller expression in the row calculation. Apply the four-term Lipschitz inequality of \path{GeometryPlace} to the difference before moving back:
\[
 |\llc_n(x)-\llc_n(V_T)-(X^*+Y^*)|
 \le d_2(x,V_T)(\log q)d(g_*n,n)\le.084 k UJ .
\]

For the generated pairs $(w',Z')=(y_0,\Theta),(Y_0,MkB_H)$ with supports bounded by $3\rho$, use $N'=R^{28}$ and the preselected $\operatorname{scalarColumnImage}_q(N'w',Z')\le1/J^2$. By $L_1$/\path{StepConditionEvalIdentityLipschitz}, components \path{matrixSupportMonomial} and \path{mvPolynomialEqLam} of $\mathcal S$,
\[
 D_q'=\operatorname{matrixSupportMonomial}_q(m_qZ',m_qw')\le m_q/J^2+m_q^2\|Z'\|^2/(2N').
\]
From realization at $m_qw'$ to that at $m_q(w'\bx Z')$ the $b$ increment on $v$ is at least $m_q\langle v,Z'\rangle-\|v\|\sqrt{2D_q'}$. The square root is bounded respectively by $m_q(2R^{-30}+2\Lambda/R)$ and $m_q(2R^{-30}+k/R)$, since $\|\Theta\|\le2M\Lambda$, $\|Mk B_H\|\le Mk$ and $\sqrt{N'}=RM$. As $1-R^{-47}\le M\lambda/J\le1$,
\begin{align*}
 \beta_{n_1}(x)-\beta_n(x)&\ge\langle x,A'\rangle-\eta_1a_x,&
 \eta_1&=(2R^{-30}+2\Lambda/R)/M+2\Lambda R^{-47},\\
 \beta_{n_2}(v)-\beta_{n_1}(v)&\ge k\langle v,B_H\rangle-\eta_2\|v\|\quad(v=x,C_T),&
 \eta_2&=(2R^{-30}+k/R)/M+kR^{-47}.
\end{align*}
For $D_p=(\log q/J)d(n_2,n)$ use realization nonexpansion and $\lambda/J\le1/M$ on the entire nonnegative squared distance. Expand, using $\langle Y_0\bx MkB_H,y_0\rangle\ge\langle Y_0,y_0\rangle+Mk\langle B_H,y_0\rangle$, $d_2(Y_0,y_0)=\|\Theta\|$ and Lemma~\ref{H4:flat}, to obtain
\[
 D_p^2\le\|A'\|^2+k^2\|B_H\|^2+2k\langle A',B_H\rangle+2k C_H U .
\]
The trace bound is $k\deg_{n_2}(T)\le\llc_{n_2}(x)-\llc_{n_2}(V_T)+J/R^{60}$. Use place Lipschitz for $V_T$ and the lower increments for $x,C_T$:
\begin{align*}
 k\deg_{n_1}(T)/J&\le(X^*+Y^*)/J+.084 k U+R^{-60}+D_p\|V_T\|-\langle x,A'\rangle\\
 &\quad-k\langle x,B_H\rangle-k^2\langle C_T,B_H\rangle+\eta_1a_x+\eta_2(a_x+k).
\end{align*}
Bound the product by half the sum of squares. The constant square contribution is $d_2^2((A')^\circ,x^\circ)/2\le98U^2$. The linear coefficient apart from the movement cost is at most $P(T)+(14+C_H)U$, where $P(T)=\langle x,C_T\rangle$, by the distance from $A'$ to $x$. The quadratic contribution is $k^2d_2^2(C_T^\circ,B_H^\circ)/2\le k^2d_r(T,H')/2$. Thus
\begin{equation}\label{H4:twupper}
 \deg_{n_1}(T)/J\le P(T)+\Lambda\left[\frac{\rate}{M\chi}+
 \frac{1.001\chi\pi_\pm}{2}+\frac{2^{77}}M+m\cosc\right].
\end{equation}
Indeed the sum of the right sides bounding $(X^*-JB_*\Lambda k\delta(m))/P_0$ and $Y^*/P_0$ (using the smaller degree remainder above) plus $M/(R^{60}\Lambda^2)+98/M+1.5\eta_1/U+1.6\eta_2/U$ are $<\rate$ by substitution of the three scales. The term $(14.084+C_H)/M$ is paid separately.

For every lattice element $R'$ the first increment applied to its indicator and $14U+\eta_1\le U_{10}=\Lambda/R^{10}$ give
$\deg_{n_1}(R')\ge\deg_n(R')+JP(R')-JU_{10}$.
Also $(\log q)d(gn_1,n_1)\le JU_{10}$. Indeed $\Theta$ has exactly the terminal weights of $y_0$; the eight shears leave the remaining names unchanged within $\pi$. Cancel by equal tails and use a common auxiliary prime for both long readings and part three of $X_0$.\path{hyPrimes} on the two arithmetic points (extra loss $\le3\mu$). This gives $d_2(gY_0,Y_0)\le4E_l+3$, to be multiplied by $\lambda\le J/M$. It does not assert that $g$ fixes $y_0$. Similarly $d_2(gx,x)\le2E_s+1$.

Take the eight unit $v$ points multiplied by $\lfloor R^{20}\tau_i\rfloor$, form a fixed bracketed box sum and divide by $N_0=R^{20}$ to obtain $x'$. Since $S\le M_a$ and the $v$ lower ends are nonnegative, common level inclusion under each sum yields $S\le x'_0$. Compare $N_0x$ and this integer sum in one frame. Each of nine errors is at most $N_0E_s+1$, and rounding the model weights costs at most $\sqrt{24\kappa}<4\Lambda$ by addition in the common cone. Intermediate supports are $\le8N_0\rho$ and degrees $\le(8N_0+7)D_0$, within $m_d,J^3$. The seven box reductions and final pair comparison by parts two and three of $X_0$.\path{hyPrimes} add at most $8\nu$, with total extra loss including the nine points at most $17\mu$. Hence
$d_2(x,x')\le9(E_s+1/N_0)+4\Lambda/N_0<U_{10}$.

For the actual degree leaf threshold $c$, $T_+\wedge x_c\le C_{\deg}\le K$ and $c/\sigma\le\gamma^*=(\alpha_0/h+3e)(1-e)N_*+.08eN_*+\epsilon$. In the uncentered integral, the $x$ pairing difference for $T_+$ minus $K$ is at most $c\rel(S,K)$: above $c$ it vanishes and the rank gap is $r(T_+)-r(K)=\rel(S,K)$. The $x'$ difference for $T_-$ minus $S$ is nonpositive since $S\le x'_0$. Replace $x'$ twice by $x$, then $x$ by $gx$ on $S$ and move isometrically. First-moment corrections cancel by modularity, so
\[
 P(T_+)+P(T_-)-P(K)-P(g^{-1}S)
 \le c\rel(S,K)+2d_2(x,x')+d_2(gx,x).
\]
The sum of the two root degrees at $n_1$ minus the two child degrees plus $4$ bounds $\sigma J I_0(S,K)$ above. Use \eqref{H4:twupper} with the two different $k$ and the lower bounds on $K,g^{-1}S$, paying the movement to recover $S$. The fixed loss $4+J(3U_{10}+2E_s+1+2U_{10})\le9JU_{10}$. Consequently
\begin{align}
 I_0(S,K)&\le\gamma^*\rel(S,K)-\Psi_g(S)-\Psi_1(K)+\mathsf{twist},\label{H4:twist}\\
 \mathsf{twist}
 &=\frac1{.57}\left[\sum_{\pm}\left(\frac{\rate}{M\chi_\pm}+
 \frac{1.001\chi_\pm\pi_\pm}2+\frac{2^{77}}M\right)+2m\cosc+9R^{-10}\right].\notag
\end{align}

\subsection{Combining the three factors}\label{sub:H4.9}
By part three of $\mathcal S$.\path{logFactorization_2}, since the positive factors are pairwise coprime and prime to $q$,
\[
 \sum_i c_i\rel(S,K)\le I_0(S,K)+\sum_i I_i(S,K).
\]
The first two parts of $\mathcal T$ give $0\le I_i\le c_i\rel$ and the directed triangle inequality. Part two of $\mathcal S$.\path{logFactorization_2} charges $I_0$ of the split pair when splitting a join in the first argument or a meet in the second. For a node $R'$ with children $X,Y$ let $R''$ switch just its root operation. By $\mathcal S$.\path{primesInProof_12} at one place,
\[
 \Psi(R')\ge\Psi(X)+\Psi(Y)+I_0(X,Y)-\Psi(R'')-4/(\sigma J).
\]
Balance like operations by halves. The depths of $M_v,M_m$ are three, of $M_a$ four, of $O,\mathcal A,S$ at most five, six, seven. A nine-leaf grid term has depth four, the grid join adds $\lceil\log_2 n_j\rceil$, then meet with $M_m$ and use two layers to join $O$ and the two extra terms. Balance the grid intersection, meets with $O_i$ and final join with $C$. This gives maximum depth at most $\lceil\log_2\pts\rceil+13\le H$ with $H=68$ on the first two scales and the preceding expression on the last, checked per row.

Each leaf has at most $H$ ancestors, $4/(\sigma J)<.01z$. Retain the three nonnegative $I_0$ at $D_i\wedge O_i$ and discard the rest. By Section~\ref{sub:H4.5}, the cost per grid point is $8\cdot.26+9.24=11.32$; the other leaves cost at most $10$ each in units of $z$. Since each complementary upper bound is charged to its leaves,
\[
 \Psi_g(S)+\Psi_1(K)\ge\sum_i I_0(D_i,O_i)
 -z[11.32\pts+10\cdot968+.01m+Hm\topc].
\]
Within one $\mathcal A$ term a same-label subword with $n'$ leaves has lower bound $-(10+.01+.72)n'z\ge-11n'z$. Reversing the node inequality and using upper bounds $n'\topc z$ on each complementary root gives $I_0\le(11+2\topc+.01)n'z<26n'z$ on such adapted child pairs.

In $I_i(T_i,O_i)$ split the first join, dropping $O\le O_i$. Replacing $O_i$ by the meet inside it can only increase the directed cost. Split that meet and use $M_a\wedge Y_i\le M_a,Y_i$. Thus by \eqref{H4:arrow}
\[
 I_i(T_i,O_i)\le I_i(Y_i,Y'_i)+I_0(M_a\wedge Y_i,O)+I_0(M_a,Y'_i)
 \le (10+52\cdot42)z .
\]
Since $D_i\wedge O_i\le K$, splitting the second meet and following $S\to T_i\to O_i$ gives
\[
 I_i(S,K)\le c_i[\rel(S,D_i)+\rel(S,T_i)]+I_i(T_i,O_i)+I_0(D_i,O_i).
\]
Insert \eqref{H4:twist} and cancel the three retained terms. The resulting arithmetic inequality is
\begin{align}
 \left(\sum_i c_i-\gamma^*\right)\rel(S,K)
 &\le\sum_i c_i[\rel(S,D_i)+\rel(S,T_i)]+z[\mathsf{base}+Hm\topc]+\mathsf{twist},\label{H4:delivery}\\
 \mathsf{base}&=11.32\pts+10\cdot968+.01m+3(10+52\cdot42).\notag
\end{align}
When the row gives $\sum c_i-\gamma^*>0$, insert the lower comparison of \eqref{H4:seven} on the left and the upper on the right. Since $c_i\le(\bar d_i+2^{-80})g_iN_*$, the added cost is at most $6mzN_*D_G$ for $D_G=\sum_i(\bar d_i+2^{-80})g_i$ at fixed $B$, bounded by the envelope maximum of Section~\ref{sec:H5b}. No lower estimate is used before this positivity check. The grid term $2/(K_{\rm grid}F^*)$ is separate.

\paragraph{A single exact frame.}
In the chosen $S_p$ use $\zeta'$ with the same embedding and $\gamma'(u)=u\ind_{\mathcal U}(u)$, where $\mathcal U$ is the open union of microcell interiors of Section~\ref{sub:H3.2}. Its main window lies in $(2,p/2)$, $\kappa'>0$, $p\ge J^{10}>\sigma^3$. The open set lies in \path{windowRange}; the weight vanishes off it, is nonnegative, measurable and bounded by $\Lambda_+$. Thus $R_g$/\path{FiltrationSystems/WittVectorLow.SubringLamCondition} holds. Use $R_g$/\path{PrimeErrorTerms/Exact.exact} at depth two and \path{BackLine.ValuationSubringMvPolynomial.evalEqZero_2} to obtain $\mathit{ex}:\operatorname{ValuationSubringMvPolynomial}\ \zeta'\ \kappa'$.

Restrict to the jointly uniform sixteen terminals. Only now, after all integral comparisons, multiply both true names for position $i$ by the same unit $\beta_i=q^{m_qn_i}$ once. Thus $E'_{\tru}=\beta_i E_{\tru}$, $E'_{\fls}=E_{\fls}$ and for original point coordinate $z_i'$ (any residue representative modulo $p^2$, identical for the two slots),
\[
 E_{\fls}+z_i'\beta_i E_{\tru}=E'_{\fls}+z_i'E'_{\tru}.
\]
For the true column use \path{LowLam.lean}'s \path{S.mulIdentity_30} for the exact window, since $\beta_i$ is a unit and $j+1\le2$. Hence every summand of \path{GramEqDet.gramEqDet} is unchanged in the same embedding, not just equal in law. The new frame is jointly uniform. With $j(i,o)=o<2$ and uniformity proof $\mathrm{unif}'$, choose once
$b'\in\mathit{ex}.\mathrm{blocks}(j,E',\mathrm{lt},\mathrm{unif}')$.
Then $d'=(\mathit{ex},\mathrm{lt},\mathrm{unif}',b')$ satisfies \path{ResidueGeometry/AdaptedBases/ZetaSingleInduction}'s \path{CardSubMembershipCondition}. All seven words, all mixed-slot readings and the construction \path{d.aMemIntermediateField} (definition in \path{AbcPolynomialMethod/GeneralPosition/AMemIntermediateField}, line 215) use this same $d'$ and the shear $E'_{\fls}+z_i'E'_{\tru}$, without another unit. In the exact window henceforth write $E,d$ for $E',d'$.

\paragraph{Passing to an interval.}
For the box and tail of Section~\ref{sec:H5a} write $B'\le O\le M'$ locally, with $B',M',A_i$ denoting its $B,M,U_i^*$ (not the earlier arithmetic auxiliary $M'$), and $\sigma_0(A)=(A\wedge M')\vee B'$. Its quotient rank is $r(A\wedge M')-r(A\wedge B')$ by modularity. Within $[B',M']$ finite lattice operations and relative ranks pass without loss; in general $\sigma_0$ does not preserve meets, as two distinct lines different from a third line $B'$ in a plane illustrate. For $A\le M'$ and $Y\ge B'$ one has $(A\vee B')\wedge Y=(A\wedge Y)\vee B'$.

For the nine terms $A_i$ where the common $m$-block splitting $Q$ is established, set $U_i=A_i\wedge M'\wedge C_Q$, $T=B'\wedge C_Q$, $B_{\rm out}=M'\wedge C_{Q^c}$. With this outside part common,
\[
 \bigwedge_i\sigma_0(A_i)=B_{\rm out}\vee\bigwedge_i(U_i\vee T).
\]
For two terms the inside excess over $(U_1\wedge U_2)\vee T$ has rank
\[
 r(T\wedge(U_1\vee U_2))-r(T\wedge U_1)-r(T\wedge U_2)+r(T\wedge U_1\wedge U_2)\le r(T)
\]
by modularity. Meeting with the next term does not increase the accumulated defect. The nine-term loss is at most $8r(T)$; each $v$ coordinate has second moment $(1+j)\sigma^2$ and the tail threshold is $\sigma^2$, so the union bound gives $r(T)\le12/\sigma^2$. Thus the extra loss is at most $96/\sigma^2$ where the common splitting holds. No distributivity for moved terms is assumed in \eqref{H4:seven} or \eqref{H4:delivery}.
\endgroup
\section{Simultaneous local rank tests and asymmetric shifts}\label{sec:H5a}
\begingroup
\DeclareUrlCommand\path{\def\UrlFont{\small\ttfamily}\def\Urlmuskip{0mu plus .2mu}\def\UrlBreaks{\do\/\do\.\do\_\do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M\do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z}}
\newcommand{\lrel}{\operatorname{rel}}
\newcommand{\lhat}{\widehat t}
\newcommand{\lone}{\mathbf 1}
\newcommand{\lbox}{\mathbin{\boxplus}}
\newcommand{\lbar}{\mathfrak O}
\newcommand{\lcal}{\mathcal A}
\newcommand{\lsig}{\sigma_0}
\newcommand{\lmu}{\mathcal N}
\newcommand{\lup}{\mathsf u}
\newcommand{\lvv}{\mathsf v}
\newcommand{\lmm}{\mathsf m}

\subsection{Choice of the row}
Fix one reduced exponent pair. We first give the data independent of the final prime, including the words to be compared in Section~\ref{sec:H4}. All geometric majorants used to select that prime are uniform in the admissible model. Under $n\ge 2^{\lmu}$ we then use the seven comparisons of Sections~\ref{sec:H1}--\ref{sec:H4} with \emph{one} prime $p$, one joint frame $E$, one lattice and the same actual levels. Throughout the local argument
\[
 \sigma^2=\kappa',\qquad .57\Lambda\le\sigma\le .64\Lambda,\qquad
 \sigma>2^{1000},\qquad p>\sigma^3 .
\]
Rank $r$ is strictly increasing and modular, $r(\bot)=0$, $r(\top)=1$, and $\lrel(U,V)=r(U)-r(U\wedge V)$. Paths below are relative to \path{src/P} of \texttt{AAC11}; paths outside \path{Framework} and \path{ResidueGeometry} are relative to its subdirectory \path{AbcPolynomialMethod}.

Partition $1000B/A$ by the following left-open intervals. Decimal constants are rational. We set $u_Z=u_V$; $j_{\max}$ bounds the second shift divided by $\sigma$ strictly, not a power of an auxiliary polynomial.
\[
\begin{array}{cccccccc}
\toprule
\text{mode}&1000B/A&A&\min h&N_*&(u_S,u_T)&(u_V,u')&j_{\max}\\
\midrule
\mathrm A&(0,163]&\text{all}&122&15&(.108,.106)&(.018,.009)&.136\\
\mathrm B&(163,186]&\text{all}&122&13.5&(.123,.121)&(.018,.009)&.122\\
\mathrm C&(186,207]&\text{all}&122&12&(.14,.137)&(.018,.009)&.109\\
\mathrm D&(207,230]&\text{all}&122&10.8&(.155,.153)&(.018,.009)&.098\\
\mathrm E&(230,260]&\text{all}&122&9.5&(.178,.175)&(.018,.009)&.086\\
\mathrm F&(260,500]&<240&122&4.25&(.4,.39)&(.018,.009)&.039\\
\mathrm G&(500,708]&<240&122&2.85&(.65,.61)&(.018,.009)&.026\\
\mathrm W&(260,500]&\ge240&480&4.25&(.37,.36)&(.005,.0025)&.011\\
\mathrm Z&(500,708]&\ge240&480&2.85&(.58,.55)&(.005,.0025)&.011\\
\bottomrule
\end{array}
\]
Within each nonempty group of fixed family, mode and $A$, let $b$ be the least occurring $B$, $u$ the right endpoint. Use the entire witness row $(L,A,b,\ell,c,X,Y,i)$ only for the assigned keys in $[b,b^+]$, $b^+=\lfloor uA/1000\rfloor$. Put
\[
 h=2A\ell,\quad e=\frac{3c}{100\cdot 2^{28}},\quad
 (x,y,\alpha_0)=\frac1{1000}(X,Y,i),\quad D=2048,\quad K_{\rm num}=2^{157}.
\]
The degree allowance for the two centres of Section~\ref{sec:H5b} is
\begin{align*}
 t_{\rm loc}&=\min\{A,2b(b-1)/A\},\qquad r_b=Dt_{\rm loc}/(2b),\\
 B_0&=D+\left\lceil h\left(2D+
 \frac{r_b+r_b^2 b/(b-1)}{2D+1}+\frac{D+2}{K_{\rm num}}\right)\right\rceil,\qquad
 \alpha=\alpha_0/B_0 .
\end{align*}
Both $Dt_{\rm loc}/(2B)$ and $B/(B-1)$ are nonincreasing on the row. Thus $B_0$ works throughout, but the graph points, centres, weights and root terms still use the actual $B$. Choose the row before the point, frame and levels.

In the masked table, the first two characters give family ($\mathrm S,\mathrm E,\mathrm Q$) and mode. Each set bit $k$ of the hexadecimal suffix, counting from zero at the low end, gives $B=b+2k$. Two explicit lists have no mask: family $\mathrm X$ has 57 pairs with $51\le A\le82$ and ($A\le60$ or $B=7$); family $\mathrm Y$ has 171 with $39\le A\le78$. For both, group as above and take $L=254$, $\ell=4$, $(X,Y,i)=(1000,3000,995)$, $c=1000$ except $c=400$ for $\mathrm X$ with $A>60$. There are 52 and 73 rows respectively, with $h\ge312$; only $\mathrm Y$ uses the modified wide profile. For $\mathrm Q,\mathrm X,\mathrm Y$ take $\lmu=9983$.

Here is the exact matching rule for the finite calculation. Expand the masks and lists into a dictionary indexed by $(A,B)$, rejecting duplicates and checking the interval and all row restrictions on insertion. Among the 41026 keys of $\mathrm S,\mathrm E,\mathrm Q,\mathrm X$, and only within that union, the predicate $A\le60$ or $B=7$ picks out $\mathrm X$. The 228 keys of the 593-column test starting at $D_{13}$ are $\mathrm Q\cup\mathrm X$; the 827-column test from $D_0$ uses $\mathrm Y$, disjoint from the 171 keys of $\mathrm Q$. Compare each list as a multiset. Of the other 40798 keys the unified test has 1911 of $\mathrm E$ at 9983, 628 of $\mathrm S$ at 8638 and 19821 of $\mathrm S$ at 8530. The terminal test has the remaining 18438 of $\mathrm S$ at 8530. Check the exponent of every unified and terminal record and compare the multiset sum of the four projections to the first two columns with the dictionary domain (41197 pairs). This identifies the assigned bounds; coverage by the incoming reductions and the actual modular images are separate requirements.

\subsection{The lattice words}
There are four positions $i=S,T,V,Z$, each with slots $\beta=(i,j)$, $j=0,1$. Define
\begin{align*}
 N&=N_*\sigma,\quad L_0=(1-e)N,\quad
 \tau=(1/h,1/(2A),1/2,1),\quad
 (w_{i0},w_{i1})=(\tau_i/2,(1+\tau_i)/2),\\
 H_i&=\lceil u_iN\rceil,\quad J_i=\lceil u'N\rceil,\quad
 \delta=eN_*/8.24,\quad \Delta=\delta\sigma,\quad m_0=\lfloor .02/\delta\rfloor,\\
 \epsilon&=\min(.018eN_*,4.92\cdot10^{-8}),\quad u_b=.55\epsilon,\quad \omega=5\epsilon .
\end{align*}
Keep the actual minimum defining $\epsilon$ in the row test
\begin{equation}\label{eq:H5a-sharp}
 \alpha_0+h(3.08e+\epsilon/N_*)<1 .
\end{equation}
This is the degree margin in \texttt{controls}; the first argument of the minimum alone need not suffice.
For a vector indexed by slots, $\tau$ repeats each entry twice; $W(v)=w\cdot v$. In units of $\sigma$, start the first slots at $f_{i0}=u_iN_*+.004$ with 150 segments each, the second at $f_{i1}=-2.6$ with 400 each. Each segment has physical width $m_0\Delta$. Use separate windows on the first slots and on $(T,1),(V,1),(Z,1)$, taking the whole specified consecutive range in each. Constrain $(S,1)$ by the total window with centre parameter
\[
 D_\Sigma/\sigma=\sum_\beta f_\beta+770m_0\delta ,
 \qquad [D_\Sigma-16\Delta,D_\Sigma+8\Delta).
\]
The nine coarse sums contributing to the count are treated in Section~\ref{sec:H5b}.

Write $m=u+v$ for the eight endpoint sums. Let $M=M_v\wedge M_m$ impose the eight lower bounds $v_\beta\ge0$ and the seven individual and one total lower bounds on $m$, respectively. Let $\lbar$ be $M$ met with the join of the eight upper-threshold events and $W(v)\ge(1/h+10e)N$. These are nominal levels. In Section~\ref{sec:H4} the individual and total windows expand by at most $2\epsilon\sigma$ per end; the other levels have offsets in $[0,\epsilon\sigma]$, with $2\epsilon\sigma$ allowed for the total window. The source lower vector $\mathbf h'$ for $v$ is at least the sink vector $\mathbf h$; neither denotes the scalar $h$.

Use $Y(z,s,t,c)$ of Section~\ref{sec:H4}, reading $s\cdot u+t\cdot v\ge c$ at zero. For a set $I$ of slots define
\begin{align*}
 Y^\circ(z,I,c)&=Y(z,\lone_I,0,c),&
 Y^m(z,I,c)&=Y(z,\lone,\lone_{I^c},c),\\
 Y_I(z,b)&=Y^m(z,I,D_\Sigma-((1-e)b-e)N).
\end{align*}
Thus $c$ is an actual level, $b$ a dimensionless budget. At zero the mixed expression is $\sum_I u+\sum_{I^c}m$. Different points need not give simultaneous events. Repeat a coordinate of $z$ on the corresponding pair unless a single slot is specified. Denote the first slots of $V,T,Z$ by $v,t,z_0$ in subscripts. Let $I_v$ comprise both slots of $S,V,Z$ and $I_w$ those of $S,T,Z$. At the same actual target $z$, meet the source lower bounds $M_s$ with the six leaves
\[
 Y_{\rm all}(z,16e),\quad Y_{I_v}(z,6.40e),\quad Y_{I_w}(z,7.96e),\quad
 Y_{\{v\}}(z,2.55e),\quad Y_{\{t\}}(z,8e),\quad Y_{\{z_0\}}(z,1.86e)
\]
to obtain $S^0$ and put $S=S^0\vee\lbar$. Here $M$ denotes $M_a$ and $\lbar$ denotes $O$ of Section~\ref{sec:H4}. Set
\begin{align*}
 (\theta_v,\theta_t,\theta_z)&=e(2.55,8,1.86),&
 c_v&=(6.43+x)e,\quad c_w=(7.99+y)e,\\
 c_t&=(2B+t_{\rm loc})D\alpha-2Bc_w,&
 (g_v,g_t,g_z)&=(2D\alpha-2c_v-2.57e,c_t-8.02e,D\alpha-c_w-1.88e).
\end{align*}
The three targets $T_i$ use the same singleton leaves and levels; $O_i$ use point zero with budget $\theta_i+g_i$, leaving $.02e$ slack in each difference. Apply $Y\mapsto(M\wedge Y)\vee\lbar$ to each and also to the following five origin leaves, where $H_0=\alpha_0L_0/h$ and $\gamma=\alpha_0/h+3e$:
\begin{align*}
 C_{\rm deg}:&\quad \tau\cdot v\ge\gamma L_0+.08eN,&
 C_{\rm lo}:&\quad \sum m-\tau\cdot v\ge D_\Sigma-H_0+1.1eN,\\
 &\quad v_{S0}+v_{S1}\ge(hc_v+1/h+6.4e)N,&
 &\quad v_{T0}+v_{T1}\ge8eN,\qquad v_{V1}\ge6.4eN .
\end{align*}
For each graph of Section~\ref{sec:H5b} first meet each $Y_{I_i}(z',c_i)$ with $M_v$, join over its grid points $z'$, then meet with $M_m$ and join with $\lbar$ and the two processed leaves $C_{\rm deg},C_{\rm lo}$. Call the results $P_v,P_w$. The sink $K$ joins all five processed leaves with
\begin{equation}\label{eq:H5a-sink}
 P_v\wedge O_v,\qquad (P_v\wedge P_w)\wedge O_t,\qquad
 (P_v\wedge P_w)\wedge O_z .
\end{equation}
Thus $D_v=P_v$ and $D_t=D_z=P_v\wedge P_w$. For the upper tests compare $(S^0)^-$ with each $T_i^+,D_i^+$: decrease source levels and increase sink levels by $2^{-51}\Lambda$. For the lower test compare $(S^0)^+$ with $K^-$, reversing the adjustments. The gap exceeding $8\cdot2^{-51}\Lambda$ in Section~\ref{sec:H4} preserves the ordering of source and sink lower bounds in both comparisons. After splitting in $m$ as below, $M_m$ is the top on each contributing block. There we replace each graph join by the join of the processed point atoms, using associativity and idempotence of joins. We never distribute a meet through that join. On excluded blocks the common terms contribute no relative rank.

\subsection{Detecting distributivity from an uncentred pairing}
Use the uncentred second pairing $\langle\, ,\,\rangle$, the indicator filtration $\lone_B$ and the box sum $\lbox$ as in \path{Framework/SubmoduleSystems/L2Filtrations/IsClosedMembership} (lines 25--31) and \path{Framework/SubmoduleSystems/CAT0Geometry/RadialMetricAction} (lines 25--31). In particular, levels of $X\lbox Y$ at $c$ are intersections over $c'<c$ of the joins of $X(a)\wedge Y(c'-a)$, and the pairing is the integral of the coordinate product for the joint rank law. All limits of lattice elements use the complete rank metric.

\begin{lemma}\label{lem:H5a-dist}
Let $X_1,\ldots,X_k$ be square-integrable filtrations such that any finite selection of their levels generates a distributive lattice. Fix a bracketing of $S=\boxplus_i X_i$. If
\[
 \langle\lone_B,S\rangle=\sum_i\langle\lone_B,X_i\rangle ,
\]
then $f(D)=r(B\wedge D)$ is modular on each such lattice. In particular
$B\wedge(D\vee D')=(B\wedge D)\vee(B\wedge D')$ there.
\end{lemma}
\begin{proof}
In general $f$ is supermodular since the right side of the asserted distributive identity lies below the left. The difference of their ranks is precisely the supermodular excess, so modularity suffices by strictness.

First suppose the filtrations have finite range. Adjoin bottom and top to the distributive lattice of their levels. This lattice is finite by expanding words as joins of meets. Represent it by lower sets of the partially ordered set of nonzero join-irreducibles. Indeed $P\le D\vee E$ implies $P=(P\wedge D)\vee(P\wedge E)$, so such a $P$ lies below one of the two. Finite descent expresses each element as the join of those below it, and the preceding property recovers each lower set from its join. The binary level formula now gives addition of the two values at each position, and hence the same for $S$ by induction.

Choose a maximal chain $\bot=D_0<\cdots<D_m=\top$ through all levels of $S$. At each step one position is added. Give it weight $f(D_i)-f(D_{i-1})$ and let $g$ sum the weights. Then $g$ is modular, equals $f$ along the chain and dominates it everywhere: telescope along $D\wedge D_i$. An absent position gives increment zero, and for a present position supermodularity applied to $D\wedge D_i,D_{i-1}$ bounds the increment by its assigned weight. The layer formula integrates $f(X(t))-\lone_{\{t\le0\}}f(\top)$ to obtain $\langle\lone_B,X\rangle$. Replacing $f$ by $g$ gives the weighted sum of values at positions, additive under box sums. As $g(\top)=f(\top)$,
\[
 \langle\lone_B,S\rangle-\sum_i\langle\lone_B,X_i\rangle
   =\sum_i\int_{\R}(g-f)(X_i(t))\,dt .
\]
The integrands are nonnegative, so equality gives zero on each nonempty step interval. The zero set is closed under joins and meets since $g-f$ is nonnegative and submodular. This proves the finite case.

Truncate all filtrations and round down on a common equally spaced grid, with truncation tending to infinity and mesh to zero. The levels are original levels or extrema. Squared tails and squared mesh control the squared second distances, so continuity of the box sum and pairing makes the displayed sum of integrals for the resulting $g_n-f$ tend to zero. For each of finitely many desired levels $X_i(t)$ choose a rounded level on $[t-\varepsilon,t-\varepsilon/2]$ with discrepancy at most the integral on the interval divided by its length (or arbitrarily close to this bound). Take a diagonal sequence with $\varepsilon\downarrow0$, mesh below $\varepsilon/4$ and discrepancies tending to zero. Left continuity gives convergence to the required levels in rank distance. Submodularity and nonnegativity bound the discrepancy of either a meet or a join by the sum of the two discrepancies. Thus the discrepancies vanish in the limit on each fixed word. Pass the modular identities for $g_n$ on two such words and their join and meet to $f$ by continuity.
\end{proof}

To adjoin a chain $\bot=U_0\le\cdots\le U_m=\top$ to a distributive lattice on which every $U_i$ distributes over joins, map a decreasing sequence $H_i$ in the old lattice to
$A(H)=\bigvee_{i=1}^m(U_i\wedge H_i)$. This preserves joins. The intersection of the $i$th summand with the preceding join equals $U_{i-1}\wedge H_i$, by nesting in opposite directions. Hence
\[
 r(A(H))=\sum_i\big(r(U_i\wedge H_i)-r(U_{i-1}\wedge H_i)\big).
\]
Each summand is modular in $H$, by the assumed distribution and rank modularity. Thus $A(H\wedge K)\le A(H)\wedge A(K)$ is equality by rank. The image contains the old lattice by constant sequences and the chain by sequences of tops followed by bottoms; it is exactly the generated lattice and is distributive. In particular any two finite chains suffice since one chain distributes against joins in the other.

Consequently, for two filtrations satisfying the pairing hypothesis with $B$,
\begin{equation}\label{eq:H5a-swap}
 Y(b)\wedge(X(a)\vee B)\le (X\lbox Y)(a+b)\vee B .
\end{equation}
Indeed the distributive defect for $B$ against $A,D$ equals
\[
 r(A)+r(D)+r(B)-r(A\wedge D)-r(A\wedge B)-r(D\wedge B)
 +r(A\wedge D\wedge B)-r(A\vee D\vee B).
\]
It is symmetric, so apply the lemma with $A=X(a),D=Y(b)$ and then use the binary level inclusion.

Suppose now a cone is closed under box sums and nonnegative scaling and satisfies $\langle V,X\lbox Y\rangle=\langle V,X\rangle+\langle V,Y\rangle$ for all its triples. By \path{Framework/PointHyperplaneModels/EmbeddingsAndLimits/MatrixIdentity}, \path{matrixIdentity_373} (line 118), this identity still holds with $V$ replaced by $\lone_{V(t)}$ for every $t$. Apply it along a fixed bracketing of the old flags. Lemma~\ref{lem:H5a-dist} and the chain construction add each new flag $V$, proving joint distributivity for every finite choice of levels.

\begin{lemma}\label{lem:H5a-normal}
If every nonnegative combination in this cone has a centred normal law, the rank of a meet of finitely many levels with atomless marginals equals the upper rectangle probability for the joint normal with covariance given by their pairings. The covariance matrix may be singular.
\end{lemma}
\begin{proof}
On each simultaneous finite approximation assign rank increments along a maximal chain to the positions. Modularity makes their sum on each lower set its rank. Thus the values at positions have a joint probability law, and nonnegative combinations give the corresponding box sums. Each marginal is a truncated rounded normal; absolute moments of every order are uniformly bounded. For a fixed nonnegative coefficient vector the combination converges in law by second-distance convergence, and the next absolute moment controls tails, giving convergence of every moment. The variance is the quadratic form of the pairings by additivity. For each order, the moments are polynomials of bounded degree in the coefficients; evaluations on the positive open orthant span the dual since only the zero polynomial vanishes there. Hence the same moment limits hold for all real vectors. In particular the quadratic form is positive semidefinite. H\"older's inequality applied to the marginal exponential moments bounds $\mathbb E\exp(2|t\cdot X|)$ uniformly for every fixed $t$ in the approximations. The exponential series therefore gives convergence of characteristic functions (the tail beyond order $m$ is at most $2^{-m}$ times that bound).

For clarity, add an independent standard normal vector times $\varepsilon>0$. The density is the inverse Fourier integral of the characteristic function times $\exp(-\varepsilon^2|t|^2/2)$, by integrating the translated Gaussian density one coordinate at a time (the one-dimensional transform follows by differentiation and integration by parts). Dominated convergence on bounded rectangles, then the uniform second moments outside them, give convergence for the smoothed laws. Expand and shrink the rectangle by $\sqrt\varepsilon$: the added vector exceeds this tolerance with probability at most the dimension times $\varepsilon$. Let $\varepsilon$ decrease to zero and use atomless marginals. Finally the rounded levels converge in rank distance at the stated thresholds by the same marginal continuity, and hence so do all finite words.
\end{proof}

\subsection{Endpoint flags and one-slot replacement}
Keep the exact data of Section~\ref{sec:H4}, namely the witness $\mathrm{ex}$ of type \path{ValuationSubringMvPolynomial} for the exact window and its variance $\kappa'$. Here $E$ denotes the frame \emph{after} absorbing the unit in each true column, so a shear reads $E_{\beta,\mathrm{false}}+z_i E_{\beta,\mathrm{true}}$ with no further unit. Write $j=j_\beta$ for the slot number. In the common lattice let $X_\beta$ read $u_\beta$, let $Y_\beta$ read this same coordinate after a shear by $p^j$ in this slot only, and put $Z_\beta=X_\beta\lbox Y_\beta$, $\Xi_\beta(c)=Z_\beta(c)$. This single-slot leaf is that of \path{GeneralPosition/Kernel} (lines 22--26).

More explicitly take the common $\zeta,\mathrm{ex},b,d$ with column length bound $\ell_0=2$, $j<\ell_0$, joint uniformity $e_E$ and
$b\in\mathrm{ex.blocks}(j,E,\mathrm{lt},e_E)$ from \path{Framework/PrimePowerFiltrations/StableGLAndDigitModels/Cone} (lines 106--112). The tuple $(\mathrm{ex},\mathrm{lt},e_E,b)$ is the \path{CardSubMembershipCondition} of \path{ResidueGeometry/AdaptedBases/ZetaSingleInduction} (lines 30--34), used in \path{GeneralPosition/AMemIntermediateField.aMemIntermediateField} (line 215). Let $C$ be its measurable cell map from \path{d.cellIff} in \path{ZetaSingleInduction} (lines 118--131), with false and true columns reading $u,v$, respectively. We use \path{d.cellIff_2} for coordinate levels, \path{d.castGtNeSec} for the law $\mu$, \path{d.stepEqCell} and \path{d.move} for origin sums and transport, and \path{d.aevalEqU} for fixed $m,v$ lower levels.

Write $e_{\beta,\pm}(i)$ for \path{GeneralPosition/InrEqPow.inrEqPow} of length $i$ in the false ($-$) or true ($+$) column; length zero means zero. Then
\[
 Z_\beta=\zeta(E,e_{\beta,-}(j)+e_{\beta,+}(1)+e_{\beta,-}(j+1)).
\]
Indeed \path{GeneralPosition/AMemIntermediateField.lean} (lines 107, 125--132) gives this identity via \path{d.matrixIdentity_5} and \path{d.prodIdentityIdentity_2}. For the first summand of the intermediate box sum, use \path{b.zMod_27} at $j-1$ if $j>0$ and zero otherwise, and \path{b.pairInProof} at zero for the true length one. The second summand comes from \path{algebraMapEqFinrank} at zero and \path{b.zMod_27} at $j$. Apply \path{InrEqPow.addEqSingle} columnwise and $\zeta.\mathrm{add}$. This proves equality of filtrations, not just equality of variances. The original $u,v$ flags use length $j+1$ in their respective columns.

For a fixed jointly uniform frame the nonnegative weights form the preceding cone by the fields \path{ex.normal} and \path{ex.zeta} of that witness, \path{ResidueGeometry/PrimeErrorTerms/OnePointZMod} (lines 37--46, \path{add}, \path{smul}, \path{gram}) and \path{GeneralPosition/InrEqPow} (lines 35--51). Distinct columns are orthogonal; lengths $i,k$ in one column pair to $\sigma^2\min(i,k)$. Thus the $X_\beta,v_\beta,Z_\beta$ levels have a common joint law. Alternatively, at a single specified slot $i$ use \emph{only} $Y_i$ there: replace the false column by the false column plus $p^{j_i}$ times the true one. This is a bijective shear, hence preserves joint uniformity, and \path{InrEqPow.addEqSingle} and \path{OnePointZMod.sub} leave the other slots unchanged.

If $B$ is a finite word of $X_\beta,Z_\beta$ levels in other slots, each of $X_i,Y_i,Z_i$ has zero pairing with $\lone_B$: use the appropriate frame separately, independence of orthogonal Gaussian blocks in Lemma~\ref{lem:H5a-normal}, and the layer integral. Equation~\eqref{eq:H5a-swap} now applies. At each replacement take $B$ to be the join in the other slots of the already substituted $Z$ levels and the still unchanged $X$ levels. Retain the meet with the remaining $Y$ levels. Induction gives
\begin{equation}\label{eq:H5a-psi}
 \left(\bigvee_\beta X_\beta(a_\beta)\right)\wedge\bigwedge_\beta Y_\beta(b_\beta)
 \le \bigvee_\beta\Xi_\beta(a_\beta+b_\beta)=:\Psi .
\end{equation}
This does not require a common distributive lattice for all the displaced flags.

For any finite measurable partition with cell elements $C_i$, call $A$ split if $A=\bigvee_i(A\wedge C_i)$. Joins of split elements are computed blockwise by modularity: the terms supported off one block lie in its complement. For meets the blockwise result lies below the meet and has equal rank, by summing the modular rank identity over blocks. Consequently relative ranks add. Splitting is closed in rank distance: meet and join with a fixed element are nonexpanding, by modularity for nested elements and passage through the intersection in general.

By \path{d.stepInProof_10} the levels of the germ above split for any such cell partition, as do those of the original $u$ flag. Finite approximations of their box sum therefore split. For a fixed threshold $c$ the rank distance to the limiting level is bounded by the squared second distance divided by $t^2$ plus the mass of $Z_\beta$ in $[c-t,c+t]$, by the crossing estimate of Section~\ref{sec:H4}. Pass to the limit, then let $t\downarrow0$; the marginal is atomless. This gives the compatibility required in \path{GeneralPosition/Kernel} for $\Xi_\beta$ and hence for $\Psi$. Thus $D\mapsto r(C(D)\wedge\Psi)$ is finitely additive and dominated by $\mu$, so is a measure. It agrees with the joint Gaussian calculation on upper rectangles by distributivity, hence on measurable sets by differences and monotone limits.

In units of $\sigma^2$ the variance of $Z_\beta$ is $4j+2$, and its covariances with $u_\beta,v_\beta$ are $2j+1,1$. Both endpoints have variance $j+1$ in these units. Subtracting their regression gives
\[
 Z_\beta=u_\beta+\frac{j_\beta u_\beta+v_\beta}{1+j_\beta}+\xi_\beta,\qquad
 \operatorname{Var}(\xi_\beta)=\frac{2j_\beta\sigma^2}{1+j_\beta}.
\]
All residuals are orthogonal to the endpoints and to one another; the normal characteristic function factors over these blocks. They are therefore independent centred normals even conditionally on the sixteen endpoints, identically zero in the first slots.

\subsection{Splitting before restriction}
Use the projections \path{WittCellGeometry/CellGeometry.e} (line 91) chosen by
\path{Framework/SubmoduleSystems/FiniteMassSystems/FinrankLeMinpoly.submoduleSystemLeS} (lines 68--73). They have image the corresponding cell, multiply under intersection, add on disjoint unions and give the identity on the whole space. Cell compatibility is equivalent to stability under these projections.
Throughout, the image-kernel formula is
\path{Framework/SubmoduleSystems/MeasuredSystems/FiniteMassSubmoduleSystemSub.subIdentity_6} (lines 66--68):
$r(V)=r(fV)+r(V\wedge\ker f)$ for a system endomorphism $f$ and system subobject $V$, with measured rank. In particular, if $\pi W\le W$ for a projection $\pi$, then $\pi(V\wedge W)\le\pi V\wedge W$. Applying the formula to $V$ and $V\wedge W$ gives
\[
 \lrel(V,W)-\lrel(\pi V,W)\ge r(V\wedge\ker\pi)-r(V\wedge W\wedge\ker\pi).
\]
No assertion about arbitrary vector subspaces is needed.

Fix a finite measurable partition in $m$. Since $p\ne2$, \path{GradedOperatorSlices/ExistsAtTop}, \path{d.existsAtTop} (line 131), gives a fixed natural $c_0$ and, for every sufficiently large integer $D'$, the data \path{SubalgebraEndPolyMeasurableSetCell} of \path{WittCellGeometry/CellGeometry} (lines 103--123). In the lifting argument only, write $q=p^{D'}$ and $U_{D'}(z)$ for the unit evaluated at the Witt image of the integer vector $z$. By \path{measurableSetCommute} it commutes with each block projection. Hence
\[
 U_{D'}(z)Y^\circ(0,I,c+c_0/q)\le Y^\circ(z,I,c)
\]
is a split subobject by \path{pt}. Its rank tends to that of the right side, since \path{move} preserves rank and $\sum_Iu$ is atomless for nonempty $I$; use \path{fix} for the empty set. The join of the intersections of the right side with the blocks contains all these subobjects and thus has full required rank. This proves splitting in the original lattice without taking a limit of operators.

At zero we have
\[
 Y^m(0,I,c)=\bigvee_{t\in\Q}
  \left(Y^\circ(0,I,c-t)\wedge C\{\textstyle\sum_{I^c}m\ge t\}\right).
\]
Only a null equality hyperplane can be missed, and the join is a monotone limit of finite joins. For fixed $z$ the same rank-preserving lattice isomorphism \path{move} works for all levels and fixes the indicated $m$ lower bounds by \path{fix}. Replacing the pure leaves by those at $z$ therefore gives the mixed leaf there, still split. This needs neither fixed arbitrary Boolean complements nor a common $z$ for different leaves. In a block where $\sum_{I^c}m$ ranges in $[c_1,c_2]$, this expansion bounds the mixed leaf from below and above by the pure leaves at thresholds $c-c_1,c-c_2$ respectively (by continuity at equality).

For an $m$-box $Q=\{a\le m<a+d\}$, with vector inequalities componentwise and scalar width $d$, use the following local notation:
\begin{align*}
 M&=C\{m\ge a,\ v\ge\mathbf h\},&
 G&=\{a\le m<a+d,\ \mathbf h\le v<\sigma^2\},\\
 B&=M\wedge C\{\exists i:\ m_i\ge a_i+d\ \text{or}\ v_i\ge\sigma^2\},&
 O&=M\wedge C\{\exists i:\ m_i\ge a_i+d\ \text{or the weight cutoff holds}\}.
\end{align*}
Here and below $i$ may index single slots. The cutoff on $W(v)$ is below $40\sigma$ and every weight is at least $1/5600$, so $B\le O\le M$ since $v\ge\mathbf h\ge0$. All three use only finite joins and meets of lower levels in $m,v$. An atom is
$\lcal(Y)=(Y\wedge M)\vee O$. Off $Q$ all atoms coincide. In $Q$ adding the common sink boundary $O$ to the source does not change relative rank since the sink contains $O$ (modularity). For an upper bound split also at actual $m$ windows, relax the source to $\mathbf h$ on contributing pieces, and extend to the entire box using nonnegative relative ranks. For a lower bound use only whole boxes satisfying both sets of $m$ windows and keep $\mathbf h'\ge\mathbf h$. There is no splitting assumption at the upper cutoff on $v$.

\subsection{The quotient and its lift}
Write $q_0:M\to M/B$,
$R(S)=q_0(S\wedge M)$ and $\lsig(S)=q_0^{-1}R(S)=(S\wedge M)\vee B$. By modularity the unnormalised quotient rank satisfies
\[
 r_Q(R(S))=r(S\wedge M)-r(S\wedge B)=r(\lsig(S))-r(B).
\]
The inverse-image identities in \path{Framework/SubmoduleSystems/FiniteMassSystems/IccSub} (lines 25--63) identify the quotient lattice with $[B,M]$. Thus $R(S\wedge T)=R(S)\wedge R(T)$ exactly when $\lsig(S\wedge T)=\lsig(S)\wedge\lsig(T)$. This holds if $T\ge B$ by modularity, or if $S,T,M,B$ belong to a distributive lattice. It fails for $M=k^2$, $B=ke_1$, $S=ke_2$, $T=k(e_1+e_2)$: the images agree and are nonzero while the intersection is zero. With $M=ke_1,B=0$ the same $S,T$ show failure for joins.

Let $\lambda$ denote the meet-preserving lift on the quotient constructed below, with
$r_Q\le r'\lambda\le(1+\eta)r_Q$, $\eta=1/(4\sigma)$, and write $L=\lambda R$ locally. Then $L\lsig=L$. For $U,V$ in $[B,M]$ write $r'LU=r(U)-r(B)+\delta_U$, $0\le\delta_U\le\eta$. Since $L(U\wedge V)=LU\wedge LV$,
\begin{align*}
 \lrel'(LU,LV)-\lrel(U,V)&=\delta_U-\delta_{U\wedge V},\\
 r'L(U\vee V)-r'(LU\vee LV)&=
 \delta_{U\vee V}+\delta_{U\wedge V}-\delta_U-\delta_V\in[0,2\eta].
\end{align*}
The second line uses monotonicity and modularity. Outside the interval the meet of the lifted images is $L(\lsig(U)\wedge\lsig(V))$, not in general $L\lsig(U\wedge V)$.

The units and inverses preserve $M,B$ by the $m$ commutation and \path{hCellIdentity_3}. Thus $\overline U R(S)=R(US)$ for $S\le M$, by $q_0U=\overline Uq_0$. To see that these are operators of the quotient system, restrict the graph to $M\times M$ and take the quotient by $B$ componentwise. Stability makes the result the graph of the induced map; it belongs to the quotient system by \path{Framework/SubmoduleSystems/FiniteMassSystems/FiniteMassSubmoduleSystemLaxHom.subInProof_31} (line 174) and the inverse-image identities of \path{IccSub}. Cell projections also preserve $M,B$ and blocks missing $G$ vanish in the quotient.

Put, componentwise,
\[
 A=a-\mathbf h,\qquad y=A+d-u,\qquad k=\lfloor qu\rfloor,\qquad
 l=\lfloor q(A+d)\rfloor-k .
\]
These local vectors replace the scalar row notation only in the box argument. On $G$, $0\le v-\mathbf h\le y\le v-\mathbf h+d$, so $l\ge0$ and $|l-qy|<1$. Only finitely many blocks survive. The Witt weight from $k$ to $k'$ is $(k-k')p^j=(l'-l)p^j$ by \path{poly} and \path{hGt_5}. Each block polynomial coefficient preserves $M,B$: interpolate in each variable at degree plus one distinct field points. The Vandermonde determinant is the product of nonzero differences, so each coefficient is a linear combination of evaluations, themselves units or inverses between two cell projections. Assemble them only between the finitely many active blocks. The defect product of \path{castGtDistinct} sends $u_i\ge k_i/q$ into $u_i\ge(k_i-c_0)/q$, killing blocks with $l'_i>l_i+c_0$. For cell-compatible elements the projections preserve the intersection with $M$ and hence the quotient image, also for joins.

This supplies \path{SubReadSurjReadData}. First apply \path{WittCellGeometry/PrimeCondition.primeCondition_11} (line 34) to $c_0,\eta$ to choose $s$, then take $D'$ large enough that $q>s+c_0+1$ and the units exist, then apply the lift to these data. The \path{lift_inf}, \path{length}, \path{submoduleIdentity}, \path{le_lift}, \path{lift_le} and \path{move} fields of \path{GeneralPosition/Kernel.LiftSubLiftInfDepData} give the asserted meet and rank properties and the following support estimates. Initial grades $d'$ with $|p^jl-d'|\le s$ have $|y-d'/(qp^j)|\le2$. For movement the one-sided $p^jl\le d'+s$ still gives
$y\le d'/(qp^j)+1-c_0/q$. In particular, for nonempty $I$ and
\[
 c\le\sum_{i\in I}(A_i+d-3-d'_i/(qp^{j_i})),
\]
choose as representatives the cells inside $G$ satisfying this one-sided bound. Their $\sum_I u$ is at least $c+c_0/q$, so \path{pt} and the induced action give the desired moved inclusion. This use of representatives inside $M$ is essential.

\subsection{Common generators and support}
Combine grades by $t=\lfloor d'/q\rfloor$, $\lhat_i=t_i/p^{j_i}$, losing at most one further unit. Denote the resulting components by $A_t$ and their join over $H$ by $A(H)$. We claim
\begin{align}
 A_t&\le L C(G\cap\{|y-\lhat|\le3\}),\label{eq:H5a-support}\\
 LC(E_0)&\le\bigvee_{t:\,\exists\omega\in E_0\cap G,\ |y(\omega)-\lhat|\le3} A_t,\label{eq:H5a-back}\\
 f_z A_t&\le L Y^\circ(z,I,c)
 \quad\text{if }c\le\sum_{i\in I}(A_i+d-6-\lhat_i).\label{eq:H5a-point}
\end{align}
The first two follow from the two-sided lift fields just given. Cell-compatible elements lift to elements stable under each projection by \path{submoduleIdentity}, since merged projections are finite sums of initial projections. For the third estimate we specify the operator $f_z$ and the corresponding one-slot version.

Fix one coefficient sequence and witness $c_*,h_*$ from \path{ArtinHasseExponentials/WittVectorRangeCoeffToZModData.existsPowIdentityPadicInt}. For $\mathrm{dep}\equiv2$ and $\mathbb k=\overline{\F}_p$, fix the operator polynomial
\[
 E_*(z)=\operatorname{depInProof\_23}(p,\mathrm{dep},c_*,\mathbb k,z)
\]
of \path{ArtinHasseExponentials/DepExpand} (lines 247--248). Its constant term is $1$ by \path{ArtinHasseExponentials/Gen.constantCoeffEqOne} (line 175) with \path{h_*.zero}. The polynomial is independent of $D'$ and both truncation lengths; it is distinct in notation from the frame $E$.

For the actual initial representation $T$ given by the lift, apply \path{ArtinHasseExponentials/ExistsLift.exists_liftImpl} with $h_*,D'$. Indeed $0\le d'_i/(qp^{j_i})\le\sigma^2+d+2$ on support. The multidegree $w_i(I)$ of $T_I$ is \path{mapDomainEqDegree} in slot $i$; \path{a.hMulEqAdd_2} sends $d'$ to $d'+w(I)$. Thus $w_i(I)\ge p^{D'+j_i+1}$ raises the normalised index by at least $p$, outside support, verifying \path{hCutEqMin}. Products add these shifts, so all spans in \path{iteratedPreimage} retain the indicated weight bounds. Coefficients commute by comparing the two orders of translation as polynomials over the infinite field $\overline{\F}_p$.

Use \path{lead}, \path{integralIdentityMem}, \path{point} and \path{top} of \path{WittGroupRepresentations/AffineHeight} with these same generators, as in \path{ArtinHasseExponentials/DepLiftIdentity}. An integral shift $qs$ of the original grade gives exactly $s$ after merging. The nonleading correction of a generator uses only higher slots in its own pair and preserves total degree; thus the first can have only a $(0,p)$ correction and the last has none. Terms of normalised total weight at least $p$ act as zero since $8(\sigma^2+d+2)<p$ at the widths below. More precisely, \path{Lift.point} writes $f_z=\varrho(E_*(z))$ as $T$ evaluated at the Witt point repeating $z$ on pairs, times a correction $J$, up to such vanishing terms. Each $w_i$ of $J$ is at most $2qp^{j_i}$. The field \path{Lift.top} writes $T$ at the point with only slot $i$ filled by $p^{j_i}$, times its correction, exactly as $F_i(\nu_i^{p^{j_i}})$ with $F_i(0)=1$; here all other shifts of the correction vanish. Apply the one-sided move first at $d'+w$ for every correction term. Since $(d'_i+w_i)/(qp^{j_i})\le\lhat_i+3$, this proves \eqref{eq:H5a-point}, and for $I=\{i\}$ also
\[
 F_i(\nu_i^{p^{j_i}}) A_t\le LY_i(c)\qquad(c\le A_i+d-6-\lhat_i).
\]
The latter reads a single displaced slot, not the whole target. For $X_i$ use \eqref{eq:H5a-support} at the origin. Constant terms are one and all remaining terms strictly increase total grade, so finite support makes the operators units.

\subsection{Returning from graded atoms to words}
For $Y=Y^\circ(z,I,c)$, transport back at this one point fixes $M,B$. Thus
$r_Q R(Y)=\mu(G\cap\{\sum_Iu\ge c\})$. Put
$H_I=\{t:\sum_{i\in I}(A_i+d-6-\lhat_i)\ge c\}$. By \eqref{eq:H5a-point}, $f_zA(H_I)\le LY$. Conversely \eqref{eq:H5a-back} puts $LC\{\sum_Iu\ge c+9|I|\}$ inside $A(H_I)$. Since $f_z$ is a unit and a nonempty sum has standard deviation at least $\sigma$, the Gaussian density bound gives
\[
 r'LY-r'f_z A(H_I)\le .4\cdot9|I|/\sigma+\eta .
\]
An empty sum is constant. Use $f_zA(H_I)\vee LO$ for the graded atom. It is below $L\lcal(Y)$ with rank loss at most $28.8/\sigma+3\eta$ by $L\lsig=L$ and the join estimate on $[B,M]$. For origin cell atoms, including $C_{\rm lo}$, take $L\lcal(Y)$ itself.

Evaluate the graded sink with precisely the original parentheses after the box replacements. Meets incur no additional loss and joins cost at most $2\eta$, since both operations are nonexpanding in each variable. With $k$ atom occurrences this gives
\[
 \widehat K\le LK,\qquad r'LK-r'\widehat K
 \le k(28.8/\sigma+3\eta)+(k-1)2\eta<40k/\sigma .
\]
Count occurrences in \eqref{eq:H5a-sink}: three copies of the first grid and two of the second give $p_g$ point occurrences counting repetitions. The five copies each add two origin atoms, then there are three $O_i$ and five further terms. Thus $k=p_g+18\le p_g+20$.

In an upper test, containment of the graded source atom in the join of the lifted point and origin terms and $LO$ puts it below the lifted sink by monotonicity. The original relative rank is at most $28.8/\sigma+4\eta<50/\sigma$, charged once for the source, not for every grade. For the two-graph intersection use $\lrel(X,P\wedge Q)\le\lrel(X,P)+\lrel(X,Q)$ by modularity, with the same source and prime.

For a lower test let $C'=C\{v\ge\mathbf h'\}$, $S=(M\wedge C'\wedge Y_s)\vee O$. Take $H$ with $\lhat\ge d+3+\mathbf h'-\mathbf h$. All generators are coordinatewise nondecreasing in grade, so \eqref{eq:H5a-support} and $v\ge\mathbf h+y-d$ give $f_zA(H)\le LC'$. When the point estimate also puts this image below $LY_s$ we have
\[
 LC'\wedge LY_s=L(C'\wedge\lsig(Y_s))\le LS .
\]
Indeed $\lsig(Y_s)\ge B$, so the quotient preserves this meet and $\lambda$ preserves meets. For the inequality pull back at $z$ alone: $C',M,B$ are fixed lower-bound words and origin distributivity yields
$C'\wedge\lsig(Y_s)=(C'\wedge Y_s\wedge M)\vee(C'\wedge B)\le S$. This does not assume $C'\ge B$.

Set $U=A(H)\wedge f_z^{-1}\widehat K$. If the coefficient vanishing proved for the test gives $r'U\le r'(A(H)\wedge\ker P)$ for a single shift $P$ on the entire box, then
\begin{equation}\label{eq:H5a-lower}
 r'PA(H)\le r'A(H)-r'U=\lrel'(f_zA(H),\widehat K)
 \le\lrel(S,K)+\eta+40k/\sigma .
\end{equation}
Here we used the image-kernel formula, invertibility of $f_z$, and the interval estimates. This is a single charge for the whole $H$. The implication from vanishing for unequal shifts is proved below.

\subsection{The joint kernel estimate}
In this paragraph $i$ runs over the eight slots. Fix positive integer shifts $h_i^*$ and a small box
\[
 H_n=\{t:d+3+l_i\le\lhat_i<d+3+b_i\ \text{for all }i\},\qquad
 g_i=\nu_i^{p^{j_i}},\quad P=\prod_i g_i^{h_i^*},\quad
 V=A(H_n)\wedge\ker P,\quad D_*=\prod_i F_i(g_i).
\]
Here $l,b$ are box parameters, and write $A^{\rm start}=a-\mathbf h$. Set
\[
 a_i'=A_i^{\rm start}-b_i-9,\qquad
 a_i^0=A_i^{\rm start}-b_i-h_i^*-6,\qquad
 U_0^*=\bigvee_i X_i(a_i^0),\qquad U_i^*=Y_i(a_i')\quad (1\le i\le8).
\]
Apply the $i$th factor of $D_*$ last. Other factors preserve slot $i$, so the one-slot estimate yields $D_*V\le LU_i^*$. A monomial with exponents all at least $h_i^*$ vanishes on $V$ by commutation. Otherwise some slot moves at most $h_i^*-1$ in normalised grade, and \eqref{eq:H5a-support} puts that image below $LX_i(a_i^0)$. Each term can use a different slot; by monotonicity $D_*V\le LU_0^*$. In the original lattice \eqref{eq:H5a-psi} gives $\bigwedge_{i=0}^8 U_i^*\le\Psi$, with thresholds $a_i^0+a_i'$ for $\Xi_i$.

In the quotient argument we know $D_*V\le LJ$ where $J=\bigwedge_{i=0}^8\lsig(U_i^*)$. Put $C_Q=C\{m\in Q\}$, $B_{\rm out}=M\wedge C_{Q^c}$, $T=B\wedge C_Q$ and $U_i=U_i^*\wedge M\wedge C_Q$. Splitting in $m$ gives
\[
 J=B_{\rm out}\vee\bigwedge_{i=0}^8(U_i\vee T),\qquad
 J_0=\bigwedge_{i=0}^8 U_i\le\Psi\wedge M\wedge C_Q .
\]
The tail $t_0=r(T)$ is at most $12/\sigma^2$ by summing the second moments of the four first and four second $v$ slots and dividing by $\sigma^4$. For any $n$ terms,
\[
 r\left(\bigwedge_i(U_i\vee T)\right)-r\left(\left(\bigwedge_i U_i\right)\vee T\right)\le(n-1)t_0 .
\]
Indeed for two terms $U,V$ modularity makes the difference
$r(T\wedge(U\vee V))-r(T\wedge U)-r(T\wedge V)+r(T\wedge U\wedge V)\le t_0$.
Iterate, using nonexpansion when meeting another term. Thus $B_{\rm out}\vee(J_0\vee T)$ is below both $J$ and $\lsig(\Psi)$, with defect from $J$ at most $8t_0$. Both compared elements lie in $[B,M]$, so
\[
 \lrel'(D_*V,L\Psi)\le96/\sigma^2+\eta .
\]
Only the inner tail was charged; no distributivity against $T$ was assumed.

Project back to $A(H_n)$ by $\pi$. Stability gives $\pi L\Psi\le L\Psi$, so subtracting the image of the intersection in the image-rank formula shows that $\lrel'(\pi D_*V,L\Psi)$ cannot increase. On $A(H_n)$, $\pi D_*$ is the identity plus a strictly grade-raising nilpotent, hence $r'\pi D_*V=r'V$. Define
\[
 E^-=G\cap\{d+6+l\le y<d+b\},\qquad
 E^+=G\cap\{d+l\le y\le d+b+6\}.
\]
By \eqref{eq:H5a-support}, $\pi D_*V\le LC(E^+)$. Since $\Psi$ splits for every cell partition and $E^+\subset G$, we have
$\lsig(\Psi)\wedge\lsig(C(E^+))=B\vee(\Psi\wedge C(E^+))$.
The quotient rank estimate yields
\[
 r'V\le r(\Psi\wedge C(E^+))+96/\sigma^2+2\eta .
\]
Conversely \eqref{eq:H5a-back} gives $r'A(H_n)\ge\mu(E^-)$. Each $y_i$ is a translated $-u_i$, so $\mu(E^+\setminus E^-)\le8\cdot12\cdot .4/\sigma$ by the boundary strips. Subtracting the kernel now gives
\begin{equation}\label{eq:H5a-small}
 r'PA(H_n)\ge\mu(E^-)-r(\Psi\wedge C(E^-))-50/\sigma .
\end{equation}
For disjoint small boxes with the same final shift vector the images occupy disjoint grades, hence their ranks add. The cost in \eqref{eq:H5a-small} is per small box, unlike the sink cost in \eqref{eq:H5a-lower}.

\subsection{The translation pairing}
We return to four positions, each of depth two, over $\mathbb k=\overline{\F}_p$. The cutoff $L$ in this paragraph is $L_0$ or $3N$, both less than $p$. The ordinary variables $X_{i0},X_{i1}$ have degrees $1/p,1$, the operator variables $U_i,W_i$ degrees $1,1/p$. Use Witt addition $\lbox$ on ordinary points. We need a particular pairing, not merely an isomorphism of spaces.

In \path{ArtinHasseExponentials/EndDep.submoduleEqDep} (lines 61--110) take the translation-coefficient representation $t$, injection $f$ and $T$ of \path{fNeSubalgebra} and \path{injectiveIdentity_3}. Under $f$, $T.\mathrm{coeff}\,I$ extracts the $\delta^I$ coefficient of $F(X\lbox\delta)$ by \path{hRangeEqBy}; its constant operator is the identity. Use \path{hT.appIdentity_2} with exactly the preceding $c_*,h_*$ to choose the coefficient generators $\nu$ of this polynomial representation. Define, with $\mathrm{dep}(i)=2$,
\[
 \pi_L=\operatorname{endDep}_{p,\mathbb k,L}\circ f\circ
       \operatorname{gen}_{\mathrm{dep},\mathbb k,\nu},\qquad
 \langle R,F\rangle=\pi_L(R)(F).
\]
Thus we act and then take the constant term. For both cutoffs we use the very same $E_*(z)$ as in the graded action; the generators chosen in the different representations need not coincide. The identity \path{he} there, from \path{genEqDep}, \path{hprodImpl}, \path{hvalImpl} and \path{Pt.wittVectorIdentity_4}, identifies $f(\operatorname{gen}(E_*(z)))$ with $t$ evaluated at the Witt image of $z$. By \path{endDepEqDualMap} and \path{htrImpl},
\[
 \langle E_*(z)R,F\rangle=\langle R,F(z\lbox\cdot)\rangle,\qquad
 \langle E_*(z),F\rangle=F(z).
\]
The reversed indices in $\operatorname{gen}$ and the generator support condition on $\nu$ give increment weights $p,1$ in that pair respectively and zero elsewhere. Witt addition is homogeneous in each pair: the first component adds and the second adds with a carry homogeneous of ordinary exponent $p$ in first components. Hence different pair multidegrees annihilate each other. In \path{restrictSupportEqDep}, taking the support predicate total degree $<L$ gives surjectivity onto the full dual of ordinary degree $<L$, and taking $\ge L$ gives zero image. The low-degree spaces have equal dimensions by interchanging the slot names. Thus the low-degree pairing is perfect and the kernel is exactly the span of all operator monomials of total degree at least $L$.

\subsection{Unequal truncation lengths}
Here $\nu$ denotes again the generators of the graded action. Put
\[
 P=\prod_i\nu_{i0}^{H_i}\nu_{i1}^{pJ_i},\qquad
 \varrho(U_i)=a_i+d_i,\qquad\varrho(W_i)=b_i,\qquad
 (a_i,b_i)=(\nu_{i0},\nu_{i1}).
\]
The respective grade increments of $a_i,b_i,d_i$ are $(1,0),(0,1),(0,p)$ by \path{Lift.lead}, \path{integralIdentityMem} and \path{a.hMulEqAdd_2} after merging grades as above. We use the notation of \path{GeneralPosition/Kernel} (lines 70--79) for this shift property. All commute. For an input of grade $t$ write $r=t_{i0},s=t_{i1}$ in pair $i$. Apply the product over $i$ of the following operator-valued polynomials to the input, and extend by summing over the finite grade projections to obtain $\mathcal D$:
\begin{equation}\label{eq:H5a-D}
 \sum_{k=0}^{r}(-1)^k\binom rk U_i^{r-k}W_i^{s+pk}
       a_i^{H_i-r} b_i^{pJ_i-s-pk}d_i^k .
\end{equation}
Take the factor to be zero for $r>H_i$ and omit every term with $s+pk>pJ_i$. Coefficients belong to the given endomorphism subalgebra since we used only the projections, given operators and finite sums and products. Applying any fixed linear functional to the coefficients of $\mathcal D(v)$ gives $D_v$.

Let $\mathcal I$ be the monomial ideal supported on exponents with
$\alpha_{i0}+\alpha_{i1}/p>H_i$ or $\alpha_{i1}>pJ_i$ for at least one $i$. Then
\begin{equation}\label{eq:H5a-module}
 D_{\varrho(R)v}\equiv R D_v\pmod{\mathcal I}
\end{equation}
for every operator polynomial $R$. For $b_i$ increasing $s$ by one is multiplication by $W_i$ with out-of-range terms removed. For $a_i+d_i$, the terms from $r+1$ and from $s+p$ combine by $\binom{r+1}k-\binom r{k-1}=\binom rk$ to give multiplication by $U_i$. If $r\ge H_i$ all surviving terms in this step have degree $>H_i$ in this pair. Shifts outside the actual grading give zero on that projection, hence also in the corresponding product. Induction using the ideal property proves the congruence. Each term of \eqref{eq:H5a-D} has pair degree exactly $r+s/p$ and first exponent at most $r$.

\begin{lemma}\label{lem:H5a-short}
Suppose $H$ consists of grades with $t_{i0}\le H_i$ and $t_{i1}\le pJ_i$ for every $i$. If $V\le A(H)$ and
$[U^{t_0}W^{t_1}]\mathcal D|_V=0$ for every $t\in H$, then
\[
 r'V\le r'(A(H)\wedge\ker P).
\]
\end{lemma}
\begin{proof}
Order the active grades of $H$ by increasing sum of raw integer indices. For the least remaining $t$ the specified coefficient comes only from grade $t$ with every $k=0$: any positive $k$ increases the raw sum by $(p-1)k$. Thus $\prod_i a_i^{H_i-r_i}b_i^{pJ_i-s_i}$ kills that projection of $V$, where $r_i=t_{i0},s_i=t_{i1}$. Multiplication by $\prod_i a_i^{r_i}b_i^{s_i}$ puts the projection in $\ker P$. Apply the image-kernel rank formula to this projection and continue on its kernel. Since $P$ shifts all grades by the same vector, its kernel decomposes over the grades. Summing the inequalities proves the claim.
\end{proof}

\subsection{Ordinary tests and annihilators of large weight}
Call an ordinary polynomial admissible if each monomial has total degree $<L_0$, pair degrees at most $H_i$, and second exponents $j_i$ with $j_i+1\le J_i$. For the specific $\pi_{L_0}$, the ideal $\mathcal I$ annihilates all admissible polynomials. Indeed a nonzero pairing with a monomial containing $X_{i0}^mX_{i1}^j$ requires
\begin{equation}\label{eq:H5a-block}
 \alpha_{i0}+\alpha_{i1}/p=m/p+j,\qquad
 \alpha_{i0}\ge\lfloor m/p\rfloor .
\end{equation}
The first requirement is homogeneity. For the second, if the current polynomial is divisible by $r^{pM}$ with $r=X_{i0}$, Witt translation replaces this factor by $(r^p+\delta_0^p)^M$ in characteristic $p$. The other factor expands with nonnegative exponents. The generator $W_i$ reads only the linear $\delta_0$ coefficient, preserving $r^{pM}$; $U_i$ reads a linear combination of the $\delta_0^p$ and $\delta_1$ coefficients, preserving at least $r^{p\max(0,M-1)}$. Other pairs leave this power alone. Starting with $M=\lfloor m/p\rfloor$, a nonzero constant term therefore needs at least $M$ uses of $U_i$. Hence $\alpha_{i1}/p\le j+m/p-\lfloor m/p\rfloor<j+1\le J_i$, and the first equality excludes the other ideal condition. Pairing need not be diagonal in individual slots.

With $d_i=\alpha_{i0}+\alpha_{i1}/p$ now denoting pair degree, set
\[
 W(\alpha)=\sum_i(w_{i0}\alpha_{i0}+w_{i1}\alpha_{i1}/p)
 =\tfrac12\sum_i(\tau_i d_i+\alpha_{i1}/p),\qquad
 a_\pm=(1/h+(10\pm1)e)N .
\]
In the forward action, the grade weight increases by at least the operator weight: the correction replaces a first shift by $p$ second shifts of no smaller weight. In the reverse reading \eqref{eq:H5a-D}, each output monomial has $W(\alpha)\ge w\cdot\lhat$ since the first exponent only decreases at fixed pair degree. For $\pi_{3N}$ we have $3N\le45\sigma<p$. Degrees $\sum d_i\ge3N$ already have weight at least $a_+$, by $W\ge\sum d_i/(2h)$ and the row bound $2(1+11he)<2.22$.

Fix pair degrees $d_i=m_i+r_i$ with $m_i=\lfloor d_i\rfloor$. Index ordinary monomials by the second exponents $0\le j_i\le m_i$, the first being $p(d_i-j_i)$; index operators by $k_i=\alpha_{i1}/p-r_i$ in the same range. Equation~\eqref{eq:H5a-block} forces $k_i\le j_i$. Each multidegree block is square and invertible by perfection and orthogonality of distinct blocks. Ordering both sides by increasing sum of indices gives a triangular matrix, diagonal within each fixed sum, with all diagonal entries nonzero.

Consequently if an ordinary polynomial of degree $<3N$ annihilates every operator of weight $\ge a_+$, each of its monomials satisfies
\begin{equation}\label{eq:H5a-ann}
 \tfrac12\sum_i(\tau_i d_i+j_i+r_i)<a_+,\qquad
 \sum_i(\tau_i d_i+j_i)<2a_+ .
\end{equation}
Otherwise take a violating nonzero term of maximal $\sum j_i$ within its multidegree. The operator $k_i=j_i$ has weight at least $a_+$; every other possible contribution must be coordinatewise at least as large and strictly larger somewhere, hence also violating. Only the nonzero diagonal term remains, a contradiction. Conversely for a nonzero pairing the bound $k_i\le j_i$ gives
$W(\alpha)<(\tau\cdot d+\sum_i j_i+4)/2$.
Thus the finite pairing controls the full quotient by the weight ideal at $a_+$, and the admissible tests at $L_0$ give the coefficient criterion of Lemma~\ref{lem:H5a-short} whenever they separate the required coefficients. Both comparisons use the same frame and apply for each assigned pair at its own row parameters.
\endgroup
\section{Interpolation on two graphs and the height bounds}\label{sec:H5b}
\begingroup
\newcommand{\hrel}{\operatorname{rel}}
\newcommand{\htau}{d_{\tau}}
\newcommand{\hdeg}{\operatorname{deg}}
\newcommand{\hlo}{\operatorname{lo}}
\newcommand{\hK}{K_{\rm num}}
\newcommand{\hvv}{\boldsymbol h}
\newcommand{\hth}{\widehat t}
\newcommand{\hwt}{\operatorname{wt}}
\newcommand{\hb}{\mathcal B}
\newcommand{\hO}{\mathfrak O}
We use the words, lifts, grading and pairing of Section~\ref{sec:H5a}.
All estimates for a given key use one prime, frame and system of levels as in
Section~\ref{sec:H4}. We write $\hK=2^{157}$ to distinguish the numerical
bound from the sink $K$, and $F_*=2^{297}$. The scalar estimates used below
are determined before choosing the prime; their finite verification is given
at the end of the section. Write $\hvv,\hvv'$ for the lower slot vectors,
to distinguish them from $h=2A\ell$.

\subsection{Upper estimate on each graph}
First use boxes of width $d=\Delta/128$. For a lower corner $a$ put
\[
 c'=\sum_\beta a_\beta-D_\Sigma\in[-16\Delta-2\epsilon\sigma-8d,8\Delta+2\epsilon\sigma].
\]
Split on all actual $m$ levels as well as the grid. In every contributing
block the source passes all lower $m$ tests, hence so does the sink. A sink
upper face reached is absorbed by $\hO$. In the remaining blocks relax the
source lower vector to $\hvv$ and retain the three projections $J$ given
by all slots, $I_v$, $I_w$, at the same point $z$. Use the extreme values of
the complementary $m$ coordinates to replace mixed leaves by pure ones.
The resulting relative rank can be bounded above on the entire grid box,
since the contributions from the other blocks are nonnegative and additive.
Only the $W$ cutoff and the common bottom outside the box remain in $\hO$.

For a projection of budget $b_J$ with actual upward displacement
$\epsilon_J$, write
\[
 T_J=((1-e)b_J-e)N+c'-\epsilon_J-\sum_J h_\beta .
\]
The pure threshold is $\sum_J(a_\beta-h_\beta)$ minus the allowance, which
is $T_J+(8-|J|)d$ for the upper enclosure of the source and $T_J$ for the
lower enclosure of a graph leaf (with its own parameters).
Take the set $\mathcal H$ of grades satisfying all three source inequalities
\[
 \sum_J(\hth_\beta-d+6)\le T_J+(8-|J|)d .
\]
For the intersection of the three pure leaves the canonical preimage pulls
back by the same movement, fixing the local $M,B$. Thus the quotient rank is
the mass on $G$ satisfying the three lower bounds simultaneously. Tighten
each by $9|J|$. The second support inclusion puts the resulting origin cell
in $A(\mathcal H)$; conversely $f_z A(\mathcal H)$ is in the lift of the
intersection by the point inclusion. Indeed the canonical preimages preserve
this meet by distributivity at the origin and the common movement. Joining
the lifted cutoff costs at most $2\eta$, and returning to relative rank costs
at most $\eta$. Including the lift error, the loss is at most
\[
 9(8+6+6)\cdot .4/\sigma+4\eta<100/\sigma
\]
once per graph and whole box. It remains to place $f_z A(\mathcal H)$ in
the lifted graph sink. Since
$\sum_J\hth_\beta\le ((1-e)b_J-e)N+8\Delta+2\epsilon\sigma+8d$,
the three sums are respectively $<17eN,6.5eN,8eN$.
For the two graph projections the graph allowance minus the source allowance
exceeds $c=x_i eL_0$ ($x_v=x,\ x_w=y$): the excess over $c$ is at least
$.03eL_0-\epsilon\sigma-(8-|J|)d>0$.

Fix $t\in\mathcal H$ and put $s_t=\tau\cdot\hth\le(6.5+8/102)eN$
(replace $102$ by $78$ in batch Y). Here $\tau$ is repeated on both
slots. Write $\htau=\sum_i\tau_i d_i$ for weighted pair degree, distinct
from the operator weight $W$. Use the linear span $\hb_t$ of operator
monomials satisfying at least one of
\[
 W\ge a_+,\qquad \htau\ge H_0-s_t+3.2eN,\qquad
 \htau\le H_0-s_t-3.2eN .
\]
No ideal property of this span is needed. On $A_t$ the first class maps
into the lifted cutoff by monotonicity of $W$ and
$8(d+3)+\epsilon\sigma<eN$. Pair totals translate exactly in the other
two classes. The support relation
$v_\beta\in\hth_{\rm new,\beta}+h_\beta+[-d-3,3]$ puts the high class in
$\hdeg$, since
\[
 \tau\cdot v\ge H_0+3.2eN-4(d+3)>\gamma L_0+.08eN+\epsilon\sigma .
\]
For the low class use $\sum m\ge D_\Sigma-16\Delta-2\epsilon\sigma-8d$.
The upper displacement in $\tau\cdot v$ is at most $4(\epsilon\sigma+3)$,
and the actual $\hlo$ threshold costs another $\epsilon\sigma$.
Thus $1.1eN+16\Delta+8d+7\epsilon\sigma+12<3.2eN$ puts this class in $\hlo$.

In the finite pairing at $3N$ we take the operator algebra modulo the
ideal spanned by monomials with $\sum_i d_i\ge3N$ and use ordinary
polynomials of degree $<3N$ on the other side. The triangular rule of
Section~\ref{sec:H5a} restricts every monomial of an ordinary polynomial
annihilating $\hb_t$ to
\begin{equation}\label{H5b:band}
 H_0-s_t-3.2eN<\htau<H_0-s_t+3.2eN,\qquad
 \htau+\sum_i j_i<2a_+ ,
\end{equation}
where $j_i$ is the exponent of the second variable of pair $i$.
Let $D_I(c)$ span the operator monomials of total degree at most $c$
on the three active pairs $I$; the other pair is unrestricted. Annihilating
also $E_*(y)D_I(c)$ at each point of the grid below means point order $>c$
on $I$, by translation and invertibility of each multihomogeneous pairing
block. In particular this condition concerns all coefficients in the inactive
variables. We prove that these orders force vanishing at $z$.

\subsection{A one-pair multiplicity bound}
Work over an algebraic closure in characteristic $p$. For a Witt pair
$R=(r,r_1)$ with $r\ne0$ put $\zeta=r_1/r^p$. Order at a point means
least degree in the Witt increments of weights $1/p,1$.
\begin{lemma}\label{H5b:one}
Let $F=\sum a_{ij} r^i\zeta^j\ne0$ with integral $i$ in an interval of
length $pU$ and $0\le j\le V<p$. At $T\le p$ points with distinct nonzero
first coordinates the sum $S_F$ of its orders satisfies
\[
 S_F^2\le (U+V)S_F+2TUV .
\]
\end{lemma}
\begin{proof}
Multiplying by a power of $r$ does not change these orders and allows us
to take a polynomial of degree at most $pU$ in $r$. Factor it into
irreducibles with multiplicities. Orders add since the lowest weighted
forms multiply. For one factor $f$ let its bidegree be $(pu,v)$.
If $v=0$, ordinary univariate multiplicities give $S_f\le u$.
Otherwise use the derivation
\[
 \mathcal E=r\partial_r-\partial_\zeta
   =r(\partial_r-r^{p-1}\partial_{r_1})
\]
in the two systems of coordinates. Indeed at $(a,a_1)$ we have
$r=a+\delta_0$ and
$r_1=a_1+\delta_1-\sum_{k=1}^{p-1}\frac1p\binom pk a^{p-k}\delta_0^k$
with the integral coefficients reduced modulo $p$.
Differentiating the carry polynomial shows that the parenthesized
operator becomes $\partial_{\delta_0}-\delta_0^{p-1}\partial_{\delta_1}$,
so the loss in order is at most $1/p$. The commuting summands and the
prime-field eigenvalues of $r\partial_r$ give
$\mathcal E^p-\mathcal E=\partial_\zeta$, since $\partial_\zeta^p=0$.
If $f\mid\mathcal E f$, the bidegree bound gives $\mathcal E f=\lambda f$
for a scalar. Then $\partial_\zeta f=(\lambda^p-\lambda)f$ is impossible
for $0<v<p$. Thus $f,\mathcal E f$ are coprime.

For an integer $l>0$ let their $l$th powers have bidegrees
$(a,b),(a',b')$. In a sufficiently large rectangle of degrees $(P,Q)$
the intersection of the spaces of multiples consists of multiples of the
product. The codimension of the sum is therefore
\[
 \begin{aligned}
 &(P+1)(Q+1)-(P-a+1)(Q-b+1)-(P-a'+1)(Q-b'+1)\\
 &\hspace{15mm}+(P-a-a'+1)(Q-b-b'+1)=ab'+a'b\le2l^2puv .
 \end{aligned}
\]
At point $i$ let the two original orders be $m_i,m_i'$. The local space
below weight $L$ has dimension $pL^2/2+O_p(L+1)$ by summing over the
second exponent. At $L=l(m_i+m_i')$ the two multiple spaces contribute
at most the dimensions below $lm_i'$ and $lm_i$, respectively, leaving
at least $pl^2m_i m_i'+O_{p,f}(l+1)$ dimensions. These local truncations
are jointly covered: $r$ is locally invertible, and $r_1=r^p\zeta$
and inverse Witt translation recover the increments polynomially. Use
the Chinese remainder theorem on sufficiently high powers of the distinct
$r-a$ to separate the points. Enlarge the rectangle for each $l$ before
letting $l$ tend to infinity. Comparison and Cauchy's inequality give
\[
 \sum_i m_i(m_i-1/p)\le2uv,\qquad
 S_f^2\le(T/p)S_f+2Tuv\le(u+v)S_f+2Tuv
\]
since now $v\ge1$.
In both cases the positive root bounds $S_f$ by
$(u+v)/2+\sqrt{(u+v)^2/4+2Tuv}$.
Choose $a_1',a_2'>0$ with sum $2+8T$ and product $1$. The radicand is
$(u+a_1'v)(u+a_2'v)/4$; summing by Cauchy's inequality and using
$\sum u\le U,\ \sum v\le V$ proves the assertion.
\end{proof}

\subsection{The Cartesian grids}
Use the following polynomial maps of length-two Witt vectors; $d_X$
is a degree parameter, not the box width. Here $u=(-1)^{n+1}$ and
$s$ denotes the sign in the equation.
\[
\begin{array}{c|cccc|c}
 &S&T&V&Z&d_X\\\hline
 v&R&0&R^{h/2}X&R^h(4u+4X^2)&2\\
 w&R&R^\ell X&0&5R^hX^{2B}(X^{A-B}+s)^2&2A
\end{array}
\]
With $G=A-B$, reduced base $w=x_{\rm base}^{d_0}$,
$U_f=F_n/2$, $V_f$ half the Lucas number and
$l=l_q=1+\lceil(H_f+10)/(h\log q)\rceil$ as in Section~\ref{sec:H4}, the target is
\[
 (S,T,V,Z)=(q^{-l},wq^{-\ell l},V_f q^{-hl/2},20U_f^2 q^{-hl}).
\]
At $R=S$ the first projection is obtained with $X=V_f$ since
$V_f^2+u=5U_f^2$; the second with $X=w$ since $2U_f=w^B(w^G+s)$.
Only the active pairs have to agree. In particular the two graph
relations are $Z=4(V^2+uS^h)$ and $Z=5T^{2B}(T^G+sS^{\ell G})^2$.

We check the size and unit conventions of Sections~\ref{sec:H3}
and~\ref{sec:H4}. Write $R_*$ for the scale there, not a Witt input.
As $\lambda_q=m_q\log q\ge J/M-J/R_*^{60}$ and
$n_i=\lceil M\tau_i\rceil+1\le M+1$, we have $n_i\lambda_q\ge\tau_iJ$
by $M(M+1)<R_*^{60}$. Thus $q^{m_q n_i}$ clears each denominator, whose
logarithm is at most $(\tau_i-2^{-157})J$. Before clearing denominators
the absolute values are at most one by $hl\log q\ge H_f+10$,
$20U_f^2\le4\exp H_f,\ V_f\le\exp(H_f/2),\ 2A\log w\le H_f+4$.
For integer grid inputs at most $2^{92}$ the displayed maps give
\[
 \log\max(1,|y_i|)\le(92(h+2A)+20)\log2
 \le(92\cdot5530+20)\cdot .694<480000
 <.94\cdot2^{20}<J/2^{\mathcal N-20}\le J/M^2 ,
\]
using $h\le2800,\ A\le1365,\ M^3\le2^{4L-32}$. This includes zero
and negative values. The target uses the general movement, the grid
the small-point one.

The true columns in each pair in the exact frame already incorporate
the common unit $q^{m_q n_i}$ once. We therefore read the unscaled
rational coordinates modulo $p^2$ using a common integer representative
for both slots. Integer $a$ maps to
$(a\bmod p,(a-a^p)/p\bmod p)$ by the two addition and multiplication
formulas, so $p^2$ maps to zero but $p$ does not. Since $p\ne q$,
$S$ has nonzero first coordinate and the rational operations agree with
Witt evaluation. Equivalently in an unscaled frame one would compose
upper restrictions with the unit and lower test polynomials with its
inverse: $(r,r_1)\mapsto(ar,a^p r_1+b r^p)$, $a\ne0$, preserves pair
degree, cannot increase the second exponent or decrease the number
of complete first blocks, and intertwines translations. The two
conventions must not be combined.

Put
\[
 U_R=6.4heN,\quad U_X=d_X(H_0+3.2eN),\quad
 b_+=2a_+-H_0+\begin{cases}9.81eN&\text{in Y},\\9.8eN&\text{otherwise}.\end{cases}
\]
On each axis $i=R,X$ take the integers $1,\ldots,T_i$ with
\begin{equation}\label{H5b:grid}
 T_i=\left\lceil\frac{4((U_i+b_+)c+U_i b_+)}{c^2}\right\rceil<2^{92}<p .
\end{equation}
Count the full product even if images coincide. Dividing
$U_i,b_+,c$ by $N$ together does not change the ceiling.

In \eqref{H5b:band} fix a monomial of the inactive pair and take its
coefficient. Active weighted degree varies over an interval of length
$6.4eN$. Put $R=(r,r^p\zeta), X=(x,x^p\xi)$. The two output slots of
pair $i$ have radial exponents $h\tau_i,ph\tau_i$ and transverse
exponents at most $d_X\tau_i,pd_X\tau_i$, respectively. This follows
termwise from the maps, since the product second slot is
$a_0^p b_1+b_0^p a_1$ and the addition carry is homogeneous of degree $p$
in first slots. Thus the $r,x$ widths are at most $pU_R,pU_X$.
Each second slot is at most linear jointly in $\zeta,\xi$, so their
joint degree is at most $\sum j_i<2a_+-\htau\le b_+<p$ by the bound
on $s_t$.

Suppose a substituted coefficient is nonzero. Take its largest $\zeta$
exponent $j_*$ and a nonzero coefficient of some $r^i\zeta^{j_*}$.
In $X$ its $\xi$ degree is at most $b_+-j_*$. By Lemma~\ref{H5b:one}
and $\sqrt{a+b}\le\sqrt a+\sqrt b$ some $X$ grid point has a nonzero
increment term of order at most
$(U_X+b_+)/T_X+\sqrt{2U_X(b_+-j_*)/T_X}$.
Take that increment coefficient in the entire substitution: it is
nonzero by the selected term, and its radial width and $\zeta$ degree
are at most $pU_R,j_*$. Applying the lemma again gives a joint nonzero
term at one grid point. Cauchy's inequality bounds its order by
\begin{equation}\label{H5b:gridorder}
 J_1+\sqrt{2b_+(U_R/T_R+U_X/T_X)}<c,\qquad
 J_1=\sum_{i=R,X}(U_i+b_+)/T_i .
\end{equation}
Indeed \eqref{H5b:grid} gives $0<J_1\le c/2$ and
$2b_+\sum U_i/T_i\le c^2-2cJ_1<(c-J_1)^2$.

An active order $>c$ at every point persists in each coefficient,
since translation of the inactive variables is invertible. It also
persists after substitution: the Witt difference of any polynomial
value and its value at zero increments belongs to the ideal of
the input increment vectors, by expansion in the Witt ring. Multiplying
an increment by any vector gives weights at least $1/p,1$ in its two
slots, and the addition carries preserve the bounds. This contradicts
\eqref{H5b:gridorder}. Thus substitution vanishes identically, giving
vanishing at the target by $X=V/S^{h/2}$ or $T/S^\ell$.

Apply the double annihilator in this finite pairing and take inverse
images under the quotient map. Then $E_*(z)$ belongs to
$\hb_t+\sum_y E_*(y)D_I(c)$: the kernel when lifting from the truncation
already belongs to $\hb_t$, since degree $\ge3N$ implies $W\ge a_+$.
On $A_t$ each monomial of $D_I(c)$ increases total active degree by at
most $c$, including correction terms since the active sets use whole
pairs. The resulting support meets the graph allowance, and applying
$f_y$ next gives the required point inclusion. The other summands
were put in the same graph sink above. The decomposition may depend
on $t$ but the sink does not, so no further loss per grade occurs.

The seven individual windows meet at most $128\cdot150m_0+300$ or
$128\cdot400m_0+300$ intervals each, and the total window leaves at
most $3400$ choices on the eighth axis. Their product is $<2^{310}$.
Thus the relative rank per graph is $<1/(\hK F_*)$.
For the double graph use
$\hrel(X,P\wedge Q)\le\hrel(X,P)+\hrel(X,Q)$.
At the arithmetic level $S^0\le Y_i,\ S^0\le M_a$ already imply
$S=S^0\vee\hO\le(M_a\wedge Y_i)\vee\hO=T_i$ for the three single-slot
targets, giving zero relative rank. This uses identical arithmetic
levels, not inclusion of the oppositely displaced exact leaves.
We retain their transfer costs as upper bounds.

\subsection{Lower estimate: the common support}
Now $d=\Delta/16$. Start all eight grids at $f_\beta\sigma$, including
the second $S$ slot. Require the sum of the fine indices to be
$16\cdot770m_0+j$ with $-256\le j\le120$. Indeed $c'=jd$ and $j+8\le128$,
so these whole boxes fit the nominal windows and hence their outward
enclosures. Set
\[
 \lambda=100(120-j),\quad H=13184,\qquad \rho'=eN/H=\Delta/1600 .
\]
For positive integers $n_\beta$ denote the four pair sums temporarily
by $S,T,V,Z$. Use the supports
\begin{equation}\label{H5b:shape}
 \begin{aligned}
 S+V+Z&\le81400-\lambda,& S+T+Z&\le101900-\lambda,\\
 n_v&\le31800-\lambda,&n_{z_0}&\le22800-\lambda,&
 V+2Z&\le73000 .
 \end{aligned}
\end{equation}
The first $T$ slot is covered by the second graph bound. The total is
at most $183300-2\lambda\le183300-\lambda$. Set
\[
 l_\beta=(n_\beta-1)\rho'+h_\beta'-h_\beta,\qquad
 b_\beta=n_\beta\rho'+h_\beta'-h_\beta,\qquad
 d+3+l_\beta\le\hth_\beta<d+3+b_\beta .
\]
Take $\mathcal H$ to be the union of these supports in the box.
For each source projection $I$ of size $k$,
\[
 \sum_I(\hth_\beta-d+6)+\epsilon_I+\sum_I h_\beta
 \le\rho'\sum_I n_\beta+9k+(k+1)\epsilon\sigma .
\]
For the six triples $(m,k,100b/e)$
\[
 (81400,6,640),\ (101900,6,796),\ (31800,1,255),\ (22800,1,186),\ (101900,1,800),\ (183300,8,1600)
\]
we have
\[
 m/H+(k+1)\cdot .018+2^{-880}<(1-e)b/e-1+12000/H
\]
even for $e=3600/2^{28}$. Since $d=100\rho'$, these are precisely
sufficient for the six lower enclosures with $c'=jd$. The supports
retain $\hvv'$ and use a single target movement.

In units of $eN$ the total degree is $<14.25$, the pair degrees are
$<6.25$ for $S,V,Z$ and $<7.80$ for $T$, and the weighted degree is
$<3(1-e)$. For the first bounds add $k(d+3+\epsilon\sigma)$ to the
corresponding integer bound times $\rho'$. For the last use
$V/2+Z\le36500$ and add $3(d+3+\epsilon\sigma)$ and the contributions
of $S,T$. For $A\ge61$ these are at most $14.25eN/122$; for $A\le60$
in X or Y use $(6.25/312+7.80/78)eN$.

For a sink point use the upper enclosure: subtracting
$\sum_{I^c}(a_\beta+d)$ from the mixed threshold gives by point support
$\sum_I\hth_\beta\le((1-e)b-e)N+c'+8d<bL_0$, since $8\Delta<eN$.
For a first slot the operator first exponent cannot increase in passing
from the grade to the paired operator. Form $\widehat K$ with the original
brackets, lifting the five additional terms and $\hO$ directly.
By reverse support $v-h\le y\le v-h+d$ slotwise and
$|y_\beta-\hth_\beta|\le3$, so
$\hth_\beta-d-3\le v_\beta\le\hth_\beta+\epsilon\sigma+3$.
Consequently the active grades of $\hO$ in the quotient have $W\ge a_-$
by $8(\epsilon\sigma+3)<eN$. The $\hdeg$ term has
$\tau\cdot\hth\ge\gamma L_0+.08eN-(3+2/h+1/A)(\epsilon\sigma+3)>\gamma L_0$.
For $\hlo$ one has
\[
 \tau\cdot\hth\le H_0-1.1eN+8\Delta+2\epsilon\sigma+4(d+3)<H_0-.01eN ,
\]
since the added amount divided by $eN$ is at most
$8.25/8.24+.036+12/(eN)<1.09$. This includes the displacement of the
total upper face. The remaining three terms lose at most
$2(\epsilon\sigma+3)$ each from their nominal lower bounds. These are
origin cell bounds; $\hlo$ has not been translated to the target.

\subsection{An auxiliary polynomial with two centers}
In the Witt variable $(y,w')=Z/S^h-4u$ use centers $a=0,-4u$,
the latter denoting the Witt integer with that first slot. The local
coordinates are $y-a,w'-s_a(y)$, with $s_a$ given by translation of
$(y-a,0)$ by the center. Differentiating the carry gives
$s_a'(y)=(y-a)^{p-1}-y^{p-1}$.
For the coefficient of local second power $i\le2D$ prescribe divisibility
by $(y-a)^{n_{ai}}$, where
\[
 n_{0i}=\lceil p(D-i/2)\rceil,\qquad
 n_{-4u,i}=\max\{n_{0i},
 \lceil p(D+Dt_{\rm loc}/(2B)-(1-1/(2B))i)\rceil\}.
\]
These orders are nonincreasing with consecutive drops at most $p$,
and both vanish for $i=2D$ by $t_{\rm loc}\le2(B-1)$.

\begin{lemma}\label{H5b:centers}
There is a polynomial satisfying these conditions of second degree
at most $2D$ and weight at most $pB_0$ for weights $(h,(h+1)p)$,
whose specialization at the target first coordinate is identically $1$.
\end{lemma}
\begin{proof}
For each truncation $0\le i\le j\le2D$ form the module over $k[y]$,
$k=\overline{\mathbb F}_p$. In row $i$ take leading coefficient
$\prod_a(y-a)^{n_{ai}}$ at $(w')^i$ and solve for lower coefficients
in descending order by the Chinese remainder theorem at the two centers.
Indeed at each step the local coefficient is the unknown coefficient plus
known higher contributions. Subtraction of multiples of these rows,
starting at the highest power, proves they are a basis. Their determinant
is the product of the prescribed leading coefficients.

Break weight ties by the larger second exponent. When two leading
positions agree, cancel the larger leading monomial using a scalar
times a power of $y$ times the other row. The sum of the ordinal
positions in the ordered list of monomials decreases, so the operation
terminates with distinct leading positions. No maximum leading term can
then cancel in a polynomial combination. In the determinant the product
of the leading terms gives the highest weight: replacing one by an
equal-weight term of smaller position would decrease the sum of positions.
The mean row weight is thus
\[
 \mu_j=\frac{h\sum_{a,i\le j} n_{ai}+(h+1)p\,j(j+1)/2}{j+1}.
\]
Choose $j$ minimizing $\mu_j$. The operator
$y(y+4u)\mathcal D$ with
$\mathcal D=\partial_y-y^{p-1}\partial_{w'}$ preserves this module:
differentiation of a coefficient loses at most one order, and lowering
the second power brings a factor $-(y-a)^{p-1}$ before multiplication
by $y(y+4u)$. The weight increases by at most $h$.
If the sorted row weights have a gap $>h$, the span of rows below it
over $k(y)$ is therefore stable under $\mathcal D$, by noncancellation
and the product rule. In characteristic $p$, $\mathcal D^p$ is a derivation
and equals $\partial_{w'}$ by checking $y,w'$ (pairing inverses gives
$(p-1)!=-1$ in the field). If $r$ is the largest second degree in the stable span, take an element
of degree $r$. Its successive $w'$-derivatives through order $r$ have
degrees $r,r-1,\ldots,0$ with nonzero leading coefficients since $r\le j<p$.
Hence the span is the entire segment of second degree $\le r$, with $r<j$
because the span is proper. Its intersection with the module is generated
over $k[y]$ by just the rows below the gap, by uniqueness in the basis.
These $r+1$ rows have distinct leading positions, necessarily $0,\ldots,r$.
The determinant computation for this shorter truncated module gives their
mean as $\mu_r$, strictly below $\mu_j$ by the gap, contradicting minimality. The maximum row weight is thus $\le\mu_j+jh/2
\le\mu_{2D}+Dh$.

Before ceilings the second center adds, after division by $p$,
at most $\sum_{i\ge0}(r_b-(b-1)i/(2b))_+
\le r_b+r_b^2 b/(b-1)$ by the first ordinate and triangular area.
The base sum at both centers divided by $2D+1$ is $D$ after division by
$p$. Ceilings and the gap allowance cost at most $h(D+2)$ together;
as $p>\hK$ the stated $B_0$ suffices.
Finally $y_*,y_*+4u$ at the target are the images of $4V_f^2,20U_f^2$,
both nonzero by $p\nmid q\cdot10V_f w(w^G+s)$.
The determinant is a unit at $y_*$, so a constant linear combination
specializes to $1$.
\end{proof}

Multiply after substitution by $S_0^{pB_0}$. For a numerator $R$
the first quotient slot is $R_0/S_0^h$ and the second is
$R_1S_0^{-hp}-hR_0^p S_1 S_0^{-(h+1)p}$. Thus the multiplier clears
denominators at either center; shifting centers adds only first-variable
carry terms of no larger weight. With ordinary degrees $d_i$ in each
pair (weights $1/p,1$), define
\[
 d_\diamond=d_S+\ell d_T+(h/2)d_V+h d_Z=h\htau .
\]
The cleared terms have $d_\diamond=B_0$ and both graph relations are
homogeneous for this grading. Raise the cleared polynomial to
$j_*=\lfloor\alpha_0L_0/B_0\rfloor$ to obtain $A^\natural$, nonzero at the
target. To distinguish the auxiliary multiplicity from the Fibonacci
index write $n'=Dj_*$. Put
\[
 C_i=c_i L_0,\quad k_i=\lfloor pC_i\rfloor+1\quad(i=v,w),\qquad
 D_i^{\rm cut}=(g_i+\theta_i)L_0\quad(i=v,t,z).
\]
All terms below before multiplication by the final test factor have
$d_\diamond=B_0j_*\le\alpha_0 L_0$, which also bounds ordinary degree.
The total exponent of second variables is at most $2n'\le L_0/h$,
since a second slot contributes at most one second variable and
$2D\alpha\le1/h$. Neither clearing, shifting, substituting the graphs
nor the first-variable divisions below increase this bound.

\subsection{Separated vanishing conditions}
Use Witt arithmetic in
\[
 \Delta_v=Z-4u S^h-4V^2,\quad Y=T^G+sS^{\ell G},
 \quad Q=5T^{2B}Y^2,\quad \Delta_w=Z-Q .
\]
On the corresponding graph the slots of each difference have orders
at least $1/p,1$ by the ideal argument above. Charge a product of these
slots the score $m$ equal to its first exponent divided by $p$ plus its
second exponent. Witt addition carries have total first degree $p$.
Let $R_v$ be remainder in $S_0$ modulo $f=\Delta_{v,0}^{k_v}$. The
leading coefficient is a nonzero constant; the replacement preserves
$d_\diamond$ and introduces no second variable. Set
$A^\sharp=R_v(A^\natural)$. Its target value is unchanged, it has no $T$
and $\deg_{S_0}A^\sharp<hk_v$.

At the first center write the numerator as $4V^2\boxplus\Delta_v$.
For a term of first and second exponents $r,i$ the center condition
gives $2r/p+i\ge2n'$ by addition over factors. Replacing a second
slot by $p$ first slots in clearing denominators only increases the
left side. The explicit $V_0$ exponent divided by $p$ is at least
$2r/p+i-2m$: the second slot of $4V^2$ contains $V_0^p$ as a factor,
and the first-slot carry gives the same bound. Thus for $m\le C_v$
its floor is $>D_v^{\rm cut}$, since $2D+1<.02eL_0$ covers the losses from
$j_*$ and the floor. Let $B_v$ be the sum of all terms for which this
floor exceeds $D_v^{\rm cut}$. The remaining terms have graph order $>C_v$.
Then $R_v(B_v)$ retains these explicit factors and
\[
 A^\sharp-R_v(B_v)\equiv A^\natural-B_v\pmod f .
\]
The difference still has graph order $>C_v$, since $k_v/p>C_v$.
Both parts have first $S$ exponent $<hk_v$.

At the other center expand $A^\natural$ before taking $R_v$.
In each term retain a factor $Z_0^r Z_1^i$ satisfying
\begin{equation}\label{H5b:retain}
 2r/p+i\ge2n',\qquad
 2Br/p+(2B-1)i\ge(2B+t_{\rm loc})n',\qquad
 r/p+i\le\alpha_0 L_0/h .
\end{equation}
Indeed the first two inequalities add the second-center conditions,
and trading $Z_1$ for $Z_0^p$ in clearing the quotient preserves or
improves both; the last follows from $d_\diamond$. Keep this factor
outside $R_v$; additional $Z$ factors produced by division need not be
substituted. The remaining part has no $T$ and first $S$ degree $<hk_v$.

For the two triple meets we need, separately for $o=t,z$, an equality
\[
 A^\sharp=F_o+F_w+F_v
\]
with the specified explicit first-slot order for $o$ and the two graph
orders. We first expand all branches, retaining the terms of high order.
A first slot $Q_0$ supplies exponents $2B,2$ of $T_0,Y_0$;
$Q_1$ supplies at least $(2B-1)p,p$, by Witt multiplication.
In $Z=Q\boxplus\Delta_w$ these bounds account for carries too: a
second-slot carry with $a$ difference first factors has $p-a$ copies
of $Q_0$ and adds $a/p$ to the score.

For $o=t$, substitute retained factors one at a time, stopping a branch
as high immediately when the score $m>C_w$. Otherwise stop it as low
when the explicit $T_0$ exponent divided by $p$ reaches $D_t^{\rm cut}+1$.
At full substitution this exponent divided by $p$ is at least
\[
 2Br/p+(2B-1)i-2Bm\ge (2B+t_{\rm loc})n'-2BC_w
 \quad(m\le C_w),
\]
which suffices since $3\cdot1365D+1<.02eL_0$.
For $o=z$, substitute only the retained second factors at first, again
stopping at the first crossing. In an uncrossed branch the explicit
$T_0,Y_0$ exponents are at least $p((2B-1)i-2Bm),p(i-2m)$.
Thus one can extract $d'=\max(0,\lfloor i/2-m\rfloor)$ copies of
$Q_0^p$ (the scalar $5$ is invertible). Replace these individually by
$Z_0^p-\Delta_{w,0}^p$, stopping on first crossing and leaving later
factors intact. If the extra score is $l$ and the branch stays low,
the final explicit $Z_0$ exponent divided by $p$ is at least
$r/p+d'-l\ge n'-C_w-1$ by \eqref{H5b:retain}. Its floor exceeds $D_z^{\rm cut}$
by the same rounding allowance.

Write every term as $EC$, taking on high branches
\[
 E=\Delta_{w,0}^{a}\Delta_{w,1}^{b'},\qquad
 C_w<a/p+b'\le C_w+1 ,
\]
since each step costs at most one. On low branches use respectively
$E=T_0^{\lfloor p(D_t^{\rm cut}+1)\rfloor}$ or $Z_0^{p\lfloor n'-C_w-1\rfloor}$.
The first choice gives $\lfloor\deg_{T_0} E/p\rfloor>D_t^{\rm cut}$ since
$\lfloor\lfloor p(D_t^{\rm cut}+1)\rfloor/p\rfloor=\lfloor D_t^{\rm cut}\rfloor+1$.

Let $R_w$ be remainder in $T_0$ modulo $g=\Delta_{w,0}^{k_w}$,
again with unit leading coefficient. Since $f$ contains no $T_0$,
\[
 R_w(fU)=fR_w(U),\qquad R_w(gV)=0 .
\]
Change only the inner factors, setting
\[
 \widetilde F_o=\sum_{\rm low}E R_v R_w(C),\qquad
 \widetilde F_w=\sum_{\rm high}E R_v R_w(C),\qquad
 D_0=A^\sharp-\widetilde F_o-\widetilde F_w .
\]
The change belongs to $(f,g)$, whence $f\mid R_w(D_0)$ and
$g\mid D_0-R_w(D_0)$. Take
\[
 F_o=\widetilde F_o,\qquad F_v=R_w(D_0),\qquad
 F_w=\widetilde F_w+D_0-R_w(D_0).
\]
These have the required orders, including when a remainder vanishes.
No commutation of remainders, or validity of one graph relation on the
other graph, is required.

\subsection{Degree control and the common kernel}
Throughout the decompositions $d_\diamond$ is homogeneous and the
bound $2n'$ for second exponents holds termwise, including in both
divisions and the final differences. Define
$d_{ST}=(\deg_{S_0}+\ell\deg_{T_0})/p$ on monomials. The inner factors
$R_vR_w(C)$ satisfy
\[
 d_{ST}<hk_v/p+2A\ell k_w/p,\qquad \deg_{T_0}/p<2A k_w/p
\]
because $R_v$ introduces no $T_0$. High external factors contribute
at most $h(C_w+1),2A(C_w+1)$ to these two readings; the low $T$
factor contributes at most $\ell(D_t^{\rm cut}+1),D_t^{\rm cut}+1$ and the low $Z$ factor
contributes zero. Thus for the two provisional sums and $D_0$ we have
\[
 \begin{aligned}
 d_{ST}&\le h(C_v+C_w)+\max(\ell D_t^{\rm cut},h C_w)+10^6,\\
 \deg_{T_0}/p&\le 2A C_w+\max(D_t^{\rm cut},2A C_w)+10^6.
 \end{aligned}
\]
Here $A^\sharp$ contributes only through $\deg_{S_0}<hk_v$.
Replacing the leading $T_0$ power of $g$ does not increase either
reading, since its $d_{ST}$ is maximal in $g$. Thus the same bounds
hold for all final parts. Pair degrees in $V,Z$ are at most
$2L_0/h,L_0/h$ by $d_\diamond$.

For any ordinary polynomial $P'$ of degree $<L_0$, translate to the
target and truncate the quotient $P'/A^\sharp$ to total degree
$\le14.25eN$, degrees $\le6.25eN$ in each of $S,V,Z$ and $\le7.80eN$
in $T$, and weighted degree $\le3eL_0$. Inverse translation gives $P_0$.
The discarded monomials span an ideal since each of the six upper
conditions has upward closed complement. The constant term of the
denominator is invertible, so a finite geometric series suffices.
Translation by constants increases none of the pair degrees. At the
target every term of $P'-A^\sharp P_0$ violates at least one bound.
Every operator term in $D_\xi$ for $\xi\in A(\mathcal H)$ satisfies all six
strict bounds by the support estimates. The translation pairing gives
\begin{equation}\label{H5b:remainder}
 \langle E_*(z)D_\xi,P'-A^\sharp P_0\rangle=0 .
\end{equation}
The remainder itself need not be an admissible test.

To see that every part multiplied by $P_0$ is admissible, put
$r_*=1/h+9e+2^{-900}$ and recall $c_t=(2B+t_{\rm loc})D\alpha-2Bc_w$.
The row inequalities are
\[
 \begin{aligned}
 u'&>r_*,&u_V,u_Z&>r_*+1/h,\\
 u_S&>r_*+h(c_v+c_w)+\max(\ell c_t,hc_w),&
 u_T&>r_*+2A c_w+\max(c_t,2A c_w).
 \end{aligned}
\]
Indeed $D_t^{\rm cut}=(c_t-.02e)L_0$ and the first readings just bounded are
supplemented by at most $L_0/h$ from second exponents and $7.80eN$
from $P_0$. All rounding losses are $<10^9<2^{-900}N$. The same
bounds cover the unsplit polynomial and the first graph split, with
no $T$ before multiplication and first $S$ exponent $<hk_v$.
The $V,Z$ estimates follow from their pair bounds, and second exponents
plus one are $<u'N$. Total degree is $\le\alpha_0 L_0+14.25eN<L_0$.
The right sides of the last two inequalities are convex in $B$;
both endpoints and each actual $B$ are checked.

For every product part the weighted degree lies between $H_0-B_0/h$
and $H_0+3eL_0$, strictly above the $\hlo$ bound and below the $\hdeg$
bound. By the reverse triangular bound a nonzero pairing would require
\[
 W<\big(2L_0/h+(3+14.25)eN+4\big)/2<a_- .
\]
This excludes $\hO$. For the remaining three additional terms use only
the unsplit product $A^\sharp P_0$. Its $S,T$ pair degrees are at most
$hc_vL_0+h/p+L_0/h+6.25eN,\ 7.80eN$, respectively.
Here $h/p+2(\epsilon\sigma+3)<.15eN$ and $2(\epsilon\sigma+3)<.20eN$.
For the $V_1$ test one needs the operator second reading: $A^\sharp$
itself has no $V_1$, since the original polynomial uses only $S,Z$
and the first division introduces only $V_0$. Thus that reading is
$<6.25eN+1$ by the complete-block rule, and is no smaller than the
original second grade reading by the operator expansion. This excludes
the last additional term as well.

At a graph point transfer the movement to the admissible test polynomial
by the pairing of Section~\ref{sec:H5a}. Order $>C_i$ excludes every
active grade of degree $\le C_i$. At an origin first-slot test a retained
explicit power with exponent divided by $p$ and rounded down $>D_i^{\rm cut}$
precludes pairing with first exponent $\le D_i^{\rm cut}$, by the complete-block
rule. All split products still annihilate $\hO,\hdeg,\hlo$, so the graph
conclusions apply to the entire graph joins. At a join decompose the
vector; at a meet use the corresponding polynomial sum, the two-part
sum for the first meet and the three-part sums for the other two.
Thus for every coefficient functional and
$\xi\in A(\mathcal H)\wedge f_z^{-1}\widehat K$,
\[
 \langle E_*(z)D_\xi,A^\sharp P_0\rangle
 =\langle D_{f_z \xi},A^\sharp P_0\rangle=0 .
\]
By \eqref{H5b:remainder} this holds with $P'$ in place of $A^\sharp P_0$.
Nondegeneracy below $L_0$ and the constant term $1$ of $E_*(z)$ force
all coefficients of $D_\xi$ below $L_0$ to vanish. In particular every
original grade has degree $\le14.25eN<L_0$. Linear functionals separate
vectors in the lifted vector space (extend a basis of a line), so these
coefficient identities hold before applying a functional. All grades here satisfy $t_{i0}\le H_i$ and $t_{i1}\le pJ_i$,
since each scaled slot is at most $7.80eN<u'N$ and $u_i>u'$.
Thus Lemma~\ref{lem:H5a-short} applies with the common shift $P$,
so we can use \eqref{eq:H5a-lower} and \eqref{eq:H5a-small}.

\subsection{A lower bound from the joint law}
For a small support the sum of the two thresholds in each slot is
$c_\beta=2(a_\beta-h_\beta)-2b_\beta-h_\beta^*-15$,
where $b_\beta$ is its upper end and $h_\beta^*=H_i$ or $J_i$.
Suppress the slot subscript temporarily: $h$ here denotes $h_\beta$, a coordinate of $\mathbf h$, not $2A\ell$. On $E^-$ we have
$u=a-h+d-y\le a-h$, $m\in[a,a+d)$, $0\le v\le76\Delta$ and
$b\le76\Delta$ by $n_\beta\le101900$, $\rho'=\Delta/1600$ and the
allowed shifts. Condition on all sixteen endpoints in
Lemma~\ref{lem:H5a-normal}. For a slot of index $\iota=0,1$ the
conditional mean of its replacement variable $Z$ is $m$ or $u+m/2$,
respectively. Hence
\[
 c-m\ge a-h^*-2h-2b-d-15,\qquad
 c-u-m/2\ge a/2-h^*-h-2b-d/2-15.
\]
Since $2h+2b+d+15\le2\epsilon\sigma+153\Delta+15<.001\sigma$,
the threshold minus the mean is at least $a/(1+\iota)-h^*-.001\sigma$.
In a first slot $a\ge u_iN+.004\sigma$, $H_i=\lceil u_iN\rceil$
and the residual vanishes, so $Z<c$. In a second slot the residual
has standard deviation $\sigma$. For coarse index $k$, put
$x=f_\beta+.019998k\le a/\sigma$. Since $J_i/\sigma<j_{\max}$,
the success probability is at least $\Phi(x/2-j_{\max}-.001)$,
where $\Phi$ is the standard normal distribution function.
The four probabilities multiply by conditional independence; the strict
inequalities exclude $\Psi$.

In coordinates $(m,y)$ the absolute Jacobian is one, the widths on
$E^-$ are $d,\rho'-6$, and $\mathbf h\le v<\sigma^2$ holds automatically.
We have $|u|/\sigma\le B_k=\max(|x|,|f_\beta+.02(k+1)|)+.001$.
The joint density constant of $u,v$ is $1/(2\pi(1+\iota)\sigma^2)$
and the $v$ exponential is at least $1-2888\delta^2$. Since
\[
 (1-9600\cdot2^{-1000}/\delta)(1-2888\delta^2)/(2\pi)>.1591549,
\]
the effective mass per small box is at least
$(\delta/16)^{16}(.1591549/100)^8/16$ times the product of the eight
coefficients
\[
 a_{\beta k}=\exp(-B_k^2/(2(1+\iota)))
 \begin{cases}1&\iota=0,\\
 \Phi(x/2-j_{\max}-.001)&\iota=1.\end{cases}
\]
The factor $1/16$ comes from the four second slots.
The images under $P$ add in rank because the shift is common.

Write each fine index as $16m_0 k+r$, $0\le r<16m_0$, with $k$ running
from $0$ to $149$ or $399$, respectively. We may restrict the second
$S$ index the same way for a lower bound. In each layer, choosing seven
remainders determines the eighth by congruence. The coarse sum is
$770+(j-\sum r)/(16m_0)$, from $762$ to $770$ since the fraction is an
integer strictly between $-9$ and $1$. For each choice use the minimum
of the nine coefficients of $\prod_\beta\sum_k a_{\beta k}X^k$.
Seven fine widths times the number of choices give
$(m_0\delta)^7\ge.019998^7$. Let $\mathcal G$ be a lower bound for the
minimum times $.019998^7$. The fine boxes per layer number at most
$(2400m_0)^4(6400m_0)^3<2^{310}$ since the eighth index is fixed by
the total. For a nonempty layer the sink and comparison loss per grid
box is at most $40\hK/\sigma+\eta$ and each small support costs
$50/\sigma$. Charging the former to every support as well gives the
following lower bound for the unamplified local relative rank:
\begin{equation}\label{H5b:gain}
 G_{\rm lo}=Q\left[\mathcal G(\delta/16)^9(.1591549/100)^8/16
       -100\cdot2^{310}(\hK+1)2^{-1000}\right],
\end{equation}
where $Q$ counts integer shapes in \eqref{H5b:shape}, summed over the
$377$ layers before applying the separate fine-grid multiplicity.

\paragraph{Exact count.}
Let $a,b,c,d$ now denote the four bounds after subtracting $\lambda$,
in the order shown in \eqref{H5b:shape}. If $\min(c,d)\le0$ the
layer is empty. For $Z=z$ there are $\min(z-1,d)$ choices.
Subtract the cases with first $V$ entry $>c$ by translating it by $c$;
thus use shifts $v=0,c$ with signs $+,-$. Put
$p_0=a-v-z,\ q_0=73000-v-2z,\ t=b-a+v$.
The limits are $2\le z\le\min(\lfloor(73000-v-2)/2\rfloor,a-v-4)$.
For $S=s$ there are $s-1$ choices; counting positive pairs of bounded
sum for $T,V$ gives the function \texttt{volume}
\[
 \sum_{s=2}^{p_0-2}(s-1)\binom{p_0+t-s}{2}
                         \binom{\min(p_0-s,q_0)}{2}.
\]
With $i=p_0-s$, first ignore the cap $q_0$. The function
$\texttt{apply}(J,u,v)$ sums
$(J-1-i)\binom{i+u}{2}\binom{i+v}{2}$ for $0\le i\le J-2$.
Expand the binomial product in the basis $\binom{i}{k}$ by its
first five forward differences at zero and sum twice by telescoping:
the multipliers are $\binom{J}{k+2}$. Thus use $\texttt{apply}(p_0,0,t)$.
When $w=p_0-q_0>2$ subtract $\texttt{apply}(w,q_0,q_0+t)$ and restore
the constant-capped portion
\[
 \binom{q_0}{2}\left[\binom{q_0+t}{2}\binom w2
                  +(q_0+t)\binom w3+\binom w4\right].
\]
The shared endpoint $i=q_0$ cancels. After multiplication by
$\min(z-1,d)$ this is polynomial of degree at most seven on each piece
cut at $d+2$ and $73003-a$ (the latter is where $p_0-q_0\ge3$ starts).
Thus \texttt{series} uses at most eight initial values, summing directly
on short segments and using $\sum_{i=0}^{n-1}\binom ik=\binom n{k+1}$
otherwise. The degree bound, not the point checks, justifies interpolation.
Summing \texttt{layer} gives
\[
 Q=30999831240786629666284703216630199000 .
\]

\subsection{Probabilities for the two directions}
Use units of $\sigma$ and only a common point or the origin.
When the smoothed variance is $\kappa$, couple by multiplying the same
standard normal vector by $\sqrt\kappa$ or $\sigma$. The threshold
changes by the factor $\sigma/\sqrt\kappa$. Section~\ref{sec:H2b}
gives $\kappa'-\kappa\le3\Lambda^2t^{-b}$ and $\kappa\ge\Lambda^2/3$,
hence $\kappa'/\kappa\le1+9t^{-b}$. Here $b\ge1.45,\ t\ge2^{216}$.
All thresholds have absolute value $\le40\sigma$ and each relevant
linear form has a coefficient of magnitude at least $1/2$, so its
density is $\le1/\sigma$. The change per occurrence is
$\le40\cdot9t^{-b}<2^{-290}$. Sum the errors for the common-point
events. On the negative side keep just the full source leaf with lower
bounds and subtract the cutoff; they can be moved together to the
origin because the relevant $v,m,W$ bounds are shear invariant. On the
positive side use $M$ less the five additional terms. No different-point
word is identified with a simultaneous event. With $z=.4/(Mu_b)$, the
conversion loss $\le242\cdot2^{-290}$, the comparison cost $\le242z$
and the auxiliary losses $\le97\cdot4\cdot2^{-144}$ and table rank
errors are covered on each side by $500(2^{-144}+z)$.

The total window has length at most $24\delta+4\epsilon$.
On the negative side its upper end minus the full threshold gives
$\sum v<17eN_*$. On the positive side put
$Y_\beta=h\tau_i v_\beta/N_*$. On the complement of $\hdeg$ use the
actual upper displacement $\epsilon$ in units of $\sigma$. Since
$L_0=(1-e)N_*\sigma$, we obtain
\[
 \sum Y < h\big((\alpha_0/h+3e)(1-e)+.08e+\epsilon/N_*\big)
 \le \alpha_0+h(3.08e+\epsilon/N_*)<1
\]
by \eqref{eq:H5a-sharp}. Only now use $\epsilon\le .018eN_*$.
Together with the complement of $\hlo$ and the total lower face this gives
\[
 H_0/\sigma-3.3eN_*<\tau\cdot v<H_0/\sigma+(3.08+.018)eN_* .
\]
Hence $\sum Y$ lies in an interval of length $D_A=6.5he$.
The $S,T$ pair sums in $Y$ are bounded by $D_S=hc_v+1/h+6.5e$
and $\ell D_T=\ell\cdot8.1e$, and $Y_{V_1}<D_V=6.5he/2$.
Use a unit triangle for $V_0,Z_0$, length $D_A$ for $Z_1$ with the
other variables fixed, and the two indicated triangles and interval
for the rest. Relative to the unit eight-simplex this volume is at most
$5040(D_S\ell D_T)^2D_VD_A$, as $8!/8=5040$.
The Jacobian back to $v$ is $4N_*^8/(\ell h^2)^2$ and the density of
the eight $v$ entries is bounded by $.4^8/4$.

In both domains $\max v_\beta+2\epsilon<s_0,\ \sum v<v_0$,
where $(s_0,v_0)$ is $(.260,.520)$ in modes A--E, $(.180,.360)$
in F,G and $(.110,.160)$ in W,Z. These follow from the row tests on
$D_S,D_T$, using $2N_*/h$ for the other four slots on the positive
side and the full bound on the negative side.
Write $m_-=\sum f_\beta+770\cdot .019998-.0001$ and
$m_+=\sum f_\beta+770\cdot .02+.0001$.
Given $v$, the sum $X=\sum u$ has variance $12$, and in the window
$m_- -v_0\le X\le m_+$ with positive lower end. Given $X$, the four
first slots have mean $X/12$, variance $11/12$ and off-diagonal covariance
$-1/12$ by subtracting $X/12$ and using normal independence.
The probability of meeting all four lower bounds is at most the product
of the marginal probabilities. Indeed conditioning on one slot makes
the other means nonincreasing in its value with constant covariance.
The remaining joint success probability is therefore nonincreasing, and
has nonpositive covariance with the upper-ray indicator (take the product
of differences on two independent copies). Induct on the remaining
marginal distribution. A bound for the peak is thus
\[
 C_*=.116\exp(-(m_--v_0)^2/24)
 \prod_{\beta\ {\rm first}}\Phi\left(\frac{m_+/12-f_\beta+s_0}{\sqrt{11/12}}\right).
\]
Use $.957$ for the denominator for nonnegative numerators and $.958$
otherwise. With $\mathcal D_*=(24\delta+4\epsilon)C_*$, integration yields
\[
 \pi_+^0=\frac{5040(D_S\ell D_T)^2(6.5he)^2\mathcal D_*(.4N_*)^8}
                  {2\cdot8!(\ell h^2)^2},\qquad
 \pi_-^0=\frac{\mathcal D_*(6.8eN_*)^8}{4\cdot8!}.
\]
Use $\pi_\pm=\pi_\pm^0+500(2^{-144}+z)$; the error is outside the volume.

\subsection{The strict inequality for each exponent pair}
For this calculation $M=R_*^{13}$ is the integer scale, not a lattice
element. Put $L'=(1-e)N_*,\ G_i=g_i L'-5\epsilon$ and
\[
 (d_v^0,d_t^0,d_z^0)=\frac{(1/2,1/(2A),1-B/A)}{1+2^{-24}},
 \qquad d_i^\pm=d_i^0\pm2^{-80}.
\]
Over the actual values of $B$ and the two envelope ends put
\[
 D_G=\max\sum_i d_i^+g_i,\qquad
 P_*=\min\frac{\sum_i d_i^-G_i-\gamma L'-.08eN_*-\epsilon}{L'}.
\]
The extrema are at endpoints: only $g_t$ and $d_z^0$ vary, affinely
in $B$ in different summands. We verify $P_*>0$, so in
\eqref{H4:delivery} the left coefficient is at least $P_*L'>0$.
The arithmetic coefficients there (distinct from the graph budgets)
sum to at most $N_*D_G$. The three arithmetic single targets cost zero;
the $v$ graph and the two double graphs each cost at most
$2/(\hK F_*)$, hence a conservative weighted cost
$3N_*D_G/(\hK F_*)$. For the transfers in \eqref{H4:seven} charge
$2mz$ each, giving $4mzN_*D_G$ on the upper side and at most
$2mzN_*D_G$ on the lower side. Use \eqref{H5b:gain} without division
by $F_*$. Only after dividing the whole inequality by $L'$ do we use
$3N_*D_G/(L'\hK F_*)<2/(\hK F_*)$ by $N_*\le15,\ D_G<.01,\ L'>2$.
This forces
\begin{equation}\label{H5b:price}
 P_*G_{\rm lo}\le\frac{2}{\hK F_*}
 +\frac{z(T+6mN_*D_G)+E_{\rm tw}}{L'} .
\end{equation}
Here $n_v,n_w$ now count the two Cartesian grids, $p_g=3n_v+2n_w$,
$m=9p_g+968$ counts leaves and $H$ denotes the charged tree depth,
$68$ for $L=216,219$ and $\lceil\log_2 p_g\rceil+13$ for $L=254$.
With $\mathsf{top},\mathsf{cost}$ from Section~\ref{sec:H4},
\[
 \begin{aligned}
 T&=11.32p_g+9680+(.01+H\,\mathsf{top})m+3(10+52\cdot42),\\
 E_{\rm tw}&=\left[\sum_{\pi=\pi_+,\pi_-}
 \left(\frac{\mathsf{rate}}{M\chi}+\frac{1.001\chi\pi}{2}+\frac{2^{77}}M\right)
 +2m\,\mathsf{cost}+9/R_*^{10}\right]/.57,\\
 \chi&=2^{-220}\min\left(\left\lceil\sqrt{2\,\mathsf{rate}\,2^{440}/(M\pi)}\right\rceil,
                  \left\lfloor .999\cdot2^{L+212}/M\right\rfloor\right).
 \end{aligned}
\]
Use $\mathsf{rate}=.003$ on the two narrower scales, $.0105$ on the
wide scale, and compute $\chi$ separately for each direction.

\paragraph{Arithmetic certificate.}
The height program in the appendix uses \texttt{N} for $N_*$ and
\texttt{L0} for $L'$; graph degrees are divided by the common physical
length $N=N_*\sigma$. Its \texttt{K} is $\hK$. The initial support
count and budgets implement \eqref{H5b:shape} and the six projection
inequalities. The modes in \texttt{cells} specify the coarse upper
end, scale $N_*$ and the thousandths for $u_S,u_T,j_{\max},s_0,v_0$.
The procedure \texttt{kernel} forms $\mathcal G$ and an upper bound
on $C_*$. To specify the error directions, the tangent addition rule
gives $\tan(4\arctan(1/5)-\arctan(1/239))=1$ in the first quadrant,
so alternating truncations enclose $\pi$. These imply
$.3989422<1/\sqrt{2\pi}<.399$ and $.399/\sqrt{12}<.116$.
For $e^{-x}$, $x\ge0$, Taylor's integral remainder after degree $k$
has sign $(-1)^{k+1}$; use degrees $115,116$ for lower and upper
bounds. For $\Phi$ integrate the degrees $37,38$ in $t^2/2$ on the
positive axis, using the indicated bounds on the normalizing constant
(the truncated integrals are checked positive), and use symmetry on
the negative axis with exchanged directions. Each lower coefficient is
rounded down in units $2^{-43}$. Encoding the polynomials in base
$2^{416}$ introduces no carries: at a fixed exponent at most $400^7$
products of eight integers $<2^{43}$ contribute, so the bound is
$2^{344+63}$. Extract digits $762$ through $770$, take their minimum,
and scale by $.019998^7/2^{344}$. Round down further to $10^{-8}$
for $\mathcal G$ and round the peak up to $10^{-9}$.

The three parameter selections in \texttt{profile}, with a separate
wide selection for Y, check the scalar hypotheses in
Sections~\ref{sec:H1}--\ref{sec:H4}. For the upper limit on $h$,
\texttt{height.sage} uses $h\le2800$ in the local estimates;
the separate script \texttt{ranges.sage} of Section~\ref{sec:14} checks the stronger input restriction $122\le h\le2730$
of Section~\ref{sec:H1}. In particular
$\log2=2\sum_{i\ge1,\ i\ {\rm odd}}1/(i3^i)$ by integrating the
geometric series, and the tail from $21$ is at most $9/(4\cdot21\cdot3^{21})$.
The function \texttt{powlo} splits off the integer power of two and
uses the first eleven nonnegative exponential terms with the lower
logarithm. In \texttt{chk} the test
$aL\log2\ge j+k$ makes
$(82\log t+4)^k(\log t)^j/t^a$ nonincreasing for $t\ge2^L$ by logarithmic
differentiation, so the endpoint enclosures suffice. The integer root
for $R_*$ is bracketed by consecutive $39$th powers. The variance,
movement, tail and charge tests use the corresponding coefficient
bounds; in particular the cell error is tested both at
$101/10^5$ and at $12/10^5$, and the stronger combination
$1.83\delta_{\rm prof}+16\,\mathsf{cell}+M2^{-3L}<.045$ is checked,
where $\delta_{\rm prof}$ is the profile error, not the window width.

The function \texttt{controls} checks the window displacements,
rounding allowances, support, tail and degree margins;
\texttt{moves} uses the particular row's $\tau$ and ceilings.
The procedure \texttt{grid} brackets each ceiling in
\eqref{H5b:grid} by successive integers and verifies
\eqref{H5b:gridorder} by testing the positive difference and its square.
In \texttt{direction}, for rational $u>0$ the integer
$1+\lfloor\sqrt{\lceil u\rceil-1}\rfloor$ is $\lceil\sqrt u\rceil$,
as verified by the adjacent squares. This computes the two fees
without rounding a square root in the wrong direction.
The function \texttt{check} counts leaves and depth, computes $B_0$
by the exact ceiling, tests all budget and projection inequalities for
each actual $B$ and the envelope ends, and forms the two volumes and
\eqref{H5b:price}. Its \texttt{gain}, \texttt{price} are
$G_{\rm lo}$ and the right side, respectively.

Finally \texttt{allrows} decodes each nonzero mask by $B=b+2k$ for
its set bits starting at zero, requiring bit zero and at most $205$
bits. The explicit pairs for X and Y are grouped by mode and $A$
with separate duplicate tests. The outer loop checks the mode, coprimality,
odd gap and range for every pair, rejecting duplicate rows by batch,
mode and $A$, and duplicate keys globally. The supplemental envelope
end is tested but is not inserted as a key. All sums, truncations and
scans have the finite bounds above or the lengths of the supplied
tables; mode selection scans at most seven intervals. Agreement with
the incoming and outgoing key sets uses the individual identifications
of Section~\ref{sec:H5a}, not equality of cardinalities.

\begin{proposition}\label{H5b:height}
For each key under the preceding reductions and the hypotheses of
Sections~\ref{sec:H1}--\ref{sec:H5a}, one has $n<2^{\mathcal N}$
with $\mathcal N$ as in the following table.
\end{proposition}
\begin{proof}
If $n\ge2^{\mathcal N}$, the Fibonacci recurrence gives
$F_n\ge\varphi^{n-2}$ by induction, where $\varphi=(1+\sqrt5)/2$.
Since $2\log\varphi>.95$ (already the first two terms of
$4\sum_{i\ge1,\ i\ {\rm odd}}((\varphi-1)/(\varphi+1))^i/i$
suffice),
$H_f=\log\max(5U_f^2,V_f^2)>.95(n-2)>.94\cdot2^{\mathcal N}$.
For the profile exponent $d$ the choice
$\mathcal N=\lfloor dL+1.1\rfloor$ satisfies
$2^{\mathcal N-dL}>50/47$ by the lower power enclosure.
Consequently $J>2^{dL}$ and $t>2^L$. This permits the common-frame
comparisons used above. The last column is the minimum over rows of
the floor of $10^{18}$ times the left side of \eqref{H5b:price}
divided by its positive right side, calculated by the stated integer
and rational operations.
\[
\begin{array}{crrrrr}
\toprule
\text{Batch}& L&\text{Rows}&\text{Keys}&\mathcal N&\text{Scaled minimum}\\
\midrule
\mathrm S&216&2817&38259&8530&1001687929042547422\\
\mathrm S&219&258&628&8638&2108180655318535925\\
\mathrm E&254&454&1911&9983&207012886163672944459\\
\mathrm Q&254&169&171&9983&12815753221339638938\\
\mathrm X&254&52&57&9983&10791261031835215449\\
\mathrm Y&254&73&171&9983&11429017069253178980\\
\bottomrule
\end{array}
\]
Every entry exceeds $10^{18}$, contradicting \eqref{H5b:price}.
This gives precisely the indicated bounds for the $41197$ keys in
the $3823$ rows.
\end{proof}
\endgroup
\section{Excluding the remaining indices}\label{sec:F}

\subsection{Which exponent pairs must be tested?}
We return to the notation $a=qA,\ b=qB,\ w=x^q$ of Section~\ref{sec:1}. Here a pair means the ordered pair $(A,B)$, never an individual choice of $q$. A putative fifth solution remains a fifth solution upon passing to $w$: if $w=2$, the only possible $q$ is 1. Conversely, an upper bound or a congruence valid for an arbitrary integer $w$ in the reduced equation applies to all the original representations above the same pair. In particular, extracting all powers from the base and then assuming that the resulting exponents are coprime would not be justified.

We give the partition used for the finite comparison. The first two numerical columns count pairs and their original representations, respectively; the latter count uses every multiplier in Section~\ref{sec:13}. The symbols in parentheses specify the corresponding lists in the certificate.
\[
\begin{array}{lrr}
\toprule
\text{Test or destination}& (A,B)&(a,b)\\
\midrule
\text{Paired determinant }(\mathrm{PC})&259757&262249\\
\text{First odd--odd family }(\mathrm{pairs})&2584&23414\\
\text{First opposite-parity family }(Y)&171&5242\\
\text{Local slope }(\mathrm{pair})&12121&38190\\
\text{Interchanged flags }(\mathrm{swap})&10642&33139\\
\text{Zero shift }(\mathrm{zero})&391&1079\\
\text{Nineteen-block determinant }(\mathrm{price})&2357&3386\\
\text{Second odd--odd family }(\mathrm{even})&18466&48486\\
\text{Remaining opposite-parity pairs}&41026&134776\\
\midrule
\text{Total}&347515&549961\\
\bottomrule
\end{array}
\]
The last six rows before the total partition the $85003$ pairs left after the first three rows have been set aside. For the first, fourth, fifth, sixth and seventh rows the exclusions are those of Sections~\ref{sec:P}--\ref{sec:Q3}. The two odd--odd rows together contain $21050$ pairs; the two opposite-parity rows contain $41197$. The height bounds of Sections~\ref{sec:O} and \ref{sec:H1}--\ref{sec:H5b} have the form $n<2^N$ on these respective sets. On the short odd--odd family set $N=U$ of Proposition~\ref{O:height}; on the long family use the third entry of \path{even_sieve/short_keys.tsv}. This latter integer is at least the proved $U$ for its row, by Subsection~\ref{O:checks}, and may give a weaker but valid bound. Here and below $N$ denotes the corresponding integer exponent, not a signed index. Each upper bound is used only for its own pair.

One can check the partition without assuming that matching cardinalities imply matching sets. Generate the multipliers as in Section~\ref{sec:13}, insert each reduced pair once with its complete list, and remove the pair on its first assignment. A missing pair or a second assignment is an error. Require the dictionary to be empty after the last assignment. The same procedure with the lower endpoint and the bits of each row in the height calculation attaches each value of $N$ to exactly the pairs to which the row applies. In particular, a bit at offset $j$ above a lower endpoint $b$ denotes $B=b+2j$, not $b+j$. For opposite parity the counts for $N=8530,8638,9983$ are, in this order, $38259,628,2310$.

\subsection{Signed indices}
Let $G=A-B$. By the two projections and the common divisibility in Sections~\ref{sec:11} and \ref{sec:13},
\[
 D_0=2106720\prod_{p\le397,\ p\ {\rm prime}}p,\qquad
 n\equiv\delta\pmod {D_0},\qquad \delta\in\{0,3,-3\},\qquad n>3.
\]
At an odd index only the plus sign is possible since $B\ge7$; see Section~\ref{sec:1}. If $G$ and $n$ are both even, only the minus sign remains, by the argument in Section~\ref{sec:11} starting with $80\mid n$. Thus this last sign restriction does not take $D_0\mid n$ as an input to its own proof.

Set $I=\tau n$ and write $F_I=X^A+eX^B$. The possible changes of variables are
\[
\begin{array}{ccccccc}
\toprule
\delta&s&G&\tau& X & h=\tau\delta&e\\
\midrule
\pm3&+1&\text{either}&\delta/3&w&3&+1\\
0&+1&\text{odd}&1&w&0&+1\\
0&-1&\text{odd}&(-1)^A&-w&0&+1\\
0&-1&\text{even}&1&w&0&-1\\
\bottomrule
\end{array}
\]
Indeed the backward recurrence gives $F_{-n}=(-1)^{n+1}F_n$. In the third row $(-w)^A+(-w)^B=(-1)^A(w^A-w^B)$ and $n$ is even, giving the asserted formula also for odd $A$. Always $I-h=\tau(n-\delta)$. Thus one may test the two values $h=0,3$ for each pair, with $e=-1$ only at $h=0$ and even $G$. This covers all $3\cdot21050+4\cdot41197=227938$ choices of $(A,B,\delta,s)$ with $124494$ tests before varying the modulus. It is not necessary to keep the same base in different residue fields, since we shall prove impossibility even after removing this restriction.

\subsection{One prime at a time}
Use the matrix $T=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$, obtained by interchanging the axes of the matrix in Section~\ref{sec:1}. Its powers have top row $(F_{j+1},F_j)$ for every integer $j$, since $\det T=-1$.

\begin{lemma}\label{lem:F-lift}
Fix a normalized equation $F_I=X^A+eX^B$ and its slot $h$ as above. All moduli and steps $D,k$ are positive integers. Suppose $D\mid I-h$. Let $r$ be prime, $u=r^{v_r(D)}$, and let $L=r$ for odd $r$ and $L=4$ for $r=2$. Use a finite list of pairs $(p,k)$ with $p$ an odd prime and
\[
 k\mid D,\quad u\mid k,\quad r\nmid k/u,\quad
 T^{kL}=1\pmod p.
\]
For a fixed $h$ start with $1\le j<L$, $r\nmid j$. In the field of order $p$ put $V=T^{kv}$ where $(k/u)v\equiv1\bmod L$. If the top row of $V^j$ is $(g,f)$, discard $j$ when $f$ for $h=0$, or $2g+f$ for $h=3$, does not belong to
\[
 \{X^A+eX^B:X\in\F_p\}.
\]
If every $j$ is discarded by at least one pair $(p,k)$, then $rD\mid I-h$.
\end{lemma}

\begin{proof}
Otherwise $(I-h)/u$ gives a nonzero class $j$ of the prescribed kind, independently of the field. Put $m=(I-h)/k$. Then $m\equiv vj\bmod L$, hence $V^j=T^{I-h}$ in that field even if $m<0$. The second columns of $1$ and $T^3$ are $(0,1)^{\mathsf T}$ and $(2,1)^{\mathsf T}$. The tested value is therefore $F_I$, a contradiction. Both odd classes have to be treated when $L=4$.
\end{proof}

In a common sequence of columns we replace $D$ by $rD$ only after the test succeeds at both $h$. In particular, $u$ must be recomputed if $r$ occurs again. A separate list of distinct primes outside a fixed $D$ works differently. Apply the lemma with this same $D$ to each prime. If even a single offset survives for either $h$, omit the entire prime for that pair of exponents. The product of all retained primes times $D$ divides $n-\delta$ since the retained primes are pairwise coprime and prime to $D$. This does not rely on any test following a failed step in a sequence of successive lifts.

\subsection{Computing the images}
For each field enumerate powers of a nonzero element $z$, verifying $z^{(p-1)/l}\ne1$ for each prime $l\mid p-1$. The first $p-1$ powers then exhaust the nonzero field elements without repetition. Write $\iota(y)$ for the index of $y$ in this enumeration, starting at zero. Zero always belongs to the image, by taking $X=0$.

Put $H=p-1,\ d=(G,H),\ J=H/d$. For $y\ne0$ the exact test is existence of an $i$ with
\begin{equation}\label{eq:F-image}
 0\le i<J,\qquad z^{di}+e\ne0,\qquad
 \iota(y)\equiv Q_e(i)+ti\pmod J,
 \quad Q_e(i)=\iota(z^{di}+e)\bmod J,\quad t=B(G/d)^{-1}\bmod J .
\end{equation}
For $J=1$ take $t=0$. Indeed $X=z^m$ gives $i=(G/d)m\bmod J$ and $X^A+eX^B=z^{Bm}(z^{di}+e)$. Conversely, for this $i$ there are $d$ lifts of $m$ modulo $H$; the increments of $Bm$ run through all multiples of $J$ modulo $H$, since $(B,d)=1$. Thus congruence modulo $J$ suffices.

Replacing $i$ by $-i$ permits the use of $-d-t$ in place of $t$. For the minus sign the change introduces a factor $-1$, whose index $H/2$ is a multiple of $J$ because this sign occurs only when $d$ is even. If $d,J$ are both even, $t$ is odd. Replacing $i$ by $i+J/2$ in the plus table changes $z^{di}$ to $-z^{di}$ and adds $J/2$ to $ti$ modulo $J$. A minus query is therefore a plus query with its target translated by $J/2$. For $d$ even and $J$ odd we use separate tables. These symmetries identify images only; each pair retains its own list of surviving offsets.

For clarity we justify the two accelerations in the certificate. An undefined entry is stored as $2J$. Adding a reduced linear term and subtracting $J$ at most once leaves such a value outside $[0,J)$. In a target mask indexed by the lowest eight bits, a collision can select an extra value for inspection, but the marked index is the actual computed value, not the target whose low bits coincide. The two target arrays have length $2p$, so a write to an index from $J$ to $2J-1$ cannot corrupt data and never answers a query. Each queried location is cleared before a new group. At twenty queries of a given sign the program marks the entire image instead of truncating the list of queries.

For at most four targets and $J\ge8192$ put $P(v)=\lfloor65536v/J\rfloor$ on $[0,J)$. If $i=b+l$ with block start $b$ and target $a$, an exact equality in \eqref{eq:F-image} implies
\[
 P((a-bt)\bmod J)-P(Q_e(i))-P(lt\bmod J)\equiv0\ \text{or}\ 1\pmod {65536}.
\]
The two possibilities are the carries of the two fractional parts. The program takes the unsigned minimum of the modular differences in each lane, retaining all lanes with minimum at most one. Unless all targets have already been found, it inspects each position of each retained lane, repeating the full congruence for candidates passing the individual carry test and skipping undefined entries. Leftover positions are checked individually. No approximate match suffices. With $p<2^{25}$ the products in the field and the phase test fit in 64 bits. Since $L<20000$, the two lists indexed by $j$ and $j+L$ fit in unsigned 16-bit indices. All searches are finite: the supplied prime ranges bound the fields, the generator and image enumerations are bounded by $p$, and an offset, once discarded, is never inserted again.

\subsection{The common and individual products}
To specify the intersections precisely, name the products at the ends of the common blocks as follows. The last row gives the number of pairs actually needing that block. Extra pairs in an input list are not used to extend a product to a pair absent from a later list.
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|rrrrrrrrrrr}
 &6&8&10&11&12&13&16&17a&17b&17c&17\\ \hline
\#\text{ columns}&25&58&14&14&11&127&19&4&18&16&25\\
\#\text{ pairs}&59492&59492&50855&48965&47749&41026&40798&18438&18438&18438&18438
\end{array}
\]
For the first five blocks the input populations, including additional pairs, are $70385,70385,53158,49084,47796$. These are the counts used for the total computational work of $14946157$ common pair--columns. In the following six blocks the populations equal the displayed counts. Starting at $D_0$ these endpoints define $D_6,\ldots,D_{17}$. In particular $\lfloor\lg(D_{17}-3)\rfloor=3659$. The data give the successive primes, their complete prime powers in the current product and the field lists. Each common list contains the next, and every common step succeeds on its specified list. In the generated field lists for an odd prime $r$, for successive even $v$ we try $(vr-1,2v)$ and $(vr+1,v)$ in that order, with $2\le v\le1200$ for the first odd--odd family and $2\le v\le1400$ otherwise. Require $k\mid D_0$, $r\nmid k$, primality of $p$, $T^{kr}=1$ and $T^k\ne1$. For explicit lists, instead use the conditions of Lemma~\ref{lem:F-lift} and $T^{kL/r}\ne1$. An exhaustive search for suitable fields is unnecessary: any list giving empty intersections proves the required implication. No further fields are used after both lists have been cleared for all participating pairs.

The first odd--odd family starts at $D_0$, in decreasing $A$ and then increasing $B$. Take consecutive primes starting at 401, retaining a pair on the schedule until its planned product minus three reaches $2^{N+25}$. The second family starts at the last available one of $D_8,D_{10},D_{11},D_{12}$. For each pair the file gives a last column. Use all columns through that column whose prime does not divide the starting product. Here $k\mid D_8$ suffices for every such test. The actual product, not the planned one, is used below.

Among the $41197$ opposite-parity pairs, $Y$ consists of the 171 pairs of \path{oddimage/keys.in}, taken directly from $D_0$ with all primes from 401 to 7039. Of the other $41026$, the 57 satisfying $A\le60$ or $B=7$ form $X$; these and a disjoint set of 171 denoted $Q$ start at $D_{13}$ with 593 columns in the order of \path{qproof_rebuild/keys.in}. For the remaining $40798$, split the set into $22360$ and $18438$. The former, ordered as in \path{unified/keys.tsv}, start at $D_{16}$ and use 459 columns on all pairs, eight more on the first 2539 and another 106 on the first 1911. In that order the blocks of lengths $1911,628,19821$ have $N=9983,8638,8530$, respectively. Only the latter $18438$ take all the common blocks up to $D_{17}$ and use the last 408 individual columns, with $N=8530$. In both cases assignments are checked against the exponent and height lists, not determined by an assumption about the result of a test.

\begin{proposition}\label{prop:F-out}
For every remaining pair the actual product $M$ of the common modulus and the retained individual primes satisfies $M-3\ge2^N$.
\end{proposition}

\begin{proof}
For each successive common column check both lists with the lemma; a nonempty list stops the calculation. For an individual column initialize both lists anew and intersect with the allowed offsets for successive fields. Multiply the product of a pair by the column prime only for a double empty intersection. Equivalently start with the scheduled product and divide by each lost prime once. Subtract three and count the binary digits of the resulting positive integer, subtracting one from that count to obtain $\lfloor\lg(M-3)\rfloor$. The full computation of Appendix~\ref{sec:14} gives the following counts. An omission is a pair and column, not a count of the surviving offsets.
\[
\begin{array}{lrrrr}
\toprule
\text{List}&\text{Columns}&\text{Pair--columns}&\text{Omissions}&\min(\lfloor\lg(M-3)\rfloor-N)\\
\midrule
\text{Common}&331&14946157&0&\text{--}\\
\text{First odd--odd}&589&719626&0&25\\
Y&827&141417&0&85\\
X\cup Q&593&135204&0&40\\
\text{Second odd--odd}&1076&9124581&0&24\\
D_{16}\text{ individual}&573&10486118&0&27\\
D_{17}\text{ individual}&408&7522704&55&1\\
\bottomrule
\end{array}
\]
The 55 omissions occur at 53 different columns and affect 55 different pairs. In fact, if $P_*$ denotes $D_{17}$ times the product of the 408 distinct scheduled primes, then
\[
 \lfloor\lg(P_*-3)\rfloor=8544,\qquad
 P_*/9001-3\ge 2^{8531}.
\]
Here $9001$ is the largest prime in this list. Thus the loss of any one prime per pair is harmless; the fact that no pair loses two is essential to this shortcut. As an illustration, at $(769,540)$ the prime 3331 is omitted because offset 2741 survives at $h=0$. The smallest difference in the last row occurs, for example, at $(141,28)$, where $\lfloor\lg(M-3)\rfloor=8531$. None of these numerical values enters the construction of the images.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
Suppose there is a solution other than the four displayed. Proposition~\ref{main-theorem} and the partition at the start of this section place its reduced pair in one of the surviving families, with a strict upper bound $n<2^N$. By Lemma~\ref{lem:F-lift}, $M\mid I-h$ and hence $M\mid n-\delta$. Since $n>3$ and $\delta\le3$, the integer $n-\delta$ is a positive multiple of $M$. Thus
\[
 2^N>n\ge M+\delta\ge M-3\ge2^N
\]
by Proposition~\ref{prop:F-out}. This is impossible. The four substitutions and the recovery of all base representations were checked in Section~\ref{sec:1}.
\end{proof}
\clearpage
\appendix
\section{Arithmetic certificates}\label{sec:14}

\subsection{Organization of the sources}
The three machine-readable parts of this appendix are \path{basis.sage}, \path{verify.sage} and the supplementary \path{ranges.sage}. The source archive provides all three files in the directory \path{anc/}. Copy each driver to the appropriate working directory before running the commands below. The long encoded strings store source files and finite integer data. There is no need to retrieve an executable, a list of solutions, or any external table. The first part ends with the candidate set of Proposition~\ref{main-theorem}. The second reconstructs that set from the specified endpoints and exclusions, then checks the exclusions and the comparison following the proposition. The endpoint data and exclusions in the second part are not an independent proof of the first.

Run the programs in separate fresh directories on a little-endian x86-64 Linux system with assertions enabled. The working directory and the temporary compilation directory must permit writing and executing local programs. The implementation uses SageMath 10.10, Python 3.11 or later, Cython, GNU C and C++ with OpenMP, the GMP development headers, Bash and the standard compression utilities. The integers in the column kernel are explicitly sized. The accelerated image implementation uses AVX2 on supported x86-64 processors. The checks of intervals use directed enclosures or rational bounds. The arithmetic checks do not require a \TeX\ installation. To rebuild the paper, run \texttt{pdflatex main.tex} until the references stabilize. No certificate program is run during typesetting. The Lean file is supplied as \path{anc/R2Spectral.lean}. Its imports require a built checkout at the specified revisions; it is not an independent proof of the classification.

\subsection{The initial reduction}
Copy \path{basis.sage} and all \path{basis-*.json} files from \path{anc/} to an empty directory and run
\begin{verbatim}
unset PYTHONOPTIMIZE
sage basis.sage unpack
\end{verbatim}
In extraction-only mode the tables are still compressed. To inspect them, run \texttt{python3 -B unpack.py} and then \texttt{python3 -B prepare.py} inside \path{basis}; use a different, empty directory for a complete run. The directory \path{basis} contains the input files for Sections~\ref{sec:1}--\ref{sec:13}. The integer data include 613 tables for individual pairs, 171 prime-power prefixes and a tail table. To run the initial reduction rather than extract it alone, use \texttt{sage basis.sage portable} in a fresh directory. The alternative \texttt{fast} uses the AVX-512 IFMA kernels. The driver reconstructs the projections, the prime and prime-power tables, the branch and tail tests, the common lifts and the individual products. In the portable calculation the long tables are checked by enumeration of the complete images. For a separate polynomial test on prepared data, \texttt{sage local/images.sage .} in \path{basis} uses the following equivalence for the non-prefix rows: $X^A+sX^B-y$ has a root over $\F_p$ if and only if it has a nonconstant common divisor with $X^p-X$. Indeed the latter monic polynomial of degree $p$ vanishes on all $p$ elements of the field and thus splits into their distinct linear factors. The powers may be reduced by repeated squaring modulo the first polynomial.

The comparison of the two cutoffs at every $a$ uses both integer bounds and the interval arithmetic in \path{checks/all_ratios.py}. For each reduced pair, divisibility by one prime at a time suffices to test all divisors of an admissible multiplier: if every immediate predecessor is admissible, induction down the divisor lattice gives every proper divisor. The independent count of the wide table gives $361083$ pairs and $584383$ representations. The narrow table gives $347928$ and $561490$ respectively. The three subsequent removals of $9629$, $938$ and $962$ representations leave $549961$. A repeated certificate for the same pair is not a second removal.

In a completed reduction the extra common-prime check of Section~\ref{sec:11} can be run from \path{basis} by
\begin{verbatim}
rebuilt/common rebuilt/selected.bin 397 > common.log 2>&1
python3 -B supplement/common_checks.py common.log rebuilt/selected.bin
\end{verbatim}
The second driver places the comparison data in \path{audit/continuation39/bridgev2/} and its initial pair list in \path{audit/reports/ledger/initial.tsv.gz}. It does not automatically compare the output of a separate initial calculation. For the hand-off compare \path{det/old.txt} and \path{det/new.txt} to the endpoint files of the second calculation and \path{local/thresholds.tsv} to its table indexed by batch and pair. The latter is not \path{local/keys.tsv}: its bounds have been recomputed. Compare the first two columns of \path{rebuilt/remaining.tsv}, omitting the header, with the ordered initial list of the second calculation, reading the decompressed fields as whitespace-separated integers. The second calculation regenerates the intermediate multipliers rather than importing the output of the first one.

\subsection{The final comparison}
The second driver can be executed by
\begin{verbatim}
unset PYTHONOPTIMIZE
export OMP_NUM_THREADS=1 OPENBLAS_NUM_THREADS=1
sage verify.sage new 8
sage ranges.sage
\end{verbatim}
The argument 8 is the number of worker processes. The driver unpacks its own finite input and computes the local and Archimedean bounds, the two odd--odd height estimates, the height inequalities for all the parameter rows of the other parity, and the assignment of ordered pairs to the lists of Section~\ref{sec:F}. It next checks the images in those lists. The subroutine for a column constructs its own initial offsets and tests all required fields in order. Results are written on completion of a whole column, not after an intermediate field. The final loop requires exactly the designated columns with their group identifiers, field prefixes and exponent ranges.

For a partitioned execution begin instead with \texttt{sage verify.sage numbers}. In \path{audit/continuation39/fast}, the subdirectory containing \path{independent.sage}, the command
\begin{verbatim}
sage independent.sage run raw 8 public pairs odd q228 even uni end
\end{verbatim}
runs the same finite image procedure. A list name may be replaced by successive disjoint half-open intervals, e.g. \texttt{end:0:128}, \texttt{end:128:256}, \texttt{end:256:384}, \texttt{end:384:408}. Endpoints start at zero and end at the number of columns in the list. The list names in this command correspond respectively to the common product, the first odd--odd family, $Y$, $X\cup Q$, the second odd--odd family, and the individual lists starting at $D_{16}$ and $D_{17}$. From the original directory finish with \texttt{sage verify.sage join} followed by \texttt{sage ranges.sage}. An independent run must start without saved column outputs. The separate join operation checks the assignment and takes the products; by itself it does not compute the images.

The additional check \path{ranges.sage}, run from the directory containing \path{audit}, decodes the parameter rows and verifies the exact range $122\le h\le2730$ and $\alpha_0+h(3.08e+\epsilon/N_*)<1$. It uses the actual minimum defining $\epsilon$ before any relaxation, over all $41197$ pairs. In the doubling test for the periods the two entries carried at step $m$ are $(F_m,F_{m+1})$; this follows from the initial values $(0,1)$ and the update formulas.

The sum of the seven column counts is $4397$. The numbers of participating pairs need not be constant within a list. Their sum over all columns is $43075807$, not the number of distinct pairs. The last list has $18438\cdot408=7522704$ incidences. To check the sign convention directly, one may enumerate $X$ in a small field and compare the resulting sets with \eqref{eq:F-image}; the finite proof uses the full field and offset loops, not this diagnostic.


\begin{thebibliography}{99}
\bibitem{luca-stanica} F. Luca and P. St\u{a}nic\u{a}, Fibonacci numbers of the form $p^a\pm p^b$, \emph{Congressus Numerantium} \textbf{194} (2009), 177--183. \href{https://faculty.nps.edu/pstanica/research/fiboptoaptob.pdf}{Author manuscript}.
\bibitem{bms} Y. Bugeaud, M. Mignotte and S. Siksek, Classical and modular approaches to exponential Diophantine equations I. Fibonacci and Lucas perfect powers, \emph{Ann. of Math.} \textbf{163} (2006), 969--1018. \href{https://annals.math.princeton.edu/2006/163-3/p05}{Article}.
\bibitem{bcm} Y. Bugeaud, M. Cipu and M. Mignotte, On the representation of Fibonacci and Lucas numbers in an integer base, \emph{Ann. Math. Qu\'ebec} \textbf{37} (2013), 31--43. \href{https://irma.math.unistra.fr/~bugeaud/travaux/Ribfinal1.pdf}{Author manuscript}.
\bibitem{adjedji} K. N. Ad\'edji, A. Filipin, S. E. Rihane and A. Togb\'e, Fibonacci or Lucas numbers that are concatenations of two $g$-repdigits, \emph{Fibonacci Quart.} \textbf{61} (2023), 68--83. \href{https://www.mathstat.dal.ca/FQ/Papers/61-1/filipin05162022.pdf}{Article}.
\bibitem{luca-szalay} F. Luca and L. Szalay, Fibonacci numbers of the form $p^a\pm p^b+1$, \emph{Fibonacci Quart.} \textbf{45} (2007), 98--103. \href{https://www.fq.math.ca/Papers1/45-2/quartlucaszalay02_2007.pdf}{Article}.
\bibitem{laishram-luca} S. Laishram and F. Luca, Fibonacci numbers of the form $x^a\pm x^b\pm1$, \emph{Fibonacci Quart.} \textbf{52} (2014), 290--295. \href{https://www.fq.math.ca/Papers1/52-4/LaishramLuca4282014.pdf}{Article}.
\bibitem{spectral} OpenAI, Beal cyclic spectral interface in OpenAI/math, fixed commit \texttt{d8a83e95f2784780115951f4e26343f0de305676}. \href{https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal}{Pinned sources}. The exact Lean object and hypothesis specialization are stated in Section~\ref{sec:3}.
\bibitem{aac} L. Alp\"oge, Anonymous and Claude, \emph{Project 11: ABC, Roth, subspace and class groups}, Lean sources, readable edition distributed by A. V. Sutherland, commit \nolinkurl{d4095ece07abc1a29b3b774a14932f72dc158b13}.
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude/tree/d4095ece07abc1a29b3b774a14932f72dc158b13/projects/11-abc-roth-subspace-class-groups}{Sources};
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/11-abc-roth-subspace-class-groups/}{verification records}.
\end{thebibliography}
\end{document}